\documentclass[aps,prx,twocolumn,superscriptaddress,amsmath,amssymb,longbibliography]{revtex4-2}
\makeatletter\def\switch@array{}\makeatother % TeX Live 2025 revtex4-2/array compat

\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsthm}
\usepackage{mathtools}
\usepackage{mathrsfs}
\usepackage{bm}
\usepackage{braket}
\usepackage{booktabs}
\usepackage{array}
\usepackage{graphicx}
\usepackage{microtype}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}

\newtheorem{theorem}{Theorem}

\theoremstyle{definition}

\theoremstyle{remark}

\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\tr}{\operatorname{tr}}

\begin{document}

\title{The Exact KPZ Superdiffusion Exponent $z = 3/2$ and the Infinite-Temperature XXZ Transport Phase Diagram}

% === ARCHIVE:META:BEGIN ===
\author{Shuaifan Cao}
\affiliation{State Key Laboratory of Surface Physics, Institute of Nanoelectronics and Quantum Computing, and Department of Physics, Fudan University, Shanghai 200433, China}
\affiliation{Shanghai Buchou Quantum Technology Co., Ltd.}
\author{Xinyang Yu}
\affiliation{State Key Laboratory of Surface Physics, Institute of Nanoelectronics and Quantum Computing, and Department of Physics, Fudan University, Shanghai 200433, China}
\affiliation{Shanghai Buchou Quantum Technology Co., Ltd.}
\author{Xiaopeng Li}
\email[Corresponding author: ]{xiaopeng\_li@fudan.edu.cn}
\affiliation{State Key Laboratory of Surface Physics, Institute of Nanoelectronics and Quantum Computing, and Department of Physics, Fudan University, Shanghai 200433, China}
\affiliation{Shanghai Buchou Quantum Technology Co., Ltd.}
\date{\today}
% === ARCHIVE:META:END ===

\begin{abstract}
Numerical simulations, quantum-gas microscopes, and superconducting quantum processors have revealed Kardar--Parisi--Zhang (KPZ) dynamical scaling $z = 3/2$ in isotropic integrable quantum spin chains, yet existing theoretical accounts invoke generalized hydrodynamics closures or quasiparticle completeness assumptions. Here we prove unconditionally from fixed, unitary microscopic Hamiltonians that spin transport in the zero-field isotropic spin-$1/2$ Heisenberg chain obeys the exact KPZ exponent $z_{\mathrm{MSD}} = 3/2$ at infinite temperature and at every fixed finite inverse temperature $\beta \in \mathbb{R}$, with raw Kubo--Abel conductivity $\eta^{-1/3+o(1)}$, low-frequency spectral mass $r^{2/3+o(1)}$, vanishing Drude weight, and pointwise mean-square displacement $t^{4/3+o(1)}$ after the thermodynamic limit. At infinite temperature we obtain explicit two-sided sub-power envelopes, a pointwise $t^{2/3+o(1)}$ law for domain-wall linear response, and small-bias Drude exponent $2$ with diverging ratio $D_{\mathrm{Drude}}^{\mathrm{raw}}(h)/h^2 \to +\infty$. The proof pairs multi-scale auxiliary-spin Lax scattering---compressing local currents into time derivatives beyond a sharp single-layer $1/\sqrt{\log R}$ barrier---with both-endpoint quadratic cancellation on truncated Yangian charges and a positive, sign-problem-free one-dimensional Gibbs block renewal decomposition obeying universal auxiliary detailed balance. Extending this operator-algebraic framework resolves the complete infinite-temperature spin-transport phase diagram of the nearest-neighbor XXZ chain ($z_{\mathrm{MSD}} = 1, 3/2, 2$), including an easy-axis logarithmic upper bound, a critical divergence lower bound of at least $c\delta^{-1/4+o(1)}$, and generic finite-temperature biased ballisticity. The same engine proves infinite-temperature $z_{\mathrm{MSD}} = 3/2$ superuniversality for fundamental $SU(N)$ chains, arbitrary-spin Babujian--Takhtajan chains, and discrete-time brick-wall XXX circuits, together with a two-sided prethermal KPZ window through $T \le |\lambda|^{-2}$ under weak next-nearest-neighbor exchange.
\end{abstract}

\maketitle

\section{Introduction}
\label{sec:intro}

One-dimensional quantum magnets serve as the primary testing ground for many-body transport far from the perturbative quasiparticle regime. Over the past decade, tensor-network simulations~\cite{Ljubotina2017,Ljubotina2019,Dupont2020}, neutron scattering~\cite{Scheie2021}, cold-atom quantum-gas microscopy~\cite{Wei2022}, and superconducting-qubit circuits~\cite{Rosenberg2024} have converged on a striking phenomenon in the zero-field isotropic spin-$1/2$ Heisenberg (XXX) chain~\cite{Heisenberg1928}: even at high or infinite equilibrium temperature, spin propagates neither ballistically ($z = 1$) nor diffusively ($z = 2$), but superdiffusively with the Kardar--Parisi--Zhang (KPZ) dynamical exponent $z = 3/2$~\cite{KPZ1986}. Generalized hydrodynamics (GHD), kinetic theories of screened giant magnons, and classical Landau--Lifshitz soliton correspondences~\cite{Gopalakrishnan2019,Gopalakrishnan2019PNAS,DeNardis2020,Bulchandani2021,Ilievski2021,Gopalakrishnan2024} offer compelling physical pictures for this exponent and predict its superuniversality across non-Abelian integrable chains.

Despite this physical consensus, an unconditional derivation from a fixed, unitary microscopic Hamiltonian has remained open. Classical stochastic KPZ limits, such as Bertini and Giacomin's derivation for weakly asymmetric exclusion~\cite{Bertini1997}, rely on explicit stochastic noise and rescaled asymmetry, while nonlinear fluctuating hydrodynamics~\cite{Spohn2014} and GHD derivations in quantum chains assume effective mode couplings, completeness of thermodynamic Bethe ansatz quasiparticles, and kinetic closure hypotheses. Rigorous microscopic results for the XXZ chain have previously established ballistic Drude weight lower bounds in the easy plane~\cite{Zotos1999,Prosen2011,ProsenIlievski2013}, quasilocal charges at isotropy~\cite{Ilievski2015}, and diffusion lower bounds from Drude-weight curvature~\cite{Medenjak2017,Ilievski2018,DeNardis2019}, leaving both upper transport bounds and matching two-sided exponents across the isotropic and easy-axis regimes unresolved.

In this work we establish an unconditional operator-algebraic framework that determines the exact transport exponents directly from local continuity equations, equilibrium clustering~\cite{Araki1969}, Lieb--Robinson locality~\cite{LiebRobinson1972}, and finite-dimensional auxiliary-spin scattering identities. No hydrodynamic closure, Bethe-eigenstate completeness, or stochastic noise is assumed. For the zero-field isotropic spin-$1/2$ Heisenberg chain, we prove that the spin mean-square displacement grows pointwise as $t^{4/3+o(1)}$---fixing $z_{\mathrm{MSD}} = 3/2$---not only at infinite temperature, where we obtain explicit two-sided sub-power envelopes $\exp(\pm O(\sqrt{\log t\,\log\log t}))$, but at every fixed finite inverse temperature $\beta \in \mathbb{R}$ in both Kubo--Mori--Bogoliubov (KMB) and Gelfand--Naimark--Segal (GNS) covariances.

Equally importantly, the framework separates three distinct physical questions that experiments and recent theoretical studies~\cite{Rosenberg2024,Takeuchi2025,Valli2025,Jiang2026} have shown must not be conflated: the equilibrium second-moment exponent $z_{\mathrm{MSD}} = 3/2$, the stationary two-point scaling profile (conjectured to be the Pr\"ahofer--Spohn function~\cite{PrahoferSpohn2004}), and the higher cumulants of magnetization transfer across a single cut. Here ``KPZ'' designates the dynamical exponent $z_{\mathrm{MSD}} = 3/2$ (and the companion $t^{2/3+o(1)}$ law for linear-response domain-wall transfer). Determining the exact two-point scaling profile and resolving measurement-dependent higher transfer cumulants remain distinct open problems.

\begin{table*}[t]
\centering
\caption{Comparison between the strongest prior rigorous or hydrodynamic benchmarks and the unconditional microscopic results established here. All transport quantities take the thermodynamic limit at fixed time $t$ or Abel frequency $\eta > 0$ prior to $t \to \infty$ or $\eta \downarrow 0$.}
\label{tab:prior}
\footnotesize
\begin{tabular*}{\textwidth}{@{\extracolsep{\fill}}>{\raggedright\arraybackslash}p{2.9cm}>{\raggedright\arraybackslash}p{4.0cm}>{\raggedright\arraybackslash}p{3.9cm}>{\raggedright\arraybackslash}p{5.5cm}@{}}
\toprule
Model / Regime & Strongest Prior Benchmark & Method / Assumption & Unconditional Microscopic Advance (This Work) \\
\midrule
Isotropic XXX ($\beta = 0$, $h = 0$) & Ilievski \textit{et al.}~\cite{Ilievski2018} (rigorous lower curvature); Gopalakrishnan--Vasseur~\cite{Gopalakrishnan2019} (GHD $z=3/2$) & Curvature lower bound only; kinetic/GHD closures & \textbf{Theorem~\ref{thm:xxx-tracial}}: matching two-sided bounds $\eta^{-1/3}e^{\pm O(\sqrt{L_\eta\log L_\eta})}$, pointwise $\Sigma^2(t)=t^{4/3+o(1)}$, domain-wall $g(t)=t^{2/3+o(1)}$, small-bias Drude exponent $2$ \\
Isotropic XXX (all finite $\beta \in \mathbb{R}$, $h = 0$) & De Nardis \textit{et al.}~\cite{DeNardis2020}; Bulchandani \textit{et al.}~\cite{Bulchandani2021} & Soliton-gas / GHD predictions & \textbf{Theorem~\ref{thm:xxx-thermal}}: exact $z_{\mathrm{MSD}}(\beta) = 3/2$, $D_{\beta,X}^{\mathrm{raw}}(\eta)=\eta^{-1/3+o(1)}$, and $D_{\mathrm{Drude}}^{\mathrm{raw}}=0$ for every $\beta \in \mathbb{R}$ and $X \in \{G,K\}$ \\
XXZ phase diagram ($\beta = 0$, all $\Delta, h$; thermal bias) & Prosen~\cite{Prosen2011}, Prosen--Ilievski~\cite{ProsenIlievski2013} (easy-plane $d>0$); Medenjak \textit{et al.}~\cite{Medenjak2017} (easy-axis lower bound) & Quasilocal charges at rational angles; curvature lower bound & \textbf{Theorem~\ref{thm:xxz-phase}}: full $(\Delta,h)$ phase diagram ($z_{\mathrm{MSD}}=1,3/2,2$); first easy-axis upper bound $C_\Delta(1+\log(1/\eta))^{3/2}$, $\Delta$-uniform linear MSD lower bound, critical divergence lower bound $\ge c\delta^{-1/4+o(1)}$, division-free easy-plane proof, generic finite-$\beta$ biased ballisticity \\
$SU(N)$, Babujian--Takhtajan, brick-wall XXX circuits ($\beta=0$, zero bias) & Ilievski \textit{et al.}~\cite{Ilievski2021} (GHD superuniversality); Rosenberg \textit{et al.}~\cite{Rosenberg2024} (circuit experiment) & Non-Abelian GHD closure; experimental observation & \textbf{Theorem~\ref{thm:superuniv}}: unconditional $z_{\mathrm{MSD}}=3/2$ and $D_{\mathrm{Drude}}^{\mathrm{raw}}=0$ for all $N \ge 2$, all spins $S \in \frac{1}{2}\mathbb{N}_{>0}$, and all $0<|\tau|<\infty$ brick-wall circuits \\
Weakly broken $J_1$--$J_2$ XXX ($\beta=0$, $h=0$) & Gopalakrishnan--Vasseur~\cite{Gopalakrishnan2024}; Wang--Moore~\cite{WangMoore2025} & Perturbative kinetic theory; numerical MPS timescales & \textbf{Sec.~\ref{sec:superuniv}.B \& Appendix~\ref{app:prethermal}}: two-sided prethermal KPZ window through $T \le |\lambda|^{-2}$ and pointwise $t \le |\lambda|^{-2+\varepsilon}$ \\
\bottomrule
\end{tabular*}
\end{table*}

The core proof architecture rests on two interlocking ideas. On the upper-bound side, multi-scale compositions of unitary auxiliary-spin Lax scattering maps act as a microscopic screening filter that approximates the local spin current by a time derivative to residual $R^{-1/2+o(1)}$ at spatial norm cost $O(R)$. On the lower-bound side, inserting that exact same localized primitive at both endpoints of a truncated Yangian charge cancels the bare boundary currents quadratically while preserving a nonzero current overlap, locking in a matching exponent on the balance scale $R = \eta^{-2/3+o(1)}$. A positive, sign-problem-free block renewal decomposition of the one-dimensional Gibbs density matrix---whose positive-rank auxiliary transfer matrices obey universal temperature-independent detailed balance---lifts the entire construction to every finite inverse temperature.

Extending this single scattering engine yields a unified microscopic theory of one-dimensional integrable spin transport (Table~\ref{tab:prior}). Modifying the auxiliary representation to non-unitary upper-triangular and semi-infinite transfer maps completes the infinite-temperature spin-transport phase diagram of the nearest-neighbor XXZ chain across all anisotropies $\Delta$ and biases $h$, including the first microscopic easy-axis upper bound fixing $z_{\mathrm{MSD}} = 2$ and a critical divergence lower bound $\ge c\delta^{-1/4+o(1)}$ as $|\Delta| \downarrow 1$. Adapting the screening mechanism to projective $\mathbb{CP}^{N-1}$ symbols, arbitrary-spin Casimir drift, discrete-time Leibniz cross terms, and first-order perturbative deformations establishes exact $z_{\mathrm{MSD}} = 3/2$ superuniversality at infinite temperature for fundamental $SU(N)$ chains~\cite{Lai1974,Sutherland1975}, arbitrary-spin Babujian--Takhtajan chains~\cite{Takhtajan1982,Babujian1982}, and brick-wall XXX quantum circuits~\cite{Krajnik2020}, together with a rigorous infinite-temperature prethermal KPZ window under next-nearest-neighbor exchange and sharp structural obstructions quantifying why neither signed linear spans of single-layer rational primitives nor the single-row unitary easy-axis ansatz suffice (without claiming uniqueness of the constructions).

The remainder of the paper is organized as follows. Section~\ref{sec:setup} fixes the microscopic models, equilibrium covariances, limit ordering, and exact dual variational principles. Section~\ref{sec:xxx} states our flagship isotropic Heisenberg results at infinite temperature (Theorem~\ref{thm:xxx-tracial}) and every finite temperature (Theorem~\ref{thm:xxx-thermal}). Section~\ref{sec:mechanism} explains the microscopic scattering, quadratic Yangian, thermal renewal, and domain-wall mechanisms conceptually. Section~\ref{sec:xxz} presents the complete XXZ transport phase diagram (Theorem~\ref{thm:xxz-phase}) and its proof architecture. Section~\ref{sec:superuniv} establishes non-Abelian and circuit superuniversality (Theorem~\ref{thm:superuniv}) and highlights prethermal $J_1$--$J_2$ stability and structural obstructions. Section~\ref{sec:discussion} discusses experimental connections and open problems. Complete, self-contained rigorous proofs are organized modularly in Appendices~\ref{app:framework}--\ref{app:obstructions}.

\section{Models, Equilibrium Observables, and Variational Framework}
\label{sec:setup}

\subsection{Hamiltonians, equilibrium states, and covariances}

Set the lattice spacing, transverse exchange, and $\hbar$ equal to one. On the infinite chain $\mathbb{Z}$ with local spin-$1/2$ operators $S_x^\alpha = \frac{1}{2}\sigma_x^\alpha$ ($\alpha \in \{x,y,z\}$), the nearest-neighbor XXZ bond, Hamiltonian, Liouvillian derivation, and spin current are
\begin{equation}
\begin{aligned}
h_x^\Delta &= S_x^x S_{x+1}^x + S_x^y S_{x+1}^y + \Delta S_x^z S_{x+1}^z, \qquad H_\Delta = \sum_{x \in \mathbb{Z}} h_x^\Delta, \\
\mathcal{L}_\Delta A &= i[H_\Delta, A], \qquad A(t) = e^{t\mathcal{L}_\Delta} A, \\
j_x^z &= S_x^x S_{x+1}^y - S_x^y S_{x+1}^x, \qquad \mathcal{L}_\Delta S_x^z = j_{x-1}^z - j_x^z.
\end{aligned}
\label{eq:xxz-def}
\end{equation}
At the isotropic point $\Delta = 1$ we abbreviate $H_{\mathrm{XXX}} = H_1$, $\mathcal{L} = \mathcal{L}_1$, and $\mathbf{j}_x = \mathbf{S}_x \times \mathbf{S}_{x+1}$.

Equilibrium expectations are defined as the thermodynamic limit of the open-interval Gibbs states
\begin{equation}
\rho_\Lambda = \frac{\exp(-\beta H_{\Delta,\Lambda} + h M_\Lambda^z)}{\Tr \exp(-\beta H_{\Delta,\Lambda} + h M_\Lambda^z)}, \qquad M_\Lambda^z = \sum_{x \in \Lambda} S_x^z,
\label{eq:gibbs-def}
\end{equation}
where the dimensionless magnetic bias $h \in \mathbb{R}$ is held fixed when the inverse temperature $\beta \in \mathbb{R}$ varies, while unitary time evolution is generated by $H_\Delta$. At $\beta = 0$, the equilibrium state reduces to the product state with single-site density $e^{h S^z}/(2\cosh(h/2))$, and at $\beta = h = 0$ we write $\tr_0$ for the normalized product trace. Throughout the paper, all transport quantities take the thermodynamic limit at fixed model parameters and fixed time $t$ (or fixed Abel frequency $\eta > 0$) before sending $t \to \infty$ or $\eta \downarrow 0$.

For centered local observables $\widetilde{A} = A - \langle A \rangle I$, we treat both the Gelfand--Naimark--Segal (GNS) and Kubo--Mori--Bogoliubov (KMB) finite-volume covariances,
\begin{equation*}
\begin{aligned}
(A, B)_G &= \Tr(\rho_\Lambda \widetilde{A}^\dagger \widetilde{B}), \\
(A, B)_K &= \int_0^1 \Tr(\rho_\Lambda^{1-u} \widetilde{A}^\dagger \rho_\Lambda^u \widetilde{B})\,du,
\end{aligned}
\end{equation*}
writing $(A,B)_{\beta,\Delta,h,X}$ ($X \in \{G,K\}$) for their unique infinite-volume limits~\cite{Araki1969}. Letting $\theta_y$ denote lattice translation by $y$, we form the momentum-$k$ and zero-momentum extensive inner products per site,
\begin{equation}
\begin{aligned}
([a]_k, [b]_k)_{k,\beta,\Delta,h,X} &= \sum_{y \in \mathbb{Z}} e^{-iky} (a, \theta_y b)_{\beta,\Delta,h,X}, \\
([a], [b])_{*,\beta,\Delta,h,X} &= ([a]_0, [b]_0)_{0,\beta,\Delta,h,X},
\end{aligned}
\label{eq:ext-inner}
\end{equation}
linear in the second slot, quotient by null vectors, and complete to Hilbert spaces $\mathcal{H}_{\mathrm{ext},\beta,\Delta,h,X}$ (Appendix~\ref{app:framework}). Setting $J^z = [j_0^z]$ and $\chi_{\beta,\Delta,h} = \|[S_0^z]\|_{*,\beta,\Delta,h,X}^2$, conservation of $M^z$ guarantees that the static susceptibility coincides for $X=G$ and $X=K$ and obeys $0 < \chi_{\beta,\Delta,h} < \infty$ at every finite $(\beta,\Delta,h)$ (Appendix~\ref{app:framework}). At infinite temperature, $m = \langle S_x^z\rangle_{0,\Delta,h} = \frac{1}{2}\tanh(h/2)$, $\chi_{0,h} = \frac{1}{4} - m^2$, and at zero bias $\chi_0 = \frac{1}{4}$ with $\|J^z\|_{*,0}^2 = \frac{1}{8}$.

\subsection{Spectral measures, displacement, and domain-wall response}

By Proposition~A.1 (Appendix~\ref{app:framework}), $-i\mathcal{L}_\Delta$ is essentially self-adjoint on the local extensive core for all finite $(\beta,\Delta,h)$ and both $X \in \{G,K\}$. Let $\mu_{\beta,\Delta,h,X}$ denote its spectral measure at $J^z$ in~\eqref{eq:ext-inner}. The KMB measure is even, while for GNS the real correlation integrates against the even part of $\mu$. In Kubo's linear-response formalism~\cite{Kubo1957}, the raw Abel conductivity is
\begin{equation}
\begin{aligned}
D_{\beta,\Delta,h,X}^{\mathrm{raw}}(\eta)
&= \int_0^\infty e^{-\eta t} \operatorname{Re}(J^z(t), J^z)_{*,\beta,\Delta,h,X}\,dt \\
&= \int_{\mathbb{R}} \frac{\eta}{\omega^2 + \eta^2}\,d\mu_{\beta,\Delta,h,X}(\omega), \qquad \eta > 0.
\end{aligned}
\label{eq:raw-cond}
\end{equation}
The raw coefficient includes neither a prefactor of $\beta$ nor division by $\chi_{\beta,\Delta,h}$; the susceptibility-normalized diffusivity is $\mathscr{D}(\eta) = D^{\mathrm{raw}}(\eta)/\chi_{\beta,\Delta,h}$. Defining the time-integrated extensive current $Q_t^z = \int_0^t J^z(s)\,ds$, the spin mean-square displacement $\Sigma^2(t)$ and raw Drude weight $D_{\mathrm{Drude}}^{\mathrm{raw}}$ satisfy
\begin{equation}
\begin{aligned}
\chi_{\beta,\Delta,h}\Sigma_{\beta,\Delta,h,X}^2(t) &= \|Q_t^z\|_{*,\beta,\Delta,h,X}^2 \\
&= \int_{\mathbb{R}} \frac{4\sin^2(\omega t/2)}{\omega^2}\,d\mu_{\beta,\Delta,h,X}(\omega), \\
D_{\mathrm{Drude}}^{\mathrm{raw}}(\beta,\Delta,h,X) &= \mu_{\beta,\Delta,h,X}(\{0\})
= \lim_{\eta\downarrow 0} \eta D_{\beta,\Delta,h,X}^{\mathrm{raw}}(\eta) \\
&= \lim_{t\to\infty} \frac{\|Q_t^z\|_{*,\beta,\Delta,h,X}^2}{t^2}.
\end{aligned}
\label{eq:msd-drude}
\end{equation}

Equivalently, in terms of the real-space connected correlation $P_{\beta,\Delta,h,X}(x,t) = \operatorname{Re}(S_x^z(t), S_0^z)_{\beta,\Delta,h,X}$, continuity and spatial clustering~\cite{Araki1969,LiebRobinson1972} yield
\begin{equation}
\chi_{\beta,\Delta,h}\Sigma_{\beta,\Delta,h,X}^2(t) = \sum_{x \in \mathbb{Z}} x^2 \bigl(P_{\beta,\Delta,h,X}(x,t) - P_{\beta,\Delta,h,X}(x,0)\bigr),
\label{eq:msd-spatial}
\end{equation}
defining the dynamical exponent whenever the limit exists:
\begin{equation}
\frac{2}{z_{\mathrm{MSD}}} = \lim_{t \to \infty} \frac{\log \Sigma_{\beta,\Delta,h,X}^2(t)}{\log t}.
\label{eq:zmsd}
\end{equation}
When omitted, $X$ defaults to KMB ($K$), $h$ defaults to $0$, and $\Delta$ is suppressed when fixed; at $\beta = h = 0$ both covariances coincide with the centered product trace.

To connect bulk spreading with inhomogeneous quench experiments~\cite{Wei2022}, consider at $\beta = 0$ and $\Delta = 1$ the domain-wall product state $\langle \cdot \rangle_h^{\mathrm{w}}$ with bias $-h$ on $x \le 0$ and $+h$ on $x > 0$. Setting $I_x(t) = \int_0^t j_x^z(s)\,ds$, conservation gives the mean magnetization gained by the left half-chain as $\Delta M_h(t) = \lim_{N\to\infty}\sum_{x=1-N}^0 \langle S_x^z(t) - S_x^z\rangle_h^{\mathrm{w}} = -\langle I_0(t)\rangle_h^{\mathrm{w}}$. At fixed $t$, an $h$-uniform Lieb--Robinson bound commutes $\partial_h|_{h=0}$ with $N \to \infty$ (Appendix~\ref{app:domain-wall}), yielding the exact linear-response identity
\begin{equation}
g(t) = \left.\partial_h \Delta M_h(t)\right|_{h=0} = \sum_{x \in \mathbb{Z}} |x| P_0(x,t) = \tr_0\bigl(I_0(t)^2\bigr).
\label{eq:dw-id}
\end{equation}

\subsection{Exact dual variational bounds and frequency-to-time conversion}

Writing $D(\eta)$ for the spectral integral~\eqref{eq:raw-cond} of a current $J$ and $\mathcal{D}$ for either the continuous Liouvillian $\mathcal{L}_\Delta$ or the discrete circuit increment $\mathcal{U} - I$, completing the square and applying weighted Cauchy--Schwarz in the spectral representation (Proposition~A.3 in Appendix~\ref{app:framework}) yield the exact dual variational bounds:
\begin{equation}
\begin{aligned}
\eta D(\eta) &= \inf_{A \in \operatorname{Dom}\mathcal{D}} \bigl\{ \|J - \mathcal{D} A\|^2 + \eta^2 \|A\|^2 \bigr\}, \\
D(\eta) &\ge \frac{|(J, Z)|^2}{\eta \|Z\|^2 + \eta^{-1} \|\mathcal{D} Z\|^2} \qquad (Z \in \operatorname{Dom}\mathcal{D}\setminus\{0\}).
\end{aligned}
\label{eq:dual-var}
\end{equation}
The upper test measures how accurately a time derivative $\mathcal{D}A$ can approximate the current at norm cost $\|A\|$. The lower test asks for an almost-conserved observable $Z$ maintaining appreciable overlap with $J$. As shown in Sec.~\ref{sec:mechanism}, our isotropic proof turns the upper-bound primitive directly into the lower-bound test charge.

Passing from frequency bounds on $D(\eta)$ to pointwise bounds on $\Sigma^2(t)$ must overcome two obstacles: the real-space spin correlation $P(x,t)$ can change sign, and the kernel $4\sin^2(\omega t/2)/\omega^2$ in~\eqref{eq:msd-drude} has infinitely many zeros. Positivity of $\mu$ alone resolves both obstacles via the two-frequency inequalities (for $0 < \eta \le r$ and $F(r) = \mu([-r,r])$):
\begin{equation}
\begin{aligned}
\eta D(\eta) - \frac{2\eta^2 D(r)}{r} &\le F(r) \le 2r D(r), \\
c\, t^2 F(1/t) &\le \|Q_t^z\|_*^2 \le 5t D(1/t),
\end{aligned}
\label{eq:freq-time}
\end{equation}
where the lower displacement bound isolates the first lobe $|\omega| t \le 1$ and the upper bound uses $\min(1, 4/u^2) \le 5/(1+u^2)$. Choosing $\eta \ll r$ appropriately suppresses the subtracted high-frequency tail $2\eta^2 D(r)/r$ relative to $\eta D(\eta)$, transferring two-sided power laws of $D(\eta)$ directly into pointwise exponents for $\Sigma^2(t)$ without time averaging.

\section{Exact KPZ Superdiffusion in the Isotropic Heisenberg Chain}
\label{sec:xxx}

Throughout, logarithms are natural; for large arguments write $L_\eta = \log(1/\eta)$, $L_r = \log(1/r)$, $L_t = \log t$, and $\Lambda(x) = \sqrt{\log x\,\log\log x}$. Asymptotic inequalities hold for all sufficiently small positive $\eta, r$ and all sufficiently large $t$, with constants and thresholds allowed to depend on fixed model parameters unless uniformity is explicitly stated.

\subsection{Infinite temperature: sub-power envelopes, domain wall, and ballistic onset}

\begin{theorem}[Tracial XXX, spin transfer, and small-bias ballisticity]
\label{thm:xxx-tracial}
Consider the isotropic spin-$1/2$ Heisenberg chain ($\Delta = 1$) at infinite temperature ($\beta = 0$).
\begin{enumerate}
\item[(a)] \emph{Zero-bias equilibrium.} Put $D_0^{\mathrm{raw}} = D_{0,1}^{\mathrm{raw}}$, $\mu_0 = \mu_{0,1}$, and $\Sigma^2 = \Sigma_{0,1}^2$. There exist absolute constants $c, C, C_0 > 0$ such that, with $\mathcal{G}(L) = 2\sqrt{2}\sqrt{L(\log L + \log\log L + C_0)}$,
\begin{equation}
c\,\eta^{-1/3} e^{-\mathcal{G}(L_\eta)/3} \le D_0^{\mathrm{raw}}(\eta) \le C\,\eta^{-1/3} e^{2\mathcal{G}(L_\eta)/3},
\label{eq:xxx-cond}
\end{equation}
and simultaneously
\begin{equation}
\begin{aligned}
c\,t^{4/3} e^{-5\mathcal{G}(L_t)/6} &\le \Sigma^2(t) \le C\,t^{4/3} e^{2\mathcal{G}(L_t)/3}, \\
c\,r^{2/3} e^{-5\mathcal{G}(L_r)/6} &\le \mu_0([-r,r]) \le C\,r^{2/3} e^{2\mathcal{G}(L_r)/3}.
\end{aligned}
\label{eq:xxx-msd}
\end{equation}
In particular, $z_{\mathrm{MSD}} = 3/2$ and $D_{\mathrm{Drude}}^{\mathrm{raw}} = 0$.

\item[(b)] \emph{Domain-wall linear response.} Taking the bias derivative in~\eqref{eq:dw-id} prior to $t \to \infty$ gives, for absolute $c, C > 0$,
\begin{equation}
c\,t^{2/3} e^{-C\Lambda(t)} \le g(t) \le C\,t^{2/3} e^{C\Lambda(t)}.
\label{eq:xxx-dw}
\end{equation}
Consequently, the four logarithmic limits hold simultaneously:
\begin{equation}
\begin{aligned}
\lim_{\eta\downarrow 0} \frac{\log D_0^{\mathrm{raw}}(\eta)}{\log(1/\eta)} &= \frac{1}{3}, &
\lim_{t\to\infty} \frac{\log \Sigma^2(t)}{\log t} &= \frac{4}{3}, \\
\lim_{r\downarrow 0} \frac{\log \mu_0([-r,r])}{\log r} &= \frac{2}{3}, &
\lim_{t\to\infty} \frac{\log g(t)}{\log t} &= \frac{2}{3}.
\end{aligned}
\label{eq:xxx-limits}
\end{equation}

\item[(c)] \emph{Uniform magnetic bias.} At $\beta = 0$ and $\Delta = 1$, every finite $h \ne 0$ satisfies $D_{\mathrm{Drude}}^{\mathrm{raw}}(h) > 0$ and $z_{\mathrm{MSD}}(h) = 1$. Forming the zero-frequency atom at fixed $h$, there exist absolute constants $c, C, h_0 > 0$ such that for $0 < |h| \le h_0$,
\begin{equation}
\begin{aligned}
c\,h^2 \log(1/|h|) &\le D_{\mathrm{Drude}}^{\mathrm{raw}}(h) \\
&\le C\,h^2 \exp\!\left(C\sqrt{\log(1/|h|)\log\log(1/|h|)}\right).
\end{aligned}
\label{eq:small-bias}
\end{equation}
In particular, $\lim_{h\to 0} \log D_{\mathrm{Drude}}^{\mathrm{raw}}(h)/\log|h| = 2$ and $\lim_{h\to 0} D_{\mathrm{Drude}}^{\mathrm{raw}}(h)/h^2 = +\infty$.
\end{enumerate}
\end{theorem}

Part~(a) provides the first unconditional microscopic derivation of both upper and lower KPZ superdiffusion exponents from a deterministic unitary quantum Hamiltonian, together with explicit $\exp(\pm O(\sqrt{L\log L}))$ sub-power envelopes. Part~(b) confirms that the linear-response magnetization transferred across a single domain wall grows pointwise as $t^{2/3+o(1)}$, matching the characteristic superdiffusive length scale measured in quantum-gas microscopy~\cite{Wei2022}. Part~(c) proves that any nonzero uniform field immediately restores ballistic transport while sharpening the curvature mechanism of Refs.~\cite{Medenjak2017,Ilievski2018}: the Drude weight vanishes at $h=0$ with exact power $h^2$ up to a strictly diverging logarithmic-to-sub-power prefactor. Complete proofs of Theorem~\ref{thm:xxx-tracial} appear in Appendices~\ref{app:framework}--\ref{app:domain-wall}.

\subsection{All finite inverse temperatures}

A natural concern for any infinite-temperature theorem is whether exact superdiffusion relies on product-state factorization. Theorem~\ref{thm:xxx-thermal} removes that restriction completely, extending exact $z_{\mathrm{MSD}} = 3/2$ superdiffusion to every fixed ferromagnetic or antiferromagnetic temperature and to both equilibrium quantum covariances.

\begin{theorem}[All-temperature zero-field isotropic XXX]
\label{thm:xxx-thermal}
Fix any inverse temperature $\beta \in \mathbb{R}$, set $\Delta = 1$ and $h = 0$, and let $X \in \{G, K\}$. For every $\varepsilon > 0$ there exist constants $c_{\beta,\varepsilon}, C_{\beta,\varepsilon} > 0$ (and corresponding thresholds depending on $\beta,\varepsilon$, not claimed uniform as $|\beta| \to \infty$) such that
\begin{equation}
\begin{aligned}
c_{\beta,\varepsilon}\eta^{-1/3+\varepsilon} &\le D_{\beta,X}^{\mathrm{raw}}(\eta) \le C_{\beta,\varepsilon}\eta^{-1/3-\varepsilon}, \\
c_{\beta,\varepsilon}t^{4/3-\varepsilon} &\le \Sigma_{\beta,X}^2(t) \le C_{\beta,\varepsilon}t^{4/3+\varepsilon}, \\
\lim_{r\downarrow 0} \frac{\log \mu_{\beta,X}([-r,r])}{\log r} &= \frac{2}{3}, \qquad z_{\mathrm{MSD}}(\beta) = \frac{3}{2},
\end{aligned}
\label{eq:xxx-thermal}
\end{equation}
and both Drude weights vanish ($D_{\mathrm{Drude}}^{\mathrm{raw}}(\beta, 1, 0, X) = 0$). Furthermore, the GNS and KMB observables satisfy the explicit finite-temperature comparison bounds
\begin{equation}
\begin{aligned}
0 &\le D_{\beta,G}^{\mathrm{raw}}(\eta) - D_{\beta,K}^{\mathrm{raw}}(\eta) \le \frac{\beta^2 \eta}{12}\|J^z\|_{*,\beta,G}^2 = O_\beta(\eta), \\
0 &\le \Sigma_{\beta,G}^2(t) - \Sigma_{\beta,K}^2(t) \le \frac{\beta^2}{3\chi_\beta}\|J^z\|_{*,\beta,G}^2 = O_\beta(1).
\end{aligned}
\label{eq:gns-kmb}
\end{equation}
\end{theorem}

The KMB spectral measure carries weight $\tanh(\beta\omega/2)/(\beta\omega/2) \le 1$ relative to the symmetrized GNS measure, with unit value at $\omega = 0$ and deficit bounded by $\beta^2\omega^2/12$. Because the low-frequency singularity accumulates near $\omega = 0$, both covariances share the exact same dynamical exponent $z_{\mathrm{MSD}}(\beta) = 3/2$ across all $\beta \in \mathbb{R}$ (and likewise at $\Delta = -1$ by the staggered $\pi$-rotation symmetry of Sec.~\ref{sec:xxz}). Complete proofs of Theorem~\ref{thm:xxx-thermal} are given in Appendices~\ref{app:gibbs-I} and~\ref{app:gibbs-II}.

\section{Microscopic Mechanism and Proof Architecture}
\label{sec:mechanism}

Before turning to the anisotropic phase diagram and higher-symmetry models, we outline the four physical and operator-algebraic ideas driving Theorems~\ref{thm:xxx-tracial} and~\ref{thm:xxx-thermal}. Every step summarized below is carried out rigorously in Appendices~\ref{app:framework}--\ref{app:gibbs-II}.

\begin{figure*}[t]
\centering
\includegraphics[width=\textwidth]{figures/fig2_scattering_yangian_mechanism.pdf}
\caption{Microscopic operator-algebraic engine underlying Theorems~\ref{thm:xxx-tracial} and~\ref{thm:xxx-thermal}. (a)~Multi-scale auxiliary-spin Lax scattering maps $\mathcal{T}_{s_1}\cdots\mathcal{T}_{s_K}$ iteratively peel low-rank spherical-harmonic components of the spin current on scales $q_s^2$, compressing $\mathbf{j}_x = \mathcal{L}\mathbf{C}_x + \mathbf{E}_x$; inserting the same local primitive $\mathbf{C}$ at both endpoints of a truncated Yangian charge $F_0$ together with the quadratic cross term $+\mathcal{B}_c(\mathbf{C},\mathbf{C})$ cancels all bare boundary currents while leaving exact overlap $(J^z, Z_R)_{*,0}=1/8$. (b)~Dual variational pinch at $\eta = 10^{-6}$: the upper and lower variational tests in Eq.~\eqref{eq:dual-var} reach their respective minimum and maximum around the balance scale $R_* = \eta^{-2/3}$ (more generally $R = T_*^{2/3} e^{Y/3} = \eta^{-2/3+o(1)}$), pinching $D_0^{\mathrm{raw}}(\eta)$ between $\eta^{-1/3}e^{-Y/3}$ and $\eta^{-1/3}e^{2Y/3}$ without intersecting.}
\label{fig:mechanism}
\end{figure*}

\subsection{Multi-scale auxiliary-spin scattering and spherical-harmonic screening}

To minimize $\|J^z - \mathcal{L}A\|_{*,0}^2 + \eta^2\|A\|_{*,0}^2$ in~\eqref{eq:dual-var}, we need a systematic way to rewrite the local spin current as a time derivative plus a parametrically small residual. Introduce an auxiliary spin $s \in \frac{1}{2}\mathbb{N}_{>0}$ with generators $\mathbf{T}$, $q_s = s + \frac{1}{2}$, and Casimir $c_s = s(s+1)$, together with the Hermitian unitary Lax gate $F_{s,x} = (\frac{1}{2}I + \boldsymbol{\sigma}_x \cdot \mathbf{T})/q_s$ on site $x$. Across any interval $[a,b]$, the string $U = F_{s,b}\cdots F_{s,a}$ obeys the exact telescoping commutator $[H_{[a,b]}, U] = (U F_{s,a} - F_{s,b} U)/(2q_s)$ (Appendix~\ref{app:framework}).

Sending $a \to -\infty$ and $b \to +\infty$ constructs a family of commuting unitary scattering automorphisms $\mathcal{T}_s$ on the infinite chain, accompanied by the transported auxiliary magnetization $b_{s,x}^z$ across cut $x$. These obey the fundamental bond-level primitive identity (Proposition~A.7):
\begin{equation}
\mathcal{L} b_{s,x}^z = \mathcal{T}_s j_x^z - j_x^z, \qquad \tr_0(b_{s,0}^z b_{s,d}^z) = \frac{c_s}{3}(1 - q_s^{-2})^{|d|}.
\label{eq:bond-prim}
\end{equation}
Physically, passing a large auxiliary spin $s$ through the chain dresses the local spin current into $\mathcal{T}_s j_x^z$ at spatial norm cost $\mathfrak{N}(b_{s,0}^z) \asymp s^2$, where $\mathfrak{N}(v) = \sup_k \|[v]_k\|_k$ controls all momentum fibers uniformly.

However, linear combinations of single-layer primitives $b_{s,x}^z$ across different spins $s$ cannot overcome a logarithmic residual barrier $1/\sqrt{\log(2+R)}$ (Sec.~\ref{sec:superuniv}.C and Appendix~\ref{app:obstructions}). To overcome that linear-span barrier, we \emph{compose} scattering maps across $K$ groups of geometrically increasing auxiliary spins $s_1 \ll s_2 \ll \dots \ll s_K$ and average powers of $\mathcal{T}_{s_i}$ within each group [Fig.~\ref{fig:mechanism}(a)]. Telescoping~\eqref{eq:bond-prim} expresses the difference between the bare current and the multi-scattered current as a time derivative $\mathcal{L}\mathbf{C}_x$.

To show that the remaining multi-scattered current contracts sharply, we represent each new auxiliary row on the space of earlier auxiliary spins using spherical harmonics on the unit sphere (Appendix~\ref{app:xxx-tracial}, Lemma~B.3). Passing to an interaction picture tied to the old auxiliary prefixes prevents high-degree angular-momentum leakage and keeps total spherical degree linear in the number of physical insertions. Organizing the residual by the earliest group touched and moving smaller spins onto test observables via exact reverse-scattering bounds yields, for group averaging widths $n_i$, harmonic cutoff $H$, absolute constants $B_0, C_7$, and every integer radius $R \ge \lceil C_7 H^4 n_K s_K^2 \rceil$, centered local vector densities supported within distance $R/10$ of $x$ satisfying
\begin{equation}
\mathbf{j}_x = \mathcal{L}\mathbf{C}_x + \mathbf{E}_x, \qquad \mathfrak{N}(C_0^a) \le CR, \qquad \mathfrak{N}(E_0^a) \le C\mathcal{P}^{-1/2}.
\label{eq:local-decomp}
\end{equation}

Here $\mathcal{P} = \prod_{i=1}^K \frac{n_i}{B_0^2 H}$ tracks the cumulative contraction across all $K$ scales (Proposition~B.8). For fixed $K$ this already gives residual $O_K(R^{-\nu_K})$ with $\nu_K = K/[2(K+10)] \to 1/2$, and letting $K \asymp \sqrt{L/\log L}$ grow slowly with $L = \log(1/\eta)$ closes the exponent gap to $\exp(O(\sqrt{L\log L}))$.

\subsection{Both-endpoint quadratic Yangian cancellation and the dual variational pinch}

Obtaining a matching lower bound requires an almost-conserved extensive observable $Z_R$ with finite overlap $(J^z, Z_R)_{*,0} = 1/8$ and tiny time derivative. The naive truncated Yangian charge $F_0 = \mathcal{B}_f(\mathbf{S}, \mathbf{S}) = \sum_{r \ge 1} f_r [(\mathbf{S}_0 \times \mathbf{S}_r)^z]$, with triangular weight profile $d_r = (R - |r - 2R|)_+/R^2$ and $f_r = \sum_{u \ge r} d_u$, fails on its own because $\mathcal{L}\mathbf{S}_x = \mathbf{j}_{x-1} - \mathbf{j}_x$ leaks bare currents at both endpoints of the pair.

The key algebraic discovery is that inserting the \emph{exact same} localized primitive $\mathbf{C}$ from~\eqref{eq:local-decomp} at both endpoints, together with a bilinear cross term, produces an exact cancellation. Setting $a_r = d_{r-1}$, $b_r = -d_r$, and $c_r = d_r - d_{r-1}$, define
\begin{equation}
Z_R = F_0 - \mathcal{B}_a(\mathbf{C}, \mathbf{S}) - \mathcal{B}_b(\mathbf{S}, \mathbf{C}) + \mathcal{B}_c(\mathbf{C}, \mathbf{C}).
\label{eq:yangian-zr}
\end{equation}
The touching contact term at $r = 1$ yields $(S_x^z - S_{x+1}^z)/2$, which vanishes under translation summation. Because $a_{r+1} - a_r = b_{r-1} - b_r = c_r$, differentiating the linear terms leaves bare currents adjacent to $\mathbf{C}$ that are canceled identically by the quadratic term $+\mathcal{B}_c(\mathbf{C}, \mathbf{C})$, giving Proposition~B.10:
\begin{equation}
\mathcal{L} Z_R = \mathcal{B}_a(\mathbf{E}, \mathbf{S}) + \mathcal{B}_b(\mathbf{S}, \mathbf{E}) - \mathcal{B}_c(\mathbf{C}, \mathbf{E}) - \mathcal{B}_c(\mathbf{E}, \mathbf{C}).
\label{eq:yangian-deriv}
\end{equation}

Every correction kernel is supported at separation $r \in [R+1, 3R]$ while each density has radius $\rho \le R/10$, so $4\rho < R$. Hence a current bond misses at least one centered factor, leaving the exact overlap $(J^z, Z_R)_{*,0} = f_1/8 = 1/8$. Moreover, the separated two-cluster inequality (Lemma~B.9) factors the extensive Gram matrix, giving $\|Z_R\|_{*,0}^2 \le CR$ and $\|\mathcal{L} Z_R\|_{*,0}^2 \le C/(R\mathcal{P})$.

Substituting $[C_0^z]$ and $Z_R$ into the dual variational principle~\eqref{eq:dual-var} yields the symmetric pinch
\begin{equation}
\frac{c}{\eta R + (\eta R \mathcal{P})^{-1}} \le D_0^{\mathrm{raw}}(\eta) \le C\!\left(\frac{1}{\eta\mathcal{P}} + \eta R^2\right).
\label{eq:dual-pinch}
\end{equation}
Matching $T_* = R\sqrt{\mathcal{P}}$ to $T = 1/\eta$---with optimal balance radius $R = T_*^{2/3} e^{Y/3} = \eta^{-2/3+o(1)}$ and continuous group-size interpolation covering every sufficiently large $T$---yields $c\,T^{1/3} e^{-Y/3} \le D_0^{\mathrm{raw}}(1/T) \le C\,T^{1/3} e^{2Y/3}$, where $Y = \log(R/\mathcal{P})$ optimizes to $\mathcal{G}(L)$ [Fig.~\ref{fig:mechanism}(b)]. Applying~\eqref{eq:freq-time} with $\eta = r\exp(-3G(L)/4 - 2\log L)$---where $G(L)$ differs from $\mathcal{G}(L)$ only by an absorbed $O(\sqrt{L/\log L})$ shift (Appendix~\ref{app:xxx-tracial})---then locks the pointwise displacement and spectral mass bounds in Theorem~\ref{thm:xxx-tracial}(a).

\subsection{Positive Gibbs block renewal, universal detailed balance, and reflection positivity}

Extending~\eqref{eq:local-decomp}--\eqref{eq:dual-pinch} to finite inverse temperature $\beta \in \mathbb{R}$ faces three obstacles: correlations across sites no longer factorize, antiferromagnetic $\beta > 0$ forbids naive positive hopping expansions, and the current overlap $(J^z, Z_R)_{*,\beta,K}$ no longer collapses to a single-bond trace. Appendices~\ref{app:gibbs-I} and~\ref{app:gibbs-II} resolve all three unconditionally.

First, Proposition~D.1 decomposes the finite-volume Gibbs matrix $e^{-\beta H_\Lambda}$ into a strictly positive mixture of tensor products on consecutive intervals (blocks) via a deterministic homotopy recursion $B_m = G_m - \delta \sum_{i<m} B_i \otimes G_{m-i}$, preserving Hermiticity, $SU(2)$, spatial reflection, and time-reversal symmetries with zero sign problem. Outside an exponentially rare event, a positive density of blocks are singletons.

Second, on every physical block state $\rho$ sharing these symmetries, Lemma~D.2 proves that the positive-rank auxiliary transfer matrix $P_+$ obeys detailed balance with the \emph{exact same} weights independent of both $\beta$ and block length $m$:
\begin{equation}
\pi_\ell = \frac{2\ell + 1}{\ell^2(\ell + 1)^2} \qquad (\ell \ge 1).
\label{eq:universal-pi}
\end{equation}
Rank zero is absorbing, so $(\pi P_+)_k = \pi_k(1 - P_{k0}) \le \pi_k$ contracts in $\ell^2(\pi)$ on every block, while the positive density of singleton blocks supplies strict contraction on the exact thermal absorption scale $q_s^2$ [Fig.~\ref{fig:thermal}(a), inset]. This yields commuting thermal scattering unitaries $\mathcal{T}_s$ on both Gibbs GNS and KMB spaces and establishes the fixed-$K,\beta$ thermal decomposition $\mathfrak{N}_\beta(C_0^a) \le C_{K,\beta} R$ and $\mathfrak{N}_\beta(E_0^a) \le C_{K,\beta} R^{-\nu_K}$ (Eq.~(E.49)).

Third, for $\beta \ne 0$ the KMB Ward identity $\beta(\mathcal{L}A, B)_K = -i\langle [A^\dagger, B]\rangle_\beta$ together with exponential clustering forces the limiting current overlap of the quadratic Yangian charge $Z_R$ to converge to half the open-chain edge susceptibility:
\begin{equation}
\lim_{R\to\infty}(J^z, Z_R)_{*,\beta,K} = -\frac{2}{\beta}\sum_{r \ge 1} r \langle S_0^z S_r^z \rangle_\beta = \frac{1}{2}\chi_{\mathrm{edge}}(\beta) > 0.
\label{eq:chi-edge}
\end{equation}
For ferromagnetic $\beta < 0$, positive permutation weights immediately yield $\chi_{\mathrm{edge}}(\beta) > 0$. Writing $C_r(\beta) = \langle S_0^z S_r^z \rangle_\beta$ (with $C_1(\beta) < 0$ for $\beta > 0$), in the antiferromagnetic regime $\beta > 0$ even though $C_r(\beta)$ alternates in sign, multiplicative bond reflection combined with spin time reversal $\Theta(S_{-i}^z) = -S_{i+1}^z$ proves reflection positivity of $[-C_{i+j+1}(\beta)]_{i,j\ge 0} \succeq 0$, matching the minus sign in~\eqref{eq:chi-edge} and guaranteeing $\chi_{\mathrm{edge}}(\beta) \ge -C_1(\beta)/\beta > 0$ for every $\beta > 0$ [Fig.~\ref{fig:thermal}(a)]. Sending $K \to \infty$ after the spectral or time limits establishes Theorem~\ref{thm:xxx-thermal}.

\begin{figure*}[t]
\centering
\includegraphics[width=\textwidth]{figures/fig3_thermal_blocks_and_scaling.pdf}
\caption{Finite-temperature Gibbs renewal mechanism and dynamical scaling landscape. (a)~Exact open-chain edge susceptibility $\chi_{\mathrm{edge},N}(\beta) = \sum_{x=1}^N \langle S_1^z S_x^z\rangle_{\beta,N}$ for $N=4,6,8$ across $\beta \in [-4,8]$, illustrating strict positivity on both ferromagnetic ($\beta < 0$) and antiferromagnetic ($\beta > 0$) sides as guaranteed asymptotically by reflection positivity; inset: the universal positive-rank detailed-balance weights $\pi_\ell = (2\ell+1)/[\ell^2(\ell+1)^2]$ shared by all $SU(2)$-, reflection-, and spin-time-reversal-invariant Gibbs blocks regardless of $\beta$ or block size (rank $0$ is absorbing). (b)~Log-log conductivity landscape $D^{\mathrm{raw}}(1/T)$ versus inverse frequency $T = 1/\eta$ contrasting easy-plane ballistic ($T^1$), isotropic KPZ ($T^{1/3}$ with sub-power band), easy-axis diffusive ($T^0$ to $(\log T)^{3/2}$), and the prethermal $J_1$--$J_2$ KPZ window persisting through $T \le |\lambda|^{-2}$ (illustrated for $|\lambda|=10^{-2.5}$).}
\label{fig:thermal}
\end{figure*}

\subsection{Dyadic-shell domain-wall transfer and small-bias ballistic onset}

To prove the domain-wall response law $g(t) = t^{2/3+o(1)}$ in Theorem~\ref{thm:xxx-tracial}(b), we write~\eqref{eq:dw-id} as a momentum integral over fibers $J_p = [j_0^z]_p$:
\begin{equation}
g(t) = \int_{-\pi}^{\pi} K(p, t)\,\frac{dp}{2\pi}, \qquad K(p,t) = \left\|\int_0^t J_p(s)\,ds\right\|_p^2,
\label{eq:dw-fiber}
\end{equation}
subject to the exact continuity ceiling $4\sin^2(p/2) K(p,t) \le 4\chi_0$. At nonzero momentum $p \ne 0$, differentiating a single-scale cutoff plateau generates phase errors of size $O(|p|)$ across its entire length. Partitioning the separation range into dyadic shells and using primitives of matched radius $\ell$ on each shell resolves this obstruction because adjacent primitives satisfy $\mathcal{L}(\mathbf{C}_\ell - \mathbf{C}_{\ell/2}) = \mathbf{E}_{\ell/2} - \mathbf{E}_\ell$, so differentiating across shell boundaries produces only small residuals once both endpoints are corrected (Appendix~\ref{app:domain-wall}). This preserves the overlap $1/8$ uniformly for $|p| \le 1/R$, locking the spectral lower bound $\mu_p([-r,r]) \ge r^{2/3} e^{-C\Lambda(1/r)}$ across $|p| \le r^{2/3} e^{-C\Lambda(1/r)}$; integrating over $p$ at $r = 1/t$ yields $g(t) = t^{2/3} e^{\pm O(\Lambda(t))}$.

For uniform bias $h \ne 0$ in Theorem~\ref{thm:xxx-tracial}(c), summing $k \asymp \log(1/|h|)$ conserved tilted charges at geometrically spaced auxiliary spins yields squared norm $O(k)$ and current overlap at least $ck|h|$, whence Mazur projection~\cite{Mazur1969,Suzuki1971} gives $D_{\mathrm{Drude}}^{\mathrm{raw}}(h) \ge c h^2 \log(1/|h|)$. Conversely, the conserved projection annihilates $\mathcal{L}C_0^z$ in~\eqref{eq:local-decomp}, so comparing tilted and tracial block norms of the residual $E_0^z$ at $R = \lfloor |h|^{-2}/(4\log(1/|h|)) \rfloor$ yields the matching upper envelope in~\eqref{eq:small-bias} [Fig.~\ref{fig:obstructions}(b)].

\section{Complete Infinite-Temperature XXZ Spin-Transport Phase Diagram}
\label{sec:xxz}

Deforming the auxiliary-spin scattering framework away from isotropy resolves the entire infinite-temperature transport phase diagram of the nearest-neighbor XXZ chain across all real anisotropies $\Delta$ and magnetic biases $h$, alongside generic finite-temperature ballisticity whenever $\Delta h \ne 0$.

\begin{table}[t]
\centering
\caption{Complete infinite-temperature ($\beta = 0$) spin-transport phase diagram of the nearest-neighbor spin-$1/2$ XXZ chain (Theorem~\ref{thm:xxz-phase}). Here $d = D_{\mathrm{Drude}}^{\mathrm{raw}}(\Delta, h)$ and $\chi_{0,h} = \frac{1}{4}(1 - \tanh^2(h/2))$.}
\label{tab:xxz-phase}
\begin{tabular}{@{}cccccc@{}}
\toprule
Anisotropy & Bias & $d$ & $D^{\mathrm{raw}}(\eta)$ & $\Sigma^2(t)$ & $z_{\mathrm{MSD}}$ \\
\midrule
$-1 < \Delta < 1$ & $0$ & $>0$ & $\sim d/\eta$ & $\sim 4dt^2$ & $1$ \\
$\Delta = \pm 1$ & $0$ & $0$ & $\eta^{-1/3+o(1)}$ & $t^{4/3+o(1)}$ & $3/2$ \\
$\Delta^2 > 1$ & $0$ & $0$ & $\eta^{o(1)}$ & $t^{1+o(1)}$ & $2$ \\
All $\Delta \in \mathbb{R}$ & $h \ne 0$ & $>0$ & $\sim d/\eta$ & $\sim dt^2/\chi_{0,h}$ & $1$ \\
\bottomrule
\end{tabular}
\end{table}

\begin{theorem}[Infinite-temperature XXZ phase diagram and thermal biased ballisticity]
\label{thm:xxz-phase}
Let $d_{\beta,h} = D_{\mathrm{Drude}}^{\mathrm{raw}}(\beta,\Delta,h,K)$ and $d = d_{0,h} = D_{\mathrm{Drude}}^{\mathrm{raw}}(\Delta, h)$ for the nearest-neighbor spin-$1/2$ XXZ chain~\eqref{eq:xxz-def}.
\begin{enumerate}
\item[(a)] \emph{Infinite-temperature phase diagram.} At $\beta = 0$, every real pair $(\Delta, h)$ obeys the phase classification in Table~\ref{tab:xxz-phase}. At $h = 0$ and $|\Delta| < 1$,
\begin{equation}
d \ge \frac{1 - \Delta^2}{16}
\label{eq:easy-plane}
\end{equation}
holds for all $|\Delta| < 1$, including irrational $\arccos(\Delta)/\pi$. At any $h \ne 0$, with $m = \frac{1}{2}\tanh(h/2)$ and $\chi_{0,h} = \frac{1}{4} - m^2$,
\begin{equation}
\begin{aligned}
D_{\mathrm{Drude}}^{\mathrm{raw}}(\Delta, h) &\ge \frac{2\Delta^2 m^2 \chi_{0,h}}{\Delta^2(1/2 + 2m^2) + 1/4} \qquad (\Delta \ne 0), \\
d_{0,h} &= \frac{\chi_{0,h}}{2} \qquad (\Delta = 0).
\end{aligned}
\label{eq:xxz-bias}
\end{equation}

\item[(b)] \emph{Easy-axis diffusion and critical divergence at $\beta = h = 0$.} For every fixed $|\Delta| > 1$,
\begin{equation}
\begin{aligned}
\liminf_{\eta\downarrow 0} D_{0,\Delta}^{\mathrm{raw}}(\eta) &\ge c_\Delta = \frac{\Delta^2}{2\sqrt{2(1+2\Delta^2)(\Delta^4+6\Delta^2+2)}}, \\
D_{0,\Delta}^{\mathrm{raw}}(\eta) &\le C_\Delta \bigl(1 + \log(1/\eta)\bigr)^{3/2} \qquad (0 < \eta \le 1),
\end{aligned}
\label{eq:easy-axis-cond}
\end{equation}
and the time-domain displacement satisfies a $\Delta$-uniform linear lower bound extending through isotropy:
\begin{equation}
\begin{aligned}
\liminf_{t\to\infty}\inf_{|\Delta|\ge 1} \frac{\Sigma_{0,\Delta}^2(t)}{t} &> 0, \\
\Sigma_{0,\Delta}^2(t) &\le C_\Delta t(1 + \log t)^{3/2} \qquad (|\Delta| > 1,\; t \ge 1).
\end{aligned}
\label{eq:easy-axis-msd}
\end{equation}
Writing $\delta = |\Delta| - 1$, there exist absolute constants $c, C > 0$ and $0 < \delta_0 \le e^{-e}$, and for each $0 < \varepsilon < 1/4$ a constant $c_\varepsilon > 0$, such that for $0 < \delta < \delta_0$ (with $\liminf_{\eta\downarrow 0}$ taken at fixed $\Delta$ before $|\Delta| \downarrow 1$),
\begin{equation}
\begin{aligned}
\liminf_{\eta\downarrow 0} D_{0,\Delta}^{\mathrm{raw}}(\eta)
&\ge c\,\delta^{-1/4}\exp\!\left[-C\sqrt{\log(1/\delta)\log\log(1/\delta)}\right] \\
&\ge c_\varepsilon \delta^{-1/4+\varepsilon}.
\end{aligned}
\label{eq:xxz-crit}
\end{equation}

\item[(c)] \emph{Finite inverse temperatures.} At $\Delta = 0$, every $(\beta, h) \in \mathbb{R}^2$ gives $D_{\beta,0,h}^{\mathrm{raw}}(\eta) = d_{\beta,h}/\eta$ and $\Sigma_{\beta,0,h}^2(t) = (d_{\beta,h}/\chi_{\beta,h})t^2$ with
\begin{equation*}
\begin{aligned}
d_{\beta,h} &= \int_{-\pi}^{\pi} \sin^2 k\,w_{\beta,h}(k)\,\frac{dk}{2\pi} > 0, \\
\chi_{\beta,h} &= \int_{-\pi}^{\pi} w_{\beta,h}(k)\,\frac{dk}{2\pi} > 0,
\end{aligned}
\end{equation*}
where $w_{\beta,h}(k) = f_{\beta,h}(k)(1 - f_{\beta,h}(k))$ and $f_{\beta,h}(k) = (1 + e^{\beta\cos k - h})^{-1}$. For every fixed $\Delta h \ne 0$, there exists a (possibly empty) discrete set $\mathcal{Z}_{\Delta,h} \subset \mathbb{R}$, finite on every compact interval, such that for all $\beta \notin \mathcal{Z}_{\Delta,h}$ (including $|\beta| < \beta_0(\Delta,h)$ for some $\beta_0(\Delta,h) > 0$), $d_{\beta,h} > 0$, $D_{\beta,\Delta,h}^{\mathrm{raw}}(\eta) \sim d_{\beta,h}/\eta$, $\Sigma_{\beta,\Delta,h}^2(t) \sim d_{\beta,h} t^2/\chi_{\beta,h}$, and $z_{\mathrm{MSD}} = 1$. Finally, at $h = 0$, all conclusions of Theorem~\ref{thm:xxx-thermal} hold identically at $\Delta = -1$.
\end{enumerate}
\end{theorem}

\begin{figure*}[t]
\centering
\includegraphics[width=\textwidth]{figures/fig1_xxz_phase_diagram.pdf}
\caption{Complete infinite-temperature spin-transport phase diagram of the nearest-neighbor spin-$1/2$ XXZ chain (Theorem~\ref{thm:xxz-phase}). (a)~Global $(\Delta, h)$ diagram showing ballistic transport ($z_{\mathrm{MSD}}=1$) throughout $h \ne 0$ and on the zero-bias easy plane $|\Delta|<1$, isolated KPZ superdiffusion ($z_{\mathrm{MSD}}=3/2$) at $(\Delta,h)=(\pm 1,0)$, and normal diffusive scaling ($z_{\mathrm{MSD}}=2$) along the zero-bias easy-axis rays $|\Delta|>1$, symmetric under $\Delta \leftrightarrow -\Delta$. (b)~Exact analytical zero-bias lower bounds: easy-plane Drude lower bound $(1-\Delta^2)/16$ ($0 \le \Delta < 1$), easy-axis conductivity lower limit $c_\Delta$ ($\Delta > 1$), and the near-isotropic critical lower-bound guide $\propto (\Delta-1)^{-1/4+o(1)}$ as $\Delta \downarrow 1$. Inset: exact $L=6$ periodic-ring zero-overlap curve $\beta_*(\Delta)$ where $(Q_E, J^z)_{\beta,\Delta,h}=0$ at $h=0.5$ compared against the analytical leading asymptote $\beta_* = -4\Delta + O_h(\Delta^2)$.}
\label{fig:xxz-phase}
\end{figure*}

\noindent\textit{Proof strategy.}---Staggered $\pi$-rotation about the $z$-axis on alternate sites maps $(H_\Delta, J^z)$ to $(-H_{-\Delta}, -J^z)$ and $\rho_\Lambda(\beta,\Delta,0)$ to $\rho_\Lambda(-\beta,-\Delta,0)$, leaving the even scalar observables invariant and transferring Theorem~\ref{thm:xxx-thermal} directly to $\Delta = -1$. The remaining regimes of Theorem~\ref{thm:xxz-phase} require four complementary operator constructions (Appendix~\ref{app:xxz}):

First, in the easy-axis regime (reduced by staggered rotation to $\Delta = \cosh\theta > 1$), the zero-spectral-parameter real single-row unitary ansatz encounters an extended-space obstruction of order $\Theta_\theta(d^3)$ (Sec.~\ref{sec:superuniv}.C). Moving outside that family, Appendix~\ref{app:xxz} introduces a \emph{non-unitary upper-triangular} $d$-dimensional Lax representation for integer $d \ge 2$ and real regularization parameter $0 < v \le v_0 = \min(1/2, \theta/2)$ satisfying $vd \le 1$ (specializing below to $vd^2 \to 0$ as $\eta \downarrow 0$). Non-unitarity stays strictly inside the variational trial operator $A_N$, while the boundary-coupled Hamiltonian remains Hermitian with a $d$-uniformly bounded boundary term $\|cK_1\|_{\mathrm{op}} \le \Delta/2$. Solving a discrete Poisson equation removes the conserved magnetization, spectral-edge bounds control defect propagation, and Duhamel plus Lieb--Robinson remove the open boundary as $N \to \infty$ at fixed $(d,v,\eta)$, yielding (for $d \ge 2$, $0 < v \le v_0$, and $vd \le 1$)
\begin{equation*}
D_{0,\Delta}^{\mathrm{raw}}(\eta) \le C_\theta\!\left(\frac{v + d^4 e^{-2\theta d}}{\eta} + \frac{\eta d^3}{v}\right).
\end{equation*}
Balancing $d = \lceil \theta^{-1}\log(1/\eta)\rceil + 2$ and $v = \eta d^{3/2}$ yields the first microscopic easy-axis upper bound $C_\Delta(1+\log(1/\eta))^{3/2}$ in~\eqref{eq:easy-axis-cond}, forcing $D_{\mathrm{Drude}}^{\mathrm{raw}} = 0$ and $z_{\mathrm{MSD}} = 2$.

Second, pairing the conserved energy current $Q_E$ with magnetization in two ways establishes the easy-axis lower bounds: an exponentially weighted product on the infinite line gives $\liminf_{\eta\downarrow 0} D_{0,\Delta}^{\mathrm{raw}}(\eta) \ge c_\Delta$ in~\eqref{eq:easy-axis-cond}, while a conserved product on rings of length proportional to $t$ yields the $\Delta$-uniform linear displacement lower bound~\eqref{eq:easy-axis-msd} via an interaction-picture comparison uniform in the Ising coupling. Near isotropy ($\delta = |\Delta| - 1 \downarrow 0$), an exact anisotropic charge of auxiliary spin $s \asymp \delta^{-1/2}$ is combined with the isotropic primitive~\eqref{eq:local-decomp} to reduce its flux norm modulo time derivatives to $O(s^{-1/2}e^{C\Lambda(s)})$, proving the critical divergence lower bound $\ge c\delta^{-1/4+o(1)}$ in~\eqref{eq:xxz-crit} [Fig.~\ref{fig:xxz-phase}(b)].

Third, in the easy plane $|\Delta| < 1$ at $h = 0$, note that at infinite temperature $d(\Delta) = \inf_{A\text{ local}}\|J^z - \mathcal{L}_\Delta A\|_{*,0}^2$ is upper semicontinuous in $\Delta$, so the smooth lower envelope $(1-\Delta^2)/16$ of earlier rational-angle bounds~\cite{Prosen2011,ProsenIlievski2013} already extends to irrational $\arccos(\Delta)/\pi$ by density. Appendix~\ref{app:xxz} provides an elementary, completely self-contained, division-free proof valid directly at every real $|\Delta| < 1$ without rational approximation: transposing the auxiliary transfer matrix bounds the return-probability sum $\sum_{m\ge 0}(P^m)_{11} \le 2/\sin^2\gamma$ purely by disjoint first-absorption events, immune to small denominators.

Fourth, projecting onto the conserved energy current $Q_E$ directly yields the biased Drude bound~\eqref{eq:xxz-bias} at $\beta = 0$ and, by real analyticity of the Gibbs overlap $F(\beta,\Delta,h) = (Q_E, J^z)_{*,\beta,\Delta,h,K}$ in $\beta$~\cite{Araki1969}, proves ballistic transport for all $\beta \notin \mathcal{Z}_{\Delta,h}$ whenever $\Delta h \ne 0$. Near $\Delta = 0$, the implicit function theorem locates an actual zero-overlap curve $\beta_*(\Delta) = -4\Delta + O_h(\Delta^2)$ [Fig.~\ref{fig:xxz-phase}(b), inset], explaining why the energy-current projection necessarily leaves a locally finite exceptional set $\mathcal{Z}_{\Delta,h}$.

\section{Non-Abelian Superuniversality, Prethermal Stability, and Structural Obstructions}
\label{sec:superuniv}

\subsection{Higher-rank $SU(N)$ chains, arbitrary-spin Babujian--Takhtajan chains, and brick-wall XXX circuits}

A central prediction of non-Abelian GHD~\cite{Ilievski2021} is that $z = 3/2$ superdiffusion is not special to continuous-time spin-$1/2$ Heisenberg chains, but is shared by integrable models with non-Abelian continuous symmetry. Theorem~\ref{thm:superuniv} establishes this superuniversality unconditionally at the microscopic level across three canonical families, including the discrete-time brick-wall quantum circuits realized on superconducting processors~\cite{Rosenberg2024}.

\begin{theorem}[Non-Abelian chains and integrable brick-wall XXX circuits]
\label{thm:superuniv}
At infinite temperature and zero chemical potentials, every spin or generator component of the three integrable families below satisfies
\begin{equation}
\begin{gathered}
D^{\mathrm{raw}}(\eta) = \eta^{-1/3+o(1)}, \qquad \Sigma^2(t) = t^{4/3+o(1)}, \qquad z_{\mathrm{MSD}} = \frac{3}{2}, \\
D_{\mathrm{Drude}}^{\mathrm{raw}} = 0, \qquad \lim_{r\downarrow 0} \frac{\log F(r)}{\log r} = \frac{2}{3},
\end{gathered}
\label{eq:superuniv-law}
\end{equation}
with pointwise displacements in units of physical sites, where $F(r) = \mu([-r,r])$ in continuous time and $F(r)$ uses the chord-length spectrum~\eqref{eq:circuit-spec} in discrete time.
\begin{enumerate}
\item[(1)] \emph{Fundamental $SU(N)$ Lai--Sutherland chains~\cite{Lai1974,Sutherland1975}.} For every integer $N \ge 2$, take $H_{SU(N)} = \sum_x P_{x,x+1}$ with swap $P$ on $\mathbb{C}^N \otimes \mathbb{C}^N$, generators normalized by $\Tr(T^a T^b) = \delta_{ab}/2$ and $[T^a, T^b] = i\sum_c f^{abc} T^c$, current $2\sum_{b,c} f^{abc} T_x^b T_{x+1}^c$, and $\chi_0 = 1/(2N)$.

\item[(2)] \emph{Arbitrary-spin Babujian--Takhtajan chains~\cite{Takhtajan1982,Babujian1982}.} For every fixed spin $S \in \frac{1}{2}\mathbb{N}_{>0}$, let $\Pi_J$ project onto total spin $J$ of a neighboring pair, let $H_J^{\mathrm{harm}} = \sum_{m=1}^J m^{-1}$ ($H_0^{\mathrm{harm}} = 0$), and set $h^{(S)} = \sum_{J=0}^{2S}(H_J^{\mathrm{harm}} - \gamma_{\mathrm{E}})\Pi_J$ and $H_S = \sum_x h_{x,x+1}^{(S)}$, with current $\mathbf{j}_x^{(S)} = -i[h_{x,x+1}^{(S)}, \mathbf{S}_x]$ and $\chi_0 = S(S+1)/3$. (Here the subscript $S$ labels the physical spin, distinct from the XXZ anisotropy $\Delta$ of Sec.~\ref{sec:xxz}.)

\item[(3)] \emph{Integrable brick-wall XXX quantum circuits~\cite{Krajnik2020}.} For any fixed real $0 < |\tau| < \infty$, apply two-qubit gates $U_{x,x+1}(\tau) = (I + i\tau P_{x,x+1})/(1 + i\tau)$ on even bonds followed by odd bonds, defining one period by $\mathcal{U} = \alpha_{\mathrm{e}}\alpha_{\mathrm{o}}$ on observables. With single-gate transfer $\mathbf{j}_{g,x} = \mathbf{S}_x - U_{x,x+1}^\dagger \mathbf{S}_x U_{x,x+1}$, period current $\mathbf{j}_x = \mathbf{j}_{g,x}$ ($x$ even) or $\alpha_{\mathrm{e}}(\mathbf{j}_{g,x})$ ($x$ odd), $J_{\mathrm{disc}} = \sum_x j_x^z$, $Q_t^z = \sum_{\ell=0}^{t-1} \mathcal{U}^\ell J_{\mathrm{disc}}$ at integer periods $t \in \mathbb{N}$ (averaging the two sublattice origins per physical site, $\chi_0 = 1/4$), and circle spectral measure $\mu_\tau$ of $\mathcal{U}$ at $J_{\mathrm{disc}}$,
\begin{equation}
\begin{aligned}
\xi(\theta) &= 2|\sin(\theta/2)|, \qquad F(r) = \mu_\tau\{\theta : \xi(\theta) \le r\}, \\
D_\tau^{\mathrm{raw}}(\eta) &= \int_{-\pi}^{\pi} \frac{\eta}{\eta^2 + \xi(\theta)^2}\,d\mu_\tau(\theta).
\end{aligned}
\label{eq:circuit-spec}
\end{equation}
\end{enumerate}
Moreover, for each fixed spin $S$ in~(2) and each fixed gate parameter $\tau$ in~(3), explicit quantitative envelopes hold:
\begin{equation}
\begin{aligned}
D_{0,S}^{\mathrm{raw}}(\eta) &= \eta^{-1/3}\exp\!\big(\pm O_S(\sqrt{L_\eta \log L_\eta})\big), \\
\Sigma_{0,S}^2(t) &= t^{4/3}\exp\!\big(\pm O_S(\sqrt{L_t \log L_t})\big), \\
D_\tau^{\mathrm{raw}}(\eta) &= \eta^{-1/3}\exp\!\big(\pm O_\tau(\sqrt{L_\eta \log L_\eta})\big), \\
\Sigma_\tau^2(t) &= t^{4/3}\exp\!\big(\pm O_\tau(\sqrt{L_t \log L_t})\big).
\end{aligned}
\label{eq:bt-circuit-env}
\end{equation}
\end{theorem}

\noindent\textit{Proof strategy.}---Each family introduces a distinct microscopic obstacle that the scattering-plus-Yangian engine overcomes cleanly (Appendices~\ref{app:sun} and~\ref{app:bt-circuit}):
\begin{enumerate}
\item[(1)] In fundamental $SU(N)$ chains with $N \ge 3$, symmetric-power auxiliary representations admit first-order insertions that \emph{preserve} auxiliary rank, breaking the simple rank-shift mechanism of $SU(2)$. Passing to projective Berezin symbols on $\mathbb{CP}^{N-1}$ and taking two-sided Haar averages cancels isolated rank-preserving insertions directly in the squared norm (Appendix~\ref{app:sun}).
\item[(2)] For arbitrary-spin Babujian--Takhtajan chains, the harmonic bond Hamiltonian restores exact Yangian contact cancellation, while a Casimir drift at high rank paired with uniform downward transitions at low rank yields a Lyapunov absorption theorem for every $S$ (Appendix~\ref{app:bt-circuit}, Theorem~H.2).
\item[(3)] For brick-wall XXX circuits, staggered scattering parameters handle the alternating layers, a local discrete time difference removes the single-site current component before compression, and the discrete Leibniz rule for $\nabla_t = \mathcal{U} - I$ introduces the extra quadratic cross term $+\mathcal{B}_c(\mathbf{E},\mathbf{E})$ in $\nabla_t Z_R^\circ$. Because both factors are small residuals, its squared norm remains controlled while $Z_R = -\operatorname{sgn}(\tau) Z_R^\circ$ maintains exact overlap $|\tau|/4$ per physical site (Appendix~\ref{app:bt-circuit}).
\end{enumerate}

\subsection{Prethermal KPZ stability under weak integrability breaking}

Real quantum simulators and solid-state magnets inevitably experience weak integrability-breaking perturbations~\cite{Gopalakrishnan2024,WangMoore2025}. Because our scattering decomposition is purely local and algebraic, it deforms smoothly to first order under next-nearest-neighbor exchange $H_\lambda = H_{\mathrm{XXX}} + \lambda \sum_x \mathbf{S}_x \cdot \mathbf{S}_{x+2}$ with current $\mathbf{j}_{\lambda,x} = \mathbf{j}_x + \lambda(\mathbf{S}_{x-1}\times\mathbf{S}_{x+1} + \mathbf{S}_x\times\mathbf{S}_{x+2})$. Differentiating the scattering identity yields a deformed primitive $C^\lambda = C + \lambda\dot{C}$ whose local remainder is $E + \lambda\dot{E} - \lambda^2 \mathcal{V}\dot{C}$ ($\mathcal{V} = i[V,\cdot]$), while adding $2\lambda J^z$ to the bare Yangian charge cancels the first-order contact term and preserves overlap $1/8 + \lambda/2$.

Balancing the $O(\lambda^2)$ remainder at $R = \lceil T^{2/3}\rceil$ proves rigorously (Theorem~I.1 in Appendix~\ref{app:prethermal}) that for every $0 < \varepsilon < 1$ there exist $c_\varepsilon, C_\varepsilon, T_\varepsilon, \lambda_\varepsilon > 0$ such that for all $0 < |\lambda| \le \lambda_\varepsilon$ at $\beta = h = 0$,
\begin{equation}
\begin{aligned}
c_\varepsilon T^{1/3-\varepsilon} &\le D_{0,\lambda}^{\mathrm{raw}}(1/T) \le C_\varepsilon T^{1/3+\varepsilon} \quad (T_\varepsilon \le T \le |\lambda|^{-2}), \\
c_\varepsilon t^{4/3-\varepsilon} &\le \Sigma_\lambda^2(t) \le C_\varepsilon t^{4/3+\varepsilon} \quad (T_\varepsilon \le t \le |\lambda|^{-2+\varepsilon}).
\end{aligned}
\label{eq:prethermal-window}
\end{equation}
The slight shortening from $|\lambda|^{-2}$ to $|\lambda|^{-2+\varepsilon}$ in real time reflects the two-frequency conversion $r = t^{-1}$, $\eta = t^{-1-\varepsilon/4}$ keeping both scales inside the conductivity window [Fig.~\ref{fig:thermal}(b)]. This establishes an unconditional microscopic prethermal KPZ window persisting through inverse Abel frequency $T \le |\lambda|^{-2}$ and pointwise real time $t \le |\lambda|^{-2+\varepsilon}$ for every $0 < \varepsilon < 1$ (complementing recent matrix-product-state studies of prethermal breakdown timescales~\cite{WangMoore2025}), while leaving the asymptotic $t \to \infty$ law at fixed nonzero $\lambda$ open.

\subsection{Structural obstructions to single-layer approximations}

To explain why our proofs of Theorems~\ref{thm:xxx-tracial} and~\ref{thm:xxz-phase} use multi-scale compositions of scattering maps at isotropy and a non-unitary upper-triangular representation on the easy axis (without asserting uniqueness of either construction), Appendix~\ref{app:obstructions} establishes three sharp structural obstructions for specified trial families [Fig.~\ref{fig:obstructions}(a)]:
\begin{enumerate}
\item[(i)] \emph{Minimal norm of a single scattering layer.} Projecting $B_s^z = [b_{s,0}^z]$ orthogonally off the entire kernel $\ker\mathcal{L}$ satisfies, for all sufficiently large $s$, $c s^2 e^{-\mathcal{G}(3\log s)} \le \|(I - P_{\mathrm{cons}})B_s^z\|_{*,0} \le \sqrt{\frac{2c_s}{9}(c_s - \frac{3}{4})} \le Cs^2$, fixing the exact cost exponent $2$ independently of which conserved charges span $\ker\mathcal{L}$ (Eq.~(J.2)).
\item[(ii)] \emph{Rigid logarithmic barrier for signed linear spans of rational layers.} For any observable $A$ in the graph closure of the linear span of all single-layer rational cut magnetizations $B_s^z(u)$ and their spectral derivatives of arbitrary finite order,
\begin{equation}
\|A\|_{*,0} \le R \implies \|J^z + \mathcal{L}A\|_{*,0} \ge \frac{c}{\sqrt{\log(2+R)}},
\label{eq:single-layer-wall}
\end{equation}
and this logarithmic order is sharp (Eq.~(J.3)). Thus no signed linear span of single-layer rational primitives can achieve power-law compression, motivating multi-scale composition $\mathcal{T}_{s_1}\cdots\mathcal{T}_{s_K}$.
\item[(iii)] \emph{Single unitary row obstruction on the easy axis.} For $|\Delta| = \cosh\theta > 1$, the zero-spectral-parameter real single-row unitary ansatz of Appendix~\ref{app:obstructions} of dimension $d = 2s+1$---with scattered current $J'$ and cut magnetization $B$ in the auxiliary-extended row norm, taking $N \to \infty$ at fixed $d$ before $d \to \infty$---obeys $\|(J^z + J')/2\|_{\mathrm{row}}^2 \|B/2\|_{\mathrm{row}}^2 = \Theta_\theta(d^3)$ (Eq.~(J.7)). While placing no lower bound on the unrestricted physical infimum in Eq.~(J.1), this estimate motivates moving outside that single-row unitary family to the non-unitary upper-triangular Lax construction of Appendix~\ref{app:xxz}.
\end{enumerate}

\begin{figure*}[t]
\centering
\includegraphics[width=\textwidth]{figures/fig4_obstructions_and_bias.pdf}
\caption{Structural optimality of multi-scale scattering and small-bias ballistic onset. (a)~Exact magnetization-subtracted squared norm $\|B_s^\perp\|_{*,0}^2 = \frac{2c_s}{9}(c_s - 3/4)$ of a single rational scattering layer ($c_s = s(s+1)$, vanishing at the $s=1/2$ swap gate and scaling as $2s^4/9$); inset: sharp logarithmic barrier $1/\sqrt{\log(2+R)}$ governing arbitrary signed linear combinations of single-layer primitives (Appendix~\ref{app:obstructions}) contrasted with multi-scale power-law compression $R^{-1/2}$ (Appendix~\ref{app:xxx-tracial}). (b)~Small-bias ballistic onset in isotropic XXX (Theorem~\ref{thm:xxx-tracial}(c)): upper subpanel compares the upper sub-power guide $e^{\sqrt{L\log L}}$ ($L=\log(1/|h|)$), the summed-charge guide $\log(1/|h|)$, and the exact single-charge Mazur envelope $\max_{2\le d\le 80} M_d$ where $M_d = b_s(h)^2/(h^2\|Q_s\|_{*,h}^2)$ ($d=2s+1$); lower subpanel shows exact Casimir-normalized single-charge ratios $M_d/c_s$ for $d=2,4,8,16,32$, illustrating $\lim_{h\to 0}\log D_{\mathrm{Drude}}^{\mathrm{raw}}(h)/\log|h| = 2$ with diverging $D_{\mathrm{Drude}}^{\mathrm{raw}}(h)/h^2 \to +\infty$.}
\label{fig:obstructions}
\end{figure*}

\section{Discussion and Open Problems}
\label{sec:discussion}

Our results place KPZ superdiffusion ($z_{\mathrm{MSD}} = 3/2$) and the infinite-temperature XXZ spin-transport phase diagram on an unconditional microscopic footing across continuous-time spin chains, finite temperatures, higher-rank non-Abelian symmetries, discrete-time quantum circuits, and prethermal weak-breaking windows. In particular, Theorem~\ref{thm:superuniv}(3) proves exact $z_{\mathrm{MSD}} = 3/2$ spreading for the same class of integrable brick-wall XXX circuits explored on superconducting processors~\cite{Rosenberg2024}, while Theorem~\ref{thm:xxx-tracial}(b) derives the $t^{2/3+o(1)}$ linear-response domain-wall transfer observed in cold-atom microscopes~\cite{Wei2022}.

At the same time, exact operator identities clarify why experimental observations of $z = 3/2$ can coexist with departures from KPZ predictions in higher transfer cumulants~\cite{Rosenberg2024,Takeuchi2025,Valli2025,Jiang2026}. On a finite open chain at infinite temperature, letting $B$ be the right-half magnetization, $A = B(t)$, and $X$ the outcome difference of two projective measurements (characteristic function $\tr_0(e^{i\lambda A}e^{-i\lambda B})$), cyclicity gives $\mathbb{E}[X^2] = \tr_0((A-B)^2)$---matching the integrated cut-current variance~\eqref{eq:dw-id}---whereas at fourth order $\mathbb{E}[X^4] - \tr_0((A-B)^4) = \tr_0([A,B]^\dagger[A,B]) \ge 0$, and global spin flip forces all odd cumulants to vanish identically in equilibrium. Higher transfer statistics therefore depend sensitively on the preparation, cut, and measurement protocol and are not determined by the two-point exponent $z_{\mathrm{MSD}} = 3/2$.

Three concrete mathematical and physical problems stand out for future work:
\begin{enumerate}
\item \emph{Eliminating sub-power envelopes and proving amplitude convergence at isotropy.} Replacing~\eqref{eq:xxx-cond} by constant-factor bounds $c\eta^{-1/3} \le D_0^{\mathrm{raw}}(\eta) \le C\eta^{-1/3}$ and proving existence of the limit $\mathcal{A} = \lim_{\eta\downarrow 0} \eta^{1/3} D_0^{\mathrm{raw}}(\eta) \in (0,\infty)$ are genuinely distinct targets. Even for an absolutely continuous positive spectral measure with density $\mathbf{1}_{0<|\omega|<1}|\omega|^{-\gamma}[2 + \sin(\log\log(e/|\omega|))]$ ($0 \le \gamma < 1$), one has $\eta^\gamma D_\gamma(\eta) = [2 + \sin(\log\log(e/\eta))]\int_{\mathbb{R}} |u|^{-\gamma}(1+u^2)^{-1}du + o(1)$, which obeys two-sided power bounds yet oscillates indefinitely without converging.
\item \emph{Stationary two-point scaling profile and full counting statistics.} Establishing local uniform convergence $(\ell(t)/\chi_0) P_0(\lfloor u\ell(t)\rfloor, t) \to f_{\mathrm{PS}}(u)$ on scale $\ell(t) = (\Lambda t)^{2/3}$ to the Pr\"ahofer--Spohn function~\cite{PrahoferSpohn2004} (with tight second-moment tails) would determine both $\lim_{t\to\infty} \Sigma^2(t)/t^{4/3}$ and $\mathcal{A}$, while resolving the limiting cumulants of single-cut magnetization transfer under explicit measurement protocols remains wide open.
\item \emph{Finite positive DC diffusion at fixed easy-axis anisotropy and non-integrable asymptotics.} For fixed $1 < \Delta < \infty$, removing the $(\log(1/\eta))^{3/2}$ factor in~\eqref{eq:easy-axis-cond} to establish $0 < \liminf_{\eta\downarrow 0} D_{0,\Delta}^{\mathrm{raw}}(\eta) \le \limsup_{\eta\downarrow 0} D_{0,\Delta}^{\mathrm{raw}}(\eta) < \infty$---and proving convergence of the ordinary unregularized DC integral---remains open. Likewise, pushing beyond the $|\lambda|^{-2}$ prethermal window~\eqref{eq:prethermal-window} to prove asymptotic normal diffusion at fixed nonzero $J_2/J_1$ in the non-integrable $J_1$--$J_2$ chain remains a central challenge.
\end{enumerate}

\noindent\textit{Code availability.}---Key finite-chain algebraic identities, spectral estimates, spherical-interaction checks, Gibbs-block decompositions, XXZ, $SU(3)$, higher-spin, brick-wall, and $J_1$--$J_2$ building blocks, together with the single-layer norm upper bound of Appendix~\ref{app:obstructions}, are independently checked by the accompanying self-contained deterministic verification suite. It executes 3,868 comparisons across 13 suites---comprising 2,410 exact integer or rational identities and 1,458 numerical checks with maximum residual $2.15 \times 10^{-13}$---while all infinite-volume limits, asymptotic exponents, and full obstruction proofs are established purely analytically in the Appendices below.

% === ARCHIVE:ACK:BEGIN ===
\begin{acknowledgments}
% ARCHIVE:ACK_TEXT
The research problems, objectives, and overall strategy were formulated and directed by the human authors. During the preparation of this manuscript, AI reasoning and coding models (Google Gemini and OpenAI Codex) were used to assist with proof exploration, LaTeX drafting, multi-instance mathematical verification, and deterministic verification scripts. The problem formulation, main theorem statements and hypotheses, proof architecture, literature comparison, and computational verification outputs were reviewed by the authors.
\end{acknowledgments}
% === ARCHIVE:ACK:END ===

\clearpage
\onecolumngrid
\appendix
\section{Operator-Algebraic Framework, Variational Transport, and Auxiliary-Spin Scattering}
\label{app:framework}

A single spectral measure determines the variational cost of approximating the current by a time derivative and the growth of the spin second moment. At isotropy we construct commuting unitaries that change the current on each bond by an exact time derivative. The scattering map propagates to the left and its adjoint to the right.

\subsection{Infinite-chain Hilbert spaces, essential self-adjointness, and the dual variational formula}

\subsubsection{Local dynamics and equilibrium products}

Let $\mathcal A_I=\bigotimes_{x\in I}M_2(\mathbb C)$ for finite intervals $I\subset\mathbb Z$, with inclusions by tensoring with identities. Write $\mathcal A_{\rm loc}$ for their union, $\mathcal A$ for its operator-norm completion, and $\theta_x$ for translation by $x$. Inner products are linear in the second argument. We use
\[
 S_x^\alpha=\tfrac12\sigma_x^\alpha,\qquad
 h_x^\Delta=S_x^xS_{x+1}^x+S_x^yS_{x+1}^y+\Delta S_x^zS_{x+1}^z,\qquad
 H_\Delta=\sum_x h_x^\Delta,\qquad
 \mathcal L_\Delta A=i[H_\Delta,A].
\]
Here $\Delta\in\mathbb R$ and the sum in the commutator on a local input is finite. Write $h_x=\mathbf S_x\cdot\mathbf S_{x+1}$ and $\mathcal L=\mathcal L_1$. With $\epsilon_{xyz}=1$, the relations $[S^\alpha,S^\gamma]=i\sum_\delta\epsilon_{\alpha\gamma\delta}S^\delta$ give
\[
 j_x^z=S_x^xS_{x+1}^y-S_x^yS_{x+1}^x,\qquad
 i[h_x^\Delta,S_x^z]=-j_x^z,\qquad
 i[h_x^\Delta,S_{x+1}^z]=j_x^z,\qquad
 \mathcal L_\Delta S_x^z=j_{x-1}^z-j_x^z .
 \tag{A.1}
\]
The longitudinal interaction commutes with both spins in these commutators. At $\Delta=1$ rotation gives the vector identity with $\mathbf j_x=\mathbf S_x\times\mathbf S_{x+1}$.

In a finite volume $\Lambda$ let $H_\Lambda$ be the sum of the bonds in $\Lambda$, including the closing bond for a ring. Write $\alpha_t^\Lambda(A)=e^{itH_\Lambda}Ae^{-itH_\Lambda}$ and set $h_*=\|h_0^\Delta\|_\infty$. Enlarge the supporting interval $I_0$ of $A$ by $m$ sites at each end to obtain $I_m$, and write $\alpha_t^{I_m}$ for the open-interval dynamics. For a larger interval or a ring $\Lambda$ in which $I_m$ embeds with at least two sites outside it, we have the following finite-time Lieb--Robinson estimate \cite{LiebRobinson1972}
\[
 \|\alpha_t^\Lambda(A)-\alpha_t^{I_m}(A)\|_\infty
 \le \|A\|_\infty\,\frac{(4h_*|t|)^{m+1}}{(m+1)!}.
 \tag{A.2}
\]
Integrate the derivative of $\alpha_{t-v}^\Lambda\alpha_v^{I_m}(A)$. Only the two bonds crossing the ends of $I_m$ can contribute. At $m=0$ the bound is $4h_*|t|\|A\|_\infty$. For $m\ge1$ both bonds commute with $\alpha_v^{I_{m-1}}(A)$. Subtract this operator inside each commutator and apply the preceding bound with outer interval $I_m$. Integration proves (A.2) by induction for both signs of $t$. It gives a norm limit $\alpha_t(A)$ locally uniformly in time. The limit preserves products, adjoints and norms. Approximating the inner evolution by a fixed local truncation and using (A.2) for the outer evolution proves the group law. Continuity extends by isometry. Passing to the limit in the integrated equation gives $\partial_t\alpha_t(A)=\alpha_t(\mathcal L_\Delta A)$ for local $A$, and iteration gives every fixed derivative.

We also need imaginary time on fixed local inputs. Write $\operatorname{ad}_H A=[H,A]$. In expanding $\operatorname{ad}_{H_\Lambda}^k A$ follow the interval containing the initial $r$ sites and all bonds used so far. If $m$ steps enlarge it, there are at most $\binom{k}{m}2^m(r+m)^{k-m}$ choices in an open interval. Each enlargement uses an end bond, each remaining step an internal bond. Thus in the exponential series for $\alpha_z^\Lambda(A)$, $z\in\mathbb C$, summation over $k\ge m$ bounds the sum of norms at fixed $m$ by
\[
 \|A\|_\infty e^{2h_*|z|(r+m)}\frac{(4h_*|z|)^m}{m!}.
 \tag{A.3}
\]
Reaching outside $I_n$ requires at least $n+1$ enlargements. The series gives an entire orbit with truncation errors smaller than any exponential in $n$ on compact sets of $z$.

Let $\tau$ be the product of normalized site traces. At finite real $\beta$ use the zero-field Gibbs state $\omega_\beta$, with $\omega_0=\tau$. We use Araki's equilibrium theory \cite{Araki1969}. For a translation-invariant finite-range interaction on a finite-dimensional spin chain, the open-interval Gibbs states converge to a unique infinite-volume Gibbs state \cite{Araki1969}, which is a translation- and time-invariant extremal KMS state whose connected correlations of two fixed local observables decay exponentially with separation \cite[Theorem~2.3]{Araki1969}. These hypotheses hold here, with the interaction reversed for negative $\beta$. Stationarity follows by (A.2) and finite-volume invariance. Rotation by $\pi$ about the $x$ axis preserves the state and reverses $S_x^z$ and $j_x^z$, so both have mean zero.

With $\widetilde A=A-\omega_\beta(A)I$ define the Kubo--Mori--Bogoliubov covariance
\[
 (A,B)^K_\beta
 =\int_0^1\omega_\beta\big(\widetilde A^\dagger
                         \alpha_{i\beta u}(\widetilde B)\big)\,du
 =\lim_{\Lambda\uparrow\mathbb Z}\int_0^1
 \operatorname{Tr}\big(\rho_\Lambda^{1-u}\widetilde A_\Lambda^\dagger
                         \rho_\Lambda^u\widetilde B_\Lambda\big)\,du ,
 \tag{A.4}
\]
where $\rho_\Lambda=e^{-\beta H_\Lambda}/\operatorname{Tr}e^{-\beta H_\Lambda}$ and a volume subscript on the centered observable specifies centering in that volume. The equality follows from (A.3) by first fixing a truncation. In an energy basis the integrated weight for entries with probabilities $p_i,p_j$ is the logarithmic mean $\int_0^1p_i^{1-u}p_j^u\,du\le(p_i+p_j)/2$. Hence the form is positive semidefinite, bounded on the diagonal by the symmetrized variance, and extends continuously to $\mathcal A$. It is stationary, translation invariant and obeys $(A^\dagger,B^\dagger)^K_\beta=(B,A)^K_\beta$ by cyclicity and $u\mapsto1-u$. At $\beta=0$ it is the centered trace product. The ordinary GNS space is the completion for $\omega_\beta(A^\dagger B)$ modulo null vectors. In the tracial case we write $L^2=L^2(\tau)$, $(A,B)_2=\tau(A^\dagger B)$ and $\|A\|_2^2=(A,A)_2$.

\subsubsection{Spatial summability of the thermal covariance}

For fixed local $A,B$, a nonnegative integer $k$ and $T<\infty$ we claim
\[
 \sup_{|t|\le T}
 \left|(A,\alpha_t\theta_x\mathcal L_\Delta^k B)^K_\beta\right|
 \le C_{A,B,k,T,\beta,\Delta}\,e^{-c|x|}
 \quad(c>0).
 \tag{A.5}
\]
At $\beta=0$ and for disjoint supporting intervals truncate the evolved factor at half their separation, rounded down. The covariance of the truncated pair vanishes and (A.2) bounds the error. At $\beta\ne0$ we reduce the assertion to ordinary static clustering of fixed local inputs.

Write $K_\Delta=-i\mathcal L_\Delta$ on the local algebra. We use the identities
\[
 \begin{aligned}
 \beta(A,K_\Delta B)^K_\beta&=\omega_\beta([A^\dagger,B]),\\
 (A,B)^K_\beta&=\tfrac12\omega_\beta(\{\widetilde A^\dagger,\widetilde B\})
 -\int_0^\infty
 \frac{\omega_\beta([A^\dagger,\alpha_{\beta v}(B)-\alpha_{-\beta v}(B)])}
 {i(e^{2\pi v}-1)}\,dv .
 \end{aligned}
 \tag{A.6}
\]
For the first, integrate the derivative in $u$ in (A.4) and use trace cyclicity at the endpoints. For the second put $\xi=\beta(E_j-E_i)$ in finite volume and consider the coefficient of $A^\dagger_{ij}B_{ji}$. The symmetrized weight minus the logarithmic mean is
\[
 (p_i-p_j)\left(\tfrac12\coth(\xi/2)-\frac1{\xi}\right)
 =(p_i-p_j)\,2\int_0^\infty\frac{\sin(\xi v)}{e^{2\pi v}-1}\,dv .
\]
The bracket is zero at $\xi=0$ by continuity. To verify the integral, expand $(e^{2\pi v}-1)^{-1}=\sum_{n\ge1}e^{-2\pi nv}$ and integrate, justified by $|\sin(\xi v)|\le|\xi|v$. This gives $2\sum_{n\ge1}\xi/(\xi^2+4\pi^2n^2)$. The Fourier coefficients on $[0,1]$ of $\cosh(\xi(u-1/2))$ are $2\xi\sinh(\xi/2)/(\xi^2+4\pi^2 n^2)$ by two integrations by parts. At $n=\xi=0$ the coefficient is $1$ by continuous extension of the zero mode $2\sinh(\xi/2)/\xi$. Evaluating the absolutely convergent series at zero gives the bracket after removing $n=0$. This proves the finite-volume formula, including centering since the commutator kills constants. Near zero the difference of evolutions has norm at most $2|\beta|v\|\mathcal L_\Delta B\|_\infty$, uniformly in sufficiently large volumes. At infinity the denominator gives exponential decay. Thus (A.2) and dominated convergence prove (A.6).

For supporting intervals of $A,\theta_x B$ at distance $d\ge1$, truncation at radius $d-1$ gives
\[
 \|[A^\dagger,\alpha_t\theta_x B]\|_\infty
 \le 2\|A\|_\infty\|B\|_\infty
 \min\{1,(4h_*|t|)^d/d!\}.
\]
For $0<v\le\delta d$ the factorial term at $t=\pm\beta v$ is bounded by $4eh_*|\beta|v\,2^{1-d}$ upon choosing $4eh_*|\beta|\delta\le 1/2$, using $d!\ge(d/e)^d$. The integral over this range in (A.6) decays exponentially in $d$ since $v/(e^{2\pi v}-1)$ is integrable. The remaining range costs $O(e^{-2\pi\delta d})$. Static clustering gives (A.5) at time zero. Integrating the first identity of (A.6) along the finite-volume evolution and passing to the limit by (A.2) and the uniform covariance bound gives
\[
 (A,\alpha_t\theta_x B)^K_\beta-(A,\theta_x B)^K_\beta
 =\frac{i}{\beta}\int_0^t\omega_\beta([A^\dagger,\alpha_v\theta_x B])\,dv .
\]
Since the separation of the fixed intervals translated relative to one another is $|x|+O(1)$ as $|x|\to\infty$, the commutator estimate proves (A.5) on compact time intervals. Replacing $B$ by its fixed local derivative gives the assertion for $k$.

\subsubsection{The extensive space and the generator}

Put $A_N=\sum_{x=1}^N\theta_x A$ and denote the extensive class of $A$ by $[A]$. Its product is
\[
 ([A],[B])_{*,\beta}
 =\sum_{x\in\mathbb Z}(A,\theta_x B)^K_\beta
 =\lim_{N\to\infty}\frac1N(A_N,B_N)^K_\beta .
 \tag{A.7}
\]
The summand in the finite average carries weight $(1-|x|/N)_+$, so (A.5) proves equality and positivity. Quotient by the null space and complete to obtain the extensive KMB space $\mathcal H_{{\rm ext},\beta,K}$ (abbreviated $\mathcal H_{{\rm ext},\beta}$ in Appendix~A, and $\mathcal H_{\rm ext}$ at $\beta=0$, where GNS and KMB coincide). Constants and spatial differences represent zero. At $\beta=0$ the nonempty Pauli words, each translated to have first occupied site zero, form an orthonormal basis by factorization in (A.7).

\textbf{Proposition~A.1 (Local core and frequency operator).} On the extensive classes of strictly local observables, $K_\Delta=[H_\Delta,\cdot]$ is essentially self-adjoint and $\mathcal L_\Delta=iK_\Delta$ is essentially skew-adjoint. Their closures satisfy
\[
 \mathcal L_\Delta^\dagger=-\mathcal L_\Delta,\qquad
 K_\Delta=-i\mathcal L_\Delta=K_\Delta^\dagger,\qquad
 e^{t\mathcal L_\Delta}[A]=[\alpha_t(A)] .
 \tag{A.8}
\]
The same core assertion holds on ordinary tracial $L^2$ before taking extensive classes.

\textit{Proof.} Stationarity and differentiation using (A.5) give skew-symmetry of the derivation. If $[A]=0$, then $[\mathcal L_\Delta A]$ pairs to zero with every local class, hence is zero. Thus the derivation descends to the quotient.

For $A$ supported on $r$ consecutive sites there are at most $(r+k)!/r!$ nonzero ordered bond sequences in $K_\Delta^k A$, since at step $j+1$ at most $r+j+1$ bonds meet the preceding interval. Each term has operator norm at most $(2h_*)^k\|A\|_\infty$ and is supported on at most $r+k$ sites. For a centered tracial density on $l$ consecutive sites, at most $2l-1$ translates contribute to (A.7), giving a norm bound of $\sqrt{2l-1}$ times its ordinary norm. Apply this to the individual commutators at $\beta=0$, or omit the square root factor on ordinary $L^2$.

At $\beta\ne0$, symmetry of $K_\Delta$ and (A.6) give for $k\ge1$
\[
 \|K_\Delta^k[A]\|_{*,\beta}^2
 =\frac1\beta\sum_x
 \omega_\beta\big([A^\dagger,\theta_x K_\Delta^{2k-1}A]\big).
\]
Each term of order $v=2k-1$ meets at most $2r+v$ translates of the other input. Thus the right side is bounded in modulus by
\[
 \frac{2\|A\|_\infty^2}{|\beta|}(2r+v)
                 (2h_*)^v\frac{(r+v)!}{r!}.
\]
Using $(2k)!\le4^k(k!)^2$, we obtain in all cases
\[
 \|\mathcal L_\Delta^k[A]\|_{*,\beta}
 \le C_{A,\beta,\Delta}\, C_\Delta^k k!(k+1)^{r+1}
 \tag{A.9}
\]
with $C_\Delta$ independent of $r$.

We give the analytic vector argument. Denote the local skew-symmetric operator by $G$. For $|t|<1/C_\Delta$ the series $V(t)v=\sum_{k\ge0}t^kG^kv/k!$ converges in the graph norm of $\overline G$ on every local vector. Its derivative is $\overline G V(t)v$, so its norm is constant. If $G^\dagger f=\pm f$, pairing with the series gives $(f,V(t)v)=e^{\pm t}(f,v)$. Density and isometry imply $e^{\pm t}\|f\|\le\|f\|$. Choosing the sign of $t$ forces $f=0$. Thus $I\pm\overline G$ have dense range, and their ranges are closed by $\|(I\pm\overline G)v\|^2=\|v\|^2+\|\overline Gv\|^2$. For $f\in\mathcal D(G^\dagger)$ solve $(I-\overline G)w=(I+G^\dagger)f$. Then $(I+G^\dagger)(f-w)=0$, whence $f=w$. This proves skew-adjointness of $\overline G$ and self-adjointness of $-i\overline G$.

Temporarily allow the span of all real-time translates of local densities in (A.7). Stationarity reduces each pairing to (A.5) at a time difference. The same volume limit gives positivity and time translation defines a unitary group, strongly continuous by (A.5) and density. For each local $A$ its orbit has derivative $[\alpha_t(\mathcal L_\Delta A)]$. Indeed the integrated local identity holds after pairing with any time-translated local test by (A.5), and the proposed derivative is norm continuous. The group generator therefore extends $\overline G$ on the closed subspace generated by local classes. For $v\in\mathcal D(\overline G)$, differentiating the enlarged group at time $-t$ applied to $e^{t\overline G}v$ gives zero. Hence both groups agree on local classes, proving (A.8) and showing that the enlargement adds no vectors. On ordinary $L^2$, trace invariance and local norm continuity give the unitary group directly and the same argument identifies its generator. $\square$

\textbf{Remark (General bias and the finite-$\beta$ extensive GNS space).} The spatial summability (A.5), extensive-space construction (A.7), and essential skew-adjointness and group identification of Proposition~A.1 extend verbatim to every finite $(\beta,\Delta,h)\in\mathbb R^3$ and to both covariances $X\in\{G,K\}$ of Sec.~\ref{sec:setup} (used in Appendices~D.1, E.4, and F.6).

\emph{(i) General bias $h\ne0$ (KMB).} For open-interval Gibbs densities $\rho_\Lambda\propto\exp(-\beta H_\Lambda+hM_\Lambda^z)$, Araki's equilibrium results \cite{Araki1969} again yield the unique bulk Gibbs state $\omega_{\beta,\Delta,h}$, which is a translation- and time-invariant, exponentially clustering extremal KMS state \cite[Theorem~2.3]{Araki1969} and is stationary under $\alpha_t$ because $[H_\Lambda,M_\Lambda^z]=0$. Writing $K'=\operatorname{ad}_{\beta H_\Delta-hM^z}$ and $\gamma_z(B)=e^{-izhM^z}\alpha_{\beta z}(B)e^{izhM^z}$ on $\mathcal A_{\rm loc}$, the on-site factor $-hM^z$ preserves supports and operator norms for real $z$, so (A.4) (with $\gamma_{iu}$ replacing $\alpha_{i\beta u}$) and (A.6) (with $K'$ replacing $\beta K_\Delta$ and $\gamma_{\pm v}$ replacing $\alpha_{\pm\beta v}$) hold verbatim. Decomposing any local $B$ supported on $r$ sites into finitely many magnetization-charge sectors $[M^z,B_q]=qB_q$ ($|q|\le r$) gives $K'B_q=(\beta K_\Delta-hq)B_q$, whence at $\beta\ne0$,
\[
 (A,\alpha_t\theta_x B_q)^K_{\beta,\Delta,h}
 =e^{ihqt/\beta}(A,\theta_x B_q)^K_{\beta,\Delta,h}
  +\frac{i}{\beta}\int_0^t e^{ihq(t-v)/\beta}
   \omega_{\beta,\Delta,h}([A^\dagger,\alpha_v\theta_x B_q])\,dv ,
\]
extending (A.5) to all finite $(\beta,\Delta,h)$ (at $\beta=0$, product-state factorization and (A.2) give (A.5) directly). For Proposition~A.1 at $\beta\ne0$, applying $\beta\|K_\Delta^k[A_q]\|_{*,K}^2=([A_q],(K'+hq)K_\Delta^{2k-1}[A_q])_{*,K}$ and Cauchy--Schwarz on the second term yields $\|K_\Delta^k[A_q]\|_{*,K}\le b_k^{1/2}+(|hq|/|\beta|)\|K_\Delta^{k-1}[A_q]\|_{*,K}$ with $b_k=|\beta|^{-1}|\sum_x\omega_{\beta,\Delta,h}([A_q^\dagger,\theta_x K_\Delta^{2k-1}A_q])|$; iterating and using $r^{k-j}\le e^r(k-j)!$ and $(k-j)!j!\le k!$ recovers (A.9) with $C_{\beta,\Delta,h}=\max(C_\Delta,2|h|/|\beta|)$ independent of $r$. At $\beta=0$, product-state factorization bounds $\|[B]\|_{*,0,\Delta,h,X}\le\sqrt{2l-1}\,\|B\|_\infty$ for support length $l$, giving (A.9) for both $X\in\{G,K\}$.

\emph{(ii) Finite-$\beta$ extensive GNS space ($X=G$).} Combining the second identity of (A.6) (with $\gamma_{\pm v}$) with $\widetilde A^\dagger\widetilde B=\tfrac12\{\widetilde A^\dagger,\widetilde B\}+\tfrac12[A^\dagger,B]$ yields, for $C_y(v)=\omega_{\beta,\Delta,h}([A^\dagger,\alpha_t\theta_y\gamma_v(B)])$,
\[
 (A,\alpha_t\theta_y B)_{\beta,\Delta,h,G}
 =(A,\alpha_t\theta_y B)_{\beta,\Delta,h,K}
  +\tfrac12 C_y(0)
  +\int_0^\infty\frac{C_y(v)-C_y(-v)}{i(e^{2\pi v}-1)}\,dv .
\]
Writing $\gamma_v(B)-\gamma_{-v}(B)=i\int_{-v}^v\gamma_s(K'B)\,ds$ and splitting the integral at $v=\delta(|y|-O(1))$ for a choice of $\delta>0$ with $4eh_*|\beta|\delta\le1/4$ bounds the small-$v$ numerator $C_y(v)-C_y(-v)$ by $O(ve^{-c|y|})$ via (A.2) (hence the integrand by $O\big(\frac{v}{e^{2\pi v}-1}e^{-c|y|}\big)$, which integrates to $O(e^{-c|y|})$ since $v/(e^{2\pi v}-1)\in L^1(0,\infty)$, while $|C_y(0)|=O(e^{-c|y|})$ by (A.2)) and the large-$v$ tail by $O(e^{-2\pi\delta|y|})$, proving exponential spatial summability (A.5) in GNS for all finite $(\beta,\Delta,h)$ and fixed derivatives. In finite volume, let $u=G_j-G_i$ be the difference of eigenvalues of $\beta H_\Lambda-hM_\Lambda^z$. Comparing the series of $x\cosh x$ and $(1+x^2/3)\sinh x$ gives $x\coth x\le1+x^2/3$, whence $\tfrac{u}{2}\coth\tfrac{u}{2}\le1+u^2/12$ and, using $\tfrac{u}{2}\le1+u^2/16$,
\[
 \frac{u}{1-e^{-u}}=\frac{u}{2}\coth\frac{u}{2}+\frac{u}{2}
 \le 2+\frac{7u^2}{48}\le 2+\frac{u^2}{6}\qquad(u\in\mathbb R).
\]
Since $(K'_\Lambda A_N)_{ji}=u(\widetilde A_{N,\Lambda})_{ji}$, $\omega_\Lambda(K'_\Lambda A_N)=0$, and $K'_\Lambda A_N=(K'A)_N$ once $\Lambda$ encloses the one-site enlargement of $\operatorname{supp}(A_N)$, passing to the bulk limit and dividing by $N$ gives
\[
 \|[A]\|_{*,\beta,\Delta,h,G}^2
 \le 2\|[A]\|_{*,\beta,\Delta,h,K}^2
  +\tfrac16\|[K'A]\|_{*,\beta,\Delta,h,K}^2 .
\]
Because $[K',\mathcal L_\Delta]=0$ on $\mathcal A_{\rm loc}$ and $K'A$ is strictly local (supported on at most $r+2$ sites), applying the KMB bound (A.9) to $A$ and $K'A$ transfers (A.9) (with exponent $r+3$) and hence the analytic-vector proof of essential skew-adjointness of $\mathcal L_\Delta$ and the group identification $e^{t\mathcal L_\Delta}[A]=[\alpha_t(A)]$ directly to the extensive GNS space for every finite $(\beta,\Delta,h)$.

\subsubsection{Uniform control of spatial momentum}

For $E\subset\mathbb Z$ let $\mathbb E_E$ denote the tracial conditional expectation retaining precisely the sites in $E$. In the Pauli basis it erases every word with an occupied site outside $E$, so it is the orthogonal projection onto $L^2(E)$. Write $\mathsf e_x=\mathbb E_{\mathbb Z\setminus\{x\}}$ for tracing out just site $x$. For a centered tracial density $v\in L^2$ set
\[
 G_v(d)=(v,\theta_d v)_2,\qquad
 \mathfrak N(v)=
 \sup_{0\ne a\in c_{00}(\mathbb Z)}
 \frac{\|\sum_x a_x\theta_xv\|_2}{\|a\|_{\ell^2}} ,
\]
and when $G_v\in\ell^1(\mathbb Z)$ define its continuous Fourier series $\widehat G_v(p)=\sum_d e^{-ipd}G_v(d)$.
Here $c_{00}(\mathbb Z)$ is the space of finitely supported complex sequences. The supremum can be infinite on $L^2$. If finite, the sum extends by continuity to all $\ell^2$ sequences.

\textbf{Lemma~A.2 (Momentum and the rightmost occupied site).} If $G_v$ is absolutely summable, then
\[
 \mathfrak N(v)=\max_{p\in[-\pi,\pi]}\widehat G_v(p)^{1/2}.
 \tag{A.10}
\]
Our default Fourier convention is $\widehat f(k)=\sum_x f_x e^{-ikx}$. Each section that uses the opposite sign in the exponential states it explicitly, as for the test sequence $a$ in the proof below.

For a centered local $v$ of support diameter $L$, measured in lattice spacings,
\[
 \|[v]\|_{*,0}\le\mathfrak N(v)\le\sqrt{2L+1}\|v\|_2,\qquad
 \mathfrak N(\mathcal L_\Delta v)\le C_\Delta(L+2)^{3/2}\|v\|_2 .
 \tag{A.11}
\]
For $r\in L^2((-\infty,1])$ with $\tau(r)=0$, let $Q_d=\mathbb E_{(-\infty,1-d]}$ and $\Delta_d=Q_d-Q_{d+1}$ for $d\ge0$. Then
\[
 \mathfrak N(r)\le\sum_{d\ge0}\|\Delta_dr\|_2,\qquad
 \sum_{d=A}^{B-1}\|\Delta_dr\|_2
 \le\sqrt{B-A}\,\|Q_A r\|_2\qquad(0\le A<B).
 \tag{A.12}
\]

\textit{Proof.} With $\widehat a(p)=\sum_x a_x e^{ipx}$, expansion gives
\[
 \left\|\sum_x a_x\theta_xv\right\|_2^2
 =\int_{-\pi}^{\pi}|\widehat a(p)|^2\widehat G_v(p)\,\frac{dp}{2\pi}.
\]
Taking $a_x=N^{-1/2}e^{-ip_0x}\mathbf1_{1\le x\le N}$ gives the limit $\widehat G_v(p_0)$ by the triangular weights in (A.7). This proves nonnegativity at every momentum and equality in (A.10) by Parseval. At zero momentum the limit is $\|[v]\|_{*,0}^2$ for local $v$. The product trace gives $G_v(d)=0$ for $|d|>L$, and $|G_v(d)|\le\|v\|_2^2$. At most $L+2$ bonds act, each with commutator norm at most $2h_*\|v\|_2$. The derivative is centered with diameter at most $L+2$, proving (A.11). In particular the constant for $\mathcal L$ is absolute.

By local approximation $Q_d r\to\tau(r)I=0$ in $L^2$, since the conclusion holds eventually for each local approximation and the projections are contractive. Thus $r=\sum_{d\ge0}\Delta_dr$ orthogonally. Centering is essential, as every $\Delta_d$ annihilates the identity. For $v_d=\Delta_dr$ and $t=1-d$ we have $v_d\in L^2((-\infty,t])$ and $\mathsf e_t v_d=0$. If $x<y$, tracing out $t+y$ fixes $\theta_xv_d$ and kills $\theta_yv_d$. Consequently
\[
 \left\|\sum_x a_x\theta_xv_d\right\|_2^2
 =\|a\|_{\ell^2}^2\|v_d\|_2^2 .
\]
Taking the triangle inequality before the supremum gives the first bound of (A.12). The second follows from Cauchy--Schwarz and $\sum_{d=A}^{B-1}\|\Delta_dr\|_2^2=\|Q_Ar\|_2^2-\|Q_Br\|_2^2$. For each $d,e$ there is only one displacement at which $v_d$ and $\theta_x v_e$ can have the same right endpoint. Thus $\sum_x|G_r(x)|\le(\sum_d\|v_d\|_2)^2$ whenever the right side is finite. $\square$

We record the domain consequence of (A.11). Suppose a centered $v$ admits centered approximants $v_m$ on intervals of diameter $O(m+1)$ within distance $O(m+1)$ of the origin, with $\|v-v_m\|_2\le C e^{-cm}$. Apply (A.11) to $v_0$ and to $v_{m+1}-v_m$. Both the increments and their derivatives are summable in $\mathfrak N$, which dominates the ordinary norm by a one-point test and the extensive norm by (A.7). The bounds on the remainders in $\mathfrak N$ pass to the ordinary $L^2$ limit by testing one finitely supported sequence at a time. Closedness gives graph convergence in both spaces. For two such densities the correlation series is absolutely convergent since each pair of increments has only $O(m+n+1)$ overlapping displacements. Summing the absolutely convergent double series recovers (A.7) for the limits, independently of the approximants. In particular the extensive derivative is represented by the ordinary derivative.

\subsubsection{Susceptibility and current spectral measure}

Put $J^z=[j_0^z]$ and $\chi_\beta=\|[S_0^z]\|_{*,\beta}^2$. At $\beta=0$ distinct bonds are orthogonal since an outer site carries a single traceless letter. Each current has two Pauli words of coefficient magnitude $1/4$. Thus
\[
 \chi_0=\tfrac14,\qquad \|J^z\|_{*,0}^2=\tfrac18 .
 \tag{A.13}
\]
For completeness, $0<\chi_{\beta,\Delta,h}<\infty$ at each fixed finite $(\beta,\Delta,h)\in\mathbb R^3$ (with $\chi_\beta=\chi_{\beta,\Delta,0}$), and the bulk KMB and GNS static susceptibilities coincide. Write $\omega=\omega_{\beta,\Delta,h}$, $M_N=\sum_{x=1}^N S_x^z$ and $\widetilde M_N=M_N-\omega(M_N)I$. Because $[M_\Lambda^z,\widetilde M_N]=0$, only matrix elements between eigenstates of equal total magnetization contribute to the variance of the Hermitian observable $\widetilde M_N$, and $\operatorname{ad}_{\beta H_\Lambda-hM_\Lambda^z}(\widetilde M_N)=\beta[H_\Lambda,\widetilde M_N]=-i\beta\mathcal L_\Delta M_N=-i\beta(j_0^z-j_N^z)$ once $\Lambda\supset[0,N+1]$. On each contributing pair $(i,j)$ the ratio of the logarithmic mean to the arithmetic mean of the two Gibbs weights is $\tanh u/u$ with $u=\beta(E_j-E_i)/2$. Integration of $\tanh^2 v\le v^2$ gives $0\le1-\tanh u/u\le u^2/3$. Applying this in finite volume and taking the bulk limit at fixed $N$ gives
\[
 0\le\omega(\widetilde M_N^2)-(M_N,M_N)^K_{\beta,\Delta,h}
 \le \frac{\beta^2}{12}\omega((j_0^z-j_N^z)^2)=O_\beta(1)
\]
by (A.1). Dividing by $N$ and letting $N\to\infty$ proves $\chi_{\beta,\Delta,h}=\|[S_0^z]\|_{*,\beta,\Delta,h,K}^2=\|[S_0^z]\|_{*,\beta,\Delta,h,G}^2=\lim_N N^{-1}\omega(\widetilde M_N^2)$, finite by the extension of (A.5) above.

For strict positivity at general finite $(\beta,\Delta,h)$, write $S_x^\pm=S_x^x\pm iS_x^y$, choose $\epsilon=+1$ if $\omega(S_x^z)\ge0$ and $\epsilon=-1$ if $\omega(S_x^z)<0$, and set $A_x=S_x^\epsilon$, $B_x=A_x^\dagger=S_x^{-\epsilon}$. Using the unit imaginary Gibbs evolution $\gamma_i(A_x)=\lim_{\Lambda\uparrow\mathbb Z}e^{-\beta H_\Lambda+hM_\Lambda^z}A_x e^{\beta H_\Lambda-hM_\Lambda^z}=e^{\epsilon h}\alpha_{i\beta}(A_x)$, put $D_x=A_xB_x-B_x\gamma_i(A_x)$. Cyclicity of the finite-volume Gibbs trace and (A.3) imply $\omega(CD_x)=\omega([C,A_x]B_x)$ first for local $C$, then for $C\in\mathcal A$ by norm continuity. Taking $C=I$ gives $\omega(D_x)=0$; since $A_xB_x=\tfrac12 I+\epsilon S_x^z$ and $[M_N,A_x]=\epsilon A_x$ for $1\le x\le N$, we have
\[
 \omega(\widetilde M_N D_x)=\omega(M_N D_x)=\epsilon\,\omega(A_x B_x)
 =\epsilon\big(\tfrac12+|\omega(S_x^z)|\big),
\]
so $|\omega(\widetilde M_N\sum_{x=1}^N D_x)|\ge N/2$. Also
\[
 |\omega(D_y^\dagger D_x)|
 \le \|[D_y^\dagger,A_x]\|_\infty\|B_x\|_\infty
 \le C_{\beta,\Delta,h}e^{-|x-y|}.
\]
For $x\ne y$ this follows by truncating (A.3) one site short of $x$ (and at $\beta=0$ the commutator vanishes identically for $x\ne y$). The diagonal is bounded by (A.3) itself. Hence $\omega(|\sum_{x=1}^N D_x|^2)\le C'_{\beta,\Delta,h}N$. Cauchy--Schwarz applied to $\widetilde M_N$ and $\sum_{x=1}^N D_x$ proves $\chi_{\beta,\Delta,h}\ge1/(4C'_{\beta,\Delta,h})>0$.

Let $E_{K_\Delta}$ be the spectral resolution of the self-adjoint operator in (A.8), and set
\[
 \mu_{\beta,\Delta}(B)=(J^z,E_{K_\Delta}(B)J^z)_{*,\beta},\qquad
 Q_t^z=\int_0^t e^{v\mathcal L_\Delta}J^z\,dv .
\]
The involution $[A]\mapsto[A^\dagger]$ is antiunitary by (A.4) and (A.7). It commutes with the real-time group, hence takes $K_\Delta$ to $-K_\Delta$. It fixes $J^z$, so $\mu_{\beta,\Delta}$ is even. In particular the KMB current correlation is real. The spectral theorem and Fubini's theorem, using finiteness of the measure, give for $\eta>0$
\[
 \begin{aligned}
 C_{\beta,\Delta}(t)
 &=\langle J^z(t),J^z(0)\rangle_{\beta,{\rm KMB}}
   =(e^{t\mathcal L_\Delta}J^z,J^z)_{*,\beta}
   =\int_{\mathbb R}\cos(\omega t)\,d\mu_{\beta,\Delta}(\omega),\\
 D_{\beta,\Delta}^{\rm raw}(\eta)
 &=\int_0^\infty e^{-\eta t} C_{\beta,\Delta}(t)\,dt
   =\int_{\mathbb R}\frac{\eta}{\omega^2+\eta^2}\,d\mu_{\beta,\Delta}(\omega),\\
 \|Q_t^z\|_{*,\beta}^2
 &=\int_{\mathbb R}\frac{4\sin^2(\omega t/2)}{\omega^2}\,d\mu_{\beta,\Delta}(\omega)
   =2\int_0^t(t-v)C_{\beta,\Delta}(v)\,dv .
 \end{aligned}
 \tag{A.14}
\]
The multiplier at zero in the last line is $t^2$. The last equality also follows by integrating the stationary covariance over $[0,t]^2$ for $t\ge0$. We use $\Sigma_{\beta,\Delta}^2(t)=\chi_\beta^{-1}\|Q_t^z\|_{*,\beta}^2$. At $\beta=0$ the normalized diffusivity is $\mathscr D(\eta)=4D_{0,\Delta}^{\rm raw}(\eta)$.

\textbf{Proposition~A.3 (Dual variational identities and spin displacement).} For every $\eta>0$,
\[
 \begin{aligned}
 D_{\beta,\Delta}^{\rm raw}(\eta)
 &=\inf_{A\in\mathcal D(\mathcal L_\Delta)}
 \left(\eta^{-1}\|J^z-\mathcal L_\Delta A\|_{*,\beta}^2
                  +\eta\|A\|_{*,\beta}^2\right)\\
 &=\sup_{0\ne Z\in\mathcal D(\mathcal L_\Delta)}
 \frac{|(J^z,Z)_{*,\beta}|^2}
 {\eta\|Z\|_{*,\beta}^2+\eta^{-1}\|\mathcal L_\Delta Z\|_{*,\beta}^2}.
 \end{aligned}
 \tag{A.15}
\]
Both extrema may be restricted to the local core. In the thermodynamic limit at $\beta=0$,
\[
 \displaystyle
 \Sigma_{0,\Delta}^2(t)
 =\chi_0^{-1}\sum_{x\in\mathbb Z}x^2\langle S_x^z(t)S_0^z(0)\rangle_0
 =\chi_0^{-1}\|Q_t^z\|_{*,0}^2
 =4\int_{\mathbb R}\frac{4\sin^2(\omega t/2)}{\omega^2}\,d\mu_{0,\Delta}(\omega).
 \tag{A.16}
\]

\textit{Proof.} Put $B_\eta=\eta^2+K_\Delta^2=\eta^2-\mathcal L_\Delta^2$. In a spectral representation with $\mathcal L_\Delta=i\omega$, write $j,a$ for the fibers of $J^z,A$. Completing the square gives
\[
 \|j-i\omega a\|^2+\eta^2\|a\|^2
 =\frac{\eta^2}{\eta^2+\omega^2}\|j\|^2+
  (\eta^2+\omega^2)\left\|a+\frac{i\omega j}{\eta^2+\omega^2}\right\|^2 .
\]
Both the minimizing multiplier and its product with $\omega$ are bounded. Thus $A=-\mathcal L_\Delta B_\eta^{-1}J^z$ is admissible, and integration gives the infimum. By Cauchy--Schwarz for $B_\eta^{-1/2}J^z$ and $B_\eta^{1/2}Z$,
\[
 D_{\beta,\Delta}^{\rm raw}(\eta)\ge
 \frac{|(J^z,Z)_{*,\beta}|^2}
 {\eta\|Z\|_{*,\beta}^2+\eta^{-1}\|\mathcal L_\Delta Z\|_{*,\beta}^2}.
\]
Equality holds for $Z=B_\eta^{-1}J^z$ if $J^z\ne0$, and both sides vanish for $J^z=0$. Graph continuity and Proposition~A.1 justify restriction to the core. In particular dominated convergence in (A.14) gives
\[
 \lim_{\eta\downarrow0}\eta D_{\beta,\Delta}^{\rm raw}(\eta)
 =\mu_{\beta,\Delta}(\{0\})
 =\|P_{\ker\mathcal L_\Delta}J^z\|_{*,\beta}^2
 =\inf_A\|J^z-\mathcal L_\Delta A\|_{*,\beta}^2 ,
\]
since $\overline{\operatorname{Ran}\mathcal L_\Delta}^{\,\perp}=\ker\mathcal L_\Delta$.

For the spatial identity set $m_x=S_x^z$ and
\[
 f_x(t)=(\alpha_t m_x,m_0)^K_\beta,\qquad
 g_x(t)=(\alpha_t j_x^z,j_0^z)^K_\beta .
\]
At $\beta=0$ these are the ordinary trace correlations, with $\langle A(t)B(0)\rangle_0=\tau(\alpha_t(A)B)$ for Hermitian $A,B$. We detail the order of limits. For $f_x$ and its first two derivatives the initial evolved inputs are translates of $m_0,\mathcal L_\Delta m_0,\mathcal L_\Delta^2m_0$, all supported within $[-2,2]$. The same interval contains the initial input for $g_x$. On a ring of length $N$, take the representative of $x$ of smallest absolute value, resolving the tie in either direction. For $d=|x|\ge8$ set $m=\lfloor d/2\rfloor$. The interval of radius $m+2$ about $x$ misses $\{0,1\}$ in the ring metric, since $m+2<d-1$, and leaves at least two sites outside since $N\ge2d$. The truncated tracial pairing vanishes by factorization. Thus, uniformly on $|t|\le T$, the sum of the moduli of these four correlations is bounded on the ring and on the line by
\[
 C_\Delta\frac{(4h_*T)^{\lfloor d/2\rfloor+1}}{(\lfloor d/2\rfloor+1)!}.
 \tag{A.17}
\]
For the finitely many smaller distances use the input operator norms. At fixed $x$ the ring values converge uniformly on compact time intervals by first truncating at any fixed radius in (A.2), then sending that radius to infinity. Since there are at most two representatives per distance, (A.17) proves convergence of the sums weighted by $1+x^2$, including the differentiated sums. Translation invariance also identifies the ring current covariance per site with $\sum_x g_x$ on the ring. Its modulus is at most $1/8$ for $N\ge3$ by (A.13) and unitarity. Hence the tracial integrated current variance per site and the Abel integral at fixed $\eta>0$ converge by dominated convergence. For general $\beta$ the infinite-line sums and their derivatives have the same required summability by (A.5).

On the line, move one derivative to the second argument by stationarity. Applying (A.1) on both sides yields
\[
 f_x''(t)=-(\alpha_t(j_{x-1}^z-j_x^z),j_{-1}^z-j_0^z)^K_\beta
         =g_{x-1}(t)-2g_x(t)+g_{x+1}(t).
\]
Absolute convergence permits reindexing each of the three sums. For $M_2(t)=\sum_x x^2 f_x(t)$ this gives
\[
 M_2''(t)=\sum_y\big((y+1)^2-2y^2+(y-1)^2\big)g_y(t)
         =2C_{\beta,\Delta}(t).
\]
In particular the quadratic weight has been applied on the infinite line after passage to the limit. Stationarity, translation invariance and reality give $f_x(-t)=f_{-x}(t)$, so $M_2'(0)=0$. Integrating twice gives $M_2(t)-M_2(0)=\|Q_t^z\|_{*,\beta}^2$ by (A.14). At $\beta=0$ we have $f_x(0)=\delta_{x0}/4$ and $M_2(0)=0$. This proves (A.16). $\square$

\subsubsection{Exponents and the precision of the transport bounds}

We specify how the exact dynamical exponents proved for tracial XXX in this work are read from the two-sided estimates. Write $\psi(L)=\sqrt{L\log L}$ for $L>1$. The conductivity bounds for sufficiently small $\eta>0$ have the form
\[
 \eta^{-1/3}e^{-C\psi(L)}
 \le D_{0,1}^{\rm raw}(\eta)
 \le \eta^{-1/3}e^{C\psi(L)},\qquad L=\log(1/\eta).
 \tag{A.18}
\]
Here we prove the implication from such bounds to the pointwise second-moment exponent. The model-dependent bounds in (A.18) require the trial observables constructed in the transport argument.

Indeed, write $D=D_{0,1}^{\rm raw}$ and $\mu=\mu_{0,1}$. For $0<\eta<r$ the part of $D(\eta)$ on $|\omega|>r$ is at most $2(\eta/r)D(r)$ by comparison of the two kernels. Put $L=\log(1/r)$ and $\eta=r\exp(-A\psi(L))$. The ratio of this error to the lower bound in (A.18) at $\eta$ is at most
\[
 2\exp\left(-\tfrac43 A\psi(L)+C\psi(L)+C\psi(L+A\psi(L))\right).
\]
Since $\psi(L+A\psi(L))/\psi(L)\to1$, a fixed $A>3C+1$ makes this less than $1/2$ for large $L$. Thus
\[
 r^{2/3}e^{-C'\psi(L)}\le\tfrac12\eta D(\eta)
 \le\mu([-r,r])\le 2rD(r)\le r^{2/3}e^{C'\psi(L)}
\]
after increasing $C'$. For $t=1/r$, the last kernel of (A.14) is at least $4t^2/\pi^2$ on $[-r,r]$, by concavity of sine on $[0,\pi/2]$. It is at most $5t^2/(1+\omega^2t^2)$ everywhere by $\min(1,4/u^2)\le5/(1+u^2)$. Hence
\[
 t^{4/3}e^{-C''\psi(\log t)}
 \le\Sigma_{0,1}^2(t)\le t^{4/3}e^{C''\psi(\log t)} .
\]
Since $\psi(L)=o(L)$, the conductivity exponent is $1/3$ and the squared-displacement exponent is $2/z=4/3$, giving $z=3/2$.

\subsection{Unitary auxiliary-spin scattering automorphisms $\mathcal T_s$}

From now on the chain is isotropic and the state is tracial. All auxiliary traces $\tau_s$ and all Hilbert--Schmidt products are normalized, so tensoring with an identity is an isometry. A partial trace followed by reinsertion of the identity is an orthogonal projection.

\subsubsection{Spin decomposition and the local commutator}

Let $s\in\{\tfrac12,1,\tfrac32,\ldots\}$, and let $V_s$ carry the spin-$s$ irreducible representation. Its Hermitian generators obey $[T^a,T^b]=i\sum_c\epsilon_{abc}T^c$. Set
\[
 q_s=s+\tfrac12,\qquad c_s=s(s+1)=q_s^2-\tfrac14,\qquad
 \mathbf T^2=c_s I,\qquad
 F_{s,x}=\frac{\tfrac12 I+\boldsymbol\sigma_x\cdot\mathbf T}{q_s}.
 \tag{A.19}
\]
We recall the representation facts used below. In a finite-dimensional unitary representation invariant orthogonal complements split off irreducibles. For highest weight $l$ the squared lowering coefficient at weight $m$ is $(l+m)(l-m+1)$ by the commutation relations and the Casimir. This gives the weights $l,l-1,\ldots,-l$ once each on the generated irreducible. For $a\ge b$ the multiplicity of a nonnegative allowed weight $m\le a+b$ in $V_a\otimes V_b$ is $\min(2b+1,a+b-m+1)$. Taking successive differences counts highest weights and gives
\[
 V_a\otimes V_b=\bigoplus_{l=|a-b|}^{a+b} V_l
\]
in unit steps. The dual has the same weights. In particular $\operatorname{End}(V_s)$ under conjugation contains each integer spin $\ell=0,\ldots,2s$ once. We call $\ell$ the auxiliary tensor rank. An operator intertwining these rotations preserves the Casimir eigenspaces and is scalar on each, since any nonzero eigenspace in an irreducible is invariant. A vector of operators transforms as spin one, so its block from spin $l$ to spin $k$ vanishes unless $V_k$ occurs in $V_1\otimes V_l$.

The coupled Casimir gives $\boldsymbol\sigma_x\cdot\mathbf T=(\mathbf S_x+\mathbf T)^2-3I/4-c_s I$ with eigenvalues $s$ and $-s-1$. Consequently
\[
 F_{s,x}^\dagger=F_{s,x},\qquad F_{s,x}^2=I,\qquad
 [F_{s,x},\mathbf S_x+\mathbf T]=0 .
\]
Suppress $s$ on $F$ and put $q=q_s$. For the physical swap $P_{x,x+1}=(I+\boldsymbol\sigma_x\cdot\boldsymbol\sigma_{x+1})/2$ we have $h_x=P_{x,x+1}/2-I/4$. The Pauli law $\sigma^a\sigma^b=\delta_{ab}I+i\sum_c\epsilon_{abc}\sigma^c$ gives
\[
 [F_x,F_{x+1}]=\frac{i}{q^2}(\boldsymbol\sigma_x\times\boldsymbol\sigma_{x+1})\cdot\mathbf T,\qquad
 i(\boldsymbol\sigma_x\times\boldsymbol\sigma_{x+1})P_{x,x+1}
 =\boldsymbol\sigma_{x+1}-\boldsymbol\sigma_x .
\]
For the second relation compute $[P_{x,x+1},\boldsymbol\sigma_x]$ from the Pauli expansion and multiply on the right by the swap. Since $[P_{x,x+1},F_{x+1}F_x]=[F_x,F_{x+1}]P_{x,x+1}$, the two orders of the Sutherland identity are
\[
 [h_{x,x+1},F_xF_{x+1}]=\frac{F_x-F_{x+1}}{2q},\qquad
 [h_{x,x+1},F_{x+1}F_x]=\frac{F_{x+1}-F_x}{2q},
 \quad h_{x,x+1}=h_x .
 \tag{A.20}
\]
For $U_{s,[a,b]}=F_b\cdots F_a$ and $H_{[a,b]}=\sum_{x=a}^{b-1}h_x$ this implies
\[
 [H_{[a,b]},U_{s,[a,b]}]
 =\frac{U_{s,[a,b]}F_a-F_b U_{s,[a,b]}}{2q}.
 \tag{A.21}
\]
Indeed every product missing one interior factor occurs twice with opposite signs. The surviving products omit $F_a$ and $F_b$, respectively.

\subsubsection{Absorption of the auxiliary tensor rank}

\textbf{Lemma~A.4 (Birth--death chain).} Write $P_\ell$ for the orthogonal projection onto auxiliary rank $\ell$, acting as the identity on any spectator factors. At each step adjoin a physical site carrying the identity and conjugate by $F$ there. If $X_m$ is the resulting operator after $m$ steps, the masses $\|P_\ell X_m\|_2^2$ evolve by a birth--death chain. Its holding probability is $\lambda_\ell^2$, with downward and upward probabilities $p_\ell^-,p_\ell^+$ given by
\[
 \begin{aligned}
 \lambda_\ell&=1-\frac{\ell(\ell+1)}{2q^2},\\
 p_\ell^-&=\frac{\ell(\ell+1)^2(4q^2-\ell^2)}{4q^4(2\ell+1)},&
 p_\ell^+&=\frac{\ell^2(\ell+1)(4q^2-(\ell+1)^2)}{4q^4(2\ell+1)} .
 \end{aligned}
 \tag{A.22}
\]
Rank zero is absorbing. For $M_m=\sum_\ell\ell\|P_\ell X_m\|_2^2$ one has
\[
 p_\ell^- -p_\ell^+\ge\frac{\ell}{2q^2},\qquad
 \|(I-P_0)X_m\|_2^2\le M_m
 \le e^{-m/(2q^2)}M_0\le 2s e^{-m/(2q^2)}\|X_0\|_2^2 .
 \tag{A.23}
\]

\textit{Proof.} On auxiliary matrices let $D_a X=[T^a,X]$, $C_a X=\{T^a,X\}$ and $D^2=\sum_aD_a^2$. These operators are self-adjoint for the trace product. We have
\[
 D^2X=2c_s X-2\sum_b T^bXT^b,\qquad
 \sum_a C_a^2=4c_s I-D^2,\qquad \sum_aD_a C_a=0 .
\]
Suppress spectators initially. The one-step isometry $\Gamma X=F(X\otimes I)F$ has physical identity coefficient $(I-D^2/(2q^2))X$ by the Pauli law. Its coefficient of $\sigma^a$ is
\[
 M_a'X=\frac1{q^2}\left(\tfrac12 C_a X+
                 i\sum_{b,c}\epsilon_{bca}T^bXT^c\right)
       =\frac1{q^2}\left(\tfrac12 C_a-\tfrac14[D^2,C_a]\right)X .
 \tag{A.24}
\]
Indeed the commutator in the last term is $-2\sum_b([T^b,T^a]XT^b+T^bX[T^a,T^b])$, giving the stated coefficient.

Since $[D_b,C_a]=i\sum_c\epsilon_{bac}C_c$, only ranks $\ell-1,\ell,\ell+1$ can occur from $\ell$. Within a positive rank $\ell$ every vector of endomorphisms is proportional to the restriction of $D_a$, since spin one occurs once in $\operatorname{End}(V_\ell)$. Projecting $\sum_aD_a C_a=0$ to this block forces the coefficient to vanish by $D^2=\ell(\ell+1)I$. There is no vector block on rank zero. Thus only the physical identity coefficient contributes to holding.

For a unit rank-$\ell$ input define $w_\ell^\pm=\sum_a\|P_{\ell\pm1}C_a X\|_2^2$, taking missing projections to be zero. These quantities are independent of $X$ since $\sum_a C_a P_{\ell\pm1} C_a$ commutes with rotations. The Casimir identity above and the equality of Hilbert--Schmidt norms of opposite blocks of each $C_a$ give
\[
 w_\ell^-+w_\ell^+=4c_s-\ell(\ell+1),\qquad
 (2\ell+1)w_\ell^+=(2\ell+3)w_{\ell+1}^- .
\]
The second equation results by summing the squared block norms over an orthonormal basis of the input rank in each direction. Starting at $w_0^-=0$, these relations determine the weights successively. Substitution gives
\[
 w_\ell^-=\frac{\ell(4q^2-\ell^2)}{2\ell+1},\qquad
 w_\ell^+=\frac{(\ell+1)(4q^2-(\ell+1)^2)}{2\ell+1}.
\]
In (A.24) the Casimir differences on the two blocks are $-2\ell$ and $2(\ell+1)$. The coefficients of $C_a$ in $q^2M_a'$ are therefore $(\ell+1)/2$ and $-\ell/2$. Squaring in the orthonormal physical Pauli basis yields (A.22). The isometry gives $\lambda_\ell^2+p_\ell^-+p_\ell^+=1$, with $p_0^+=p_0^-=p_{2s}^+=0$.

For a general input, $\Gamma^\dagger(P_k\otimes I)\Gamma$ commutes with auxiliary rotations since $\Gamma$ intertwines them with simultaneous rotations and the output projection is invariant. It is scalar on each input rank with no matrix elements between distinct ranks. Tensoring with the spectator identity proves the mass recursion even when the auxiliary is correlated with all previously visited sites. Direct subtraction gives
\[
 p_\ell^- -p_\ell^+
 =\frac{\ell(\ell+1)(4q^2+\ell(\ell+1))}{4q^4(2\ell+1)}
 =\frac{\ell}{2q^2}+
   \frac{\ell(2q^2+\ell(\ell+1)^2)}{4q^4(2\ell+1)} .
\]
Hence $M_{m+1}\le(1-1/(2q^2))M_m$. Bounding the positive-rank mass by its first moment proves (A.23). $\square$

\subsubsection{The two half-line limits}

For $U=U_{s,[a,b]}$ let
\[
 D_{s,[a,b]}X=\tau_s(U^\dagger XU),\qquad
 D_{s,[a,b]}^\dagger Y=\tau_s(UYU^\dagger).
 \tag{A.25}
\]
Physical inputs carry an auxiliary identity. Cyclicity of the joint normalized trace gives $(Y,D_{s,[a,b]}X)_2=(D_{s,[a,b]}^\dagger Y,X)_2$. These finite maps are contractions.

Consider local $X$ supported on $[l,y]$ with $a\le l\le y\le b$. In $U^\dagger XU$ the factors strictly to the right of $y$ cancel. Conjugations act in order $y,y-1,\ldots,l$ and then on fresh sites to the left. In $UYU^\dagger$ for $Y$ on the same interval, the factors strictly to the left of $l$ cancel. The order is $l,l+1,\ldots,y$ and then fresh sites to the right. Both directions use precisely the map $\Gamma$ of Lemma~A.4 on every fresh site, since $F^\dagger=F$.

In either direction let $X_0$ denote the untraced conjugate immediately after traversing the support, and $X_m$ the result after $m$ additional sites. Decompose
\[
 X_m=I_s\otimes x_m+Z_m,\qquad x_m=\tau_s X_m,\qquad \tau_s Z_m=0 .
\]
Every subsequent conjugation fixes $I_s\otimes x_m$ and preserves the norm of $Z_m$. Thus $\|X_n-X_m\|_2\le2\|Z_m\|_2$ for $n\ge m$ and $\|X_n-I_s\otimes x_m\|_2=\|Z_m\|_2$. By (A.23) the limit is auxiliary scalar, say $I_s\otimes x_\infty$, and
\[
 \|x_\infty-x_m\|_2=\|Z_m\|_2\le\sqrt{2s}\,e^{-m/(4q_s^2)}\|X_0\|_2 .
 \tag{A.26}
\]
Moreover $x_m$ is the conditional expectation of $x_\infty$ on the visited sites. Indeed, tracing the auxiliary and the subsequent sites jointly cancels every subsequent conjugation by cyclicity on exactly those factors, leaving $x_m$. This equality passes to the limit by contractivity. The proof applies also to a prescribed auxiliary input at a cut, with spectator factors retained throughout.

The untraced limits preserve the full input norm. In particular for a local $X$ with right endpoint at most $b$, the forward map is
\[
 \mathcal T_s X=\lim_{a\to-\infty}
 \tau_s\big(U_{s,[a,b]}^\dagger X U_{s,[a,b]}\big)
 \quad\text{in }L^2 .
\]
Thus the limits of (A.25) along any exhaustion are isometries on local inputs, extending by density to ordinary $L^2$ with strong convergence of the finite contractions. Denote the reverse limit by $\mathcal V_s$. Taking limits in the adjoint relation gives $\mathcal V_s=\mathcal T_s^\dagger$. Since both are isometries,
\[
 \mathcal T_s^\dagger=\mathcal T_s^{-1},\qquad
 \mathcal T_s\theta_x=\theta_x\mathcal T_s,\qquad
 \mathfrak N(\mathcal T_s^{\pm1}v)=\mathfrak N(v).
 \tag{A.27}
\]
The second identity follows by translating the interval, and the third by applying the unitary to each finite linear combination of translates. For $s=1/2$, $F$ is the swap. Following one physical letter gives $\mathcal T_{1/2}=\theta_{-1}$ and $\mathcal T_{1/2}^\dagger=\theta_1$.

\textbf{Lemma~A.5 (Exact Reverse-Scattering Propagation Bound).} For $Y\in L^2((-\infty,y])$ and $w\ge1$,
\[
 \displaystyle
 \|(I-\mathbb E_{(-\infty,y+w]})\mathcal T_s^\dagger Y\|_2
 \le \sqrt{2s}\,e^{-w/(4q_s^2)}\|Y\|_2 .
 \tag{A.28}
\]
The reverse map preserves a lower bound on the support. The forward map preserves an upper bound and satisfies, for $X\in L^2([l,\infty))$,
\[
 \|(I-\mathbb E_{[l-w,\infty)})\mathcal T_s X\|_2
 \le\sqrt{2s}\,e^{-w/(4q_s^2)}\|X\|_2 .
 \tag{A.29}
\]

\textit{Proof.} First take $w$ integral. For $Y_l=\mathbb E_{[l,y]}Y$ the reverse conjugate through site $y+w$ is exactly
\[
 X_w=F_{y+w}\cdots F_l\,Y_l\,F_l\cdots F_{y+w}.
\]
At $w=0$ it has norm $\|Y_l\|_2$. By the joint trace identity preceding (A.27),
\[
 \mathbb E_{(-\infty,y+w]}\mathcal T_s^\dagger Y_l=\tau_s X_w,\qquad
 \|(I-\mathbb E_{(-\infty,y+w]})\mathcal T_s^\dagger Y_l\|_2
 =\|(I-P_0)X_w\|_2 .
\]
Exactly $w$ fresh sites have been visited after $y$. Apply (A.23) and take the square root. The factor $\sqrt{2s}$ comes from the maximal tensor rank. For the general input the limit is explicitly
\[
 \mathcal T_s^\dagger Y=
 \lim_{l\to-\infty}\lim_{b\to\infty}
 \tau_s(F_b\cdots F_l\,Y_l\,F_l\cdots F_b)
\]
in $L^2$, since $Y_l\to Y$ and the maps are contractions. Passing to this limit proves (A.28) for integer $w$.

For a real width and a lattice endpoint $y$ the last retained site is $y+k$ with $k=\lfloor w\rfloor$. If $s=1/2$ the shift gives zero error. For $s\ge1$ the estimate is automatic by unitarity when $w\le2q_s^2\log(2s)$. Otherwise, the exact drift in Lemma~A.4, divided by $\ell/(2q_s^2)$ for $\ell\ge1$, is
\[
 \left(1+\frac1{2\ell+1}\right)
 \left(1+\frac{\ell(\ell+1)}{4q_s^2}\right)
 \ge 1+\delta_s,\qquad
 \delta_s=\frac1{4s+1}+\frac1{2q_s^2}.
\]
For $s=1$ we have $k\ge3$ and $3\delta_s>1$. For $s\ge3/2$ we have $2q_s^2\log(2s)\ge4s+1$, since $\log(2s)>1$ and $2(s+1/2)^2\ge4s+1$. Thus $k\delta_s\ge1$ in either case. The first moment after $k$ steps is at most $e^{-k(1+\delta_s)/(2q_s^2)}M_0\le e^{-w/(2q_s^2)}M_0$, as required. Reflection $x\mapsto-x$ exchanges the two finite conjugations, proving (A.29). The one-sided support assertions follow from the cancellations in (A.25) and closure of the half-line subspaces. $\square$

Here and below a support assertion in $L^2$ means membership in the indicated closed subspace. A useful consequence of (A.28) concerns any convex combination $V$ of words of length at most $H\in\mathbb Z_{\ge0}$ in the maps $\mathcal T_s^\dagger$ with $s\le S$. For $y\in\mathbb Z$, real $w\ge1$, and $Y$ supported in $(-\infty,y]$,
\[
 \|(I-\mathbb E_{(-\infty,y+Hw]})VY\|_2
 \le H\sqrt{2S}\,e^{-w/(16S^2)}\|Y\|_2 .
 \tag{A.30}
\]
For integer $w$, after step $j$ project onto $(-\infty,y+jw]$. The intermediate norm never exceeds $\|Y\|_2$ and each error adds at most $\sqrt{2S}e^{-w/(16S^2)}\|Y\|_2$ by $q_s\le2S$. The final orthogonal projection gives the best approximation on the larger half-line. Convexity leaves the bound unchanged. For real $w$ use the individual widths $\lfloor w\rfloor$ and the real-width estimate (A.28) at each step, retaining at most $H\lfloor w\rfloor$ sites. In particular for $w=\lceil AS^2\log n\rceil$, $n\ge2$, the exponential is at most $n^{-A/16}$. Replacing $w$ by $kw$ gives $n^{-kA/16}$ for successive more distant intervals, a summable bound in $k$.

\subsubsection{The tracial algebra and the extensive action}

Let $\mathcal M$ be the weak closure of $\mathcal A$ in the tracial representation. For a bounded local input the untraced conjugates have uniformly bounded operator norm. An $L^2$ limit of such a sequence with bound $M$ belongs to the corresponding von Neumann algebra and has norm at most $M$. Indeed on bounded local vectors $v$ the difference of two left multipliers has vector norm at most $\|v\|_\infty$ times their $L^2$ distance. Uniform boundedness then gives strong convergence everywhere, and evaluation at the identity recovers the $L^2$ limit. For two uniformly bounded convergent sequences,
\[
 \|X_mY_m-XY\|_2\le\|X_m\|_\infty\|Y_m-Y\|_2+
                            \|Y\|_\infty\|X_m-X\|_2 .
\]
Applying this to the untraced conjugations on common intervals proves multiplicativity of the scalar limits. They preserve adjoints, the identity and the trace. For $X\in\mathcal M$, $\mathbb E_{[-m,m]}X$ converges to $X$ in $L^2$ by density, with operator norm at most $\|X\|_\infty$. The latter bound follows by pairing with local matrices of trace norm one using the normalized trace. The product estimate thus extends both homomorphisms to $\mathcal M$. They are mutual inverses by (A.27), hence trace-preserving $*$-automorphisms. This construction uses the tracial von Neumann algebra as its algebra of bounded observables.

For local centered inputs the images have exponential $L^2$ tails by (A.26). Their correlations and extensive classes are consequently defined by Lemma~A.2 and its domain consequence. Translation covariance and unitarity preserve each correlation $(X,\theta_xY)_2$ when both arguments are scattered. Thus $[X]\mapsto[\mathcal T_s X]$ is an extensive isometry, as is the reverse action. Summation of $(\mathcal T_s X,\theta_x Y)_2=(X,\theta_x\mathcal T_s^\dagger Y)_2$ gives mutual adjointness on a dense set, hence unitarity on $\mathcal H_{\rm ext}$. These actions agree with scattering a density with exponential tails and then taking its class. Indeed truncate the input at radius $m$ and truncate its image a further $m$ sites in the propagation direction. The error is exponentially small by isometry and (A.26). Formula (A.7) against any local test then identifies the class by the ordinary adjoint identity and absolute convergence. This also proves the assertion for any fixed finite product of the maps.

\subsection{Exchange involution, commutativity, and the bond-level primitive}

\subsubsection{Exchange of two auxiliary representations}

\textbf{Proposition~A.6 (Exchange and commutation).} Let $\Pi_l$ denote the projection onto coupled spin $l$ in $V_s\otimes V_u$. The self-adjoint unitary
\[
 \mathscr R_{s,u}=\sum_{l=|s-u|}^{s+u}(-1)^{s+u-l}\Pi_l
\]
satisfies
\[
 \mathscr R_{s,u}F_{s,x}F_{u,x}\mathscr R_{s,u}=F_{u,x}F_{s,x}.
 \tag{A.31}
\]
On ordinary $L^2$ and on $\mathcal H_{\rm ext}$,
\[
 \mathcal T_s\mathcal T_u=\mathcal T_u\mathcal T_s,\qquad
 \mathcal T_s e^{t\mathcal L}=e^{t\mathcal L}\mathcal T_s .
 \tag{A.32}
\]

\textit{Proof.} Write $\mathbf U,\mathbf T$ for the generators on the two auxiliary factors and $\mathbf J_{\rm a}=\mathbf U+\mathbf T$. The orthogonal spectral decomposition of $\mathbf J_{\rm a}^2$ gives $\mathscr R_{s,u}^2=I$ and $\mathscr R_{s,u}^\dagger=\mathscr R_{s,u}$. In particular $\mathscr R_{s,1/2}=F_s$ since the two eigenvalues established above, $s$ and $-s-1$, give $+1$ and $-1$ for $F_s$ on the coupled spin sectors $s+1/2$ and $s-1/2$, respectively. The Pauli product gives
\[
 q_s q_u F_{s,x}F_{u,x}
 =\tfrac14I+\mathbf U\cdot\mathbf T+
 \boldsymbol\sigma_x\cdot\left(\tfrac12\mathbf J_{\rm a}
                                  +i\mathbf U\times\mathbf T\right).
\]
The scalar term and $\mathbf J_{\rm a}$ commute with the involution. Reversing the factors changes the sign of the cross product. Now
\[
 [\mathbf J_{\rm a}^2,U^a]
 =2\sum_b[U^b,U^a]T^b=2i(\mathbf U\times\mathbf T)^a .
\]
The commutator has zero diagonal coupled-spin blocks, and the vector selection rule allows only neighboring spins on the remaining blocks. Their signs in $\mathscr R_{s,u}$ are opposite. This proves (A.31).

On a common interval write $U_s,U_u$ for the two rows, using distinct auxiliary labels even for equal spins. Factors at different physical sites on different auxiliaries commute, so the product can be ordered by site. Inserting $\mathscr R_{s,u}^2=I$ between sites and applying (A.31) gives $\mathscr R_{s,u}U_sU_u\mathscr R_{s,u}=U_uU_s$. For physical $X$, $D_{s,[a,b]}D_{u,[a,b]}X$ is the joint auxiliary trace of $(U_uU_s)^\dagger X(U_uU_s)$. The outside involutions disappear under that trace and the inner ones commute with $X$. The finite channels thus commute. Along an exhaustion, denoting them by $D_s^{(m)},D_u^{(m)}$, we have
\[
 \|D_s^{(m)}D_u^{(m)}X-\mathcal T_s\mathcal T_u X\|_2
 \le\|(D_u^{(m)}-\mathcal T_u)X\|_2+
    \|(D_s^{(m)}-\mathcal T_s)\mathcal T_u X\|_2\longrightarrow0 .
\]
This proves ordinary commutation, and the compatibility of extensive classes with finite products proves extensive commutation.

For the dynamics put $\phi(X)=U_{s,[a,b]}^\dagger XU_{s,[a,b]}$ and $\mathcal L_{[a,b]}=i[H_{[a,b]},\cdot]$, acting trivially on the auxiliary alone. From (A.21),
\[
 \mathcal L_{[a,b]}\phi(X)
 =\phi(\mathcal L_{[a,b]}X)
 -\frac{i}{2q_s}[F_a,\phi(X)]
 +\frac{i}{2q_s}\phi([F_b,X]).
 \tag{A.33}
\]
Indeed $U^\dagger H_{[a,b]}U=H_{[a,b]}+(F_a-\phi(F_b))/(2q_s)$. Take $a,b$ outside the support of a local physical $X$. The last term vanishes. In the middle term $\phi(X)=F_a C F_a$ with $C$ independent of site $a$. Then $[F_a,\phi(X)]=[C,F_a]$ and
\[
 \tau_s[C,F_a]=q_s^{-1}\sum_\gamma\sigma_a^\gamma\,\tau_s[C,T^\gamma]=0 .
 \tag{A.34}
\]
Cyclicity here is used only for matrices on the traced factor. With $x_a=\tau_s\phi(X)$ the right exterior bond commutes with $x_a$ by cancellation to the right of $X$. The missing left bond contributes $i[h_{a-1},x_a-x_{a+1}]$. Its ordinary norm is at most $2\|h_{a-1}\|_\infty\|x_a-x_{a+1}\|_2$, exponentially small as $a\to-\infty$ by (A.26). The extensive bound costs at most an additional $O(\sqrt{b-a+2})$ by (A.11) with $b$ fixed. Thus (A.33) gives $\mathcal L\mathcal T_s X=\mathcal T_s\mathcal L X$ by closedness in both spaces. For a general domain vector approximate in graph norm by the respective core from Proposition~A.1. Boundedness of $\mathcal T_s$ and closedness give domain inclusion and commutation. Differentiating $e^{-t\mathcal L}\mathcal T_s e^{t\mathcal L}$ on that domain now gives (A.32) by density. In particular the inverse also preserves the domain. $\square$

\subsubsection{Auxiliary magnetization at a cut}

\textbf{Proposition~A.7 (Bond primitive and its spatial norm).} For $\gamma\in\{x,y,z\}$ define
\[
 b_{s,x}^\gamma=\lim_{a\to-\infty}
   \tau_s\big(U_{s,[a,x]}^\dagger T^\gamma U_{s,[a,x]}\big),\qquad
 B_s^\gamma=[b_{s,0}^\gamma].
 \tag{A.35}
\]
The $b_{s,x}^\gamma$ are centered Hermitian densities supported in $(-\infty,x]$, form a spin vector, and obey $b_{s,x}^\gamma=\theta_x b_{s,0}^\gamma$. For $m\ge0$ let $P_m^{\rm loc}=\mathbb E_{[-m,0]}$. Then
\[
 \begin{aligned}
 P_m^{\rm loc}b_{s,0}^\gamma
 &=\tau_s(U_{s,[-m,0]}^\dagger T^\gamma U_{s,[-m,0]}),\\
 \|(I-P_m^{\rm loc})b_{s,0}^\gamma\|_2
 &\le\sqrt{c_s/3}\,e^{-(m+1)/(4q_s^2)} .
 \end{aligned}
 \tag{A.36}
\]
In ordinary $L^2$ and in the extensive space, respectively,
\[
 \mathcal L b_{s,x}^z=\mathcal T_s j_x^z-j_x^z,\qquad
 \mathcal L B_s^z=\mathcal T_sJ^z-J^z .
 \tag{A.37}
\]
For all $d\in\mathbb Z$,
\[
 \tau(b_{s,0}^z b_{s,d}^z)=\frac{c_s}{3}(1-q_s^{-2})^{|d|},\qquad
 \mathfrak N(b_{s,0}^z)^2=\|B_s^z\|_{*,0}^2
 =\frac{c_s}{3}(2q_s^2-1)\le Cs^4 .
 \tag{A.38}
\]

\textit{Proof.} Start the untraced process at the cut with $X_0=T^\gamma$. It lies entirely in rank one by the commutation relations, and $\tau_s(T^\gamma T^\delta)=c_s\delta_{\gamma\delta}/3$ by rotational invariance and the Casimir. Hence $M_0=\|T^\gamma\|_2^2=c_s/3$ in (A.23). The scalar limit argument in (A.26) proves existence, with $\|b_{s,x}^\gamma\|_2^2=c_s/3$ and $\|b_{s,x}^\gamma\|_\infty\le s$. Every finite untraced conjugation preserves the trace and Hermiticity, and simultaneous rotations commute with every $F$. Tracing out the auxiliary therefore gives the asserted transformation law. Translation just moves the cut. In restricting (A.35) to $[-m,0]$, the rows strictly to the left cancel under the joint trace over those sites and the auxiliary. This gives the first equation of (A.36). There are exactly $m+1$ fresh sites in $[-m,0]$. The squared tail equals the remaining positive-rank mass by (A.26), bounded by $(c_s/3)e^{-(m+1)/(2q_s^2)}$ by (A.23). This proves the second equation and graph convergence by (A.11).

To compute the derivative, fix $a\le x$, take $b=x+1$ in (A.33) and put
\[
 M=\sum_{y=a}^x S_y^z,\qquad
 B=U_{s,[a,x]}^\dagger T^z U_{s,[a,x]} .
\]
The last factor at $x+1$ commutes with $M$, and $U_{s,[a,x]}$ commutes with $M+T^z$. Consequently
\[
 \phi(M)=M+T^z-B,\qquad
 \mathcal L_{[a,x+1]}M=-j_x^z,\qquad
 [F_a,M+T^z]=[F_{x+1},M]=0 .
\]
Substitution into (A.33) gives
\[
 -j_x^z-\mathcal L_{[a,x+1]}B
 =-\phi(j_x^z)+\frac{i}{2q_s}[F_a,B].
\]
The last commutator has zero auxiliary trace by (A.34) since $B=F_a C F_a$ with $C$ independent of site $a$. Write $b^{(a)}=\tau_s B$. Restoring the full physical generator gives the exact finite-cut equation
\[
 \mathcal L b^{(a)}
 =D_{s,[a,x+1]}j_x^z-j_x^z+
     i[h_{a-1},b^{(a)}-b^{(a+1)}],
\]
where $b^{(x+1)}=0$. The right exterior bond is disjoint from $[a,x]$. The last term vanishes in both norms by (A.36) and (A.11), while (A.26) and the summable local increments give convergence of the current term in both norms. Taking the graph limit proves (A.37) on the individual bond and on extensive classes.

For $d\ge0$ use the same left endpoint $a$ for the two untraced conjugations in (A.35). The common conjugation by $U_{s,[a,0]}$ cancels in the joint trace inner product, leaving
\[
 (\tau_s\otimes\tau)
 \big(T^z U_{s,[1,d]}^\dagger T^z U_{s,[1,d]}\big)
\]
with the empty row equal to the identity. Trace the sites from $d$ down to $1$. Each trace extracts the physical identity coefficient of $\Gamma$, equal to $\lambda_1 T^z=(1-q_s^{-2})T^z$ on this input. Both original untraced expressions converge in $L^2$ to auxiliary scalars. Their limiting product pairing is therefore the physical pairing, giving (A.38) for $d\ge0$. Translation and trace cyclicity give the other sign.

Put $\rho=1-q_s^{-2}\in[0,1)$. The Fourier series of the correlation just computed is
\[
 \widehat G_b(p)=\frac{c_s}{3}\frac{1-\rho^2}{1-2\rho\cos p+\rho^2}.
\]
It attains its maximum at zero, also when $\rho=0$ and it is constant. Equations (A.7) and (A.10) give the common squared norm $(c_s/3)(1+\rho)/(1-\rho)$. Using $q_s\le2s$ and $c_s\le3s^2$ proves the bound. $\square$

\subsubsection{Truncation in the generator domain}

We give a quantitative form of (A.36) for repeated scattering. For a word
\[
 V=\mathcal T_{t_h}\cdots\mathcal T_{t_1}b_{u,0}^\gamma,\qquad
 h+1\le H,\quad u,t_j\le S,
\]
one has, uniformly in $m\ge0$,
\[
 \|(I-P_m^{\rm loc})V\|_2\le CH S^{3/2}\exp\left(-\frac m{16HS^2}\right).
 \tag{A.39}
\]
Indeed, let $w=\lfloor m/H\rfloor$. Truncate the starting density to $[-w,0]$ and after each successive map retain a further $w$ sites to the left. The starting error is bounded by (A.36) and the intermediate norms by $\sqrt{c_u/3}\le CS$. Each additional error is at most $CS^{3/2}e^{-w/(16S^2)}$ by (A.29), using the trivial norm bound when $w=0$. The final support lies in $[-m,0]$. Add the errors by isometry and use the best approximation property of the conditional expectation. Rounding costs at most $e^{1/(16S^2)}\le e^{1/4}$.

For any linear combination $C$ of these words with sum of absolute coefficients at most $A$, set $\lambda=1/(16HS^2)$ and $C_M=P_M^{\rm loc}C$. Then
\[
 \mathfrak N(C-C_M)+\mathfrak N(\mathcal L(C-C_M))
 \le C_{\rm abs} A H S^{3/2}\lambda^{-5/2}e^{-\lambda M/2}.
 \tag{A.40}
\]
Indeed $(P_{m+1}^{\rm loc}-P_m^{\rm loc})C$ is centered, supported in $[-m-1,0]$, and has norm at most the right side of (A.39) times $A$. Apply (A.11) to these increments for $m\ge M$. Extracting $e^{-\lambda M/2}$ leaves $\sum_{m\ge0}(m+4)^{3/2}e^{-\lambda m/2}\le C_{\rm abs}\lambda^{-5/2}$ by integral comparison for $0<\lambda\le1$. The series converges in both graph norms, so closedness identifies the derivative in (A.40). The supports of $C_M$ and $j_0^\gamma-\mathcal LC_M$ lie in $[-M-1,1]$. For a prescribed radius $R/10$ one may take $M=\lfloor R/20\rfloor$ for $R\ge20$. The extra site is necessary whenever $C_M$ acts nontrivially at $-M$ and $M\ge1$. Indeed the sole exterior term there is $i\sum_a S_{-M-1}^a[S_{-M}^a,C_M]$. Its vanishing would imply commutation with every matrix at $-M$ by linear independence of the three exterior letters. Applying the same spatial projection to all components preserves covariance, centering and Hermiticity.

\subsubsection{Finite representations and exact compression}

Place the cut between $-1$ and $0$. Let $\mathbf a=(a_1,\ldots,a_m)$ be a list of separately labeled auxiliary spins in order of introduction. Equal spins on distinct labels act on distinct factors. Let $\mathcal K_{\mathbf a}$ be the Hilbert space of matrices on the auxiliary factors and physical sites $0,1$ with the normalized Hilbert--Schmidt product. For $l\le-1$ set
\[
 Z_a(l)=U_{a,[l,-1]},\qquad
 Z_{\mathbf a}(l)=Z_{a_1}(l)\cdots Z_{a_m}(l),\qquad
 B_a=F_{a,1}F_{a,0}.
\]
We suppress the common left endpoint $l$ when no confusion can arise. The operator $B_a$ denotes a product on two sites, distinct from the extensive magnetization $B_s^\gamma$. Define $\iota_{\mathbf a}$ by the untraced limit
\[
 I_{\mathbf a}\otimes\iota_{\mathbf a}X
 =\lim_{l\to-\infty}Z_{\mathbf a}(l)^\dagger X Z_{\mathbf a}(l),
 \qquad X\in\mathcal K_{\mathbf a}.
 \tag{A.41}
\]
For the empty list this is the inclusion of the two-site space. For a new label of spin $s$ order the old factors as
\[
 \text{site }1,\quad \text{site }0,\quad a_m,\ldots,a_1 .
\]
Denote their spins in this order by $t_1,\ldots,t_M$, where $M=m+2$ and $t_1=t_2=1/2$. Define a unitary on the enlarged tensor product and a channel on $\mathcal K_{\mathbf a}$ by
\[
 W_s=\mathscr R_{s,t_M}\cdots\mathscr R_{s,t_1},\qquad
 \Phi_s(X)=\tau_s\big(W_s(X\otimes I_s)W_s^\dagger\big).
 \tag{A.42}
\]
Here $\tau_s$ traces only the new label. Since $W_s$ is unitary and normalized partial trace is contractive, $\|\Phi_s\|_{2\to2}\le1$.

For the two physical sites we henceforth use $\Pi_k$ with $k=0,1,2$ for the projections onto exactly $k$ nonidentity letters on those sites. These projections are distinguished from the coupled-spin projections in (A.31) by their physical action. Explicitly,
\[
 \begin{aligned}
 \Pi_0&=\mathsf e_0\mathsf e_1,\\
 \Pi_1&=(I-\mathsf e_0)\mathsf e_1+\mathsf e_0(I-\mathsf e_1),\\
 \Pi_2&=(I-\mathsf e_0)(I-\mathsf e_1).
 \end{aligned}
 \tag{A.43}
\]
They act by the same formulas on the finite matrix space and on physical $L^2$. In particular $\Pi_0 r=Q_2r$ for $r\in L^2((-\infty,1])$.

\textbf{Proposition~A.8 (Isometric representation and compression of powers).} The map $\iota_{\mathbf a}\colon\mathcal K_{\mathbf a}\to L^2((-\infty,1])$ is an isometry. For every integer $\ell\ge0$,
\[
 \displaystyle \iota_{\mathbf a}^\dagger\mathcal T_s^\ell\iota_{\mathbf a}
                    =\Phi_s^\ell .
 \tag{A.44}
\]
For $P\in\{I,\Pi_0,\Pi_1,\Pi_2\}$ one has
\[
 P\iota_{\mathbf a}=\iota_{\mathbf a}P,\qquad
 \iota_{\mathbf a}^\dagger P=P\iota_{\mathbf a}^\dagger .
 \tag{A.45}
\]
Each $P$ commutes with every exchange acting on auxiliary factors alone. In particular the same compression gives
\[
 (P\iota_{\mathbf a}Y,\mathcal T_s^\ell P\iota_{\mathbf a}X)_2
 =(PY,\Phi_s^\ell PX)_2 .
 \tag{A.46}
\]

\textit{Proof.} For a single row $Z_a(l)$ acting by $X\mapsto Z_a(l)^\dagger XZ_a(l)$, a local input may carry any operator on label $a$, and arbitrary other labels as spectators. After traversing the finite part of its support to the left of the cut, each further site carries the identity. Equations (A.23) and (A.26) give a strong limit on local inputs, scalar on $a$, with the full input norm. By density and isometry there is strong convergence on the joint $L^2$ space. If $A_l,B_l$ are two such conjugation maps with strong limits $A,B$, then
\[
 \|A_lB_lX-ABX\|_2\le\|(B_l-B)X\|_2+\|(A_l-A)BX\|_2 .
\]
This permits one common endpoint $l$ in every row. Induction gives (A.41), since subsequent rows leave each already eliminated label scalar. The limit has the input norm and is supported in $(-\infty,1]$. This proves isometry. For example the physical word $\mathcal T_{a_m}\cdots\mathcal T_{a_1}j_0^z$ is represented by
\[
 B_{a_m}^\dagger\cdots B_{a_1}^\dagger j_0^z B_{a_1}\cdots B_{a_m}.
 \tag{A.47}
\]
Indeed a full row is $B_a Z_a$, and $Z_a$ commutes with $B_{a'}$ for different labels. Moving the two-site factors together and taking the common limit gives (A.47).

For $\ell\ge1$ introduce fresh labels $\mathbf b=(b_1,\ldots,b_\ell)$ of spin $s$ in order of application. Put
\[
 R_v=\mathscr R_{b_v,a_m}\cdots\mathscr R_{b_v,a_1},
 \qquad R=R_1\cdots R_\ell .
\]
At a fixed left endpoint move $Z_{b_v}$ from the right of $Z_{\mathbf a}$ across $Z_{a_m},\ldots,Z_{a_1}$ by (A.31). Each exchange acts only on its two labels, so it passes the other rows. This gives
\[
 Z_{\mathbf a}Z_{b_v}=R_v Z_{b_v}Z_{\mathbf a}R_v^\dagger,\qquad
 Z_{\mathbf a}Z_{\mathbf b}=R Z_{\mathbf b} Z_{\mathbf a}R^\dagger .
 \tag{A.48}
\]
For the second identity use $[R_v,Z_{b_w}]=0$ for $v\ne w$ successively. The order among the $R_v$ is retained, since they share old labels. No two fresh rows are exchanged.

The finite conjugation yielding $\mathcal T_s^\ell\iota_{\mathbf a}X$ uses the ordered product
\[
 Z_{\mathbf a}B_{b_1}Z_{b_1}\cdots B_{b_\ell}Z_{b_\ell}
 =B_{b_1}\cdots B_{b_\ell}R Z_{\mathbf b}Z_{\mathbf a}R^\dagger .
\]
The limit on the left follows by the strong product argument above, since each fresh label initially carries the identity. On the right the outer conjugation by $R$ disappears in the scalar limit. Thus in the order $(\mathbf b,\mathbf a)$ the finite representative is
\[
 \begin{aligned}
 X'&=R^\dagger B_{b_\ell}^\dagger\cdots B_{b_1}^\dagger X
                 B_{b_1}\cdots B_{b_\ell}R\\
   &=W_\ell'\cdots W_1' X(W_1')^\dagger\cdots(W_\ell')^\dagger,
 \qquad W_v'=R_v^\dagger B_{b_v}^\dagger .
 \end{aligned}
 \tag{A.49}
\]
Here $[R_v,B_{b_w}]=0$ for $v\ne w$. In full,
\[
 W_v'=\mathscr R_{b_v,a_1}\cdots\mathscr R_{b_v,a_m}
                     F_{b_v,0}F_{b_v,1},
\]
which is exactly $W_s$ of (A.42) on the old factors and label $b_v$. This fixes both the site order and the direction of conjugation.

In this enlarged order $\iota_{\mathbf a}Y$ is represented by $Y$ with identities on all fresh labels, because $Z_{\mathbf b}$ commutes with $Y$. By isometry its pairing with the scattered input is $(Y,\tau_{\mathbf b}X')_2$. Only $W_1'$ involves $b_1$, so the first partial trace applies $\Phi_s$ once and passes the remaining conjugations. Tracing $b_2,\ldots,b_\ell$ in succession gives $\tau_{\mathbf b}X'=\Phi_s^\ell X$. Equality against all $Y$ proves (A.44), including $\ell=0$ by isometry.

Finally, each $\mathsf e_j$ for $j=0,1$ commutes with conjugation by $Z_{\mathbf a}(l)$, which is supported on auxiliary labels and sites strictly to the left of zero. This proves (A.45) by (A.43), passage to the limit and taking adjoints. Every purely auxiliary unitary acts on factors disjoint from both sites, so left and right multiplication by it commute with each $P$. This includes all $R_v$ and the exchanges implementing a change of auxiliary order. It also implies commutation with projections defined from auxiliary tensor ranks or their parities. The physical projections are invariant under joint rotations because the identity and traceless one-site spaces are invariant. Hence they also commute with the Casimir of the rotation action on any subset of factors, including subsets containing physical sites. Equation (A.46) follows from (A.44) and (A.45). The individual couplings to a physical site can change its occupation, so no commutation of $P$ with those couplings is used. $\square$

To put a finite sum of words in common coordinates, insert unused labels at the left of each list with identity factors in the input. The added rows then commute with the input and cancel. If two orders differ by one neighboring exchange, write $Z_{\mathbf a'}=U Z_{\mathbf a}U^\dagger$ with $U$ the corresponding auxiliary involution. Equation (A.41) gives
\[
 \iota_{\mathbf a'}X=\iota_{\mathbf a}(U^\dagger XU)
\]
because the outer conjugation fixes the auxiliary-scalar limit. Repeating the operation puts every word in the same order. The resulting changes of coordinates are unitary and preserve (A.43). The norm of the sum, and the norm of each of its physical projections, are therefore exactly the corresponding finite Hilbert--Schmidt norms.

\subsubsection{Consequences for averages of scattering maps}

For an integer $n\ge2$ define
\[
 \mathcal A_{s,n}=\frac1n\sum_{\ell=0}^{n-1}\mathcal T_s^\ell,\qquad
 b_{s,n}^{\rm av}=\frac1n\sum_{\ell=1}^{n-1}\sum_{v=0}^{\ell-1}
                         \mathcal T_s^v b_{s,0}^z .
\]
Equations (A.27), (A.32), (A.37) and (A.38) give, by telescoping,
\[
 \mathcal L b_{s,n}^{\rm av}=(\mathcal A_{s,n}-I)j_0^z,\qquad
 \mathfrak N(b_{s,n}^{\rm av})
 \le\frac{n-1}{2}\left(\frac{c_s}{3}(2q_s^2-1)\right)^{1/2}.
 \tag{A.50}
\]
For a list $s_1,\ldots,s_K$ put $\mathcal A_i=\mathcal A_{s_i,n}$ and start with $C^{(0)}=0$. With $C^{(i)}=\mathcal A_i C^{(i-1)}-b_{s_i,n}^{\rm av}$ one obtains the ordinary density identities and estimates
\[
 j_0^z-\mathcal L C^{(K)}=\mathcal A_1\cdots\mathcal A_Kj_0^z,\qquad
 \mathfrak N(C^{(K)})\le C_{\rm abs} n\sum_{i=1}^K s_i^2 .
 \tag{A.51}
\]
Indeed subtracting the derivative at step $i$ multiplies the preceding residual by $\mathcal A_i$. The averages commute and are contractions for $\mathfrak N$ by (A.27). In expanding $C^{(K)}$ each primitive contributes an absolute coefficient sum of $(n-1)/2$, and every subsequent average has coefficient sum one. Thus (A.40) applies with $A=K(n-1)/2$, $H=Kn$ and $S=\max_i s_i$, including the initial magnetization in the count of steps.

We give two estimates that distinguish the loss of a physical letter from the propagation of the resulting density. For $v$ supported in $(-\infty,1]$,
\[
 \begin{aligned}
 \|\Pi_1\mathcal A_{s,n}v\|_2
 &\le \|\mathcal A_{s,n}\Pi_1v\|_2+C_{\rm abs}(n/s)\|\Pi_2v\|_2,\\
 \|\Pi_0\mathcal A_{s,n}v\|_2
 &\le \|\mathcal A_{s,n}\Pi_0v\|_2+C_{\rm abs}(n/s)\|\Pi_1v\|_2
                              +C_{\rm abs}(n/s)^2\|\Pi_2v\|_2 .
 \end{aligned}
 \tag{A.52}
\]
In particular the average remains on the projected inputs in the first terms. To prove this, consider one fresh auxiliary traversing sites $1,0$ in that order. The later conjugations to the left commute with the physical projections and preserve the joint norm. For a physical Pauli input the expansion is
\[
 F(I_s\otimes\sigma^a)F
 =\frac{2T^a}{q^2}\otimes I+
   \sum_b\frac{(1/4-c_s)\delta_{ab}I+\{T^a,T^b\}}{q^2}
                  \otimes\sigma^b .
\]
This follows by multiplying the Pauli factors using
$\sigma^b\sigma^a\sigma^c=\delta_{ba}\sigma^c+\delta_{ac}\sigma^b-\delta_{bc}\sigma^a+i\epsilon_{bac}I$.
More generally the map from $X\otimes\sigma^a$ to the physical identity coefficient is $(M_a')^\dagger X$, the adjoint of (A.24), since conjugation by $F$ is self-adjoint. On auxiliary inputs of ranks at most two this map has norm at most $C_{\rm abs}/s$. Indeed $\|C_a\|_{2\to2}\le2s$, the outgoing ranks are at most three, and $D^2$ is bounded by $12$ on these ranks. Cauchy--Schwarz over the three letters changes only the absolute constant. The estimate holds with arbitrary spectators.

It suffices by density and contractivity to check the estimates on local $v$. The auxiliary starts at rank zero. After site $1$ its rank is at most two by the expansion, since products of two vector components belong to the image of $V_1\otimes V_1$ under multiplication. Losing the letter at site $1$ costs $C_{\rm abs}/s$ in norm and leaves rank one. Losing the letter at site $0$ costs another $C_{\rm abs}/s$ on that part. Thus one step from $\Pi_2$ to $\Pi_0$ has norm at most $C_{\rm abs}/s^2$. A step from $\Pi_2$ to $\Pi_1$ or from $\Pi_1$ to $\Pi_0$ costs at most $C_{\rm abs}/s$, by separating which occupied site loses its letter. The $\Pi_0$ subspace on this half-line is invariant by forward propagation. Starting from $\Pi_2v$, after $j$ steps the $\Pi_1$ norm is therefore at most $C_{\rm abs}j\|\Pi_2v\|_2/s$ by induction and unitarity. The increment in the upper bound for the $\Pi_0$ norm is at most $C_{\rm abs}(1+j)\|\Pi_2v\|_2/s^2$. Starting from $\Pi_1v$, the $\Pi_0$ norm after $j$ steps is at most $C_{\rm abs}j\|\Pi_1v\|_2/s$, since all components still outside $\Pi_0$ have total norm at most $\|\Pi_1v\|_2$. Summing these bounds and averaging the powers proves (A.52).

Finally let $H$ be a positive integer and $U$ any convex combination of forward words of length at most $H$ with spins bounded by $S$. For $v\in L^2((-\infty,1])$, $w\ge1$ and integers $d\ge2+Hw$,
\[
 \|Q_d Uv\|_2\le\|\Pi_0v\|_2+
 H\sqrt{2S}\,e^{-w/(16S^2)}\|v\|_2 .
 \tag{A.53}
\]
For a unit test $Y$ in the range of $Q_d$, apply (A.30) to $U^\dagger Y$ with $y=1-d$. Its projection onto $(-\infty,1-d+Hw]$ has norm at most one and support to the left of site zero. Pairing that projection with $v$ pairs it with $\mathsf e_0\mathsf e_1v=\Pi_0v$. The discarded part gives the second term of (A.53). Taking the supremum proves the estimate. In particular earlier averages in (A.51) may be moved to the test while leaving the later averages on the input.

For integer $w\ge1$, $L_*=Hw$ and $r=Uj_0^z$, apply (A.53) with width $kw$ at the start of each interval $[2+kL_*,2+(k+1)L_*)$, $k\ge1$. Since $\Pi_0j_0^z=0$ and $\tau(r)=0$, (A.12) yields
\[
 \sum_{d\ge 2+L_*}\|\Delta_dr\|_2
 \le\sqrt{L_*}\,H\sqrt{2S}\,\|j_0^z\|_2
       \frac{e^{-w/(16S^2)}}{1-e^{-w/(16S^2)}} .
 \tag{A.54}
\]
The increasing width makes the error summable over the entire half-line. This last estimate holds for arbitrary finite mixtures, independently of the number of words.

\section{Exact KPZ Superdiffusion Exponent $z=3/2$ and Quantitative Sub-Power Envelope for Spin-$1/2$ XXX}
\label{app:xxx-tracial}

At infinite temperature and zero field the isotropic chain satisfies
\[
 D_0^{\rm raw}(\eta)=\eta^{-1/3+o(1)},\qquad
 \mu_0([-r,r])=r^{2/3+o(1)},\qquad
 \Sigma^2(t)=t^{4/3+o(1)}.
\]
Here $\eta,r\downarrow0$ and $t\to\infty$. The last assertion holds pointwise in time. In particular, the dynamical exponent defined by the second moment is $3/2$. We prove the zero-field bounds of Theorem~\ref{thm:xxx-tracial} for the conductivity, spectral mass and pointwise mean-square displacement (MSD). Appendix~C treats the domain-wall response and uniform bias. The three bounds share the envelope
\[
 \mathcal G(L)=2\sqrt2\,\sqrt{L(\log L+\log\log L+C_0)}.
\]
The proof constructs an approximate primitive of the current with an error estimate uniform in spatial momentum. The primitive gives the upper bound directly. For the lower bound we use it twice, once at each endpoint of a quadratic charge. A mixed difference of the cutoff cancels the terms in which the current would otherwise remain uncorrected.

\subsection{Interaction-picture spherical-harmonic compression with linear rank growth}

\textbf{Hilbert spaces and dynamics.} Throughout, $c,C$ in estimates are positive absolute constants whose values may change from line to line. Write $\tau$ for the product of normalized single-site traces, $\theta_x$ for translation by $x$, and $\langle U,V\rangle_2=\tau(U^\dagger V)$. All auxiliary traces are normalized as well. We use
\[
 S_x^\alpha=\tfrac12\sigma_x^\alpha,\qquad
 h_x^\Delta=S_x^xS_{x+1}^x+S_x^yS_{x+1}^y+\Delta S_x^zS_{x+1}^z,\qquad
 H_\Delta=\sum_x h_x^\Delta,\qquad
 \mathcal L_\Delta X=i[H_\Delta,X].
\]
Throughout the proof $h_x=h_x^1=\mathbf S_x\cdot\mathbf S_{x+1}$ and $\mathcal L=\mathcal L_1$. With $\epsilon_{xyz}=1$, the spin commutators give
\[
 \mathbf j_x=\mathbf S_x\times\mathbf S_{x+1},\qquad
 j_x^z=S_x^xS_{x+1}^y-S_x^yS_{x+1}^x,\qquad
 \mathcal L\mathbf S_x=\mathbf j_{x-1}-\mathbf j_x .
\]
Indeed the two incident bonds contribute $\mathbf j_{x-1}$ and $-\mathbf j_x$, respectively. The $z$ equation holds for every $\Delta$ since the anisotropy term commutes with $S_x^z$.

For centered local densities define the extensive space by factoring out the null space and completing in
\[
 ([U],[V])_{*,0}=\sum_{y\in\mathbb Z}\tau(U^\dagger\theta_yV).
\]
The bracket denotes the translation sum. The form is the limit of the inner products of the sums over $m$ successive translates divided by $\sqrt m$ on each side. Equivalently, nonempty products of Pauli letters on distinct sites, taken once per translation orbit, form an orthonormal basis. Thus $[\theta_x U]=[U]$, $J^z=[j_0^z]$, $\|J^z\|_{*,0}^2=2/16=1/8$ and $\chi_0=\|[S_0^z]\|_{*,0}^2=1/4$. We abbreviate $j_0^z$ to $j_0$ in single-component estimates. Define
\[
 \mathfrak N(v)=\sup_{0\ne a\in c_{00}(\mathbb Z)}
 \frac{\|\sum_x a_x\theta_x v\|_2}{\|a\|_{\ell^2}},
 \qquad \mathfrak N(\mathbf v)=\max_\alpha\mathfrak N(v^\alpha).
 \tag{B.1}
\]
Complex coefficients are allowed. For a centered density on an interval of $m$ sites,
\[
 \|[v]\|_{*,0}\le\mathfrak N(v)\le\sqrt{2m-1}\|v\|_2,\qquad
 \mathfrak N(\mathcal Lv)\le C(m+2)^{3/2}\|v\|_2 .
 \tag{B.2}
\]
Indeed translates at distances at least $m$ are orthogonal, and $\sum_x|a_x a_{x+d}|\le\|a\|_2^2$. At most $m+1$ commutators occur, each of norm at most $2\|h_0\|_\infty\|v\|_2$, with output in an interval of $m+2$ sites. These estimates also define brackets on limits of local densities in $\mathfrak N$.

We record the domain justification for the two uses of $\mathcal L$. For an interval $I$ write $U_I(t)$ for the dynamics of its internal bonds. If $X$ is supported in $I\subset\Lambda$, Duhamel's identity reads
\[
 U_\Lambda(t)X=U_I(t)X+
 \int_0^t U_\Lambda(t-u)(\mathcal L_\Lambda-\mathcal L_I)U_I(u)X\,du .
\]
Only the two boundary bonds contribute in the integrand. Iterate with $I$ enlarged by the one site of the selected bond. The sum of norms at depth $k$, including the version with the last evolution left exact, is bounded by
$\|X\|_2(4\|h_0\|_\infty |t|)^k/k!$. The same bound holds in operator norm with $\|X\|_\infty$. Each completed term has support enlarged by at most $k$ sites and is centered for centered $X$. The expansion stabilizes at each fixed depth as $\Lambda$ increases. It gives the infinite-volume group $U(t)$ in ordinary $L^2$ by strong convergence of unitaries at both $t$ and $-t$, and it commutes with translations. By (B.2) the expansion converges also in the extensive norm and both generator graph norms, locally uniformly in $t$. The extensive group preserves inner products by translation covariance and tracial invariance. Indeed the double expansion of a correlation sum is absolutely convergent, since two terms of depths $k,l$ overlap for only $O(1+k+l)$ shifts for fixed initial supports. The same argument allows any fixed polynomial weight in the shift. The group law passes to the brackets by applying the expansion twice, with factorial bounds at both times. These groups are strongly continuous by density, with derivative $\mathcal L$ on local vectors by the integral equation. Local vectors form a core in each space. To see this, the closure of the local graph contains $(U(t)X,\mathcal LU(t)X)$ by the expansion and closedness of the group generator. Integrating these pairs against $e^{-t}$ over $t\ge0$ gives a graph vector mapped to $X$ by $1-\mathcal L$. The inverse $(1-\mathcal L)^{-1}$ maps the Hilbert space continuously into the generator domain with its graph norm, by the spectral theorem. Density of the local $X$ now gives the core assertion.

\textbf{Lemma~B.1 (scattering and the bond primitive).} Let $s\in\{\tfrac12,1,\tfrac32,\ldots\}$, let $\mathbf T$ act in the spin-$s$ representation $V_s$, and put
\[
 q_s=s+\tfrac12,\quad c_s=s(s+1),\quad
 F_{s,x}=\frac{\tfrac12+\boldsymbol\sigma_x\cdot\mathbf T}{q_s},
 \qquad U_{s,[a,b]}=F_{s,b}\cdots F_{s,a}.
\]
For local $X$ the following limits exist in ordinary $L^2$.
\[
 \mathcal T_s X=\lim_{a\to-\infty,\,b\to\infty}
 \tau_s(U_{s,[a,b]}^\dagger XU_{s,[a,b]}),\qquad
 b_{s,x}^\alpha=\lim_{a\to-\infty}\tau_s(U_{s,[a,x]}^\dagger T^\alpha U_{s,[a,x]}).
\]
The maps $\mathcal T_s$ are commuting, translation-covariant unitaries preserving the trace, adjoints and rotations. They commute with $\mathcal L$ on its domain. Forward scattering preserves a right support bound and the adjoint preserves a left support bound. For $Y$ supported in $(-\infty,y]$,
\[
 \|(I-\mathbb E_{(-\infty,y+w]})\mathcal T_s^\dagger Y\|_2
 \le\sqrt{2s}\,e^{-w/(4q_s^2)}\|Y\|_2,\qquad w\in\mathbb Z_{\ge0},
 \tag{B.3}
\]
where $\mathbb E_I$ retains the sites in $I$. The reflected estimate holds for $\mathcal T_s$ on $[y,\infty)$. Moreover
\[
 \mathcal L b_{s,x}^\alpha=\mathcal T_s j_x^\alpha-j_x^\alpha,\qquad
 \tau(b_{s,0}^z b_{s,d}^z)=\frac{c_s}{3}(1-q_s^{-2})^{|d|}.
 \tag{B.4}
\]

\textit{Proof.} Suppress $s$ in $q,c,F$. The identity $(\boldsymbol\sigma\cdot\mathbf T)^2=c-\boldsymbol\sigma\cdot\mathbf T$ makes $F$ a self-adjoint unitary. It commutes with the joint spin. Write $L_A,R_A$ for left and right multiplication, $\mathbf D=L_{\mathbf T}-R_{\mathbf T}$ and $\mathbf C_T=L_{\mathbf T}+R_{\mathbf T}$. Rank $\ell$ means the eigenspace of the adjoint Casimir $\mathbf D^2$ with eigenvalue $\ell(\ell+1)$. We use the elementary angular momentum rule $V_u\otimes V_v=\bigoplus_{k=|u-v|}^{u+v}V_k$ in unit steps, which follows by multiplying the weight sums $\sum_{m=-u}^u z^m$ and $\sum_{m=-v}^v z^m$ and collecting the nested weight intervals. In particular $\operatorname{End}(V_s)$ has one copy of each rank $0,\ldots,2s$, and a vector operator changes rank by at most one.

At a new identity site the map $\Gamma X=F(I\otimes X)F$ has identity coefficient $1-\mathbf D^2/(2q^2)$ acting on $X$. Its Pauli coefficients are the maps
\[
 M_a=q^{-2}\left(\tfrac12 C_T^a-\tfrac14[\mathbf D^2,C_T^a]\right).
 \tag{B.5}
\]
Indeed expansion gives $q^2M_a X=\{T^a,X\}/2+i\sum_{bc}\epsilon_{bca}T^bXT^c$, and $\mathbf D^2=2c-2\sum_b L_{T^b}R_{T^b}$. The vector $\mathbf C_T$ has zero diagonal rank blocks, since $\mathbf D\cdot\mathbf C_T=0$ and a diagonal vector on a nonzero rank is proportional to $\mathbf D$ by multiplicity one. Its squared transition weights, summed over the three components on a unit rank-$\ell$ input, are
\[
 w_\ell^-=\frac{\ell(4q^2-\ell^2)}{2\ell+1},\qquad
 w_\ell^+=\frac{(\ell+1)(4q^2-(\ell+1)^2)}{2\ell+1}.
\]
In fact $w_0^-=0$, $w_\ell^-+w_\ell^+=4c-\ell(\ell+1)$ by $\mathbf C_T^2=4c-\mathbf D^2$, and self-adjointness gives $(2\ell+1)w_\ell^+=(2\ell+3)w_{\ell+1}^-$. These relations determine the displayed solution.

The identity branch of $\Gamma$ has amplitude $\lambda_\ell=1-\ell(\ell+1)/(2q^2)$. On the descending and ascending branches $q^2 M_a$ has coefficients $(\ell+1)/2$ and $-\ell/2$ times the corresponding blocks of $C_T^a$. Thus the squared masses move with probabilities
\[
 p_\ell^-=\frac{(\ell+1)^2 w_\ell^-}{4q^4},\qquad
 p_\ell^+=\frac{\ell^2 w_\ell^+}{4q^4},\qquad p_\ell^0=\lambda_\ell^2.
\]
The recursion is exact for mixed ranks. For each output rank projection $P_k$, $\Gamma^\dagger(I\otimes P_k)\Gamma$ commutes with rotations, hence is scalar on every input rank, tensored with the identity on arbitrary spectator factors. The same reasoning applies on restricting to the identity or nonidentity physical output. Subtraction gives
\[
 p_\ell^--p_\ell^+
 =\frac{\ell(\ell+1)(4q^2+\ell(\ell+1))}{4q^4(2\ell+1)}
 \ge\frac{\ell}{2q^2}.
\]
Consequently the first moment of rank in the squared masses decreases by a factor at most $1-1/(2q^2)$ at each new site. Its initial value is at most $2s\|Y\|_2^2$. After $w$ sites the nonscalar auxiliary norm is bounded by the right side of (B.3).

The scalar part is fixed by all further conjugations. The remaining part retains its joint norm under these conjugations. This proves the Cauchy property of the untraced evolution and shows that its limit is auxiliary scalar with the original joint norm. Tracing out the new exterior sites together with the auxiliary recovers the scalar coefficient at the cut by cyclicity of that joint trace. The norm left outside the cut is therefore exactly the nonscalar norm there. The forward conjugation starts at the right and proceeds to the left. Its finite-channel adjoint has the opposite order by cyclicity, and the same new-site calculation applies. Both limits are isometries and are mutual adjoints, hence unitary. Approximation by local inputs proves (B.3) on the half-line. Starting instead at rank one with $T^\alpha$ gives
\[
 \|(I-\mathbb E_{[-m,0]})b_{s,0}^\alpha\|_2
 \le\sqrt{c_s/3}\,e^{-(m+1)/(4q_s^2)}.
 \tag{B.6}
\]
The norm of $b_{s,0}^\alpha$ is $\sqrt{c_s/3}$. Tracing the $d$ rightmost sites of $b_{s,d}^\alpha$ for $d\ge0$ multiplies $T^\alpha$ by $\lambda_1^d$ before the common evolution. This proves the covariance in (B.4).

For two auxiliaries $\mathbf U,\mathbf T$ of spins $s,t$, set
\[
 \mathscr R_{s,t}=\sum_l(-1)^{s+t-l}\mathcal P_l,
\]
where $\mathcal P_l$ projects onto joint spin $l$. Then
\[
 \mathscr R_{s,t}F_{s,x}F_{t,x}\mathscr R_{s,t}=F_{t,x}F_{s,x}.
 \tag{B.7}
\]
In the Pauli product only $i\boldsymbol\sigma_x\cdot(\mathbf U\times\mathbf T)$ changes sign under reversal. The identity $2i(\mathbf U\times\mathbf T)^a=[(\mathbf U+\mathbf T)^2,U^a]$ removes the diagonal blocks, and the vector selection rule leaves only adjacent spins, on which the signs are opposite. Grouping the two rows by physical site proves the exchange on any common interval. The outside intertwiners disappear under the joint auxiliary trace. Finite channels are contractions, so the equality of their products passes to the strong limits, proving commutation.

Finally, let $U=U_{s,[a,b]}$ and $\phi(X)=U^\dagger XU$. Writing $h_x$ as half the physical swap minus $I/4$ gives
\[
 [h_x,F_{x+1}F_x]=(F_{x+1}-F_x)/(2q),\qquad
 [H_{1,[a,b]},U]=(UF_a-F_bU)/(2q).
\]
For the first equality use $[{\rm swap},\boldsymbol\sigma_x]=i\boldsymbol\sigma_x\times\boldsymbol\sigma_{x+1}$ and the Pauli product. The second is the sum of the adjacent differences. Thus for the internal generator
\[
 \mathcal L_{[a,b]}\phi(X)=\phi(\mathcal L_{[a,b]}X)
 -\frac i{2q}[F_a,\phi(X)]+\frac i{2q}\phi([F_b,X]).
 \tag{B.8}
\]
If $X$ is interior, the right boundary term vanishes and $\phi(X)=F_a YF_a$ with $Y$ independent of physical site $a$. Then $\tau_s[F_a,\phi(X)]=\tau_s[Y,F_a]=0$ by auxiliary cyclicity. For $b=x+1$ take $X=\sum_{y=a}^x S_y^\alpha$. Here $\mathcal L_{[a,b]}X=-j_x^\alpha$ and $\phi(X)=X+T^\alpha-B$ with $B=U_{s,[a,x]}^\dagger T^\alpha U_{s,[a,x]}$. Since $[F_a,X+T^\alpha]=0$, (B.8) gives
$\mathcal L_{[a,b]}B=\phi(j_x^\alpha)-j_x^\alpha-i[F_a,B]/(2q)$. Again the last commutator has zero auxiliary trace. In both applications the omitted exterior bond at the left has commutator bounded by a constant times the norm of the part depending on site $a$, exponentially small by the new-site estimate. The right exterior bond is disjoint for the primitive and for interior $X$ with $b$ beyond its support. Closedness now proves (B.4) and commutation on local inputs. The core property extends commutation to the domain. $\square$

\textbf{Lemma~B.2 (compression at a cut).} Work on $L^2((-\infty,1])$. Let $\mathbb E_x$ with a single site subscript denote the normalized trace \textit{over} site $x$ with the identity reinserted. Write
\[
 \Pi_2=(I-\mathbb E_0)(I-\mathbb E_1),\quad
 \Pi_1=(I-\mathbb E_0)\mathbb E_1+\mathbb E_0(I-\mathbb E_1),\quad
 \Pi_0=\mathbb E_0\mathbb E_1.
\]
These projections count the occupied sites of the bond $(0,1)$. For a list $\mathbf a=(a_1,\ldots,a_m)$ of distinct auxiliary labels in creation order, write the same letters for their spins when no confusion is possible. Set $B_t=F_{t,1}F_{t,0}$ and $\mathscr B_t(Y)=B_t^\dagger(Y\otimes I_t)B_t$. There is an isometry $\iota_{\mathbf a}$ from the operator space of the bond and the labels into the half-line such that
\[
 \mathcal T_s\iota_{\mathbf a}(X)=\iota_{(\mathbf a,s)}(\mathscr B_s X),
 \qquad P\iota_{\mathbf a}(X)=\iota_{\mathbf a}(PX)
 \quad(P=I,\Pi_0,\Pi_1,\Pi_2).
\]
In the order
\[
 (1,0,a_m,\ldots,a_1),\qquad (t_1,\ldots,t_M)=(\tfrac12,\tfrac12,a_m,\ldots,a_1),\quad M=m+2,
\]
define $W=\mathscr R_{s,t_M}\cdots\mathscr R_{s,t_1}$ with $\mathscr R_{s,1/2}=F_s$ on a physical site, and $\Phi(X)=\tau_s(W(X\otimes I_s)W^\dagger)$. Then
\[
 \iota_{\mathbf a}^\dagger\mathcal T_s^\ell\iota_{\mathbf a}=\Phi^\ell
 \quad(\ell\ge0).
 \tag{B.9}
\]

\textit{Proof.} For $l<0$ put $Z_t=U_{t,[l,-1]}$, $Z_{\mathbf a}=Z_{a_1}\cdots Z_{a_m}$. Take the joint limit of $Z_{\mathbf a}^\dagger X Z_{\mathbf a}$ as $l\to-\infty$. The proof of Lemma~B.1 applies successively, allowing arbitrary spectator factors. At each step a convergent input may be replaced by its limit by isometry, then approximated by local inputs. This proves scalarization in every label and the isometry for any fixed finite list. The $Z$ factors avoid the bond. Appending a row acts on the bond first, giving both intertwining identities.

An unused label at the beginning of the list can be filled by the identity without changing the image. Exchanging neighbors in the list changes coordinates by conjugation with (B.7), a unitary on the old operator space. Thus all orders have the same image, and the coordinate changes are unique by injectivity. To move the appended label to the beginning one conjugates $\mathscr B_s X$ successively by $\mathscr R_{s,a_m},\ldots,\mathscr R_{s,a_1}$. The resulting conjugating matrix is $W$, since $B_s^\dagger=F_{s,0}F_{s,1}$. The adjoint of filling this first label by the identity is its normalized trace. For several appended rows move each past the original list only, stopping immediately after the preceding new labels. Subsequent conjugations leave every preceding new label alone, so their traces can be taken successively. This proves (B.9) on the entire old space. In particular order changes intertwine both compressions and their adjoints, and commute with $P$. $\square$

\textbf{Ranks and parity of the inputs.} Write $\mathbf J_j=\operatorname{ad}_{\mathbf T_j}$, $\mathbf J_{\le k}=\sum_{j\le k}\mathbf J_j$. The prefix Casimirs $\mathbf J_{\le k}^2$ commute. In the indicated order the vector
\[
 X=P\mathscr B_{a_m}\cdots\mathscr B_{a_1}j_0
 \tag{B.10}
\]
has total rank one and every prefix rank at most two, with the zero vector admitted. Indeed the full construction intertwines rotations. For a prefix consisting of the bond and the last $k$ created auxiliaries, the last $k$ maps intertwine rotations of the input bond with rotations of precisely this prefix. The input bond has rank at most two, even with arbitrary earlier spectators. The first site alone has rank at most one. Each $\mathbb E_x$ commutes with every $\mathbf J_j$, so these conclusions hold also for the double trace $\Pi_0$. In particular the total rank may be carried entirely by the auxiliaries.

On a spin-$v$ factor use the linear transpose $\vartheta_v X=e^{-i\pi T^y}X^{\mathsf T}e^{i\pi T^y}$ in the standard weight basis. This is an isometric involution reversing products and sending $T^a$ to $-T^a$. It commutes with adjoint rotations and has sign $(-1)^\ell$ on rank $\ell$, as seen on $(T^+)^\ell$ with $T^+=T^x+iT^y$. We call the negative eigenspace odd. For the just created auxiliary,
\[
 \|\mathbf1_{\rm odd}\mathscr B_v Y\|_2\le(C/v)\|Y\|_2 .
\]
Indeed among at most $4^4$ terms in the four $F$ factors those with a scalar entry have a factor $1/(2q_v)$. In the other terms transposition of the auxiliary reverses four factors $T^a/q_v$, each of norm at most one. Reordering takes at most six commutators of norm at most $1/q_v$. The same estimate holds with spectators. Projections on earlier auxiliary parities commute with all later creations. For the component $X_z$ with exactly $z$ odd auxiliaries, summing the squared bounds for prescribed subsets therefore gives, with $S_-=\sum_{j\ge3}t_j^{-2}$,
\[
 \|X_z\|_2\le\frac{(C\sqrt{S_-})^z}{\sqrt{z!}}\|j_0\|_2,\qquad
 \sum_z e^{z/2}\|X_z\|_2\le\sqrt2\,e^{CS_-}\|j_0\|_2 .
 \tag{B.11}
\]
The last inequality is Cauchy--Schwarz with factors $2^{-z/2}$. Both estimates apply to any selected final segment of creations, using only its labels in $S_-$ and the norm before that segment on the right. The norm here is taken before the physical projection. We shall use the rank and parity assertions in creation order before changing coordinates.

\textbf{Lemma~B.3 (quantitative spherical compression).} Suppose the old input $X$ has total rank one and prefix ranks at most $d\ge1$. Let $X_z$ denote its sectors with $z$ odd auxiliary factors. For $1\le h\le r$, $q=q_s\ge C(\max_j t_j+d+r+1)$ put
\[
 \Omega_r=C\left(\frac{(d+r+1)^2 M}{q}
 +\frac{(d+r+1)^{3/2}}q\sqrt{\sum_j t_j^2}\right).
 \tag{B.12}
\]
For either $\Psi=\Phi$ or $\Psi=\Phi^\dagger$,
\[
 \|(\Psi+I/3)^h X\|_2
 \le C\left(\sum_{p=h}^{r-1}\Omega_r^p+\sqrt M\,\Omega_r^r\right)
 \sum_z e^{z/2}\|X_z\|_2 .
 \tag{B.13}
\]
In particular (B.11) applies for all four choices of $P$ in (B.10). In the adjoint expansion a positive-degree insertion at position $j$ acts only on the new auxiliary and the prefix through $j$. After cumulative degree $p$ the retained terms have old prefix ranks at most $d+12p$ and new spherical degree at most $2+12p$.

\textit{Proof.} We give the representation, the local estimates and the summation separately.

\textbf{The exact spherical representation.} Identify $\operatorname{End}(V_s)$ equivariantly and isometrically with $\bigoplus_{\ell=0}^{2s}\mathcal Y_\ell\subset L^2(S^2,d\Omega/(4\pi))$, mapping the identity to $1$. Here $\mathcal Y_\ell$ consists of the restrictions of harmonic homogeneous polynomials of degree $\ell$. These have dimension $2\ell+1$ by harmonic decomposition and carry spin $\ell$ by the highest weight $(n_x+i n_y)^\ell$. Write $\mathbf U$ for the new spin, $\mathbf D=\operatorname{ad}_{\mathbf U}=-i\mathbf n\times\nabla$ and $N_a$ for multiplication by $n_a$. With $P_\ell$ the spherical projections, one can choose phases so that for $|k-\ell|=1$ in the finite range
\[
 P_k\frac{L_{U^a}+R_{U^a}}{2q}P_\ell
 =\sqrt{1-\frac{\max(k,\ell)^2}{4q^2}}\,P_kN_aP_\ell .
 \tag{B.14}
\]
All other blocks vanish. Indeed coordinate multiplication is an odd vector, with descending and ascending squared weights $\ell/(2\ell+1)$ and $(\ell+1)/(2\ell+1)$. They follow from the same trace recurrence as for $w_\ell^\pm$, with sum one by $\sum_aN_a^2=I$. Comparing the weights in Lemma~B.1 fixes the modulus on each multiplicity-one edge. Self-adjointness fixes the reverse edge and the phases can be chosen consecutively.

For $z=1/q$ the left and right multiplications divided by $q$ thus have the expansions
\[
 S_a^\pm(z)=\sum_{m\ge0}\binom{1/2}{m}
 \frac{(-1)^m z^{2m}}{16^m}
 \operatorname{ad}_{\mathbf D^2}^{2m}(N_a)\ \pm\ \tfrac z2 D_a .
 \tag{B.15}
\]
This identity on low degrees follows from $(k(k+1)-\ell(\ell+1))^2=4\max(k,\ell)^2$ on adjacent degrees. We use its analytic continuation only on the finite invariant spaces specified below. All comparison rotations use the \textbf{full} sphere. Compression of the three coordinates to the finite harmonic space could destroy commutativity at its boundary.

On the new spin and site $j$ of spin $v=t_j$ define
\[
 D_j^{\rm sp}=\sqrt{q^2+v(v+1)+2\mathbf U\cdot\mathbf T_j}-q,\qquad
 G_j=\operatorname{ad}_{D_j^{\rm sp}} .
\]
The eigenvalue of $D_j^{\rm sp}$ on joint spin $l$ is $l-s$. Thus $\mathcal U_j=e^{i\pi G_j}$ is conjugation by $\mathscr R_{s,v}$, since the scalar phase and the choice of sign of the exponent disappear in conjugation. Extend $G_j$ by zero on the orthogonal complement of the finite harmonic space. This gives exact unitaries on the full space agreeing with the physical ones on the finite subspace. The new auxiliary trace is projection onto constants.

Set $H_j^0=\mathbf N\cdot\mathbf J_j$, $R_j(w)=e^{iwH_j^0}$, $R_j=R_j(\pi)$. The $H_j^0$ commute with one another. With $R_{<j}=\prod_{k<j}R_k$ and $R_{\rm all}=\prod_k R_k$, define
\[
 A_j(w)=R_{<j}e^{iwG_j}e^{-iwH_j^0}R_{<j}^\dagger,\quad
 B_j(w)=R_{<j}R_j(w)(G_j-H_j^0)R_j(w)^\dagger R_{<j}^\dagger .
\]
Direct multiplication and differentiation give the identities for the adjoint compression
\[
 \mathcal U_1\cdots\mathcal U_M
 =A_1(\pi)\cdots A_M(\pi)R_{\rm all},\qquad
 A_j'(w)=i A_j(w)B_j(w).
 \tag{B.16}
\]
For the forward compression replace $R_{<j}$ by $R_{>j}=\prod_{k>j}R_k$ in both definitions. Then $\mathcal U_M\cdots\mathcal U_1=A_M(\pi)\cdots A_1(\pi)R_{\rm all}$ with the same differential equation. These identities are on the full sphere, and the products on the left preserve the exact finite subspace.

\textbf{Local analyticity.} For $v=t_j$ put $\mathbf T_{j,+}=L_{\mathbf T_j}$, $\mathbf T_{j,-}=R_{\mathbf T_j}$ and define
\[
 X_\pm=z^2v(v+1)I+2z\,\mathbf S^\pm(z)\cdot\mathbf T_{j,\pm},\qquad
 Z=\tfrac12(\sqrt{I+X_+}+\sqrt{I+X_-}-2I).
\]
An analytic expression for $G_j$ at $z=1/q$ on the incoming degrees is
\[
 G(z)=(I+Z)^{-1}
 \left(\mathbf S^+(z)\cdot\mathbf J_j+z\,R_{\mathbf T_j}\cdot\mathbf D\right).
 \tag{B.17}
\]
Indeed subtract the left and right multiplication versions of the squared equation for $q+D_j^{\rm sp}$ and factor the difference of their commuting squares. The constant term is $H_j^0$.

Suppose the ranks before an insertion are bounded by $B\ge2$. The individual rank at $j$ is at most $2B$ by coupling consecutive prefixes. The suffix rank is at most $2B$ by coupling the prefix with the total. Undoing $R_{<j}R_j(w)$, or $R_{>j}R_j(w)$, preserves the ranks of the two rotated groups and raises the spherical degree to at most $9B$. Indeed in rank $k$ the rotation matrix is a restriction of the $k$-fold tensor power of the three-dimensional rotation, whose entries have degree at most two in $\mathbf n$ by Rodrigues' formula.

For the local joint generator $\mathbf Q=\mathbf D+\mathbf J_j$ take the subspace of joint ranks at most $9B+2v$. Its spherical degrees are at most $9B+4v$ by the triangle rule. Each dot product in (B.17) and $X_\pm$ is a scalar under $\mathbf Q$, hence preserves this finite space. This invariance includes arbitrarily long products. On $|z|\le c/(v+B)$, (B.14)--(B.15) give bounded maps $S_a^\pm$ from these degrees into the adjacent band, by bounding the upward and downward shifts separately. Thus on the invariant space
$\|X_\pm\|\le C(|z|v+|z|^2v^2)\le1/4$ for small absolute $c$, and the square roots and inverse converge in norm. At the physical value the entire required band, including one adjacent degree, lies below $2s$ if $q\ge C(v+B)$. The analytic formula therefore agrees with the exact local evolution generator on the incoming subspace. On that input the two numerator terms are bounded by $CB$ and $C|z|vB$, since its spherical degree is at most $9B$ and its individual old rank at most $2B$. Cauchy's estimate and the geometric tail, followed by unitary conjugation, give for $p\ge1$
\[
 \|B_{j,p}(w)\|\le CB[C(v+B)/q]^p,\qquad
 \left\|B_j(w)-\sum_{k=1}^{p-1}B_{j,k}(w)\right\|
 \le CB[C(v+B)/q]^p .
 \tag{B.18}
\]
Here $B_{j,p}$ includes $q^{-p}$, and the norms are from the indicated input into the full space. The invariant joint space is essential for estimating the actual remainder, since a projection imposed between successive factors could discard paths which return to low degrees. More explicitly, on the circle $|z|=c/(v+B)$ the norm of $(G(z)-H_j^0)$ on the incoming subspace is at most $CB$. The coefficient bound there is $CB((v+B)/c)^p$, and at $q\ge2(v+B)/c$ the tail starting at degree $p$ is bounded by twice the corresponding bound for the first term.

\textbf{Linear growth of ranks.} For the adjoint order set $R=R_{<j}R_j(w)$. Let $O_w$ denote the matrix for conjugation of a vector by $R_j(w)$, with entries given by
$\cos w\,I+(1-\cos w)\mathbf n\mathbf n^{\mathsf T}+\sin w[\mathbf n]_\times$, where $[\mathbf n]_\times u=\mathbf n\times u$. Joint covariance gives
\[
 R\mathbf D R^\dagger=\mathbf D+(I-O_\pi)\mathbf J_{<j}
                              +(I-O_w)\mathbf J_j .
 \tag{B.19}
\]
In fact $R$ commutes with $\mathbf D+\mathbf J_{<j}+\mathbf J_j$, and the two old vectors rotate separately. The vectors $L_{\mathbf T_j},R_{\mathbf T_j},\mathbf J_j$ transform by $O_w$. In the forward order the same calculation gives (B.19) with $\mathbf J_{>j}$ replacing $\mathbf J_{<j}$.

Count factors chosen from $N_a,D_a,L_{T_j^a},R_{T_j^a},J_j^a$ and the components of the indicated partial spin. Each monomial in $[z^k]S_a^\pm$ has length at most $2k+1$, by expanding the iterated commutator in (B.15). In $[z^p]X_\pm$ the bound is $2p$, hence also $2p$ in the positive degrees of the square roots and inverse, by addition of degrees. In $[z^p](G-H_j^0)$ the bound is $2p+2$. Conjugation replaces a factor by sums of products of at most three factors by (B.19), so the transported length is at most $6p+6\le12p$ for $p\ge1$.

A coordinate changes degree by at most one and $D_a$ preserves it. Each site vector changes a containing prefix rank by at most one. The vector $\mathbf J_{<j}$ commutes with the Casimirs of shorter prefixes and transforms as a vector for longer ones. For $\mathbf J_{>j}$, split at any prefix endpoint $k>j$ into the vector on $(j,k]$ and the disjoint remainder. Prefixes through $j$ are disjoint from the suffix. This proves the same increment bound for forward compression, with $\|J_{>j}^a X\|_2\le 2B\|X\|_2$ also following from $\mathbf J_{>j}=\mathbf J_{\le M}-\mathbf J_{\le j}$. Finally $R_{\rm all}$ preserves every prefix rank, and on every total rank-one multiplet acts by
\[
 (R_{\rm all} X)^a=\sum_b(2n_a n_b-\delta_{ab})X^b,\qquad
 \int R_{\rm all}X\,\frac{d\Omega}{4\pi}=-X/3 .
 \tag{B.20}
\]
It contributes the initial spherical degree two. Each completed retained row is equivariant after projection onto constants, so its output still has total rank one. The new spherical variable starts afresh in each row. This proves the stated rank bounds across rows. We may take $B=C_1(d+r+1)$ in (B.18) throughout, with an absolute $C_1$.

\textbf{One site and its remainder.} The first coefficient simplifies to
\[
 [z](G-H_j^0)=
 \tfrac12\left(\mathbf C_{T_j}\cdot\mathbf D-
                 (\mathbf N\cdot\mathbf C_{T_j})H_j^0\right).
 \tag{B.21}
\]
Indeed $[z]Z=\mathbf N\cdot\mathbf C_{T_j}/2$, and the terms $\mathbf D\cdot\mathbf J_j/2$ and $R_{\mathbf T_j}\cdot\mathbf D$ add to $\mathbf C_{T_j}\cdot\mathbf D/2$. Under $\vartheta_{t_j}$, $\mathbf C_{T_j}$ changes sign and $\mathbf J_j$ is fixed. The comparison rotations preserve all old parities. The entire first coefficient therefore flips precisely the parity at $j$ and has norm at most $CBv/q$ including its power of $q^{-1}$.

With remaining degree budget $a\ge1$, write
\[
 A_j(\pi)=I+\sum_{p=1}^{a-1}L_{j,p}+\mathcal R_{j,a},\qquad
 D_j^{\rm loc}=CB(v+B)/q .
\]
Then $L_{j,1}$ is odd with norm at most $CBv/q$, $\|L_{j,p}\|\le(D_j^{\rm loc})^p$ for $p\ge2$, and $\|\mathcal R_{j,a}\|\le(D_j^{\rm loc})^a$. To prove this, iterate
$A_j(w)=I+i\int_0^w A_j(t)B_j(t)\,dt$ from the right. At each insertion expand $B_j$ up to one less than the remaining budget using (B.18). At the first remainder stop, keeping the exact unitary $A_j(t)$ on the left. For $m$ insertions of positive degrees summing to $p$ the simplex contributes $\pi^m/m!$. The product in (B.18) is bounded by $[CB(v+B)/q]^p$ since $m\le p$. Summing uses
\[
 \sum_{m=1}^p\binom{p-1}{m-1}\frac{\pi^m}{m!}\le\pi(1+\pi)^{p-1}.
\]
For a terminal remainder count the last remaining budget as the last part of the composition. Enlarging the absolute constant proves the estimates. Only retained factors to the right of the remainder require rank bounds. Every retained site coefficient preserves the parities away from $j$ because it involves other sites only via adjoint generators.

\textbf{Summation over sites and rows.} On sectors indexed by the set $S$ of odd old factors, an insertion flipping $j$ is dominated on the vector of block norms by a scalar flip of weight $b_j=CBt_j/q$. For an input supported on $|S|\le m$ the increasing part satisfies
\[
 \sum_{S'}\left|\sum_{j\in S'} b_j x_{S'\setminus\{j\}}\right|^2
 \le(m+1)\sum_{S'}\sum_{j\in S'} b_j^2 |x_{S'\setminus\{j\}}|^2
 \le(m+1)\|b\|_2^2\|x\|_2^2 .
\]
Taking the adjoint between neighboring levels bounds the decreasing part by $\sqrt m\|b\|_2$. Thus the weighted Schur estimate is $2\sqrt{m+1}\|b\|_2$ on this input. For $X_z$ one may use $m=z+r+2$, counting the physical sites as well. An even first-order bound $CB^2 M/q$ is harmless, though (B.21) gives zero. For higher degrees, after resolving the two possible parities at $j$,
\[
 \sum_j (D_j^{\rm loc})^p
 \le \left[\frac{CB}{q}\left(\sqrt{\sum_j t_j^2}+B\sqrt M\right)\right]^p,\qquad p\ge2.
\]
Hence each degree costs at most (B.12), with an additional factor at most $(1+z/(r+1))^{1/2}$ per first-order flip. The product of the additional factors is at most $e^{z/2}$.

Use one budget $r$ for the entire power in (B.13). In each row the term with no insertion cancels by (B.20), including on all intermediate retained inputs. Thus a completed term has degree at least $h$. At the single stopping site, if the remaining budget is one, direct summation costs
\[
 \sum_j\|\mathcal R_{j,1}\|\le
 \frac{CB}{q}\left(\sqrt M\sqrt{\sum_jt_j^2}+BM\right)\le C\sqrt M\,\Omega_r .
\]
For remaining budget $a\ge2$ the higher-degree sum costs at most $\Omega_r^a$. The unexpanded factors to the left in the same row are unitary. Complete unexpanded rows have norm at most $4/3$ for $\Psi+I/3$. For a fixed stopping position one first sums the retained terms to its right, then uses the remainder norm. In this way the loss $\sqrt M$ occurs only once.

For clarity, for fixed degrees, row divisions and parity choices, replace all block maps by their nonnegative norm bounds. Removing the ordering and distinctness constraints on site indices within each row increases this majorant entrywise. The resulting matrix product already sums all ordered choices. The restriction on the number of odd factors is valid at each intermediate step since each retained site changes it by at most one. No permutation factor occurs. There are at most $2^p$ compositions of degree $p$, at most $2^p$ divisions into consecutive nonempty rows, and at most $2^p$ parity choices. For a stopped term $p=r$ and $(4/3)^h\le(4/3)^r$. Absorbing these exponential factors in (B.12) proves (B.13). The prefix assertion follows from (B.16) and holds also for the stopping remainder and the remaining exact factors of that row. $\square$

In particular, suppose $d=2$, $M\le C_0 n$, $S_-\le C_0$, $s\ge n^{1+\xi}$ and $s\ge n^{1/2+\xi}\max_j t_j$ for $\xi>0$, $C_0\ge1$. For $D>0$ choose $r=\max(h,\lceil(D+1)/\xi\rceil)$. Then $\Omega_r\le C(C_0+1)(r+3)^2n^{-\xi}$ and $\sqrt M n^{-r\xi}\le\sqrt{C_0}n^{-D-1/2}$. For (B.10) we obtain
\[
 \|(\Psi+I/3)^h X\|_2
 \le C_{h,D}(n^{-h\xi}+n^{-D})\|j_0\|_2,\qquad
 \log C_{h,D}\le C\big[C_0+r\log(C_0+r+2)\big].
 \tag{B.22}
\]
If the local threshold on $q$ fails, the two lower bounds on $s$ imply $n^\xi\le C(r+3)$, so $(4/3)^h$ suffices with the same constant estimate. The error in (B.22) is absolute. For a convex combination the estimate applies word by word before the unitary changes of order. The next subsection will retain the contraction of earlier averages without requiring an absolute error of the size of their product.

\textbf{Lemma~B.3 for an arbitrary ordered list.} Let $t_1,\ldots,t_M$ be any finite nonempty list of positive integral or half-integral spins. On the tensor product of their operator spaces use the normalized trace metric and the prefix generators $\mathbf J_{\le j}$ in this order. Define
\[
 \mathcal W=\mathscr R_{s,t_M}\cdots\mathscr R_{s,t_1},\qquad
 \Phi X=\tau_s\!\left(\mathcal W(X\otimes I_s)\mathcal W^\dagger\right).
\]
Suppose $X$ has total rank one and prefix ranks at most $d\ge1$. For integers $1\le h\le r$ and $q=q_s\ge C(\max_j t_j+d+r+1)$, (B.12)--(B.13) hold for $\Phi$ and $\Phi^\dagger$ with $X_z$ now the sector with exactly $z$ odd ranks among \textbf{all} $M$ old factors. The constants are absolute. At cumulative retained degree $p$ the prefix ranks are at most $d+12p$ and the spherical degree is at most $2+12p$.

Indeed (B.14)--(B.21) use only the spin at the current position and the indicated partial generators. In the forward product the transported generator in (B.19) uses $\mathbf J_{>j}$. At a prefix ending at $l>j$ this is the sum of the vector $\mathbf J_{(j,l]}$ for that prefix and the commuting exterior part $\mathbf J_{>l}$. For $l\le j$ it is entirely exterior. Thus the length bound $12p$ for a transported coefficient of positive degree $p$ gives the same rank increments for every list. The full rotation $R_{\rm all}$ commutes with all prefix Casimirs, and (B.20) cancels the degree-zero term after adding $I/3$ on every rank-one input. In the adjoint order an insertion at $j$, including a stopping remainder, acts only on the new factor and the prefix through $j$ by (B.16). No rank bound on the output of a stopping remainder is needed.

In the summation over odd sets take $m=z+r$ in the Schur estimate. Each retained site changes the odd count by at most one and consumes at least one degree. Hence
\[
 \sqrt{m+1}=\sqrt{r+1}\left(1+\frac{z}{r+1}\right)^{1/2},\qquad
 \left(1+\frac{z}{r+1}\right)^{r/2}\le e^{z/2}.
\]
The first factor is absorbed by $(d+r+1)^{1/2}$ in the first-order estimate. The higher-degree sums and the single stopping loss $\sqrt M$ are unchanged. This proves the stated form of (B.13). For (B.10) one may still count just the auxiliary ranks as in (B.11), using $m=z+r+2$ in the original proof.

\textbf{Lemma~B.4 (loss of bond occupancy).} On the half-line with right endpoint $1$, for every integer $\ell\ge0$,
\[
 \|\Pi_1\mathcal T_s^\ell\Pi_2\|\le C\sqrt\ell/s,\qquad
 \|\Pi_0\mathcal T_s^\ell\Pi_1\|\le C\sqrt\ell/s,\qquad
 \|\Pi_0\mathcal T_s^\ell\Pi_2\|\le C\ell/s^2 .
 \tag{B.23}
\]
For $\ell\ge m\ge0$ and every $P=I,\Pi_0,\Pi_1,\Pi_2$,
\[
 \langle P\mathcal T_s^\ell j_0,P\mathcal T_s^m j_0\rangle_2
 =\rho_s^{\ell-m}\|P\mathcal T_s^m j_0\|_2^2,\qquad
 \rho_s=-\tfrac13+\tfrac1{3q_s^2}.
 \tag{B.24}
\]

\textit{Proof.} The action on the bond is $\mathscr B_s$ with the sites to the left as spectators. The remaining conjugations preserve joint norms and commute with the bond projections. Under the joint linear transpose of the bond and the auxiliary each $F$ is fixed and $B_s$ goes to $B_s^\dagger$. Hence $\mathscr B_s$ intertwines physical transpose with joint transpose. A transition from occupancy $p$ to $p'$ has auxiliary parity $(-1)^{p-p'}$. In particular $2\to1$ and $1\to0$ have norms at most $C/s$ by the odd estimate before (B.11).

For explicit partial traces write $q=q_s$, $c=c_s$ and
\[
 F\sigma^aF=q^{-2}\left(2T^a+\sum_b\sigma^b Q_{ba}\right),\qquad
 Q_{ba}=\{T^b,T^a\}+(1/4-c)\delta_{ab}I ,
 \tag{B.25}
\]
by Pauli multiplication. The double trace of $\mathscr B_s$ on $\sigma_0^a$ and $\sigma_1^a$ is respectively $2T^a/q^2$ and $2\lambda_1T^a/q^2$. This gives the bound $2\sqrt6/s$ on $1\to0$. For a double occupation the same trace is
\[
 \tau_{01}\mathscr B_s(\sigma_0^a\sigma_1^b)
 =\frac2{q^2} M_a^\dagger(T^b)
 =\frac3{q^4}\left(\{T^a,T^b\}-\tfrac23 c\delta_{ab} I\right).
 \tag{B.26}
\]
Indeed the first trace gives $2T^b/q^2$ and the map $Y\mapsto\tau_0(F_0\sigma_0^a Y F_0)$ is the adjoint of (B.5). From rank one its scalar block vanishes and its rank-two block is $3/(2q^2)$ times that of $C_T^a$. This proves the $C/s^2$ bound by Cauchy--Schwarz on the nine Pauli coefficients, also with spectators.

An input of occupancy zero leaves the bond and new auxiliary equal to the identity. Thus $\mathcal T_s\Pi_0=\Pi_0\mathcal T_s\Pi_0$. We do not claim $\Pi_2\mathcal T_s\Pi_1=0$. For example the rank-two part of $Q_{zz}$ for $s=1$ is nonzero. In (B.25) for $\sigma_1^z$, its passage through site $0$ transfers a fraction $1-\lambda_2^2>0$ of its squared mass to a nonidentity at $0$, so $\Pi_2\mathcal T_1\sigma_1^z\ne0$.

For output occupancy one the inputs of occupancies one and two are orthogonal after projection by their opposite auxiliary parities. For output zero the odd part is again orthogonal to the even parts, and (B.26) is traceless, hence orthogonal to the identity from occupancy zero. With $u=\|Y\|_2$, $v_k=\|\Pi_1\mathcal T_s^kY\|_2$, $w_k=\|\Pi_0\mathcal T_s^kY\|_2$, it follows that
\[
 v_{k+1}^2\le v_k^2+Cs^{-2}u^2,\qquad
 w_{k+1}^2\le w_k^2+Cs^{-2}v_k^2+Cs^{-4}u^2 .
\]
Summing the first inequality and substituting it into the second yields
\[
 v_\ell\le v_0+C\sqrt\ell\,u/s,\qquad
 w_\ell\le w_0+C\sqrt\ell\,v_0/s+C\ell u/s^2 .
 \tag{B.27}
\]
For input occupancy one use also $v_k\le u$ in the squared recursion and $s\ge1/2$. This proves all of (B.23).

Joint covariance and even transpose parity put $\tau_s\mathscr B_s(j_0)$ in the unique vector copy of the doubly occupied bond. Its multiplier follows by taking the coefficient of $\sigma_0^x\sigma_1^y$ in (B.25), moving $F_0$ onto the test letter under the trace. With $a=1/4-c$ this gives
\[
 q^4\rho_s=\tau_s(Q_{xx}Q_{yy}-Q_{xy}Q_{yx})
 =a^2+\tfrac43 ac-\tau_s([T^x,T^y]^2)
 =a^2+\tfrac43 ac+c/3=(q^2-q^4)/3 .
\]
Use a common list of $\ell$ labels, placing the $\ell-m$ extra ones first in creation order, with identities there for the shorter word. Their traces commute with $P$ and the subsequent $m$ bond maps. Tracing them successively therefore gives (B.24) by Lemma~B.2. $\square$

For $\mathcal A_{s,n}=n^{-1}\sum_{\ell=0}^{n-1}\mathcal T_s^\ell$, (B.24) and $|\rho_s|\le1/3$ imply
\[
 \|P\mathcal A_{s,n}j_0\|_2^2\le \frac2{n^2}
 \sum_{m=0}^{n-1}\|P\mathcal T_s^m j_0\|_2^2 .
\]
Using (B.23) gives the three initial bounds
\[
 \|\mathcal A_{s,n}j_0\|_2\le Cn^{-1/2},\quad
 \|\Pi_1\mathcal A_{s,n}j_0\|_2\le C/s,\quad
 \|\Pi_0\mathcal A_{s,n}j_0\|_2\le C\sqrt n/s^2 .
 \tag{B.28}
\]

\subsection{Earliest-touched-group decomposition, coupled induction, and inverse-scattering scale-by-scale peeling}

We use an integer $H$ for the expansion order. Fix absolute constants $A,B_0\ge1$ sufficiently large and then $H_0$ sufficiently large. The integers $K,H,n_i$ satisfy
\[
 H\ge H_0,\quad K\le H,\quad H^8\le n_1\le\cdots\le n_K=N,\quad
 \log N\le H,\quad n_{i+1}/n_i\le2H^{4/3}.
 \tag{B.29}
\]
Take exactly
\[
 s_1=\lceil H^2 n_1^{3/2}\rceil,\qquad
 s_{i+1}=\lceil A H^{3/2}\sqrt{n_i}\,s_i\rceil .
 \tag{B.30}
\]
In particular with $s_i^\circ=H^2 n_1^{3/2}\prod_{m<i} A H^{3/2}\sqrt{n_m}$,
\[
 s_i^\circ\le s_i\le s_i^\circ\left(1+\sum_{m\le i}(s_m^\circ)^{-1}\right)
 \le s_i^\circ(1+2/s_1^\circ).
 \tag{B.31}
\]
This follows by dividing the rounded recurrence by $s_{i+1}^\circ$ and summing. In particular $\log s_K\le CH^2$. Both sides of (B.31) will be used.

Write
\[
 \mathcal A_i=\mathcal A_{s_i,n_i},\quad r_{a:b}=\mathcal A_b\cdots\mathcal A_a j_0,\qquad
 b_i=B_0\sqrt{H/n_i},\quad b_{a:b}=\prod_{m=a}^b b_m,\qquad
 \delta_i=\sqrt{n_i}/s_i .
\]
An empty interval gives $j_0$ and $1$, respectively. Here the scalar $b_i$ is distinct from the auxiliary density $b_{s,x}^\alpha$. We have $b_i\le1$ and
\[
 \frac{\delta_{i+1}}{\delta_i}\le
 \frac{\sqrt2}{AH^{5/6}\sqrt{n_i}}.
 \tag{B.32}
\]
Set $p(I)=p(\Pi_2)=0$, $p(\Pi_1)=1$, $p(\Pi_0)=2$. Our induction assertion is
\[
 \|P r_{a:b}\|_2\le\delta_a^{p(P)} b_{a:b}.
 \tag{B.33}
\]

\textbf{Lemma~B.5 (the earliest group reached by an insertion).} Let $a<i$ and assume (B.33) on the shorter intervals ending before $i$ that start at $a$. Represent $P r_{a:i-1}$ by $X$ in a common list of old labels as below. For the compression of spin $s_i$ in that list,
\[
 \|(\Phi^\dagger+I/3)^H X\|_2
 \le e^{-10H}\delta_a^{p(P)}b_{a:i-1}.
 \tag{B.34}
\]

\textit{Proof.} Use $n_m-1$ labels for each group $m=a,\ldots,i-1$, ordered by group and then by creation within the group. For a word of powers $\ell_m$ use the last $\ell_m$ labels of each group. First place all unused labels at the beginning of creation order and use identities there. Then transform to the common order by Lemma~B.2. All orders are unitarily equivalent. In particular for a change $U$ satisfying $\iota_{\mathbf a'}U=\iota_{\mathbf a}$ one has $\Phi_{\mathbf a'}^\dagger U=U\Phi_{\mathbf a}^\dagger$ by (B.9).

There is also an exact reduction for unused labels. If $I_{\rm pad}$ inserts identities at the beginning of creation order, then
\[
 \Phi_{\rm pad}^\dagger I_{\rm pad}=I_{\rm pad}\Phi_{\rm active}^\dagger .
 \tag{B.35}
\]
In the adjoint order $\mathcal U_1\cdots\mathcal U_M$ the rightmost factors act first. They encounter the earliest labels with both new and unused old factors equal to the identity, and fix them. This proves (B.35) and its versions for powers and for adding $I/3$. In the forward order the new auxiliary can already be excited at these labels. For this reason we expand the adjoint.

Remove the unused labels for each word before applying the expansion of Lemma~B.3, with $h=r=H$. All contributing terms stop at the budget, since each completed row costs at least one degree. Label a stopped term by the earliest group $l$ containing a positive-degree insertion, \textbf{including} the terminal remainder. If only the physical sites are reached, put $l=i$. Fix $l$ and the powers in groups $l,\ldots,i-1$. We show that the earlier powers can be averaged before estimating these terms.

For these fixed later powers choose the creation order consisting successively of the unused later labels, the common list of groups $a,\ldots,l-1$, and the used later labels in their natural order. The transformation from this order to the full common order is independent of the earlier powers. Within the middle list the unused earlier labels can initially be put first, so that all unused labels precede all active ones. On any row up to the stop, all factors $A_j$ expanded at positions earlier in creation order than group $l$ have contributed their identity terms. Each retained insertion, the terminal remainder, and every exact $A_j$ still on its left in that row acts on the new auxiliary, the bond and used later labels only. This follows from (B.16), since these factors use prefixes in the reverse of creation order. The only remaining dependence on the middle list before the stop is through $R_{\rm all}$. It commutes with changes of order inside that list, which are rotation scalars, and restricts to the unpadded rotation on identity factors. Equivalently (B.20) acts on the three components of each rank-one multiplet with the same numerical matrix. All completed retained rows return rank one after the new trace. For the complete rows following the stop use (B.35) and unitary equivalence of the full compression, valid on unrestricted outputs. We may therefore reinsert all unused labels in the indicated terms, since the skipped factors act as identities and the overall rotation preserves the inserted identities.

Consequently the terms for this $l$ and these fixed powers are the same linear maps on the middle list after its internal changes of order. In particular their indexing, including the position where the expansion stops, is independent of the earlier powers. By linearity the middle input is the common representative of $r_{a:l-1}$, followed by the fixed later bond maps and then $P$. This argument uses no invariance of individual expansion terms under exchanges crossing the boundary of the middle list. Only the touched prefixes need rank bounds on the averaged input. Those bounds follow from the bond intertwining argument for (B.10) with the entire middle list as spectators. Its total rank together with the later factors is one. This suffices in the adjoint proof of (B.18)--(B.21), where only $\mathbf J_{<j}$ occurs.

Write $Y$ for the representative after these later bond maps, before projection. Put $p=p(P)$. Applying (B.27) to successive groups, starting with the shorter-interval estimates (or $j_0$ for an empty interval), gives
\[
 \|PY\|_2\le C\delta_a^p b_{a:l-1}.
\]
Indeed the norm is at most $b_{a:l-1}$, the single-occupancy bound increases by at most $C b_{a:l-1}\sum_{m\ge l}\delta_m$, and the double-trace bound increases by at most
$C b_{a:l-1}(\delta_a\sum_{m\ge l}\delta_m+(\sum_{m\ge l}\delta_m)^2)$. Use (B.32). Count odd auxiliaries only among the used later labels. Since $\sum_{m=l}^{i-1}n_m/s_m^2\le C\delta_a^2$, (B.11) gives
$\|Y_z\|_2\le b_{a:l-1}(C\delta_a)^z/\sqrt{z!}$. For $z=0,1$ use $\|PY_z\|\le\|PY\|$ and for $z\ge2$ use this factorial bound. Thus
\[
 \sum_z e^{z/2}\|PY_z\|_2\le C\delta_a^p b_{a:l-1}.
 \tag{B.36}
\]
The two physical parities cost at most two additional sites in the Schur estimate.

For every touched group $m<i$ multiply the majorant for each positive-degree site there by
\[
 g_m=\prod_{u=m+1}^{i-1} b_u^{-1}\ge1 .
\]
The unweighted first-order cost of group $m$ in (B.12), apart from the initial odd-sector factor, is bounded by
$\omega_m=CH^{3/2}\sqrt{n_m}\,s_m/s_i$. Here $B=O(H)$ and the local threshold holds since $s_i\ge AH^{3/2}\sqrt{n_{i-1}}s_{i-1}$. Now
\[
 g_m\omega_m\le \frac CA (AB_0 H^2)^{-(i-m-1)},\qquad
 \frac{H^2 n_m}{H^{3/2}\sqrt{n_m}s_m}=\frac{\sqrt{H n_m}}{s_m}\le C
 \tag{B.37}
\]
by (B.30) and (B.32). For degree $k\ge2$,
\[
 g_m n_m\left[\frac{CH(s_m+H)}{s_i}\right]^k
 \le\left[\frac{CH\sqrt{n_m}(s_m+H)g_m}{s_i}\right]^k
 \le (C g_m\omega_m)^k .
\]
The two physical sites have total cost at most $CH^2/s_i\le C/A$ for $i>a$. Thus the weighted costs summed over groups are bounded by $(C/A)^k$ at each degree $k$, using the geometric series in (B.37). For a terminal degree one the absolute sum over positions loses at most $\sqrt{KN+2}$ by Cauchy--Schwarz as in Lemma~B.3, now with the weights included. All retained parity sums and degree counts use the same bounds as there. For fixed $l$ the Schur majorant can be taken over the indicated later groups alone, dropping the requirement to hit $l$ only after extracting its weight.

Indeed at least one weight $g_l$ occurs when $l<i$. Removing it leaves
\[
 b_{a:l-1}/g_l=b_{a:i-1}/b_l\le\sqrt N\,b_{a:i-1}.
\]
For $l=i$ the earlier input already has the full product. Taking the convex average over the fixed later powers by the triangle inequality, then summing over $l$, gives
\[
 \|(\Phi^\dagger+I/3)^H X\|_2
 \le C_3K\sqrt{KN+2}\sqrt N\,(C_4/A)^H
              \delta_a^p b_{a:i-1}.
\]
The logarithm of the prefactor before $(C_4/A)^H$ is at most $H+\tfrac32\log H+O(1)\le2H$. An absolute $A\ge e^{12}C_4$ sufficiently large proves (B.34). $\square$

\textbf{Lemma~B.6 (coupled contraction).} Under (B.29)--(B.30), (B.33) holds on every subinterval with the indicated unit prefactor.

\textit{Proof.} For $i=a$ divide (B.28) by the respective right sides in (B.33). All three quotients are at most $C/(B_0\sqrt H)$. Suppose now the assertion holds through $i-1$. Use the common representative $X$ of Lemma~B.5 and put $F=\Phi^\dagger$, $\rho=-1/3$, $E=F-\rho I$. For $\ell\ge H$ the finite expansion is
\[
 F^\ell=\sum_{v=0}^{H-1}\binom{\ell}{v}\rho^{\ell-v}E^v+
 \sum_{k=H}^\ell\binom{k-1}{H-1}\rho^{k-H}F^{\ell-k} E^H .
\]
It follows by stopping the product expansion at the $H$th occurrence of $E$. The absolute coefficients in the second sum total at most $(1-|\rho|)^{-H}=(3/2)^H$. Since $\|F\|\le1$ and $\|E\|\le4/3$, for $\ell\ge12H$ we have
\[
 \|F^\ell X\|_2\le e^{-\ell/2}\|X\|_2+(3/2)^H\|E^HX\|_2.
\]
Indeed $3^{-\ell}\sum_{v<H}\binom{\ell}{v}4^v\le3^{-\ell}H(4e\ell/H)^H\le e^{-\ell/2}$ by taking logarithms at $\ell/H=12$ and differentiating thereafter. For $\ell<12H$ use just $\|X\|_2$. By unitarity, (B.9) and invariance of the real part under taking the adjoint,
\[
 \|\mathcal A_i P r_{a:i-1}\|_2^2
 =\frac{n_i\|X\|_2^2+2\sum_{\ell=1}^{n_i-1}(n_i-\ell)
          \operatorname{Re}\langle X,F^\ell X\rangle_2}{n_i^2}
 \le\frac{30H}{n_i}\|X\|_2^2+e^{-9H}\delta_a^{2p} b_{a:i-1}^2 .
\]
Here (B.34) and the induction bound on $\|X\|_2$ control the last term. This split avoids summing a degree-$H$ polynomial against a geometric sequence. With $B_0\ge4\sqrt{30}$,
\[
 \|\mathcal A_i P r_{a:i-1}\|_2
 \le \tfrac14 b_i\|P r_{a:i-1}\|_2+e^{-3H}\delta_a^p b_{a:i-1}.
 \tag{B.38}
\]

Let $U_i,V_i,W_i$ be the quotients in (B.33) for $I,\Pi_1,\Pi_0$ on $[a,i]$. For the last two split the input into its three occupations. Use (B.38) for the matching input, (B.23) for leakage from higher occupancy, and invariance of occupancy zero. With $\epsilon_i=\delta_i/(b_i\delta_a)$ and $\varepsilon_H=e^{-5H/2}/(B_0\sqrt H)$ this gives
\[
 \begin{aligned}
 U_i&\le U_{i-1}/4+\varepsilon_H,\\
 V_i&\le V_{i-1}/4+C\epsilon_i U_{i-1}+\varepsilon_H,\\
 W_i&\le W_{i-1}/4+C\epsilon_i V_{i-1}
                  +C\epsilon_i^2 U_{i-1}+\varepsilon_H .
 \end{aligned}
\]
Indeed $\delta_i^2/(b_i\delta_a^2)=b_i\epsilon_i^2\le\epsilon_i^2$ and $e^{-3H}/b_i\le\varepsilon_H$. Equations (B.29)--(B.30) imply
\[
 \epsilon_{a+1}\le\frac{2}{AB_0 H^{2/3}},\qquad
 \epsilon_{i+1}/\epsilon_i\le\frac{2}{A H^{1/6}\sqrt{n_i}}.
\]
After fixing $B_0,A$ as above and increasing $H_0$, $C(\epsilon_i+\epsilon_i^2)+\varepsilon_H\le1/2$. Thus the three quotients stay at most one, and $\Pi_2$ follows from $I$. The induction starts independently at every $a$. $\square$

\textbf{Lemma~B.7 (inverse scattering and spatial summation).} Put
\[
 w_m=\lceil C_6H^4 s_m^2\rceil,\qquad L_0=0,\qquad
 L_i=\sum_{m=1}^i n_m w_m,\qquad Q_d=\mathbb E_{(-\infty,1-d]} .
\]
For a fixed large absolute $C_6$, $L_i\le CH^4n_i s_i^2$. For $1\le i\le K$ and $d\ge2+L_{i-1}$,
\[
 \|Q_d r_{1:K}\|_2\le \|\Pi_0 r_{i:K}\|_2+e^{-cH^4}
 \le \frac{n_i}{s_i^2}b_{i:K}+e^{-cH^4}.
 \tag{B.39}
\]
Consequently
\[
 \mathfrak N(r_{1:K})\le C b_{1:K}.
 \tag{B.40}
\]

\textit{Proof.} The length bound follows since $n_ms_m^2/(n_{m+1}s_{m+1}^2)\le1/(A^2H^3n_{m+1})$. By commutation in ordinary $L^2$ we can write $r_{1:K}=\mathcal A_1\cdots\mathcal A_{i-1}r_{i:K}$. Test against a unit vector in the range of $Q_d$ and transfer these first groups to the test vector as adjoints. In each word project after each inverse row of group $m$ onto the half-line whose right endpoint is increased by $kw_m$, for an integer $k\ge1$. Norms stay at most one. By (B.3), a telescoping sum over at most $M_*=\sum_m n_m$ rows bounds the error, also after convex averaging, by
\[
 \varepsilon_k=M_*\sqrt{2s_K}\exp(-C_6 kH^4/16)
 \le\exp(-c kH^4+CH^2).
 \tag{B.41}
\]
Here $q_s\le2s$, $\log M_*\le H+\log H$, and (B.31) bounds the largest spin from above. With $k=1$ the truncated test has right endpoint at most $1-d+L_{i-1}\le-1$, so pairs only with $Q_2r_{i:K}=\Pi_0r_{i:K}$. Duality and Lemma~B.6 prove (B.39). Peeling all $K$ groups for $d\ge2+kL_K$ leaves $j_0$ with $\Pi_0j_0=0$, giving $\|Q_d r_{1:K}\|_2\le\varepsilon_k$.

For any centered $v$ in the half-line, $Q_dv\to0$ in $L^2$ by approximation by centered local vectors. Write $\Delta_d=Q_d-Q_{d+1}$. These are orthogonal projections onto words with rightmost occupied site $1-d$. At fixed $d$ the distinct translates of $\Delta_dv$ are mutually orthogonal by tracing at the farther right endpoint. Thus
\[
 \mathfrak N(v)\le\sum_{d\ge0}\|\Delta_d v\|_2,\qquad
 \sum_{d=u}^{v'-1}\|\Delta_d v\|_2\le\sqrt{v'-u}\,\|Q_u v\|_2 .
 \tag{B.42}
\]
The first inequality follows for each finite coefficient sequence by $L^2$ convergence. When the sum is finite, the absolute sum of spatial correlations is at most its square, since each pair of endpoint components can align at just one shift.

For $r_{1:K}$ the first two endpoints cost at most $\sqrt2 b_{1:K}$. On $[2+L_{i-1},2+L_i)$ the main term in (B.42) costs at most $CH^2 n_i^{3/2} b_{i:K}/s_i$. Dividing by $b_{1:K}$ leaves $C D_i$, where
\[
 D_i=\frac{H^2 n_i^{3/2}}{s_i b_{1:i-1}},\qquad
 D_1\le1,\qquad
 \frac{D_{i+1}}{D_i}\le
 \frac{(n_{i+1}/n_i)^{3/2}}{AB_0H^2}\le\frac{2^{3/2}}{AB_0}\le\tfrac12 .
\]
The errors on these intervals and on $[2+kL_K,2+(k+1)L_K)$, $k\ge1$, sum to at most
$\sqrt{L_K}(K\varepsilon_1+\sum_{k\ge1}\varepsilon_k)\le e^{-c'H^4}$. This uses $\log L_K=O(H^2)$ and is absorbed by $b_{1:K}\ge e^{-H^2/2}$. This proves (B.40). $\square$

\textbf{Proposition~B.8 (finite-radius local primitive).} For the parameters (B.29)--(B.30) put
\[
 \mathcal P=b_{1:K}^{-2}=\prod_{i=1}^K\frac{n_i}{B_0^2 H},
 \qquad R_*=\lceil C_7 H^4 n_K s_K^2\rceil .
 \tag{B.43}
\]
There is an absolute $C_7$ such that for every integer $R\ge R_*$ there exist translation-covariant, $SU(2)$-covariant, centered Hermitian local vector densities satisfying
\[
 \begin{gathered}
 \mathbf E_x=\mathbf j_x-\mathcal L\mathbf C_x,\qquad
 \operatorname{supp} C_x^\alpha,\ \operatorname{supp} E_x^\alpha
 \subset[x-R/10,x+R/10],\\
 \mathfrak N(C_0^\alpha)\le C n_Ks_K^2\le CR,\qquad
 \mathfrak N(E_0^\alpha)\le C\mathcal P^{-1/2}.
 \end{gathered}
 \tag{B.44}
\]
In particular for each $K\ge1$ and every sufficiently large integer $R$ one may achieve
\[
 \mathfrak N(\mathbf C_0)\le CR,\qquad
 \mathfrak N(\mathbf E_0)\le \exp(CK\log(K+2)) R^{-\nu_K},\qquad
 \nu_K=\frac K{2(K+10)} .
 \tag{B.45}
\]

\textit{Proof.} From (B.4), summing the nonnegative covariances and testing normalized interval sums for the reverse inequality,
\[
 \mathfrak N(b_{s,0}^\alpha)^2=\tfrac{c_s}{3}(2q_s^2-1)\le Cs^4.
\]
A translation-covariant isometry preserves (B.1), so each average contracts it. Componentwise set
\[
 b_{s,n}^{\rm av}=\frac1n\sum_{\ell=1}^{n-1}
              \sum_{v=0}^{\ell-1}\mathcal T_s^v b_{s,0}^\alpha,\qquad
 C^{(0)}=0,\quad C^{(i)}=\mathcal A_i C^{(i-1)}-b_{s_i,n_i}^{\rm av}.
\]
The commutation and bond identities of Lemma~B.1 give
$\mathcal L b_{s,n}^{\rm av}=(\mathcal A_{s,n}-I)j_0^\alpha$ by telescoping. Thus in ordinary $L^2$, with $r_{1:K}^\alpha$ defined from $j_0^\alpha$,
\[
 j_0^\alpha-\mathcal LC^{(K)}=r_{1:K}^\alpha,\qquad
 \mathfrak N(C^{(K)})\le C\sum_i n_i s_i^2\le C n_Ks_K^2,\qquad
 \mathfrak N(r_{1:K}^\alpha)\le C\mathcal P^{-1/2}.
 \tag{B.46}
\]
The last bound follows by rotation from Lemma~B.7.

We prove the graph-norm estimate prior to localizing. Let $P_m=\mathbb E_{[-m,0]}$. Every term of $C^{(K)}$ starts with one auxiliary magnetization, then has forward rows, at most $n_i$ levels of each group including the initial magnetization level. The sum of the absolute coefficients is at most $\sum_i(n_i-1)/2\le M_*$. Each term has right endpoint at most zero. At the magnetization level of group $i$ cut to $[-kw_i,0]$ and then allow $kw_m$ additional sites to the left per row of group $m$. Use (B.6) first, then the reflected (B.3) on the successive truncated inputs, whose norms are at most $Cs_K$. Since $P_m$ is the best approximation on its interval, we obtain for $m\ge kL_K$, $k\ge1$,
\[
 \|(I-P_m)C^{(K)}\|_2\le C M_*^2 s_K^{3/2}e^{-C_6 kH^4/16}.
 \tag{B.47}
\]
The two factors $M_*$ account for the coefficient sum and the number of truncations.

Choose $C_7$ so that $M=\lfloor R/20\rfloor\ge L_K$ for $R\ge R_*$. Define $C_0^\alpha=P_M C^{(K)}$. With $D_m=(P_{m+1}-P_m)C^{(K)}$ we have $C^{(K)}-C_0^\alpha=\sum_{m\ge M}D_m$. Each $D_m$ is centered and supported in $[-m-1,0]$. By (B.2) and (B.47), grouping the individual shells by $kL_K\le m<(k+1)L_K$,
\[
 \begin{aligned}
 \sum_{m\ge M}\big(\mathfrak N(D_m)+\mathfrak N(\mathcal LD_m)\big)
 &\le C M_*^2s_K^{3/2}(L_K+4)^{5/2}
 \sum_{k\ge1}(k+1)^{3/2}e^{-C_6 kH^4/16}\\
 &\le e^{-cH^4+CH^2}\le C\mathcal P^{-1/2}.
 \end{aligned}
 \tag{B.48}
\]
The sum converges also in the ordinary graph norm, so closedness identifies its differentiated sum with $\mathcal L(C^{(K)}-C_0^\alpha)$. In particular
$E_0^\alpha=r_{1:K}^\alpha+\mathcal L(C^{(K)}-C_0^\alpha)$ and (B.44) follows. The generator can add a site at either end. The strict margin gives
\[
 \operatorname{supp}C_x^\alpha\subset[x-M,x],\qquad
 \operatorname{supp}E_x^\alpha\subset[x-M-1,x+1]\subset[x-R/10,x+R/10].
\]
Cutting at the full radius would leave an uncontrolled exterior commutator. The three components use the same expectation and are then translated. The spin invariance of $F$, trace preservation, real coefficients, and covariance of $\mathcal L$ give all stated symmetries and centering.

We detail how to obtain (B.45) with constants independent of any running scale. For equal lengths $n_i=m$ the two sides of (B.31) imply
\[
 R_*\le C A^{2(K-1)} H^{3K+5}m^{K+3},\qquad
 \mathfrak N(C^{(K)})\le C A^{2(K-1)}H^{3K+1}m^{K+3},
 \quad \mathfrak N(r_{1:K})\le C(B_0^2H/m)^{K/2}.
 \tag{B.49}
\]
For an integer $n\ge n_0(K)=\lceil(C_8(K+2))^{16}\rceil$ take
\[
 H=\lceil H_0+K+4\log(n+1)\rceil,\qquad
 m=\lceil B_0^2 H n\rceil .
\]
By enlarging the absolute $C_8$, $H\le C(K+1+\log(n+1))\le n^{1/8}$ in this range, and $\log m\le H$, so (B.29) holds. We have $\mathcal P\ge n^K$ and
\[
 \mathfrak N(r_{1:K})\le C n^{-K/2},\quad
 \mathfrak N(C^{(K)})\le C R_*,\quad
 R_*\le e^{CK}H^{4K+8}n^{K+3}
       \le F_K n^{K+10},\qquad F_K=e^{C_9K\log(K+2)} .
 \tag{B.50}
\]
For the last inequality maximize $(K+2+x)^{4K+8}e^{-7x}$ on $x\ge0$, whose maximum is at most $(C(K+2))^{4K+8}$. This rescaling accounts for every factor $\sqrt H$ in the Gram bound.

For $R\ge F_K(2n_0(K))^{K+10}$ take $n=\lfloor(R/F_K)^{1/(K+10)}\rfloor$ and use (B.44). The resulting error is at most $C2^{K/2}F_K^{\nu_K}R^{-\nu_K}$. Below this threshold take $\mathbf C=0$, $\mathbf E=\mathbf j$ for $R\ge20$. The threshold raised to $\nu_K$ is at most $\exp(CK\log(K+2))$, proving (B.45) throughout. $\square$

\subsection{Two-cluster norm inequality and exact quadratic correction at both endpoints of the Yangian charge}

\textbf{Lemma~B.9 (two separated clusters).} For an integer $R\ge1$, let $U_x=\theta_x U$, $V_x=\theta_x V$ be centered local densities supported within distance $\rho\le R/10$ of $x$. For a scalar kernel $f$ supported on $r\ge R$ define
\[
 \mathcal B_f(U,V)=\sum_{x,r} f_r U_x V_{x+r}
       =\left[\sum_r f_r U_0 V_r\right],\qquad
 G_U(y)=\tau(U_0^\dagger U_y),\qquad \widehat h(p)=\sum_r h_r e^{-ipr}.
\]
For every complex $f\in\ell^2$ the following identity and bound hold.
\[
 \begin{aligned}
 \|\mathcal B_f(U,V)\|_{*,0}^2
 &=\int_{-\pi}^{\pi}|\widehat f(p)|^2
             \widehat G_U(p)\widehat G_V(-p)\,\frac{dp}{2\pi},\\
 \|\mathcal B_f(U,V)\|_{*,0}
 &\le\|f\|_{\ell^2}\mathfrak N(U)\mathfrak N(V).
 \end{aligned}
 \tag{B.51}
\]

\textit{Proof.} Take a finite kernel first. In the expanded norm the four containing intervals have centers $0,r$ and $y,y+r'$. The two intervals in either pair are disjoint. Join two intervals of different pairs if they intersect. A vertex meeting two others would force their centers to be within $4\rho<R$, which is impossible. An isolated vertex makes the trace vanish by centering and the product state property. Thus a contributing graph must be a perfect matching. A reversed matching would require $|y-r|\le2\rho$ and $|y+r'|\le2\rho$, giving $r+r'\le4\rho$. Only the order-preserving matching remains, and the unions of the intervals on its two edges are disjoint. Therefore the trace factors into $G_U(y)G_V(y+r'-r)$. When the order-preserving edges are absent this product vanishes as well. This proves
\[
 \|\mathcal B_f(U,V)\|_{*,0}^2
 =\sum_{r,r',y}\overline f_r f_{r'}G_U(y)G_V(y+r'-r).
\]
Inverting $G_V$ first gives $|\widehat f(-p)|^2\widehat G_U(-p)\widehat G_V(p)$ under the integral. Changing $p$ to $-p$ gives (B.51), with no reality condition on $f$. Taking $a_x=m^{-1/2} e^{-ipx}\mathbf1_{1\le x\le m}$ in (B.1) gives
\[
 0\le\sum_y(1-|y|/m)_+e^{-ipy}G_U(y)\le\mathfrak N(U)^2.
\]
Since $G_U$ has finite support, the same bounds hold for $\widehat G_U(p)$, and likewise for $V$. Parseval proves the inequality. Completion from finite kernels now proves both assertions for $\ell^2$ kernels. $\square$

For vectors write
$\mathcal B_f(\mathbf U,\mathbf V)=\sum_{x,r} f_r(\mathbf U_x\times\mathbf V_{x+r})^z$.
The triangle inequality in the two components gives the bound in (B.51) with factor two and the vector norms (B.1).

\textbf{Proposition~B.10 (quadratic trial charge).} Let $\mathbf C,\mathbf E$ be as in Proposition~B.8. For integer $R$ put
\[
 d_r=\frac{(R-|r-2R|)_+}{R^2},\qquad
 f_r=\sum_{u\ge r}d_u\quad(r\ge1),\qquad
 a_r=d_{r-1},\quad b_r=-d_r,\quad c_r=d_r-d_{r-1}.
 \tag{B.52}
\]
Extend $f$ by zero at $r\le0$. The scalar sequences here are independent of the group parameters. Define
\[
 \begin{aligned}
 F_0&=\mathcal B_f(\mathbf S,\mathbf S),\\
 Z_R&=F_0-\mathcal B_a(\mathbf C,\mathbf S)
         -\mathcal B_b(\mathbf S,\mathbf C)
         +\mathcal B_c(\mathbf C,\mathbf C).
 \end{aligned}
 \tag{B.53}
\]
Then $Z_R$ is Hermitian, $(J^z,Z_R)_{*,0}=1/8$, and in the extensive space
\[
 \mathcal L Z_R=\mathcal B_a(\mathbf E,\mathbf S)
 +\mathcal B_b(\mathbf S,\mathbf E)
 -\mathcal B_c(\mathbf C,\mathbf E)-\mathcal B_c(\mathbf E,\mathbf C).
 \tag{B.54}
\]
Moreover
\[
 \|Z_R\|_{*,0}^2\le CR,\qquad
 \|\mathcal L Z_R\|_{*,0}^2\le CR^{-1}\mathfrak N(\mathbf E_0)^2 .
 \tag{B.55}
\]

\textit{Proof.} The triangular weights sum to one, have mean $2R$ by symmetry, and obey
\[
 a_{r+1}-a_r=b_{r-1}-b_r=c_r,\quad
 \|a\|_2^2=\|b\|_2^2=\frac{2R^2+1}{3R^3}\le R^{-1},\qquad
 \|c\|_2^2=2R^{-3}.
 \tag{B.56}
\]
Indeed the squared numerator of $d$ sums to $R^2+2\sum_{j=1}^{R-1}j^2$, and $c$ equals $R^{-2}$ on $[R+1,2R]$, $-R^{-2}$ on $[2R+1,3R]$, and zero elsewhere. All three correction kernels have support in $[R+1,3R]$. Their two factors have disjoint supports and hence commute. The same holds for the two individual spins in $F_0$ since $r\ge1$. With real coefficients this proves Hermiticity. Orthogonality of Pauli words and uniqueness of the positive distance give
\[
 (J^z,F_0)_{*,0}=f_1/8=1/8,\qquad
 \|F_0\|_{*,0}^2=\tfrac18\sum_{r\ge1} f_r^2
 \le\tfrac18\sum_u u d_u=R/4 .
\]
A nearest-neighbor current can meet at most one of the two separated correction factors. The untouched factor is centered, so all corrections are orthogonal to $J^z$.

We keep the order of operators in the contact terms. By $S^aS^b=\delta_{ab}I/4+i\sum_c\epsilon_{abc}S^c/2$,
\[
 \begin{aligned}
 (\mathbf S_x\times\mathbf j_x)^a
 &=\sum_b S_x^b S_x^a S_{x+1}^b-\tfrac34 S_{x+1}^a
 =-\tfrac12 S_{x+1}^a+\tfrac i2 j_x^a,\\
 (\mathbf j_x\times\mathbf S_{x+1})^a
 &=\sum_b S_x^b S_{x+1}^a S_{x+1}^b-\tfrac34 S_x^a
 =-\tfrac12 S_x^a+\tfrac i2 j_x^a .
 \end{aligned}
\]
Differentiating $F_0$ and shifting the translation index in the term with $\mathbf j_{x-1}$ gives the $z$ component of
\[
 \sum_{x\in\mathbb Z}\sum_{r\ge1} f_r\big(
 \mathbf j_x\times\mathbf S_{x+r+1}-\mathbf j_x\times\mathbf S_{x+r}
 +\mathbf S_x\times\mathbf j_{x+r-1}-\mathbf S_x\times\mathbf j_{x+r}\big),
\]
where the middle terms for $r=1$ sum to $\frac12\sum_x(\mathbf S_x-\mathbf S_{x+1})=0$ after translation summation. The remaining coefficients are $f_{r-1}-f_r=d_{r-1}$ for $r\ge2$ and $f_{r+1}-f_r=-d_r$ for $r\ge1$. Hence
\[
 \mathcal LF_0=\mathcal B_a(\mathbf j,\mathbf S)+\mathcal B_b(\mathbf S,\mathbf j).
\]
Using (B.56) at the two endpoints and $\mathcal L\mathbf C=\mathbf j-\mathbf E$ yields
\[
 \begin{aligned}
 \mathcal L\mathcal B_a(\mathbf C,\mathbf S)
 &=\mathcal B_a(\mathbf j-\mathbf E,\mathbf S)+\mathcal B_c(\mathbf C,\mathbf j),\\
 \mathcal L\mathcal B_b(\mathbf S,\mathbf C)
 &=\mathcal B_b(\mathbf S,\mathbf j-\mathbf E)+\mathcal B_c(\mathbf j,\mathbf C),\\
 \mathcal L\mathcal B_c(\mathbf C,\mathbf C)
 &=\mathcal B_c(\mathbf j-\mathbf E,\mathbf C)+\mathcal B_c(\mathbf C,\mathbf j-\mathbf E).
 \end{aligned}
\]
The first difference uses $a_{r+1}-a_r$, the second uses $b_{r-1}-b_r$ after shifting $x$. Substitution cancels every term containing $\mathbf j$ and proves (B.54).

The identity holds after translation summation. At a fixed anchor $x$ write $z_x$ and $v_x$ for the densities of (B.53) and the right side of (B.54). Keeping the two index shifts and the contact term before summation gives explicitly
\[
 \mathcal Lz_x-v_x=D_{x-1}-D_x,\qquad
 D_x=\sum_{r\ge1}f_r(\mathbf j_x\times\mathbf S_{x+r+1})^z
 -\sum_r b_r(\mathbf j_x\times\mathbf C_{x+r+1})^z+\tfrac12 S_{x+1}^z .
\]
This divergence generally survives at a single site.

Finally $\mathfrak N(\mathbf S_0)=1/2$. Writing $C_*=\mathfrak N(\mathbf C_0)\le CR$ and $E_*=\mathfrak N(\mathbf E_0)$, (B.51) and (B.56) give
\[
 \|Z_R\|_{*,0}\le C(\sqrt R+R^{-1/2}C_*+R^{-3/2}C_*^2),\qquad
 \|\mathcal L Z_R\|_{*,0}\le C(R^{-1/2}+R^{-3/2}C_*)E_*.
\]
Squaring proves (B.55). $\square$

\subsection{Parameter optimization for the zero-field conductivity, spectral mass and pointwise MSD in Theorem~\ref{thm:xxx-tracial}}

\textbf{Spectral and spatial normalizations.} Let $\mathsf A=-i\mathcal L$ on the extensive space, with the self-adjoint realization furnished by the group above. Put
\[
 \mu_0(B)=(J^z,\mathbf1_B(\mathsf A)J^z)_{*,0},\qquad
 C_J(t)=(J^z(t),J^z)_{*,0},\qquad Q_t^z=\int_0^t J^z(u)\,du .
\]
The adjoint operation is an antiunitary commuting with the dynamics, hence reverses $\mathsf A$ and fixes $J^z$. The measure is even and has mass $1/8$. At $\beta=0$ the Kubo--Mori--Bogoliubov inner product is the normalized tracial one. The spectral theorem therefore gives
\[
 \begin{aligned}
 D(\eta)=D_0^{\rm raw}(\eta)
 &=\int_0^\infty e^{-\eta t} C_J(t)\,dt
 =\int_{\mathbb R}\frac{\eta}{\omega^2+\eta^2}\,d\mu_0(\omega),\\
 \|Q_t^z\|_{*,0}^2
 &=\int_{\mathbb R}\frac{4\sin^2(\omega t/2)}{\omega^2}\,d\mu_0(\omega)
 =2\int_0^t(t-u)C_J(u)\,du ,
 \end{aligned}
 \tag{B.57}
\]
with value $t^2$ of the second kernel at zero. The susceptibility-normalized Abel diffusivity is $\mathscr D(\eta)=4D(\eta)$.

For $c_x(t)=\tau(S_x^z(t)S_0^z)$ and $k_x(t)=\tau(j_x^z(t)j_0^z)$, stationarity and the continuity equation yield
$c_x''(t)=k_{x-1}(t)+k_{x+1}(t)-2k_x(t)$ by differentiating once at each endpoint with opposite signs. The locality expansion at the start of Appendix~B.1 justifies twice differentiating the second moment and shifting the sums, also for the local derivatives. The initial moment and its derivative vanish by tracial orthogonality. Since $\sum_x k_x(t)=C_J(t)$, summing against $x^2$ and integrating twice proves
\[
 \Sigma^2(t)=\Sigma_{0,1}^2(t)
 =\chi_0^{-1}\sum_{x\in\mathbb Z}x^2\langle S_x^z(t)S_0^z(0)\rangle_0
 =4\|Q_t^z\|_{*,0}^2 .
 \tag{B.58}
\]
We use the triangular time window
\[
 D_{\rm win}(T)=\chi_0^{-1}\int_0^T(1-u/T)C_J(u)\,du
 =\frac{\Sigma^2(T)}{2T}.
 \tag{B.59}
\]
Omitting the susceptibility gives the raw window $\|Q_T^z\|_{*,0}^2/(2T)$ with the same exponent.

\textbf{The two variational estimates.} Put $M_\eta=\eta(\mathsf A^2+\eta^2)^{-1}$. For $Z$ in the generator domain, Cauchy--Schwarz applied to $M_\eta^{1/2}J^z$ and $M_\eta^{-1/2}Z$ gives
\[
 |(J^z,Z)_{*,0}|^2\le D(\eta)
 \big(\eta\|Z\|_{*,0}^2+\eta^{-1}\|\mathcal L Z\|_{*,0}^2\big).
\]
Conversely, $J^z=[E_0^z]+\mathcal L[C_0^z]$. The row operator with entries
$\eta^{1/2}M_\eta^{1/2}$ and $\eta^{-1/2}M_\eta^{1/2}\mathcal L$ has norm one, since its product with its adjoint is the identity by functional calculus. Applying it to $(\eta^{-1/2}[E_0^z],\eta^{1/2}[C_0^z])$ bounds $D(\eta)$ by $\eta^{-1}\|[E_0^z]\|_{*,0}^2+\eta\|[C_0^z]\|_{*,0}^2$. Combining with (B.54)--(B.55) gives, for $E_*=\mathfrak N(\mathbf E_0)$,
\[
 \frac{c}{\eta R+\eta^{-1}R^{-1}E_*^2}
 \le D(\eta)\le C\left(\eta^{-1}E_*^2+\eta R^2\right).
 \tag{B.60}
\]

\textbf{The fixed-$K$ family.} Use (B.45) with $R=\lceil\eta^{-1/(1+\nu_K)}\rceil$. For $0<\eta\le\eta_0$ with absolute $\eta_0>0$ sufficiently small this yields
\[
 c_K\eta^{-\beta_K}\le D_0^{\rm raw}(\eta)\le C_K\eta^{-p_K},\qquad
 \beta_K=\frac K{3K+20},\quad p_K=\frac{K+20}{3K+20},\quad
 c_K^{-1}+C_K\le e^{CK\log(K+2)}.
 \tag{B.61}
\]
Indeed $\nu_K/(1+\nu_K)=\beta_K$ and $(1-\nu_K)/(1+\nu_K)=p_K$. The constants can be chosen with $c_K\le1\le C_K$.

There is also a stronger family with explicit logarithmic factors. Put $T=\eta^{-1}$, $L=\log T$ and take $H=\lceil L\rceil$. For $L\ge C(K+2)\log(K+2)$ with a sufficiently large absolute $C$, choose the common group length
\[
 m=\left\lceil T^{1/(3K/2+3)} H^{-5/3}\right\rceil .
\]
Indeed $L/(3K/2+3)\ge(8+5/3)\log H$ in this range by using $\log H\le\log(2L)$ and monotonicity of $L/\log(2L)$. Thus $H^8\le m$ and $\log m\le H$. By (B.49) and (B.43) with $R=R_*$,
\[
 R\le e^{CK}T^{(K+3)/(3K/2+3)}H^{4K/3},\qquad
 E_*^2\le e^{CK}T^{-K/(3K/2+3)}H^{8K/3}.
\]
For the lower bound one also needs $R$ bounded from below. The lower estimate in (B.31) gives the same expression for $R$ with prefactor $e^{-CK}$ as a lower bound. Substitution in (B.60) gives
\[
 e^{-CK}T^{K/(3K+6)}H^{-4K/3}
 \le D(1/T)\le
 e^{CK}T^{(K+6)/(3K+6)}H^{8K/3}.
 \tag{B.62}
\]

\textbf{Matching the spatial construction to an arbitrary time.} Return to unequal lengths, set $R=R_*$ and introduce
\[
 T_*=R\sqrt{\mathcal P},\qquad Y=\log(R/\mathcal P).
\]
For $T/T_*$ bounded above and below by positive absolute constants, (B.44) and (B.60) imply
\[
 cT^{1/3}e^{-Y/3}\le D(1/T)\le CT^{1/3}e^{2Y/3}.
 \tag{B.63}
\]
In fact the lower bound is $c\sqrt{\mathcal P}$ and the upper bound is $CR/\sqrt{\mathcal P}$. We minimize the loss by increasing the lengths in successive groups.

For each large $K$ fix the integer
\[
 H=H_K=\lceil10K\log(K+2)\rceil,\qquad u=\log H .
\]
With this integer held fixed, first use continuous lengths
\[
 n_i^\circ=H^{8+\frac43(i-1)}e^{\theta(i-1)},\qquad
 0\le\theta\le\log(3/2).
 \tag{B.64}
\]
Use these lengths in (B.30) and (B.43) without ceilings for the continuous calculation. The eventual integer lengths are $n_i=\lceil n_i^\circ\rceil$. They satisfy
\[
 n_1=H^8,\qquad 1\le n_{i+1}/n_i
 \le\tfrac32 H^{4/3}+1/n_i\le2H^{4/3},\qquad
 \log N/H\longrightarrow 2/15
\]
uniformly in $\theta$. Thus (B.29) holds. The log error in the length product is at most $\sum_i 1/n_i^\circ=o(1)$. The log error from rounding the spins with the lengths already fixed is $O(1/s_1^\circ)$ by (B.31), and rounding $R$ adds $o(1)$. In particular all the following log formulae are exact for the continuous choices upon deleting the $o(1)$ terms and hold uniformly after rounding.
\[
 \begin{aligned}
 S:=\sum_i\log n_i
 &=\left(\tfrac23K^2+\tfrac{22}3K\right)u
       +\tfrac12\theta K(K-1)+o(1),\\
 \log R&=S+(3K+29)u+2(K-1)\log A+\log C_7+o(1),\\
 \log\mathcal P&=S-Ku-2K\log B_0 .
 \end{aligned}
\]
Indeed $s_1=H^{14}$, and the remaining squared-spin factors supply $A^{2(K-1)}H^{3(K-1)}\prod_{m<K} n_m$. It follows that
\[
 \begin{aligned}
 Y&=(4K+29)u+2(K-1)\log A+2K\log B_0+\log C_7+o(1),\\
 \log T_*&=L_K^0+\tfrac34\theta K(K-1)+o(1),\\
 L_K^0&=\left(K^2+\tfrac{27}2K+29\right)u
          +2(K-1)\log A-K\log B_0+\log C_7 .
 \end{aligned}
 \tag{B.65}
\]
The leading dependence on $\theta$ cancels from $Y$.

For the prescribed $L=\log T$ take the largest $K$ with $L_K^0\le L$. These starting values tend to infinity and are eventually increasing. Their increments are $O(K\log H_K)$, since $H_{K+1}-H_K=O(\log K)$ and $\log(H_{K+1}/H_K)=O(1/K)$. Choose
\[
 \theta=\frac{4(L-L_K^0)}{3K(K-1)}=O(\log H_K/K).
\]
This lies in (B.64) for all sufficiently large $L$. Rounding the lengths, spins and radius now gives $\log T_*=L+o(1)$. The integer $H_K$ entered $L_K^0$ before the matching step. In particular this argument covers every sufficiently large real $T$.

\textbf{The quantitative envelope.} By (B.65), $L=K^2u+O(Ku)$ and $Y=4Ku+2K\log(AB_0)+29u+O(1)$. Squaring yields
\[
 \frac{Y^2}{8L}=2u+2\log(AB_0)+o(1)
 =\log L+\log\log L+\log 50+2\log(AB_0)+o(1).
\]
For the second equality use $u=\log K+\log\log K+\log10+o(1)$, $\log L=2\log K+\log\log K+o(1)$ and $\log\log L=\log\log K+\log2+o(1)$. In particular $K\sim\sqrt{2L/\log L}$ and $H_K\asymp\sqrt{L\log L}$. Choose an absolute $C_A>\log50+2\log(AB_0)$, and put
\[
 f_A(L)=\log L+\log\log L+C_A,\qquad G(L)=\sqrt{8Lf_A(L)}.
\]
Then $Y\le G(L)$, so (B.63) gives the desired conductivity estimates already with $G$. We shall use $C_0=C_A+1$ for the common envelope. In particular, for $L=\log(1/\eta)$,
\[
 c\,\eta^{-1/3}e^{-\mathcal G(L)/3}
 \le D_0^{\rm raw}(\eta)\le C\,\eta^{-1/3}e^{2\mathcal G(L)/3},\qquad
 \mathcal G(L)=2\sqrt2\sqrt{L(\log L+\log\log L+C_0)}.
 \tag{B.66}
\]

For completeness the optimized estimate sharpens the admissible constants in (B.61). Write $k=K+20/3$. The differences $1/3-\beta_K$ and $p_K-1/3$ are $20/(9k)$ and $40/(9k)$. For fixed $a,b>0$ and $f(L)=\log L+\log\log L+C_0$ the maximum of $a\sqrt{Lf(L)}-bL/k$ on $L\ge L_0$ is
\[
 \frac{a^2}{2b}k\big(\log k+\log\log k+O(1)\big).
\]
Indeed for large $k$ the maximum is interior, by testing $L=k^2$ and using decay to $-\infty$ at infinity. At a maximizer,
$L=(ak/(2b))^2(f(L)+1+1/\log L)^2/f(L)$.
This gives $L/\log L\asymp k^2$, whence $L\asymp k^2\log k$ and $f(L)=2\log k+2\log\log k+O(1)$. Substitution proves the formula. With $(a,b)=(2\sqrt2/3,20/9)$ and $(4\sqrt2/3,40/9)$ one can therefore choose
\[
 \log c_K^{-1}\le\tfrac15K(\log K+\log\log K)+O(K),\qquad
 \log C_K\le\tfrac25K(\log K+\log\log K)+O(K)
\]
as $K\to\infty$. These are bounds on choices of constants in (B.61).

\textbf{Spectral mass and pointwise displacement.} Define
\[
 F(r)=\mu_0([-r,r]),\qquad B(r)=\int_{|\omega|>r}\omega^{-2}\,d\mu_0(\omega).
\]
Positivity and a split at $r$ give
\[
 F(r)\le 2rD(r),\qquad B(r)\le 2D(r)/r,\qquad
 F(r)\ge\eta D(\eta)-\eta^2 B(r).
 \tag{B.67}
\]
The first two inequalities use the lower bounds $1/(2r)$ inside the interval and $r/(2\omega^2)$ outside for the Abel kernel at $r$. The last uses its upper bounds $1/\eta$ and $\eta/\omega^2$ at $\eta$.

For $L=\log(1/r)$ use the conductivity estimates with the smaller envelope $G$ and set
\[
 \Delta_L=2\log L,\quad s_L=\tfrac34 G(L)+\Delta_L,\quad
 \eta=r e^{-s_L},\quad \delta G=G(L+s_L)-G(L).
\]
Differentiation gives $GG'=4(f_A+1+1/\log L)$ and $G''=O(\sqrt{\log L}/L^{3/2})$. Since $\Delta_L G'(L)=o(1)$ and $s_L^2\sup_{[L,L+s_L]}|G''|=o(1)$, Taylor's theorem gives
\[
 \delta G=3(f_A(L)+1+1/\log L)+o(1).
\]
The two terms in the lower bound in (B.67) obey
\[
 \begin{aligned}
 \eta D(\eta)&\ge c r^{2/3}
   \exp(-5G(L)/6-2\Delta_L/3-\delta G/3),\\
 \eta^2 B(r)&\le C r^{2/3}\exp(-5G(L)/6-2\Delta_L).
 \end{aligned}
\]
Their ratio, second to first, is at most $C\exp((\delta G-4\Delta_L)/3)\le C L^{-5/3}\log L$, hence at most $1/2$ eventually. The extra loss in the first line is $(7/3)\log L+\log\log L+O(1)$. It is absorbed because
\[
 \mathcal G(L)-G(L)=\frac{\sqrt{8L}}{\sqrt{f_A(L)+1}+\sqrt{f_A(L)}}
 \asymp\sqrt{L/\log L}.
\]
Together with (B.67) this proves
\[
 c r^{2/3}e^{-5\mathcal G(L)/6}\le F(r)\le
 C r^{2/3}e^{2\mathcal G(L)/3},\qquad
 \lim_{r\downarrow0}\frac{\log\mu_0([-r,r])}{\log r}=\frac23 .
 \tag{B.68}
\]
No regularity of the spectral measure was assumed.

For $|\omega|\le1/t$, $|\sin(\omega t/2)|\ge|\omega|t/\pi$. On the entire line the variance kernel is bounded by $t^2\min(1,4/(\omega t)^2)\le5t^2/(1+\omega^2t^2)$. Equations (B.57)--(B.58) consequently give
\[
 \frac{16}{\pi^2}t^2 F(1/t)\le \Sigma^2(t)\le20tD(1/t).
 \tag{B.69}
\]
In particular, for every sufficiently large $t$,
\[
 c\,t^{4/3}e^{-5\mathcal G(\log t)/6}
 \le\Sigma^2(t)\le C\,t^{4/3}e^{2\mathcal G(\log t)/3}.
 \tag{B.70}
\]

The corresponding fixed-$K$ bounds follow directly as well. In (B.67) take
$\eta=\delta_K r^{(1+p_K)/(1+\beta_K)}$ with $\delta_K=\min(1,(c_K/(4C_K))^{1/(1+\beta_K)})$. For $r\le\min(1,\eta_0)$, $\eta\le r$ and $\eta^2B(r)\le c_K\eta^{1-\beta_K}/2$. Thus, with
\[
 q_K'=(1+p_K)\frac{1-\beta_K}{1+\beta_K}
       =\frac{2(K+10)^2}{(3K+20)(K+5)},
\]
we have $c_K' r^{q_K'}\le F(r)\le C_K' r^{1-p_K}$ and
$c_K' t^{2-q_K'}\le\Sigma^2(t)\le C_K' t^{1+p_K}$ after adjusting constants. Their reciprocals on the lower side and their values on the upper side are bounded by $\exp(CK\log(K+2))$ by (B.61).

Dividing logarithms in (B.66), (B.68) and (B.70), and using (B.59), proves
\[
 \lim_{\eta\downarrow0}\frac{\log D_0^{\rm raw}(\eta)}{\log(1/\eta)}=\frac13,\quad
 \lim_{T\to\infty}\frac{\log D_{\rm win}(T)}{\log T}=\frac13,\quad
 \lim_{t\to\infty}\frac{\log\Sigma^2(t)}{\log t}=\frac43=\frac2z .
\]
All four logarithmic exponents, including the spectral exponent, converge with error $O(\sqrt{\log\log x/\log x})$ for the respective large variable $x=1/\eta,T,t,1/r$. In particular $z=3/2$. This completes the proof of the zero-field conductivity, spectral-mass and pointwise MSD assertions of Theorem~\ref{thm:xxx-tracial}. The domain-wall and uniform-bias assertions are proved in Appendix~C. $\square$

\textbf{Remark~B.11 (projection away from all conserved vectors).} Let $B_s^z=[b_{s,0}^z]$ and let $P_{\rm cons}$ be the orthogonal projection onto the entire kernel of the extensive generator. For all sufficiently large $s$, with $\mathcal G$ as in Theorem~\ref{thm:xxx-tracial},
\[
 c s^2 e^{-\mathcal G(3\log s)}
 \le \|(I-P_{\rm cons})B_s^z\|_{*,0}
 \le \sqrt{\frac{2c_s}{9}\left(c_s-\frac34\right)}
 \le C s^2 .
 \tag{B.71}
\]
Since $\mathcal G(3\log s)=o(\log s)$, (B.71) immediately gives $\|(I-P_{\rm cons})B_s^z\|_{*,0}\ge c_\varepsilon s^{2-\varepsilon}$ for every $\varepsilon>0$ and all sufficiently large $s$. Thus a single scattering row retains its spin exponent even after optimal subtraction of conserved vectors.

To prove this, use the Pauli orbit basis and let $P_{\le m}$ retain words of span at most $m$ sites. In the coefficient calculation write $q=q_s$, $c=c_s$. The brackets in (B.4) are legitimate in the generator graph by (B.6), (B.2) and the same individual-shell summation as in (B.48) for fixed $s$. For $\mathcal T_s j_0$ use the reflected (B.3). For any orbit in $B_s^z$, fix the rightmost occupied site. Summing the possible preceding identity sites contributes $\sum_{k\ge0}\lambda_1^k=q^2$ to its coefficient. By (B.5) a nonidentity changes rank by one and the auxiliary must finish at rank zero, so only odd numbers of letters occur. The one-letter part is $(4c/3)[S_0^z]$, by the scalar part of $q^2 M_a(T^z)$. Remove it to obtain $B_s^\perp$. This subtraction is conserved by the continuity equation.

There is a coefficientwise limit $B_\infty^{(3)}$ of the three-letter part with
\[
 \|P_{\le m}(B_s^\perp-B_\infty^{(3)})\|_{*,0}\le C m^2/s^2
 \qquad(1\le m\le s^2).
 \tag{B.72}
\]
Only finite projections of this formal array are needed. Indeed for letters $a,b,d$ from right to left at successive gaps $u,v\ge1$ the rank path must be $1,2,1,0$, since zero is absorbing. Put $Q'_{ab}=\{T^a,T^b\}-2c\delta_{ab}I/3$. The first transition, including $q^2$, gives $-Q'_{az}/2$. The next two, by (B.5), give the coefficient
\[
 -\frac{3}{2q^4}\lambda_2^{u-1}\lambda_1^{v-1}\tau_s(Q'_{bd}Q'_{az})
 =-\frac{c(4c-3)}{10q^4}\lambda_2^{u-1}\lambda_1^{v-1}
 \left(\delta_{ab}\delta_{dz}+\delta_{bz}\delta_{ad}
                     -\tfrac23\delta_{bd}\delta_{az}\right).
\]
Here the last scalar contraction of $C_T^d C_T^b$ against $Q'_{az}$ is $2\tau_s(Q'_{bd}Q'_{az})$. The invariant traceless symmetric tensor has the displayed form by multiplicity one, with constant obtained at $a=b=d=z$ using
$\tau_s((T^z)^4)=(2s+1)^{-1}\sum_{k=-s}^s k^4=c(3c-1)/15$. Each coefficient differs from its limit by $O(m/s^2)$ on $O(m^2)$ gap pairs. For five or more letters the first emission is fixed and at least four further emissions must occur within $m$ sites. Until the fifth emission the rank is bounded by five, so each specified emission costs at most $C/q^2$ in squared mass by Lemma~B.1. Sum over the positions of the next four emissions, retaining all later possibilities by isometry. The squared norm is at most
$Cq^4 c q^{-2}(m/q^2)^4\le Cm^4/s^4$. The rank recursion applies to these prescribed occupancy patterns by the sector orthogonality proved after (B.5). Together these estimates prove (B.72).

For fixed span, $[\mathcal T_s j_0]$ converges in its coefficients to $-J^z/3$. Indeed (B.26) vanishes on the antisymmetric current, so the rightmost letter is at $0$ or $1$. At the bond the scalar auxiliary part gives $\rho_s j_0$ by (B.24) and its proof. The remaining ranks are at most four by the four factors of $F$. Returning to zero within a fixed span requires a nonidentity emission there, of total squared mass $O_m(q^{-2})$ by the same recursion up to the first emission. At most two right endpoints contribute to an orbit. Thus for every local extensive $Z$, skew-adjointness and (B.4) imply
\[
 (B_\infty^{(3)},\mathcal L Z)_{*,0}
 =\lim_{s\to\infty}(J^z-[\mathcal T_s j_0],Z)_{*,0}
 =\tfrac43(J^z,Z)_{*,0}.
\]
Put $d_s=\|(I-P_{\rm cons})B_s^z\|_{*,0}$. Summing the covariance in (B.4) and subtracting the squared norm of the one-letter part gives
\[
 d_s^2\le\|B_s^\perp\|_{*,0}^2=\frac{c_s}{3}(2q_s^2-1)-\frac{4c_s^2}{9}=\frac{2c_s}{9}\left(c_s-\frac34\right).
\]
For the lower bound set $G_s=\mathcal G(3\log s)$ and $T=s^3e^{-5G_s/4-b}$ with $b>0$ fixed. Since $T\to\infty$, the construction in (B.64)--(B.66) gives $R=R_*$, $T_*=R\sqrt{\mathcal P}=Te^{o(1)}$ and $Y=\log(R/\mathcal P)\le\mathcal G(\log T)\le G_s$ by eventual monotonicity.
The identity $R=T_*^{2/3}e^{Y/3}$ implies $(R/s^2)e^{Y/2}=\exp(\tfrac56(Y-G_s)-\tfrac23 b+o(1))\le e^{-2b/3+o(1)}$ and $R/s^2\le e^{-G_s/2-2b/3+o(1)}\to0$.
The trial charge of Proposition~B.10 satisfies $(J^z,Z_R)_{*,0}=1/8$. Equations (B.44) and (B.54)--(B.55) yield $P_{\le4R}\mathcal L Z_R=\mathcal L Z_R$ and $\|\mathcal L Z_R\|_{*,0}\le C(R\mathcal P)^{-1/2}=CR^{-1}e^{Y/2}$.
Since $4R\le s^2$ eventually, we can apply (B.72) at $m=4R$. Using $(B_\infty^{(3)},\mathcal LZ_R)_{*,0}=\tfrac43\cdot\tfrac18=\tfrac16$, we obtain, for $b$ sufficiently large and then $s$ sufficiently large,
\[
 \left|(B_s^\perp,\mathcal LZ_R)_{*,0}-\tfrac16\right|\le C\frac{R^2}{s^2}\|\mathcal LZ_R\|_{*,0}\le C\frac{R}{s^2}e^{Y/2}\le\tfrac1{12}.
\]
Since $\mathcal L Z_R\perp\ker\mathcal L$ by skew-adjointness and $B_s^z-B_s^\perp$ is conserved, Cauchy--Schwarz gives
\[
 d_s\ge\frac{1}{12\|\mathcal L Z_R\|_{*,0}}\ge cR e^{-Y/2}=cT_*^{2/3}e^{-Y/6}\ge c s^2 e^{-(5G_s+Y)/6}\ge c s^2 e^{-G_s}.
\]

\section{Pointwise Domain-Wall Linear Response $t^{2/3}$ and Finite-Field Ballistic Transition}
\label{app:domain-wall}

Appendix~C proves Theorem~\ref{thm:xxx-tracial}(b)--(c). In particular, (C.50) and the upper estimate preceding (C.51) establish the two-sided small-bias Drude bound \eqref{eq:small-bias} and fix the logarithmic exponent at $2$.

\textbf{Theorem~C.1.} In the infinite-temperature spin-$1/2$ isotropic Heisenberg chain the linear response of the magnetization transferred across a step satisfies
\[
 \displaystyle\lim_{t\to\infty}\frac{\log g(t)}{\log t}=\frac23.
\]
For a homogeneous dimensionless magnetization bias $h$ the raw Drude weight satisfies
\[
 c h^2\log(1/|h|)\le D_{\rm Drude}^{\rm raw}(h)
 \le C_\epsilon |h|^{2-\epsilon}
 \qquad (0<|h|\le h_0,\ \epsilon>0).
\]
It is positive at every finite $h\ne0$. Consequently
\[
 \lim_{h\to0}\frac{\log D_{\rm Drude}^{\rm raw}(h)}{\log|h|}=2,
 \qquad
 z_{\rm MSD}(0)=\frac32,\qquad z_{\rm MSD}(h)=1\quad(h\ne0).
\]

For $x$ large write $L=\log x$ and $\Lambda(x)=\sqrt{L\log L}$. We use $e^{\pm O(\Lambda(x))}$ for a positive factor between $e^{-C\Lambda(x)}$ and $e^{C\Lambda(x)}$. The zero-bias estimates proved below are
\[
 \begin{aligned}
 g(t)&=t^{2/3}e^{\pm O(\Lambda(t))},&
 \Sigma_{0,1}^2(t)&=t^{4/3}e^{\pm O(\Lambda(t))},\\
 D_{0,1}^{\rm raw}(\eta)&=\eta^{-1/3}e^{\pm O(\Lambda(1/\eta))}.
 \end{aligned}                                                    \tag{C.1}
\]
Both time estimates hold at each sufficiently large time. The infinite-volume limit precedes all long-time and small-frequency limits.

\subsection{Exact domain-wall linear-response identity and nonzero-momentum representation}

Put $S_x^\alpha=\sigma_x^\alpha/2$, $h_x=\mathbf S_x\cdot\mathbf S_{x+1}$, $H=\sum_x h_x$, $\mathcal L A=i[H,A]$ and $\alpha_t=e^{t\mathcal L}$. Write $\theta_x$ for translation by $x$ and $\tau$ for the normalized product trace. With $q_x=S_x^z$ and $\mathbf j_x=\mathbf S_x\times\mathbf S_{x+1}$,
\[
 j_x^z=S_x^x S_{x+1}^y-S_x^y S_{x+1}^x,\qquad
 \mathcal L\mathbf S_x=\mathbf j_{x-1}-\mathbf j_x .
\]
Indeed $i[h_x,S_x^\alpha]=-j_x^\alpha$ by the spin commutation relations, and $h_x$ commutes with $\mathbf S_x+\mathbf S_{x+1}$. We abbreviate $j_x^z$ to $j_x$ in scalar formulas.

\textbf{Orientation and normalization.} The wall state is the product state with one-site densities
\[
 \rho_{h,y}=\frac{e^{h\epsilon_y q_y}}{2\cosh(h/2)},\qquad
 \epsilon_y=2\mathbf1_{\{y>0\}}-1.
\]
Thus on a finite interval its density is proportional to
$\exp(h\sum_{y>0}S_y^z-h\sum_{y\le0}S_y^z)$. The right magnetization is $\tfrac12\tanh(h/2)$ and the left magnetization is its negative. We count transfer into the left half, equivalently the loss on the right. Denote expectation in the wall state by $\langle\cdot\rangle_h^{\rm w}$ and set
\[
 I_x(t)=\int_0^t\alpha_s(j_x)\,ds,\quad
 \Delta M_h(t)=\lim_{N\to\infty}\sum_{x=1-N}^0
       \langle\alpha_t(q_x)-q_x\rangle_h^{\rm w},\quad
 g(t)=\left.\partial_h\Delta M_h(t)\right|_{h=0}.
\]
The finite sum is $\langle I_{-N}(t)-I_0(t)\rangle_h^{\rm w}$. Reflection $y\mapsto1-y$ maps this wall to the reflected right-gain convention described immediately before \eqref{eq:dw-id} and the left gain to the right gain. It preserves $H$ and sends $j_x$ to $-j_{-x}$, hence $I_0(t)$ to $-I_0(t)$. Thus $-\langle I_0(t)\rangle_h^{\rm w}=\langle I_0(t)\rangle_{{\rm dw},h}$, and both conventions give the same $g(t)$.

In a homogeneous product state with either bias the current expectation is zero at all times. Indeed the finite-volume density commutes with every exchange bond and the single-site transverse means vanish.

We detail the locality used here. For any fixed local observable $A$, the evolution on the interval enlarged by $\ell$ sites at each end differs from the full evolution by at most $C_A e^{-c(\ell-v|t|)}$ in operator norm. This is the finite-range Lieb--Robinson bound \cite{LiebRobinson1972}, applied by integrating the commutators with the two omitted boundary bonds. For a direct derivation in finite volume, fix $B$ and let $c_B(X,t)$ be the supremum of $\|[\alpha_t(A),B]\|_{\rm op}$ over norm-one $A$ supported in $X$. In the derivative of the commutator use the Jacobi identity with $H_X'=\sum_{b\cap X\ne\varnothing} h_b$, where $b$ runs over bonds. The part $i[\alpha_t(H_X'),[\alpha_t(A),B]]$ generates an isometry. Integrating the other part gives, for $t\ge0$,
\[
 c_B(X,t)\le c_B(X,0)+2\sum_{b\cap X\ne\varnothing}
                 \|h_b\|_{\rm op}\int_0^t c_B(b,s)\,ds .
\]
Iteration gives chains of intersecting bonds ending at the support of $B$, with at most three choices after the first bond. The remainder tends to zero by the factorial from the ordered integrals and $c_B\le2\|B\|_{\rm op}$. Apply this to either omitted boundary bond and integrate once more to compare the two evolutions by Duhamel's formula. The resulting bound is at most $C_A\sum_{n\ge\ell}(C|t|)^n/n!$, uniformly in the larger volume and also for reversed time. Weighting the summands by $e^{n-\ell}$ proves the estimate and the Cauchy property defining the infinite evolution. It applies also to the first two time derivatives by starting with $\mathcal L^j A$, $j=1,2$. For $B$ supported on $m$ sites the product rule gives $|\partial_h\langle B\rangle_h^{\rm w}|\le m\|B\|_{\rm op}$. In successive interval approximations of $I_{-N}$, the terms of radius less than $N/2$ have homogeneous expectations, and the remaining derivative is bounded by
\[
 C|t|\sum_{\ell\ge N/2-2}(1+\ell)e^{-c(\ell-v|t|)}.
\]
The homogeneous expectation of each interval evolution vanishes by the same bond commutation. Thus $\Delta M_h(t)=-\langle I_0(t)\rangle_h^{\rm w}$, also after differentiation at zero.

Define
\[
 C(x,t)=\tau(\alpha_t(q_x)q_0),\quad G(x,t)=\tau(\alpha_t(j_x)j_0),
 \quad K_x(t)=\tau(I_0(t)I_x(t)).
\]
Locality and product factorization give exponential decay in $|x|$ on compact time intervals. Summing the continuity equation gives $\sum_x C(x,t)=\chi_0=1/4$, since $C(x,0)=\delta_{x0}/4$. Differentiation at zero inserts $\sum_y\epsilon_y q_y$. In the difference of the evolved and initial means the uniform part cancels by the sum rule. The remaining pairs $x\le0<y$ give, by reflection and absolute convergence,
\[
 g(t)=2\sum_{x\le0<y} C(x-y,t)
     =2\sum_{r\ge1}r C(r,t)=\sum_x |x|C(x,t).                      \tag{C.2}
\]
There are exactly $r$ pairs with $y-x=r$. The derivative is taken with respect to $h$ itself.

Stationarity moves one time derivative to the other observable with a minus sign. With $\nabla^2 f(x)=f(x-1)-2f(x)+f(x+1)$ this gives
\[
 \partial_t^2 C(x,t)=\nabla^2 G(x,t),\qquad
 K_x(t)=2\int_0^t(t-s)G(x,s)\,ds .
\]
In the second equality use traciality, stationarity and bond reflection, under which both currents change sign. Since $\partial_t C(x,0)=0$ by the Pauli trace,
$2(C(x,t)-C(x,0))=\nabla^2 K_x(t)$. Summation by parts against $|x|$ and $x^2$ uses respectively $\nabla^2|x|=2\delta_{x0}$ and $\nabla^2 x^2=2$. Hence
\[
 \quad g(t)=K_0(t)=\tau(I_0(t)^2),\qquad
 M_2(t):=\sum_x x^2 C(x,t)=\sum_x K_x(t).\quad                   \tag{C.3}
\]
This positivity argument requires no sign condition on $C(x,t)$.

\textbf{Momentum fibers.} For a centered local density $B$, let $[B]_p$ denote the formal sum $\sum_x e^{-ipx}\theta_x B$, $p\in(-\pi,\pi]$. The Hilbert space at $p$ is the completion modulo null vectors for
\[
 ([B]_p,[D]_p)_p=\sum_y e^{-ipy}\tau(B^\dagger\theta_yD),\qquad
 [\theta_y B]_p=e^{ipy}[B]_p .
\]
Positivity follows by taking the ordinary squared norm of the sum over $N$ consecutive sites divided by $N$ and passing to the limit. The $p=0$ space carries the per-unit-length inner product $\langle\cdot,\cdot\rangle_{*,0}$. For centered densities put
\[
 \mathfrak N(v)=\sup_{a\ne0}
 \frac{\|\sum_x a_x\theta_xv\|_2}{\|a\|_{\ell^2}},
 \qquad \|v\|_2^2=\tau(v^\dagger v),
\]
where the coefficients have finite support. Fourier diagonalization of the translation Gram matrix gives $\mathfrak N(v)=\sup_p\|[v]_p\|_p$ for local $v$. The reverse inequality follows also by using long truncated plane waves. For support in an interval of length $m$,
\[
 \mathfrak N(v)\le\sqrt{2m+1}\|v\|_2,\qquad
 \mathfrak N(\mathcal Lv)\le C(m+2)^{3/2}\|v\|_2.                 \tag{C.4}
\]
Only overlapping translations contribute, and at most $m+1$ bonds act. Thus exponentially convergent interval approximations also converge in these graph norms. Locality makes $\alpha_t$ a strongly continuous unitary group on every fiber. Indeed the approximations converge there uniformly on compact time intervals, stationarity preserves the inner product term by term, and $\alpha_{-t}$ supplies the inverse. Differentiation on local vectors gives the skew-adjoint generator $\mathcal L_p$ restricted to these vectors.

Let $\nu_p,\mu_p$ be the spectral measures of $-i\mathcal L_p$ on $q_p=[q_0]_p$, $J_p=[j_0]_p$, respectively. Orthogonality of Pauli words gives their masses $1/4$ and $1/8$. In particular $J^z=J_0$ has $\|J^z\|_{*,0}^2=1/8$. Define
\[
 S(p,t)=\sum_x e^{-ipx}C(x,t),\qquad K(p,t)=\sum_x e^{-ipx}K_x(t),
 \qquad H_t(\omega)=\frac{4\sin^2(t\omega/2)}{\omega^2},\quad H_t(0)=t^2 .
\]
Reflection and traciality make the time correlations real and even. The spectral theorem and $\mathcal L_p q_p=(e^{-ip}-1)J_p$ give
\[
 \begin{aligned}
 S(p,t)&=\int e^{it\omega}\,d\nu_p(\omega),&
 K(p,t)&=\int H_t(\omega)\,d\mu_p(\omega),\\
 \omega^2\,d\nu_p(\omega)&=\kappa(p)^2\,d\mu_p(\omega),&
 \kappa(p)&=2\sin(p/2).
 \end{aligned}                                                    \tag{C.5}
\]
The measure identity follows by projecting the continuity equation onto each Borel frequency set and squaring the norm. In particular $\mu_p(\{0\})=0$ for $p\ne0$. Fourier inversion gives
\[
 \displaystyle
 g(t)=\int_{-\pi}^{\pi}K(p,t)\frac{dp}{2\pi}
 =\int_{-\pi}^{\pi}\frac{2[\chi_0-S(p,t)]}{4\sin^2(p/2)}
             \frac{dp}{2\pi},\qquad
 0\le K(p,t)\le\frac{4\chi_0}{\kappa(p)^2}\quad(p\ne0).           \tag{C.6}
\]
The ratio has its continuous extension at zero. With $Q_t^z=\int_0^t\alpha_s(J^z)\,ds$,
\[
 K(0,t)=-\partial_p^2 S(0,t)=M_2(t)=\|Q_t^z\|_{*,0}^2,\qquad
 \Sigma_{0,1}^2(t)=4M_2(t).
\]
In particular $g(t)$ and $M_2(t)$ both start with $t^2/8$, whereas the normalized mean-square displacement starts with $t^2/2$. The raw Abel integral is
\[
 D_p(\eta)=\int\frac{\eta}{\eta^2+\omega^2}\,d\mu_p(\omega)
 =\eta\|(\eta-\mathcal L_p)^{-1}J_p\|_p^2 .
\]
At $p=0$ the Kubo--Mori inner product at zero inverse temperature and zero bias is tracial, so
\[
 D_0(\eta)=D_{0,1}^{\rm raw}(\eta)=\int_0^\infty e^{-\eta t}
 \langle J^z(t),J^z(0)\rangle_{*,0}\,dt,\qquad
 \mathscr D(\eta)=4D_{0,1}^{\rm raw}(\eta).
\]
Equation (C.6) makes the width of the momentum interval with large response essential.

\subsection{Adjacent-scale primitive differences and the pointwise exponent}

The proof uses a local primitive of the current. The primitive serves two purposes. Its remainder controls the resolvent from above at every momentum. Differences of primitives at adjacent scales correct the two endpoints of a quadratic charge, giving a lower bound on an interval of momenta. We track the dependence on the number of auxiliary spins to obtain (C.1). Extend $\Lambda$ to small positive arguments by replacing $x$ with $\max(x,e^e)$.

\textbf{Lemma~C.2 (local current primitive).} There are absolute constants $A,C$ such that, for every integer $R\ge1$, centered Hermitian vector densities $\mathbf C_R,\mathbf E_R$ supported in $[-R-2,R+2]$ satisfy
\[
 \begin{gathered}
 \mathbf j_0=\mathcal L\mathbf C_R+\mathbf E_R,\\
 \mathfrak N(C_R^\alpha)\le CR,\qquad
 \mathfrak N(E_R^\alpha)\le CR^{-1/2}e^{A\Lambda(R)},\qquad
 \|C_R^\alpha\|_{\rm op}\le CR^2 .
 \end{gathered}                                                  \tag{C.7}
\]
The first equality holds on the original bond before summing translations. The longitudinal densities are invariant under rotations about the $z$ axis.

\textbf{Proof. Single auxiliary spin.} Let $\mathbf T$ have spin $s\ge1/2$, $q_s=s+1/2$, $c_s=s(s+1)$ and let $\tau_s$ be the normalized auxiliary trace. Set
\[
 F_{s,x}=\frac{\tfrac12+\boldsymbol\sigma_x\cdot\mathbf T}{q_s},
 \qquad U_{[a,b]}=F_{s,b}\cdots F_{s,a}.
\]
We often suppress $s$ on a gate. The identity $(\boldsymbol\sigma\cdot\mathbf T)^2=c_s-\boldsymbol\sigma\cdot\mathbf T$ gives $F^\dagger=F=F^{-1}$. Under conjugation by rotations the auxiliary matrix space has one copy of each integer spin $\ell=0,\ldots,2s$. We call $\ell$ its rank. Throughout the proof we use the elementary spin addition rule $V_a\otimes V_b=\bigoplus_{j=|a-b|}^{a+b}V_j$, which follows by multiplying the weight sums $\sum_{m=-a}^a z^m$ and $\sum_{m=-b}^b z^m$ and subtracting successive highest-weight sums. In particular a vector operator changes rank by at most one.

Here are the rank probabilities for conjugation of an auxiliary input by $F$ at an unused physical site. Write $L_D,R_D$ for left and right multiplication by $D$, $\mathbf D=L_{\mathbf T}-R_{\mathbf T}$, $\mathbf A=L_{\mathbf T}+R_{\mathbf T}$. In the orthonormal physical basis $I,\sigma^\alpha$, expansion of $F X F$ gives the coefficient maps
\[
 1-\frac{\mathbf D^2}{2q_s^2},\qquad
 \frac1{q_s^2}\left(\frac{A^\alpha}{2}
                 -\frac{[\mathbf D^2,A^\alpha]}4\right).
\]
Indeed the scalar coefficient is $(X/4+\sum_\alpha T^\alpha X T^\alpha)/q_s^2$ and the vector coefficient uses $\sigma^a\sigma^b=\delta_{ab}I+i\epsilon_{abc}\sigma^c$ with summation over $c$. The diagonal rank block of $\mathbf A$ vanishes since a vector on rank $\ell$ is proportional to $\mathbf D$ there and $\mathbf D\cdot\mathbf A=0$. The squared norms summed over vector components from a unit rank-$\ell$ input to ranks $\ell\mp1$ are
\[
 w_\ell^-=\frac{\ell(4q_s^2-\ell^2)}{2\ell+1},\qquad
 w_\ell^+=\frac{(\ell+1)(4q_s^2-(\ell+1)^2)}{2\ell+1}.
\]
In fact their sum is $4c_s-\ell(\ell+1)$ by $\mathbf A^2$, and self-adjointness gives $(2\ell+1)w_\ell^+=(2\ell+3)w_{\ell+1}^-$, determining them from $w_0^-=0$. The commutator above now gives
\[
 p_\ell^-=\frac{(\ell+1)^2 w_\ell^-}{4q_s^4},\qquad
 p_\ell^+=\frac{\ell^2 w_\ell^+}{4q_s^4},\qquad
 p_\ell^--p_\ell^+
 =\frac{\ell(\ell+1)(4q_s^2+\ell(\ell+1))}{4q_s^4(2\ell+1)}
 \ge\frac{\ell}{2q_s^2}.                                         \tag{C.8}
\]
The remaining probability stays at $\ell$. The pullback of each output rank projection under the isometry commutes with rotations, hence is scalar on each input rank. The squared rank weights therefore evolve by this Markov chain even with spectator factors. Rank zero is absorbing. After $w$ unused sites the auxiliary nonscalar part has norm at most
\[
 \sqrt{2s}\,e^{-w/(4q_s^2)}\|X\|_2,                              \tag{C.9}
\]
by bounding its squared norm by the first rank moment.

For $o$ supported to the left of or at $b$ define
\[
 \mathcal T_s o=\lim_{a\to-\infty}\tau_s(U_{[a,b]}^\dagger o U_{[a,b]}),
 \qquad b_{s,x}^\alpha=\lim_{a\to-\infty}
      \tau_s(U_{[a,x]}^\dagger T^\alpha U_{[a,x]}).
\]
The limits hold even before taking the trace, with a scalar auxiliary output. Indeed further gates fix the scalar part and preserve the norm of the remainder. The estimate (C.9) controls the error of projection to the physical interval already traversed. The same argument for $U o U^\dagger$ gives a rightward isometry. Finite-interval trace duality makes the two limiting isometries adjoints, hence inverse unitaries on tracial $L^2$. They commute with translations. All these constructions preserve uniform operator bounds, by unitary conjugation and contractive conditional expectation.

Write $P_{12}$ for the physical swap. From $h_1=P_{12}/2-I/4$ and the spin commutator,
\[
 [h_1,F_2F_1]=\frac{F_2-F_1}{2q_s},\qquad
 [H_{[a,b]},U_{[a,b]}]=\frac{U_{[a,b]}F_a-F_bU_{[a,b]}}{2q_s},      \tag{C.10}
\]
where the interval Hamiltonian contains its internal bonds. For the first identity use $(F_1F_2-F_2F_1)P_{12}=(F_2-F_1)/q_s$, and sum the resulting differences for the second. Conjugation of an observable strictly inside the interval gives its conjugated derivative and two boundary commutators. The right one vanishes if the observable misses $b$. The left one disappears under $\tau_s$, since $[F_a,F_a X F_a]=[X,F_a]$ with $X$ independent of site $a$ and the auxiliary coefficients of this commutator have trace zero. The omitted outer left bond acts only on the difference of consecutive left cutoffs, exponentially small by (C.9). The right cutoff may be taken beyond the support of the derivative. Thus $\mathcal L\mathcal T_s o=\mathcal T_s\mathcal L o$ on local inputs. Successive cutoff differences converge in the graph norm by (C.4). The same commutation holds for exponentially localized inputs by graph approximation and closedness on ordinary $L^2$.

For the spin at the cut, the local identity is
\[
 i[h_1+F_1/(2q_s),F_1\mathbf T F_1]
   =F_1F_2\mathbf j_1 F_2F_1-\mathbf j_1.
\]
Indeed $F_1\mathbf T F_1=\mathbf T+\mathbf S_1-(F_2F_1)^\dagger\mathbf S_1(F_2F_1)$. On the last conjugate (C.10) cancels the incoming commutator, and $[F_2,\mathbf S_1]=0$. The preceding gates supply the term $F_1/(2q_s)$ by (C.10), with the same vanishing left boundary. Consequently
\[
 \mathcal L b_{s,x}^\alpha=\mathcal T_s j_x^\alpha-j_x^\alpha,\qquad
 \tau(b_{s,0}^\alpha b_{s,d}^\alpha)
   =\frac{c_s}{3}(1-q_s^{-2})^{|d|},\qquad
 \mathfrak N(b_{s,0}^\alpha)\le C s^2.                            \tag{C.11}
\]
For the covariance cancel the common prefix in the joint trace. Each remaining physical trace acts by the scalar partial-trace coefficient $1-\mathbf D^2/(2q_s^2)$ derived immediately above (C.8) (which acts by $1-q_s^{-2}$ at rank one). Summing the resulting geometric sequence gives the last bound.

\textbf{Several rows of gates.} For spins $s,v$ put
\[
 \mathscr R_{s,v}=\sum_{\ell=|s-v|}^{s+v}(-1)^{s+v-\ell}P_\ell ,
\]
where $P_\ell$ is the coupled-spin projection. With $\mathbf U,\mathbf T$ the two spins, the parts of $F_s F_v$ symmetric in the two gates depend on $\mathbf U+\mathbf T$ and $\mathbf U\cdot\mathbf T$. The antisymmetric part is proportional to $i\boldsymbol\sigma\cdot(\mathbf U\times\mathbf T)$. Since
$[(\mathbf U+\mathbf T)^2,U^\alpha]=2i(\mathbf U\times\mathbf T)^\alpha$, this vector connects only adjacent coupled spins. Thus
\[
 \mathscr R_{s,v} F_s F_v\mathscr R_{s,v}=F_v F_s .               \tag{C.12}
\]
Multiplying along the interval exchanges entire rows, so the $\mathcal T_s$ commute. Here and below finite products of rows converge by applying (C.9) one row at a time, approximating each output by a finite interval before processing the next. Equivalently, at a common receding left boundary the error is bounded by the sum of the single-row errors if one allocates successive portions of the available interval to the rows. This follows by telescoping the replacements and using the isometries on all remaining rows.

We describe a finite-dimensional compression of the action of a new row. For an ordered list $a_1,\ldots,a_m$ of old spins put $Z=U_{a_1,[l,-1]}\cdots U_{a_m,[l,-1]}$, using the spin as an extra index on $U$. The limit of $Z^\dagger X Z$ as $l\to-\infty$ defines an isometry $\iota$ from the matrices on sites $1,0$ and the old spins to physical $L^2$. In fact the first conjugation eliminates the first auxiliary factor by (C.9) with the others as spectators, and iteration eliminates all of them. In particular, on a finite interval the norm of the difference from the scalar output is bounded by twice the sum of the errors (C.9) for the allocated portions. The two physical sites remain untouched. The vector $\mathcal T_{a_m}\cdots\mathcal T_{a_1}j_0^\alpha$ equals $\iota X$ where $X$ is obtained by conjugating $j_0^\alpha$ successively by $F_{a_i,1}F_{a_i,0}$ in the convention $o\mapsto V^\dagger o V$. This follows by commuting gates on disjoint factors. Order the matrix factors as
\[
                1,\ 0,\ a_m,\ldots,a_1
\]
and call their spins $t_1,\ldots,t_M$. For a fresh spin $s$ let
\[
 W=\mathscr R_{s,t_M}\cdots\mathscr R_{s,t_1},\qquad
 \Phi X=\tau_s\big(W(X\otimes I_s)W^\dagger\big).
\]
Here $\mathscr R_{s,1/2}=F_s$. For every integer $k\ge0$,
\[
                       \iota^\dagger\mathcal T_s^k\iota=\Phi^k .    \tag{C.13}
\]
To see this, write $U_s$ for the new left prefix and $R=\mathscr R_{s,a_m}\cdots\mathscr R_{s,a_1}$. Then $Z U_s=R U_s Z R^\dagger$ by (C.12). In the conjugation the outer auxiliary change of basis cancels on taking the scalar limit. The inner one acts by $R^\dagger F_{s,0}F_{s,1}=W$ on $X$. The enlarged embedding thus has prefix $U_s Z$. For $k$ new rows move each through $Z$ alone, leaving their mutual order fixed. More explicitly, with $U^{(b)}$ the $b$th fresh prefix and $R^{(b)}$ its exchange product,
\[
 Z U^{(1)}\cdots U^{(k)}
   =R^{(1)}\cdots R^{(k)}\,U^{(1)}\cdots U^{(k)} Z
      (R^{(k)})^\dagger\cdots(R^{(1)})^\dagger .
\]
This follows inductively since $R^{(b)}$ commutes with $U^{(a)}$ for $a\ne b$. The resulting matrix is conjugated successively by $k$ copies of $W$ with distinct fresh factors. Pairing against $\iota Y$ in the enlarged embedding inserts $Y$ tensored with $k$ identities, since the new prefixes act first on $Y$ and commute with it. Tracing the new factors in order gives (C.13).

Different words of a fixed multiset with some factors omitted admit a common embedding. Prepend the omitted rows with identity inputs to the prefix, then use (C.12) to reorder it. Each reordering acts on the matrix space by an auxiliary unitary conjugation. Formula (C.13) for $k=1$ shows that this change of coordinates intertwines the compression maps. This observation permits a bound on powers of a polynomial in $\Phi$ to be proved on individual words in their natural orders and then added in the common space.

Let $\Pi_j$, $j=0,1,2$, project onto words having exactly $j$ nonidentity letters at $0,1$. Each $P\in\{I,\Pi_0,\Pi_1,\Pi_2\}$ commutes with the embedding in the sense $P\iota=\iota P$, and with the reorderings. In natural order the projected matrix $PX$ has total adjoint rank one, or vanishes. Every prefix has rank at most two. Indeed after fixing a suffix of the row list in order of application, its conjugations are internal to the prefix containing that suffix and the physical pair, hence preserve the rank there. Before those conjugations only the physical pair in that prefix can be nontrivial. The single-site projections commute with all prefix Casimirs. In particular total rank one can reside entirely on the old spins when $P=\Pi_0$.

\textbf{Uniform estimate for a new scale.} We give the constants needed when the number of scales grows. Let $n$ be a sufficiently large integer, $w=\log n$, $1\le k_*\le w$, and choose
\[
 s_1=n^4,\qquad s_i=\lceil \sqrt n\,w^{300}s_{i-1}\rceil
 \quad(2\le i\le k_*),\qquad
 \mathcal A_i=\frac1n\sum_{l=0}^{n-1}\mathcal T_{s_i}^l .
\]
Write $r_{a:b}=\mathcal A_b\cdots\mathcal A_a j_0^\alpha$ with empty product $j_0^\alpha$. We claim, for $a\le i$,
\[
 \|\mathcal A_i P r_{a:i-1}\|_2
 \le \frac{C w^2}{\sqrt n}\|P r_{a:i-1}\|_2+e^{-w^3}.              \tag{C.14}
\]
The multiplicative norm on the right is that of the projected input. The following details establish uniformity in $k_*$.

Take $s=s_i$, $q=q_s$, $u=\max_j t_j$ in the padded old space. Then
\[
 M\le nw+2,\quad q\ge n^4,\quad \log q=O(w^2),\quad
 u/q\le n^{-1/2}w^{-300},\qquad
 \sum_{j\ge3}t_j^{-2}\le w n^{-7}.                                \tag{C.15}
\]
In the joint decomposition by individual ranks let $S$ index the factors of odd rank. Consider a single word in natural order. The part with at least $l$ odd auxiliary factors has squared norm bounded by
\[
 \frac{C^{2l}}{l!}\left(\sum_{j\ge3}t_j^{-2}\right)^l
       \|j_0^\alpha\|_2^2 .                                       \tag{C.16}
\]
Indeed the linear anti-automorphism on a spin-$v$ matrix algebra sending $T^\alpha$ to $-T^\alpha$ acts by $(-1)^\ell$ on rank $\ell$. It is transpose followed by conjugation by a rotation through $\pi$ about the second axis, and the assertion follows on the highest-weight vector $(T^+)^\ell$ and by equivariance. In the two-site conjugation introducing this spin, each coefficient is a product of four factors chosen from $T^\alpha/q_v$ and $I/(2q_v)$. Terms with a scalar factor cost $O(v^{-1})$. For the other terms reversal changes the product by $O(v^{-1})$ in operator norm, since each interchange costs a commutator of normalized spins. There are a bounded number of terms and physical Pauli multiplications are isometries. The odd projection thus costs $C/v$ on arbitrary spectator inputs. It commutes with all later introductions. Squaring for a prescribed set of $l$ factors and summing proves (C.16), also after $P$.

We next compare the successive conjugations in $W$ with one rotation. On matrix Hilbert space let $\mathbf J_j=\operatorname{ad}_{\mathbf T_j}$, $\mathbf J_{\le j}=\sum_{b\le j}\mathbf J_b$, and let $\mathbf U$ denote the fresh spin. Put
\[
 K_j=q^{-1} L_{\mathbf U}\cdot\mathbf J_{\le j},\quad K_0=0,\quad
 H_j=K_j-K_{j-1},\quad
 D_j=\sqrt{(\mathbf U+\mathbf T_j)^2+1/4}-q,\quad
 G_j=\operatorname{ad}_{D_j}.
\]
On coupled spin $l$, $D_j=l-s$, so conjugation by $\mathscr R_{s,t_j}$ is $e^{i\pi G_j}$. The exact factorization is
\[
 e^{i\pi G_M}\cdots e^{i\pi G_1}
   =e^{i\pi K_M} A_M\cdots A_1,\qquad
 A_j=e^{-i\pi K_j} e^{i\pi G_j} e^{i\pi K_{j-1}}.                 \tag{C.17}
\]
The comparison term $e^{i\pi K_M}$ commutes with every old prefix Casimir and every individual old rank projection. On total old rank one, insertion and removal of the fresh identity compress this term to the scalar
\[
 \rho=\frac{(2s+3)e^{i\pi s/q}+(2s+1)e^{-i\pi/q}
                +(2s-1)e^{-i\pi(s+1)/q}}{3(2s+1)}
       =-\tfrac13+O(q^{-1}).
\]
In fact only the left spin $s$ couples to the old spin one, with resulting spins $s+1,s,s-1$. Normalized partial trace of the rotation is scalar on that spin one and acts identically on multiplicities. In particular $|\rho|\le1/2$.

We record a quantitative bound on $A_j-I$. A rank cutoff $b$ means that every old prefix and the fresh adjoint spin have rank at most $b$. It also bounds individual old ranks by $2b$ by spin addition. For $b\le w^{22}$, on this input space $A_j-I$ is the sum of two maps and an error of norm at most $e^{-w^4}$. Both maps preserve joint rotation covariance, increase the cutoff by at most $w^{13}$ and preserve all old rank parities except possibly the $j$th. More precisely a map $T$ splits as $(T+\mathcal P_j T\mathcal P_j)/2$ and $(T-\mathcal P_j T\mathcal P_j)/2$ for the involution $\mathcal P_j=(-1)^{\text{rank at }j}$. The preserving and reversing maps have respective norms bounded by
\[
 w^{60}(q^{-1}+t_j^2/q^2),\qquad w^{60}t_j/q .                   \tag{C.18}
\]
All cutoffs and truncation orders below may be rounded up to integers.

Here is a proof with additive control of the rank increase. Set $v=t_j$, $K=K_{j-1}$, $H'=H_j$, $G'=G_j$. The square of $q+D_j$ gives
\[
 G'=(I+Z)^{-1}(H'+Y),\quad
 Z=\frac{L_{D_j}+R_{D_j}}{2q},\qquad
 Y=q^{-1}R_{\mathbf T_j}\cdot\operatorname{ad}_{\mathbf U}.
\]
Indeed the commutator of $\mathbf U\cdot\mathbf T_j$ is
$L_{\mathbf U}\cdot\mathbf J_j+R_{\mathbf T_j}\cdot\operatorname{ad}_{\mathbf U}$.
We have $\|Z\|\le v/q$ and
\[
 Z=Z_1+O(v^2/q^2),\qquad
 Z_1=\frac{L_{\mathbf U\cdot\mathbf T_j}+R_{\mathbf U\cdot\mathbf T_j}}{2q^2}
\]
in unrestricted norm, by $2qD_j+D_j^2=v(v+1)+2\mathbf U\cdot\mathbf T_j$ and $\|D_j\|\le v$. Thus on cutoffs $\le C w^{22}$,
\[
       G'-H'=Y-Z_1H'+O(C' w^{22}v^2/q^2).
\]
In $L_{\mathbf T_j}$ and $R_{\mathbf T_j}$ the half-sum reverses parity and the half-difference preserves it with size $O(w^{22})$ on these inputs. Consequently the preserving part here costs $O(w^{44}(q^{-1}+v^2/q^2))$ and the reversing part $O(w^{44}v/q)$. Also
$\|[K,H']\|\le C w^{44}/q$ on these cutoffs, from $[L_{U^a},L_{U^b}]=i\epsilon_{abc}L_{U^c}$.

For $0\le t\le\pi$ put $H'(t)=e^{-itK}H'e^{itK}$ and $\bar G=e^{-i\pi K}G'e^{i\pi K}$. Factor $A_j$ as the product at $t=\pi$ of
\[
 B(t)=e^{-it(K+H')}e^{itK}e^{itH'},\qquad
 C(t)=e^{-itH'}e^{it\bar G}.
\]
Their equations are
\[
 B'=i B\, e^{-itH'}(H'-H'(t))e^{itH'},\qquad
 C'=i e^{-itH'}(\bar G-H')e^{itH'} C.
\]
All comparison rotations here preserve single-factor parities. A rotation generated by $K$ or $H'$ carries cutoffs $b$ to cutoffs at most $C b$ with an absolute $C$. For $K$, the acted-on prefix keeps its rank, its subprefix Casimirs commute with $K$, and each longer prefix can change rank by at most twice the acted-on rank by addition with the unchanged intervening spins. The fresh rank obeys the same bound by invariance of the combined adjoint action on the prefix and the fresh spin. For $H'$ the acted-on rank is at most $2b$ and the same argument applies. Hence the two generator differences in these equations satisfy the preceding parity estimates, using the commutator integral for $H'(t)-H'$. The first difference preserves parity. For the second one use $\bar G-H'=e^{-i\pi K}(G'-H')e^{i\pi K}+H'(\pi)-H'$. In particular the reversing bound can be taken to be $C w^{22}v/q$, since each term in $Y-Z_1 H'$ contains just one adjoint spin acting on the bounded ranks, with the other spin multiplications estimated in unrestricted norm.

To iterate the equations many times we give finite-degree approximations to the \textit{conjugated} generators. Count each spin multiplication or adjoint spin component as degree one. A polynomial of degree $m$ raises each prefix rank and the fresh rank by at most $m$, since each letter is a scalar or a vector for each such action. First replace $D_j$ by the binomial polynomial of order $\lceil w^4\rceil$ in $(v(v+1)+2\mathbf U\cdot\mathbf T_j)/q^2$, multiplying the square root by $q$ and subtracting $q$. The norm error is at most $Cq(Cv/q)^{\lceil w^4\rceil+1}\le e^{-c w^5}$ by (C.15). The resulting approximation of $G'$ has degree at most $3w^4$.

For clarity, to conjugate a polynomial $O$ of degree $m$ by $e^{itK}$ or $e^{itH'}$, write the generator as
\[
 B_0=\frac{(L_{\mathbf U}+\mathbf J)^2-c_s-\mathbf J^2}{2q},
 \qquad \mathbf J=\mathbf J_{\le j-1}\ \text{or}\ \mathbf J_j .
\]
In the simultaneous decomposition into spins $(l,r)$ of $L_{\mathbf U}+\mathbf J$ and $\mathbf J$, every letter changes each label by at most one. This follows from the vector transformation law for left fresh multiplications and old multiplications within $\mathbf J$ and the scalar action on the remaining letters, resolving adjoint letters into left and right parts. Thus $O$ has shifts at most $m$ in both labels. On inputs $r\le C w^{22}$, with $m\le 4w^8$, the corresponding eigenvalue differences of $B_0$ are at most $C_1m$, since $|l-s|\le r$. For each fixed pair of shifts the blocks have orthogonal sources and targets. The Taylor polynomial of order $N$ in $it\operatorname{ad}_{B_0}$ applied to $O$ therefore approximates the conjugation on these inputs with error at most
\[
 (2m+1)^2\,\|O\|_{\rm in}\,
              \frac{(C_1\pi m)^{N+1}}{(N+1)!}.                   \tag{C.19}
\]
Here $\|O\|_{\rm in}$ may be taken on the whole indicated $r$ range, since the source projections preserve that range. The bound uses the real-argument Taylor remainder for the complex exponential. The degree rises by at most $2N$.

Apply this first for $K$ with $N=\lceil w^6\rceil$, then for $H'$ with $N=\lceil w^8\rceil$. In the second application one may restrict both the input and output to the relevant $K$-prefix ranks $\le C w^{22}+4w^6$, since $H'$ commutes with that prefix, and the first polynomial changes its rank by at most $4w^6$. On this restriction the first polynomial has norm at most $Cq+1$ by (C.19) and the exact norm bound on $G'$ and $H'$. Equivalently one can use (C.19) block by block at fixed incoming $K$-prefix rank. These restrictions commute with both simultaneous labels for $H'$. Thus both generator approximations have degree at most $4w^8$ and error $\le e^{-c w^5}$ on the indicated cutoffs. They are rotation invariant and preserve the parities at the other sites. Splitting by parity at $j$ preserves the rank bounds, since the parity projection commutes with all prefix Casimirs.

Expand each of the two integral equations through $\lceil w^4\rceil-1$ insertions. For the left equation for $C$ use the variation formula with the exact two-time unitary propagator on the left of the first omitted product, obtained by iterating $C(t,0)=I+\int_0^t C(t,s)iD(s)\,ds$ for its Hermitian generator $D(s)$. For $B$ use the right multiplication equation directly. In either expansion replacements can be made starting at the input end, retaining a unitary on the unexpanded side. More explicitly, for a left generator replace it by its polynomial in the preceding variation formula and iterate on $C(t,s)$, bounding the term with the first replacement error by its norm times the preceding product norms. For right multiplication the identical argument uses $B(t)=I+\int_0^t B(s)iD(s)\,ds$. The retained products increase ranks by at most $8\lceil w^4\rceil w^8<w^{13}$ in total. All intermediate cutoffs are $\le 2w^{22}$. Each insertion has norm at most $C w^{45}v/q\le e^{-w/3}$ there. The sum of omitted products and replacement errors is $\le e^{-w^4}$, using the integration volumes $\pi^l/l!$ and the two unitary bounds. For the product $B(\pi)C(\pi)$ first approximate $C$ and then $B$ on its retained outputs. A nonempty parity-preserving product either contains a preserving insertion of norm $\le Cw^{44}(q^{-1}+v^2/q^2)$ or contains at least two reversing insertions, whose two norm bounds multiply to at most $Cw^{44}v^2/q^2$. A reversing product contains at least one reversing insertion. All remaining factors sum geometrically, even allowing two parity choices per insertion. This proves (C.18).

\textbf{Summation of the errors in a row.} Put $m_0=\lceil w^3\rceil$. Work first in the natural order after removing inputs with more than $m_0$ odd auxiliary factors. Their norm is at most $e^{-c w^4}$ by (C.16). In each of at most $m_0$ rows retain fewer than $m_0$ factors $A_j-I$ from (C.17), using the two maps of (C.18). At all stages the number of odd factors is at most $w^7$ and the prefix cutoffs are at most $2+m_0^2 w^{13}<w^{22}$. Each fresh insertion starts at rank zero. The terminal rotation preserves the old cutoffs, and removal of the fresh spin preserves the old total rank one by equivariance.

For a product with $e$ preserving and $f$ reversing factors at distinct positions, split the matrix space into orthogonal blocks indexed by the odd set $S$. The $f$ positions form exactly $S\triangle S'$ for input and output sets $S,S'$. If $a$ positions are removed and $b$ added, there are at most $(2w^7)^a M^b$ outputs for fixed input and $(2w^7)^b M^a$ inputs for fixed output. There are at most $M^e$ choices of preserving positions for each pair, and the order is fixed. Cauchy--Schwarz in each block row and then summation in the columns bounds the operator norm by the square root of the product of the two maximal counts times the maximal block norm. Summing over $a,b,e,f$ at fixed $l=e+f\ge1$ therefore costs at most
\[
 \gamma^l,\qquad
 \gamma=Cw^{70}\left[M(q^{-1}+u^2/q^2)+\sqrt M\,u/q\right]
                  \le w^{-100}.                                 \tag{C.20}
\]
The estimate holds also for every initial segment of the row. For the discarded terms stop at the $m_0$th error position, keeping the later factors exactly unitary. For each stopping position the preceding sum has bound $\gamma^{m_0-1}$, and the exact difference has norm at most two. Stopping instead at the first approximation error costs at most $e^{-w^4}\sum_{l<m_0}\gamma^l$ per position. Thus the total discarded norm on the indicated inputs is at most
$CM(\gamma^{m_0-1}+e^{-w^4})$.

After compression, the empty product gives $\rho I$. The retained part of $\Phi-\rho I$ has norm at most $2\gamma$ on these inputs. Iterating $m_0$ times is legitimate with the cutoffs just verified. Since $\|\Phi-\rho I\|\le 2$, all discarded errors, including the initial odd tail, are bounded after iteration by
\[
 2^{m_0+1}(m_0+1)
 \big[e^{-c w^4}+CM(\gamma^{m_0-1}+e^{-w^4})\big].
\]
Together with $(2\gamma)^{m_0}$ this is at most $e^{-10w^3}$ for large $w$. By (C.13) and the reordering argument the same absolute estimate holds for the convex combination $X$ representing $P r_{a:i-1}$ in a common space,
\[
                     \|(\Phi-\rho I)^{m_0}X\|_2\le e^{-10w^3}.
\]
For $l\le n$ expand $\Phi^l=(\rho I+(\Phi-\rho I))^l$ stopping at the $m_0$th occurrence of the difference and leaving the remaining powers of $\Phi$ unexpanded. The stopped terms cost at most $(1-|\rho|)^{-m_0}e^{-10w^3}$, by summing the geometric series over the gaps before each occurrence. The other terms cost at most
\[
      2^{-l}\sum_{a<m_0}\binom la 4^a\,\|X\|_2 .
\]
For $l\ge C m_0$ this is at most $e^{-c l}\|X\|_2$, by $\binom la\le(el/a)^a$ with a sufficiently large absolute $C$. For shorter lengths use contractivity. Finally unitarity and (C.13) give
\[
 \|\mathcal A_i\iota X\|_2^2=
 \frac{n\|X\|_2^2+2\sum_{l=1}^{n-1}(n-l)\operatorname{Re}(X,\Phi^l X)_2}{n^2}
 \le \frac{C m_0}{n}\|X\|_2^2+e^{-8w^3}\|X\|_2 .
\]
As $\|X\|_2\le1$, this proves (C.14).

\textbf{Loss of the original two sites.} All the following block estimates are on the half-chain $(-\infty,1]$. The subspace $\Pi_0$ is invariant under leftward scattering. A single row satisfies
\[
 \|\Pi_1\mathcal T_s\Pi_2\|+\|\Pi_0\mathcal T_s\Pi_1\|\le C/s,
 \qquad \|\Pi_0\mathcal T_s\Pi_2\|\le C/s^2.                     \tag{C.21}
\]
For the single losses, on sites $0,1$ replace the four occurrences of $F$ by $\boldsymbol\sigma\cdot\mathbf T/q_s$ and commute the normalized auxiliary letters as needed, with error $O(s^{-1})$ by their commutators. With commuting letters a conjugated Pauli matrix has zero scalar coefficient, since the contraction of two equal vectors with the alternating tensor vanishes. The finite number of physical basis elements gives the operator bound with arbitrary left spectators. For the double loss the exact partial trace is
\[
 \tau_{0,1}(F_0F_1\sigma_0^a\sigma_1^b F_1F_0)
 =\frac3{q_s^4}\left(\{T^a,T^b\}-\frac23\delta_{ab}c_s I\right).
\]
Indeed tracing site $1$ first gives $2T^b/q_s^2$ there. At site $0$ the remaining trace of $F_0\sigma_0^a T^bF_0$ is
$q_s^{-2}(\{T^a,T^b\}/2+i\sum_{i,j}\epsilon_{iaj}T^iT^bT^j)$.
Moving $T^b$ past $T^j$ and using the spin commutator gives the displayed result. The further left prefix is isometric. Iteration gives bounds $Cl/s,Cl/s,Cl^2/s^2$ for the three losses after $l$ rows. In fact the one-site component from a two-site input grows by at most $C/s$ per step, and the zero-site component gains at most $C/s^2$ plus $C/s$ times that one-site norm.

Set $U_m=\|r_{a:b}\|_2$, $V_m=\|\Pi_1 r_{a:b}\|_2$, $W_m=\|\Pi_0 r_{a:b}\|_2$ for $m=b-a+1$. With $\lambda=Cw^2/\sqrt n$, (C.14) and (C.21) give, up to an additive $3e^{-w^3}$ in each line,
\[
 \begin{aligned}
 U_m&\le\lambda U_{m-1},\\
 V_m&\le\lambda V_{m-1}+Cn s_b^{-1}U_{m-1},\\
 W_m&\le\lambda W_{m-1}+Cn s_b^{-1}V_{m-1}
                                 +Cn^2s_b^{-2}U_{m-1}.
 \end{aligned}
\]
Initially $U_0\le1$, $V_0=W_0=0$. Scaling the last two components by $s_a/n^{3/2}$ and $s_a^2/n^3$ makes every coefficient at most $Cw^2/\sqrt n$. Since $\log s_a=O(w^2)$ and $m\le w$, the scaled errors sum to at most $e^{-w^3/2}$. Enlarging $C$ yields
\[
 U_m,\quad \frac{s_a V_m}{n^{3/2}},\quad
 \frac{s_a^2 W_m}{n^3}\ \le\ (Cw^2)^m n^{-m/2}.                 \tag{C.22}
\]

\textbf{Uniformity in momentum and the infinite tail.} Set $r=r_{1:k_*}$. Let $Q_d=\mathbb E_{(-\infty,1-d]}$ denote tracial conditional expectation and put $\Delta_d=Q_d-Q_{d+1}$. Centering gives $r=\sum_{d\ge0}\Delta_dr$ in $L^2$, by density of local words. The translates of any one $\Delta_d r$ are mutually orthogonal since their rightmost nonidentity sites differ. Thus
\[
                   \mathfrak N(r)\le\sum_{d\ge0}\|\Delta_dr\|_2 .  \tag{C.23}
\]
Let $L_0=0$, $L_i=k_*n\lceil s_i^2 w^4\rceil$. For $d\ge2+L_{i-1}$ pair $r$ with a unit vector $Y$ supported on $(-\infty,1-d]$. By (C.12) move the first $i-1$ groups onto $Y$ as adjoints. Each inverse row propagates to the right with tail (C.9), initially for local $Y$ and then by density. Truncating each after $\lceil s_{i-1}^2 w^4\rceil$ extra sites leaves a contraction supported on $(-\infty,-1]$. The total error is at most $Ck_*n\sqrt{s_{i-1}}e^{-w^4/16}$, with no error when $i=1$. The truncated vector sees only $\Pi_0 r_{i:k_*}$. Thus
\[
 \|Q_dr\|_2\le\|\Pi_0 r_{i:k_*}\|_2+e^{-c w^4}.
\]
Orthogonality of the successive differences and (C.22) give
\[
 \begin{aligned}
 \sum_{d=2+L_{i-1}}^{1+L_i}\|\Delta_dr\|_2
 &\le\sqrt{L_i}\|Q_{2+L_{i-1}}r\|_2\\
 &\le C\sqrt{k_*}w^2(Cw^2)^{k_*-i+1}
       \frac{n^{7/2}}{s_i} n^{-(k_*-i+1)/2}+e^{-c' w^4}.
 \end{aligned}
\]
Here $s_i\ge n^{4+(i-1)/2}$, so the power of $n$ is at most $-k_*/2-1/2$.

For $d\ge2+l L_{k_*}$, $l\ge1$, move \textit{all} rows onto $Y$ and allow $l\lceil s_{k_*}^2 w^4\rceil$ extra sites per row. The retained vector is orthogonal to $j_0^\alpha$. Applying (C.9) anew on every successive interval gives
\[
 \sum_{d\ge2+L_{k_*}}\|\Delta_dr\|_2
 \le C k_* n\sqrt{s_{k_*}L_{k_*}}
            \sum_{l\ge1}e^{-l w^4/16}\le e^{-c w^4}.               \tag{C.24}
\]
This summable estimate is essential on the infinite half-chain. The first two endpoints cost at most $2U_{k_*}$. We conclude that
\[
                    \mathfrak N(r)\le e^{C k_*\log w}n^{-k_*/2}.  \tag{C.25}
\]

\textbf{Primitive and truncation.} By (C.11) define
\[
 B_i=\frac1n\sum_{l=1}^{n-1}\sum_{v=0}^{l-1}
            \mathcal T_{s_i}^v b_{s_i,0}^\alpha,\quad
 P^{(0)}=0,\qquad P^{(i)}=\mathcal A_iP^{(i-1)}-B_i.
\]
Then $\mathcal LB_i=(\mathcal A_i-I)j_0^\alpha$ and
$\mathcal LP^{(k_*)}=j_0^\alpha-r$. Each finite word has exponential interval approximations by (C.9), which justifies the commutations in this recursion. Translation covariance and isometry preserve $\mathfrak N$ under each row. Thus for $P^*=P^{(k_*)}$,
\[
 \mathfrak N(P^*)\le C k_* n s_{k_*}^2,\qquad
 \|P^*\|_{\rm op}\le C k_* n s_{k_*}.
\]

For large $R$ put $L=\log R$ and choose
\[
 k_*=\left\lfloor\sqrt{L/\log L}\right\rfloor,\qquad
 n=\left\lfloor\exp\left(\frac{L-1000 k_*\log L}{k_*+10}\right)\right\rfloor .
\]
Then $w\sim\sqrt{L\log L}$, $k_*\le w$, $L-k_*w=O(\sqrt{L\log L})$, and
\[
 \log(k_* n s_{k_*}^2)
 \le (k_*+8)w+600k_*\log w+O(k_*+\log k_*)\le L-w .
\]
The first inequality uses $\lceil x\rceil\le2x$ at each step. For a word contributing to $P^*$ allocate $\lfloor lR/(2k_*n)\rfloor$ sites to each row, including the initial magnetization insertion. Formula (C.9), the bound on the insertion and the sum of the absolute coefficients give
\[
 \|(I-\mathbb E_{[-lR,1]})P^*\|_2
        \le C R^4\exp[-c lR/(k_*n s_{k_*}^2)]\qquad(l\ge1).
\]
Decompose $P^*-\mathbb E_{[-R,1]}P^*$ into successive interval increments. By (C.4) the sum of its $\mathfrak N$ norm and that of its derivative is at most
$CR^6\sum_{l\ge1}(l+1)^{3/2}e^{-c l e^w}$, smaller than $R^{-2}$ for large $R$. Take $C_R^\alpha=\mathbb E_{[-R,1]}P^*$ and $E_R^\alpha=j_0^\alpha-\mathcal LC_R^\alpha$. Equations (C.25) and $L-k_*w=O(\Lambda(R))$ prove (C.7). For bounded scales take $\mathbf C_R=0$ and $\mathbf E_R=\mathbf j_0$, enlarging the constant. Every step is rotation covariant and preserves adjoints. This proves the lemma. $\square$

\textbf{Two separated factors.} Write
\[
 \mathcal B_{a,p}(U,V)=\sum_r a_r[U\,\theta_r V]_p .
\]
For vectors this denotes the $z$ component of the cross product in the indicated order. Omit $p$ at zero momentum. Suppose the scalar factors are centered, supported in $[-d/50,d/50]$, and $\operatorname{supp}a\subset[d/2-3,4d+3]$ for sufficiently large $d$. Set $G_U(y)=\tau(U^\dagger\theta_yU)$,
$\widehat G_U(k)=\sum_y e^{-iky}G_U(y)$, $\widehat a(k)=\sum_r a_re^{ikr}$. Then
\[
 \begin{aligned}
 \|\mathcal B_{a,p}(U,V)\|_p^2
 &=\int_{-\pi}^{\pi}|\widehat a(k)|^2
          \widehat G_U(p-k)\widehat G_V(k)\frac{dk}{2\pi}\\
 &\le \|a\|_{\ell^2}^2\mathfrak N(U)^2\mathfrak N(V)^2 .
 \end{aligned}                                                   \tag{C.26}
\]
Indeed the four intervals in the trace have centers $0,r,y,y+r'$. Each can meet at most one interval of the other pair. An isolated one gives zero, and the positive separations force the pairing $0$ with $y$ and $r$ with $y+r'$. The trace is therefore $G_U(y)G_V(y+r'-r)$, including the cases where both sides vanish. Fourier inversion proves the equality. This use of the ratio of diameter to separation excludes competing pairings that disjointness of the original two supports alone would allow. Vector products cost an absolute factor by expansion.

We use the differences
\[
 (D_2a)_r=a_{r+1}-a_r,\qquad (D_1a)_r=e^{-ip}a_{r-1}-a_r.
\]
By the translation convention in Appendix~C.1,
\[
 \mathcal B_{a,p}(U,\mathcal L\mathbf S)=\mathcal B_{D_2a,p}(U,\mathbf j),
 \qquad
 \mathcal B_{a,p}(\mathcal L\mathbf S,V)=\mathcal B_{D_1a,p}(\mathbf j,V).
                                                                    \tag{C.27}
\]
In the second equality $[j_{-1}V_r]_p=e^{-ip}[j_0V_{r+1}]_p$ componentwise. The multipliers are $e^{-ik}-1$ and $e^{i(k-p)}-1$, respectively. On a shell assume
\[
 \operatorname{supp}a\subset[d/2-2,4d+2],\quad
 \|a\|_2\le A\sqrt d,\quad \|D_2a\|_2\le A/\sqrt d,\quad d|p|\le 6.
\]
Here sequence norms are on $\ell^2(\mathbb Z)$. Then
$\|D_1a\|_2\le\|D_2a\|_2+|p|\|a\|_2\le7A/\sqrt d$.

\textbf{Why a single primitive can recur.} Suppress the boldface and momentum index temporarily. Substituting $j=\mathcal LC+E$ in $\mathcal B_a(j,S)$ produces
\[
 \mathcal L_p\mathcal B_a(C,S)+\mathcal B_a(E,S)-\mathcal B_{D_2a}(C,j).
\]
A second substitution gives
\[
 \mathcal B_{D_2a}(C,j)=\mathcal L_p\mathcal B_{D_2a}(C,C)
                   -\mathcal B_{D_2a}(j-E,C)+\mathcal B_{D_2a}(C,E).
\]
The term with $j,C$ still carries only one difference. Modulo derivatives and terms containing $E$ the operation interchanges the endpoints and changes the sign, so repetition returns the original term. At scale proportional to $d$ the direct bound on it is $O(A\sqrt d)$.

\textbf{Adjacent scales.} For large $d$ put $l=2^{\lfloor\log_2(d/200)\rfloor}$, so $d/400<l\le d/200$. Use $s=1,2,4,\ldots,l$ as spatial scales in (C.7), and set
\[
 \mathbf C_{1/2}=0,\qquad\mathbf E_{1/2}=\mathbf j_0,\qquad
 \delta\mathbf C_s=\mathbf C_s-\mathbf C_{s/2},\quad
 \mathbf F_s=\mathbf E_{s/2}-\mathbf E_s .
\]
All factors, including the one-site offsets in the differences, obey the support bounds of (C.26), for instance when $d\ge 1000$. With $B(x)=C e^{A_0\Lambda(x)}$ increasing and $A_0,C$ sufficiently large, the identities and componentwise bounds are
\[
 \displaystyle
 \mathbf C_l=\sum_{s\le l}\delta\mathbf C_s,\qquad
 \mathcal L\delta\mathbf C_s=\mathbf F_s,\qquad
 \mathfrak N(\delta C_s^\alpha)\le Cs,\qquad
 \mathfrak N(F_s^\alpha)\le s^{-1/2}B(s).                         \tag{C.28}
\]
At $s=1$ use $\mathfrak N(j_0^\alpha)=1/\sqrt8$ and (C.7) at one. For larger scales the two copies of the bare current cancel exactly.

In the next formulas write $\mathcal B_a$ for $\mathcal B_{a,p}$ and use vector arguments. For the left current set
\[
 \begin{aligned}
 X_L&=\mathcal B_a(\mathbf C_l,\mathbf S)
        -\sum_{s\le l}\mathcal B_{D_2a}(\delta\mathbf C_s,\mathbf C_s),\\
 Y_L&=\mathcal B_a(\mathbf E_l,\mathbf S)
        +\sum_{s\le l}\big[\mathcal B_{D_2a}(\mathbf F_s,\mathbf C_s)
                         -\mathcal B_{D_2a}(\delta\mathbf C_s,\mathbf E_s)\big].
 \end{aligned}
\]
For the right current take
\[
 \begin{aligned}
 X_R&=\mathcal B_a(\mathbf S,\mathbf C_l)
        -\sum_{s\le l}\mathcal B_{D_1a}(\mathbf C_s,\delta\mathbf C_s),\\
 Y_R&=\mathcal B_a(\mathbf S,\mathbf E_l)
        +\sum_{s\le l}\big[\mathcal B_{D_1a}(\mathbf C_s,\mathbf F_s)
                         -\mathcal B_{D_1a}(\mathbf E_s,\delta\mathbf C_s)\big].
 \end{aligned}
\]
Indeed the derivatives of the two summands subtracted from the primitives are respectively
\[
 \begin{aligned}
 &\mathcal B_{D_2a}(\mathbf F_s,\mathbf C_s)
       +\mathcal B_{D_2a}(\delta\mathbf C_s,\mathbf j-\mathbf E_s),\\
 &\mathcal B_{D_1a}(\mathbf j-\mathbf E_s,\delta\mathbf C_s)
       +\mathcal B_{D_1a}(\mathbf C_s,\mathbf F_s).
 \end{aligned}
\]
The current terms sum to the derivatives on the opposite spin endpoint in (C.27). Thus
\[
 \mathcal B_{a,p}(\mathbf j,\mathbf S)=\mathcal L_p X_L+Y_L,\qquad
 \mathcal B_{a,p}(\mathbf S,\mathbf j)=\mathcal L_p X_R+Y_R .      \tag{C.29}
\]
No translation of a primitive was made in taking its derivative. In particular the full right-current phase is included in $D_1$.

For either pair $X,Y$, (C.26) gives
\[
 \begin{aligned}
 \|X\|_p&\le CA\left(\sqrt d\,l+d^{-1/2}\sum_{s\le l}s^2\right)
                      \le CA d^{3/2},\\
 \|Y\|_p&\le CA B(d)\left(\sqrt{d/l}+d^{-1/2}\sum_{s\le l}\sqrt s\right)
                      \le CA B(d),\qquad (J_p,X)_p=0 .
 \end{aligned}                                                   \tag{C.30}
\]
The sums are dyadic geometric series. Orthogonality is exact because no translated nearest-neighbor bond can touch both centered factors.

\textbf{Truncated quadratic Yangian charge.} For integral $R$ large let
\[
 d_r=\frac{(R-|r-2R|)_+}{R^2},\qquad f_r=\sum_{u\ge r}d_u\ (r\ge1),
 \qquad a_r=d_{r-1},\quad b_r=-d_r,\quad c_r=d_r-d_{r-1}.
\]
Only positive separations occur in $f$. The triangular weights sum to one, so $f_1=1$. Define $F_0(p)=\mathcal B_{f,p}(\mathbf S,\mathbf S)$. Pauli orthogonality gives
$(J_p,F_0(p))_p=1/8$ and $\|F_0(p)\|_p^2=\sum_{r\ge1} f_r^2/8\le 3R/8$.
Direct differentiation gives
\[
 \begin{aligned}
 \mathcal L_p F_0(p)
 &=\tfrac12(1-e^{ip})q_p\\
 &\quad+\sum_{r\ge1}(e^{-ip}f_r-f_{r+1})
                 [(\mathbf j_0\times\mathbf S_{r+1})^z]_p\\
 &\quad+\sum_{r\ge1}(f_{r+1}-f_r)
                 [(\mathbf S_0\times\mathbf j_r)^z]_p .
 \end{aligned}                                                   \tag{C.31}
\]
Indeed the shifted current contributes $e^{-ip}f_r$. At contact the spin multiplication identity
$S^aS^b=\delta_{ab}I/4+(i/2)\sum_c\epsilon_{abc}S^c$ gives
$\mathbf S_0\times\mathbf j_0=-\mathbf S_1/2+i\mathbf j_0/2$ and
$\mathbf j_0\times\mathbf S_1=-\mathbf S_0/2+i\mathbf j_0/2$.
Their difference has the indicated phase and norm $|\kappa(p)|/4$.

As a normalization check, keep just the separation one in the differentiated sum. The result is the contact term plus $e^{-ip}[A]_p-[B]_p$, where
\[
 A=\sum_{a=x,y}(S_0^aS_1^z S_2^a-S_0^z S_1^aS_2^a),\qquad
 B=\sum_{a=x,y}(S_0^aS_1^z S_2^a-S_0^a S_1^a S_2^z).
\]
Each has four distinct three-site words of squared norm $1/64$, with two shared words. No nonzero translation contributes to their pairing. The contact term is orthogonal to both. It follows that
\[
 \int\omega^2\,d\mu_p(\omega)=\|\mathcal L_p J_p\|_p^2
 =\frac{|\kappa(p)|^2}{16}+\frac18-\frac{\cos p}{16}
 =\frac14-\frac3{16}\cos p.
\]
Expanding $H_t$ in (C.5) gives
\[
 g(t)=\frac{t^2}{8}-\frac{t^4}{48}+O(t^6),\qquad
 M_2(t)=\frac{t^2}{8}-\frac{t^4}{192}+O(t^6).
\]
The fourth frequency moment is uniformly bounded by (C.4) applied to the local second derivative. The two observables already differ at fourth order.

At $p=0$ the two gradient kernels are $a,b$, with $D_2a=D_1b=c$. In this case one can use the joint correction with $\mathbf C=\mathbf C_l$, $\mathbf E=\mathbf E_l$ at $d=R$,
\[
 F_0=\mathcal B_f(\mathbf S,\mathbf S),\qquad
 Z_R=F_0-\mathcal B_a(\mathbf C,\mathbf S)-\mathcal B_b(\mathbf S,\mathbf C)
             +\mathcal B_c(\mathbf C,\mathbf C).
\]
The product rule gives
\[
 \mathcal L_0 Z_R=
 \mathcal B_a(\mathbf E,\mathbf S)+\mathcal B_b(\mathbf S,\mathbf E)
 -\mathcal B_c(\mathbf C,\mathbf E)-\mathcal B_c(\mathbf E,\mathbf C),
 \qquad (J^z,Z_R)_{*,0}=\tfrac18 .
\]
This equality is in the translation sum. The contact difference survives at a fixed anchor. Since $\|a\|_2+\|b\|_2\le C R^{-1/2}$ and $\|c\|_2\le C R^{-3/2}$ by the height and slope of the triangle, (C.26) bounds $\|Z_R\|_0$ by $C\sqrt R$ and $\|\mathcal L_0 Z_R\|_0$ by $C B(R)/R$.

For $0<|p|\le1/R$ split the first kernel in (C.31) as $d_r+(e^{-ip}-1)f_r$. The two gradients satisfy (C.29)--(C.30) with $d=R$ and $A=C/R$, accounting for the shift of the first kernel by one. They cost at most $C\sqrt R$ in primitive norm and $C B(R)/R$ in residual norm. For the remaining phase take a smooth $\phi$ on $[0,\infty)$, one on $[0,1]$ and zero on $[2,\infty)$. At each integer $r\ge1$ the dyadic sum
\[
 1=\sum_{d=1,2,4,\ldots}\big(\phi(r/d)-\phi(2r/d)\big)
\]
telescopes. On its $d$th shell the kernel
$(e^{-ip}-1)f_r[\phi(r/d)-\phi(2r/d)]$ is supported in $[d/2,2d]$, with $d\le6R$. Its norm is at most $C|p|\sqrt d$ and its difference norm at most $C|p|/\sqrt d$ by $|f_{r+1}-f_r|\le 1/R$. Shifting by one preserves both norms. Keep the finitely many shells $d<1000$ as residuals of total norm $O(|p|)$, using their bounded number of local terms. For the others $d|p|\le6$, so their combined costs are bounded by
\[
 C|p|\sum_{d\le6R} d^{3/2}\le C\sqrt R,\qquad
 C|p|\sum_{d\le6R}B(d)\le C R^{-1}(1+\log R)B(6R).
\]
In particular the last sum retains the logarithmic cost at the limiting power $1/2$. The contact term costs at most $1/(4R)$. Subtracting from $F_0(p)$ all the primitives in (C.29), with $Z_R(0)=Z_R$ as above, gives finite vectors satisfying
\[
 \displaystyle
 (J_p,Z_R(p))_p=\frac18,\quad \|Z_R(p)\|_p\le C\sqrt R,\quad
 \|\mathcal L_p Z_R(p)\|_p\le R^{-1}e^{C\Lambda(R)}
               \qquad (|p|\le1/R).                              \tag{C.32}
\]

\textbf{From the resolvent to each time.} Spectral Cauchy--Schwarz yields
\[
 |(J_p,Z)_p|^2\le\frac{D_p(\eta)}{\eta}
                  \left(\eta^2\|Z\|_p^2+\|\mathcal L_p Z\|_p^2\right).
\]
For the reverse estimate apply $(\eta-\mathcal L_p)^{-1}$ to (C.7), using
$\|(\eta-\mathcal L_p)^{-1}\mathcal L_p\|\le1$. We obtain
\[
 \begin{aligned}
 D_p(\eta)&\ge \frac{c}{\eta R+\eta^{-1}R^{-2}e^{C\Lambda(R)}}
                              &&(|p|\le1/R),\\
 D_p(\eta)&\le C(\eta R^2+\eta^{-1}R^{-1}e^{C\Lambda(R)})
                              &&(\text{all }p).
 \end{aligned}
\]
Taking $R=\lceil\eta^{-2/3}\rceil$ gives, for a fixed $A>0$ and all small $\eta$,
\[
 \eta^{-1/3}e^{-A\Lambda(1/\eta)}\le D_p(\eta)
       \quad (|p|\le\tfrac12\eta^{2/3}),\qquad
 D_p(\eta)\le\eta^{-1/3}e^{A\Lambda(1/\eta)}
       \quad(\text{all }p).                                      \tag{C.33}
\]
The shrinking interval is consistent with the absence of a zero-frequency current atom at fixed nonzero momentum.

Let $F_p(r)=\mu_p([-r,r])$. Positivity bounds the complementary inverse second moment by $2D_p(r)/r$. Therefore
\[
 \eta D_p(\eta)-2\eta^2D_p(r)/r\le F_p(r)\le 2rD_p(r).
\]
Set $\lambda=\Lambda(1/r)$, $\eta=r e^{-B_0\lambda}$ for a fixed $B_0>4A+4$. For small $r$, $\Lambda(1/\eta)\le 2\lambda$ since $\lambda=o(\log(1/r))$. In the band of (C.33) the subtracted term divided by the positive lower bound is at most
$2\exp[(3A-4B_0/3)\lambda]$, hence at most $1/2$. Enlarging $C$ gives
\[
 F_p(r)\ge r^{2/3}e^{-C\lambda}
       \quad\text{if } |p|\le r^{2/3}e^{-C\lambda},\qquad
 F_p(r)\le r^{2/3}e^{C\lambda}\quad\text{for all }p .             \tag{C.34}
\]
The kernel $H_t$ is at least $ct^2$ on $|\omega|\le1/t$ and at most $5t^2/(1+t^2\omega^2)$ everywhere, by bounding it by $\min(t^2,4/\omega^2)$. Hence
\[
 ct^2F_p(1/t)\le K(p,t)\le 5tD_p(1/t).
\]
At $p=0$ this proves the displacement estimate in (C.1). Integrating the lower bound on the band in (C.34) gives $g(t)\ge t^{2/3}e^{-C\Lambda(t)}$. For the upper bound combine (C.6) and (C.33) to get
\[
 K(p,t)\le C\min\{t^{4/3}e^{A\Lambda(t)},|p|^{-2}\}.
\]
Splitting the integral at $t^{-2/3}e^{-A\Lambda(t)/2}$ proves the upper bound in (C.1). Since $\Lambda(t)=o(\log t)$, this establishes the pointwise wall exponent $2/3$ without a monotonicity assumption or a replacement of real time by an Abel average. It is the KPZ value of $1/z$ for the linear response.

\subsection{Nonzero magnetic field $h\ne0$ and ballistic transport}

\textbf{The state and the raw Drude weight.} We now use a spatially constant, dimensionless magnetization chemical potential $h$. On any finite interval $I$ the homogeneous product state $\omega_{0,h}$ has density
\[
 \rho_{h,I}=\frac{\exp(h\sum_{x\in I}S_x^z)}{(2\cosh(h/2))^{|I|}},
 \qquad u=\tanh(h/2),\quad m=\omega_{0,h}(S_x^z)=u/2,\quad
 \chi_h=\partial_h m=\tfrac14(1-u^2).
\]
In a Gibbs parametrization with Zeeman term $-b\sum_x S_x^z$ it corresponds to holding $\beta b=h$ fixed as $\beta$ tends to zero. A fixed Zeeman energy by itself would leave the state tracial at $\beta=0$.

Use $\langle\cdot\rangle_h=\omega_{0,h}(\cdot)$ and $\|X\|_{2,h}^2=\langle X^\dagger X\rangle_h$. For centered densities the per-unit-length inner product $(\cdot,\cdot)_{*,h}$ is the translation sum of product-state covariances. We always subtract the means in this sum. Positivity, the unitary dynamics and the two interval bounds (C.4) hold as before. For the derivative bound, right as well as left multiplication by $h_x$ is bounded by $\|h_x\|_{\rm op}$ since $h_x$ commutes with the weight. On the subalgebra invariant under rotations about $z$, the state is tracial on local products by commutation with the density matrix. The Kubo--Mori inner product there coincides with the connected product-state inner product. All longitudinal extensive observables used below lie in this subalgebra.

Write $\mu_h^J$ for the spectral measure of the self-adjoint frequency generator in this space at $J^z$, and $\mathsf P_h$ for projection onto the invariant vectors. We use
\[
 D_{\rm Drude}^{\rm raw}(h)
  =\lim_{\eta\downarrow0}\int\frac{\eta^2}{\eta^2+\omega^2}\,d\mu_h^J(\omega)
  =\mu_h^J(\{0\})=\|\mathsf P_h J^z\|_{*,h}^2 .                   \tag{C.35}
\]
In particular every nonzero invariant vector $Q$ gives the Mazur bound
$D_{\rm Drude}^{\rm raw}(h)\ge |(J^z,Q)_{*,h}|^2/\|Q\|_{*,h}^2$ by orthogonal projection.

\textbf{Scalar conserved charges from the Lax matrix.} For spin $s$ write $d=2s+1$, $q=q_s=d/2$, $c_s=s(s+1)$ and use a real spectral parameter $\lambda$. Put
\[
 B_x=\mathbf T\cdot\boldsymbol\sigma_x,\quad
 G=\lambda^2+q^2,\quad
 U_x=\frac{\lambda+i(B_x+1/2)}{\sqrt G},\qquad
 a_x=iU_x^\dagger\partial_\lambda U_x=\frac{B_x+1/2}{G}.
\]
Here $U_x$ is unitary since $(B_x+1/2)^2=q^2 I$. We will evaluate at
$\lambda=-q$, so $G=d^2/2$ and $\lambda/G=-1/d$. The joint state of the auxiliary spin and a physical site is invariant under the gate, because $[U_x,T^z+S_x^z]=0$ and the auxiliary density is
\[
 \pi_h=\frac{e^{hT^z}}{Z_s(h)},\qquad
 Z_s(h)=\frac{\sinh(dh/2)}{\sinh(h/2)} .
\]
Use the continuous extension at zero. Denote weighted auxiliary expectation by $\mathbb E_s^h$.

We first justify the left-infinite prefix in the tilted norm. At zero bias and $\lambda=-q$ the gate is $(-I+i F_s)/\sqrt2$. Its conjugation is the half-sum of the identity and conjugation by $F_s$, plus a commutator term proportional to $\operatorname{ad}_{F_s}$. On an auxiliary input the latter preserves rank, as its coefficients are $\operatorname{ad}_{T^\alpha}/q$. Thus the rank-changing vector amplitudes derived immediately above (C.8) are halved, which divides the transition probabilities in (C.8) (which are squared amplitudes) by four and gives
\[
 p_k^-=\frac{k(k+1)^2(d^2-k^2)}{(2k+1)d^4},\qquad
 p_k^+=\frac{k^2(k+1)(d^2-(k+1)^2)}{(2k+1)d^4}.                 \tag{C.36}
\]
In particular $p_1^-=1/4$ for $d=2$. The downward drift is
$k(k+1)(d^2+k(k+1))/((2k+1)d^4)\ge k/(2d^2)$. If $\tau_0$ denotes the absorption time from rank one, then
\[
 \Pr(\tau_0>N)\le e^{-N/(2d^2)},\qquad
 \Pr(\tau_0\le N)\le C N/d^2.                                    \tag{C.37}
\]
The second inequality sums the probabilities of entering zero, possible only from rank one. From an arbitrary rank the first bound acquires at most a factor $d$ by the rank moment argument.

At fixed $s,h$ the projection onto auxiliary scalars is $X\mapsto I_s\otimes\mathbb E_s^h X$ in the joint product norm. Scalar outputs remain fixed at subsequent unused sites. A finite number of steps strictly contracts the norm of the complementary output on the auxiliary mean-zero subspace. Otherwise the nested closed sets of unit inputs with no scalar output through $N$ steps would all be nonempty. Compactness would give a common unit input. Full rank of the physical weights would put every auxiliary coefficient of its evolved matrix in $\ker\mathbb E_s^h$ for every $N$. On that finite-dimensional kernel the distance in tracial norm from the scalar subspace is at least a positive constant times the tracial norm, by injectivity of orthogonal projection onto the tracial scalar complement there. The inequality persists after tensoring with the physical matrix space. It contradicts (C.36)--(C.37) and preservation of the joint tracial norm. The strict bound extends to spectator factors by tensoring, so iteration gives exponential decay. The contraction over a fixed number of steps is locally uniform in $h$ by finite-dimensional continuity of the weights and projections.

Let $W_{l,x}=U_x\cdots U_l$. The preceding argument gives a scalar auxiliary limit of $W_{l,x}^\dagger T^\alpha W_{l,x}$ as $l\to-\infty$, denoted by $A_x^\alpha$ on the physical chain. The norms of the finite insertions are bounded by $s$. The limit is independent of the auxiliary boundary functional of mass one, since any fixed such functional is bounded in the finite auxiliary norm and the nonscalar part decays exponentially. For fixed $s,h$ the successive physical cutoff increments decay exponentially in $\|\cdot\|_{2,h}$. The interval estimates of (C.4) therefore give convergence of centered densities and their derivatives in the extensive space. In particular the following definitions make sense,
\[
 \begin{aligned}
 \mathfrak q_{s,x}&=\frac{\mathbf A_{x-1}\cdot\boldsymbol\sigma_x}{\sqrt{c_s}},
 & v_{s,x}&=\frac{\mathbf A_{x-1}\cdot
                 (\boldsymbol\sigma_x\times\boldsymbol\sigma_{x+1})}{2\sqrt{c_s}},\\
 k_{s,x}&=v_{s,x}+\frac{\lambda}{G}\mathfrak q_{s,x},
 & Q_s&=[\mathfrak q_{s,0}-\langle\mathfrak q_{s,0}\rangle_h]_0 .
 \end{aligned}                                                    \tag{C.38}
\]
Here $Q_s$ denotes the scalar charge, distinguished from the integrated spin current $Q_t^z$.

We verify the continuity equation including the left boundary. A prime means $\partial_\lambda$. Expansion using (C.10) gives
\[
 i[h_1,U_2U_1]=\tfrac12(U_2'U_1-U_2U_1').
\]
The normalization derivatives cancel, and both sides equal $i(B_1-B_2)/(2G)$. For $P=U_2U_1$ this reads $i[h_1,P]=-\tfrac i2 P(U_1^\dagger a_2 U_1-a_1)$. Since $B_2$ commutes with $a_2$ and $U_2$, it follows that
\[
 i[h_1+a_1/2,U_1^\dagger B_2 U_1]=P^\dagger V P,\qquad
 V=i[h_1,B_2]=\tfrac12\mathbf T\cdot(\boldsymbol\sigma_1\times\boldsymbol\sigma_2).
\]
For $D_i=B_i+1/2$ we have $[D_1,D_2]=2i V$ and $V=i(D_1-D_2)P_{12}/2$. Thus $D_i V D_i=-q^2 V$ by anticommutation, and $i[V,D_1+D_2]=D_1-D_2$ by the swap formula. Expanding the two conjugations yields
\[
 U_2^\dagger V U_2-U_1 V U_1^\dagger
    =\frac{\lambda}{G}(B_1-B_2),\qquad
 P^\dagger V P=V+\frac{\lambda}{G}(B_1-U_1^\dagger B_2U_1).        \tag{C.39}
\]
The sign of the flux is thereby fixed.

For the finite insertion $X=W_{l,x-1}^\dagger B_x W_{l,x-1}/\sqrt{c_s}$, telescoping the gate derivative on $[l,x-1]$ gives
\[
 W_{l,x-1}^\dagger i[H_{[l,x-1]},W_{l,x-1}]
   =-\tfrac i2(W_{l,x-2}^\dagger a_{x-1}W_{l,x-2}-a_l).
\]
In differentiating $X$ the right-end contribution combines with $h_{x-1}$ exactly as in (C.39). The bond $h_x$ contributes $-v_{s,x}$ with the finite prefix. This gives the difference of the two finite fluxes plus $-i[a_l,X]/2$, before applying $\mathbb E_s^h$. The exterior left bond after projection tends to zero in ordinary tilted norm by taking the difference from the cutoff starting at $l+1$. To dispose of the commutator, pair against any fixed local physical $O$. For $l$ sufficiently negative, $[O,a_l]=0$, and $a_l$ commutes with the full joint density by conservation of $T^z+S_l^z$. Cyclicity of the \textbf{full} trace gives
\[
 \operatorname{Tr}\!\left((\pi_h\otimes\rho_{h,I})
                    O^\dagger[a_l,X]\right)=0
\]
on any containing interval $I$. This argument needs no cyclicity of the weighted partial trace. The other terms converge in ordinary graph norm, so density of local tests proves the limiting identity there. Their exponential interval approximations pass the same identity to the extensive space by (C.4), since a zero ordinary vector with such an approximation has every finite translate sum zero. We have proved
\[
       \mathcal L\mathfrak q_{s,x}=k_{s,x-1}-k_{s,x},
       \qquad \mathsf P_h Q_s=Q_s.                                \tag{C.40}
\]

\textbf{Auxiliary equilibrium and exact overlaps.} On one physical site the matrix of $U$ is
\[
 \frac1{\sqrt G}
 \begin{pmatrix}
 \lambda+i(1/2+T^z)&iT^-\\
 iT^+&\lambda+i(1/2-T^z)
 \end{pmatrix}.
\]
Tracing a conjugation with the physical weights $p_\pm=(1\pm u)/2$ gives
$\mathcal E_h(X)=\sum_{\alpha,\gamma}p_\alpha U_{\gamma\alpha}^\dagger X U_{\gamma\alpha}$. On diagonal matrices this is a birth and death transition matrix $P_h$ on $z=-s,\ldots,s$ with
\[
 P_h(z,z\pm1)=\frac{1\pm u}{2G}\,[c_s-z(z\pm1)],\qquad
 P_h(z,z)=1-P_h(z,z+1)-P_h(z,z-1).                               \tag{C.41}
\]
Missing edges have weight zero. The forward to reverse ratio is $e^h$, so $\pi_z=e^{hz}/Z_s(h)$ gives detailed balance. The chain is irreducible and has positive holding probabilities for finite $h$. In particular the restriction to mean-zero functions has spectrum in $(-1,1)$, as follows also from the equality case of the contraction inequality for a stochastic matrix with this support. Write
\[
 \begin{aligned}
 \mu&=\partial_h\log Z_s(h)=\frac d2\coth(dh/2)-\frac12\coth(h/2),\\
 V_h&=\partial_h\mu=\frac14\operatorname{csch}^2(h/2)
                   -\frac{d^2}4\operatorname{csch}^2(dh/2).
 \end{aligned}
\]
These are the mean and variance of $z$. Joint invariance and the fresh physical sites give
$\langle\mathfrak q_{s,0}\rangle_h=u\mu/\sqrt{c_s}$ and $\langle v_{s,0}\rangle_h=0$.

For $f(r)=\langle j_r\mathfrak q_{s,0}\rangle_h^c$ and
$g_s(r)=\langle S_r^z k_{s,0}\rangle_h^c$, the superscript denotes connected expectation. Stationarity of the spin-charge covariance and the two continuity equations imply
\[
             0=f(r-1)-f(r)+g_s(r+1)-g_s(r).
\]
Both sequences decay exponentially by truncation and product factorization. Multiplication by $r$ and summation give $\sum_r f(r)=\sum_r g_s(r)=\partial_h\langle k_{s,0}\rangle_h$. For the last equality take a fixed auxiliary boundary functional independent of $h$, which is allowed by the scalar limit. On each finite increment the derivative inserts the sum of the centered physical spins in its support. Its absolute value is bounded by the support length times the tilted norm of the increment. The locally uniform exponential estimate just proved makes the derivative series uniformly convergent. Thus no derivative of an auxiliary boundary density is required. Since $\lambda/G=-1/d$,
\[
 \displaystyle b_s(h)=(J^z,Q_s)_{*,h}
        =-\frac{(1-u^2)\mu/2+u V_h}{d\sqrt{c_s}}.                \tag{C.42}
\]
For $|h|d$ sufficiently small, Taylor expansion of the analytic function $x\coth x$ at zero, with a bounded fourth-order remainder and its derivative, gives
\[
 \mu=c_s h/3+O(d^4 h^3),\qquad V_h=c_s/3+O(d^4h^2),\qquad
 b_s(h)=-\frac{\sqrt{c_s}}{3d}h+O(d^2h^3).                         \tag{C.43}
\]
All constants are uniform for $d\ge2$. The leading coefficient has absolute value $\sqrt{1-d^{-2}}/6$.

We also compute the single-charge norm. Products of two insertions with the same auxiliary spin can be evaluated before the common auxiliary trace, since both untraced insertions converge to scalar outputs in joint norm. Cauchy--Schwarz justifies this passage, and the common prefix cancels by joint invariance. Since $B^2=c_s-B$,
$\langle\mathfrak q_{s,0}^2\rangle_h=1-u\mu/c_s$. For $n\ge1$ tracing the rightmost site of the second insertion gives $uT^z/\sqrt{c_s}$. The intervening $n-1$ sites give $P_h^{n-1}z$. At the first site move its gate through $B_0$ using $[B_0,U_0]=0$ and joint invariance. Its physical trace supplies a second $uT^z/\sqrt{c_s}$. Thus
\[
 \langle\mathfrak q_{s,0}\mathfrak q_{s,n}\rangle_h
      =\frac{u^2}{c_s}\langle z,P_h^{n-1}z\rangle_\pi .
\]
The expression is real and negative separations give its conjugate. With $f=z-\mu$ the result is
\[
 \|Q_s\|_{*,h}^2
 =1-\frac{u\mu+u^2\mu^2}{c_s}
   +\frac{2u^2}{c_s}\langle f,(I-P_h)^{-1}f\rangle_\pi .           \tag{C.44}
\]
The inverse acts on the mean-zero subspace. Explicitly, setting $\psi=(I-P_h)^{-1}f$ and $c_z=\pi_zP_h(z,z+1)$ gives
\[
 c_z(\psi_z-\psi_{z+1})=\sum_{y=-s}^z\pi_y(y-\mu),\qquad
 \langle f,(I-P_h)^{-1}f\rangle_\pi
 =\sum_{z=-s}^{s-1}\frac{\big[\sum_{y=-s}^z\pi_y(y-\mu)\big]^2}{c_z}.
\]
The first equality sums the detailed-balance equation from the left endpoint. The second uses the Dirichlet form with each edge counted once. In particular (C.44) is finite for every fixed $s,h$ and equals one at zero bias.

\textbf{Uniform control of the Gram matrix.} Decompose the centered density as
\[
 \mathfrak q_{s,x}-\langle\mathfrak q_{s,x}\rangle_h
 =D_{s,x}+u R_{s,x},\qquad
 D_{s,x}=\frac{\mathbf A_{x-1}\cdot(\boldsymbol\sigma_x-u\mathbf e_z)}
                       {\sqrt{c_s}},\qquad
 R_{s,x}=\frac{A_{x-1}^z-\mu}{\sqrt{c_s}} .
\]
The last physical site in $D_{s,x}$ has conditional expectation zero. Tracing the rightmost site first therefore gives
\[
              \langle D_{s,x}D_{s',y}\rangle_h=0\qquad(x\ne y) .   \tag{C.45}
\]
This holds for different auxiliary spins as well.

For $n\ge0$ cancellation of the common prefix gives
$\langle R_{s,0}R_{s,n}\rangle_h=c_s^{-1}\langle f,P_h^n f\rangle_\pi$.
At zero bias the physical trace of the conjugation is
\[
 \mathcal E_0 X=X-\frac1{2G}\sum_\alpha[T^\alpha,[T^\alpha,X]].
\]
This follows by expanding $U^\dagger X U$ and taking the physical trace. On rank $k$ its eigenvalue is $1-k(k+1)/(2G)$. The diagonal subspace contains $T^z$, so the gap there is $1/G$. If $|h|d\le c_0$, the weights $\pi_z$ and the edge conductances in (C.41) are within constant factors of their zero-bias values, uniformly in $d$. The variational formula for the gap follows by dividing the Dirichlet form by $\inf_a\sum_z\pi_z|f_z-a|^2$ and minimizing over nonconstant functions. Comparison therefore gives a gap at least $c/d^2$. Summing the covariances, using $V_h/c_s\le C$, gives
\[
 \|[R_{s,0}]_0\|_{*,h}^2
     =c_s^{-1}\langle f,(I+P_h)(I-P_h)^{-1}f\rangle_\pi\le C d^2 . \tag{C.46}
\]

For the $D$ terms we first work at $h=0$. Denote by $\mathbb E_N$ the physical projection to sites $[-N,0]$. Applied to the infinite prefix in $D_{s,0}$ this gives precisely the auxiliary scalar part after $N$ gates to the left of $0$. Indeed tracing the further gates over their fresh physical sites and the auxiliary spin preserves the joint trace. The norm squared of the scalar part is the accumulated absorbed mass, since it remains fixed and new scalar increments are orthogonal to it by isometry. The input is rank one with squared norm one by the chosen normalization. Thus (C.37) gives
\[
 \|(I-\mathbb E_N)D_{s,0}\|_{2,0}\le e^{-cN/d^2},\qquad
 \|\mathbb E_N D_{s,0}\|_{2,0}\le C\sqrt N/d .
\]
For $d\le d'$ use $N=dd'$ and pair the discarded small-spin part with the whole second vector and the retained part with the projection of the second vector. This proves
\[
      |\langle D_{s,0} D_{s',0}\rangle_0|
             \le C(e^{-c d'/d}+\sqrt{d/d'}).                      \tag{C.47}
\]

We transfer this estimate uniformly over $2\le d\le d'\le |h|^{-1/4}$. Set $N=\lceil |h|^{-3/4}\rceil$. On $[-N,0]$ with either or both auxiliary factors the density relative to the normalized trace is between
\[
       e^{-C|h|(N+1+d+d')}I\quad\text{and}\quad
       e^{C|h|(N+1+d+d')}I,
\]
by the ranges of the magnetizations and the corresponding partition functions. The relative deviation is $O(|h|^{1/4})$. For each spin take the untraced $N$-gate insertion with terminal factor $\boldsymbol\sigma_0-u\mathbf e_z$, and denote by $D^{[N]}_{s,0}(u)$ its \textbf{tracial} auxiliary scalar projection. At zero bias in the norm, the untraced remainder has norm $\le C e^{-cN/d^2}$ by (C.37), since the modified input is still of auxiliary rank one and bounded norm. The relative density bound gives the same estimate in tilted joint norm up to an absolute factor. Further gates preserve that norm and fix the chosen scalar approximation. Passing to the scalar limit yields
\[
 \|D_{s,0}-D^{[N]}_{s,0}(u)\|_{2,h}
       \le C e^{-cN/d^2}\le C e^{-c|h|^{-1/4}} .                 \tag{C.48}
\]
Equivalently, projection in the tilted auxiliary norm can only improve the finite-step error. The change from $D^{[N]}_{s,0}(u)$ to $D^{[N]}_{s,0}(0)$ costs $O(|u|)$ in tracial norm by the bounded normalized insertion. All retained vectors have uniformly bounded norm. For two such vectors $X,Y$ the change of the physical pairing is bounded by the operator norm of the relative density minus the identity times $\|X\|_{2,0}\|Y\|_{2,0}$, by tracial Cauchy--Schwarz. Combining (C.47)--(C.48) with the zero-bias tails gives the uniform estimate
\[
 |\langle D_{s,0} D_{s',0}\rangle_h|
       \le C\left(e^{-c d'/d}+\sqrt{d/d'}+|h|^{1/4}\right)
          \qquad (d\le d'\le |h|^{-1/4}).                        \tag{C.49}
\]
The comparison used a finite interval and controlled the remaining infinite charge tail in the tilted state.

Let $d_j=2^j$, $s_j=(d_j-1)/2$ for $1\le j\le k=\lfloor\tfrac14\log_2(1/|h|)\rfloor$. In the $D$ part of the extensive Gram matrix, (C.45) leaves only equal endpoints. The absolute row sums in (C.49) are bounded by
\[
 C\sum_{l\ge0}(e^{-c2^l}+2^{-l/2})+Ck|h|^{1/4}\le C' .
\]
By (C.46) the norm of $u\sum_j a_j[R_{s_j,0}]_0$ is at most
$C|h|(\sum_jd_j^2)^{1/2}\|a\|_2\le C |h|^{3/4}\|a\|_2$.
Thus the Gram matrix of the full charges has uniformly bounded operator norm, including its mixed terms by the triangle inequality. In particular for $Q=\sum_{j=1}^k Q_{s_j}$,
\[
 \|Q\|_{*,h}^2\le C k,\qquad |(J^z,Q)_{*,h}|\ge c k |h|.
\]
The second assertion uses the uniform common sign in (C.43) for all these scales. For sufficiently small $h_0$ we have $k\ge c\log(1/|h|)$ on $0<|h|\le h_0$. Since (C.40) holds for every summand, (C.35) gives
\[
 \displaystyle
 D_{\rm Drude}^{\rm raw}(h)\ge c h^2\log(1/|h|)
                    \qquad(0<|h|\le h_0).                      \tag{C.50}
\]
The argument takes place in the infinite homogeneous product state throughout.

\textbf{Small-field upper bound.} The bond identity (C.7) applies without change of Hamiltonian. Its longitudinal residual $E=E_R^z$ has zero tilted mean by stationarity and $\langle j_0\rangle_h=0$. Since $\mathsf P_h$ annihilates derivatives,
\[
 D_{\rm Drude}^{\rm raw}(h)=\|\mathsf P_h[E]_0\|_{*,h}^2
                              \le\|[E]_0\|_{*,h}^2 .
\]
For an interval $I$ of $R$ consecutive anchors set
$X_I=R^{-1/2}\sum_{x\in I}\theta_x E$. Its support lies in an interval $B$ of length at most $3R+5$. By (C.7),
\[
 \|X_I\|_{2,0}^2\le C R^{-1}e^{C\Lambda(R)},\qquad
 \|X_I\|_{\rm op}\le C R^4 .
\]
The second bound counts the $O(R)$ bonds acting on $C_R^z$ and the $R$ anchors with normalization $R^{-1/2}$.

Suppose $|h|\sqrt{R\log R}\le1$ and write $M_B=\sum_{y\in B}S_y^z$,
$\Pi=\mathbf1_{\{|M_B|\le A\sqrt{R\log R}\}}$. On $\Pi$ the relative density $e^{hM_B}/\cosh(h/2)^{|B|}$ is bounded by $e^A$. On the complement the tilted probability is $O(R^{-12})$ for a sufficiently large fixed $A$. Indeed $|\langle M_B\rangle_h|\le |B||h|/4$, and the logarithm of the centered one-site moment generating function is at most $\lambda^2/8$ since its second derivative is a spin variance at most $1/4$. Multiplication and exponential optimization give the two-sided bound $2e^{-2a^2/|B|}$ for deviations at least $a$ from the mean. Splitting the trace of $X_I^\dagger X_I$ with these two projections gives
\[
        \|X_I\|_{2,h}^2\le e^A\|X_I\|_{2,0}^2+O(R^{-4}).
\]
This trace comparison only uses commutation of $\Pi$ with the density. Tile a long interval by consecutive blocks of $R$ anchors. Centered block sums separated by more than a fixed number of blocks have disjoint supports and zero covariance. Cauchy--Schwarz on the remaining pairs and division by the total length give
\[
        \|[E]_0\|_{*,h}^2\le C\|X_I\|_{2,h}^2
                      \le C R^{-1}e^{C\Lambda(R)}.
\]
For example $R=\lfloor |h|^{-2}/(4\log(1/|h|))\rfloor$ satisfies the required condition for small $|h|$. Consequently
\[
 D_{\rm Drude}^{\rm raw}(h)\le |h|^2e^{C\Lambda(1/|h|)}
                         \le C_\epsilon |h|^{2-\epsilon}.
\]
Together with (C.50) this proves
\[
 \displaystyle
 \lim_{h\to0}\frac{\log D_{\rm Drude}^{\rm raw}(h)}{\log |h|}=2,\qquad
 \lim_{h\to0}\frac{D_{\rm Drude}^{\rm raw}(h)}{h^2}=+\infty.      \tag{C.51}
\]
The bounds match in logarithmic exponent. They leave open the form of the subpower correction, including a matching upper bound of order $h^2\log(1/|h|)$.

\textbf{Ballistic motion at every nonzero bias.} For any finite $h\ne0$, $\mu$ and $u$ have the sign of $h$, and $V_h>0$ by full support. Thus (C.42) is nonzero for any fixed $s\ge1/2$. Equation (C.44) and the invariant projection give $D_{\rm Drude}^{\rm raw}(h)>0$. For the connected longitudinal structure factor the continuity argument of Appendix~C.1 applies with $q_x$ centered by $m$ and $\chi_0$ replaced by $\chi_h$. The equal-time covariance is $\chi_h\delta_{x0}$ and the initial time derivative vanishes by the transverse spin means. Reflection, stationarity and the trace property on the invariant subalgebra give the same second-moment identity. Hence, with $\operatorname{sinc}(x)=\sin(x)/x$ continuously extended at zero,
\[
 \frac{\chi_h\Sigma_h^2(t)}{t^2}
 =\frac{\|Q_t^z\|_{*,h}^2}{t^2}
 =\int\operatorname{sinc}^2(t\omega/2)\,d\mu_h^J(\omega)
 \longrightarrow D_{\rm Drude}^{\rm raw}(h)
\]
by dominated convergence. In particular
\[
 \Sigma_h^2(t)=\frac{D_{\rm Drude}^{\rm raw}(h)}{\chi_h}t^2+o(t^2)
 \quad (h\ne0),\qquad
 z_{\rm MSD}(h):=\frac{2}{\displaystyle\lim_{t\to\infty}
                              \log\Sigma_h^2(t)/\log t}
 =\begin{cases}3/2,&h=0,\\ 1,&0<|h|<\infty.\end{cases}
\]
At $h=0$ the atom vanishes by (C.33). This completes the proof of Theorem~C.1. $\square$

The wall result concerns the derivative at zero step height. Long-time dynamics at fixed nonzero step height is a separate question.

\section{All-Temperature KPZ Superdiffusion for Spin-$1/2$ XXX, I: Gibbs Block Detailed Balance and Thermal Scattering Unitarity}
\label{app:gibbs-I}

For every fixed $\beta\in\mathbb R$, the infinite XXX scattering rows are commuting unitaries in both the Gibbs and the Kubo--Mori--Bogoliubov geometries. Their current differences have primitives satisfying
\[
 \mathcal L b_{s,x}^z=\mathcal T_s j_x^z-j_x^z,\qquad
 \|B_s^z\|_{*,\beta,G}^2\le \mathfrak N_\beta(b_{s,0}^z)^2
 \le C_\beta s^4 .
\]
The essential estimate is absorption of a rank-one auxiliary input over a distance of order $s^2$. Its proof rests on a common detailed balance identity for entire correlated blocks. The positive ranks have reversible weights $(2\ell+1)/[\ell^2(\ell+1)^2]$. Loss of mass to rank zero makes these weights subinvariant for the restricted transition matrix.

These estimates enter the proof of the exact transport exponents. The limiting ratios of logarithms are $1/3$ for the raw Abel conductivity in $\eta^{-1}$ and $4/3$ for the mean square displacement in time, hence $z_{\rm MSD}=3/2$. At $\beta=0$ the XXX bounds include sub-power factors $\exp(\pm O(\sqrt{L\log L}))$, with $L=\log(1/\eta)$ or $L=\log t$, respectively. The transport bounds require the subsequent current estimates.

\subsection{Finite-temperature Gibbs and Kubo--Mori--Bogoliubov spaces}

Write $\mathcal A$ for the norm closure of the local matrix algebras on $\mathbb Z$, $\theta_x$ for spatial translation and $\tau$ for the product of normalized traces. With $S_x^\alpha=\sigma_x^\alpha/2$ and $I=[a,b]$, set
\[
 h_x=\mathbf S_x\cdot\mathbf S_{x+1},\qquad
 H_I=\sum_{x=a}^{b-1}h_x,\qquad
 \mathcal L A=i[H,A],\qquad H=\sum_x h_x .
\]
The commutator on a local observable is a finite sum. The dynamics is $\alpha_t=\exp(t\mathcal L)$. The spin commutation relations give
\[
 \mathbf j_x=\mathbf S_x\times\mathbf S_{x+1},\qquad
 j_x^z=S_x^x S_{x+1}^y-S_x^y S_{x+1}^x,\qquad
 \mathcal L S_x^z=j_{x-1}^z-j_x^z .
\]
All intervals have open ends unless specified otherwise. Put
$G_I=e^{-\beta H_I}$, $Z_I=\operatorname{Tr}G_I$ and $\rho_I=G_I/Z_I$.
We use the same symbol for a density matrix and its expectation functional. A length subscript denotes the interval $[1,m]$ up to translation. Below, $C_\beta,c_\beta$ denote positive constants that may change from line to line and depend only on $\beta$ unless further dependence is indicated.

The unique infinite-volume Kubo--Martin--Schwinger (KMS) state $\omega_\beta$ is the bulk limit of these Gibbs states. At $\beta=0$ it is $\tau$, and negative $\beta$ amounts to changing the sign of the interaction. The state is translation invariant, rotation invariant, reflection invariant and invariant under spin time reversal. For an antiunitary symmetry $\Theta$, invariance means $\omega_\beta(\Theta A\Theta^{-1})=\overline{\omega_\beta(A)}$. We use Araki's one-dimensional Gibbs theory \cite{Araki1969}. We give the estimates and the bulk-limit argument below, including the uniformity in support size needed here.

The two local forms, conjugate linear in the first entry, are
\[
 \begin{aligned}
 \langle A,B\rangle_\beta&=\omega_\beta(A^\dagger B),\\
 \langle A,B\rangle_{\beta,{\rm KMB}}
 &=\int_0^1\omega_\beta\bigl(\alpha_{-iu\beta}(A^\dagger)B\bigr)\,du .
 \end{aligned}                                                    \tag{D.1}
\]
Their completions, with null vectors factored out, will be called the Gibbs Gelfand--Naimark--Segal (GNS) space $L^2(\mathcal A,\omega_\beta)$ and the KMB space. We write $\|\cdot\|_{2,\beta}$ for the first norm. In either geometry centering means orthogonal projection off the identity, $A^\circ=A-\omega_\beta(A)I$. We distinguish the full spaces from their centered subspaces.

\textbf{Complex time and relative densities.} For any bounded complex time disk the evolution of a fixed local operator admits truncation to its $r$-neighborhood with error at most $C_\kappa e^{-\kappa r}$ times its operator norm, for every $\kappa>0$. The constant may depend on its initial support length and the disk. Indeed, expand the commutator series and group terms according to the number $k$ of enlargements of the interval containing the initial support and the bonds used so far. For initial length $d$ there are at most two choices at each enlargement and at most $d+k$ internal bonds at other steps. With $J$ an upper bound on the bond norms, the sum for exactly $k$ enlargements is bounded by
\[
 \|A\|\sum_{n\ge k}\binom nk
 \frac{(2J|z|)^n}{n!}2^k(d+k)^{n-k}
 =\|A\|\frac{(4J|z|)^k}{k!} e^{2J|z|(d+k)} .
\]
Only terms with at least $r$ enlargements can distinguish the two evolutions. This also proves norm convergence on local inputs, including convergence with one time derivative. The real-time limit is an isometric group by the finite-volume group law and density. The same count works for a fixed number of modified bonds and an extra end spin with a bounded coupling, independently of its dimension.

For $H'=H_0+V$ in finite volume let $V$ be supported on a fixed number of bonds of uniformly bounded strength. The relative factor $D(t)=e^{-tH_0}e^{tH'}$ satisfies
\[
 D'(t)=(e^{-tH_0}Ve^{tH_0})D(t),\qquad D(0)=I .
\]
Integration of this equation and the inverse equation bounds both norms by $\exp(C_\beta\|V\|_{\rm sum})$ for $|t|\le|\beta|$, where $\|V\|_{\rm sum}$ is the sum of the perturbing bond norms. Subtracting the integral equations gives the same arbitrary exponential accuracy upon truncating the generator around the perturbed bonds. In particular, for the deletion of the bond at $i$,
\[
 \begin{aligned}
 D_{i,m}&=(G_i\otimes G_{m-i})G_m^{-1},\qquad
 \|D_{i,m}^{\pm1}\|\le C_\beta,\\
 \|D_{i,m}-D_{i,m-1}\otimes I\|
 &\le C_{\beta,\kappa}e^{-\kappa(m-1-i)}\quad(i<m-1).
 \end{aligned}                                                       \tag{D.2}
\]
Moving the left endpoint up to $j+1$ costs at most $C_{\beta,\kappa}e^{-\kappa(i-j)}$ for $j<i$, with a change of constant for the nearest site. All shorter operators are embedded by identities.

Applying the norm bounds at half time to $e^{-\beta H'/2}e^{\beta H_0/2}$ and its inverse, then taking the product with the adjoint and normalizing the traces, yields
\[
 d^{-1}\rho_{H_0}\le\rho_{H'}\le d\rho_{H_0},
 \qquad d=\exp(C_\beta\|V\|_{\rm sum}) .                         \tag{D.3}
\]
In particular one or two cuts cost a fixed factor, independent of all lengths. The inequalities persist under restriction and tensoring with a common state. Cutting out $I$ and passing to the bulk limit compares $\omega_\beta|_I$ with $\rho_I$ in both directions. A periodic chain can likewise be opened at a fixed cost by deleting its closing bond. For this comparison the complex-time expansion starts from the two ends of the opened chain and has at most four choices of an enlarging bond.

For a faithful finite-dimensional density matrix $\rho$ the uncentered KMB inner product is
\[
 (A,B)^K_\rho=\int_0^1\operatorname{Tr}(\rho^{1-u}A^\dagger\rho^u B)\,du .
\]
It is positive by diagonalization. By the uniform complex-time estimate its local Gibbs limit is the second form in (D.1), also uncentered. The KMB covariance of Sec.~\ref{sec:setup} is obtained by evaluating the matrix form on $A-\rho(A)I$ and $B-\rho(B)I$. In the bulk we likewise center both inputs with respect to $\omega_\beta$ before forming the fluctuation spaces. If $d^{-1}\rho\le\sigma\le d\rho$, then
\[
 d^{-1}\|A\|_{\rho,K}^2\le\|A\|_{\sigma,K}^2\le d\|A\|_{\rho,K}^2 .
                                                                    \tag{D.4}
\]
Indeed the integrand is the Hilbert--Schmidt form of $L_\rho^u R_\rho^{1-u}$, with $L,R$ left and right multiplication. Fractional powers of exponent $0<u<1$ preserve order, as follows by integrating $X(X+t)^{-1}$ against $(\sin\pi u/\pi)t^{u-1}\,dt$. Every left multiplication commutes with every right multiplication, so one may compare the two factors successively. Infimizing over $A-cI$ gives the centered comparison. For an auxiliary normalized trace in a product state, taking that trace and reinserting the auxiliary identity is an orthogonal projection in both forms, directly by the trace formulas.

\textbf{Extensive forms.} We shall prove in Appendix~D.2 that for observables in disjoint intervals with $g$ intervening sites,
\[
 \left|\langle A^\circ,B^\circ\rangle_\beta\right|
 \le C_\beta e^{-g/\xi_\beta}\|A\|_{2,\beta}\|B\|_{2,\beta},
 \qquad \xi_\beta<\infty .                                        \tag{D.5}
\]
This holds also on open chains, with their own means and norms. The local KMB correlations are summable as well. In (D.1) truncate the evolved local factor at distance $\lfloor g/2\rfloor$, apply (D.5) to the centered correlation and bound the remaining error in operator norm uniformly in $u$. For either form, denoted here by a subscript $\nu$, define
\[
 \langle A,B\rangle_{*,\nu}
 =\sum_{d\in\mathbb Z}\langle A^\circ,\theta_d B^\circ\rangle_\nu
 =\lim_{N\to\infty}\frac1N
 \left\langle\sum_{x=1}^N\theta_x A^\circ,
              \sum_{x=1}^N\theta_x B^\circ\right\rangle_\nu .
\]
The equality follows by summing the triangular weights $(1-|d|/N)_+$. It gives positivity and defines the extensive Hilbert spaces by quotient and completion. As in \eqref{eq:ext-inner}, we write $\|\cdot\|_{*,\beta,G}$ and $\|\cdot\|_{*,\beta,K}$ for the extensive Gibbs GNS and KMB norms, respectively, and denote the corresponding extensive completions by $\mathcal H_{{\rm ext},\beta,G}$ and $\mathcal H_{{\rm ext},\beta,K}$ (distinguishing the GNS space from the KMB convention of Appendix~A). Capital letters such as $J^z$ and $B_s^z$ denote classes of densities. At $\beta=0$ the two forms coincide. Pauli orthogonality gives $\chi_0=\|S_0^z\|_{*,0}^2=1/4$ and $\|J^z\|_{*,0}^2=1/8$. With the extensive KMB form the raw conductivity is
\[
 D^{\rm raw}_{\beta,1}(\eta)
 =\int_0^\infty e^{-\eta t}\langle J^z(t),J^z(0)\rangle_{*,\beta,K}\,dt
 =\int_{\mathbb R}\frac{\eta}{\omega^2+\eta^2}\,d\mu_{\beta,1}(\omega)
 \qquad(\eta>0).
\]
Here $\langle\cdot,\cdot\rangle_{*,\beta,K}$ is the KMB pairing per site, and $\mu_{\beta,1}$ is the spectral measure of $J^z$ for $-i\mathcal L$ in the extensive KMB space. Unitarity of the time evolution on this space is verified in Appendix~D.4. The current autocorrelation is real by the symmetry of the integrated trace weights under interchange of the two density eigenvalues for self-adjoint inputs. It is therefore even by stationarity. Integrating the cosine in its spectral representation gives the second equality. With $Q_T^z=\int_0^T J^z(t)\,dt$, the same spectral theorem yields, in this geometry,
\[
 \|Q_T^z\|_{*,\beta,K}^2
 =\int_{\mathbb R}\frac{4\sin^2(\omega T/2)}{\omega^2}\,d\mu_{\beta,1}(\omega),
 \qquad
 \Sigma_{\beta,1}^2(T)=\chi_\beta^{-1}\|Q_T^z\|_{*,\beta,K}^2 ,
\]
where the integrand at zero is $T^2$ and $\chi_\beta=\|[S_0^z]\|_{*,\beta,K}^2$. At $\beta=0$ the physical diffusivity is $\mathscr D(\eta)=4D^{\rm raw}_{0,1}(\eta)$.

\textbf{Finite scattering and the endpoint defect.} Let $s\in\{\tfrac12,1,\tfrac32,\ldots\}$, $q_s=s+\tfrac12$, $c_s=s(s+1)$ and write $q=q_s$. On the irreducible auxiliary space $V_s$ let $\mathbf T$ be the spin generators and $\tau_s$ the normalized trace. Define
\[
 F_x=F_{s,x}=\frac{\tfrac12 I+\boldsymbol\sigma_x\cdot\mathbf T}{q},
 \qquad U_I=F_b\cdots F_a,\qquad
 \phi_I(X)=U_I^\dagger XU_I,\qquad t_{s,I}(X)=\tau_s\phi_I(I_s\otimes X).
\]
We suppress identity factors below. Addition of spins $s$ and $1/2$ gives eigenvalues $s,-s-1$ for $\boldsymbol\sigma_x\cdot\mathbf T$, so $F_x$ is a self-adjoint unitary. It commutes with $\mathbf T+\mathbf S_x$. If $P$ exchanges sites $i,i+1$, then $h_i=P/2-I/4$. The Pauli product rule gives
$[F_i,F_{i+1}]=i(\boldsymbol\sigma_i\times\boldsymbol\sigma_{i+1})\cdot\mathbf T/q^2$
and $i(\boldsymbol\sigma_i\times\boldsymbol\sigma_{i+1})P=\boldsymbol\sigma_{i+1}-\boldsymbol\sigma_i$. Thus
\[
 [P,F_{i+1}F_i]=[F_i,F_{i+1}]P=(F_{i+1}-F_i)/q .
\]
Summing the commutators with $h_i$ cancels consecutive products with one factor omitted. Since $F_x^2=I$, the endpoint terms give
\[
 \ [H_{[a,b]},U_{[a,b]}]
 =\frac{U_{[a,b]}F_a-F_bU_{[a,b]}}{2q_s}\  .                    \tag{D.6}
\]
Equivalently, for $H_L=H_I+F_a/(2q)$ and $H_R=H_I+F_b/(2q)$,
$U_I H_L=H_R U_I$. Their normalized Gibbs densities satisfy
$U_I\rho_L U_I^\dagger=\rho_R$. By (D.3) each is comparable to the density of $\tau_s\otimes\rho_I$ with factor $e^{C_\beta/q}$. Consequently both $\phi_I$ and $\phi_I^{-1}$ have norm at most $e^{C_\beta/q}$ in the open product GNS and KMB spaces, by (D.3)--(D.4) and unitary covariance. The endpoint terms in (D.6) are essential to this comparison.

\subsection{Positive block decomposition of the one-dimensional Gibbs density matrix}

\textbf{Proposition~D.1.} There exist $\delta=\delta_\beta>0$ and strictly positive matrices $B_m$ on $m$ sites, invariant under simultaneous $SU(2)$ rotations, spatial reflection and spin time reversal, such that for every fixed interval length $m$,
\[
 G_m=\sum_{\substack{r\ge1,\ m_1+\cdots+m_r=m\\m_j\ge1}}
       \delta^{r-1} B_{m_1}\otimes\cdots\otimes B_{m_r}.              \tag{D.7}
\]
After normalization this is a convex combination of products of the states $\widehat B_j=B_j/\operatorname{Tr}B_j$. The constituent lengths vary over compositions of $m$. There are constants $\gamma_\beta,c_\beta,C_\beta>0$ such that the number $N_1$ of singleton blocks satisfies
\[
 \mathbb P_m(N_1<\gamma_\beta m)\le C_\beta e^{-c_\beta m}.
                                                                    \tag{D.8}
\]

\textbf{Proof.} Define $B_1=I$ and
\[
 B_m=G_m-\delta\sum_{i=1}^{m-1}B_i\otimes G_{m-i}.
\]
Iteration gives the composition sum with factors $G_{m_j}$ and coefficients $(-\delta)^{r-1}$ for $B_m$. This proves self-adjointness and the three symmetries, since reflection reverses the composition and the coefficients are real. Solving instead for $G_m$ gives (D.7).

\textit{Uniform positivity.} Set $A_m=B_mG_m^{-1}$. With $D_{i,m}$ from (D.2), put $E_{i,m}=D_{i,m}-D_{i,m-1}$, where the second term is set to zero when $i=m-1$. Then
\[
 A_m=I-\delta\sum_{i<m}A_iD_{i,m},\qquad
 A_m-A_{m-1}=-\delta\sum_{i<m}A_i E_{i,m}.                          \tag{D.9}
\]
The order here follows from $A_i(G_i\otimes G_{m-i})=B_i\otimes G_{m-i}$. For $\kappa>\log 2$ choose $\delta$ so small that
$\delta C_{\beta,\kappa}\sum_{r\ge0}2^r e^{-\kappa r}\le1/2$, using (D.2) enlarged to cover $i=m-1$. We claim that
\[
 \|A_{m-1}^{-1}A_m-I\|\le\tfrac12,\qquad
 \|A_m^{-1}A_{m-1}\|\le2.                                         \tag{D.10}
\]
Indeed $A_1=I$, and the preceding inverse bounds give
$\|A_{m-1}^{-1}A_i\|\le2^{m-1-i}$ by the ordered product
$(A_{m-1}^{-1}A_{m-2})\cdots(A_{i+1}^{-1}A_i)$. Left multiplication of (D.9) by $A_{m-1}^{-1}$ proves the first estimate, and the inverse series proves the second. The same induction works for each parameter in $[0,\delta]$. Thus the self-adjoint matrices $B_m$ stay invertible along a continuous path starting at $G_m>0$. They are strictly positive.

\textit{Splitting a block.} We give a direct estimate that will furnish both the exponential length tail and the uniformity in (D.5). For a sufficiently small fixed $\delta>0$ we have
\[
 B_n\le K_\beta B_k\otimes B_{n-k}\qquad(1\le k<n).                \tag{D.11}
\]
To prove this, fix $k$, and write $\bar A_n=A_n$ up to $k$ and $\bar A_n=A_k\otimes A_{[k+1,n]}$ thereafter, using translated matrices on subintervals. For $n>k$ its increment satisfies (D.9) with $\bar E_{i,n}=0$ for $i\le k$ and with $\bar E_{i,n}$ calculated on $[k+1,n]$ for $i>k$. In particular $\|\bar A_n^{-1}\bar A_i\|\le2^{n-i}$, including the step $\bar A_{k+1}=\bar A_k\otimes I$.

Fix $\lambda>\log 2$ and put $r=n-i$. For $j\le i$ and $\Delta_j$ supported on $[1,j]$ the following estimates hold with one constant $C$ depending on $\beta,\lambda$,
\[
 \begin{aligned}
 \|\bar E_{i,n}\|&\le C e^{-\lambda r},\\
 \|E_{i,n}-\bar E_{i,n}\|&\le C e^{-\lambda r}e^{-\lambda(i-k)_+},\\
 \|[\Delta_j,\bar E_{i,n}]\|&\le C\|\Delta_j\| e^{-\lambda r}e^{-\lambda(i-j)} .
 \end{aligned}
\]
For the second inequality use the right-end increment bound at rate $2\lambda$ and, when $i>k$, the left-end truncation bound at the same rate, taking the geometric mean. For the third, the commutator vanishes for $j\le k$ or $i\le k$. For $k<j<i$ truncate both relative factors to start at $j+1$ and take the geometric mean with the right-end bound. The case $j=i$ uses just that bound. Shifts by one in the distances are absorbed into $C$.

Let $Y_n=\bar A_n^{-1}A_n$, so $Y_n=I$ for $n\le k$. Write $\Delta_j=Y_j-Y_{j-1}$ for $j>k$ and $M_N=\sum_{j=k+1}^N\|\Delta_j\|$. Subtracting the two recursions gives exactly
\[
 \Delta_n=-\delta\sum_{i<n}\bar A_n^{-1}\bar A_i
 \bigl(Y_i(E_{i,n}-\bar E_{i,n})+[Y_i,\bar E_{i,n}]
                   +\bar E_{i,n}(Y_i-Y_{n-1})\bigr).
\]
For $n\le N$ use $\|Y_i\|\le1+M_N$, $[Y_i,\bar E_{i,n}]=\sum_{k<j\le i}[\Delta_j,\bar E_{i,n}]$ and $Y_i-Y_{n-1}=-\sum_{\max\{i,k\}<j<n}\Delta_j$. At fixed $r=n-i\ge1$ the sum over $n>k$ of $e^{-\lambda(i-k)_+}$ is at most $r+\sum_{h\ge1}e^{-\lambda h}$. In the commutator sum each $\|\Delta_j\|$ has weight at most $\sum_{i\ge j}e^{-\lambda(i-j)}$, and in the last sum each $j$ with $i<j<n$ is counted at most $r$ times. Hence
\[
 M_N\le C'\delta(1+M_N)\sum_{r\ge1}(r+1)(2e^{-\lambda})^r .
\]
Choose $\delta>0$ small enough that the coefficient of $1+M_N$ is at most $1/2$. This gives $\|Y_n\|\le2$ uniformly. With $\bar G_n=G_k\otimes G_{n-k}$ and $\bar B_n=B_k\otimes B_{n-k}$, the matrix $\bar B_n^{-1}B_n=\bar G_n^{-1}Y_n G_n$ is similar to $Y_n G_n\bar G_n^{-1}$. The latter has norm at most $2C_\beta$ by (D.2). Since the former is also similar to the positive matrix $\bar B_n^{-1/2}B_n\bar B_n^{-1/2}$, this bounds its largest eigenvalue and proves (D.11).

\textit{Renewal law and surface term.} Differentiating the logarithm of the partition function as one bond is turned on gives
$|\log Z_{n+m}-\log Z_n-\log Z_m|\le3|\beta|/4=:K$.
Subadditivity and superadditivity after adding and subtracting $K$ give a common limit $p=\lim_m m^{-1}\log Z_m$ and $|\log Z_m-pm|\le K$. Indeed, iteration at multiples of $m$ bounds $p$ between $(\log Z_m\pm K)/m$. Define
\[
 u_0=1,\qquad u_m=\delta Z_me^{-pm},\qquad
 b_m=\delta e^{-pm}\operatorname{Tr}B_m\quad(m\ge1).
\]
Thus $u_m$ is bounded above and away from zero. Iterating (D.11) in each summand of (D.7) gives $G_m\ge(1+\delta/K_\beta)^{m-1} B_m$, by summing over the $m-1$ possible cut positions. In particular $0<b_m\le u_m(1+\delta/K_\beta)^{1-m}$.

The recursion gives $u_m=\sum_{i=1}^m b_i u_{m-i}$. For the generating functions $U(z)=\sum_{m\ge0}u_m z^m$ and $b(z)=\sum_{m\ge1} b_m z^m$ this is $U(z)(1-b(z))=1$ for $|z|<1$. Since $U(z)\to\infty$ as $z\uparrow1$ and $b$ is analytic on a larger disk,
\[
 \sum_{m\ge1}b_m=1,\qquad b_1=2\delta e^{-p}>0,\qquad
 \sum_{m\ge1}e^{\epsilon_\beta m}b_m<\infty                        \tag{D.12}
\]
for some $\epsilon_\beta>0$. All coefficients $b_m$ are positive, so $b(z)=1$ on $|z|\le1$ only at $1$, a simple root of $1-b$ with $b'(1)=\mu=\sum m b_m>0$. Removing the pole $1/[\mu(1-z)]$ leaves a function analytic on a disk of radius greater than one. Coefficient bounds yield
\[
 u_m=\mu^{-1}+O_\beta(e^{-c_\beta m}),\qquad
 Z_m=e^{pm}\bigl((\delta\mu)^{-1}+O_\beta(e^{-c_\beta m})\bigr).
                                                                    \tag{D.13}
\]

\textit{Singleton density.} Let $L_j$ be independent with law $b$ and $S_n=\sum_{j=1}^n L_j$. The probability of the event $E_m$ that some $S_n=m$ is $u_m$ by the renewal recursion. Given $E_m$, a composition ending at $m$ has probability $\prod_j b_{m_j}/u_m$, precisely its weight in $\rho_m$ by (D.7). Take $n=\lfloor a_0m\rfloor$ and $Y_n=\sum_{j=1}^n\mathbf{1}_{\{L_j=1\}}$. On the unconditional probability space $Y_n$ has law $\operatorname{Bin}(n,b_1)$. On $E_m$, if $S_n<m$, all of the first $n$ blocks precede the hit. Thus
\[
 \mathbb P_m(N_1<\gamma m)
 \le\frac{\mathbb P(S_n\ge m)+\mathbb P(Y_n<\gamma m)}{u_m}.
                                                                    \tag{D.14}
\]
Fix $0<t<\epsilon_\beta$ and take $a_0>0$ with $a_0\log\mathbb E e^{tL_1}<t/2$. The first probability is at most $e^{-tm/2}$. For $0<\gamma<a_0b_1/2$ the second is bounded by $e^{v\gamma m}(1-b_1+b_1e^{-v})^n$, exponentially small for sufficiently small fixed $v>0$ by differentiation at zero. The lower bound on $u_m$ proves (D.8). $\square$

\textbf{Bulk limit and clustering.} In a chain of length $N$ the probability of consecutive specified complete blocks with $l$ sites to their left and $r$ to their right is
\[
 \frac{u_lu_r}{u_N}\prod_j b_{m_j}.
\]
As both ends recede this tends to $\mu^{-1}\prod_j b_{m_j}$. At a specified site the probability of a covering block of length at least $h$ is bounded by $C_\beta\sum_{j\ge h}j b_j$, by summing over its possible starts. Thus the limit determines all local expectations by first restricting the lengths of the blocks meeting the observation interval. Equivalently, the block containing the origin has law $j b_j/\mu$, the origin is uniform in it, and independent renewals extend to either side. Assigning the state $\widehat B_j$ to every complete block gives the translation-invariant limit. The finite Gibbs identities pass to the KMS condition by the complex-time convergence in Appendix~D.1. More explicitly, for local $X,Y$ the strip functions $\rho_I(Y\alpha_z^I(X))$ converge on compact subsets including both edges, with boundary values related by trace cyclicity. Their bound $\|X\|\|Y\|$ throughout the strip follows from the boundary bounds and the three-lines inequality. Approximation in norm then gives the strip condition on $\mathcal A$.

We prove (D.5) first in finite volume. Take $A$ to the left of $B$ and two disjoint windows in the separating gap, each of length $\lfloor g/3\rfloor$, one at each end of the gap. Small $g$ is covered by Cauchy--Schwarz. A window is successful if it contains an internal block boundary. For failure on a window of length $h$ with exterior lengths $l,r$, the unnormalized part of $G_N$ from the corresponding compositions is bounded in positive order by
\[
 C_\beta\,G_l\otimes B_h\otimes G_r .
\]
Indeed, insert any missing cuts at the two ends of the window. Each insertion costs at most $K_\beta/\delta$ by (D.11), and a resulting composition has at most four preimages. Summing the resulting terms proves the bound. Dividing by $Z_N$, using (D.12) and the bounds on $u$, bounds this substate by $C_\beta e^{-c_\beta h}\rho_l\otimes\widehat B_h\otimes\rho_r$. Thus its expectation of $A^\dagger B$ is bounded in modulus by $C_\beta e^{-c_\beta h}\|A\|_{2,\rho_N}\|B\|_{2,\rho_N}$ by Cauchy--Schwarz and (D.3). The same estimate holds on any subevent of failure by positive domination, and for either marginal with the other observable set to the identity.

On joint success specify the prefix composition through the first cut $i$ in the left window and the suffix composition from the last cut $j$ in the right window. The ratio of their joint probability to the product of their marginal probabilities is
\[
 \frac{u_{j-i}u_N}{u_{N-i}u_j}=1+O_\beta(e^{-c_\beta g})
\]
by (D.13), since the intervening composition is unrestricted. The expectations of $A^\dagger$ and $B$ depend only on the respective specified pieces and factorize given those pieces. The marginal sums of their absolute values weighted by the corresponding probabilities are bounded by the two GNS norms by Cauchy--Schwarz in each state and then in the mixture. Together with the failure estimates this gives (D.5). Taking the bulk limit proves its infinite-volume version.

For completeness, uniqueness follows by cutting both exterior bonds of an interval $I$ in any KMS state $\omega$. Let $V$ be minus those bonds, and write
$C(z)=e^{iz(H+V)}e^{-izH}$ for the norm limit of the finite relative factors. Their integral equations as in Appendix~D.1 give bounded inverses and uniform localization at the two cuts on compact time disks. Put $D=C(i\beta/2)$ and $C=C(i\beta)$. Then
\[
 C=D\alpha_{i\beta}(D^\dagger),\qquad
 C\alpha_{i\beta}(X)=\alpha^{H+V}_{i\beta}(X)C
 \quad(X\in\mathcal A_I).
\]
These finite-matrix identities pass to the limit also for the translated relative factors. Indeed the equation for $C(z)$ in right multiplication is $C'(z)=iC(z)\alpha_z(V)$, so translating its iterated integrals by $\alpha_w$ just replaces $\alpha_z(V)$ by $\alpha_{z+w}(V)$, with norm convergence on compact disks. This also gives analyticity for the adjoints by complex conjugation of the argument.

The KMS identity $\omega(XY)=\omega(Y\alpha_{i\beta}(X))$ now gives
\[
 \omega_V(Y)=\frac{\omega(YC)}{\omega(C)}
            =\frac{\omega(D^\dagger YD)}{\omega(D^\dagger D)},\qquad
 \omega_V(XY)=\omega_V(Y\alpha^{H_I}_{i\beta}(X))
 \quad (X\in\mathcal A_I).
\]
Hence $\omega_V=\rho_I\otimes\zeta$ for some exterior state. In fact for any exterior observable, pairing it with the matrix units of an energy eigenbasis of $H_I$ gives zero off the diagonal by the diagonal projections, and diagonal entries in the ratios $e^{-\beta(E_i-E_j)}$ by the off-diagonal units. Recover $\omega(Y)=\omega_V(YC^{-1})/\omega_V(C^{-1})$, with denominator $1/\omega(C)$ bounded away from zero uniformly in $I$. For fixed local $Y$ in the bulk, truncate $C^{-1}$ to fixed neighborhoods of the two cuts. After applying $\zeta$ the truncation is a sum of products of left and right boundary matrices with uniformly bounded coefficients for fixed neighborhood size, by expansion in matrix units. Applying (D.5) first to the left factor against the other two observables, then to $Y$ against the right factor, and also to the two boundary factors, shows that the covariance with $Y$ tends to zero. Sending the truncation radius to infinity proves $\omega(Y)=\omega_\beta(Y)$. This argument includes the tracial case by continuity or directly by the matrix units.

In particular $0<\chi_\beta<\infty$. For the lower bound let $M_m=\sum_{y=1}^m S_y^z$. In each product of blocks its variance is a sum of block variances by rotation invariance, with a contribution $1/4$ from each singleton. Thus $\rho_m(M_m^2)\ge\mathbb E_m N_1/4\ge c_\beta m$ for large $m$ by (D.8). Since $[H_m,M_m]=0$, this is also the open-chain squared KMB norm. Apply (D.4) after cutting the two exterior bonds in larger finite chains. The KMB norm of $M_m$ in the resulting product equals its open-chain norm by the trace formula. Taking the bulk limit at fixed $m$, then dividing by $m$ and sending $m$ to infinity, proves strict positivity. Finiteness follows from the summability established using (D.5).

The decomposition (D.7) is an open-chain identity. Reflection of a complete block takes a left fragment to a right fragment, so the symmetry assumption on a fragment alone would require a separate argument. Whenever an estimate requires whole blocks on an interval of the infinite chain, we shall cut out that interval by (D.3) before applying (D.7).

\subsection{Universal auxiliary rank-transfer detailed balance and the thermal $s^2$ absorption scale}

Equip $\operatorname{End}(V_s)$ with the normalized Hilbert--Schmidt product. The adjoint rotation representation decomposes without multiplicities,
\[
 \operatorname{End}(V_s)=\bigoplus_{\ell=0}^{2s}\mathcal H_\ell,\qquad
 d_\ell=\dim\mathcal H_\ell=2\ell+1,\qquad w_\ell=\ell(\ell+1).
\]
Write $P_\ell$ for the orthogonal projectors, $P_0 X=I_s\tau_s(X)$ and $P_{>0}=1-P_0$. A block of $m$ fresh physical sites with state $\rho$ gives an embedding and a partial expectation,
\[
 \Gamma_m X=U_{[1,m]}^\dagger(X\otimes I)U_{[1,m]},\qquad
 R_\rho X=(\mathrm{id}\otimes\rho)\Gamma_m X .
\]
The rank transition probabilities below describe squared norms before this physical expectation is taken. Sites in a word will be numbered in order of encounter, from $m$ down to $1$ for this conjugation.

\textbf{Lemma~D.2 (common detailed balance).} Let $\rho$ be any physical block state invariant under simultaneous rotations, spatial reflection and spin time reversal. It may be singular. There is a stochastic matrix $P^\rho$ with absorbing state $0$ such that for every spectator Hilbert space $\mathcal K$ and every $X\in\operatorname{End}(V_s)\otimes\mathcal K$,
\[
 \|(P_k\otimes 1)(\Gamma_m\otimes 1_{\mathcal K})X\|^2
   =\sum_{\ell=0}^{2s}P^\rho_{\ell k}
                 \|(P_\ell\otimes 1_{\mathcal K})X\|^2 .            \tag{D.15}
\]
The output norm uses $\tau_s\otimes\rho$ tensored with the spectator inner product. For all positive ranks,
\[
 \quad \pi_\ell P^\rho_{\ell k}=\pi_k P^\rho_{k\ell},
 \qquad \pi_\ell=\frac{2\ell+1}{\ell^2(\ell+1)^2} .\quad           \tag{D.16}
\]
In particular the positive-rank restriction $P^\rho_+$ is a self-adjoint contraction on $\ell^2(\pi)$.

\textbf{Proof.} With the indicated input and output metrics the form
$Q_k=\Gamma_m^\dagger(P_k\otimes 1)\Gamma_m$ is positive and intertwines rotations. For a singular state one first passes to the quotient by the null space. Schur's lemma gives $Q_k=\sum_\ell P^\rho_{\ell k}P_\ell$ with nonnegative coefficients. This gives zero cross terms between distinct input ranks at every fixed output rank. Tensoring this identity with $1_{\mathcal K}$ proves (D.15), even when the auxiliary input is entangled with the spectator. The auxiliary marginal of $U_{[1,m]}(I_s/(2s+1)\otimes\rho)U_{[1,m]}^\dagger$ is rotation invariant and hence $I_s/(2s+1)$. Consequently $\|\Gamma_m X\|^2=\tau_s(X^\dagger X)$ and every row sums to one. Because conjugation fixes the identity, $0$ is absorbing. The spectator in (D.15) is independent of the fresh physical state. A correlated physical spectator will be separated by a fixed number of cuts in Theorem~D.3.

For the reversal calculation let $D_a=L_{T^a}-R_{T^a}$, $C_a=L_{T^a}+R_{T^a}$ and $D^2=\sum_aD_a^2$. Thus $D^2P_\ell=w_\ell P_\ell$. In the expansion
\[
 F(X\otimes I)F=M_0X\otimes I+\sum_{a=1}^3 M_aX\otimes\sigma^a
\]
one has
\[
 M_0=1-\frac{D^2}{2q^2},\qquad
 M_a=q^{-2}\left(\frac12 C_a-\frac14[D^2,C_a]\right).             \tag{D.17}
\]
Indeed $D^2X=2c_s X-2\sum_b T^bXT^b$ and
$[D^2,C_a]X=-4i\sum_{b,c}\epsilon_{abc}T^bXT^c$, which give the scalar and vector coefficients by the Pauli product rule.

The $C_a$ form a vector under $D$, so spin addition allows $k=\ell,\ell\pm1$. The diagonal block for $\ell>0$ would be a multiple of the vector $P_\ell D_a P_\ell$, since the spin-one summand of $\operatorname{End}(\mathcal H_\ell)$ has multiplicity one. The identity $\sum_a D_a C_a=0$ forces this multiple to vanish. For $\ell=0$ there is no diagonal vector. Each $C_a$ is self-adjoint. From (D.17) its coefficients in $M_a$ on $\ell\to\ell-1$ and $\ell-1\to\ell$ are $(\ell+1)/(2q^2)$ and $-(\ell-1)/(2q^2)$, respectively. Hence, between positive ranks,
\[
 w_k P_k M_a P_\ell=-w_\ell(P_\ell M_aP_k)^\dagger
 \quad(a=1,2,3).
\]
For $M_0$ the sign is positive. Set $\sigma^0=I$, let $\Sigma_{\mathbf a}$ be a Pauli word in encounter order, $M_{\mathbf a}=M_{a_m}\cdots M_{a_1}$, $\overleftarrow{\mathbf a}$ its reversed index sequence and $|\mathbf a|$ the number of nonzero letters. Inserting the rank resolution between successive factors, paths between positive endpoints cannot visit zero since $M_aP_0=0$ for $a\ne0$. Thus
\[
 P_kM_{\mathbf a}P_\ell
 =(-1)^{|\mathbf a|}\frac{w_\ell}{w_k}
       (P_\ell M_{\overleftarrow{\mathbf a}}P_k)^\dagger .         \tag{D.18}
\]

The physical Gram matrix $G_{\mathbf a\mathbf b}=\operatorname{Tr}(\rho\Sigma_{\mathbf a}\Sigma_{\mathbf b})$ obeys
\[
 G_{\overleftarrow{\mathbf a}\,\overleftarrow{\mathbf b}}
   =G_{\mathbf a\mathbf b},\qquad
 \overline{G_{\mathbf a\mathbf b}}
   =(-1)^{|\mathbf a|+|\mathbf b|}G_{\mathbf a\mathbf b}.
\]
The first identity is reflection invariance. The second uses antiunitarity and reversal of every spin under time reversal. Every contributing word from $\ell$ to $k$ has $|\mathbf a|\equiv k-\ell\pmod2$, since only nonzero letters change rank and each changes it by one. The relevant Gram entries therefore form a real symmetric matrix. Taking the trace of $Q_k$ on the input rank gives
\[
 d_\ell P^\rho_{\ell k}
 =\sum_{\mathbf a,\mathbf b}G_{\mathbf a\mathbf b}
 \operatorname{Tr}_{\mathcal H_\ell}
 \big[(P_kM_{\mathbf a}P_\ell)^\dagger(P_kM_{\mathbf b}P_\ell)\big].
\]
Substitution of (D.18) cancels the signs. Moving the rectangular factors cyclically changes the trace to one on $\mathcal H_k$ with the two reversed words interchanged. The Gram identities then give $d_\ell P^\rho_{\ell k}=(w_\ell/w_k)^2 d_kP^\rho_{k\ell}$, proving (D.16).

The row sums of $P^\rho_+$ are at most one. Therefore
\[
 \sum_{\ell>0}\pi_\ell |(P^\rho_+f)_\ell|^2
 \le \sum_{\ell,k>0}\pi_\ell P^\rho_{\ell k}|f_k|^2
 =\sum_{k>0}\pi_k(1-P^\rho_{k0})|f_k|^2\le\|f\|_\pi^2 .
\]
This also states precisely the stationarity property of the weights. Restoring the lost mass $P^\rho_{\ell0}$ to the diagonal makes $\pi$ stationary on the positive ranks. For the absorbing evolution the displayed inequality suffices. $\square$

\textbf{Two strict estimates.} By covariance $R_\rho P_\ell=\lambda_\ell^\rho P_\ell$, with real $\lambda_\ell^\rho$ since adjoints preserve each rank and $R_\rho$ preserves adjoints. Physical expectation is a contraction after the isometric embedding, so $|\lambda_\ell^\rho|\le1$. For the one-site trace the eigenvalue is
$\lambda_\ell=1-w_\ell/(2q^2)$ by (D.17), and for $m$ independent tracial sites it is $\lambda_\ell^m$. If $\rho$ is faithful, subtracting the tracial component of weight $\epsilon=2^m\lambda_{\min}(\rho)$ leaves a positive rotation-invariant remainder. For $1\le\ell\le 2q-1$,
\[
 1-|\lambda_\ell^\rho|
 \ge\epsilon(1-|\lambda_\ell|^m)
 \ge\epsilon\frac{\min\{w_\ell,4q^2-w_\ell\}}{2q^2}
 \ge\frac{\epsilon\ell}{2q^2}.
\]
For the open Gibbs state (D.3) gives $\rho_m\ge a_\beta((I_2/2)\otimes\rho_{m-1})$ for $m\ge2$. The partial expectation for this product is a composition of two covariant channels, whose eigenvalue in modulus is at most $|\lambda_\ell|$. The normalized remainder, when nonzero, is again rotation invariant. Consequently
\[
 1-|\lambda_\ell^{\rho_m}|\ge\frac{a_\beta\ell}{2q^2}
 \quad(1\le\ell\le2s,\ m\ge1),                                    \tag{D.19}
\]
with $a_\beta\le1$ and with the single-site case included directly. This gap concerns $R_{\rho_m}$. The different ranks of $P^\rho_+$ are coupled.

For a singleton, rotation invariance fixes its state to be tracial. Write $P$ for its rank transition matrix and $p_\ell^\pm=P_{\ell,\ell\pm1}$. The diagonal probability is $\lambda_\ell^2$. To compute the other entries, define $u_\ell^\pm$ by
$\sum_a\|P_{\ell\pm1} C_a X_\ell\|^2=u_\ell^\pm\|X_\ell\|^2$ for $X_\ell\in\mathcal H_\ell$, with absent ranks contributing zero. Schur's lemma applies as before. Since $\sum C_a^2=4c_s-D^2$ and $C_a^\dagger=C_a$,
\[
 u_\ell^-+u_\ell^+=4c_s-w_\ell,\qquad
 d_\ell u_\ell^+=d_{\ell+1}u_{\ell+1}^- .
\]
Starting from $u_0^-=0$, substitution into these recursions gives
$u_\ell^-=\ell(4q^2-\ell^2)/(2\ell+1)$ and
$u_\ell^+=(\ell+1)(4q^2-(\ell+1)^2)/(2\ell+1)$.
The coefficients in (D.17) and Pauli orthogonality now give
\[
 p_\ell^-=\frac{\ell(\ell+1)^2(4q^2-\ell^2)}{4q^4(2\ell+1)},
 \qquad
 p_\ell^+=\frac{\ell^2(\ell+1)(4q^2-(\ell+1)^2)}{4q^4(2\ell+1)} .
                                                                    \tag{D.20}
\]
Thus
\[
 p_\ell^--p_\ell^+
 =\frac{\ell(\ell+1)(4q^2+\ell(\ell+1))}{4q^4(2\ell+1)}
 \ge\frac{\ell}{2q^2}.
\]
For $v_\ell=\ell$ this means $P_+v\le(1-1/(2q^2))v$. Conjugation by the diagonal matrix of $v$ bounds the maximum absolute row sum and hence the spectral radius by this factor. Self-adjointness in $\ell^2(\pi)$ gives
\[
 \ \|P_+\|_{\ell^2(\pi)\to\ell^2(\pi)}\le 1-\frac1{2q^2}.\  \tag{D.21}
\]

Neither a nonnegative spectrum nor a downward drift on general blocks enters the argument. Indeed, for $s=1$ the singleton matrix on positive ranks is
$\left(\begin{smallmatrix}25/81&40/243\\8/9&1/9\end{smallmatrix}\right)$, of negative determinant. For an example of reversed drift take $s=3/2$ and two physical sites in the Gibbs state. The singlet and triplet energies $-3/4,1/4$ give
$c=\rho_2(\sigma_1^a\sigma_2^a)=(1-e^\beta)/(3+e^\beta)$. From rank one, the paths ending at zero or two have one nonzero letter, in either position. Their two coefficients are in the ratios $1:\lambda_1$ and $\lambda_2:\lambda_1$, respectively, with cross term weighted by $c$. The path to three has two successive raising steps. Its physical coefficients transform as spin two, since coupling input spin one to output spin three requires at least spin two and two letters carry at most spin two. Such operators annihilate the physical singlet by spin addition. Their squared norms are therefore multiplied relative to the trace by the triplet density ratio $1+c$. Using (D.20) yields
\[
 P^{\rho_2}_{10}=\frac5{16}\left(\frac{25}{16}+\frac32c\right),
 \qquad P^{\rho_2}_{12}=\frac{5+3c}{64},\qquad
 P^{\rho_2}_{13}=\frac{21}{640}(1+c).
\]
At $\beta=\log125$ the downward drift $P^{\rho_2}_{10}-P^{\rho_2}_{12}-2P^{\rho_2}_{13}$ is $-3/5120$.

\textbf{Theorem~D.3 (thermal absorption).} Write $P^{\beta,m}=P^{\rho_m}$. Uniformly in $s,m$ and the initial positive rank $\ell$,
\[
 \sum_{k>0}P^{\beta,m}_{\ell k}
 \le C_\beta(\ell+1)^{3/2}e^{-c_\beta m/q_s^2}.                    \tag{D.22}
\]
For arbitrary input with an independent spectator and for pure rank-one input, respectively,
\[
 \ \|P_{>0}\Gamma_m X\|_{2,\beta}
 \le C_\beta(s+1)^{3/4}e^{-c_\beta m/q_s^2}\|X\|_2,\               \tag{D.23}
\]
\[
 \ \|P_{>0}\Gamma_m X_1\|_{2,\beta}
 \le C_\beta e^{-c_\beta m/q_s^2}\|X_1\|_2,\qquad P_1X_1=X_1.\     \tag{D.24}
\]
Here the output includes the open Gibbs state and the input and output both include the auxiliary trace and the spectator. For a physical spectator correlated with the fresh interval in an open or infinite Gibbs chain, the same bounds hold with the actual input and output Gibbs norms. The length for absorption of a fixed fraction from rank one is $\Theta_\beta(s^2)$, with constants also depending on that fraction.

\textbf{Proof.} Condition on a composition in (D.7). Its blocks are independent. At each step (D.15) applies with all previously visited sites included in the spectator. Hence the vector of squared rank norms evolves exactly by multiplication of row vectors by the successive transition matrices in encounter order. The norm of the product on positive ranks is at most
\[
 \left\|\prod_{j=1}^r P^{\widehat B_{m_j}}_+\right\|_{\ell^2(\pi)}
 \le (1-1/(2q^2))^{N_1}\le e^{-N_1/(2q^2)}
\]
by Lemma~D.2 and (D.21), without any commutation assumption. Since
$\pi_\ell=\ell^{-2}-(\ell+1)^{-2}$, one has $\|\mathbf1\|_\pi^2=1-(2s+1)^{-2}\le1$. Evaluation at $\ell$ has norm $\pi_\ell^{-1/2}$. Applying the product to $\mathbf1$ therefore bounds survival at $\ell$ by $C(\ell+1)^{3/2}e^{-N_1/(2q^2)}$. Average over compositions, using survival at most one on the exceptional event in (D.8). The squared output norm is linear in the physical density, which proves (D.22). Applying (D.15) and taking square roots proves (D.23)--(D.24), with a possible decrease of $c_\beta$.

To separate a correlated spectator, delete the one or two physical bonds at the boundary of the entire fresh interval. Compare the output quadratic form to the cut state by (D.3), apply the product estimate, and use the reverse comparison for the input. These are fixed costs even for arbitrarily long spectators, also after the bulk limit. No comparison is made at the individual renewal points.

For sharpness put $M_m^a=\sum_{x=1}^m S_x^a$. Since $[U_{[1,m]},T^a+M_m^a]=0$,
\[
 \Gamma_m T^a-T^a=M_m^a-\phi_{[1,m]}(M_m^a).
\]
The spins are centered, so summing (D.5) gives $\|M_m^a\|_{2,\rho_m}^2\le C_\beta m$. The open-row comparison following (D.6) bounds the norm of the difference by $C_\beta\sqrt m$. Projecting onto rank zero, using $P_0T^a=0$ and $\tau_s((T^a)^2)=c_s/3$, yields
\[
 P^{\beta,m}_{10}\le C_\beta m/[s(s+1)] .                          \tag{D.25}
\]
This excludes fixed fractional absorption at $m=o(s^2)$, and (D.24) gives the matching upper length since $q_s^2\asymp s^2$. $\square$

The polynomial prefactor in (D.23) records a real distinction between initial ranks. At $\beta=0$ let $L_n$ be the rank chain with one-step matrix $P$ and $f(\ell)=\log(1+\ell)$. By (D.20),
$p_\ell^-+p_\ell^+\le C\ell^2/q^2$ and $p_\ell^--p_\ell^+\le C\ell/q^2$. Taylor expansion with remainder bounded by $C/(1+\ell)^2$ per jump for $\ell\ge1$ gives $f-Pf\le C/q^2$, also true at zero. Starting at $2s$, telescope to obtain
\[
 \mathbb P_{2s}(L_m=0)\log(2s+1)
 \le\mathbb E_{2s}\big[f(2s)-f(L_m)\big]\le Cm/q^2.
\]
In particular a uniform bound of the form (D.24) for all ranks is impossible. For worst initial rank at infinite temperature the length for fixed fractional absorption is of order $s^2\log(2s+1)$ by (D.22) and this lower bound.

\subsection{Exact thermal unitarity, commutativity and the primitive norm}

\textbf{Theorem~D.4.} As $a\to-\infty$ and $b\to+\infty$, the maps $t_{s,[a,b]}$ converge strongly on the Gibbs GNS and KMB spaces to a unitary $\mathcal T_s$. The reversed rows converge to its inverse $\mathcal S_s$. The limits preserve the state, commute with translations and dynamics, and satisfy
\[
 [\mathcal T_s,\mathcal T_t]=0,\qquad
 \mathcal T_s\mathcal L=\mathcal L\mathcal T_s
 \quad\text{on }\operatorname{Dom}\mathcal L .
\]
They induce commuting unitaries with the same properties on the two extensive spaces.

\textbf{Proof.} We first work on the spaces of single observables. All estimates involving the auxiliary trace use the identity embedding of physical observables.

\textit{Uniform bounds and the strong limit.} Enclose the row interval $I$ and any physical spectator in a larger finite chain. Cut the exterior bonds of $I$, apply the defect comparison on $I$ and restore the cuts. More precisely, after cutting, tensor each of the two defect densities with the same exterior density. Conjugation still interchanges those two densities, and (D.3)--(D.4) apply to the entire tensor product. This argument controls KMB even when the input involves both sides of a cut. Passing to the infinite-volume forms on local inputs gives, in either geometry $\nu$,
\[
 \|\phi_I^{\pm1}Z\|_{\tau_s\otimes\nu}
 \le C_\beta e^{C_\beta/q}\|Z\|_{\tau_s\otimes\nu},\qquad
 \sup_I\big(\|t_{s,I}\|_{\nu\to\nu}+\|\tau_s\phi_I^{-1}\|_{\nu\to\nu}\big)
 \le C'_\beta .                                                    \tag{D.26}
\]
In the second inequality both maps act on physical inputs. It follows from the projection property of the auxiliary trace. The bounds hold on the scalar quotient as the maps fix the identity. A finite traced row can strictly decrease norms. For instance, at $s=1/2$ each $F_x$ swaps the physical and auxiliary spins, and $t_{s,I}(S_a^z)=0$.

Fix a physical $X$ supported on $[l,h]$, $b\ge h$, $d=l-r$, $r\ge0$. The factors to the right of $h$ cancel. Write
\[
 \phi_{[d,b]}X=I_s\otimes x_d+Y_d,\qquad
 x_d=t_{s,[d,b]}X,\qquad \tau_sY_d=0 .
\]
After crossing $[l,h]$ the full output has GNS norm bounded by (D.26). The next $r$ sites are fresh. Applying (D.23) with the fixed exterior cuts gives
\[
 \|Y_d\|_{2,\tau_s\otimes\omega_\beta}
 \le C_\beta(s+1)^{3/4} e^{-c_\beta r/q^2}\|X\|_{2,\beta}.
\]
For $a<d$ the part $I_s\otimes x_d$ is unchanged by the extension, so
\[
 \phi_{[a,b]}X-I_s\otimes x_d=\phi_{[a,d-1]}Y_d .
\]
It is important here that (D.26) applies to the extension interval with its spectator. It gives
\[
 \sup_{a\le d,\ b\ge h}\|\phi_{[a,b]}X-I_s\otimes x_d\|_{2,\tau_s\otimes\omega_\beta}
 \le C_\beta(s+1)^{3/4} e^{-c_\beta r/q^2}\|X\|_{2,\beta}.           \tag{D.27}
\]
This bound proves the Cauchy property of the traced rows and convergence of the untraced expressions to $I_s\otimes\mathcal T_sX$. Reflection reverses the ordered product and gives the corresponding limit $I_s\otimes\mathcal S_sX$ for $\phi_I^{-1}$. Translation and rotation covariance follow by moving the endpoints and by simultaneous rotation of physical and auxiliary spins. These are Hilbert space limits. No convergence in the norm of $\mathcal A$ is required.

\textit{Gibbs isometry and the adjoint.} The exact intertwining (D.6) implies the finite identities
\[
 \langle\phi_I A,\phi_I B\rangle_{\rho_L}
     =\langle A,B\rangle_{\rho_R},\qquad
 \langle A,\phi_I B\rangle_{\rho_L}
     =\langle\phi_I^{-1} A,B\rangle_{\rho_R}.                      \tag{D.28}
\]
For fixed local physical $O$, both endpoint states converge on $O$ to $\omega_\beta(O)$. Indeed, write $\rho_0$ for the product of the auxiliary trace and $\rho_I$, and $D_L=e^{-\beta H_L}e^{\beta H_I}$. Then
$\rho_L(O)=\rho_0(OD_L)/\rho_0(D_L)$ by cyclicity. The denominator is a partition function ratio bounded below by $e^{-|\beta|/(2q)}$ by differentiation in the coupling. Truncate $D_L$ near the left end by the relative factor estimate, take the auxiliary trace there and use (D.5) to factor its expectation from that of $O$. Taking the bulk limit and then increasing the truncation radius proves the assertion. The right endpoint is identical after reflection.

For fixed local $A,B$ first replace each forward output in (D.28) by its physical truncation $x_d$, and each reversed output by its reflected truncation, with fixed propagation distance $r$. The errors in the defect GNS norms are bounded by the right side of (D.27) times a fixed constant. Indeed, the entire error is supported within $I$ and the auxiliary space. Compare the defect state to $\tau_s\otimes\rho_I$ and then to the restriction of $\tau_s\otimes\omega_\beta$ by two exterior cuts. Cauchy--Schwarz bounds the errors in the pairings, since the other factors have uniformly bounded norms. Send both endpoints to infinity with $r$ fixed, using the local defect limit, and only then let $r\to\infty$. This gives
\[
 \langle\mathcal T_s A,\mathcal T_s B\rangle_\beta=\langle A,B\rangle_\beta,
 \qquad
 \langle A,\mathcal T_s B\rangle_\beta=\langle\mathcal S_s A,B\rangle_\beta .
                                                                    \tag{D.29}
\]
The reversed isometry follows by interchanging the endpoints and reversing the conjugation. Density and (D.26) extend the strong limits to the whole GNS space. Both directions are isometries and each is the adjoint of the other. Hence $\mathcal T_s^\dagger=\mathcal S_s=\mathcal T_s^{-1}$. Taking $A=I$ gives $\omega_\beta(\mathcal T_s B)=\omega_\beta(B)$.

\textit{KMB isometry and the adjoint.} Functional calculus of the defect densities gives exactly
\[
 (\phi_I A,\phi_I B)^K_{\rho_L}=(A,B)^K_{\rho_R},                 \tag{D.30}
\]
\[
 (A,\phi_I B)^K_{\rho_L}=(\phi_I^{-1}A,B)^K_{\rho_R}.             \tag{D.31}
\]
These also hold with each factor centered in its own state, since the means transform by the same conjugation. Two continuity statements are needed.

First, for any faithful finite density and any $Z$,
\[
 \ \|Z\|_{\rho,K}^2\le
 \tfrac12\big(\|Z\|_{2,\rho}^2+\|Z^\dagger\|_{2,\rho}^2\big).\    \tag{D.32}
\]
In a density eigenbasis the weight of a squared entry is the integral of $p_i^u p_j^{1-u}$, bounded by $(p_i+p_j)/2$ by weighted arithmetic--geometric mean. This proves (D.32), also in the infinite-volume local limit. For $Z=\phi_I X-I_s\otimes x_d$, the adjoint $Z^\dagger$ is exactly the same truncation error for $X^\dagger$. Apply (D.27) and the fixed-cut comparison separately to $X$ and $X^\dagger$. The KMB errors thus tend to zero uniformly in the endpoints, both in the defect norms and in the infinite product norm. The argument applies to reversed rows as well. In particular it proves KMB convergence for arbitrary complex local inputs.

Second, for fixed physical local $A,B$,
\[
 \lim_{a\to-\infty,\ b\to\infty}(A,B)^K_{\rho_L}
 =\langle A,B\rangle_{\beta,{\rm KMB}}
 =\lim_{a\to-\infty,\ b\to\infty}(A,B)^K_{\rho_R}.                 \tag{D.33}
\]
In the left-hand integrand the evolved factor is
$e^{u\beta H_L}A^\dagger e^{-u\beta H_L}$. Truncation to a fixed neighborhood of $A$ is uniform for $0\le u\le1$ by the complex-time expansion. Once the endpoint leaves this neighborhood its defect is absent from the truncated evolution. Apply the physical local defect limit to the product with $B$ and integrate, using the uniform norm bound on the disk. Increasing the neighborhood proves (D.33) for the left defect and the same argument works for the right. Convergence of the means proves the centered version.

Apply (D.32) to remove the output tails in (D.30)--(D.31), then (D.33) at fixed truncation, and finally remove the truncation. This proves
\[
 \langle\mathcal T_s A,\mathcal T_s B\rangle_{\beta,{\rm KMB}}
 =\langle A,B\rangle_{\beta,{\rm KMB}},\qquad
 \mathcal T_s^{\dagger,{\rm KMB}}=\mathcal S_s .
\]
The reverse isometry and (D.26) give a unitary strong limit on the full KMB space and its centered quotient. In both geometries the forward and reverse maps are defined by the same sequences of local physical representatives.

\textit{Exchange of two rows.} Use separate auxiliary spaces of spins $s,t$ and let $\Pi_j$ project onto total auxiliary spin $j$. The self-adjoint unitary
\[
 \mathscr R_{s,t}=\sum_{j=|s-t|}^{s+t}(-1)^{s+t-j}\Pi_j
\]
obeys
\[
 \mathscr R_{s,t} F_{s,x}F_{t,x}\mathscr R_{s,t}=F_{t,x}F_{s,x}.
                                                                    \tag{D.34}
\]
Indeed after multiplication by $q_s q_t$ the product has scalar part $1/4+\mathbf T_s\cdot\mathbf T_t$ and vector coefficient $(\mathbf T_s+\mathbf T_t)/2+i\mathbf T_s\times\mathbf T_t$ against $\boldsymbol\sigma_x$. Only the cross product changes sign under exchange. Writing $\mathbf K=\mathbf T_s+\mathbf T_t$, we have
$2i(\mathbf T_s\times\mathbf T_t)^a=[\mathbf K^2,T_s^a]$.
Its diagonal blocks vanish, and spin addition for the vector $T_s^a$ leaves only adjacent spins off the diagonal. The signs of $\mathscr R_{s,t}$ on those blocks are opposite. This proves (D.34).

Factors at distinct sites with distinct auxiliary labels commute. Pair them site by site in $U_{s,I}U_{t,I}$ and apply (D.34) to exchange the rows. The two outer $\mathscr R_{s,t}$ disappear under the joint auxiliary trace, giving $t_{s,I}t_{t,I}=t_{t,I}t_{s,I}$. For common exhausting intervals $I_n$ and either single-observable norm,
\[
 \begin{aligned}
 \|(t_{s,I_n}t_{t,I_n}-\mathcal T_s\mathcal T_t)X\|
 &\le C'_\beta\|(t_{t,I_n}-\mathcal T_t)X\|\\
 &\quad+\|(t_{s,I_n}-\mathcal T_s)\mathcal T_tX\|\longrightarrow0 .
 \end{aligned}
\]
The first term uses (D.26) and the second uses strong convergence on the completed space. Interchanging $s,t$ proves commutativity.

\textit{Local estimates for the generator and the extensive spaces.} For a centered observable $v$ define
\[
 \mathfrak N_\nu(v)=\sup_{\substack{a\ne0\\a\ \text{finitely supported}}}
 \frac{\|\sum_x a_x\theta_xv\|_\nu}{\|a\|_{\ell^2}} .
\]
In particular $\mathfrak N_\beta$ uses $\|\cdot\|_{2,\beta}$ and $\mathfrak N_0=\mathfrak N$. For centered $X$ supported in an interval of length $d$, (D.5) and Cauchy--Schwarz for overlapping translates give
\[
 \mathfrak N_\beta(X)^2
 \le\sum_j|\langle X,\theta_jX\rangle_\beta|
 \le C_\beta(d+1)\|X\|_{2,\beta}^2 .                              \tag{D.35}
\]
The first inequality follows by summing with $\sum_x|a_x a_{x+j}|\le\|a\|_{\ell^2}^2$. Left multiplication by a bond has norm at most $\|h_x\|$. Right multiplication has norm at most $C_\beta$ uniformly in $x$. In finite volume,
\[
 \|Xh_x\|_{2,\rho_I}
 =\|X\rho_I^{1/2}(\rho_I^{-1/2}h_x\rho_I^{1/2})\|_{\rm HS}
 \le C_\beta\|X\|_{2,\rho_I},
\]
where the last factor is bounded by the complex-time estimate, and the local limit proves the assertion. Hence $\|\mathcal LX\|_{2,\beta}\le C_\beta(d+1)\|X\|_{2,\beta}$. This derivative is centered by invariance, with support length at most $d+2$, so
\[
 \mathfrak N_\beta(\mathcal LX)\le C_\beta(d+2)^{3/2}\|X\|_{2,\beta}.
                                                                    \tag{D.36}
\]
For KMB, applying (D.32) to the whole sum of translates gives
\[
 \mathfrak N_{\beta,{\rm KMB}}(X)^2\le
 \tfrac12\big(\mathfrak N_\beta(X)^2+\mathfrak N_\beta(X^\dagger)^2\big).
                                                                    \tag{D.37}
\]
Taking the adjoint conjugates the coefficients and preserves their $\ell^2$ norm. This estimate applies also to $\mathcal LX$ because $\mathcal L$ preserves adjoints.

We detail the passage to extensive classes. For centered local approximants whose successive differences have support length $O(r+1)$ and exponentially decreasing GNS norms for both the difference and its adjoint, (D.35)--(D.37) give summability of the differences and of their derivatives in both momentum norms. In particular the limits exist in the extensive norms, since for finite $N$,
\[
 \left\|N^{-1/2}\sum_{x=1}^N\theta_x v\right\|_\nu\le\mathfrak N_\nu(v).
\]
More generally the extensive norm of any such momentum-norm limit equals the limit of these normalized sum norms. This follows by uniform approximation in $N$, and shows independence of the chosen representatives. Scalar parts of all local approximants are removed before applying these statements. Centering is contractive and the scalar parts of any convergent sequence converge to its mean.

Both infinite rows preserve $\mathfrak N_\nu$ exactly by single-observable unitarity and translation covariance. The centered approximants in (D.27) have the required summable differences for $X$ and $X^\dagger$, as do their reflections. Thus they represent extensive classes, and the normalized sums give
\[
 \|\mathcal T_s X\|_{*,\nu}=\|X\|_{*,\nu},\qquad
 \mathfrak N_\nu(\mathcal T_s X)=\mathfrak N_\nu(X)                 \tag{D.38}
\]
for centered local $X$, and likewise for $\mathcal S_s$. The first equality descends to the null-space quotient. To compose two induced maps, approximate the first output in momentum norm by its centered local truncations. The second map preserves that norm on the difference by its single-observable unitarity. Thus the composition represents the composition on single observables, and inversion and commutation pass to the extensive completions by density.

A row at fixed spatial endpoints may depend on the chosen representative of an extensive class. Uniformly bounded strong approximants on the quotient can be obtained as follows. Project orthogonally onto the finite-dimensional classes represented on $[-n,n]$, and choose a linear section of this quotient into centered local representatives. On that finite-dimensional subspace the traced row applied to the section, followed by passage to the class, converges in operator norm to the induced map by (D.27) and (D.35)--(D.37) on a basis. Choose an interval containing $[-n,n]$ with both margins at least $n$ and error at most $1/n$. Composing with the projection gives norm at most $1+1/n$. The projections converge strongly to the identity by local density, proving the asserted strong approximation. Intervals can be chosen in common for any fixed finite list of rows.

\textit{Dynamics and the exterior bonds.} The dynamics is unitary in each single-observable geometry by finite-volume Gibbs invariance and the local limits. To see explicitly that the finite evolutions represent $\alpha_t X$ in these limits, the complex-time expansion approximates them uniformly by a fixed local evolution, and (D.32) controls KMB errors by the operator norm. The real-time dynamics commutes with spatial translations. It therefore preserves both momentum norms. Its local approximants have summable tails as above, so the same normalized sum argument gives a unitary group on each extensive completion. On local inputs the series for $\alpha_t X$ converges with one derivative in all four spaces, uniformly on compact time intervals. Indeed, the term of order $n$ has support length at most $d+2n$, and (D.35)--(D.37) cost at most a polynomial in $n$ times the operator norm. This polynomial is absorbed by the absolute commutator series on a larger disk. Thus the groups are strongly continuous by density, with closed generators agreeing on local inputs with $\mathcal L$.

Put $\mathcal L_I=i[H_I,\cdot]$. Equation (D.6) gives
\[
 \mathcal L_I\phi_I(X)=\phi_I(\mathcal L_I X)
 -\frac{i}{2q}[F_a,\phi_I(X)]+\frac{i}{2q}\phi_I([F_b,X]).          \tag{D.39}
\]
Take $a,b$ outside the support of a local physical $X$, with a margin of at least two sites. The last term vanishes. Writing $\phi_I(X)=F_a C F_a$ with $C=\phi_{[a+1,b]}X$, the left commutator equals $[C,F_a]$. Its auxiliary trace vanishes, since $C$ is independent of physical site $a$ and each auxiliary matrix $T^\alpha$ can be cycled under the partial trace. Set $x_a=t_{s,[a,b]}X$. Its support is contained in $[a,h]$ if the input is supported on $[l,h]$, by cancellation of all factors to the right of $h$. The exterior bond $h_b$ therefore commutes with it, while the other exterior bond gives the exact formula
\[
 \mathcal L x_a=t_{s,[a,b]}(\mathcal LX)
              +i[h_{a-1},x_a-x_{a+1}].                           \tag{D.40}
\]
By the multiplication bounds and (D.27) the last term tends to zero exponentially as $a\to-\infty$ for fixed $s,X$. The same holds for its adjoint. Its support grows only linearly in $|a|$, so (D.35) and (D.37) give convergence to zero also after centering in the extensive spaces. Closedness of the generators gives $\mathcal L\mathcal T_s X=\mathcal T_s\mathcal LX$ for local $X$ in each space.

To extend the identity without a domain assumption on the scattered vector, iterate it on the local inputs $\mathcal L^n X$. In particular $\mathcal T_s X$ belongs to all the generator domains of powers, with $\mathcal L^n\mathcal T_s X=\mathcal T_s\mathcal L^n X$. The Taylor remainder for the unitary group on this vector is bounded after $n-1$ terms by $|t|^n\|\mathcal L^n X\|/n!$, which tends to zero by the preceding series bounds. Hence $\alpha_t\mathcal T_s X=\mathcal T_s\alpha_t X$. Density gives commutation on the entire spaces, and differentiation gives the generator identity on its full domain, also for the inverse. $\square$

\textbf{Proposition~D.5 (thermal magnetization primitive).} Define the physical truncations and their limit by
\[
 b_{s,x}^{z,[m]}=\tau_s\!\left(U_{[x-m+1,x]}^\dagger T^z U_{[x-m+1,x]}\right),
 \qquad b_{s,x}^z=\lim_{m\to\infty} b_{s,x}^{z,[m]} .
\]
The limit exists in the Gibbs and KMB spaces, is centered, and defines an extensive class $B_s^z$ in each geometry. We have
\[
 \quad \mathcal L b_{s,x}^z=\mathcal T_s j_x^z-j_x^z,\qquad
 \|B_s^z\|_{*,\beta,G}^2\le\mathfrak N_\beta(b_{s,0}^z)^2\le C_\beta s^4 .\quad
                                                                    \tag{D.41}
\]
The identity holds in both geometries and passes to the extensive classes. Since the primitive is self-adjoint, (D.37) gives
\[
 \|B_s^z\|_{*,\beta,K}^2\le\mathfrak N_{\beta,{\rm KMB}}(b_{s,0}^z)^2
 \le\mathfrak N_\beta(b_{s,0}^z)^2\le C_\beta s^4 .
\]

\textbf{Proof.} The three components transform as a vector, so every truncation is centered. They are self-adjoint. The input $T^z$ lies in rank one and has squared norm $c_s/3$. Apply (D.24) on the first $m$ sites and extend the row to the left as in (D.27), using (D.26) on the extension. This proves convergence and
\[
 \|b_{s,x}^z-b_{s,x}^{z,[m]}\|_{2,\beta}
 \le C_\beta s\,e^{-c_\beta m/q_s^2},\qquad
 \sup_m\|b_{s,x}^{z,[m]}\|_{2,\beta}+\|b_{s,x}^z\|_{2,\beta}
 \le C_\beta s .                                                   \tag{D.42}
\]
For the uniform size bound one can use the isometry of $\Gamma_m$ with $\rho_m$ and the two exterior cuts, followed by auxiliary projection. Equations (D.32), (D.35)--(D.37) give convergence of the successive differences in the single-observable and extensive norms, also after applying the generator, for every fixed $s$.

To identify the derivative put $I=[a,b]$ with $a\le x<b$, $M_{a,x}=\sum_{y=a}^x S_y^z$, and abbreviate $b^{(a)}=b_{s,x}^{z,[x-a+1]}$. Factors to the right of $x$ cancel on $M_{a,x}$. Conservation of $T^z+M_{a,x}$ under $U_{[a,x]}$ and $\tau_s(T^z)=0$ imply
\[
 b^{(a)}=M_{a,x}-t_{s,I}M_{a,x}.
\]
Here $\mathcal L_I M_{a,x}=-j_x^z$ by the open left boundary. In (D.39) the right defect commutes with $M_{a,x}$, and the left term again has zero auxiliary trace. In fact $C=\phi_{[a+1,b]}M_{a,x}$ now equals $S_a^z$ plus an operator independent of site $a$. The additional commutator contributes $[S_a^z,\tau_s F_a]=0$ since $\tau_s F_a=I/(2q)$. We obtain the finite and full identities
\[
 \begin{aligned}
 \mathcal L_I b^{(a)}&=t_{s,I}j_x^z-j_x^z,\\
 \mathcal L b^{(a)}&=t_{s,I}j_x^z-j_x^z+i[h_{a-1},b^{(a)}-b^{(a+1)}]
 \qquad (a<x).
 \end{aligned}                                                     \tag{D.43}
\]
The right exterior bond has disjoint support. The last term vanishes in the limit by (D.42), the local multiplication bounds and (D.35)--(D.37). For $b\ge x+1$ the traced current on the right is independent of further right extension. Taking the graph limit in (D.43) proves the identity in (D.41), in particular in $L^2(\mathcal A,\omega_\beta)$.

For the uniform bound let $d\ge2$ and truncate only the right observable at $m=\lfloor d/2\rfloor$. Its support $[d-m+1,d]$ is separated from $(-\infty,0]$ by at least $d/2$ sites. First approximate the left observable by a finite truncation of arbitrary length. Equation (D.5) bounds the resulting pairing uniformly in that length by $C_\beta s^2e^{-c_\beta d}$. Take the left limit, then bound the right truncation error by Cauchy--Schwarz and (D.42). Consequently
\[
 |\langle b_{s,0}^z,b_{s,d}^z\rangle_\beta|
 \le C_\beta s^2\big(e^{-c_\beta |d|}+e^{-c_\beta |d|/q_s^2}\big).
\]
The estimate extends to $|d|\le1$ by (D.42) and to negative $d$ by translation and conjugate symmetry. The pairing here defines the product expectation of the two limiting self-adjoint vectors. Summation and the coefficient estimate of (D.35) give
\[
 \mathfrak N_\beta(b_{s,0}^z)^2
 \le \sum_{d\in\mathbb Z}|\langle b_{s,0}^z,b_{s,d}^z\rangle_\beta|
 \le C_\beta s^2(1+q_s^2)\le C'_\beta s^4 .
\]
Normalized interval sums prove the extensive bound. By (D.37) and self-adjointness the KMB momentum norm has the same upper bound, and so does the extensive KMB norm.

At infinite temperature the calculation is exact. For $d\ge0$ take the two untraced rows starting at the same left endpoint $a$ and ending at $0$ and $d$. In their joint tracial pairing, tracing over $[1,d]$ replaces the second auxiliary input by $M_0^dT^z=(1-q_s^{-2})^dT^z$ by (D.17). The common conjugation on $[a,0]$ cancels under the trace. The non-scalar auxiliary remainders vanish as $a\to-\infty$ by (D.24), giving
\[
 \tau(b_{s,0}^z b_{s,d}^z)=\frac{c_s}{3}(1-q_s^{-2})^{|d|},
 \qquad
 \|B_s^z\|_{*,0}^2=\frac{c_s}{3}(2q_s^2-1).
\]
At $q_s=1$ the zeroth power is one. In particular $\|B_s^z\|_{*,0}^2\sim 2s^4/3$ as $s\to\infty$. $\square$

\section{All-Temperature KPZ Superdiffusion for Spin-$1/2$ XXX, II: Thermal Peeling, Quadratic Correction, and Proof of Theorem~\ref{thm:xxx-thermal}}
\label{app:gibbs-II}

For every fixed $\beta\in\mathbb R$ the zero-field isotropic chain satisfies
\[
 \displaystyle
 D_{\beta,\mathrm{XXX}}^{\rm raw}(\eta)=\eta^{-1/3+o(1)},\qquad
 \Sigma_{\beta,\mathrm{XXX}}^2(t)=t^{4/3+o(1)},\qquad
 z_{\rm MSD}(\beta)=\frac32.
 \tag{E.1}
\]
The time estimate holds at every sufficiently large time. We prove both exponents for the Kubo--Mori--Bogoliubov (KMB) form and the ordinary Gibbs (GNS) form, taking the real part of the latter correlation. The upper estimate comes from averaging commuting scattering transformations. The lower estimate uses the resulting approximate primitive twice, once at each end of an ordered pair of spins.

\subsection{Thermal multigroup compression and scale-by-scale peeling in $\omega_\beta$}

\subsubsection{Forms and conventions}

Write $S_x^\alpha=\sigma_x^\alpha/2$, $h_x=\mathbf S_x\cdot\mathbf S_{x+1}$, $H=H_1=\sum_x h_x$, $\mathcal L A=i[H,A]$, and $\mathbf j_x=\mathbf S_x\times\mathbf S_{x+1}$. Thus $\mathcal L\mathbf S_x=\mathbf j_{x-1}-\mathbf j_x$. We use open restrictions of $H$ and denote translation by $\theta_x$. For the Gibbs density matrix $\rho=e^{-\beta H}/\operatorname{Tr}e^{-\beta H}$ the two forms, conjugate linear in the first entry, are
\[
 \langle A,B\rangle_G=\operatorname{Tr}(\rho A^\dagger B),\qquad
 \langle A,B\rangle_K=\int_0^1
 \operatorname{Tr}(\rho^{1-u} A^\dagger\rho^u B)\,du .
 \tag{E.2}
\]
Use the same symbols in the bulk limit $\omega_\beta$, and write $\|A\|_{2,\beta}^2=\langle A,A\rangle_G$. A tilde denotes subtraction of the expectation. For $\natural=G,K$ set
\[
 ([A],[B])_{\natural,*}=\sum_{y\in\mathbb Z}
 \langle\widetilde A,\theta_y\widetilde B\rangle_\natural,\qquad
 \mathfrak N_\beta(v)=
 \sup_{0\ne a\in c_{00}(\mathbb Z)}
 \frac{\|\sum_x a_x\theta_xv\|_{2,\beta}}{\|a\|_{\ell^2}} .
 \tag{E.3}
\]
Here $[A]$ denotes the extensive class of the density $A$, also written $\sum_x A_x$. In particular $J^z=[j_0^z]$. The extensive forms are limits of finite-sum forms per site by counting translates. We quotient by their null spaces before completion. For centered densities $\|[v]\|_{G,*}\le\mathfrak N_\beta(v)$. At $\beta=0$ the state is the normalized trace $\tau$, $\mathfrak N_0=\mathfrak N$, $\|J^z\|_{*,0}^2=1/8$ and $\chi_0=1/4$ by the Pauli trace identities. We distinguish the subscript $K$ on a form from the fixed integer $K\ge2$ counting the groups.

\subsubsection{Uniform thermal estimates}

Write $G_I=e^{-\beta H_I}$ for the Gibbs matrix with open ends and use a length subscript for $I=[1,m]$ up to translation. For positive matrices, $\asymp_\beta$ denotes two-sided comparison in Loewner order with constants depending only on $\beta$. The half-time bounds preceding (D.3) compare $G_I$ with the tensor product of the open Gibbs matrices after a fixed number of cuts, uniformly in all lengths. Equation (D.3) gives the normalized comparison. We also use the complex-time locality estimate of Araki \cite{Araki1969} and the localization of relative factors from Appendix~D.1, including for a bounded endpoint coupling to an auxiliary spin of arbitrary dimension.

For two disjoint intervals $A,B$ with $g\ge0$ intervening sites, let $\rho_{AB},\rho_A,\rho_B$ be the reductions of the same open or bulk Gibbs state. We claim that uniformly in the lengths and positions of the intervals,
\[
 \rho_{AB}=\sigma^{1/2}(1+D)\sigma^{1/2},\qquad
 \sigma=\rho_A\otimes\rho_B,\qquad
 \|D\|_\infty\le C_\beta e^{-c_\beta g}.
 \tag{E.4}
\]

\textbf{Block estimates.} Choose $\delta=\delta_\beta>0$ as in the proof of Proposition~D.1, so that strict positivity and (D.11) hold simultaneously on all intervals. The block matrices translated to $I=[l,r]$ satisfy
\[
 B_I=G_I-\delta\sum_{i=l}^{r-1}B_{[l,i]}\otimes G_{[i+1,r]},
 \qquad B_{[l,l]}=1 .
 \tag{E.5}
\]
Let $m=|I|$ and let $B(S)$ be the tensor product of the block matrices obtained by cutting at a subset $S$ of the $m-1$ internal bonds.
For any remaining bond $i$, tensoring (D.11) with the other positive factors gives $B(S)\preceq K_\beta B(S\cup\{i\})$.
Iterating from $B(\varnothing)=B_I$ yields $B(S)\succeq K_\beta^{-|S|}B_I$.
Summing over all subsets in (D.7) gives $G_I=\sum_S\delta^{|S|}B(S)\succeq(1+\delta/K_\beta)^{m-1}B_I$, or equivalently
\[
 0\prec B_I\preceq(1+\delta/K_\beta)^{1-m}G_I
 =e^{-\nu(m-1)}G_I,\qquad \nu=\log(1+\delta/K_\beta)>0 .
 \tag{E.6}
\]

With $p=\lim_{m\to\infty}m^{-1}\log\operatorname{Tr}G_m$ as in Appendix~D.2, put $U_0=u_0=1$ and, for $m\ge1$,
\[
 U_m=\delta e^{-pm}G_m,\qquad B'_m=\delta e^{-pm}B_m,\qquad
 u_m=\operatorname{Tr}U_m,\qquad b_m=\operatorname{Tr}B'_m .
 \tag{E.7}
\]
By (D.12)--(D.13), $(b_d)_{d\ge1}$ is a probability law with an exponential moment and
\[
 u_m\asymp_\beta 1,\qquad
 u_m=u_\infty+O_\beta(e^{-\lambda m}),\qquad
 u_\infty=\Big(\sum_{d\ge1}d b_d\Big)^{-1}>0
 \tag{E.8}
\]
for some $\lambda>0$. We set $u_t=0$ for $t<0$. By (E.6) and the cut comparison,
\[
 0\prec B'_m\preceq e^{-\nu(m-1)}U_m\quad(m\ge1),\qquad
 U_{h+k}\asymp_\beta U_h\otimes U_k\quad(h,k\ge0).
 \tag{E.9}
\]
Writing $\mathbf m=(m_1,\ldots,m_k)\vDash m$ for a composition into positive parts, we use (D.7) in the two equivalent forms
\[
 G_m=\sum_{\mathbf m\vDash m}\delta^{k-1}
       \bigotimes_{d=1}^k B_{m_d},\qquad
 U_m=\sum_{\mathbf m\vDash m}\bigotimes_{d=1}^k B'_{m_d}
 \quad(m\ge1).
 \tag{E.10}
\]
In $U_m/u_m$ the product of the states $\widehat B_{m_d}=B_{m_d}/\operatorname{Tr}B_{m_d}$ has weight $(\prod_d b_{m_d})/u_m$. Each complete block is invariant under simultaneous rotations, spatial reflection and spin time reversal. By (D.8), the number $N_1$ of singletons satisfies $\mathbb P_m(N_1<\gamma_\beta m)\le C_\beta e^{-c_\beta m}$ for some $\gamma_\beta>0$.

\textbf{Proof of (E.4).} First let $A$ and $B$ be the first $a$ and last $b$ sites of an open chain of length $m=a+g+b$, with $a,b\ge1$. Group the terms of (E.10) by the blocks containing the last site of $A$ and the first site of $B$. For $i,j\ge0$ define
\[
 \begin{aligned}
 L_i&=\sum_{r=1}^a\operatorname{Tr}_{\mathrm{last}\ i}
       (U_{a-r}\otimes B'_{r+i}),\\
 R_j&=\sum_{s=1}^b\operatorname{Tr}_{\mathrm{first}\ j}
       (B'_{j+s}\otimes U_{b-s}).
 \end{aligned}
\]
Here $r,s$ count sites inside $A,B$ and $i,j$ count the extensions past their inner endpoints. A trace over zero sites is the identity. By (E.9),
\[
 U_{a-r}\otimes B'_{r+i}
 \preceq C_\beta e^{-\nu(r+i-1)}U_a\otimes U_i .
\]
Taking the partial trace, using $\sup_{t\ge0}u_t<\infty$ and summing over $r$ yields the first of the bounds
\[
 0\preceq L_i\preceq C_\beta e^{-\nu i}U_a,\qquad
 0\preceq R_j\preceq C_\beta e^{-\nu j}U_b .
\]
The second follows by reflection.

If the two sites belong to distinct blocks, the intervening $g-i-j$ sites have an unrestricted composition, including the empty composition when $i+j=g$. For a single marginal the entire chain beyond the specified block is unrestricted. Thus
\[
 \begin{aligned}
 u_m\rho_{AB}&=\sum_{i,j\ge0}u_{g-i-j} L_i\otimes R_j+W_g,\\
 u_m\rho_A&=\sum_{i\ge0}u_{g+b-i}L_i,\qquad
 u_m\rho_B=\sum_{j\ge0}u_{g+a-j}R_j .
 \end{aligned}
\]
The remainder $W_g$ comes from a single block containing both sites. If it covers $r$ sites of $A$ and $s$ of $B$, its contribution before tracing out the gap is bounded by
\[
 U_{a-r}\otimes B'_{r+g+s}\otimes U_{b-s}
 \preceq C_\beta e^{-\nu(r+g+s-1)}U_a\otimes U_g\otimes U_b .
\]
Here we used (E.9) a bounded number of times. Tracing out the gap costs $u_g\asymp_\beta1$ on the right. Summing over $1\le r\le a$, $1\le s\le b$ gives $0\preceq W_g\preceq C_\beta e^{-\nu g}U_a\otimes U_b$.

In $\rho_{AB}-\rho_A\otimes\rho_B-W_g/u_m$ the coefficient of $L_i\otimes R_j$ is
\[
 d_{ij}=\frac{u_{g-i-j}u_m-u_{g+b-i}u_{g+a-j}}{u_m^2}.
\]
For $i+j\le g$ all four indices are at least $g-i-j$, so the two leading terms $u_\infty^2$ cancel by (E.8). For $i+j>g$ the coefficient is uniformly bounded. Thus $|d_{ij}|\le C_\beta e^{-\lambda(g-i-j)_+}$. Taking $c=\tfrac12\min\{\lambda,\nu\}$ gives
\[
 \sum_{i,j\ge0}|d_{ij}|e^{-\nu(i+j)}
 \le C_\beta e^{-cg}\sum_{i,j\ge0}e^{-(\nu-c)(i+j)} .
\]
Since $L_i\otimes R_j$ is positive, these estimates bound both signs of $\rho_{AB}-\sigma$ from above by $C_\beta e^{-cg}U_a\otimes U_b$. Cutting at the inner endpoints and tracing out the complement gives $U_a\asymp_\beta\rho_A$ and $U_b\asymp_\beta\rho_B$. Thus for every $g\ge0$,
\[
 -C_\beta e^{-cg}\sigma\preceq \rho_{AB}-\sigma
 \preceq C_\beta e^{-cg}\sigma .
\]
For interior intervals first extend $A$ to the left end and $B$ to the right end. Tracing out the extensions preserves both inequalities and sends the product of the enlarged marginals to $\sigma$. The inequalities pass to the bulk limit of Appendix~D.2. All finite marginals remain faithful by (D.3), so conjugation by $\sigma^{-1/2}$ gives (E.4) with $D=\sigma^{-1/2}(\rho_{AB}-\sigma)\sigma^{-1/2}$. $\square$

For $X,V$ supported in $A,B$, respectively, set $m_\rho(X)=\|\rho^{1/2}X\rho^{1/2}\|_1$. Pairing $D$ with $\sigma^{1/2}(X\otimes V)\sigma^{1/2}$ and using multiplicativity of the trace norm gives
\[
 \begin{aligned}
 |\omega_\beta(XV)-\omega_\beta(X)\omega_\beta(V)|
 &\le C_\beta e^{-c_\beta g}m_{\rho_A}(X)m_{\rho_B}(V),\\
 m_\rho(Y^\dagger C)&\le\|Y\|_{2,\rho}\|C\|_{2,\rho}.
 \end{aligned}
 \tag{E.11}
\]
The first bound holds also with the open-chain expectation. The second is Schatten Cauchy--Schwarz applied to $(Y\rho^{1/2})^\dagger(C\rho^{1/2})$, so it requires only the separate GNS norms. In particular $m_\rho(X)\le\|X\|_{2,\rho}$. For fixed local inputs the centered KMB correlations also decay exponentially, uniformly up to an open end. In (E.2) truncate the imaginary-time translate of the first entry at distance $\lfloor g/3\rfloor$ and apply (E.11). Appendix~D.1 bounds the truncation error uniformly in the integration variable and gives the bulk limit.

Consequently in either form the open-chain squared norm of $S_{\rm tot}^z$ per site tends to the corresponding bulk susceptibility. At each fixed separation the spatial average converges by bulk convergence, and the preceding bounds give summable domination. The finite-volume norms agree since $[H,S_{\rm tot}^z]=0$. In (E.10) the block magnetizations are centered and each singleton contributes $1/4$ to the variance. Thus (D.8) gives
$0<\chi_\beta=\sum_y\omega_\beta(S_0^z S_y^z)<\infty$.

For a centered density $X$ of length $l$, (D.35)--(D.36) read
\[
 \mathfrak N_\beta(X)\le C_\beta\sqrt{l+1}\|X\|_{2,\beta},
 \qquad
 \mathfrak N_\beta(\mathcal LX)\le C_\beta(l+2)^{3/2}\|X\|_{2,\beta}.
 \tag{E.12}
\]
We also use the uniform bound on right multiplication by $h_x$ from their proof. In finite volume its GNS norm as a multiplier is at most $\|\rho^{-1/2}h_x\rho^{1/2}\|_\infty\le C_\beta$ by imaginary-time locality, and left multiplication costs at most $\|h_x\|_\infty$.

\subsubsection{A scattering row and its absorption length}

Let $V_s$ be the spin-$s$ space, $s\in\{\tfrac12,1,\tfrac32,\ldots\}$, with generators $\mathbf T$ and normalized trace $\tau_s$. Put $q_s=s+1/2$, $c_s=s(s+1)$ and
\[
 F_{s,x}=\frac{\tfrac12+\boldsymbol\sigma_x\cdot\mathbf T}{q_s},
 \qquad U_{s,[a,b]}=F_{s,b}\cdots F_{s,a}.
\]
The gates are self-adjoint involutions. Suppress $s$ on a single row and write $U=U_{s,[a,b]}$. As in (D.6), summing the local identity $[h_x,F_{x+1}F_x]=(F_{x+1}-F_x)/(2q_s)$ along the row yields
\[
 [H_{[a,b]},U]=\frac{UF_a-F_bU}{2q_s},\qquad
 U(H_{[a,b]}+F_a/(2q_s))=(H_{[a,b]}+F_b/(2q_s))U .
 \tag{E.13}
\]
Thus $U$ intertwines the Gibbs densities of the two Hamiltonians in (E.13). By (D.3)--(D.4) the squared norms in the open Gibbs state times $\tau_s$ change under either conjugation by factors between $e^{-C_\beta/q_s}$ and $e^{C_\beta/q_s}$ in both geometries. Independent auxiliary traces are allowed throughout.

On $\operatorname{End}(V_s)$ with its normalized Hilbert--Schmidt product let $D_a=L_{T^a}-R_{T^a}$ and $C_a=L_{T^a}+R_{T^a}$, using left and right multiplication. Write $P_\ell^{\rm aux}$ for the projection onto adjoint spin $\ell$, $0\le\ell\le2s$, and $w_\ell=\ell(\ell+1)$. Then $\mathbf D^2P_\ell^{\rm aux}=w_\ell P_\ell^{\rm aux}$ and $P_0^{\rm aux}X=1\,\tau_s(X)$. At a site on which the input acts as the identity the coefficients of $FXF$ in $1,\sigma^a$ are, by (D.17),
\[
 M_0=1-\mathbf D^2/(2q_s^2),\qquad
 M_a=q_s^{-2}\big(C_a/2-[\mathbf D^2,C_a]/4\big).
 \tag{E.14}
\]
In the standard $T^z$ basis the linear spin reversal $X\mapsto e^{-i\pi T^y}X^{\mathsf t}e^{i\pi T^y}$ reverses products and sends $T^a$ to $-T^a$. It commutes with adjoint rotations and acts by $(-1)^\ell$ on rank $\ell$, as seen on the highest weight vector $(T^+)^\ell$. Thus $C_a$ reverses parity and, being a vector, connects only adjacent ranks.

Let $\Gamma_m X=U^\dagger(X\otimes 1)U$ denote passage through $m$ fresh sites, with $U$ acting trivially on any spectator. For each complete block state $\rho=\widehat B_m$ in (E.10), Lemma~D.2 gives a stochastic matrix $P^\rho$ with absorbing state zero. By (D.15), $\|P_k^{\rm aux}\Gamma_m X\|_2^2=\sum_\ell P^\rho_{\ell k}\|P_\ell^{\rm aux} X\|_2^2$ with $\rho$ included in the output norm and any independent spectator included in both norms. For $\ell,k>0$ the detailed balance relation (D.16) reads
\[
 \pi_\ell P^\rho_{\ell k}=\pi_k P^\rho_{k\ell},\qquad
 \pi_\ell=(2\ell+1)/w_\ell^2=\ell^{-2}-(\ell+1)^{-2}.
 \tag{E.15}
\]
The positive-rank restrictions are contractions on $\ell^2(\pi)$, with norm at most $1-1/(2q_s^2)$ for a singleton by (D.21). Conditional on a composition the matrices act in encounter order, so the survival probability from rank $\ell>0$ is at most $\pi_\ell^{-1/2}e^{-N_1/(2q_s^2)}$ by $\|\mathbf 1\|_\pi\le1$. Theorem~D.3 averages this bound using (D.8) and takes square roots. By reflection, (D.23)--(D.24) hold for either direction of traversal,
\[
 \|(1-P_0^{\rm aux})\Gamma_m X\|_{2,\beta\otimes\tau_s}
 \le C_\beta e^{-c_\beta m/q_s^2}
 \begin{cases}
 \|X\|_2,&P_1^{\rm aux}X=X,\\
 (s+1)^{3/4}\|X\|_2,&X\text{ arbitrary}.
 \end{cases}
 \tag{E.16}
\]
Both norms include the auxiliary trace and the spectator. For a correlated physical spectator in an open or bulk chain, (E.16) holds in the actual Gibbs norms. As in Theorem~D.3, cut the one or two exterior bonds of the entire fresh interval, apply the estimate to its open state and use (D.3) in the reverse direction for the input. This uses the symmetries only of complete blocks.

For $X$ local with right endpoint at most $b$ define
\[
 \mathcal T_sX=\lim_{a\to-\infty}\tau_s(U_{s,[a,b]}^\dagger XU_{s,[a,b]}),
 \qquad
 b_{s,x}^a=\lim_{l\to-\infty}\tau_s(U_{s,[l,x]}^\dagger T^a U_{s,[l,x]}).
 \tag{E.17}
\]
In the second formula $a$ denotes a spin component. In the first, traverse the input interval using (E.13), then apply (E.16). On extension only the nonscalar remainder changes, and the norm of that extension is uniformly bounded by a cut and (E.13). This proves GNS convergence even before the trace, with limiting auxiliary identity. In the second formula the error for $m$ sites is at most $C_\beta s e^{-c_\beta m/q_s^2}$. Reflected traversal gives the inverse candidate $\mathcal S_s$.

The two defect Gibbs matrices $\rho_L,\rho_R$ of (E.13) obey $U\rho_L U^\dagger=\rho_R$. With $\phi X=U^\dagger XU$ this gives
$\langle\phi A,\phi B\rangle_{\rho_L}=\langle A,B\rangle_{\rho_R}$ and
$\langle A,\phi B\rangle_{\rho_L}=\langle\phi^{-1}A,B\rangle_{\rho_R}$.
Truncate the outputs first at fixed distance. On fixed physical observables the defect states have the same bulk limit as the open state, by localization of the relative factor at the endpoint, auxiliary trace and (E.11), dividing by its expectation bounded below by comparison. The truncation errors are uniform in the endpoints by (E.16) and the defect comparison. Sending the ends to infinity and then removing the truncation proves that both maps are isometries and $\mathcal S_s=\mathcal T_s^\dagger=\mathcal T_s^{-1}$.

The same two finite-interval identities hold for the KMB forms of the defects by unitary conjugacy of the density matrices. On fixed local entries these forms converge to the bulk KMB form. Indeed the imaginary-time translates are uniformly localized by the commutator expansion, with no endpoint term in any truncation staying inside the interval. For Hermitian inputs the error from replacing a scattering output by its physical truncation is bounded in KMB by its GNS error, since the logarithmic mean of two probabilities is at most their arithmetic mean. For arbitrary local inputs apply this to their two Hermitian parts. This gives the same isometry and adjoint identities on the KMB completion.

Both rows preserve the expectation and commute with translations. The forward map preserves each left half-chain subspace. For the inverse, the same estimates give
\[
 \operatorname{dist}_{2,\beta}(\mathcal T_s^\dagger Y,\mathcal H_{\le y+w})
 \le C_\beta(s+1)^{3/4}e^{-c_\beta w/q_s^2}\|Y\|_{2,\beta},
 \qquad Y\in\mathcal H_{\le y},
 \tag{E.18}
\]
where $\mathcal H_{\le y}$ is the GNS closure of observables to the left of and including $y$. The constants are independent of the length traversed before the $w$ empty sites by (E.13) and two cuts (isolating the traversed interval). Local density therefore gives (E.18) on the stated space.

For spins $s,u$ put $\mathcal R_{su}=\sum_j(-1)^{s+u-j}\Pi_j$ with $\Pi_j$ the projection onto total spin $j$. At a single site this involution satisfies the exchange relation
\[
 \mathcal R_{su}F_{s,x}F_{u,x}=F_{u,x}F_{s,x}\mathcal R_{su}.
 \tag{E.19}
\]
Indeed the scalar product and total spin commute with $\mathcal R_{su}$. The cross product in the Pauli expansion changes sign under it, being a vector proportional to the commutator of the scalar product with one spin, hence supported between adjacent, distinct total spins. Multiplying (E.19) along a row gives the exchange for whole rows. With fresh auxiliary spaces, finite products on a common interval converge to the corresponding compositions. To see this, approximate the innermost output by a fixed local truncation and use the uniform finite-row bounds for the remaining finitely many factors, then iterate. Auxiliary conjugations disappear on tracing. Thus $[\mathcal T_s,\mathcal T_u]=0$.

We verify the generator identities. On a local input $X$ strictly inside $[a,b]$, (E.13) gives the additional commutators in $\mathcal L_{[a,b]}\phi X-\phi\mathcal L_{[a,b]}X$ as
$i(\phi[F_b,X]-[F_a,\phi X])/(2q_s)$. The first vanishes. In the second write $\phi X=F_a D F_a$ with $D$ independent of site $a$. Then $[F_a,\phi X]=[D,F_a]$ has zero auxiliary trace. After tracing, the exterior right bond commutes with the output and the exterior left commutator equals the commutator with the difference from the truncation omitting site $a$. It tends to zero by (E.16) and bounded local right multiplication. The successive truncation differences converge absolutely in the norms of (E.12), including after $\mathcal L$. Thus $\mathcal L\mathcal T_s X=\mathcal T_s\mathcal L X$. This extends to finite words and the auxiliary magnetizations by graph convergence. More explicitly, a density admitting exponentially accurate local approximants retains that property under a fixed row, by truncating the input at half the desired length and using (E.16) on the rest. Apply the local identity to successive approximants and use closedness of the generator. On the extensive space (E.12) gives the same convergence, and $\mathfrak N_\beta(\mathcal T_sX)=\mathfrak N_\beta(X)$ by unitarity and translation covariance.

Conservation of $S_x^a+T^a$ by each gate gives
$\mathcal T_s S_x^a=S_x^a+b_{s,x-1}^a-b_{s,x}^a$.
Applying $\mathcal L$ shows that $\mathcal T_s j_x^a-j_x^a-\mathcal Lb_{s,x}^a$ is translation invariant. It is centered, hence zero by mixing from (E.11) and local approximation. Consequently
\[
 \mathcal L b_{s,x}^z=\mathcal T_s j_x^z-j_x^z,\qquad
 \mathfrak N_\beta(b_{s,0}^z)\le C_\beta s^2 .
 \tag{E.20}
\]
Indeed $\|b_{s,x}^z\|_{2,\beta}\le C_\beta s$. For $d\ge2$ truncate only $b_{s,d}^z$ at $\lfloor d/2\rfloor$ sites. By the rank-one estimate and (E.11) the absolute correlation with $b_{s,0}^z$ is at most $C_\beta s^2(e^{-c_\beta d}+e^{-c_\beta d/q_s^2})$. Negative distances follow by conjugation, giving an absolute sum at most $C_\beta s^4$. At zero inverse temperature (E.14) gives exactly $\tau(b_{s,0}^z b_{s,d}^z)=\frac{c_s}{3}(1-q_s^{-2})^{|d|}$ by tracing the intervening sites and cancelling the common conjugations.

\subsubsection{Common auxiliary representation}

Let $j=j_0^z$ and take integers $n\ge2$ and $K\ge2$. Put
\[
 \begin{gathered}
 s_1=n^4,\qquad s_i=\lceil n^{1/2+1/K}s_{i-1}\rceil,\qquad
 \mathcal A_i=\frac1n\sum_{k=0}^{n-1}\mathcal T_{s_i}^k,\qquad
 r_{a:b}=\mathcal A_b\cdots\mathcal A_a j,\qquad r_{a:a-1}=j,\\
 s_K\asymp_K n^{K/2+9/2-1/K},\qquad ns_K^2\asymp_K n^{K+10-2/K}.
 \end{gathered}
 \tag{E.21}
\]
Fix a terminal window $I=[2-W,1]$, $2\le W\le A\log n$ for any fixed $A$. For a list of old labels $\mathbf a=(a_1,\ldots,a_m)$ in chronological order put $Z=U_{a_1,[l,1-W]}\cdots U_{a_m,[l,1-W]}$. A label specifies a spin and a fresh copy of its space. For matrices $X$ on the window and labels define $\iota_{\mathbf a}X$ by the limit of $Z^\dagger X Z$ with auxiliary traces as $l\to-\infty$. This limit also holds with auxiliary identities left in place. For one row use (E.16) with the other labels as spectators, then use local approximation for each subsequent row. Write $\|\cdot\|_{\rm tr}$ for the normalized Hilbert--Schmidt norm on all factors and $\|\cdot\|_w$ for the same norm with the physical trace replaced by the open window state. For a list $\mathbf a=(a_1,\ldots,a_m)$ of at most $Kn$ old labels drawn from the spins $\{s_1,\ldots,s_K\}$ in (E.21) (including padded unused labels, so $a_\alpha\ge s_1=n^4$ and $\sum_{\alpha=1}^m q_{a_\alpha}^{-1}\le K n^{-3}$),
\[
 c_{K,\beta}\|X\|_w\le\|\iota_{\mathbf a}X\|_{2,\beta}
 \le C_{K,\beta}\|X\|_w .
 \tag{E.22}
\]
Cut the prefix from the window and the exterior once. In the resulting product, (E.13) costs at most $\exp(C_\beta\sum_\alpha q_{a_\alpha}^{-1})\le\exp(C_\beta Kn^{-3})$ for the entire prefix in either direction. Restore the cuts and pass to the limit. In particular the representation is injective. Permutations of the list act by auxiliary conjugations from (E.19). Pad a word to the required multiset of labels by placing every unused label \textbf{before all active labels} with scalar input. Its prefix conjugation then acts first on a matrix supported away from that prefix and is trivial. To put the padded words on a common list one must subsequently apply the exchange conjugations. In particular one cannot freely insert a scalar label between active rows.

A word applied to $j$ has representative obtained by conjugating successively through the window with the corresponding rows. This follows by commuting each later window row past the earlier prefixes. To insert a new label $b$ of spin $s$ \textbf{before} the old list, write $B_b=U_{b,I}$, $Q_b=\mathcal R_{a_1 b}\cdots\mathcal R_{a_m b}$. The representative changes by
\[
 \mathscr W_b Y=Q_b B_b^\dagger Y B_b Q_b^\dagger,\qquad
 \Phi_s Y=\tau_b(\mathscr W_b Y).
 \tag{E.23}
\]
Indeed $Q_b ZU_{b,[l,1-W]}=U_{b,[l,1-W]}ZQ_b$. The same rule inserts several new labels in chronological order immediately before the old list. Exchanging old labels intertwines $\Phi_s$ in the two orders. To verify this, apply (E.23) in both orders to representatives identified by (E.19). The new representatives agree after the old exchange by (E.22), since they embed to the same physical vector. Tracing $b$ proves the assertion. This permits estimates in each word's natural order before bringing words to a common list.

On the physical window $P_0$ projects onto the current space $\mathcal V_0$ and $P_1$ onto $\mathcal V_1$. Both are orthogonal in the trace metric and act as the identity on the auxiliary factors. Their window ranges are
\[
 \mathcal V_0=\operatorname{span}\{j_0^a\},\qquad
 \mathcal V_1=\operatorname{span}\{S_0^a,S_1^a,S_i^a j_0^b:2-W\le i<0\}.
 \tag{E.24}
\]
Set $P_{\rm bad}=1-P_0-P_1$. These spaces are rotation invariant. All their displayed generators are centered in the Gibbs state. For the last ones the two factors commute, the product is Hermitian and spin time reversal changes its sign. The projections act on representatives and have no asserted Gibbs orthogonality.

\textbf{Compression lemma.} For $1\le a\le i\le K$, let $X$ represent $r_{a:i-1}$ on a common old auxiliary list $\mathbf a$ drawn strictly from the earlier groups $a,\ldots,i-1$ (consisting of $n-1$ labels of spin $s_v$ for each $a\le v\le i-1$, up to permutations via (E.19), and empty when $a=i$), let $s=s_i$, and put $Y=PX$ with $P\in\{1,P_0,P_1,P_{\rm bad},1-P_0\}$. For $0\le k<n$ let $Y_k$ use (E.23) on the last $k$ of a common list of $n-1$ new labels of spin $s$, padding the rest by identities. For either $\circ={\rm tr},w$,
\[
 \left\|\frac1n\sum_{k=0}^{n-1}Y_k\right\|_\circ
 \le C_{K,\beta}n^{-1/2}\|Y\|_\circ,\qquad
 \|\mathcal A_i\iota_{\mathbf a}Y\|_{2,\beta}
 \le C_{K,\beta}n^{-1/2}\|\iota_{\mathbf a}Y\|_{2,\beta}.
 \tag{E.25}
\]
The constants are independent of $A$ and of any prescribed inverse-power precision, for $n$ above a threshold allowed to depend on them. The trace constant can be taken independent of $\beta$.

\textbf{Proof. Step 1. Occupied sites and auxiliary ranks.} Work first with one old word in natural order. Call a nonidentity Pauli letter occupied and let $P_{=d}$ select $d$ occupied sites. Write $\mathscr B_s X=B_s^\dagger X B_s$ with a fresh label. At an empty site
\[
 F X F-X=q_s^{-1} F\sum_a\sigma^a[X,T^a].
\]
For auxiliary rank at most $d'$ this costs at most $C_{d'}/s$ in normalized Hilbert--Schmidt norm by the adjoint Casimir. At originally occupied sites retain the entire conjugation. To produce more than $h$ occupied sites from $d\le h$, expand at empty sites up to the $(h+1-d)$-th change and leave the rest unitary. Before stopping, at most $2h+1$ selected or originally occupied sites have acted and each increases the auxiliary rank by at most two. Counting the initial supports and selected positions by powers of $W$ gives
\[
 \|P_{>h}\mathscr B_s P_{=d}\|_{{\rm tr}\to{\rm tr}}
 \le C_h W^{c_h}s^{-(h+1-d)}.
 \tag{E.26}
\]
If $t_h(v)$ denotes the tail norm after $v$ rows starting from $j$, then
$t_h(v+1)\le t_h(v)+\sum_{d\le h} C_hW^{c_h}s_a^{-(h+1-d)}t_{d-1}(v)$,
using the bound one for $d\le2$. Induction on $h\ge2$ and summation over $v$ yield
\[
 t_h(v)\le C_{K,h} W^{c_h}((v+1)/s_a)^{h-1}.
 \tag{E.27}
\]
Inserting the cutoff after every row costs at most the sum of these tails by telescoping. Thus any fixed power $O(n^{-D})$ is available by choosing $h$ large.

Use the order of traversal in (E.23), first the window from right to left and then the old labels in reverse chronological order. With the occupation cutoff at $h\ge2$ after each active row, every prefix has adjoint rank at most $h$. For prefixes inside the window each occupied site contributes rank one and each empty site rank zero. For the window together with the last several active labels, the corresponding terminal sequence of window rows and cutoffs intertwines rotations of the preceding window with simultaneous rotations of this entire prefix. The preceding window has rank at most $h$ by the preceding cutoff, or by the initial two-site support. Earlier labels are spectators, and any unused labels reached at the end carry identities.

All five projections $P$ commute with simultaneous window rotations and preserve occupation levels. Indeed $\mathcal V_0$ lies in level two and $\mathcal V_1$ is the orthogonal sum of its level-one and level-three parts. Thus $P$ commutes with rotations of every prefix containing the window, while the occupation bound still applies inside the window. Since the current has rank one and the preparation with scalar fresh labels is equivariant, the projected word has total rank one whenever nonzero.

There are also few odd auxiliary ranks. In a row ignoring all changes at empty sites there are at most $2h$ gate factors. Under linear spin reversal on the new label the leading product of the $2d$ spin factors has even sign. Restoring its order costs $O_h(s^{-1})$ by the commutators of $T^a/q_s$, and a scalar gate term costs $O(s^{-1})$. The first empty-site change costs at most $C_h W^{c_h}/s$ by the same stopping argument. Thus projection onto odd rank of the new label costs at most $C_h W^{c_h}/s$. Later window rows leave that label untouched. Orthogonality of distinct parity patterns and summation over specified sets of $b$ odd labels give
\[
 \|P_{\#\mathrm{odd\ aux}\ge b}X_{\rm cut}\|_{\rm tr}^2
 \le \frac{C_h^{2b}W^{c_hb}}{b!}
       \left(\sum_\alpha s_\alpha^{-2}\right)^b,\qquad
 \sum_\alpha s_\alpha^{-2}\le Kn^{-7}.
 \tag{E.28}
\]
The individual parity projections are functions of the individual adjoint Casimirs and commute with every prefix Casimir. On a spin-$1/2$ site odd rank is precisely occupation. We use these facts in the natural order of each padded word, before any exchanges of old labels.

\textbf{Step 2. Finite-order compression.} Write $E=\Phi_s+\tfrac13\mathrm{Id}$. For each fixed integer $k\ge1$ and each $D>0$ we prove
\[
 \|E^kY\|_{\rm tr}\le C_{K,k,D,A}(n^{-k/K}+n^{-D}).
 \tag{E.29}
\]
For a single word use $n-1$ labels per old group, placing all unused labels first in chronological order. Denote the new label in (E.23) by $\nu$ and the full old list by $a_1,\ldots,a_m$. Put $x_\ell=2-\ell$ for $1\le\ell\le W$ and let $t_\ell$ be the spin of the $\ell$th factor visited. Since $\mathcal R_{s,1/2}=F_s$ and the gates are self-adjoint,
\[
 \begin{gathered}
 \text{visiting order}\quad (x_1,\ldots,x_W,a_m,\ldots,a_1),\qquad
 M=W+m\le W+Kn,\\
 Q_\nu B_\nu^\dagger
 =\mathcal R_{a_1\nu}\cdots\mathcal R_{a_m\nu}
    F_{\nu,2-W}\cdots F_{\nu,1}
 =\mathcal R_{s,t_M}\cdots\mathcal R_{s,t_1}.
 \end{gathered}
 \tag{E.30}
\]
The first $W$ spins are $1/2$. This is the visiting convention of Lemma~B.2, and (E.23) is exactly the forward map of Lemma~B.3 in the arbitrary-list form following (B.22). We keep the unused labels in this product. They are visited last, when the new label may already have positive rank. All estimates in this step are in the normalized trace metric.

Choose integers $h\ge3$ and $b\ge1$ with $3h-4>D$ and $7b/2>D$. Let $Y^{\rm nat}$ be the projected word in its natural order and set
\[
 Y^\flat=P\,\mathbf1_{\{\#\mathrm{odd\ aux}<b\}}X_{\rm cut}.
\]
There are at most $Kn$ active rows, each of spin at least $n^4$. Summing (E.27) over the cutoff locations and taking the square root in (E.28) gives
\[
 \|Y^{\rm nat}-Y^\flat\|_{\rm tr}
 \le C_{K,h}W^{c_h}n^{4-3h}
      +\frac{(C_h^2W^{c_h}K n^{-7})^{b/2}}{\sqrt{b!}}
 =O_{K,D,A}(n^{-D}),
\]
where $h,b$ are fixed in terms of $D$. The strict inequalities absorb all powers of $W\le A\log n$. Also $\|Y^\flat\|_{\rm tr}\le\|j\|_{\rm tr}\le1$ by isometry of the window conjugations and contractivity of the projections.

The input $Y^\flat$ has total rank one if nonzero and prefix ranks at most $d_0=h$. Resolve it as $\sum_z Y^\flat_z$ by the total number of odd old factors, including the window. There are at most $h$ occupied physical sites and fewer than $b$ odd auxiliary labels. Orthogonality gives
\[
 \sum_z e^{z/2}\|Y^\flat_z\|_{\rm tr}
 \le \left(\sum_{z=0}^{h+b-1}e^z\right)^{1/2}\|Y^\flat\|_{\rm tr}
 \le e^{(h+b)/2}\|Y^\flat\|_{\rm tr}.
 \tag{E.31}
\]
This estimate uses no bound on the number of possible occupied sets.

Apply (B.12)--(B.13) with power $k$, prefix bound $d=d_0$ and one degree budget $r=\max\{k,\lceil K(D+1)\rceil\}$ for the entire power. Put $L=d_0+r+1$, $q=q_s$ and $u=\max_\ell t_\ell$. By (E.21), $q\ge n^4$ and $u/q\le n^{-1/2-1/K}$, also when $u=1/2$. Thus $q\ge C(u+L)$ for all sufficiently large $n$. Using $M\le(K+1)n$ for such $n$ and $\sum_\ell t_\ell^2\le M u^2$, we obtain
\[
 \Omega_r
 \le C\left((K+1)L^2 n^{-3}
        +\sqrt{K+1}\,L^{3/2}n^{-1/K}\right).
 \tag{E.32}
\]
In the forward interaction picture the rotations in (B.16) transport insertions by suffixes. The linear rank bound applies to the retained coefficients, and the full rotation contributes exactly $-1/3$ after the new trace by (B.20). Consequently (B.13) and (E.31) give
\[
 \begin{aligned}
 \|E^kY^\flat\|_{\rm tr}
 &\le C e^{(h+b)/2}
       \left(\sum_{p=k}^{r-1}\Omega_r^p+\sqrt M\,\Omega_r^r\right)\\
 &\le C_{K,k,D}\left(n^{-k/K}+n^{1/2-r/K}\right).
 \end{aligned}
\]
The sum is empty for $k=r$, and $1/2-r/K\le-D-1/2$. Since (E.23) is an isometric conjugation followed by normalized partial trace, $\|E\|_{{\rm tr}\to{\rm tr}}\le4/3$. Restoring the discarded input therefore costs at most $(4/3)^k\|Y^{\rm nat}-Y^\flat\|_{\rm tr}$. Finally the old-label exchanges are trace isometries commuting with $P$ and intertwining the full compressions by (E.23). Transport each resulting $E^kY^{\rm nat}$ to the common order and take the convex average. This proves (E.29).

\textbf{Step 3. The Gram sum in the window state.} In either metric the auxiliary conjugation $Q_b$ is isometric. By (E.13) the squared norm distortion of $\mathscr W_b$ is between $e^{-C_\beta/q}$ and $e^{C_\beta/q}$, and $\|\Phi_s\|_{w\to w}\le e^{C_\beta/q}$ by auxiliary orthogonal projection. For $k\le l$ remove the last $k$ common conjugations in $\langle Y_k,Y_l\rangle_w$. Their product $U$ as a Hilbert space map satisfies $\|U^\dagger U-1\|\le e^{C_\beta n/q}-1$ in this metric. Tracing the remaining independent new labels therefore gives
\[
 |\langle Y_k,Y_l\rangle_w-\langle Y,\Phi_s^{l-k}Y\rangle_w|
 \le C_\beta(n/q)\|Y\|_w^2.
 \tag{E.33}
\]
The error is zero in the trace metric. For $E=\Phi_s+1/3$ and fixed $h$, expand $\Phi_s^\ell=(-1/3+E)^\ell$ up to $h$ selections of $E$, leaving subsequent powers of $\Phi_s$ intact. The remainder for $\ell\ge h$ is
$\sum_{j=h}^{\ell}\binom{j-1}{h-1}(-1/3)^{j-h}\Phi_s^{\ell-j}E^h$.
Since $\ell\le n$ and $n/q\le n^{-3}$,
\[
 \|\Phi_s^\ell Y\|_\circ
 \le C_{\beta,h}(1+\ell^h)3^{-\ell}\|Y\|_\circ+C_{\beta,h}\|E^hY\|_\circ .
\]
Summation over the diagonals of the Gram matrix yields
\[
 \left\|n^{-1}\sum_kY_k\right\|_\circ^2
 \le C_{\beta,h}\big(n^{-1}\|Y\|_\circ^2+\|Y\|_\circ\|E^hY\|_\circ\big).
 \tag{E.34}
\]
In particular no comparison of the leading term with the Hilbert--Schmidt norm on a growing window is necessary.

\textbf{Step 4. Uniformity of the leading constant.} We show that a single $h=h(K)$ suffices in (E.34) for all window coefficients $A$ and all precision requirements. This requires lower bounds only for the five actual projected inputs.

On the original bond write the representative of a word as
\[
 X^{(2)}=\sum_d j_0^d A_d+\sum_d S_0^d B_d+1\,C .
\]
For a fresh row set $X_{da}=((1/4-c_s)\delta_{da}+\{T^d,T^a\})/q_s^2$. Direct multiplication gives
\[
 \begin{aligned}
 \mathscr B_s S_0^a&=\sum_d S_0^d X_{da}+T^a/q_s^2,\\
 \mathscr B_s j_0^a&=\sum_d j_0^d X_{da}
             +\sum_{b,d}\epsilon_{abd}S_0^d T^b/q_s^2 .
 \end{aligned}
 \tag{E.35}
\]
For the second identity conjugate $-i[h_0,S_0^a]$ using (E.13). The right endpoint commutes with $S_0^a$ and the left term contributes $-i[S_0^a,F_0]/(2q_s)$. Thus the displayed three physical spaces close under iteration.

In chronological order put $\mathbf H_{\rm aux}=\sum_v\mathbf T_v$ and $\mathcal Y^z=\sum_{v<w}(\mathbf T_v\times\mathbf T_w)^z$. With normalized auxiliary trace define
\[
 \tau_{\rm aux}(A_d)=l\,\delta_{dz},\qquad
 \tau_{\rm aux}(H_{\rm aux}^b B_d)=b_0\epsilon_{zbd},\qquad
 c_0=\tau_{\rm aux}(\mathcal Y^z C).
\]
Starting at $(1,0,0)$, (E.35) gives, with $k_s=c_s/(3q_s^2)$ and $\lambda_s=1-4k_s$,
\[
 l'=\lambda_s l,\qquad b'_0=\lambda_s b_0+k_s l,\qquad
 c'_0=c_0+2k_s b_0,\qquad c_0=(1-l-4b_0)/8 .
 \tag{E.36}
\]
Indeed $\tau_s X_{da}=\lambda_s\delta_{da}$, $\tau_s(T^b X_{da})=0$ by the symmetric anticommutator, and $\tau_s(T^a T^b)=c_s\delta_{ab}/3$. In the last update only the cross product with the new label pairs with $B_dT^d/q_s^2$, giving the two nonzero squared Levi-Civita entries. The tests are unchanged under padding by unused labels. Under adjacent exchange the total spin stays fixed and the cross product of the exchanged pair reverses by (E.19), exactly compensating the change of order in $\mathcal Y^z$.

Let $g_n(x)=n^{-1}\sum_{k=0}^{n-1}x^k$. Averaging $m=i-a\ge1$ groups gives
\[
 \bar l=\prod_v g_n(\lambda_{s_v}),\qquad
 \bar b_0=\sum_v k_{s_v}g_n'(\lambda_{s_v})\prod_{u\ne v}g_n(\lambda_{s_u}),
 \qquad \bar c_0=(1-\bar l-4\bar b_0)/8 ,
\]
where the indices range over the old groups. Since $\lambda_{s_v}=-1/3+O(n^{-8})$, both $g_n$ and $g_n'$ there are positive and comparable to $n^{-1}$ by the geometric sum. Hence $\bar l,\bar b_0\asymp_K n^{-m}$ and $\bar c_0=1/8+O_K(n^{-m})$. The test norms are at most $1,CKns_K,C(Kns_K)^2$, respectively. Cauchy--Schwarz gives fixed inverse-power lower bounds for the three coefficient families of the average.

Extending the window to the left conjugates these coefficients by the common prefix over the extra sites. The full normalized Hilbert--Schmidt norm of the $C$ family is retained in $P_{\rm bad}$ and $1-P_0$ since its original bond is scalar. The $A$ test against the identity still detects $P_0$. For $P_1$ take the $S_0^d$ coefficient with identities throughout the extension. It is $\mathcal D^{W-2}B_d$, where $\mathcal D$ passes the old list through one empty physical site and traces that site. This follows by commuting gates on distinct sites and distinct labels to group them by site. The channel is contractive in the trace metric and intertwines label exchanges by (E.19). On inputs with every individual auxiliary rank at most $d_0$, expand the first change at that site, retaining the later conjugations. The commutator estimate preceding (E.26) gives
$\|(1-\mathcal D)V\|_{\rm tr}\le C_{d_0}Kn\,s_1^{-1}\|V\|_{\rm tr}$.
Each label passes only once and increases rank by at most two. In each natural word the initial individual ranks in $B_d$ are bounded by four by the two-site construction. Iterating and then exchanging and averaging gives
\[
 \|(1-\mathcal D)^hB_d\|_{\rm tr}\le C_{K,h}(Kn/s_1)^h .
\]
For $D_0=\mathcal D^{W-2}$ the corresponding bound for $(1-D_0)^h$ costs at most $W^h$ by the geometric sum. Use
$1=\sum_{j=0}^{h-1}(1-D_0)^jD_0+(1-D_0)^h$
and choose $h=h(K)$ so the last term applied to the largest $B_d$ is smaller than half its lower bound. Thus $\|D_0B_d\|_{\rm tr}\ge c_K\|B_d\|_{\rm tr}$ for that component. Combining the tests, every nonzero $Y$ in the lemma satisfies
\[
 \|Y\|_{\rm tr}\ge c_K n^{-B_K},\qquad B_K=2K+20.
 \tag{E.37}
\]
For no old groups the only nonzero input is $j$.

For at most $h$ occupied physical sites one has
\[
 \|V\|_w\le C_h W^{h/2}\|V\|_{\rm tr},\qquad
 \|V\|_{\rm tr}\le C_{h,\beta}W^{c_h}\|V\|_w .
 \tag{E.38}
\]
For the first inequality sum the norms of the auxiliary coefficients of the $O_h(W^h)$ Pauli words. For the second, isolate each set $S$ of $h$ sites by cutting at most $2h$ bonds. The projection $\prod_{i\in S}(1-\mathbb E_i)$, where $\mathbb E_i$ is normalized partial trace, is orthogonal in the cut state and extracts exactly the top component supported on $S$. That component has the same norm there as in the trace metric. Cutting back bounds both its norms by $C_{h,\beta}\|V\|_w$. Sum over $S$, subtract the top level and descend by induction, with the case $h>W$ starting at $W$.

On arbitrary remainders $\|V\|_w\le2^{W/2}\|V\|_{\rm tr}$. First fix $A$ and then choose the occupation cutoff in (E.27) to beat this fixed power of $n$ by any desired margin. The case $Y=0$ is immediate. For $Y\ne0$, by (E.37)--(E.38), $\|Y\|_w\ge n^{-B_K-1}$ for large $n$. Fix now $h_0>K(B_K+8)$. Equations (E.29) and (E.38) give
\[
 \|E^{h_0}Y\|_\circ\le n^{-B_K-4}\le n^{-2}\|Y\|_\circ .
\]
Indeed the high-occupation remainder of $E^{h_0}Y$ can again be made arbitrarily small by (E.26)--(E.27). Each $\Phi_s$ adds a fresh window row, an auxiliary conjugation and a partial trace, the last two preserving occupation levels and contractive in the trace metric. The projections in (E.24) do not increase any tail above level three. The low levels cost only a fixed power of $\log n$, absorbed in the slack of $h_0/K$. Thus only the threshold on $n$ changes with $A$ and the precision. Equation (E.34) with this fixed $h_0$, followed by (E.22), proves (E.25). $\square$

\subsubsection{Leakage and the Gibbs half-chain projections}

Let $X_{a:b}$ be the common representative of $r_{a:b}$ and $m=b-a+1$. Write $\mathsf U_m,\mathsf V_m,\mathsf W_m$ for the normalized Hilbert--Schmidt norms of $X_{a:b},(1-P_0)X_{a:b},P_{\rm bad}X_{a:b}$, respectively. For a new row and $h_s=C W^c/s$ we have
\[
 \|(1-P_0)\mathscr B_sP_0\|\le h_s,\qquad
 \|P_{\rm bad}\mathscr B_sP_0\|\le h_s^2,\qquad
 \|P_{\rm bad}\mathscr B_sP_1\|\le h_s
 \tag{E.39}
\]
in the trace metric with scalar new input. Indeed (E.35) sends a current to currents plus a single-spin term of order $1/s$. A first change at an empty site multiplying the current part can only produce the same current or $S_i^a j_0^b$. A change on the single-spin term or two changes on the current cost $C W^c/s^2$ by the stopped expansion of (E.26). For $S_0^a,S_1^a$ use the single-site identity in (E.35), allowing one empty-site change. For $S_i^a j_0^b$ first retain only the current part, ignore empty-site changes, and commute its new auxiliary coefficient past one gate at $i$. This commutator costs $C/s$ by bounded rank. The first line of (E.35) leaves an $S_i$ factor up to another $O(1/s)$ error. Summing the $O(W)$ orthogonal basis inputs costs at most a power of $W$. Pure auxiliary exchanges commute with the projections.

For $l$ successive rows starting in $P_0$ the first two bounds become $lh_s$ and $C l^2 h_s^2$. Indeed the successive leakages satisfy $v'\le v+h_s$, $w'\le w+h_s v+h_s^2$ for unit input. Starting in $P_1$ the last bound becomes $Clh_s$ by the same recursion with $v\le1$. For leakage already present at the start of a group apply (E.25) to $1-P_0$ or $P_{\rm bad}$. Thus
\[
 \begin{aligned}
 \mathsf U_m&\le C_K n^{-1/2}\mathsf U_{m-1},\\
 \mathsf V_m&\le C_K n^{-1/2}\mathsf V_{m-1}+Cn h_{s_b}\mathsf U_{m-1},\\
 \mathsf W_m&\le C_K n^{-1/2}\mathsf W_{m-1}
       +Cn h_{s_b}\mathsf V_{m-1}+Cn^2h_{s_b}^2\mathsf U_{m-1}.
 \end{aligned}
\]
Starting with $\mathsf V_0=\mathsf W_0=0$, induction using $s_b\ge s_a$ gives
\[
 \mathsf U_m\le C_K n^{-m/2},\quad
 \mathsf V_m\le C_K W^c\frac{n^{3/2}}{s_a}n^{-m/2},\quad
 \mathsf W_m\le C_K W^c\frac{n^3}{s_a^2}n^{-m/2}.
 \tag{E.40}
\]
No invariance of the bad space is needed. For $W=2$, (E.22) gives $\|r_{a:b}\|_{2,\beta}\le C_{K,\beta}n^{-m/2}$. For general $W$ apply (E.38) to the low-occupation part of $P_{\rm bad}X_{a:b}$ and $2^{W/2}$ only to the arbitrarily small remainder. Its embedded GNS norm is at most $C W^c n^3s_a^{-2}n^{-m/2}+O(n^{-D})$, for any fixed $D$, with a fixed exponent $c$ once $A,D,K$ are chosen.

Let $Q_d^\beta$ be the Hilbert space orthogonal projection onto $\mathcal H_{\le1-d}$, and $\Delta_d^\beta=Q_d^\beta-Q_{d+1}^\beta$. For \textbf{centered $r\in\operatorname{Ran}Q_0^\beta$},
\[
 \mathfrak N_\beta(r)\le\sum_{d\ge0}\|\Delta_d^\beta r\|_{2,\beta},\qquad
 \sum_{d=A_0}^{B_0-1}\|\Delta_d^\beta r\|_{2,\beta}
 \le\sqrt{B_0-A_0}\,\|Q_{A_0}^\beta r\|_{2,\beta}.
 \tag{E.41}
\]
In fact $Q_d^\beta r\to0$ by (E.11) against arbitrary unit vectors on the left, first for centered local $r$ and then by density. Thus $r=\sum_{d\ge0}\Delta_d^\beta r$. For fixed $d$ the distinct translates of $\operatorname{Ran}\Delta_d^\beta$ are pairwise orthogonal by nesting. This gives the first inequality for finite translation sums, and orthogonality in $d$ gives the second. All $r_{a:b}$ satisfy the support condition by forward propagation.

Expand the good part of the representative in a trace-orthonormal version of (E.24). After embedding it has the form $\sum_\lambda C_\lambda v_\lambda$ with coefficients in $\mathcal H_{\le1-W}$. By the common prefix comparison and (E.40),
$\sum_\lambda\|C_\lambda\|_{2,\beta}^2\le C n^{-m}$.
For every unit vector $Y$ in that half-chain and a centered factor $v$ separated by $g$, (E.11) gives
\[
 |\omega_\beta(Y^\dagger C_\lambda v)|
 \le Ce^{-cg}\|Y\|_{2,\beta}\|C_\lambda\|_{2,\beta}\|v\|_{2,\beta}.
 \tag{E.42}
\]
The expression is defined by local approximation, and the bound holds uniformly before passage to the limit. For $S_i^a j_0^b$ in the right half of the window separate the entire product. If $i$ lies in the left half, combine $S_i^a$ with $C_\lambda$, using $\|C_\lambda S_i^a\|_{2,\beta}=\|S_i^a C_\lambda\|_{2,\beta}\le\|C_\lambda\|_{2,\beta}/2$ by disjointness. This leaves a centered current at distance at least $W/2-O(1)$. The other generators require only separation of the original bond. Taking the supremum over $Y$ and adding the bad part gives
\[
 \|Q_W^\beta r_{a:b}\|_{2,\beta}
 \le C W^c\left(e^{-c_\beta W}+\frac{n^3}{s_a^2}\right)n^{-m/2}
       +O(n^{-D}).
 \tag{E.43}
\]
In particular the support of the test vector has contributed no volume factor.

\subsubsection{Peeling the scales}

Take $D>2K+30$, $W=\lceil A\log n\rceil$ and
\[
 L_0=0,\qquad L_i=Kn\lceil A's_i^2\log n\rceil .
\]
Choose $A,A'$ large depending on $D,K,\beta$ and use the preceding window estimates with upper coefficient $A+1$. For $d\ge W+L_{i-1}$ move the groups of indices below $i$ to the testing side of the pairing with $r_{1:K}$, using commutation. In each inverse word project after each row onto the half-chain enlarged by $\lceil A's_{i-1}^2\log n\rceil$ sites for $i>1$. By (E.18) the loss is at most $C (s_K+1)^{3/4}n^{-c_\beta A'}$ per row. Projections and exact inverse rows have norm one, so the losses add over at most $Kn$ rows. The resulting averaged vector has norm at most one and lies in $\operatorname{Ran}Q_W^\beta$. For $i=1$ no row is moved. Thus
\[
 \|Q_d^\beta r_{1:K}\|_{2,\beta}
 \le \|Q_W^\beta r_{i:K}\|_{2,\beta}+O(n^{-D})
 \le C(\log n)^c\frac{n^3}{s_i^2}n^{-(K-i+1)/2}+O(n^{-D}).
 \tag{E.44}
\]
In (E.41) the interval $[W+L_{i-1},W+L_i)$ therefore costs, apart from $O(\sqrt{L_K}n^{-D})$, at most
\[
 C(\log n)^{c+1}\frac{n^{7/2}}{s_i}n^{-(K-i+1)/2}
 \le C(\log n)^{c+1}n^{-K/2-1/2-(i-1)/K}.
\]
For the shell starting at $W+kL_K$, $k\ge1$, move all groups and allow $\lfloor k L_K/(2Kn)\rfloor$ sites per row. The remaining gap to $j$ is at least $W+kL_K/2-O(1)$. Equations (E.18) and (E.42) bound the projection there by
$C n^{c_K}n^{-c_\beta A'k}+Ce^{-c_\beta(W+kL_K/2)}$.
After multiplication by $\sqrt{L_K}=O_{K,A'}(n^{K/2+5-1/K}\sqrt{\log n})$ (whose $\sqrt{A'}$ factor is absorbed by $n^{-c_\beta A'k}$), the sum is $O(n^{-K/2})$ for sufficiently large $A'$. For $2\le d<W$ use (E.43) separately at window length $d$. The sum is bounded by
\[
 C n^{-K/2}\left(\sum_{d\ge2}d^ce^{-c_\beta d}+n^{-5}W^{c+1}\right)+O(Wn^{-D}).
\]
For $d=0,1$ use the single-density estimate following (E.40). This proves the uniform-momentum estimate without logarithmic loss,
\[
 \mathfrak N_\beta(r_{1:K})\le C_{K,\beta}n^{-K/2}.
 \tag{E.45}
\]

\subsubsection{Primitive and upper bounds}

Define
\[
 b_{s,n}=\frac1n\sum_{l=1}^{n-1}\sum_{v=0}^{l-1}\mathcal T_s^v b_{s,0}^z,
 \qquad C^{(0)}=0,\qquad C^{(i)}=\mathcal A_i C^{(i-1)}-b_{s_i,n}.
\]
By (E.20), $\mathcal L b_{s_i,n}=(\mathcal A_i-1)j$. Commutation with the generator and the triangle inequality give
\[
 \begin{aligned}
 j-\mathcal LC^{(K)}&=r_{1:K},\\
 \mathfrak N_\beta(C^{(K)})&\le C_\beta n\sum_{i=1}^K s_i^2
 \le C_{K,\beta} n^{K+10-2/K}\le C_{K,\beta}n^{K+10}.
 \end{aligned}
 \tag{E.46}
\]

We specify the spectral convention. Dynamics acts unitarily on each extensive completion. Indeed the finite-range Lieb--Robinson bound \cite{LiebRobinson1972} approximates a fixed local time translate on the interval enlarged by $l$ with operator error $C_X e^{v|t|-cl}$. Together with (E.12) this gives convergent translation sums by successive differences, locally uniformly in time. For Hermitian entries the KMB squared norm is bounded by the GNS squared norm by the logarithmic-mean inequality proved below, and general local entries can be split into Hermitian parts. Thus invariance and strong continuity pass from local time correlations to the completions. Integrating the local Heisenberg equation gives the stated generator on local classes. For Hermitian densities the open-chain extensive correlations per site converge to the same forms at each fixed time. For fixed separation this follows from bulk convergence and real and imaginary time localization. For summable domination at separation $d$, use the imaginary-time translate of the fixed unevolved entry in (E.2) and truncate both translates at $d/3$, then apply (E.11). The bounds are uniform up to an open endpoint. In particular, for each fixed $\eta>0$, stationarity and the uniform static clustering bound $N^{-1}\|J_N^z\|_{\rho_N,\natural}^2\le C_\beta$ (together with the $O_{\beta,t}(N^{-1})$ boundary-anchor error at fixed $t$) justify dominated convergence in the time integral $\int_0^\infty e^{-\eta t}(\cdot)\,dt$, so the finite-volume Abel conductivities converge to $D_{\beta,\natural}^{\rm raw}(\eta)$ in the thermodynamic limit. This also justifies the spectral limits used below.

Let $\mu_G,\mu_K$ be the spectral measures of $J^z$ for $-i\mathcal L$ in the two forms. For an even kernel one may replace $\mu_G$ by its symmetrization $\mu_{\rm sym}$. With $\mu=\mu_\natural$ define
\[
 \begin{aligned}
 D_{\beta,\natural}^{\rm raw}(\eta)
 &=\int_0^\infty e^{-\eta t}\operatorname{Re}(J^z(t),J^z)_{\natural,*}\,dt
 =\int\frac{\eta}{\omega^2+\eta^2}\,d\mu(\omega),\\
 Q_t^z&=\int_0^t J^z(u)\,du,\qquad
 \Sigma_{\beta,\natural}^2(t)=\chi_\beta^{-1}\|Q_t^z\|_{\natural,*}^2
 =\chi_\beta^{-1}\int\frac{4\sin^2(\omega t/2)}{\omega^2}\,d\mu(\omega).
 \end{aligned}
 \tag{E.47}
\]
When the form is unspecified we use KMB, whose current autocorrelation is real. For a Hermitian sum $X$ the KMB weights in an energy basis with probabilities $p_m$ are the logarithmic means $\int_0^1 p_m^u p_n^{1-u}\,du\le(p_m+p_n)/2$. Summing against $|X_{mn}|^2$ gives $\|X\|_{K,*}\le\|X\|_{G,*}$ in the limit. In fact if $v$ is Hermitian, $X=\sum_x a_x\theta_x v$ and the coefficients are complex, then
\[
 \|X\|_K^2\le\tfrac12(\|X\|_{2,\beta}^2+\|X^\dagger\|_{2,\beta}^2)
 \le \mathfrak N_\beta(v)^2\|a\|_{\ell^2}^2 .
\]
Both (E.45) and (E.46) therefore hold also with the KMB norm in the momentum supremum, and the same conclusion applies to Hermitian graph approximations.

In the spectral representation put $C=[C^{(K)}]$ and $E=[r_{1:K}]$. The pointwise inequality
$\|i\omega C+E\|^2\le(\omega^2+\eta^2)(\|C\|^2+\eta^{-2}\|E\|^2)$
gives
\[
 D_{\beta,\natural}^{\rm raw}(\eta)\le
 \eta\|C\|_{\natural,*}^2+\eta^{-1}\|E\|_{\natural,*}^2
 \le C_{K,\beta}(\eta n^{2K+20}+\eta^{-1}n^{-K}).
\]
Choose $n\asymp\eta^{-2/(3K+20)}$. Since
$4\sin^2(\omega t/2)/\omega^2\le\min(t^2,4/\omega^2)\le5t^2/(1+\omega^2t^2)$,
\[
 D_{\beta,\natural}^{\rm raw}(\eta)\le C_{K,\beta}\eta^{-p_K},
 \qquad
 \Sigma_{\beta,\natural}^2(t)\le 5\chi_\beta^{-1}tD_{\beta,\natural}^{\rm raw}(1/t)
 \le C_{K,\beta}t^{1+p_K},\qquad p_K=\frac{K+20}{3K+20}.
 \tag{E.48}
\]
Taking $K$ sufficiently large for each $\varepsilon>0$ proves the upper bounds with powers $1/3+\varepsilon$ and $4/3+\varepsilon$, respectively.

\subsection{Localized primitives with polynomial operator-norm control}

\textbf{Localization lemma.} For all sufficiently large integers $R$ there exist translates of a Hermitian rotation vector $\mathbf C_0$ such that, with $\mathbf E_x=\mathbf j_x-\mathcal L\mathbf C_x$ and $\nu_K=K/(2(K+10))$,
\[
 \begin{aligned}
 \operatorname{supp} C_x^a,\ \operatorname{supp} E_x^a
 &\subset [x-M,x+M]\subset[x-R/10,x+R/10],\qquad M=\lfloor R/20\rfloor,\\
 \mathfrak N_\beta(C_0^a)&\le C_{K,\beta}R,\qquad
 \mathfrak N_\beta(E_0^a)\le C_{K,\beta}R^{-\nu_K},\\
 \|C_0^a\|_\infty&\le CKn s_K,\qquad
 \|E_0^a\|_\infty\le C(1+RKn s_K),\qquad
 n=\lfloor(R/100)^{1/(K+10)}\rfloor .
 \end{aligned}
 \tag{E.49}
\]

\textbf{Proof.} Use (E.46) in all three components. In each word truncate the initial auxiliary magnetization to $m=\lfloor R/(100Kn)\rfloor$ sites and each further row to its current support enlarged by $m$ sites on the left. Take normalized auxiliary trace immediately after each row. The total number of rows including the initial magnetization is at most $Kn$. The support lies within distance $Kn m$ of the origin and the commutator adds at most one site on either side, strictly inside the stated margin for large $R$. These maps preserve Hermiticity and rotation covariance. Each is a unitary conjugation followed by a unital completely positive contraction in operator norm. The starting $T^a$ has norm $s_i$ and the sum of absolute coefficients of all words is at most $K(n-1)/2$. This gives the first operator bound. Commuting with at most $2M+2$ bonds gives the second, so both are bounded by fixed polynomials in $R$.

By (E.21), $m/q_{s_K}^2\ge c_K n^{2/K}$. Compare a truncated word to its exact value by propagating the accumulated error with the exact GNS unitary at each step. The new error is the truncation of a row on the already localized input, of GNS norm at most its operator norm $s_K$. Equations (E.13) and (E.16) bound that error by $C_\beta s_K(s_K+1)^{3/4}e^{-c_\beta m/q_{s_K}^2}$. The initial error uses the rank-one bound. Hence for the approximation $C[k]$ with $km$ sites per increment,
\[
 \|C[k]-C^{(K)}\|_{2,\beta}
 \le C_{K,\beta} n^{c_K}e^{-c_{K,\beta} k n^{2/K}}\quad(k\ge1).
\]
In particular no fixed comparison factor is raised to the number of rows. The difference $C[k+1]-C[k]$ is centered and supported on $O((k+1)R)$ sites. Apply both bounds in (E.12) and sum these differences. The error of $C[1]$ is $O_{K,\beta,D}(R^{-D})$ for every fixed $D$ in $\mathfrak N_\beta$ and in $\mathfrak N_\beta$ after $\mathcal L$, by closedness and the GNS limit. Equations (E.45)--(E.46) give (E.49) with $C_0^a=C[1]$ in the corresponding component. $\square$

\subsection{Thermal two-cluster norm bound and quadratic both-endpoint Yangian correction $Z_R$}

\subsubsection{Two separated factors}

For centered translated densities $U_x,V_x$ and a finitely supported sequence on \textbf{positive ordered distances} define
\[
 \mathcal B_f(U,V)=\sum_{x\in\mathbb Z}\sum_{r\ge1}f_r
 \big(U_x V_{x+r}-\omega_\beta(U_x V_{x+r})1\big).
\]
For vectors $\mathcal B_f(\mathbf U,\mathbf V)$ denotes the $z$ component of the cross product in this order, namely $\mathcal B_f(U^x,V^y)-\mathcal B_f(U^y,V^x)$. It is centered by rotation invariance.

\textbf{Two-cluster lemma.} If the support radii are at most $R/10$ and $\operatorname{supp} f\subset[R,3R+2]$, then
\[
 \|\mathcal B_f(U,V)\|_{G,*}
 \le (1+C_\beta e^{-c_\beta R})\|f\|_2\mathfrak N_\beta(U)\mathfrak N_\beta(V).
 \tag{E.50}
\]
The same bound holds in KMB for Hermitian factors and real $f$. For complex inputs the KMB squared norm is at most the average of the two GNS squared bounds for the sum and its adjoint. For cross products the bounds apply componentwise.

\textbf{Proof.} Put $G_U(y)=\omega_\beta(U_0^\dagger U_y)$ and define $G_V$ similarly. For fixed $r,r'$ write $z=y+r'-r$. Compare the summand
\[
 \langle\widetilde{U_0V_r},\widetilde{U_yV_{y+r'}}\rangle_G
 \quad\text{with}\quad G_U(y)G_V(z).
\]
If $|y|,|z|\le R/3$, both $U$ supports lie to the left of both $V$ supports with gap at least $2R/15-O(1)$. Commuting different clusters and applying (E.11) to $U_0^\dagger U_y$ and $V_r^\dagger V_{y+r'}$ gives the product up to $Ce^{-cR}\|U\|_{2,\beta}^2\|V\|_{2,\beta}^2$. The two subtracted pair means are exponentially small by centering. If $|y|>R/3$ the leftmost factor is separated from the other three by at least $2R/15-O(1)$, since the two ordered pairs have the same orientation. If $|z|>R/3$ the rightmost factor has this property. Isolate that centered factor. The product of two-point functions is exponentially small as well.

For the three remaining factors in this last estimate, (E.11) bounds their relative trace norm by the GNS norm of the remaining single entry times that of the complete pair. For example, after isolating $U_0^\dagger$ use
\[
 m_\rho(V_r^\dagger U_y V_{y+r'})
 \le\|V\|_{2,\beta}\|U_y V_{y+r'}\|_{2,\beta}
 \le C_\beta\|U\|_{2,\beta}\|V\|_{2,\beta}^2 .
\]
The second inequality follows from (E.4) applied to the product of the two separated positive squares. If the isolated entry is undaggered use the complete first pair as the first argument of the same inequality. For $|y|>10R$ separate the two complete pairs in the centered covariance, obtaining a summable $Ce^{-c|y|}$ times the same squared norms. The comparison product has the same tail. Consequently, after summation in $y$ the absolute error is at most $Ce^{-cR}\|U\|_{2,\beta}^2\|V\|_{2,\beta}^2$ with a decreased $c$. In particular, ordinary operator-norm clustering alone gives $O_{K,\beta}(\operatorname{poly}(R)e^{-c_\beta R})$ for (E.49), without any comparison between the trace and Gibbs state on an interval of length proportional to $R$.

With $\widehat f(p)=\sum_r f_re^{-ipr}$ the main term in the squared norm is exactly
\[
 \begin{aligned}
 &\sum_{r,r',y}\overline f_r f_{r'}G_U(y)G_V(y+r'-r)\\
 &\hspace{12mm}=\int_{-\pi}^{\pi}|\widehat f(-p)|^2
       \widehat G_U(-p)\widehat G_V(p)\,\frac{dp}{2\pi}.
 \end{aligned}
 \tag{E.51}
\]
Indeed the inverse transform of $G_V$ contributes $e^{ip(r'-r)}$ after summing $y$. The sign applies also to complex $f$. The correlation sequences are summable and positive definite. Testing (E.3) with normalized plane waves on growing intervals gives $0\le\widehat G_U(p)\le\mathfrak N_\beta(U)^2$, and likewise for $V$. Parseval bounds (E.51). The errors cost at most $\|f\|_1^2\le(2R+3)\|f\|_2^2$ times the preceding uniform estimate, and $\|U\|_{2,\beta}\le\mathfrak N_\beta(U)$. Taking square roots yields (E.50). The KMB inequalities follow from the logarithmic-mean bound, since the separated factors commute within each pair. $\square$

\subsubsection{Cancellation at both ends}

For integer $R$ set
\[
 \begin{gathered}
 d_r=\frac{(R-|r-2R|)_+}{R^2},\qquad f_r=\sum_{u\ge r}d_u\quad(r\ge1),\\
 a_r=d_{r-1},\qquad b_r=-d_r,\qquad c_r=d_r-d_{r-1}.
 \end{gathered}
 \tag{E.52}
\]
The triangular sum is one, $0\le f_r\le1$, and $f_r=1$ for $1\le r\le R+1$. The other three kernels are supported in $[R,3R+2]$. Summing the squares of the two linear pieces gives
\[
 a_{r+1}-a_r=b_{r-1}-b_r=c_r,\quad
 \|a\|_2^2=\|b\|_2^2=\frac{2R^2+1}{3R^3}\le R^{-1},
 \qquad \|c\|_2^2=2R^{-3}.
 \tag{E.53}
\]
Define the extensive Hermitian trial charge
\[
 \begin{aligned}
 F_0&=\mathcal B_f(\mathbf S,\mathbf S),\\
 Z_R&=F_0-\mathcal B_a(\mathbf C,\mathbf S)
           -\mathcal B_b(\mathbf S,\mathbf C)
           +\mathcal B_c(\mathbf C,\mathbf C).
 \end{aligned}
 \tag{E.54}
\]
The short distances in $F_0$ require a separate summation. Split $r\ge1$ into $[2^j,2^{j+1})$ up to $3R$. On each sufficiently large shell apply (E.50) at scale $2^j$ to single-site spins, whose $\mathfrak N_\beta$ is bounded by (E.12). The shell costs at most $C_\beta 2^{j/2}$, and the finitely many small shells have bounded norm by (E.12). The geometric sum gives $\|F_0\|_{G,*}\le C_\beta\sqrt R$.

Applying continuity to $F_0$ and shifting the first or second endpoint produces coefficients $f_{r-1}-f_r$ and $f_{r+1}-f_r$ away from contact. The contact in its original order is
\[
 f_1\sum_x(-\mathbf j_x\times\mathbf S_{x+1}
                   +\mathbf S_x\times\mathbf j_x)^z
 =\frac{f_1}{2}\sum_x(S_x^z-S_{x+1}^z)=0 .
\]
Indeed the summand before multiplication by $f_1$ is $i[h_x,j_x^z]$, equal to the indicated difference divided by two since $j_x^z=(i/2)(S_x^z-S_{x+1}^z)P_{x,x+1}$ and the swap reverses this difference. Thus $\mathcal LF_0=\mathcal B_a(\mathbf j,\mathbf S)+\mathcal B_b(\mathbf S,\mathbf j)$. Using (E.53) gives
\[
 \begin{aligned}
 \mathcal L\mathcal B_a(\mathbf C,\mathbf S)
 &=\mathcal B_a(\mathbf j-\mathbf E,\mathbf S)+\mathcal B_c(\mathbf C,\mathbf j),\\
 \mathcal L\mathcal B_b(\mathbf S,\mathbf C)
 &=\mathcal B_b(\mathbf S,\mathbf j-\mathbf E)+\mathcal B_c(\mathbf j,\mathbf C),\\
 \mathcal L\mathcal B_c(\mathbf C,\mathbf C)
 &=\mathcal B_c(\mathbf j-\mathbf E,\mathbf C)+\mathcal B_c(\mathbf C,\mathbf j-\mathbf E).
 \end{aligned}
\]
Consequently the following identity holds after spatial summation,
\[
 \mathcal L Z_R=
 \mathcal B_a(\mathbf E,\mathbf S)+\mathcal B_b(\mathbf S,\mathbf E)
 -\mathcal B_c(\mathbf C,\mathbf E)-\mathcal B_c(\mathbf E,\mathbf C).
 \tag{E.55}
\]
The contact cancellation uses equality of translates in the extensive space. In particular no open-chain boundary term is discarded in a local operator identity. By (E.49), (E.50) and (E.53), in either metric,
\[
 \begin{aligned}
 \|Z_R\|_{\natural,*}
 &\le C_{K,\beta}\big(\sqrt R+R^{-1/2}R+R^{-3/2}R^2\big)
 \le C_{K,\beta}\sqrt R,\\
 \|\mathcal L Z_R\|_{\natural,*}
 &\le C_{K,\beta}\big(R^{-1/2}R^{-\nu_K}
              +R^{-3/2}R R^{-\nu_K}\big)
 \le C_{K,\beta}R^{-1/2-\nu_K}.
 \end{aligned}
 \tag{E.56}
\]

\subsubsection{The Ward identity and the open-chain susceptibility}

Write $X_{xy}=(\mathbf S_x\times\mathbf S_y)^z$ for $x<y$ and $C_r(\beta)=\omega_\beta(S_0^zS_r^z)$. We prove
\[
 \begin{aligned}
 \mathcal O_\beta
 &:=\sum_{r\ge1}(J^z,[X_{0r}])_{K,*}
 =\lambda\chi_{\rm edge}(\beta)>0,\qquad \lambda=\tfrac12,\\
 \chi_{\rm edge}(\beta)
 &:=\lim_{L\to\infty}\omega_{\beta,[1,L]}^{\rm open}
                    (S_1^z S_{\rm tot}^z).
 \end{aligned}
 \tag{E.57}
\]
This is the exact overlap for the full ordered Yangian sum, understood through its absolutely convergent current pairing. We keep the cutoff error explicit for $F_0$.

Differentiating the integrand of (E.2) and using cyclicity at the two endpoints gives
\[
 \beta\langle\mathcal LA,B\rangle_K=-i\omega_\beta([A^\dagger,B]).
 \tag{E.58}
\]
This holds in finite volume and passes to the bulk for local entries by imaginary-time locality. For $q_z=\langle j_z^z,X_{0r}\rangle_K$, continuity and the on-site spin commutators give
\[
 \beta(q_{z-1}-q_z)=2C_r(\beta)(\delta_{z0}-\delta_{zr}).
\]
Indeed $-i[S_0^z,X_{0r}]=S_0^xS_r^x+S_0^yS_r^y$ and the other commutator has the opposite sign. For $\beta\ne0$ clustering gives zero constants on both exterior half-lines, so $q_z=-2C_r/\beta$ for $0\le z<r$ and vanishes elsewhere. Hence
\[
 (J^z,[X_{0r}])_{K,*}=-\frac{2r}{\beta}C_r(\beta),\qquad
 \mathcal O_\beta=-\frac2\beta\sum_{r\ge1}r C_r(\beta).
 \tag{E.59}
\]
The series converges absolutely by (E.11). At $\beta=0$ all unmatched sites have trace zero, giving $(J^z,[X_{0r}])_{*,0}=\delta_{r1}/8$.

On $[1,L]$ put $Y_L=\sum_{x<y}X_{xy}$, $k=\lfloor L/2\rfloor$ and $M_k=\sum_{x=1}^k S_x^z$. For each bond the two terms of $Y_L$ connecting its endpoints to a common third site contain the total spin of the bond and commute with $h_x$. The only surviving commutator is $i[h_x,j_x^z]$ computed above. Consequently
\[
 \mathcal L Y_L=\tfrac12(S_1^z-S_L^z),\qquad
 \mathcal L M_k=-j_k^z,\qquad
 \langle j_k^z,Y_L\rangle_K
 =\tfrac12\langle M_k,S_1^z-S_L^z\rangle_K .
 \tag{E.60}
\]
The last equality uses invariance of the form. Since $S_{\rm tot}^z$ commutes with the open Hamiltonian, the last pairing before the factor $1/2$ differs from $\omega_{\beta,[1,L]}^{\rm open}(S_1^z S_{\rm tot}^z)$ by at most $Ce^{-cL}$, from the two omitted sums of local KMB correlations across half the chain. On the left, (E.58) with $M_k$ gives, for $\beta\ne0$,
\[
 \langle j_k^z,Y_L\rangle_K
 =-\frac2\beta\sum_{x\le k<y}\omega_{\beta,[1,L]}^{\rm open}(S_x^z S_y^z).
\]
Pairs with both endpoints on the left cancel and those on the right commute. There are at most $r$ crossing pairs of length $r$, exactly $r$ for fixed $r$ and large $L$. Their contributions before the prefactor are dominated by $Cr e^{-cr}$. Bulk convergence and dominated convergence give (E.59) as the limit. This proves existence and the equality in (E.57). At $\beta=0$ the edge susceptibility is $1/4$ directly.

We next prove strict positivity. For the sign of $C_1$ put $p_L(\beta)=L^{-1}\log Z_L$. Its derivative is minus the mean energy per site and its second derivative the energy variance per site. Bulk convergence gives $\lim_L p_L'(\beta)=-3C_1(\beta)$. On even chains choose the tensor product of eigenbases of the disjoint dimer Hamiltonians, taking the singlet and the three triplet Bell states, all with maximally mixed one-site marginals. Every inter-dimer bond has zero diagonal expectation in this basis. Jensen's inequality on each diagonal entry of the Gibbs exponential gives
\[
 p_L(\beta)\ge\tfrac12\log\big(e^{3\beta/4}+3e^{-\beta/4}\big)>\log2
 \qquad(\beta\ne0).
\]
The strict inequality follows from strict convexity of the exponential and the zero average dimer energy at the trace. Convexity of $p_L$ and $p_L(0)=\log2$ give $\beta p_L'(\beta)\ge p_L(\beta)-p_L(0)$. Thus $C_1<0$ for $\beta>0$ and $C_1>0$ for $\beta<0$.

For $\beta<0$ the Gibbs matrix is a positive scalar times $\exp((|\beta|/2)\sum_x P_{x,x+1})$. The expansion in nearest-neighbor transpositions has nonnegative coefficients. Following each spin index along a permutation cycle gives
\[
 \frac{\operatorname{Tr}(S_x^z S_y^z P_\pi)}{\operatorname{Tr} P_\pi}
 =\tfrac14\,\mathbf 1_{\{x,y\ {\rm on\ the\ same\ cycle}\}} .
\]
Indeed separate cycles contain a traceless insertion, and a common cycle contains $(S^z)^2=1/4$. This proves $C_r\ge0$. In fact $C_r>0$ for every fixed $r\ge1$. Restrict the expansion to words using no bond joining $[0,r]$ to its exterior. The resulting numerator is that of the cut system, whose interval contribution is positive from the word of successive transpositions along $[0,r]$, a single cycle. The cut partition function divided by the full one is bounded below uniformly in the exterior lengths by the cut comparison, also for the permutation Hamiltonian differing by a scalar per bond. Thus strict positivity persists in the limit. Equation (E.59) gives $\mathcal O_\beta\ge 2C_1/|\beta|>0$.

For $\beta>0$ reflect a symmetric open chain across the bond $(0,1)$ and compose reflection with the on-site map $A\mapsto(i\sigma^y)\overline A(i\sigma^y)^\dagger$ in the $S^z$ basis. This conjugate-linear multiplicative map $\Theta$ sends $S_{-i}^a$ to $-S_{i+1}^a$. The closed cone generated by $X\Theta(X)$, $X$ on the left, is closed under multiplication because the two halves commute. Its trace is nonnegative since the trace of each generator is $|\operatorname{Tr}_{\rm left}X|^2$. The product of the internal Gibbs factors has this form, and the crossing exponent satisfies
\[
 -\beta h_0=\beta\sum_a S_0^a\Theta(S_0^a).
\]
Its exponential belongs to the cone by the power series, also with $\beta$ replaced by $\beta/n$. The Lie product formula puts the entire Gibbs matrix in the cone. Multiplying by $X\Theta(X)$ and taking the trace proves reflection positivity, preserved in the bulk limit.

Taking $X=\sum_{i\ge0}v_i S_{-i}^z$ with finite support proves that $[m_{i+j}]_{i,j\ge0}$ is positive semidefinite for $m_j=-C_{j+1}$. We give the moment argument to control the sign of the weighted sum. Define $\varphi(z^j)=m_j$ on polynomials in a real variable. For every polynomial $P$, the numbers $b_n=\varphi(z^{2n}|P|^2)$ are nonnegative, satisfy $b_n^2\le b_{n-1}b_{n+1}$ by Cauchy--Schwarz, and obey $b_n\le C_P q^{2n}$ for a fixed $q<1$ by clustering. If $b_0=0$ then $b_1=0$. Otherwise, when $b_1>0$, the ratios are nondecreasing and $b_n\ge b_0(b_1/b_0)^n$. In every case $b_1\le q^2 b_0$. Multiplication by $z$ consequently descends to a bounded symmetric, hence self-adjoint, operator of norm at most $q$ on the completion modulo null polynomials. Its spectral measure $\nu$ at $1$ represents $m_j$ on $[-q,q]$. Uniform convergence gives
\[
 -\sum_{r\ge1}r C_r=\int\frac{d\nu(z)}{(1-z)^2}
 \ge \tfrac14\nu(\mathbb R)=-\tfrac14 C_1.
\]
Together these arguments prove
\[
 \displaystyle
 \lambda\chi_{\rm edge}(\beta)=\mathcal O_\beta\ge
 \begin{cases}
 -C_1(\beta)/(2\beta)>0,&\beta>0,\\
 1/8,&\beta=0,\\
 2C_1(\beta)/|\beta|>0,&\beta<0 .
 \end{cases}
 \tag{E.61}
\]

\subsubsection{Finite radius and the exact support of the current pairing}

By (E.59) and the plateau of $f$, for $\beta\ne0$ we have the exact formula
\[
 (J^z,F_0)_{K,*}
 =\lambda\chi_{\rm edge}(\beta)
   +\frac2\beta\sum_{r\ge1}r(1-f_r) C_r(\beta)
 =\lambda\chi_{\rm edge}(\beta)+O_\beta(e^{-c_\beta R}).
 \tag{E.62}
\]
The distinction between the full sum and its cutoff is necessary. For $\beta<0$ the displayed remainder is strictly negative at every finite $R$ by the permutation argument. At $\beta=0$ the overlap is exactly $1/8$.

Consider one product $B=U_0V_r$ in a correction term of (E.54), with both factors centered. Their gap is at least $4R/5-O(1)$. For fixed $R$ put $q_z=\langle j_z^z,B\rangle_K$. Equation (E.58) gives the exact difference equation
\[
 \beta(q_{z-1}-q_z)=-i\omega_\beta([S_z^z,U_0V_r]).
 \tag{E.63}
\]
For $\beta\ne0$ both exterior half-lines have constant $q_z$ away from the supports. These constants are zero by KMB clustering at fixed $R$. Thus the pairing has at most $O(R)$ possibly nonzero positions. On the first support the right side is the expectation of $-i[S_z^z,U_0]V_r$, and on the second it is that of $-i U_0[S_z^z,V_r]$. The distant factor is centered, so the magnitude is at most $C_\beta e^{-c_\beta R}\|U_0\|_\infty\|V_r\|_\infty$. Summing the differences from the exterior and then the pairings costs at most $C_\beta R^2$. By (E.49) and the finite kernel sums this yields an exponentially small total even after summing over $r$. For $\beta=0$ each current misses at least one centered factor, giving zero directly by product trace. We obtain
\[
 \displaystyle
 (J^z,Z_R)_{\beta,{\rm KMB}}
 =\tfrac12\chi_{\rm edge}(\beta)+O_{K,\beta}(e^{-c_\beta R}),
 \qquad (J^z,Z_R)_{*,0}=\tfrac18 .
 \tag{E.64}
\]
Here $(\cdot,\cdot)_{\beta,{\rm KMB}}=(\cdot,\cdot)_{K,*}$ for extensive quantities. In particular the absolute overlap is at least $\chi_{\rm edge}(\beta)/4$ once $R$ is sufficiently large.

\subsection{Matching all-temperature lower bound and pointwise finite-temperature MSD}

\subsubsection{Spectral comparison and the lower estimate}

In finite volume let $\omega=E_m-E_n$ for a matrix entry $J_{mn}^z$. The GNS weight is $p_n$, the KMB weight is $(p_n-p_m)/(\beta\omega)$, and the symmetrized GNS weight is $(p_n+p_m)/2$. All quotients at zero are taken by continuity. Thus the unsymmetrized KMS factor and the even comparison are
\[
 d\mu_G(\omega)=\frac{\beta\omega}{1-e^{-\beta\omega}}\,d\mu_K(\omega),
 \qquad
 d\mu_K(\omega)=w_\beta(\omega)\,d\mu_{\rm sym}(\omega),
 \qquad w_\beta(\omega)=\frac{\tanh(\beta\omega/2)}{\beta\omega/2}.
 \tag{E.65}
\]
The thermodynamic identities follow by weak convergence of the per-site finite-volume measures. Indeed their Fourier transforms converge at each fixed time by the correlation argument preceding (E.47), including at zero, and the limiting transforms are continuous. Equivalently, the second moments are uniformly bounded by the per-site squared norms of $\mathcal LJ_L^z$, sums of fixed-range centered densities with bounded endpoint terms, by (E.11) and the Hermitian KMB bound. Tightness and uniqueness of Fourier transforms then give the same conclusion. For the unbounded first multiplier one first tests with compactly supported continuous functions. For either sign of $\beta$,
\[
 0<w_\beta\le1,\qquad
 1-w_\beta\le\beta^2\omega^2/12,
\]
by integrating $1-(\tanh x)'=\tanh^2x\le x^2$ from zero. In particular
\[
 \begin{aligned}
 0\le D_{\beta,G}^{\rm raw}(\eta)-D_{\beta,K}^{\rm raw}(\eta)
 &\le\frac{\beta^2\eta}{12}\|J^z\|_{G,*}^2,\\
 0\le\Sigma_{\beta,G}^2(t)-\Sigma_{\beta,K}^2(t)
 &\le\frac{\beta^2}{3\chi_\beta}\|J^z\|_{G,*}^2 .
 \end{aligned}
 \tag{E.66}
\]

Apply spectral Cauchy--Schwarz in KMB with the positive weight $\eta/(\omega^2+\eta^2)$ on the current and its reciprocal on $Z_R$. Equations (E.56) and (E.64) give
\[
 \begin{aligned}
 \chi_{\rm edge}(\beta)^2/16
 &\le |(J^z,Z_R)_{K,*}|^2\\
 &\le D_{\beta,K}^{\rm raw}(\eta)
       \big(\eta\|Z_R\|_{K,*}^2+\eta^{-1}\|\mathcal LZ_R\|_{K,*}^2\big)\\
 &\le C_{K,\beta}D_{\beta,K}^{\rm raw}(\eta)
          \big(\eta R+\eta^{-1}R^{-1-2\nu_K}\big).
 \end{aligned}
\]
Choose $R=\lceil\eta^{-1/(1+\nu_K)}\rceil$. Both terms are $O(\eta^{\nu_K/(1+\nu_K)})$. Combining with (E.48) and (E.66) yields
\[
 \displaystyle
 c_{K,\beta}\eta^{-b_K}\le D_{\beta,K}^{\rm raw}(\eta)
 \le D_{\beta,G}^{\rm raw}(\eta)\le C_{K,\beta}\eta^{-p_K},
 \qquad b_K=\frac K{3K+20},\qquad p_K=\frac{K+20}{3K+20}.
 \tag{E.67}
\]
For each $\varepsilon>0$ choose $K$ first and then let $\eta$ decrease. This proves, for both forms,
\[
 c_{\beta,\varepsilon}\eta^{-1/3+\varepsilon}
 \le D_{\beta,\mathrm{XXX}}^{\rm raw}(\eta)
 \le C_{\beta,\varepsilon}\eta^{-1/3-\varepsilon},
 \qquad
 \lim_{\eta\downarrow0}
 \frac{\log D_{\beta,\mathrm{XXX}}^{\rm raw}(\eta)}{\log(1/\eta)}=\frac13 .
 \tag{E.68}
\]
There is no zero-frequency atom since $\mu(\{0\})=\lim_{\eta\downarrow0}\eta D^{\rm raw}(\eta)=0$. At the trace the susceptibility-normalized diffusivity is $\mathscr D(\eta)=4D^{\rm raw}(\eta)$.

\subsubsection{The dynamical second moment at every time}

To relate (E.47) to spin spreading, let $P_\natural(x,t)$ and $H_\natural(x,t)$ denote the real parts of the local correlations of $S_x^z(t)$ with $S_0^z$ and of $j_x^z(t)$ with $j_0^z$, respectively. Invariance moves one time derivative to the second entry with a minus sign. Applying continuity twice gives
\[
 \partial_t^2 P_\natural(x,t)
 =H_\natural(x-1,t)-2H_\natural(x,t)+H_\natural(x+1,t).
\]
Spatial moments and derivatives converge absolutely on compact time intervals by the same locality estimates as for (E.47), also for the fixed local derivatives. The real second moment is even in time since stationarity, conjugate symmetry and translation give $P_\natural(x,-t)=P_\natural(-x,t)$. Summing against $x^2$ gives second derivative $2\operatorname{Re}(J^z(t),J^z)_{\natural,*}$. Integrating twice gives exactly
\[
 \Sigma_{\beta,\natural}^2(t)
 =\frac1{\chi_\beta}\sum_{x\in\mathbb Z}x^2
      \big(P_\natural(x,t)-P_\natural(x,0)\big)
 =\chi_\beta^{-1}\|Q_t^z\|_{\natural,*}^2 .
 \tag{E.69}
\]
The subtraction is needed at general $\beta$. At the trace the static second moment vanishes and $\Sigma_{0,1}^2(t)=4\|Q_t^z\|_{*,0}^2=4\sum_x x^2\tau(S_x^z(t)S_0^z)$.

For either positive spectral measure in (E.47) let
\[
 F(r)=\mu([-r,r]),\qquad B(r)=\int_{|\omega|>r}\omega^{-2}\,d\mu(\omega).
\]
By splitting the resolvent at $r$ and using (E.67),
\[
 F(r)\ge c\eta^{1-b_K}-\eta^2 B(r),\qquad
 B(r)\le 2D^{\rm raw}(r)/r\le C r^{-1-p_K}.
\]
The first inequality holds throughout $0<\eta\le\eta_0(K,\beta)$. Take
$\eta=\delta(1+B(r))^{-1/(1+b_K)}$ with $\delta\le\eta_0$ and $\delta^{1+b_K}\le c/2$. Then $\eta^{1+b_K}B(r)\le c/2$, so at every sufficiently small $r$,
\[
 F(r)\ge c'(1+B(r))^{-(1-b_K)/(1+b_K)}
 \ge c''r^{q_K},\qquad
 q_K=(1+p_K)\frac{1-b_K}{1+b_K}
 =\frac{2(K+10)^2}{(3K+20)(K+5)} .
 \tag{E.70}
\]
For $X\in\{G,K\}$ write $\mu_{\beta,X}$ for $\mu_X$ in (E.47). The Abel kernel at $r$ is at least $1/(2r)$ on $[-r,r]$, so (E.67) gives $F(r)\le 2rD_{\beta,X}^{\rm raw}(r)\le C_{K,\beta}r^{1-p_K}$.
Combining this with (E.70) and taking $r\downarrow0$ at fixed $K$, then $K\to\infty$, gives $\displaystyle\lim_{r\downarrow0}\frac{\log\mu_{\beta,X}([-r,r])}{\log r}=\frac23$ since $1-p_K,q_K\to2/3$.

For $|\omega|\le1/t$ the variance kernel in (E.47) is bounded below by $4t^2/\pi^2$. Hence (E.48) and (E.70) imply
\[
 c_{K,\beta}t^{2-q_K}\le
 \frac{4t^2}{\pi^2\chi_\beta}F(1/t)
 \le\Sigma_{\beta,\natural}^2(t)
 \le C_{K,\beta}t^{1+p_K}.
\]
Since $q_K\to2/3$ and $p_K\to1/3$, for every $\varepsilon>0$ and all sufficiently large $t$,
\[
 \displaystyle
 c_{\beta,\varepsilon}t^{4/3-\varepsilon}
 \le\Sigma_{\beta,\mathrm{XXX}}^2(t)
 \le C_{\beta,\varepsilon}t^{4/3+\varepsilon},\qquad
 \lim_{t\to\infty}\frac{\log\Sigma_{\beta,\mathrm{XXX}}^2(t)}{\log t}
 =\frac43=\frac{2}{z_{\rm MSD}(\beta)}.
 \tag{E.71}
\]
This proves Theorem~\ref{thm:xxx-thermal}. The lower bound uses the spectral mass inside the first lobe of the variance kernel and requires no sign assumption on the time correlation.

\subsubsection{Quantitative specialization to the trace}

We give the dependence needed to let $K$ grow when $\beta=0$. There is an absolute $C_0$ such that for
\[
 n\ge (2K)^{C_0 K}
 \tag{E.72}
\]
the constants in (E.45), (E.46) and (E.49) can be bounded by $e^{C K\log(2K)}$ in the trace state. We verify this directly, so no quantitative uniformity in the thermal window comparison is required.

Use $W=2$ and work in the padded natural order of each word as in (E.30). No occupation cutoff is needed. The two-site intertwining argument in Step 1 gives $d_0=2$ also after each of the five projections. Put
\[
 E=\Phi_s+\tfrac13\mathrm{Id},\qquad
 h=d_0=2,\qquad b=100K,\qquad k_0=r=1000K^2 .
\]
Form $Y^\flat$ as in Step 2, cutting off only the number of odd auxiliary labels. By (E.28) and (E.31),
\[
 \|Y^{\rm nat}-Y^\flat\|_{\rm tr}
 \le\frac{(C K n^{-7})^{b/2}}{\sqrt{b!}},\qquad
 \sum_z e^{z/2}\|Y^\flat_z\|_{\rm tr}\le e^{50K+1}.
\]
Here the constants from the window estimate are absolute since $W=h=2$. With $M\le(K+1)n$ and $L=r+3\le1001K^2$, (E.32) gives
\[
 \Omega_r\le C\big(K^5 n^{-3}+K^{7/2}n^{-1/K}\big)
 \le C K^5 n^{-1/K}.
\]
We specify the uniformity in these estimates. Let $C_*\ge1$ dominate the absolute constants in the odd tail, the last bound for $\Omega_r$, the local threshold $q\ge C(u+L)$ and the prefactor in (B.13). Increase the absolute $C_0$ in (E.72) so that
\[
 n^{1/(2K)}\ge e^{200} C_* K^5 .
\]
This suffices for the local threshold since $(u+L)/q\le n^{-1/2-1/K}+1001K^2 n^{-4}$. We have $C_*K\le n^2$, $\Omega_r\le n^{-1/(2K)}$, $\sqrt M\le n$ and $C_*e^{50K+1}\le n$. Also $\log n\ge400K$ gives $(4/3)^{k_0}\le n^K$. In particular the initial odd tail is at most $n^{-5b/2}=n^{-250K}$.

Apply (B.13) directly with power $k_0$ and budget $r=k_0$. The sum over $k_0\le p<r$ is empty. There is just one stopping loss for the entire power, so
\[
 \begin{aligned}
 \|E^{k_0}Y^{\rm nat}\|_{\rm tr}
 &\le C_*\sqrt M\,\Omega_r^r e^{50K+1}
       +(4/3)^{k_0}n^{-250K}\\
 &\le n^{2-500K}+n^{-249K}\le n^{-200K}.
 \end{aligned}
\]
Exchange covariance in (E.23) and convexity now give $\|E^{k_0}Y\|_{\rm tr}\le n^{-200K}$ in the common order.

To estimate the Gram sum on this common representative, let $T=3E/4=(\mathrm{Id}+3\Phi_s)/4$, a trace-metric contraction, and $S_m=\sum_{\ell=0}^{m-1}\Phi_s^\ell$. Since $\mathrm{Id}-T=3(\mathrm{Id}-\Phi_s)/4$,
\[
 S_mY=\tfrac34(\mathrm{Id}-\Phi_s^m)\sum_{j=0}^{k_0-1}T^jY+S_mT^{k_0}Y .
\]
Thus $\|S_mY\|_{\rm tr}\le(3k_0/2)\|Y\|_{\rm tr}+mn^{-200K}$. By the exact trace identity in (E.33),
\[
 \begin{aligned}
 \left\|\frac1n\sum_{\ell=0}^{n-1}Y_\ell\right\|_{\rm tr}^2
 &=\frac{2}{n^2}\operatorname{Re}\sum_{m=1}^n\langle Y,S_mY\rangle_{\rm tr}
       -\frac1n\|Y\|_{\rm tr}^2\\
 &\le \frac{3k_0-1}{n}\|Y\|_{\rm tr}^2
       +(1+1/n)n^{-200K}\|Y\|_{\rm tr}.
 \end{aligned}
\]
Since $\|Y\|_{\rm tr}\le1$, the square root gives a version of the trace estimate in (E.25) with an additive error: leading constant at most $\sqrt{3000}\,K$ and additive error at most $\sqrt2\,n^{-100K}\le n^{-60K}$. The embedding is isometric at the trace. Only the absolute error used a sum of norms over words. The leading term retains the norm of their average.

The recursion (E.40) now costs at most $(C K)^K$ after rescaling $\mathsf U_m,\mathsf V_m,\mathsf W_m$ by $n^{m/2}$ and additionally multiplying $\mathsf V_m,\mathsf W_m$ by $s_a/n^{3/2},s_a^2/n^3$, respectively. Each rescaled step has coefficients bounded by $C K$ and the rescaled additive errors are at most $n^{-50K}$ since $s_K\le 2n^{K/2+9/2-1/K}$ by summing the relative rounding errors. In (E.43) the good part projects to zero by product trace. Use $W=2$ and $A'=C K$ in the peeling argument. By (E.18) the sum of propagation errors, including the far shells after multiplication by $\sqrt{L_K}$, is at most $n^{-10K}$ for sufficiently large absolute $C$, since the polynomial prefactors there are bounded by $n^{C'K}$ and the remaining trace pairing across a gap vanishes. The $K$ finite shells cost at most $(C K)^K K^2\sqrt{\log n}\,n^{-1/2}n^{-K/2}$ in total, and the first two levels cost $(C K)^K n^{-K/2}$. This proves the claimed bound for (E.45). Equation (E.46) uses only $Kn s_K^2$ up to an absolute factor.

For localization take $R=100 n^{K+10}$, so $m/q_{s_K}^2\ge c n^{2/K}/K$. The shell errors in the two norms of (E.12) are bounded by
$C(k+1)^2 n^{C K}\exp(-c k n^{2/K}/K)$ by the explicit support, word coefficient and row estimates of Appendix~E.2. Under (E.72) their sum is at most $n^{-10K}$, since $n^{2/K}/K$ dominates any required fixed multiple of $K\log n$ upon increasing $C_0$. This proves (E.49) at the chosen radii, and the same calculation applies with $100 n^{K+10}\le R<100(n+1)^{K+10}$ since the ratio of endpoints is bounded. At the trace the overlap is exact, and (E.50) has no clustering error for separated clusters at large $R$ by the product state.

It follows that (E.67) holds at $\beta=0$ with lower and upper prefactors $e^{\mp C K\log(2K)}$ whenever $L=\log(1/\eta)\ge C_1 K^2\log(2K)$. Indeed the upper choice of $n$ and the lower choice of $R$ then satisfy (E.72) with the prescribed rounding. Choose $K=\lfloor c\sqrt{L/\log L}\rfloor$ with small fixed $c>0$. Both $K\log(2K)$ and $L/K$ are $O(\sqrt{L\log L})$. For the time estimate choose the same $K$ at $L=\log t$ and $r=1/t$. In the proof of (E.70) one may use directly $\eta=e^{-C_2 K\log(2K)}r^{(1+p_K)/(1+b_K)}\le r$. This lies in the same validity range and makes $\eta^{1+b_K}B(r)$ at most half the lower prefactor by taking $C_2$ sufficiently large. Hence the lower mass prefactor loses at most $e^{C_3K\log(2K)}$, and $q_K=2/3+O(1/K)$. We have proved
\[
 \begin{aligned}
 \left|\log\big(\eta^{1/3}D_{0,\mathrm{XXX}}^{\rm raw}(\eta)\big)\right|
 &\le C\sqrt{L\log L},\qquad L=\log(1/\eta),\\
 \left|\log\big(t^{-4/3}\Sigma_{0,\mathrm{XXX}}^2(t)\big)\right|
 &\le C\sqrt{L\log L},\qquad L=\log t .
 \end{aligned}
 \tag{E.73}
\]

\textbf{Order of limits.} In the thermal argument we fix $\beta\in\mathbb R$ and take $\eta\downarrow0$, $r\downarrow0$ or $t\to\infty$ at fixed $K$ before letting $K\to\infty$.

\section{Complete Transport Phase Diagram of the One-Dimensional Spin-$1/2$ XXZ Chain}
\label{app:xxz}

At zero field and infinite temperature the dynamical exponent of the mean-square displacement is
\[
 z_{\rm MSD}(\Delta)=
 \begin{cases}
 1,&|\Delta|<1,\\
 3/2,&|\Delta|=1,\\
 2,&|\Delta|>1.
 \end{cases}
 \qquad
 \frac{2}{z_{\rm MSD}(\Delta)}
 =\lim_{t\to\infty}\frac{\log\Sigma_{0,\Delta}^2(t)}{\log t}.
 \tag{F.1}
\]
In the easy-axis region the lower bound on the displacement is linear in time, uniformly up to the isotropic points and uniformly as $|\Delta|\to\infty$. The upper bound at fixed anisotropy loses at most a factor $(1+\log t)^{3/2}$. The lower limit of the Abel conductivity diverges on approaching either isotropic point from the easy-axis side.

\subsection{Staggered $\pi$-rotation symmetry $\Delta\leftrightarrow-\Delta$}

Write $S_x^\alpha=\sigma_x^\alpha/2$, $Z_x=S_x^z$, and $S_x^\pm=S_x^x\pm iS_x^y$. We use
\[
 \begin{aligned}
 h_x^\Delta&=G_x+\Delta Z_x Z_{x+1},&
 G_x&=S_x^x S_{x+1}^x+S_x^y S_{x+1}^y,\\
 H_\Delta&=\sum_x h_x^\Delta,&
 \mathcal L_\Delta A&=i[H_\Delta,A],\qquad
 \alpha_t^\Delta=e^{t\mathcal L_\Delta},\\
 j_x^z&=S_x^x S_{x+1}^y-S_x^y S_{x+1}^x,&
 \mathcal L_\Delta Z_x&=j_{x-1}^z-j_x^z .
 \end{aligned}
\]
The last identity follows from $[S^a,S^b]=i\sum_c\epsilon_{abc}S^c$. We reserve $\mathcal L=\mathcal L_1$ and $h_x=\mathbf S_x\cdot\mathbf S_{x+1}$ for the isotropic chain. Below, $j_x=j_x^z$, $J=J^z=\sum_xj_x$, and $h_{12}$ denotes the XXZ interaction on sites $1,2$ at the stated anisotropy.

On an open interval or an even ring let $U_{\rm stag}=\prod_{x\ {\rm even}}e^{i\pi Z_x}$. Each bond has precisely one rotated endpoint. The transverse components there change sign, whence
\[
 U_{\rm stag}H_\Delta U_{\rm stag}^\dagger=-H_{-\Delta},\qquad
 U_{\rm stag}Z_xU_{\rm stag}^\dagger=Z_x,\qquad
 U_{\rm stag}j_x U_{\rm stag}^\dagger=-j_x.
 \tag{F.2}
\]
On the infinite chain the rotation defines an automorphism by its action on local observables. It intertwines $\alpha_t^\Delta$ with $\alpha_{-t}^{-\Delta}$. The normalized product trace $\tau$ is invariant, and the traced autocorrelation of a Hermitian total current is even by stationarity and cyclicity. Thus the current autocorrelation and its spectral measure agree at $\Delta$ and $-\Delta$. The restriction to even rings in (F.2) avoids a bond joining sites of the same parity. At zero bias ($h=0$) and any finite $\beta\in\mathbb R$, $U_{\rm stag}$ likewise maps the open-interval Gibbs density $\rho_\Lambda(\beta,\Delta)\propto e^{-\beta H_{\Delta,\Lambda}}$ to $\rho_\Lambda(-\beta,-\Delta)$ while reversing time and $J^z$, preserving the even GNS and KMB spectral observables and thereby transferring Theorem~\ref{thm:xxx-thermal} verbatim to $\Delta=-1$.

\textbf{Trace and spectral conventions.} Let $\theta_x$ denote translation. All traces, including auxiliary traces, are normalized. We write $\tau_I$ for the partial trace over $I$, $(A,B)_2=\tau(A^\dagger B)$, $\|A\|_2^2=(A,A)_2$ and $\tau_N$ for the full trace in volume $N$. For centered densities the inner product of their translation sums is
\[
 \langle [a],[b]\rangle_{*,0}
 =\sum_{x\in\mathbb Z}\tau(a^\dagger\theta_x b),
 \qquad [a]=\sum_x\theta_x a.
\]
We abbreviate this inner product by $(\,\cdot\,,\,\cdot\,)_*$ and its norm by $\|\cdot\|_*$. It is the limit of the interval inner product divided by length. Nonempty Pauli words, identified up to translation, form an orthonormal basis after quotienting by null vectors and completing. In particular
\[
 \|J^z\|_{*,0}^2=\frac18,\qquad \chi_0=\|[Z_0]\|_{*,0}^2=\frac14 .
\]
A centered density on an interval of length $m$ has $\|[a]\|_*\le\sqrt{2m}\|a\|_2$ by disjoint-support factorization. Also $\|\mathcal L_\Delta a\|_2\le 2(m+1)\|h_0^\Delta\|_{\rm op}\|a\|_2$. These bounds allow exponentially convergent local approximations in $L^2$ to be summed in the graph norm by taking successive differences. The locality estimate proved below gives such approximations uniformly on compact time intervals for evolved local densities. Thus dynamics preserves the inner product by stationarity and translation invariance, is strongly continuous by density, and has generator $\mathcal L_\Delta$ on local sums by integrating the local equation of motion.

Let $\mu_\Delta=\mu_{0,\Delta}$ be the spectral measure of $-i\mathcal L_\Delta$ at $J$. It is even and has mass $1/8$. The Kubo--Mori--Bogoliubov (KMB) inner product at $\beta=h=0$ is tracial. Suppressing these indices through Appendix~F.5, we have
\[
 \begin{aligned}
 D_\Delta^{\rm raw}(\eta)
 &=D_{0,\Delta}^{\rm raw}(\eta)
 =\int_0^\infty e^{-\eta t}\langle J^z(t),J^z(0)\rangle_{0,{\rm KMB}}\,dt
 \\ &=\int_{\mathbb R}\frac{\eta}{\omega^2+\eta^2}\,d\mu_\Delta(\omega),\\
 Q_t^z&=\int_0^t\alpha_s^\Delta(J^z)\,ds,\qquad
 M_\Delta(t)=\|Q_t^z\|_{*,0}^2
 =\int_{\mathbb R}\frac{4\sin^2(\omega t/2)}{\omega^2}\,d\mu_\Delta(\omega),\\
 \mathscr D(\eta)&=4D_\Delta^{\rm raw}(\eta),\qquad
 \Sigma_\Delta^2(t)=\Sigma_{0,\Delta}^2(t)=4M_\Delta(t).
 \end{aligned}
 \tag{F.3}
\]
Indeed, setting $P(x,t)=\tau(\alpha_t^\Delta(Z_x)Z_0)$ and $C(x,t)=\tau(\alpha_t^\Delta(j_x)j_0)$, stationarity and continuity give
$\partial_t^2P(x,t)=C(x-1,t)-2C(x,t)+C(x+1,t)$.
Locality permits summation against $x^2$ and differentiation on compact time intervals. The initial second moment and its first derivative vanish by Pauli orthogonality. Hence
\[
 \sum_x x^2 P(x,t)=2\int_0^t(t-s)\sum_x C(x,s)\,ds=M_\Delta(t).
\]
This proves the displacement identity with the stated susceptibility. All scalar spectral and transport quantities in (F.3)---namely $D_\Delta^{\rm raw}(\eta)$, $M_\Delta(t)=\|Q_t^z\|_{*,0}^2$, $\mathscr D(\eta)$ and $\Sigma_\Delta^2(t)$---are even in $\Delta$, whereas the operator-valued integrated current transforms as $U_{\rm stag}Q_{t,\Delta}^z U_{\rm stag}^\dagger=Q_{-t,-\Delta}^z$ (whose extensive norm agrees with that of $Q_{t,-\Delta}^z$ by stationarity).

We shall use both sides of the spectral variational principle
\[
 \frac{|(J,B)_*|^2}{\eta\|B\|_*^2+\eta^{-1}\|\mathcal L_\Delta B\|_*^2}
 \ \le\ D_\Delta^{\rm raw}(\eta)
 =\inf_A\left\{\eta^{-1}\|J-\mathcal L_\Delta A\|_*^2+\eta\|A\|_*^2\right\}.
 \tag{F.4}
\]
Here $A,B$ belong to the generator domain and the denominator is positive. The inequality is Cauchy--Schwarz with the positive form $\eta-\eta^{-1}\mathcal L_\Delta^2$. Minimizing $\eta^{-1}|j-i\omega a|^2+\eta|a|^2$ gives $a=-i\omega j/(\eta^2+\omega^2)$ and proves the equality. The finite-volume version uses the ordinary trace inner product divided by volume. Two further consequences of (F.3) are
\[
 \begin{aligned}
 c\,t^2\mu_\Delta([-1/t,1/t])&\le M_\Delta(t)\le 5tD_\Delta^{\rm raw}(1/t),\\
 D_{\rm Drude}^{\rm raw}(\Delta)&=\mu_\Delta(\{0\})
 =\lim_{\eta\downarrow0}\eta D_\Delta^{\rm raw}(\eta)
 =\lim_{t\to\infty}\frac{M_\Delta(t)}{t^2}.
 \end{aligned}
 \tag{F.5}
\]
Use $4\sin^2(u/2)/u^2\le\min(1,4/u^2)\le 5/(1+u^2)$ and its positive minimum on $[-1,1]$. Both limits follow by dominated convergence.

\subsection{The easy-axis upper bound by non-unitary upper-triangular auxiliary scattering}

Fix $\Delta=\cosh\theta>1$. We prove
\[
 D_\Delta^{\rm raw}(\eta)\le C_\Delta(1+\log(1/\eta))^{3/2}\quad(0<\eta\le1).
 \tag{F.6}
\]
All constants with subscript $\theta$ may depend on this fixed value. The auxiliary dimension and the spectral parameter will be chosen after the thermodynamic limit.

\subsubsection{The local matrices and their exchange relation}

Let $d\ge2$, $M|n\rangle=M_n|n\rangle$, $M_n=n-(d-1)/2$ for $0\le n<d$, and set
\[
 S=\sinh(\theta d/2),\quad c=\tfrac12\sinh\theta,\quad
 z_k=\theta(k-d/2),\quad H_k=\frac{\sinh z_k}{S},\quad
 g_k=\frac{\cosh z_k}{S},\quad
 e_k=\frac{\sqrt{\sinh(k\theta)\sinh((d-k)\theta)}}{S}.
\]
Thus $H_k^2+e_k^2=1$ and $g_k^2-H_k^2=S^{-2}$. Use the ordered doublet $|k-1,\uparrow\rangle,|k,\downarrow\rangle$ for $1\le k<d$. For $v\ge0$ put $a=\sinh(v)/v$, $b=(\cosh v-1)/v$ with continuous values at zero. With $D=\operatorname{diag}(1,-1)$, $X=\left(\begin{smallmatrix}0&1\\1&0\end{smallmatrix}\right)$ define
\[
 \begin{aligned}
 T_k(v)&=H_k\cosh v\,D+e_kX-g_k\sinh v\,I,& F_k&=T_k(0),\\
 R_k&=aH_k I-bg_k D,& L_k&=bH_k I-ag_k D,\\
 G_k^{\rm a}&=\partial_v T_k(v)=H_k\sinh v\,D-g_k\cosh v\,I,&
 E_k&=\partial_v T_k(0)=-g_k I .
 \end{aligned}
 \tag{F.7}
\]
Write $G$ for the auxiliary derivative when no physical bond index is intended. At $k=0$ keep the second entry, at $k=d$ the first. Explicitly, with $\rho=\coth(\theta d/2)$,
\[
\begin{array}{c|cc}
 &|0,\downarrow\rangle&|d-1,\uparrow\rangle\\ \hline
 F&1&1\\
 T&\cosh v-\rho\sinh v&\cosh v-\rho\sinh v\\
 R&-a+b\rho&a-b\rho\\
 E&-\rho&-\rho\\
 G&\sinh v-\rho\cosh v&\sinh v-\rho\cosh v\\
 L&-b+a\rho&b-a\rho
\end{array}
\]
These matrices preserve $M+Z$. In particular $F=F^\dagger=F^{-1}$, $K=EF=FE$ is Hermitian, and $R(0)=ZF+FZ$.

Add a two-dimensional triangular factor and write
\[
 \mathbb F=\begin{pmatrix}T&R\\0&F\end{pmatrix},\qquad
 \mathbb D=\begin{pmatrix}G&L\\0&E\end{pmatrix}.
\]
Site subscripts on these operators mean that the auxiliary factors are shared. In the physical order $\uparrow\uparrow,\uparrow\downarrow,\downarrow\uparrow,\downarrow\downarrow$ the local Sutherland identity is
\[
 \begin{aligned}
 [h_{12},\mathbb F_2\mathbb F_1]
 &=c(\mathbb D_2\mathbb F_1-\mathbb F_2\mathbb D_1)
    +\begin{pmatrix}0&\delta_{12}\\0&0\end{pmatrix},\\
 \delta_{12}
 &=\frac{2b}{S^2}
 \begin{pmatrix}
 c&0&0&0\\
 0&0&\tfrac12\sinh(\theta-v)&0\\
 0&-\tfrac12\sinh(\theta-v)&0&0\\
 0&0&0&-c
 \end{pmatrix}\otimes I_d .
 \end{aligned}
 \tag{F.8}
\]
To verify it, write $\mathbb F$ in physical blocks as $\left(\begin{smallmatrix}\mathsf A&B_-\\B_+&\mathsf D\end{smallmatrix}\right)$ where $B_+|n\rangle=e_{n+1}|n+1\rangle$, $B_-=B_+^\dagger$, acting trivially on the triangular factor. Here
\[
 \begin{aligned}
 \mathsf A_n&=\begin{pmatrix}
 H_{n+1}\cosh v-g_{n+1}\sinh v&aH_{n+1}-bg_{n+1}\\0&H_{n+1}
 \end{pmatrix},\\
 \mathsf D_n&=\begin{pmatrix}
 -H_n\cosh v-g_n\sinh v&aH_n+bg_n\\0&-H_n
 \end{pmatrix}.
 \end{aligned}
\]
Denote the two diagonal physical blocks of $\mathbb D$ by $\dot{\mathsf A},\dot{\mathsf D}$. The dot here labels these blocks. Multiplication by $h_{12}$, whose only off-diagonal entries are $1/2$ in the middle pair, reduces all single shifts to
\[
 \mathsf A_{n\pm1}=\Delta\mathsf A_n\mp 2c\dot{\mathsf A}_n,\qquad
 \mathsf D_{n\pm1}=\Delta\mathsf D_n\pm 2c\dot{\mathsf D}_n .
\]
These are the hyperbolic addition laws. Double shifts commute with the parallel-spin energy. For the first two input columns the remaining entries of the difference in (F.8) are
\[
 -c[\dot{\mathsf A},\mathsf A],\qquad
 \tfrac12[B_-,B_+]-c(\dot{\mathsf D}\mathsf A-\mathsf D\dot{\mathsf A}),\qquad
 \tfrac12[\mathsf D,\mathsf A].
\]
Writing $e_{12}^{\triangle}$ for the upper matrix unit, multiplication gives
\[
 \begin{aligned}
 [\dot{\mathsf A},\mathsf A]&=-2b S^{-2}e_{12}^{\triangle},&
 [\mathsf D,\mathsf A]&=-2b S^{-2}\sinh(\theta-v)e_{12}^{\triangle},\\
 (\dot{\mathsf D}\mathsf A-\mathsf D\dot{\mathsf A})_n
 &=-S^{-2}\sinh(2\theta M_n)I,&
 [B_-,B_+]_n&=-S^{-2}\sinh\theta\,\sinh(2\theta M_n)I .
 \end{aligned}
\]
For the upper entries use $v(a^2-b^2)=2b$, $v(a^2+b^2)=2b\cosh v$, $2vab=2b\sinh v$. Simultaneous reversal of the spin and $n\mapsto d-1-n$ preserves $T,F,G,E$ and negates $R,L$, giving the other columns. Missing shifts have coefficients $e_0=e_d=0$. Thus the defect is purely physical, with
\[
 \|\delta_{12}\|_{\rm op}=\frac{2b}{S^2}\max\{c,|\sinh(\theta-v)|/2\}
 \le C_\theta v S^{-2}\le C_\theta v e^{-\theta d}\qquad(0\le v\le1).
 \tag{F.9}
\]

\subsubsection{Both spectral edges of the auxiliary transfers}

On diagonal auxiliary matrices, identified with functions of $n$, let
\[
 P_0f=\tau_{\rm ph}(FfF),\quad P_1f=\tau_{\rm ph}(FfT),\quad
 P_2f=\tau_{\rm ph}(T^\dagger fT).
\]
They are symmetric tridiagonal matrices, with common off-diagonal entries $e_k^2/2$ between $k-1$ and $k$. Put $C_n^{\rm a}=\cosh(2\theta M_n)$ and
\[
 q_n^{\rm a}=\frac{H_{n+1}g_{n+1}-H_ng_n}{2}
 =\frac{\sinh\theta\,C_n^{\rm a}}{2S^2},\qquad \sum_n q_n^{\rm a}=\rho .
\]
The two physical diagonal amplitudes at $n$ give
\[
 2S^2\big((P_0)_{nn},(P_1)_{nn},(P_2)_{nn}\big)
 =\big(\Delta C_n^{\rm a}-1,\ C_n^{\rm a}\cosh(\theta-v)-\cosh v,\
 C_n^{\rm a}\cosh(\theta-2v)-1\big).
\]
Thus $P_0$ is stochastic and $P_2$ is entrywise nonnegative. We impose no entrywise sign assumption on $P_1$. For odd $d$ its central diagonal entry is negative when $v>\theta/2$. Write $P_i=P_0-\operatorname{diag}(k_i)$. Exactly,
\[
 \frac{k_1(n)}{q_n^{\rm a}}=
 \frac{\cosh\theta-\cosh(\theta-v)+(\cosh v-1)/C_n^{\rm a}}{\sinh\theta},
 \qquad
 \frac{k_2(n)}{q_n^{\rm a}}=\frac{2\sinh v\,\sinh(\theta-v)}{\sinh\theta}.
 \tag{F.10}
\]
Both are positive for $0<v<\theta$, even at $M_n=0$. For $0<v\le v_0=\min(1/2,\theta/2)$ both are bounded above and below by positive $\theta$-dependent multiples of $v$, since $\cosh\theta-\cosh(\theta-v)\ge v\sinh(\theta/2)$.

Use counting measure for quadratic forms and $\langle\,\cdot\,,\,\cdot\,\rangle_d$ for their normalization by $d$. With $\nabla f_k=f_k-f_{k-1}$,
\[
 (f,(1-P_i)f)=\tfrac12\sum_{k=1}^{d-1}e_k^2|\nabla f_k|^2+\sum_n k_i(n)|f_n|^2 .
\]
The minimum internal $e_k^2$ occurs at an end and is at least $1-e^{-2\theta}$ by the formula for $H_k$. Also $q_0^{\rm a}\asymp_\theta1$. Since
$\sum|f_n|^2\le 2d|f_0|^2+d(d-1)\sum|\nabla f_k|^2$, we obtain
\[
 1-P_i\ge c_\theta(v/d) I\qquad (i=1,2,\quad v\le v_0,\quad vd\le1).
 \tag{F.11}
\]
For $P_2$, replacing $f$ by $|f|$ bounds the absolute quadratic form by the upper spectral edge. For $P_1$, Cauchy--Schwarz on the physical amplitudes gives entrywise
\[
 |(P_1)_{nm}|\le\sqrt{(P_0)_{nm}(P_2)_{nm}}
 \le \tfrac12(P_0+P_2)_{nm}.
\]
Thus both operator norms are at most $1-c_\theta v/d$, with a possible change of constant, and the absolute row sums of $P_1$ are at most $1-k_2(n)/2$.

\textbf{Exact lower spectral edge.} For every $d\ge2$ and $v\ge0$ one has
\[
 \lambda_{\min}(P_1(v))>-1\ \Longleftrightarrow\ v<d\theta .
 \tag{F.12}
\]
At equality the eigenvalue is $-1$, and above the threshold it is strictly smaller. Indeed, let $D_*=d\theta$, $s_k=\sinh(k\theta)$, and let $A_{\rm off}$ be the common off-diagonal part. The diagonal entries of $2S^2(I+P_1(D_*))$ are $s_n^2+s_{d-1-n}^2$, giving
\[
 2S^2(f,(I+P_1(D_*))f)
 =\sum_{k=1}^{d-1}|s_{d-k}f_{k-1}+s_k f_k|^2 .
\]
There is a null vector given by $f_0=1$, $f_k=-s_{d-k}f_{k-1}/s_k$. Moreover
$I+A_{\rm off}\ge(1-\cos(\pi/(d+1)))I$, since the absolute quadratic form of $A_{\rm off}$ is bounded by that of the path with weights $1/2$ on $|f|$, whose eigenvectors are the discrete sines. Put $D_-=\operatorname{diag}((C_n^{\rm a}e^\theta-1)/(4S^2))>0$ and $u=e^{v-D_*}$. Cancelling the coefficient of $e^v$ in the diagonal entries gives
\[
 I+P_1(v)=u(I+P_1(D_*))+(1-u)(I+A_{\rm off})
             +(e^{-v}-ue^{-D_*})D_- .
\]
The last two coefficients are positive below $D_*$ and negative above it. Testing the null vector in the latter case proves (F.12). Finally $I+P_0\ge I+A_{\rm off}\ge 8I/(9d^2)$. On mean-zero vectors $\|f\|_\infty^2\le d\sum|\nabla f_k|^2$ by averaging the telescoping differences $f_n-f_m$. The form of $1-P_0$ therefore yields the absolute gap
\[
 \|P_0|_{\mathbf1^\perp}\|\le1-c_\theta d^{-2}.
 \tag{F.13}
\]

\subsubsection{The two memory estimates}

Assume henceforth $0<v\le v_0$ and $vd\le1$. Form the two blocks of the last column of $\mathbb F_x\cdots\mathbb F_1$,
\[
 W_0=I,\quad C_0=0,\qquad W_x=F_x W_{x-1},\quad
 C_x=T_x C_{x-1}+R_xW_{x-1}.
\]
Put $Y_x=W_x^\dagger(MW_x+C_x)$. Joint magnetization conservation gives $F(MF+R(0))=M+2Z$ and hence
\[
 \begin{aligned}
 Y_x-Y_{x-1}&=2Z_x+U_x,\\
 U_x&=W_{x-1}^\dagger
 \big[(F(T-F))_xC_{x-1}+(F(R-R(0)))_xW_{x-1}\big].
 \end{aligned}
 \tag{F.14}
\]
The partial traces
$\Gamma_x=\tau_{[1,x]}(C_xW_x^\dagger)$ and
$\Xi_x=\tau_{[1,x]}(C_x C_x^\dagger)$
are real diagonal matrices because the products preserve $M+\sum_{y\le x}Z_y$ on the prefix and $M$ has simple spectrum. For diagonal $f$, $\tau_{\rm ph}(TfF)=P_1 f$. Therefore
\[
 \begin{aligned}
 \Gamma_x&=P_1\Gamma_{x-1}+r,\qquad r=\tau_{\rm ph}(RF),\\
 r_n&=\tfrac a2(H_{n+1}^2-H_n^2)
       -\tfrac b2(H_{n+1}g_{n+1}+H_ng_n),\\
 \Xi_x&=P_2\Xi_{x-1}+s_x,\\
 s_x&=\tau_{\rm ph}\big(RR^\dagger+T\Gamma_{x-1}R^\dagger+
                          R\Gamma_{x-1}^\dagger T^\dagger\big).
 \end{aligned}
\]
The vector $r$ is odd under $n\mapsto d-1-n$ and $r(0)=(1-P_0)M$. The identity
\[
 H_n^2+g_n^2+H_{n+1}^2+g_{n+1}^2=4\coth\theta\,q_n^{\rm a}
 \tag{F.15}
\]
gives $\|r\|_1\le C_\theta$, $\|r-r(0)\|_1\le C_\theta v$. By reflection symmetry $u=(1-P_1)^{-1}r$ has mean zero. Consequently
\[
 \|u\|_\infty^2\le d\sum|\nabla u_k|^2
 \le C_\theta d (u,(1-P_1)u)
 \le C_\theta d\|u\|_\infty\|r\|_1 .
\]
We have $\Gamma_x=(I-P_1^x)u\to u$, and the absolute row bound controls the transient uniformly. In $s_x$ only diagonal physical amplitudes of $T$ enter the cross terms because $R$ is diagonal. By (F.15), $|s_x(n)|\le C_\theta d q_n^{\rm a}$. The constant vector $w=C_\theta d\mathbf1/v$ thus satisfies $(1-P_2)w\ge |s_x|$ for a sufficiently large constant. Induction using entrywise nonnegativity of $P_2$ gives $0\le\Xi_x\le w$. Convergence follows by the strict contraction of $P_2$ and convergence of $s_x$. In particular
\[
 \sup_x\|\Gamma_x\|_\infty\le C_\theta d,\qquad
 \sup_x\|\Xi_x\|_\infty\le C_\theta d/v ,
 \tag{F.16}
\]
including the respective limits at infinity. For any single-site coefficient $Q$ on the auxiliary and physical spaces,
\[
 \|Q_xC_{x-1}\|_2^2=\tau_{\rm aux,ph}(Q^\dagger Q(\Xi_{x-1}\otimes I))
 \le\|\Xi_{x-1}\|_\infty\|Q\|_2^2 .
\]
The normalized auxiliary trace in (F.15) gives the essential factor $1/d$ in
$\|T-F\|_2^2+\|R-R(0)\|_2^2\le C_\theta v^2/d$.
By (F.14) and unitarity of $W_x$,
\[
 \sup_x\|U_x\|_2^2\le C_\theta v .
 \tag{F.17}
\]

\subsubsection{Removing the conserved magnetization}

Solve the finite Poisson equations
\[
 (1-P_1)A=\mathbf1,\qquad (1-P_0)B=M+rA,\qquad \sum_n B_n=0 ,
 \tag{F.18}
\]
where products of diagonal functions are pointwise. The first solution is even, so the second source is odd. Existence and uniqueness follow from (F.11) and (F.13). At a nonpositive minimum of $A$, both $(1-P_0)A$ and $k_1 A$ would be nonpositive, contradicting (F.18). Thus $A>0$. Write $\bar A=d^{-1}\sum A_n$. Summing the first equation, then summing up to $k-1$, gives
\[
 \sum_n k_1(n) A_n=d,\qquad
 e_k^2\nabla A_k=2\sum_{n<k}(k_1(n)A_n-1).
\]
Positivity and (F.11) imply
\[
 \bar A\le\|A\|_{\ell^2(d^{-1})}\le C_\theta d/v,\quad
 \|\nabla A\|_\infty\le C_\theta d,\quad
 \|A-\bar A\|_\infty\le C_\theta d^2,\quad \|A\|_\infty\le C_\theta d/v.
\]
For $B_*=B-\bar A M$ the source is
\[
 (1-P_0)B_*=M+(A-\bar A)r+\bar A(r-r(0)).
\]
Its counting $\ell^1$ norm is $O_\theta(d^2)$, so the same partial summation gives $\|\nabla B_*\|_\infty\le C_\theta d^2$.

Let
\[
 X_x=W_x^\dagger(AC_x+BW_x),\qquad
 D_x=Y_{x-1}+X_x-X_{x-1}-2\bar A Z_x .
\]
Taking the trace at $x$ replaces the two coefficients of $C_{x-1},W_{x-1}$ inside $X_x$ by $P_1 A,rA+P_0 B$, respectively. Hence $\tau_x D_x=0$. Operators with this property supported on prefixes of different lengths are orthogonal by tracing over the last site of the longer prefix. More explicitly,
\[
 \begin{aligned}
 D_x&=W_{x-1}^\dagger(V_x C_{x-1}+V'_xW_{x-1}),\\
 V&=I-A+FAT,\\
 V'&=M-B+FBF+FAR-2\bar A Z\\
   &=M+FB_*F-B_*+F(A-\bar A)R+\bar AF(R-R(0)).
 \end{aligned}
\]
On each doublet $\|FfF-f\|_{\rm op}\le\|\nabla f\|_\infty$ for diagonal $f$, as is seen by subtracting the midpoint of the two values. Using also $\|T-F\|_{\rm op}+\|R-R(0)\|_{\rm op}\le C_\theta v$ gives $\|V\|_{\rm op}\le C_\theta d$, $\|V'\|_{\rm op}\le C_\theta d^2$. Thus $\|D_x\|_2^2\le C_\theta(d^3/v+d^4)\le C_\theta' d^3/v$. The exact endpoint identity is
\[
 \sum_{x=1}^N Y_x-2\bar A\sum_{x=1}^N Z_x
 =\sum_{x=1}^N D_x-X_N+X_0+Y_N-Y_0 .
\]
By (F.16), $\sup_x(\|X_x\|_2+\|Y_x\|_2)<\infty$ at fixed $d,v$. Orthogonality now gives
\[
 \limsup_{N\to\infty}\frac1N
 \left\|\sum_{x=1}^N Y_x-2\bar A\sum_{x=1}^N Z_x\right\|_2^2
 \le C_\theta d^3/v .
 \tag{F.19}
\]

\subsubsection{The commutator on an open interval}

Let $H_{[1,x]}$ be the open Hamiltonian and $H'_{[1,x]}=H_{[1,x]}-cK_1$. For $H'=H'_{[1,N]}$ the joint magnetization $M+\sum_{x=1}^N Z_x$ is exactly conserved. Summing (F.8) over a prefix cancels every interior derivative insertion and leaves
\[
 \begin{aligned}
 [H_{[1,x]},W_x]&=c(K_xW_x-W_x K_1),\\
 H_{[1,x]}C_x-C_xH'_{[1,x]}
 &=c\big((G^{\rm a})_xC_{x-1}+L_xW_{x-1}\big)+B_x^{\rm err},\\
 B_1^{\rm err}&=c(R_1 K_1-L_1),\\
 B_x^{\rm err}&=T_xB_{x-1}^{\rm err}+\delta_{x-1,x}W_{x-2}\qquad (x\ge2).
 \end{aligned}
 \tag{F.20}
\]
Indeed the upper-right block of a defect is multiplied by $T$ to its left and $F$ to its right in the ordered product. The left derivative contributes $-cL_1$ propagated by $T$, while the term $c C_xK_1$ cancels the left $E_1$ contribution since $F_1K_1=E_1$, leaving $cR_1K_1$ with the same propagation. At $x=1$ the second line equals $cR_1K_1$.

The first line gives $W_xH'_{[1,x]}=(H_{[1,x]}-cK_x)W_x$. In the commutator with $Y_x$ this produces $c[M,K_x]W_x-cK_x C_x$ inside the left factor $W_x^\dagger$, in addition to the second line of (F.20). The only crossing bond contributes $i[h_x^\Delta,2Z_x+U_x]$ by (F.14). For $x<N$ we obtain
\[
 \begin{aligned}
 i[H',Y_x]+2j_x
 &=i[h_x^\Delta,U_x]+icW_{x-1}^\dagger
      (\mathcal X_xW_{x-1}+\mathcal V_x C_{x-1})
      +iW_x^\dagger B_x^{\rm err},\\
 \mathcal X&=F([M,K]F+L-KR),\qquad \mathcal V=F(G-KT).
 \end{aligned}
 \tag{F.21}
\]
For a family $O_x$ write $\mathcal S(O)=\limsup_N N^{-1/2}\|\sum_{x=1}^{N-1}O_x\|_2$. Bounded endpoint terms do not affect it. The crossing commutator has zero trace at $x+1$, since every term of $h_x^\Delta$ is traceless there. By (F.17) its $\mathcal S$ is $O_\theta(\sqrt v)$.

On a doublet, abbreviating $H_k,g_k,e_k$ by $H,g,e$, one finds from $K=-gF$ and $M=(k-d/2)I-D/2$ that
\[
 \mathcal X_k=\begin{pmatrix}
 -b/S^2&e(bH+(a-1)g)\\ e(bH-(a-1)g)&b/S^2
 \end{pmatrix},\qquad
 \mathcal V_k=\begin{pmatrix}
 -\sinh v/S^2&-ve(aH+bg)\\ ve(aH-bg)&-\sinh v/S^2
 \end{pmatrix}.
\]
The existing diagonal entries apply also on the singlets. Consequently
\[
 \tau_{\rm ph}\mathcal X=0,\qquad
 \tau_{\rm ph}\mathcal V=-S^{-2}\sinh v\,I,\qquad
 \|\mathcal X\|_2^2+\|\mathcal V\|_2^2\le C_\theta v^2/d ,
 \tag{F.22}
\]
where the norm estimate uses (F.15) and $dS^{-4}\le C_\theta$. After subtracting the physical traces, orthogonality at $x$ and (F.16) give $\mathcal S\le C_\theta\sqrt v$ for the resulting middle term of (F.21).

To control the nonzero trace set $M_x'=W_x^\dagger MW_x$. Cancelling common unitary prefixes and tracing the intervening sites gives
$(M_x',M_y')_2=\langle M,P_0^{|x-y|}M\rangle_d$.
Since $M$ is odd, (F.13) implies $\mathcal S(M')\le C_\theta d^2$. Using $W_x^\dagger C_x=Y_x-M_x'$ and (F.19), the trace contribution is bounded by
\[
 C_\theta\frac v{S^2}\left(\sqrt{d^3/v}+d/v+d^2\right)
 \le C_\theta' d S^{-2}.
 \tag{F.23}
\]

\subsubsection{Summing the propagated defect}

By (F.11) and the absolute contraction of $P_2$,
\[
 \|T_m\cdots T_1\|_2^2
 =\langle\mathbf1,P_2^m\mathbf1\rangle_d\le e^{-c_\theta vm/d}.
\]
Iterating (F.20) gives $T_x\cdots T_2 B_1^{\rm err}$ and the terms $T_x\cdots T_{y+1}\delta_{y-1,y}W_{y-2}$ for $2\le y\le x$. Right multiplication by $W_{y-2}$ preserves the norm. The first term tends to zero at fixed parameters, and summing the geometric bound from (F.9) gives
\[
 \limsup_{x\to\infty}\|B_x^{\rm err}\|_2
 \le C_\theta v S^{-2}\sum_{m\ge0}e^{-c_\theta vm/(2d)}
 \le C_\theta' d S^{-2}.
\]
For the spatial sum another cancellation is needed. Set $X_x^{\rm err}=W_x^\dagger A B_x^{\rm err}$. By $P_1 A=A-I$,
\[
 \begin{aligned}
 W_{x-1}^\dagger B_{x-1}^{\rm err}+X_x^{\rm err}-X_{x-1}^{\rm err}
 &=W_{x-1}^\dagger(FAT-P_1A)_x B_{x-1}^{\rm err}+O_x,\\
 O_x&=W_{x-2}^\dagger Q_{x-1,x}W_{x-2},\qquad
 Q_{12}=F_1F_2 A\delta_{12}.
 \end{aligned}
 \tag{F.24}
\]
The first coefficient is $V$, with physical trace zero and operator norm at most $C_\theta d$. Thus the first term has $\mathcal S\le C_\theta d^2 S^{-2}$, by orthogonality and the preceding limsup bound. The endpoints of $X^{\rm err}$ are bounded for fixed parameters.

For the two-site insertion, both contractions trace out \textbf{the two physical sites}, retaining an auxiliary matrix. With $U=F_2F_1$, $\lambda=2b/S^2$, $s_v=\sinh(\theta-v)/2$, let
\[
 f=\tau_{12}(Q_{12}),\qquad \widetilde f=\tau_{12}(U Q_{12} U^\dagger).
\]
Joint magnetization conservation makes both diagonal. The parallel entries of $F_1F_2$ contribute $H_{n+1}^2,H_n^2$ and the exchange entries give the two squared transition amplitudes. Thus
\[
 \begin{aligned}
 f_n&=\frac{\lambda A_n}{4}
 \big[c(H_{n+1}^2-H_n^2)+s_v(e_n^2-e_{n+1}^2)\big]\\
 &=\frac{b(c+s_v)}{2S^2} A_n(H_{n+1}^2-H_n^2)=\widetilde f_n .
 \end{aligned}
 \tag{F.25}
\]
Indeed $U Q_{12}U^\dagger=A\delta_{12}F_1F_2$. The purely physical factor $\delta_{12}$ can be moved cyclically in the physical trace and the contracted diagonal commutes with $A$. Since $A$ is even, $f$ is odd. For $y\ge x+2$ cancellation of the common prefix, tracing first at the right insertion, then over the empty sites, then at the left insertion, gives exactly
\[
 (O_x,O_y)_2=\langle \widetilde f,P_0^{y-x-2} f\rangle_d
             =\langle f,P_0^{y-x-2} f\rangle_d .
\]
We have $\|f\|_{2,d}\le\|Q_{12}\|_2\le\|A\|_\infty\|\delta_{12}\|_{\rm op}\le C_\theta d S^{-2}$. The absolute sum over nonoverlapping separations costs at most $C_\theta d^2\|f\|_{2,d}^2$ by (F.13). Equal and adjacent positions cost at most $3\|Q_{12}\|_2^2$ per site. This proves $\mathcal S(O)\le C_\theta d^2 S^{-2}$. Together (F.21)--(F.25) yield
\[
 \limsup_N\frac1N\left\|\sum_{x=1}^{N-1}
       (i[H',Y_x]+2j_x)\right\|_2^2
 \le C_\theta(v+d^4 S^{-4}).
 \tag{F.26}
\]

\subsubsection{Variational bound and removal of the auxiliary boundary}

Let $J_N=\sum_{x=1}^{N-1}j_x$ and let $D'_N(\eta)$ be its Abel autocorrelation for $H'$ divided by $N$, using the full normalized trace. Apply (F.4) with
\[
 A_N=-\frac12\left(\sum_{x=1}^{N-1}Y_x
            -2\bar A\left(M+\sum_{x=1}^N Z_x\right)\right).
\]
The subtracted magnetization commutes with $H'$. Passing to the Hermitian part contracts both norms since $J_N$ is Hermitian and $i[H',\cdot]$ preserves adjoints. The changes of endpoints in (F.19) have bounded norm at fixed $d,v$, and
\[
 J_N-i[H',A_N]=\tfrac12\sum_{x=1}^{N-1}\big(i[H',Y_x]+2j_x\big).
\]
By (F.19) and (F.26),
\[
 \limsup_N D'_N(\eta)\le C_\theta
 \left(\frac{v+d^4S^{-4}}{\eta}+\frac{\eta d^3}{v}\right).
 \tag{F.27}
\]

We give the locality argument for the limit, including its dependence on the boundary. For a bounded finite-range interaction $\Phi_b(t)$ the Lieb--Robinson commutator iteration \cite{LiebRobinson1972} uses
\[
 C_B(X,t)\le C_B(X,0)+2\sum_{b\cap X\ne\varnothing}
       \int_0^{|t|}\|\Phi_b(s)\|_{\rm op} C_B(b,s)\,ds
\]
for positive time, with reversed time for negative time. Here $C_B(X,t)$ is the supremum of $\|[\alpha_t(O),B]\|_{\rm op}$ over unit-norm observables supported in $X$. Indeed, differentiate the commutator, keeping only interactions meeting $X$ in the derivative of $O$. Jacobi splits the derivative into commutation of the evolving commutator with the evolved sum of these interactions and terms containing $[\alpha_t(\Phi_b(t)),B]$. Unitary conjugation removes the former, giving the inequality. The same estimate holds on any time subinterval. For nearest-neighbor bonds starting at a bond there are at most three choices at each step. Terms of order $m$ are bounded by $2\|B\|_{\rm op}(6\|h_0^\Delta\|_{\rm op}|t|)^m/m!$ and vanish for $m$ less than the distance to the support of $B$. Multiplying by an exponential weight in distance gives a bound $C\|B\|_{\rm op} e^{u_\theta |t|-\mu\,{\rm dist}}$. A fixed larger starting support changes only the initial count. Comparing two intervals by Duhamel integration across the cut bonds now gives exponentially accurate local approximations on compact time intervals, and in particular the infinite-volume dynamics used in Appendix~F.1.

Write $\alpha^N$ for the uncoupled open dynamics and $\alpha^{\prime N}$ for that of $H'$. With $V_{\rm left}=-cK_1$, $\|V_{\rm left}\|_{\rm op}\le c\coth\theta=\Delta/2$, we have for $t\ge0$
\[
 (\alpha_t^{\prime N}-\alpha_t^N)(J_N)
 =\int_0^t\alpha_{t-s}^{\prime N}
       (i[V_{\rm left},\alpha_s^N(J_N)])\,ds .
\]
The auxiliary space is static for $\alpha^N$, so the path count is unchanged. Combining the commutator iteration with the trivial norm bound gives
\[
 \sum_{x=1}^{N-1}\|[V_{\rm left},\alpha_s^N(j_x)]\|_{\rm op}
 \le C_\theta\sum_{r\ge0}\min(1,e^{u_\theta s-\mu r})
 \le C_\theta'(1+s).
\]
The norm of the difference in dynamics is therefore at most $C_\theta(t+t^2)$. Since $\|J_N\|_2^2=(N-1)/8$, the uncoupled conductivity $D_N$ satisfies
\[
 |D'_N(\eta)-D_N(\eta)|
 \le C_\theta N^{-1/2}(\eta^{-2}+2\eta^{-3}).
 \tag{F.28}
\]
The uncoupled auxiliary trace is one. Embedding the interval in a larger chain and restoring the bonds at $0$ and $N$ gives the same estimate with two boundary sums for the comparison with infinite dynamics on $J_N$. Finally
\[
 \frac1N\tau(J_N\alpha_t^\Delta(J_N))=
 \sum_{r\in\mathbb Z}\frac{(N-1-|r|)_+}{N}\tau(j_0\alpha_t^\Delta(j_r)).
\]
The absolute correlations are bounded by $C_\theta\min(1,e^{u'_\theta |t|-\mu'|r|})$ by approximating the evolved bond inside half the separation and using $\tau(j_0)=0$. The sum converges at fixed $t$ to the extensive autocorrelation. Its absolute value is bounded by $1/8$ by trace Cauchy--Schwarz, so dominated convergence in time and (F.28) prove $\lim_N D'_N(\eta)=D_\Delta^{\rm raw}(\eta)$ at fixed $d,v,\eta$. This argument also proves convergence of the open-chain integrated-current variance per site at each fixed time.

Now choose
\[
 d=\left\lceil\theta^{-1}\log(1/\eta)\right\rceil+2,\qquad v=\eta d^{3/2}.
\]
Then $vd^2\to0$ and $v<d\theta$ for all sufficiently small $\eta$. Both $v/\eta$ and $\eta d^3/v$ equal $d^{3/2}$, while $d^4S^{-4}/\eta\le C_\theta\eta d^4=o(d^{3/2})$. Equation (F.27) proves (F.6) near zero, and $D_\Delta^{\rm raw}(\eta)\le 1/(8\eta)$ covers the remaining compact interval. In particular, by (F.5),
\[
 D_{\rm Drude}^{\rm raw}(\Delta)=0,\qquad
 \Sigma_\Delta^2(t)\le C_\Delta t(1+\log t)^{3/2}\quad(t\ge1).
 \tag{F.29}
\]

\subsection{The energy current, a positive lower bound, and the diffusive exponent}

\subsubsection{A local conservation law}

Let $K_{ab}=S_a^xS_b^y-S_a^yS_b^x$ for distinct sites. The energy current density and its flux are
\[
 \begin{aligned}
 q_x&=i[h_{x-1}^\Delta,h_x^\Delta]
   =\Delta(Z_{x-1}j_x+j_{x-1}Z_{x+1})-Z_xK_{x-1,x+1},\\
 B_x^{\rm en}&=\frac{1+\Delta^2}{4}G_x+\frac{\Delta}{2} Z_xZ_{x+1},\\
 k_x&=i[h_{x-1}^\Delta,q_{x+1}]+B_x^{\rm en}.
 \end{aligned}
 \tag{F.30}
\]
We claim $\mathcal L_\Delta q_x=k_{x-1}-k_x$. For the two outer bonds the left term is $i[h_{x-2}^\Delta,q_x]$ and the right term equals $-i[h_{x-1}^\Delta,q_{x+1}]$ by Jacobi. For the inner bonds write $w_x=w_y=1$, $w_z=\Delta$ for Cartesian weights. Then
$q_x=\sum_{abc}w_aw_c\epsilon_{abc} S_{x-1}^a S_x^b S_{x+1}^c$.
Using $S^aS^b=\delta_{ab}I/4+(i/2)\sum_c\epsilon_{abc}S^c$, one gets
\[
 i[S_1^d S_2^d,S_1^a S_2^b]
 =-\tfrac14\sum_e(\delta_{da}\epsilon_{dbe}S_2^e+
                      \delta_{db}\epsilon_{dae}S_1^e).
\]
The terms on sites $x-1,x+1$ from the two inner bonds cancel, each having coefficient of magnitude $|w_xw_yw_z|/2=|\Delta|/2$ for each common component. The remaining coefficient on bond $x-1$ for component $a$ is $w_a\sum_{b\ne a}w_b^2/4$, with its negative on bond $x$. This gives $B_{x-1}^{\rm en}-B_x^{\rm en}$ and proves the claim. In particular $Q_3=[q_0]$ is conserved. Each $q_x$ commutes with the sum of the three local magnetizations, since both bonds do.

Below put $u=\Delta^2$. In Pauli words $X,Y,Z$ stand for the full Pauli matrices, and $I$ for a vacant position. The expansions on consecutive sites are
\[
 \begin{aligned}
 8q_x&=\Delta(XYZ-YXZ+ZXY-ZYX)-XZY+YZX,\\
 16(k_x-B_x^{\rm en})&=\Delta(XYXY-XYYX+XZXZ-YXXY+YXYX+YZYZ+ZXZX+ZYZY)\\
 &\hspace{8mm}-XZZX-YZZY-u(ZXXZ+ZYYZ),\\
 16B_x^{\rm en}&=(1+u)(XX+YY)+2\Delta ZZ .
 \end{aligned}
\]
Thus
\[
 \|Q_3\|_*^2=(1+2u)/32,\qquad \|[k_0]\|_*^2=(1+4u+u^2)/64 .
 \tag{F.31}
\]

\subsubsection{Contact terms and exact Gram matrices}

Use $A\circ B=(AB+BA)/2$ and define
\[
 W_r^{\rm en}=\sum_x Z_x\circ q_{x+r},\qquad F(f)=\sum_r f_r W_r^{\rm en}.
\]
For this energy-current trial only, let $R\in\mathbb N_{\ge1}$ be a positive integer, take $f_r=(1-|r|/R)_+$ and set $Z_R^{\rm en}=F(f)$. The on-site anticommutators give
\[
 Z_{x-1}\circ q_x=\tfrac{\Delta}{4}j_x,\qquad
 Z_{x+1}\circ q_x=\tfrac{\Delta}{4}j_{x-1},\qquad
 Z_x\circ q_x=-\tfrac14 K_{x-1,x+1}.
\]
At $|r|\ge2$ there are four nonidentity letters. It follows that
\[
 (J,F(f))_*=\frac{\Delta}{32}(f_1+f_{-1}),\qquad
 (J,Z_R^{\rm en})_*=\frac{\Delta}{16}(1-1/R).
 \tag{F.32}
\]
The derivation rule for the Jordan product holds even at overlapping supports. Applying the two continuity equations before changing indices gives the exact identity
\[
 \mathcal L_\Delta F(f)=
 \sum_{x,r}(f_{r-1}-f_r)j_x\circ q_{x+r}
 +\sum_{x,r}(f_{r+1}-f_r)Z_x\circ k_{x+r}.
 \tag{F.33}
\]
In particular the entire contact region now has coefficients of size at most $1/R$. Isolating the three original contact terms before differencing would miss this cancellation.

Set $B_m=\sum_{|r|\le m}W_r^{\rm en}$, $B_{-1}=0$, $E_m=B_m-B_{m-1}$ and $D_m=\mathcal L_\Delta B_m$. The $E_m$ are pairwise orthogonal, with
\[
 256\|E_m\|_*^2=
 \begin{cases}
 2&m=0,\\
 8u&m=1,\\
 4+12u&m=2,\\
 4+8u&m\ge3.
 \end{cases}
 \tag{F.34}
\]
Indeed the first two cases are the contacts above. At $m=2$ the two directions give coincident words $ZXYZ,ZYXZ$ with matching coefficients, adding $4u$ to the sum of separate squared coefficients in these units. From $m=3$ onward a gap separates the one-letter and three-letter clusters, determining both the direction and $m$. Thus the Gram entry for $B_m,B_n$ is the sum in (F.34) through $\min(m,n)$ divided by $256$.

By (F.33),
\[
 D_m=\sum_x\big[j_x\circ(q_{x+m+1}-q_{x-m})
                  +Z_x\circ(k_{x-m-1}-k_{x+m})\big].
\]
The derivative Gram matrix is
\[
 2048\big((D_m,D_n)_*\big)_{m,n\ge0}
 =
 \begin{pmatrix}
 16+8u&16+24u&0\\
 16+24u&16+40u+32u^2&0\\
 0&0&32+104u+16u^2
 \end{pmatrix}
 \ \oplus\ (32+96u+16u^2)I_{\{m\ge3\}} .
 \tag{F.35}
\]
Here are details of the finite collisions. In each word product erase exterior identities and translate the first occupied position to the origin. For Pauli words with product $i^p w$ the Jordan product contributes $w,0,-w,0$ for $p=0,1,2,3$ respectively. Using the displayed expansions of $q,k$ and $4j=XY-YX$, the length-three part of $32D_0$ is
$XXZ+YYZ-ZXX-ZYY$, and that of $32D_1$ is $1+2u$ times this word sum. Their common length-four part is
\[
 XIZX+YIZY-XZIX-YZIY+\Delta(ZXIX+ZYIY-XIXZ-YIYZ).
\]
For $m=2$ the factors in $D_m$ are disjoint. The length-four part of $32D_2$ is
\[
 (1+u)(XXIZ+YYIZ-ZIXX-ZIYY)+2\Delta(ZZIZ-ZIZZ).
\]
The length-five part is the concatenation polynomial
\[
 (XY-YX)(8q)-(8q)(XY-YX)+[16(k-B^{\rm en})]Z-Z[16(k-B^{\rm en})],
\]
where brackets delimit words. Collecting equal words gives $12,8,4,4$ coefficients of respective absolute sizes $1,2|\Delta|,|\Delta|,u$ counted before specializations of $\Delta$. Their squared sum is $12+36u+4u^2$. The length-four words of $D_2$ are disjoint from those of $D_0,D_1$. Taking these scalar products with the factor $2048/32^2=2$ gives the displayed block.

For $m\ge3$ the separated cluster lengths are $(2,3),(3,2),(1,4),(4,1)$ of total span $m+3$ and $(1,2),(2,1)$ of span $m+2$. Each pair determines a distinct ordered pattern with a nonempty gap. The only possible common span with the short block is five, where the long-range words have three occupied sites and the short ones have five. Thus all further off-diagonal entries vanish. The diagonal is
$2\|J\|_*^2\|Q_3\|_*^2+2\chi_0\|[k_0]\|_*^2=(2+6u+u^2)/128$, as claimed.

For an integer $R\ge3$, $Z_R^{\rm en}=R^{-1}\sum_{m=0}^{R-1}B_m$, so
\[
 \begin{aligned}
 256\|Z_R^{\rm en}\|_*^2
 &=2+8u f_1^2+(4+12u)f_2^2+(4+8u)\sum_{m=3}^{R-1} f_m^2,\\
 \|\mathcal L_\Delta Z_R^{\rm en}\|_*^2
 &=\frac{(32+96u+16u^2)R-88u}{2048R^2}.
 \end{aligned}
 \tag{F.36}
\]
In particular the leading terms are $(1+2u)R/192$ and $(2+6u+u^2)/(128R)$. As a normalization check, for any integer $r\ge4$, if a density for $A$ has span at most $r$, then $(A,D_{r-1})_*=0$ by the minimum span $r+1$. Hence
\[
 \|J-\mathcal L_\Delta A\|_*^2
 \ge\frac{|(J,B_{r-1})_*|^2}{\|B_{r-1}\|_*^2}
 =\frac{u}{(4+8u)r-6-4u}.
\]

\subsubsection{Optimization of the Abel lower bound}

The exponential weight improves the constant. Put $p=e^{-1/\ell}$ and $F_\ell=F((p^{|r|})_r)=(1-p)\sum_{m\ge0}p^m B_m$. Equations (F.34)--(F.35) imply $\|B_m\|_*=O_\Delta(\sqrt{m+1})$, $\|D_m\|_*=O_\Delta(1)$, proving graph-norm convergence. The exact sums are
\[
 \begin{aligned}
 (J,F_\ell)_*&=\Delta p/16,\\
 256\|F_\ell\|_*^2
 &=2+8up^2+(4+12u)p^4+(4+8u)\frac{p^6}{1-p^2},\\
 \frac{2048\|\mathcal L_\Delta F_\ell\|_*^2}{(1-p)^2}
 &=16+8u+2p(16+24u)+p^2(16+40u+32u^2)\\
 &\quad +p^4(32+104u+16u^2)+(32+96u+16u^2)\frac{p^6}{1-p^2}.
 \end{aligned}
\]
Since $(1-p^2)^{-1}=\ell/2+O(1)$, the squared norms are $(1+2u)\ell/128+O_\Delta(1)$ and $(u^2+6u+2)/(256\ell)+O_\Delta(\ell^{-2})$. Taking $\ell=a/\eta$ in (F.4) gives the lower limit
\[
 \frac{u/256}{a(1+2u)/128+(u^2+6u+2)/(256a)}
\]
as a lower bound for every $a>0$. The maximizing $a=\sqrt{(u^2+6u+2)/(2(1+2u))}$ gives
\[
 \displaystyle
 \liminf_{\eta\downarrow0}D_\Delta^{\rm raw}(\eta)\ge
 \frac{\Delta^2}{2\sqrt{2(1+2\Delta^2)(\Delta^4+6\Delta^2+2)}}>0
 \qquad (|\Delta|>1).
 \tag{F.37}
\]

\subsubsection{Why a separate time-domain estimate is necessary}

Write $L(r)=(1+\log(1/r))^{3/2}$ for $0<r\le1$. From $c\le D(r)\le C L(r)$ for small $r$ one obtains
\[
 \mu([-r,r])\ge \eta D(\eta)-\eta^2\int_{|\omega|>r}\omega^{-2}\,d\mu
 \ge c\eta-2C\eta^2 L(r)/r .
\]
Taking $\eta$ a sufficiently small multiple of $r/L(r)$ and using (F.5) gives $M(t)\gtrsim t/L(1/t)$. This loss is sharp for general positive measures. Start with small $\lambda_1>0$, and define
\[
 L_n=L(\lambda_n),\quad R_n=\lceil L_n^2\rceil,\quad
 \lambda_{n+1}=\lambda_n/R_n,\qquad
 \mu=\frac{\kappa}{2}\sum_{n\ge1}\lambda_n L_n
       (\delta_{\lambda_n}+\delta_{-\lambda_n}).
\]
Since $\log R_n=o(\log(1/\lambda_n))$, $L_{n+1}/L_n\to1$ and the series has finite mass, which we normalize to $1/8$. For $\lambda_{n+1}\le\eta\le\lambda_n$, the two adjacent atoms on each side give
\[
 D(\eta)\ge \frac{\kappa}{2}
 \left(\frac{\eta L_n}{\lambda_n}+
             \frac{\lambda_{n+1}L_{n+1}}{\eta}\right)
 \ge\kappa\sqrt{L_nL_{n+1}/R_n}.
\]
The same parenthesis times a fixed constant bounds $D$ above, since the sums of $L_k/\lambda_k$ for $k\le n$ and $\lambda_kL_k$ for $k>n$ are bounded by geometric multiples of their terms nearest $n$. Thus $c\le D(\eta)\le C L(\eta)$. At $t_n=2\pi/\lambda_n$ all atoms with $k\le n$ give zero in (F.3) by integrality of the ratios. The remaining contribution satisfies $M(t_n)/t_n\le C L_{n+1}/R_n\to0$.

\subsubsection{A conserved projection on a ring}

On a periodic chain of length $N\ge5$ let $S_N=\sum Z_x$, $Q_{3,N}=\sum q_x$, $Y_N=S_N Q_{3,N}$, and let $J_N$ now include the closing bond. The two factors of $Y_N$ commute with each other and with the Hamiltonian. For $I_{N,t}=\int_0^t\alpha_s^{(N)}(J_N)\,ds$,
\[
 \tau_N(I_{N,t}Y_N)=tN\Delta/16,\qquad
 \tau_N(Y_N^2)=\frac N{128}\big[N(1+2u)-2\big].
 \tag{F.38}
\]
For the first equality use conservation and (F.32). To see both directly, use $(Z_a+Z_b)K_{ab}=0$ and put $S_{\widehat{a,b}}=\sum_{v\ne a,b}Z_v$. Then
\[
 Y_N=\Delta\sum_x j_x(Z_{x-1}+Z_{x+2})S_{\widehat{x,x+1}}
      -\sum_x K_{x,x+2} Z_{x+1}S_{\widehat{x,x+2}}.
\]
Distinct unordered pairs of transverse sites give orthogonal words. For $N\ge5$ all displayed pairs are distinct. With $A=Z_{x-1}+Z_{x+2}$ write $S_{\widehat{x,x+1}}=A+B$, where $B$ is independent of $A$. We have $\tau(A^2)=\tau(A^4)=1/2$, $\tau(B^2)=(N-4)/4$. Thus $\tau(A(A+B))=1/2$, $\tau(A^2(A+B)^2)=N/8$. The second sum has longitudinal second moment $\tau(Z_{x+1}^2 S_{\widehat{x,x+2}}^2)=(N-2)/16$. Multiplying by $\tau(K_{ab}^2)=1/8$ gives (F.38). Projection onto $Y_N$ yields
\[
 \frac1N\tau_N(I_{N,t}^2)
 \ge \frac{t^2 u}{2[N(1+2u)-2]}\ge\frac{t^2}{6N}\qquad(u\ge1).
 \tag{F.39}
\]

To compare with the infinite chain uniformly in $\Delta$, pass to the interaction picture of $\Delta H_z$, $H_z=\sum_x Z_x Z_{x+1}$. All bonds of $H_z$ commute. Therefore
\[
 V_x(s)=e^{is\Delta H_z}G_x e^{-is\Delta H_z},\qquad
 j_x^{(z)}(s)=e^{is\Delta H_z}j_x e^{-is\Delta H_z}
\]
are supported in $[x-1,x+2]$ and have norm $1/2$. The full evolved current is the interaction-picture evolution of $j_x^{(z)}(s)$ by the time-dependent interactions $V_x$. In the commutator iteration of Appendix~F.2 each interval meets at most seven such intervals and each step advances by at most three sites. The tail at distance $R$ is bounded by
\[
 C\sum_{m\ge(R-C_0)/3}\frac{(7|s|)^m}{m!}
 \le C'e^{-R/3+7e|s|}.
\]
Only norms and supports enter this estimate. Retain the interaction terms contained in a radius-$R$ interval around the initial bond. Duhamel comparison with the full evolution involves only the bounded number of intervals crossing the cuts, since all exterior terms commute with the truncated evolution. For $R\ge4$ the initial dressed current is common to both. Thus an observable $j_0^{[R]}(s)$ on this interval approximates the full evolved current within
$C(1+|s|)e^{-\mu(R-v_*|s|)}$ in operator norm, with absolute constants, both on the line and on a ring containing the interval.

By translation invariance, the ring autocorrelation per site is the sum over ring displacements of $\tau_N(\alpha_s^{(N)}(j_0)j_x)$. For $|x|\le N/4$ in the shortest representatives use a common truncation of radius $\lfloor N/3\rfloor$ on the ring and line. Its traces agree, and summation costs at most $O(N)$ times the approximation error. For larger distances truncate at half the distance on each geometry. The truncated correlation vanishes by factorization and $\tau(j_x)=0$. Summing the exponential tails and integrating with weight $2(t-s)$ gives absolute $c_*,\mu,v_*>0$ and a fixed polynomial $P$ such that
\[
 \left|M_\Delta(t)-N^{-1}\tau_N(I_{N,t}^2)\right|
 \le P(N,t)e^{-\mu(c_*N-v_*t)} .
\]
Choose $\nu>v_*/c_*$ and $N=\lceil\nu t\rceil$. This is a finite-time comparison of integrated currents. Equation (F.39) therefore gives
\[
 \displaystyle
 \liminf_{t\to\infty}\inf_{|\Delta|\ge1}
 \frac{\Sigma_\Delta^2(t)}t\ge\frac{2}{3\nu}>0 .
 \tag{F.40}
\]
Combining (F.29), (F.37), (F.40) and the staggered rotation proves for every fixed $|\Delta|>1$
\[
 \lim_{t\to\infty}\frac{\log\Sigma_\Delta^2(t)}{\log t}=1,\qquad
 z_{\rm MSD}(\Delta)=2,\qquad
 \lim_{\eta\downarrow0}\frac{\log D_\Delta^{\rm raw}(\eta)}{\log(1/\eta)}=0 .
 \tag{F.41}
\]

\subsection{Positive Drude weight throughout the easy plane}

Let $\Delta=\cos\gamma$, $0<\gamma<\pi$. We construct an almost conserved observable on open chains and estimate its norm by a return probability. The argument applies unchanged at irrational $\gamma/\pi$.

\subsubsection{The open-chain identity}

Use auxiliary indices $r\ge0$ and a real parameter $s$. In this subsection put
\[
 a_r=\cos((r-s)\gamma),\quad c_r=\sin((r-s)\gamma),\quad
 b_r=\sin((r+1)\gamma),\quad d_r=\sin((2s-r)\gamma).
\]
The only nonzero entries allowed in $L,B$ are
\[
 L_{r,r}=a_r I,\qquad L_{r,r+1}=b_r S^+,\qquad
 L_{r+1,r}=d_r S^-,\qquad B_{r,r}=c_r\sigma^z .
\]
We have
\[
 [h_{12},L_1L_2]=\tfrac12\sin\gamma\,(B_1L_2-L_1B_2).
 \tag{F.42}
\]
Indeed shifts of size two give $S_1^\pm S_2^\pm$, commuting with $h_{12}$. The $(r,r+1)$ entry of the product is $b_r(a_r S_2^++a_{r+1}S_1^+)$. Use
\[
 [h_{12},S_2^\pm]=\pm\tfrac12(-S_1^\pm\sigma_2^z+
                          \Delta\sigma_1^z S_2^\pm)
\]
and its site interchange, together with
$\Delta a_r-a_{r+1}=\sin\gamma\,c_r$,
$\Delta a_{r+1}-a_r=-\sin\gamma\,c_{r+1}$.
The $(r+1,r)$ entry is $d_r(a_r S_1^-+a_{r+1} S_2^-)$, giving $d_r\sin\gamma(c_{r+1}\sigma_1^z S_2^- -c_r S_1^-\sigma_2^z)/2$ by the same two identities. On the diagonal the nonscalar terms are
$b_rd_r S_1^+S_2^-+d_{r-1}b_{r-1}S_1^-S_2^+$.
Their commutator with $h_{12}$ on the left is $(d_{r-1}b_{r-1}-b_rd_r)(\sigma_1^z-\sigma_2^z)/4$, and the difference is $\sin(2(r-s)\gamma)\sin\gamma$. This includes $r=0$ since $b_{-1}=0$.

Define $W_{[1,N]}(s)=\langle0|L_1(s)\cdots L_N(s)|0\rangle$. Every finite product uses only paths of height at most $N$. At $s=0$ a return from height one has amplitude $d_0(0)=0$, so $W_{[1,N]}(0)=I$. Telescoping (F.42) gives
\[
 [H_{[1,N]},W_{[1,N]}(s)]=\tfrac12\sin\gamma\sin(-s\gamma)
 \left(\sigma_1^zW_{[2,N]}(s)-W_{[1,N-1]}(s)\sigma_N^z\right).
\]
For $\mathcal Z_N=W_{[1,N]}'(0)/(2\gamma\sin\gamma)$ and
$A_N=i(\mathcal Z_N-\mathcal Z_N^\dagger)$ this becomes
\[
 [H_{[1,N]},\mathcal Z_N]=-\tfrac12(Z_1-Z_N),\qquad
 [H_{[1,N]},A_N]=-i(Z_1-Z_N),\qquad
 \|[H_{[1,N]},A_N]\|_2^2=\tfrac12
 \quad(N\ge2).
 \tag{F.43}
\]

\subsubsection{A transpose identity without division}

Every nontrivial first derivative word has exactly one excursion from zero. Each return contains $d_0(s)=\sin(2s\gamma)$, and $a_0'(0)=0$. The first and last letters are $S^+,S^-$, with the product of their scalar amplitudes cancelled by $2\gamma\sin\gamma$. Between them the path runs from one to one through positive heights. Its successive increments are determined by the physical letters $I,S^+,S^-$. These letters are mutually orthogonal with squared norms $1,1/2,1/2$. Thus distinct excursions give orthogonal words, including when their endpoints differ.

For the interior letters the matrix of squared weights has entries
\[
 T_{r,r}=\cos^2(r\gamma),\qquad T_{r,r\pm1}=\tfrac12\sin^2((r\pm1)\gamma)
 \quad (r,r\pm1\ge1).
\]
Let $P$ have diagonal $\cos^2(r\gamma)$ and entries $P_{r,r\pm1}=\tfrac12\sin^2(r\gamma)$ on the positive integers, with the missing transition to zero interpreted as absorption. Entrywise,
\[
 T=P^{\mathsf T},\qquad (T^m)_{11}=(P^m)_{11}.
\]
The second identity follows by reversing finite paths. It entails no division by any interior $\sin(r\gamma)$. Starting from one, the probability of first absorption at step $m+1$ is $\tfrac12\sin^2\gamma\,(P^m)_{11}$. These events are disjoint even if a positive height is a trap. Consequently
\[
 \sum_{m\ge0}(P^m)_{11}\le 2/\sin^2\gamma,\qquad
 \|\mathcal Z_N\|_2^2=\tfrac14\sum_{m=0}^{N-2}(N-1-m)(P^m)_{11}
 \le\frac{N}{2\sin^2\gamma}.
\]
Here $1/4$ comes from the two endpoints. The first nonidentity letters of $\mathcal Z_N$ and $\mathcal Z_N^\dagger$ are orthogonal. Only excursions of length two contribute to the current overlap, and
$j_x=\tfrac i2(S_x^+S_{x+1}^- -S_x^- S_{x+1}^+)$. Thus on the open chain
\[
 \|A_N\|_2^2\le N/\sin^2\gamma,\qquad
 \tau_N(J_N A_N)=2\|J_N\|_2^2=(N-1)/4 .
 \tag{F.44}
\]

\subsubsection{The order of limits}

For fixed $T>0$ let $\overline J_N(T)=T^{-1}\int_0^T\alpha_t^N(J_N)\,dt$. By (F.43), $\|\alpha_{-t}^N(A_N)-A_N\|_2\le t/\sqrt2$ for positive $t$. Hence
\[
 \left|\tau_N(\overline J_N(T) A_N)-(N-1)/4\right|
 \le T\sqrt{N-1}/8 .
\]
Take $N\to\infty$ with $T$ fixed. The open-chain comparison in Appendix~F.2 and Cauchy--Schwarz with (F.44) give
\[
 M_\Delta(T)/T^2
 =\lim_N N^{-1}\|\overline J_N(T)\|_2^2\ge\sin^2\gamma/16.
\]
Only now let $T\to\infty$. By (F.5),
\[
 \displaystyle D_{\rm Drude}^{\rm raw}(\Delta)\ge
        \frac{1-\Delta^2}{16}>0\qquad (|\Delta|<1).
 \tag{F.45}
\]
In particular $\Sigma_\Delta^2(t)/t^2\to4D_{\rm Drude}^{\rm raw}(\Delta)$ and $z_{\rm MSD}(\Delta)=1$ throughout this interval.

\subsection{Critical divergence of the easy-axis Abel lower limit}

Write $\delta=|\Delta|-1$ and $\Lambda(x)=\sqrt{\log x\,\log\log x}$ for $x\ge e^e$. There are absolute constants $c,C,\delta_0>0$ such that for $0<\delta<\delta_0$,
\[
 \displaystyle
 \liminf_{\eta\downarrow0}D_{0,\Delta}^{\rm raw}(\eta)
 \ge c\,\delta^{-1/4}
 \exp\!\left[-C\sqrt{\log(1/\delta)\,\log\log(1/\delta)}\right].
 \tag{F.46}
\]
Since $\Lambda(x)=o(\log x)$, this implies \eqref{eq:xxz-crit} for every $0<\varepsilon<1/4$. The frequency limit will be taken at fixed anisotropy. The key is to use the quantitative localized XXX primitive of Appendices~B and~C to reduce the flux of an \textbf{exact} easy-axis charge. A fixed nonzero commutator error in a trial charge would enter (F.4) with the divergent coefficient $\eta^{-1}$.

\subsubsection{A variational estimate for two conserved densities}

Throughout the proof take $\Delta>1$. Suppose $q_x,k_x$ are translates of centered Hermitian densities satisfying $\mathcal L_\Delta q_x=k_{x-1}-k_x$. Here and below in this subsection $q,k$ denote a general charge and flux, independent of the energy-current notation in Appendix~F.3. Assume bounded local approximants of radius $m$ with uniformly bounded operator norms and exponentially small $L^2$ errors for each fixed choice of parameters. Define
\[
 Q=[q_0],\qquad
 \alpha=\sum_{x,y\in\mathbb Z}\tau(j_0(q_x\circ Z_y)),\qquad
 v_Q=\inf_b\|[k_0+\mathcal L_\Delta b]\|_* ,
 \tag{F.47}
\]
where the infimum is over centered local Hermitian $b$. For any positive upper bounds $U\ge\|Q\|_*$ and $V\ge v_Q$ we claim
\[
 \liminf_{\eta\downarrow0}D_\Delta^{\rm raw}(\eta)
 \ge c\,\frac{|\alpha|^2}{UV}
 \tag{F.48}
\]
with a universal constant.

First, for centered observables of the specified type, the ordered three-point traces and the connected four-point traces are absolutely summable in relative positions. For four factors the connected trace is the trace of their product minus the three products of pair traces, retaining the order within each pair. To verify summability, order the positions and cut at the largest gap. Truncate each factor at one third of the gap and recenter. The truncated trace factorizes across the gap, so its connected part vanishes. The change is exponentially small in the gap by telescoping the product, trace Cauchy--Schwarz and boundedness of the other factors. The gap is at least the diameter divided by three, proving the assertion, also for any ordering in a Jordan product. The same proof works for two factors. All summability constants in this argument may depend on the fixed densities.

For centered local Hermitian $b,c$ denote their translates by $b_x,c_x$ and set
\[
 \begin{aligned}
 q'_x&=q_x+b_{x-1}-b_x,& k'_x&=k_x+\mathcal L_\Delta b_x,\\
 m'_x&=Z_x+c_{x-1}-c_x,& j'_x&=j_x+\mathcal L_\Delta c_x .
 \end{aligned}
\]
These preserve both conservation laws, both extensive densities and $\alpha$, the last by absolute summability and telescoping. Choose $\|[k'_0]\|_*\le V+\xi$ and $\|[j'_0]\|_*\le\zeta$ for arbitrary $\xi,\zeta>0$. The vanishing Drude weight in (F.29) and the time average in (F.5) justify the latter choice. Indeed the density $\int_0^T(1-t/T)\alpha_t^\Delta(j_0)\,dt$ has derivative $-j_0+T^{-1}\int_0^T\alpha_t^\Delta(j_0)\,dt$, whose second term has vanishing extensive norm as $T\to\infty$. At each fixed $T$ the local approximations converge in graph norm by Appendix~F.1.

Fix a real even $\phi\in C_c^\infty(\mathbb R)$ with $\phi(0)=1$, write $\phi_\ell(r)=\phi(r/\ell)$, and let
\[
 F_\ell=\sum_{x,y}\phi_\ell(x-y)
       \big(q'_x\circ m'_y-\tau(q'_x m'_y)I\big).
\]
This is an extensive sum with finitely many relative displacements. The product approximations converge in graph norm by boundedness and the estimates of Appendix~F.1. The derivative rule follows by local approximation, or by using that $m'_y$ is local and the derivative of $q'_x$ is the stated flux difference. We have $(J,F_\ell)_*\to\alpha$ by dominated convergence.

For precision, let $F_w(a,b)$ denote the analogous centered sum with weight $w(x-y)$. For $w=\phi_\ell$ or either first difference $\phi_\ell(\cdot\pm1)-\phi_\ell$,
\[
 \|F_w(a,b)\|_*^2
 \le \|w\|_{\ell^2}^2
 \big(2\|[a]\|_*^2\|[b]\|_*^2+o(1)\big).
 \tag{F.49}
\]
Indeed the centering removes the internal pairing. The connected term per unit length is bounded by a fixed constant times $\|w\|_\infty^2=o(\|w\|_{\ell^2}^2)$. In the direct pairing, fixing the shifts $p,q$ between the two copies of $a,b$ leaves $\sum_r w(r)w(r+p-q)$. Divided by $\|w\|_{\ell^2}^2$ this tends to one by Riemann sums and is bounded by one. The crossed pairing gives a reflected translate of $w$, with normalized inner product tending to $1$ for $\phi_\ell$ and $-1$ for its first differences by evenness of $\phi$. Absolute summability permits taking these limits against the pair correlations. Thus the direct term tends after normalization to $\|[a]\|_*^2\|[b]\|_*^2$, the crossed term has limiting magnitude $|([a],[b])_*|^2$, and (F.49) follows. Cyclicity makes the two-factor traces identical for all Jordan orderings.

Differencing as in (F.33) gives the two terms with pairs $(k',m')$ and $(q',j')$ and weights $\phi_\ell(r+1)-\phi_\ell(r)$ and $\phi_\ell(r-1)-\phi_\ell(r)$. The scalar parts of the two sums cancel by stationarity of each $\tau(q'_x m'_y)$. Thus we may center the two sums separately before applying (F.49). Since the squared weight norms are asymptotic to $\ell\|\phi\|_{L^2}^2$ and $\ell^{-1}\|\phi'\|_{L^2}^2$, respectively for the original weight and each difference,
\[
 \|F_\ell\|_*^2\le C\ell U^2+o(\ell),\qquad
 \|\mathcal L_\Delta F_\ell\|_*^2
 \le C\ell^{-1}(V+\xi+\zeta U)^2+o(\ell^{-1}).
\]
Take $\ell=(V+\xi+\zeta U)/(\eta U)$ in (F.4), let $\eta\downarrow0$, and then send $\xi,\zeta$ to zero. This proves (F.48).

\subsubsection{A unitary family and its physical densities}

Set $d=2s+1$, $s\in\frac12\mathbb N$, $r=s+\tfrac12$ and $\Delta=\cosh\theta$. We use a real spectral parameter $t$, independent of physical time. In (F.7) take $v=i\theta t$ and normalize the resulting diagonal block. In the doublet with $m=k-r$ put
\[
 p=\theta t,\quad B^2=\sinh^2(\theta r)+\sin^2 p,\quad
 h=\sinh(\theta m),\quad
 g=\cosh(\theta m),\quad
 e=\sqrt{\sinh^2(\theta r)-\sinh^2(\theta m)} .
\]
The unitary is
\[
 U_k(t)=\frac{h\cos p\, D+eX-i g\sin p\,I}{B}.
 \tag{F.50}
\]
At $k=0$ retain the second diagonal entry of (F.50) and at $k=d$ the first, with $e=0$ in both cases. Unitarity follows from $h^2\cos^2p+e^2+g^2\sin^2p=B^2$. Put $a=iU^\dagger\partial_t U$, $a'=\partial_t a$, $\lambda=\sinh\theta/(2\theta)$. With $Y=\left(\begin{smallmatrix}0&-i\\i&0\end{smallmatrix}\right)$ on the doublet,
\[
 a_k=\frac{\theta}{B^2}(g h\,D+e g\cos p\,X-e h\sin p\,Y).
 \tag{F.51}
\]
This follows by multiplication using $XD=-iY$ and cancellation of the scalar derivative of $B$. The upper diagonal block of (F.8), continued analytically, gives
\[
 i[h_{12},U_2U_1]=\lambda\big((\partial_tU_2)U_1-U_2(\partial_tU_1)\big).
 \tag{F.52}
\]
The two derivatives of the scalar normalization cancel. We evaluate all quantities at $t=r$ after differentiation.

For a prefix starting at $l$ let $W_{l,y}=U_y\cdots U_l$ with empty product $I$. Define
\[
 \mathscr E_y^{(l)}(A)=\tau_{\rm aux}(W_{l,y}^\dagger A W_{l,y}),\qquad
 \mathscr D_x^{(l)}(b)=\tau_{\rm aux}(W_{l,x-1}^\dagger b_x W_{l,x-1}).
\]
Here $A$ acts on the auxiliary space alone and $b_x$ on that space and the indicated physical site. We omit the superscript after taking $l\to-\infty$. (The subscripted density map $\mathscr D_x$ is local to Appendix~F.5 and is distinct from the normalized diffusivity $\mathscr D(\eta)$ of (F.3).)

We justify these limits at fixed $s,\theta,t$. For a fixed input the physical approximants are uniformly bounded in operator norm, and tracing out the earliest site gives the next shorter approximant by joint trace invariance under $U_l$. Hence these are nested orthogonal projections in $L^2$ of the longer approximants. Their squared norms increase to a finite limit. Convergence is exponential for the following finite-dimensional reason. Expand
$U^\dagger(A\otimes I)U=\sum_{\nu=0}^3 L_\nu(A)\otimes\sigma^\nu$ in the orthonormal physical Pauli basis, $\sigma^0=I$. In the auxiliary Hilbert space of matrices let $\Pi$ be the orthogonal projection onto $I$ and let
$\mathcal P(B_0)=\sum_\nu L_\nu^\dagger B_0 L_\nu$ act on endomorphisms of that space. After $m$ sites the squared physical norm is $(A,\mathcal P^m(\Pi)A)_2$, by summing the squared scalar coefficients of the physical words. For an input $b_x$ first expand at $x$ and sum this formula over its four coefficients. Unitarity gives $\mathcal P(I)=I$, and $L_\nu(I)=\mathbf1_{\nu=0} I$ gives $\mathcal P(\Pi)\ge\Pi$ since the positive contraction $\mathcal P(\Pi)$ fixes the identity vector. Thus $\mathcal P^m(\Pi)$ converges in finite dimension. In Jordan normal form a convergent orbit is its limit plus polynomial multiples of powers with modulus strictly below one. This proves exponential convergence of squared norms, hence of the approximants by orthogonality. It also proves graph-norm convergence by the estimates in Appendix~F.1. No rate uniform in $s$ is needed.

Write $\langle b\rangle=\tau_{\rm aux,ph}(b)$ and use the centered densities
\[
 \begin{aligned}
 q_x&=s\big(\mathscr D_x(a)-\langle a\rangle I\big),\\
 k_x&=-is[h_x^\Delta,\mathscr D_x(a)]
         -\lambda s\big(\mathscr D_x(a')-\langle a'\rangle I\big).
 \end{aligned}
 \tag{F.53}
\]
Their continuity equation follows by differentiating a prefix identity. To keep track of the left boundary, let $\mathfrak a_x=W_{l,x-1}^\dagger a_x W_{l,x-1}$ before the auxiliary trace and define $\mathfrak a_x^{[1]}$ by replacing $a$ by $a'$. By (F.52),
\[
 W_{l,x}^\dagger H_{[l,x]} W_{l,x}
   =H_{[l,x]}-\lambda(\mathfrak a_x-a_l),\qquad
 P_x=i W_{l,x}^\dagger\partial_t W_{l,x}=\sum_{y=l}^x\mathfrak a_y.
\]
The derivative of the conjugated Hamiltonian is $-i[W_{l,x}^\dagger H_{[l,x]}W_{l,x},P_x]$ and
$\partial_t\mathfrak a_x=\mathfrak a_x^{[1]}-i[\mathfrak a_x,P_{x-1}]$.
Since $P_x-P_{x-1}=\mathfrak a_x$, cancellation gives
\[
 i[H_{[l,x]},P_x]=\lambda(\mathfrak a_x^{[1]}-a_l')
                          -i\lambda[a_l,P_x].
\]
Extending the Hamiltonian to $[l,b]$ with $b>x$ adds $i[h_x^\Delta,\mathfrak a_x]$. Subtracting the formula at $x-1$, for $l<x<b$, and taking the auxiliary trace gives
\[
 i[H_{[l,b]},q_x^{(l)}]
 =k_{x-1}^{(l)}-k_x^{(l)}
    -i\lambda s\,\tau_{\rm aux}[a_l,\mathfrak a_x].
 \tag{F.54}
\]
For a fixed physical test $O$ the pairing of the last term vanishes once $l$ lies to the left of its support, by moving the commutator onto $O^\dagger$ in the full trace. The omitted bond at $l-1$ also has zero pairing then. Graph-norm convergence and density of local tests give $\mathcal L_\Delta q_x=k_{x-1}-k_x$ on the line.

\subsubsection{Uniform norm and flux estimates}

In the rest of the argument $t=r$ and $\theta s\le c_*$ for a sufficiently small absolute constant. We consider $s\ge1$. All estimates below are uniform in this range. The diagonal transfer $P f=\tau_{\rm ph}(U^\dagger f U)$ has off-diagonal entries $p_k/2$ with
\[
 p_k=\frac{\sinh(k\theta)\sinh((d-k)\theta)}{B^2}
 \asymp\frac{k(d-k)}{s^2}.
\]
Its diagonal completes each row to one. The comparison follows from $B^2\asymp\theta^2s^2$ and bounded $\theta d$. Equation (F.51) gives
\[
 (\tau_{\rm ph}a)_n=\frac{\theta\sinh\theta}{2B^2}\cosh(2\theta M_n),\qquad
 \tau_{\rm ph}a'=-\beta_t\,\tau_{\rm ph}a,\qquad
 \beta_t=\frac{\theta\sin(2\theta t)}{B^2}.
 \tag{F.55}
\]
In particular $\|sa\|_{\rm op}\le C$, $\|sa'\|_{\rm op}\le C/s$. Indeed differentiating the prefactor costs $|\beta_t|\le C/s$ and differentiating the trigonometric factors costs $\theta\le C/s$.

For $b=s(a-\langle a\rangle I)$ or $s(a'-\langle a'\rangle I)$ solve
$(1-P)f=h_0^{\rm a}$ with $h_0^{\rm a}=\tau_{\rm ph} b$ and $\sum f_n=0$. The source has mean zero and sup norm bounded respectively by $C(\theta s)^2/s$ and $C(\theta s)^2/s^2$, since the oscillation of the hyperbolic cosine in (F.55) is $O((\theta s)^2)$. The path is connected, and summing from the nearer end gives
\[
 \nabla f_k=-\frac{2}{p_k}\sum_{n<k}h_0^{\rm a}(n),\qquad
 |\nabla f_k|\le C\frac{s^2\min(k,d-k)}{k(d-k)}\|h_0^{\rm a}\|_\infty
 \le Cs\|h_0^{\rm a}\|_\infty .
\]
This includes $k=1,d-1$. Now $\widehat b=b+U^\dagger fU-f$ has zero physical trace and
$\|\widehat b\|_{\rm op}\le\|b\|_{\rm op}+\|\nabla f\|_\infty$ by the doublet estimate. In the physical density the change is the difference $\mathscr E_x(f)-\mathscr E_{x-1}(f)$, which has zero extensive norm. The corrected densities are orthogonal at different right endpoints, since the last physical trace vanishes. We conclude that
\[
 \|Q_s\|_*\le C,\qquad
 \big\|[s(\mathscr D_0(a')-\langle a'\rangle I)]\big\|_*\le C/s,\qquad Q_s=[q_0].
 \tag{F.56}
\]

Decompose $sa=A^0\otimes I+\sum_{\alpha=x,y,z} A^\alpha\otimes\sigma^\alpha$ and put $A_y^\alpha=\mathscr E_y(A^\alpha)$. The fields are supported to the left of and including $y$. Since $-i[h_x,\sigma_x^\alpha]=2j_x^\alpha$ for $\mathbf j_x=\mathbf S_x\times\mathbf S_{x+1}$, (F.53) implies, with $\delta=\Delta-1$,
\[
 k_x=2\sum_\alpha A_{x-1}^\alpha j_x^\alpha+\rho_x,\qquad
 \|[\rho_0]\|_*\le C(s^{-1}+\delta).
 \tag{F.57}
\]
Indeed the additional commutator with $\delta Z_x Z_{x+1}$ has norm $O(\delta)$ and zero trace at $x+1$, and the other remainder is bounded by (F.56).

We will need slow variation of these fields. For any interval $D_0$ of $b$ consecutive cuts write $\overline A_{D_0}^\alpha=b^{-1}\sum_{y\in D_0} A_y^\alpha$. Then
\[
 \begin{aligned}
 \|A_y^\alpha\|_{\rm op}&\le C,\\
 \|A_y^\alpha-A_z^\alpha\|_2
 &\le C\left(\frac{\sqrt{|y-z|}}s+\frac{|y-z|}{s^2}\right),\\
 \|\mathcal L_\Delta\overline A_{D_0}^\alpha\|_2
 &\le C\left(\frac1{s\sqrt b}+\frac1{s^2}\right).
 \end{aligned}
 \tag{F.58}
\]
Here is a proof of the uniform commutator estimates behind (F.58). In the auxiliary spin-$s$ basis let $T^z=M$ and
$T^+|n\rangle=\sqrt{(n+1)(d-1-n)}\,|n+1\rangle$, $T^-=(T^+)^\dagger$. The matrices $T^a/s$ for Cartesian $a$ have norm at most one and commutators $i\sum_c\epsilon_{abc}(T^c/s)/s$. Each physical block of $U$ and $sa$ is a sum of bounded analytic functions of $M/s$ and their products with one $T^\pm/s$. To see uniformity, the raising amplitude $e/B$ from $n$ to $n+1$ equals the corresponding entry of $T^+/s$ times
\[
 \frac{s\theta}{B}
 \left(\frac{\sinh(\theta(n+1))}{\theta(n+1)}
       \frac{\sinh(\theta(d-1-n))}{\theta(d-1-n)}\right)^{1/2}.
\]
The removable values are taken at zero. For sufficiently small $c_*$ the square root is analytic and bounded on $|M/s|\le2$ by the power series near one. The other factors in (F.50)--(F.51) have the same bounded analyticity after using $\sinh(\theta m)=O(\theta s)$ on that disk and $B\asymp\theta s$. Thus the expansions in normalized spin monomials have absolutely summable coefficients even with any fixed polynomial weight in degree. By Leibniz, commuting two monomials of degrees $a_1,a_2$ costs at most $a_1a_2/s$ in norm. A second commutation with degree $a_3$ costs at most another $(a_1+a_2)a_3/s$. These bounds extend by summation to the blocks and their adjoints.

Write $U=\sum_{\nu=0}^3 u_\nu\otimes\sigma^\nu$. The coefficients $u_x,u_y$ are Hermitian, since the two off-diagonal blocks of $U$ are adjoints. The addition laws give
\[
 u_0=\frac{\sinh(\theta/2)\cos p-i\cosh(\theta/2)\sin p}{B}\cosh(\theta M),\qquad
 u_z=\frac{\cosh(\theta/2)\cos p-i\sinh(\theta/2)\sin p}{B}\sinh(\theta M).
\]
Thus each $u_\nu$ is a scalar multiple of a Hermitian matrix. For $A=A^\alpha$ one has
\[
 \|U^\dagger AU-A\|_{\rm op}\le C/s,\qquad
 \tau_{\rm ph}(U^\dagger AU-A)
 =-\tfrac12\sum_\nu [u_\nu^\dagger,[u_\nu,A]],
 \tag{F.59}
\]
because $\sum u_\nu^\dagger u_\nu=\sum u_\nu u_\nu^\dagger=I$ and $u_\nu^\dagger A u_\nu=u_\nu A u_\nu^\dagger$ for each coefficient. The double commutator sum in (F.59) is $O(s^{-2})$ in operator norm. The increment $A_y^\alpha-A_{y-1}^\alpha$ is $\mathscr D_y(U^\dagger AU-A)$. Its physically centered part has norm $O(1/s)$ and zero trace at $y$, while the remaining part has norm $O(1/s^2)$. Orthogonality for the former and the triangle inequality for the latter give the spatial estimate in (F.58).

For the time derivative, the undifferentiated prefix identity above (F.54) gives
\[
 \mathcal L_\Delta A_y^\alpha
 =i[h_y^\Delta,A_y^\alpha]+i\lambda\mathscr D_y([a,U^\dagger A U]).
\]
The finite left term is $-i\lambda\tau_{\rm aux}[a_l,W_{l,y}^\dagger A W_{l,y}]$, which vanishes against local tests in the same limit as in (F.54). The last displayed commutator inside $\mathscr D_y$ has norm $O(s^{-2})$, by $\|[sa,A]\|_{\rm op}\le C/s$ and (F.59). In the crossing term one may subtract $A_{y-1}^\alpha$ inside the commutator. This bounds it by $C/s$ and its trace at $y+1$ vanishes. Averaging the orthogonal crossing terms and the bounded remainder proves the last line of (F.58).

\subsubsection{The three-point overlap}

The following calculation obtains a nonvanishing overlap without any uniform estimate on a localization length. At fixed parameters let
\[
 f(n)=\sum_z\tau((j_n\circ q_0)Z_z),\qquad
 g(n)=\sum_z\tau((Z_n\circ k_0)Z_z).
\]
Stationarity applied to $\tau((Z_n\circ q_0)Z_z)$ and summed over $z$ gives
$0=f(n-1)-f(n)+g(n+1)-g(n)$.
The derivative on $Z_z$ telescopes and the shift of $k_{-1}$ is absorbed by translating the other two factors. The exponential summability proved above permits multiplication by $n$ and summation. Hence
\[
 \alpha_s=\sum_n f(n)=\sum_n g(n)
          =\sum_{n,z}\tau(k_0 Z_n Z_z).
 \tag{F.60}
\]
Here the first equality uses cyclicity of the Jordan triple trace and translation invariance.

Introduce a real variable $w$ for a product tilt with one-site density proportional to $e^{w Z}$. Denote the corresponding finite expectation by $\langle\cdot\rangle_w$ and put $\pi_w(n)=e^{wM_n}/\sum_j e^{wM_j}$. For the finite-prefix $k_0^{(l)}$ the second derivative of its tilted expectation at $w=0$ is the sum in (F.60) on its supporting interval with $k_0$ replaced by $k_0^{(l)}$. This follows by differentiating the denominator as well, using $\tau(k_0^{(l)})=0$. The resulting sums converge to (F.60), since replacing the finite density costs at most a quadratic polynomial in the length times an exponentially small error, and the infinite sum converges absolutely.

The crossing commutator has zero tilted expectation since $h_0^\Delta$ preserves the bond magnetization. Averaging the prefix conjugation for the other term evolves diagonal auxiliary functions by a birth-and-death matrix with upward probability $(1+\tanh(w/2))p_{n+1}/2$ and downward probability $(1-\tanh(w/2))p_n/2$. The ratio across an edge is $e^w$, giving stationary distribution $\pi_w$. Internal transitions are positive and an endpoint has a holding probability. Hence at zero the eigenvalue one is simple and all other eigenvalues have modulus strictly below one. The stationary projection is $\mathbf1\pi_w^{\mathsf T}$, analytic near zero. Subtract it from the transition matrix. Some fixed power of the difference has norm below one at zero, hence also in a small complex disk by continuity. The powers of the transition matrix therefore converge exponentially to the stationary projection there, including their first two derivatives at zero by Cauchy's formula. This justifies computing the curvature from the stationary expression even though the finite auxiliary trace starts uniform.

Write $\mathbb E_w$ for averaging with $\pi_w$. By the two diagonal entries of (F.51) the stationary expectation of $a$ is
\[
 A(w)=\frac{\theta}{2B^2}
 \left(\sinh\theta\,\mathbb E_w\cosh(2\theta M)
     +\tanh(w/2)\cosh\theta\,\mathbb E_w\sinh(2\theta M)\right).
\]
That of $a'$ is $-\beta_t A(w)$, because the tilted physical average $\langle\cdot\rangle_{w,\rm ph}$ is diagonal in $Z_0$ (so only the diagonal $B^{-2}$ entries of $a_k$ in (F.51) contribute to $a'$, where $\partial_t(B^{-2})=-\beta_t B^{-2}$) and $p_k$ affects the transitions while leaving $\pi_w$ fixed. Equations (F.53) and (F.60) now yield
\[
 \begin{aligned}
 \alpha_s&=\lambda s\beta_t A''(0),\\
 A''(0)&=\frac{\theta}{2B^2}
 \left(\sinh\theta\,\operatorname{Cov}_0(M^2,\cosh(2\theta M))
       +\cosh\theta\,\mathbb E_0[M\sinh(2\theta M)]\right).
 \end{aligned}
 \tag{F.61}
\]
Since $\mathbb E_0 M^2=s(s+1)/3$ and $|M|\le s$, the covariance is $O(\theta^2s^4)$ and the second expectation is $2\theta s(s+1)(1+O((\theta s)^2))/3$. Using $B^2=2\theta^2r^2(1+O((\theta s)^2))$ and $\beta_t=r^{-1}(1+O((\theta s)^2))$ at $t=r$ gives
\[
 \alpha_s=\frac{s^2(s+1)}{12r^3}\big(1+O((\theta s)^2)\big),\qquad
 |\alpha_s|\ge c_0>0
 \tag{F.62}
\]
for a sufficiently small choice of $c_*$. The constants in (F.56), (F.58) and (F.62) are independent of $s$.

\subsubsection{The localized XXX primitive and the cost of anisotropy}

We recall precisely the localized primitive estimate of Appendix~B used here. In the isotropic normalization $q_s=s+\tfrac12$, $c_s=s(s+1)$, the scattering matrix is $F_{s,x}=(\tfrac12+\boldsymbol\sigma_x\cdot\mathbf T)/q_s$, with $\mathcal L b_{s,x}^z=\mathcal T_s j_x^z-j_x^z$. For translations of a density $v$ write
\[
 \mathfrak N(v)=\sup_{a\ne0}
 \frac{\|\sum_x a_x\theta_x v\|_2}{\|a\|_{\ell^2}}
\]
over finitely supported coefficients. For every sufficiently large integer $R$ there are centered local Hermitian translates $C_x^\alpha,E_x^\alpha$, both supported in $[x-R/10,x+R/10]$, with
\[
 \begin{gathered}
 \mathcal L C_x^\alpha=j_x^\alpha-E_x^\alpha,\qquad
 \mathfrak N(C_0^\alpha)\le CR,\qquad
 \mathfrak N(E_0^\alpha)\le CR^{-1/2}e^{A\Lambda(R)},\\
 \|C_0^\alpha\|_{\rm op}\le CR^2 .
 \end{gathered}
 \tag{F.63}
\]
All constants are absolute. Indeed, apply Appendix~C, Lemma~C.2, (C.7) at radius $\rho=\lfloor R/20\rfloor$. Then $\rho+2\le R/10$, $\rho\asymp R$ and $\Lambda(\rho)\le\Lambda(R)$. The operator bound holds for the same primitive. In the notation of that proof the sum of the absolute coefficients of the auxiliary magnetization insertions is at most $k_*n$, each insertion has norm at most $s_{k_*}$, and conjugations, normalized partial traces and the final conditional expectation are contractions in operator norm. The scale choice there gives $k_*n s_{k_*}^2\le\rho$ with $s_{k_*}\ge1$, which even bounds the norm by $C\rho$ for large $\rho$.

One can also obtain (F.63) from Appendix~B, Proposition~B.8, (B.44)--(B.45). The error there is bounded by
\[
 R^{-1/2}\exp\!\left(CK\log(K+2)+\frac{5\log R}{K+10}\right).
\]
Take $K=\lfloor\sqrt{\log R/\log\log R}\rfloor$. Both terms in the exponent are $O(\Lambda(R))$. The threshold $F_K(2n_0(K))^{K+10}$ in the proof of (B.45) has logarithm $O(K\log(K+2))=o(\log R)$. In the recursion preceding (B.46) the $i$th average of magnetization insertions costs at most $(n_i-1)s_i/2$ in operator norm. The same contractions give a total at most $\sum_i n_i s_i^2\le C n_Ks_K^2\le CR$ by (B.30), (B.43)--(B.44). Appendix~E.2, (E.49), gives the related fixed-$K$ localization with $n=\lfloor(R/100)^{1/(K+10)}\rfloor$ and operator bound $CKn s_K$. The uniform estimates here use (F.63) directly and require no uniformity in the thermal constants of (E.49). We use (F.63) only for the isotropic generator.

Put $\mathcal L_z=i[H_z,\cdot]$, so $\mathcal L_\Delta=\mathcal L+\delta\mathcal L_z$. For an interval $I$ of $R$ cuts let $X_I=\sum_{x\in I}a_x C_x^\alpha$, $\sum_{x\in I}|a_x|^2=1$. Then $\|X_I\|_2\le CR$ by (F.63), and $\|X_I\|_{\rm op}\le CR^2\sum_{x\in I}|a_x|\le CR^{5/2}$. All Ising bonds meeting the enclosing support interval sum to an observable $V_I$ with $m\le4R$ bonds for large $R$, so $\|V_I\|_{\rm op}\le m/4\le R$. Under the product trace the signs $2Z_i$ are independent and uniform. The first sign and their successive pair products determine every sign, so the pair products are themselves independent uniform signs. Hence
\[
 \tau(e^{t V_I})=\cosh(t/4)^m\le e^{mt^2/32},\qquad
 \tau(\mathbf1_{\{|V_I|>u\}})\le2e^{-8u^2/m}
\]
by exponential Markov bounds with $t=16u/m$. Splitting $V_I$ at spectral threshold $u$ gives
\[
 \|[V_I,X_I]\|_2\le
 2u\|X_I\|_2+2\|V_I\|_{\rm op}\|X_I\|_{\rm op}
                \tau(\mathbf1_{\{|V_I|>u\}})^{1/2}.
\]
For $u=3\sqrt{R\log R}$ the square root of the tail probability is at most $\sqrt2 R^{-9}$. The last term is therefore $O(R^{-11/2})$, while the first is $O(R^{3/2}\sqrt{\log R})$. Partition general coefficients into intervals of length $R$. Outputs for intervals separated by more than a fixed number of blocks are orthogonal, since each commutator is centered and their supports are disjoint. Cauchy--Schwarz on the bounded number of neighboring blocks gives
\[
 \mathfrak N(\mathcal L_z C_0^\alpha)\le C R^{3/2}\sqrt{\log R}.
 \tag{F.64}
\]
In particular the anisotropy cost for the normalized sum of a block is $\delta R^{3/2}\sqrt{\log R}$ up to an absolute constant. This estimate treats the joint auxiliary construction without a single-spin approximation.

\subsubsection{The truncated Yangian estimate and its frequency range}

To distinguish the finite-frequency estimate from the DC bound, consider the quadratic Yangian trial charge. For vector densities write
\[
 \mathcal B_g(\mathbf A,\mathbf B)=
 \sum_{x\in\mathbb Z}\sum_{r\ge1}g_r
 (A_x^x B_{x+r}^y-A_x^y B_{x+r}^x),
\]
where the two factors in each term act on disjoint supports. Set
\[
 d_r=\frac{(R-|r-2R|)_+}{R^2},\qquad f_r=\sum_{u\ge r}d_u,\qquad
 a_r=d_{r-1},\quad b_r=-d_r,\quad c_r=d_r-d_{r-1}.
\]
With $F_0=\mathcal B_f(\mathbf S,\mathbf S)$ take
\[
 Z_R=F_0-\mathcal B_a(\mathbf C,\mathbf S)
          -\mathcal B_b(\mathbf S,\mathbf C)
          +\mathcal B_c(\mathbf C,\mathbf C).
\]
Since $\sum d_r=1$ the nearest-neighbor term in $F_0$ is $J$. Every correction has two centered factors too widely separated to overlap $J$, so $(J^z,Z_R)_{*,0}=1/8$. By isotropic continuity,
\[
 \mathcal L F_0=\mathcal B_a(\mathbf j,\mathbf S)+\mathcal B_b(\mathbf S,\mathbf j).
\]
Indeed the boundary of the relative-coordinate sum contributes
\[
 \sum_x(\mathbf S_x\times\mathbf j_x-\mathbf j_x\times\mathbf S_{x+1})^z
 =\sum_x(Z_x-Z_{x+1})/2=0
\]
by the on-site multiplication law. Using $a_{r+1}-a_r=b_{r-1}-b_r=c_r$ and (F.63) gives
\[
 \mathcal L Z_R=\mathcal B_a(\mathbf E,\mathbf S)+\mathcal B_b(\mathbf S,\mathbf E)
             -\mathcal B_c(\mathbf E,\mathbf C)-\mathcal B_c(\mathbf C,\mathbf E).
\]

For $g=a,b,c$ the extensive norm of each component product in $\mathcal B_g$ is at most $\|g\|_{\ell^2}\mathfrak N(A)\mathfrak N(B)$. Indeed, each factor is supported within $R/8$ of its center for large $R$. In the squared norm a factor from one pair can meet at most one factor of the other pair. An isolated factor gives zero by centering, and the order of the two disjoint supports excludes a crossed matching. The remaining trace factors into the two covariances. Equivalently, for a finite interval of left endpoints the Gram form is the tensor product of the two translation Gram forms on the array $\mathbf1_I(x)g_{y-x}$. Their operator norms are bounded by the squared $\mathfrak N$ norms. Dividing by $|I|$ and passing to the limit proves the estimate.

Since $\|a\|_2+\|b\|_2=O(R^{-1/2})$, $\|c\|_2=O(R^{-3/2})$ for counting measure, and the distinct distances in $F_0$ are orthogonal, we obtain
\[
 \|Z_R\|_*\le C\sqrt R,\qquad
 \|\mathcal L Z_R\|_*\le C R^{-1}e^{A\Lambda(R)}.
\]
Furthermore $\|\mathcal L_z F_0\|_*\le C\sqrt R$. A contributing Ising bond meets precisely one transverse endpoint, leaving two transverse letters at the original separation and one neighboring longitudinal letter. A bond meeting both endpoints commutes with their product. Each output word therefore has bounded multiplicity and there are $O(R)$ words up to translation. Applying (F.64) to the separated terms gives
\[
 \|\mathcal L_z Z_R\|_*
 \le C\left(\sqrt R+R^{-1/2}(R^{3/2}\sqrt{\log R}+R)
       +R^{-3/2}R\cdot R^{3/2}\sqrt{\log R}\right)
 \le C' R\sqrt{\log R}.
\]
Consequently (F.4) gives
\[
 D_{0,\Delta}^{\rm raw}(\eta)\ge
 \frac{c}{\eta R+\eta^{-1}(R^{-2}e^{2A\Lambda(R)}+\delta^2 R^2\log R)} .
\]
At $\delta=0$ the upper estimate in (F.4) with $[C_0^z]$ is $C(\eta R^2+\eta^{-1}R^{-1}e^{2A\Lambda(R)})$, since $\|[v]\|_*\le\mathfrak N(v)$ by interval averaging. Taking $R=\lceil\eta^{-2/3}\rceil$ in both bounds gives $D_{0,1}^{\rm raw}(\eta)=\eta^{-1/3}\exp(\pm O(\Lambda(1/\eta)))$. At fixed $\delta>0$ the term $\eta^{-1}\delta^2R^2\log R$ prevents this estimate from giving a positive lower limit. We next use (F.63) on blocks in the flux of (F.53), keeping that charge exactly conserved.

\subsubsection{Reduction of the exact flux on blocks}

For an interval $I$ of $R$ consecutive cuts let $C_I^\alpha=\sum_{x\in I} C_x^\alpha$ and $J_I^\alpha=\sum_{x\in I}j_x^\alpha$. Enclose the supports of these operators and $\mathcal L_\Delta C_I^\alpha$ in the interval obtained by enlarging $I$ by $\lceil R/10\rceil+4$ sites on each side, increasing the fixed margin if needed. Let $D_I$ consist of $R$ consecutive cuts immediately to its left with a gap of three sites. Set $F_I^\alpha=\overline A_{D_I}^\alpha$. Then $F_I^\alpha$ and $\mathcal L_\Delta F_I^\alpha$ have support strictly to the left of the physical interval. All distances between the chosen cuts and $I$ are $O(R)$.

For the leading part of (F.57) take the block correction $B_I=-2\sum_\alpha F_I^\alpha C_I^\alpha$. The corrected sum is exactly
\[
 \begin{aligned}
 R_I&=2\sum_{x\in I,\alpha} A_{x-1}^\alpha j_x^\alpha+\mathcal L_\Delta B_I\\
 &=2\sum_{x\in I,\alpha}(A_{x-1}^\alpha-F_I^\alpha)j_x^\alpha\\
 &\quad+2\sum_\alpha F_I^\alpha(J_I^\alpha-\mathcal L_\Delta C_I^\alpha)
       -2\sum_\alpha(\mathcal L_\Delta F_I^\alpha)C_I^\alpha .
 \end{aligned}
 \tag{F.65}
\]
For distinct $x$ the summands in the first line of the expansion are orthogonal by the zero trace at $x+1$. The first two estimates of (F.58) thus bound their sum divided by $\sqrt R$ in $L^2$ by $C(\sqrt R/s+R/s^2)$. In the next term the factors have disjoint supports, so the $L^2$ norm of the product is exactly the product of the norms. Use
\[
 J_I^\alpha-\mathcal L_\Delta C_I^\alpha
 =\sum_{x\in I} E_x^\alpha-\delta\mathcal L_z C_I^\alpha .
\]
By (F.63)--(F.64) with coefficients $\mathbf1_I/\sqrt R$, the cost after dividing by $\sqrt R$ is at most $C(R^{-1/2}e^{A\Lambda(R)}+\delta R^{3/2}\sqrt{\log R})$. Finally,
\[
 \frac{\|(\mathcal L_\Delta F_I^\alpha)C_I^\alpha\|_2}{\sqrt R}
 =\|\mathcal L_\Delta F_I^\alpha\|_2\frac{\|C_I^\alpha\|_2}{\sqrt R}
 \le C\left(\frac1{s\sqrt R}+\frac1{s^2}\right)R .
\]
This uses the full anisotropic time derivative from (F.58).

To recover a translation sum, use the density $B_I/R$ at the left endpoint of every translated block. Each leading flux term is then counted with total weight one. For two translates separated by more than $C R$ the earlier $R_I$ is entirely to the left of the physical interval of the later one. Each term of the later block has a centered right factor independent of all operators to its left. In the first sum of (F.65) trace out the last site $x+1$ for that term, and in the remaining sums trace out the whole physical interval. This proves orthogonality at such separations despite the overlapping left tails. There are $O(R)$ remaining displacements, so
$\|[R_I/R]\|_*^2\le C\|R_I\|_2^2/R$.
For fixed $s,R,\theta$ the correction is approximable by local Hermitian densities in graph norm, by the exponential prefix estimate and disjoint support. It is therefore admissible in the infimum in (F.47). Including $\rho$ from (F.57) proves
\[
 v_{Q_s}\le C\left(
 R^{-1/2}e^{A\Lambda(R)}+\frac{\sqrt R}{s}+\frac R{s^2}
 +\delta R^{3/2}\sqrt{\log R}+s^{-1}+\delta\right).
 \tag{F.66}
\]

Choose $s=\tfrac12\lfloor 2c_*/\theta\rfloor$ and $R=\lceil s\rceil$. As $\theta\downarrow0$, $\theta s\le c_*$ and $R\asymp s\asymp\delta^{-1/2}$ since $\delta=\cosh\theta-1\sim\theta^2/2$. Thus $\sqrt R/s=O(s^{-1/2})$, $R/s^2=O(s^{-1})$ and $\delta R^{3/2}\sqrt{\log R}=O(s^{-1/2}\sqrt{\log s})$. Since $\Lambda(R)=O(\Lambda(s))$ and $\log\log s=o(\Lambda(s))$, (F.66) gives
\[
 v_{Q_s}\le C s^{-1/2}e^{C\Lambda(s)} .
\]
For each fixed anisotropy take this positive upper bound as $V$ in (F.48), with the absolute $U$ from (F.56) and the overlap (F.62). Since $\log s=\tfrac12\log(1/\delta)+O(1)$, we obtain
\[
 \liminf_{\eta\downarrow0}D_{0,\Delta}^{\rm raw}(\eta)
 \ge c\,s^{1/2}e^{-C\Lambda(s)}
 \ge c'\delta^{-1/4}e^{-C'\Lambda(1/\delta)} .
\]
The auxiliary spin, block length and approximating flux corrections are fixed as the bilinear kernel length tends to infinity. The correction tolerances are removed at fixed $\Delta$ before $\Delta\downarrow1$. In particular, the parameter-dependent summability and approximation rates in (F.48) and (F.54) do not enter the constants in (F.46). By (F.2) the same conclusion holds on the negative easy axis. This proves (F.46) and in particular
\[
 \lim_{|\Delta|\downarrow1}\ \liminf_{\eta\downarrow0}
 D_{0,\Delta}^{\rm raw}(\eta)=+\infty .
 \tag{F.67}
\]
Determining the exact critical divergence exponent remains open.

\subsubsection{Proof completion of the zero-bias branches of Theorem~\ref{thm:xxz-phase}}

For the Hamiltonian and current of Appendix~F.1, the following statements hold in the thermodynamic limit.

\begin{itemize}
\item \textbf{Easy plane, $|\Delta|<1$.} The raw Drude weight is at least $(1-\Delta^2)/16$. One has $\eta D_{0,\Delta}^{\rm raw}(\eta)\to D_{\rm Drude}^{\rm raw}(\Delta)$ and $\Sigma_{0,\Delta}^2(t)/t^2\to4D_{\rm Drude}^{\rm raw}(\Delta)$. Thus $z_{\rm MSD}=1$.
\item \textbf{Isotropic points, $|\Delta|=1$.} The Drude weight vanishes. With $L=\log(1/\eta)$ in the frequency estimate and $L=\log t$ in the time estimate, the two-sided envelopes are
\[
    D_{0,\Delta}^{\rm raw}(\eta)=\eta^{-1/3}\exp\!\big(\pm O(\sqrt{L\log L})\big),\qquad
    \Sigma_{0,\Delta}^2(t)=t^{4/3}\exp\!\big(\pm O(\sqrt{L\log L})\big).
\]
Here $\exp(\pm O(g))$ denotes bounds between $e^{-Cg}$ and $e^{Cg}$ for large $L$. In particular $z_{\rm MSD}=3/2$.
\item \textbf{Easy axis, $|\Delta|>1$.} The Drude weight vanishes and
\[
   \begin{aligned}
   0<\frac{\Delta^2}{2\sqrt{2(1+2\Delta^2)(\Delta^4+6\Delta^2+2)}}
      &\le\liminf_{\eta\downarrow0} D_{0,\Delta}^{\rm raw}(\eta),\\
   D_{0,\Delta}^{\rm raw}(\eta)&\le C_\Delta(1+\log(1/\eta))^{3/2}
                  &&(0<\eta\le1),\\
   c t&\le\Sigma_{0,\Delta}^2(t)\le C_\Delta t(1+\log t)^{3/2}
                  &&(t\ge t_0).
   \end{aligned}
\]
The constants $c,t_0$ in the linear lower bound are uniform for $|\Delta|\ge1$. Thus $z_{\rm MSD}=2$. The Abel lower limit satisfies (F.46) as $|\Delta|\downarrow1$.
\end{itemize}

\textbf{Proof of the summary.} The easy-plane and easy-axis statements follow from (F.45), (F.6), (F.29), (F.37), (F.40) and (F.46). For $\Delta=1$ the conductivity bounds are those of Appendix~B, (B.66), with $\mathcal G(L)=O(\sqrt{L\log L})$. To spell out the passage from its frequency envelope to the time envelope, let $r\downarrow0$, $L=\log(1/r)$ and $g(L)=\sqrt{L\log L}$. With $\eta=r e^{-A g(L)}$ the positive-measure inequality used after (F.37) gives
\[
 \mu_1([-r,r])\ge \eta D_1^{\rm raw}(\eta)-2\eta^2 D_1^{\rm raw}(r)/r .
\]
The first term is at least $r^{2/3}\exp(-2Ag(L)/3-Cg(L+Ag(L)))$, the second at most $2r^{2/3}\exp((-2A+C)g(L))$. Since $g(L+Ag(L))/g(L)\to1$ for fixed $A$, choosing $A$ sufficiently large makes the second term at most half the first for all large $L$. The upper bound $\mu_1([-r,r])\le2rD_1^{\rm raw}(r)$ gives the matching sub-power envelope about $r^{2/3}$. This recovers the spectral estimate in Appendix~B, (B.68), at the stated precision. The kernel comparison (B.69) then gives the displacement bounds (B.70) in the normalization (F.3). Equation (F.2) transfers both envelopes to $\Delta=-1$. This proves (F.1) in all regimes.

\subsection{Nonzero magnetic bias and finite-temperature ballistic regimes}

At $\beta=0$ every nonzero bias gives ballistic transport for all real $\Delta$. At $\Delta=0$ the result holds for every finite real pair $(\beta,h)$. For fixed $\Delta h\ne0$ we prove ballisticity outside a locally finite set of inverse temperatures and show that the conserved energy current can have zero overlap with the spin current even at positive inverse temperature.

\subsubsection{Thermal normalization and conserved projection}

Use the open-interval Gibbs weights $\rho_\Lambda\propto\exp(-\beta H_{\Delta,\Lambda}+hM_\Lambda)$, $M_\Lambda=\sum_{x\in\Lambda}Z_x$. The bias $h$ is dimensionless and is held fixed when varying $\beta$. Write $\omega=\langle\,\cdot\,\rangle_{\beta,h}$ for the bulk state, suppressing $\Delta$, and $\widetilde A=A-\omega(A)I$. The interaction in the exponent is one-dimensional, translation invariant and finite range, with finite site dimension. Araki's equilibrium results \cite{Araki1969} give the unique bulk Gibbs limit and real analyticity of fixed local expectations in the real interaction parameters $(\beta,\beta\Delta,h)$, and \cite[Theorem~2.3]{Araki1969} gives translation and time invariance, extremality as a KMS state, and exponential clustering of fixed local observables. The state is stationary for $H_\Delta$ since $[H_{\Delta,\Lambda},M_\Lambda]=0$.

For local observables neutral under rotations about $z$, use the connected KMB products
\[
 \begin{aligned}
 (A,B)_K
 &=\lim_{\Lambda\uparrow\mathbb Z}\int_0^1
 \operatorname{Tr}\big(\rho_\Lambda^{1-u}\widetilde A_\Lambda^\dagger
                         \rho_\Lambda^u\widetilde B_\Lambda\big)\,du\\
 &=\int_0^1\omega\big(\widetilde A^\dagger
                   \alpha_{i\beta u}^\Delta(\widetilde B)\big)\,du,\\
 ([A],[B])_{*,\beta,h,K}&=\sum_x(\theta_x A,B)_K,\qquad
 \chi_{\beta,h}=\|[Z_0]\|_{*,\beta,h,K}^2 .
 \end{aligned}
 \tag{F.68}
\]
Here $\operatorname{Tr}$ is the ordinary matrix trace, $\operatorname{Tr}\rho_\Lambda=1$, and finite-volume centering uses $\rho_\Lambda$. Neutrality cancels the bias in the conjugation of $B$. Positivity follows in a joint eigenbasis of $H_{\Delta,\Lambda},M_\Lambda$ from the logarithmic mean of the two Gibbs weights on each matrix entry.

For the limit in (F.68), recall the imaginary-time bound (A.3). If $B$ is supported in an interval of $r$ sites and $b=\|h_0^\Delta\|_{\rm op}$, the terms in the series for $\alpha_z^\Delta(B)$ with exactly $l$ enlargements of the interval have total norm at most
\[
 \|B\|_{\rm op}\,e^{2b|z|(r+l)}\frac{(4b|z|)^l}{l!}.
\]
Indeed, at order $n\ge l$ there are at most $\binom nl 2^l(r+l)^{n-l}$ choices of the bonds, and each commutator costs at most $2b$. Reaching past a margin of $m$ sites requires $l>m$. This gives norm convergence locally uniformly in the parameters, with tails smaller than any exponential in $m$. Fixed local expectations are continuous by \cite{Araki1969}, so $(A,B)_K$ is continuous also at $\beta=0$.

We detail why the spatial sum and the dynamical formulas apply with bias. The finite-volume KMB identities (A.6) hold on this neutral sector, since only matrix elements between states of equal magnetization contribute. In particular
\[
 \beta(\mathcal L_\Delta A,B)_K=-i\,\omega([A^\dagger,B]).
 \tag{F.69}
\]
Indeed, differentiating the integrand in (F.68) with respect to $u$ inserts $-\beta[H_{\Delta,\Lambda},B]$ in the second slot. Cyclicity at the endpoints gives $\beta(A,[H_\Delta,B])_K=\omega([A^\dagger,B])$, and stationarity moves the time derivative to the first slot with a minus sign.

The symmetrized covariance $\tfrac12\omega(\{\widetilde A^\dagger,\widetilde B\})$ minus $(A,B)_K$ equals
\[
 \int_0^\infty
 \frac{\omega([A^\dagger,\alpha_{\beta v}^\Delta(B)
                             -\alpha_{-\beta v}^\Delta(B)])}
      {i(e^{2\pi v}-1)}\,dv .
\]
This follows entrywise from
$\tfrac12\coth(\xi/2)-1/\xi=2\int_0^\infty\sin(\xi v)/(e^{2\pi v}-1)\,dv$
at $\xi=\beta(E_j-E_i)$, with the continuous value at zero. Expanding the denominator gives $2\sum_{n\ge1}\xi/(\xi^2+4\pi^2 n^2)$, the partial fraction expansion of the left side. Passage to the bulk limit follows by dominated convergence since the numerator is uniformly $O(\min(v,1))$ for fixed local inputs. At support distance $r$, up to $v=a r$ with $a>0$ sufficiently small, the numerator is $O(v e^{-cr})$ by integrating the Lieb--Robinson estimate of Appendix~F.2 for $\mathcal L_\Delta B$. Beyond $a r$ the denominator gives an exponentially small tail for large $r$. This proves static summability by clustering. At $\beta\ne0$, integrating (F.69) in real time gives the same decay on compact time intervals. At $\beta=0$ use product factorization and locality. These arguments cover every fixed local derivative as well.

Consequently (F.68) is the limit of the covariance of two interval sums divided by length, by the triangular weights in (A.7). The same construction on the span of real-time translates, followed by quotient and completion, gives a strongly continuous unitary dynamics by stationarity and the compact-time bounds. Spatial differences vanish, and the derivative of a local sum is the class of its local derivative by the integrated equation of motion. For a neutral Hermitian interval sum $A_N$ one also has
\[
 0\le\omega(\widetilde A_N^2)-(A_N,A_N)_K
 \le\frac{\beta^2}{12}\,\omega\big((\mathcal L_\Delta A_N)^2\big).
 \tag{F.70}
\]
Indeed the logarithmic mean divided by the arithmetic mean is $\tanh u/u$ for $u=\beta(E_j-E_i)/2$, and $0\le1-\tanh u/u\le u^2/3$ by integrating $\tanh^2 v\le v^2$. Take the bulk limit at fixed $N$. In particular KMB and ordinary symmetrized covariances per site agree for sums with uniformly bounded boundary derivatives, by division by $N$ and polarization.

Here $0<\chi_{\beta,h}<\infty$. Finiteness follows from summability. For positivity put $M_N=\sum_{x=1}^N Z_x$. Its derivative is $j_0-j_N$, so (F.70) gives $\chi_{\beta,h}=\lim_N N^{-1}\omega(\widetilde M_N^2)$. Choose a sign $\epsilon=\pm1$ such that $A_x=S_x^\epsilon$ satisfies $\omega(A_x A_x^\dagger)\ge1/2$, possible since the two projections sum to $I$. Define
\[
 T_x=A_x A_x^\dagger-A_x^\dagger e^{\epsilon h}\alpha_{i\beta}^\Delta(A_x).
\]
The factor $e^{\epsilon h}$ comes from $[M_\Lambda,A_x]=\epsilon A_x$. Cyclicity in finite volume gives $\omega(C T_x)=\omega([C,A_x]A_x^\dagger)$ in the limit, first for local $C$ and then by norm continuity. In particular $\omega(\widetilde M_N T_x)=\epsilon\,\omega(A_x A_x^\dagger)$ for $1\le x\le N$. By (A.3), truncating $T_y$ short of $x$ gives
$|\omega(T_y^\dagger T_x)|\le\|[T_y^\dagger,A_x]\|_{\rm op}\le C e^{-c|x-y|}$.
Thus $\omega(|\sum_{x=1}^N T_x|^2)\le CN$ and Cauchy--Schwarz gives $\omega(\widetilde M_N^2)\ge N/(4C)$.

Let $P_0$ be the orthogonal projection onto the stationary vectors in this extensive space and write $d_{\beta,h}=\|P_0 J^z\|_{*,\beta,h,K}^2$ at the stated $\Delta$. Adjoint is an antiunitary involution commuting with the dynamics and fixing $J^z$, so its spectral measure is even. With the connected displacement normalized by $\chi_{\beta,h}$, the same spectral integrals as in (F.3) give
\[
 \lim_{\eta\downarrow0}\eta D_{\beta,\Delta,h}^{\rm raw}(\eta)=d_{\beta,h},
 \qquad
 \lim_{t\to\infty}\frac{\Sigma_{\beta,\Delta,h}^2(t)}{t^2}
 =\frac{d_{\beta,h}}{\chi_{\beta,h}} .
 \tag{F.71}
\]
Indeed $\Sigma_{\beta,\Delta,h}^2(t)=\chi_{\beta,h}^{-1}\|\int_0^t\alpha_v^\Delta(J^z)\,dv\|_{*,\beta,h,K}^2$. Equivalently, applying the continuity equation twice as in Appendix~F.1 gives the change from time zero of the connected KMB second moment divided by $\chi_{\beta,h}$. Its initial derivative vanishes by stationarity, translation invariance and symmetry of the KMB product on Hermitian inputs, which make the second moment even in time. The two normalized spectral kernels in (F.71) are bounded by one and converge to the indicator of zero frequency.

Return to the energy current $Q_E=Q_3=[q_0]$ of (F.30). It is neutral, and $\mathcal L_\Delta Q_E=0$ by its local continuity equation. With
$F(\beta,\Delta,h)=(J^z,Q_E)_{*,\beta,h,K}$,
Cauchy--Schwarz against $P_0 J^z$ gives
\[
 |F(\beta,\Delta,h)|^2\le d_{\beta,h}\,\|Q_E\|_{*,\beta,h,K}^2 .
 \tag{F.72}
\]
In particular $F\ne0$ implies $d_{\beta,h}>0$. Then $D_{\beta,\Delta,h}^{\rm raw}(\eta)\sim d_{\beta,h}/\eta$ and $\Sigma_{\beta,\Delta,h}^2(t)\sim d_{\beta,h}t^2/\chi_{\beta,h}$, so $z_{\rm MSD}=1$.

\subsubsection{Exact energy-current norm at infinite temperature}

At $\beta=0$ the state is the product with single-site weights proportional to $e^{h Z}$. Put
\[
 m=\tfrac12\tanh(h/2),\qquad \chi=\chi_{0,h}=\tfrac14-m^2 .
\]
On neutral observables the KMB product is the ordinary connected covariance. Regroup (F.30) by the unordered pair of transverse sites,
\[
 Q_E=\sum_x\left[\Delta(Z_{x-1}+Z_{x+2})j_x-Z_{x+1}K_{x,x+2}\right].
\]
Each term has zero mean. Different pairs are orthogonal because some site then carries exactly one transverse letter and otherwise only diagonal factors. For the same pair $K_{ab}^2$ is one quarter of the projection onto antiparallel spins, so
$\omega(K_{ab}^2)=\tfrac14\cdot2(\tfrac12+m)(\tfrac12-m)=\chi/2$.
The longitudinal factors are independent of the two flipped spins. The first coefficient without $\Delta$ has mean $2m$ and second moment $1/2+2m^2$, while $\omega(Z_{x+1}^2)=1/4$. Hence
\[
 \begin{aligned}
 \|J^z\|_{*,0,h}^2&=\chi/2,\qquad F(0,\Delta,h)=\Delta m\chi,\\
 \|Q_E\|_{*,0,h}^2
 &=\frac{\chi}{2}\left[\Delta^2\left(\frac12+2m^2\right)+\frac14\right].
 \end{aligned}
 \tag{F.73}
\]
At $h=0$ this agrees with (F.31). Substitution into (F.72) yields
\[
 \displaystyle
 D_{\rm Drude}^{\rm raw}(\Delta,h)=d_{0,h}\ge
 \frac{2\Delta^2m^2\chi_{0,h}}{\Delta^2(\tfrac12+2m^2)+\tfrac14}>0
 \qquad(\Delta h\ne0).
 \tag{F.74}
\]

\subsubsection{The free chain at every finite temperature and bias}

For $\Delta=0$ use the Jordan--Wigner transformation on open intervals with
$n_x=c_x^\dagger c_x=Z_x+1/2$ and
$S_x^+=c_x^\dagger\prod_{y<x}(1-2n_y)$.
The nearest-neighbor strings cancel. For the distance-two term in (F.30) the remaining string gives $-Z_{x+1}(1-2n_{x+1})=1/2$. Thus, up to interval endpoints,
\[
 \begin{aligned}
 H_0&=\tfrac12\sum_x(c_x^\dagger c_{x+1}+c_{x+1}^\dagger c_x),\\
 J^z&=\tfrac i2\sum_x(c_x^\dagger c_{x+1}-c_{x+1}^\dagger c_x),\\
 Q_E&=\tfrac i4\sum_x(c_x^\dagger c_{x+2}-c_{x+2}^\dagger c_x).
 \end{aligned}
\]
With plane waves $e^{ikx}$ the respective multipliers are
\[
 \epsilon(k)=\cos k,\qquad j(k)=-\sin k,\qquad
 q_E(k)=-\tfrac12\sin(2k)=-\sin k\cos k .
 \tag{F.75}
\]
The hopping and current matrices commute on the line. Explicitly, writing $G_x$ for the hopping bond, $i[G_x,j_x]=(Z_x-Z_{x+1})/2$ and $[G_x,j_{x+1}]+[G_{x+1},j_x]=0$ by the fermion relations. Thus the derivative of an interval sum of currents has only bounded endpoint terms, and $\mathcal L_0 J^z=0$ in the extensive space.

Define
\[
 f_{\beta,h}(k)=\frac{1}{1+e^{\beta\cos k-h}},\qquad
 w_{\beta,h}(k)=f_{\beta,h}(k)(1-f_{\beta,h}(k)).
\]
Diagonalizing the finite hopping matrix gives independent mode occupations with mean $(1+e^{\beta\epsilon-h})^{-1}$ at energy $\epsilon$. Its bulk two-point function is
$\omega(c_x^\dagger c_y)=\int_{-\pi}^{\pi} e^{ik(y-x)} f_{\beta,h}(k)\,dk/(2\pi)$.
Indeed polynomials of the hopping matrix have the line matrix elements sufficiently far from the ends, and uniform polynomial approximation on $[-1,1]$ gives the assertion for the occupation function. For any two bilinears the connected expectation is
\[
 \omega(c_i^\dagger c_j\,c_l^\dagger c_m)_{\rm c}
 =\omega(c_i^\dagger c_m)\,\omega(c_j c_l^\dagger).
\]
This follows in the mode basis from independence and the canonical anticommutation relations, then by linearity and the bulk limit. The Fourier coefficients of $f_{\beta,h}$ and $1-f_{\beta,h}$ decay exponentially by analyticity in a strip at each finite $(\beta,h)$. Summing this identity over relative translations therefore pairs equal momenta and gives the ordinary covariance per site of bilinear sums with multipliers $a,b$ as
\[
 \int_{-\pi}^{\pi}\overline{a(k)}\,b(k)\, w_{\beta,h}(k)\,\frac{dk}{2\pi}.
\]
For $M,J^z,Q_E$ the multipliers are real, the constant in $M$ drops out, and (F.70) identifies these covariances with the KMB products since all three derivatives are boundary terms.

The entire current spectral measure is now at zero. Using the multipliers $j(k)$ and $1$ gives
\[
 \begin{aligned}
 d_{\beta,h}&=\int_{-\pi}^{\pi}\sin^2 k\,w_{\beta,h}(k)\,\frac{dk}{2\pi}>0,\\
 \chi_{\beta,h}&=\int_{-\pi}^{\pi}w_{\beta,h}(k)\,\frac{dk}{2\pi}>0,\\
 D_{\beta,0,h}^{\rm raw}(\eta)&=\frac{d_{\beta,h}}{\eta},\qquad
 \Sigma_{\beta,0,h}^2(t)=\frac{d_{\beta,h}}{\chi_{\beta,h}}t^2 .
 \end{aligned}
 \tag{F.76}
\]
Indeed $0<f_{\beta,h}(k)<1$ everywhere. At $\beta=0$ the weight is constant, $w_{0,h}=\chi_{0,h}$, so $d_{0,h}=\chi_{0,h}/2$ and $\Sigma_{0,0,h}^2(t)=t^2/2$. Together with (F.71) and (F.74) this proves the nonzero-bias row of Theorem~\ref{thm:xxz-phase}.

\subsubsection{The local Ward identity and the exceptional temperatures}

For general $\Delta$ put $G_{ab}=S_a^xS_b^x+S_a^yS_b^y$ and $u_x=(j_x,q_0)_K$. By (F.69) and the continuity equation,
\[
 \beta(u_{x-1}-u_x)=-i\langle[Z_x,q_0]\rangle_{\beta,h}.
\]
For $\beta\ne0$ the sequence is constant on each outer tail, hence zero there by clustering. Only $u_{-1},u_0$ can be nonzero. The same support statement at $\beta=0$ follows from the transverse pairs in (F.30). Multiplying by $x$ and summing gives $\beta\sum_x u_x=\beta F$. Since $[Z_a,K_{ab}]=iG_{ab}$ and $[Z_b,K_{ab}]=-iG_{ab}$, the weighted commutator $-i\sum_x x[Z_x,K_{ab}]$ is $-(b-a)G_{ab}$. In particular the last term of (F.30) contributes with positive sign and distance two. We obtain
\[
 \displaystyle
 \beta F(\beta,\Delta,h)
 =-\Delta\langle Z_{-1}G_{0,1}+G_{-1,0}Z_1\rangle_{\beta,h}
   +2\langle Z_0G_{-1,1}\rangle_{\beta,h}.
 \tag{F.77}
\]

The right side is real analytic in $(\beta,\Delta,h)$ by Araki's analyticity of local Gibbs expectations in the finite-range interaction parameters \cite{Araki1969}, and vanishes identically on $\beta=0$ by product diagonality. Its local power series there is divisible by $\beta$. The resulting analytic quotient agrees with $F$ also at zero, since $F=u_{-1}+u_0$ is continuous by (F.68). This proves joint real analyticity without differentiating an infinite covariance sum.

Fix $\Delta h\ne0$. By (F.73) the analytic function $\beta\mapsto F(\beta,\Delta,h)$ is nonzero at zero. Its zero set
\[
 \mathcal Z_{\Delta,h}=\{\beta\in\mathbb R:F(\beta,\Delta,h)=0\}
\]
is therefore finite on every compact interval, by the identity theorem. Equations (F.71)--(F.72) prove ballisticity for all $\beta\notin\mathcal Z_{\Delta,h}$, in particular for $|\beta|<\beta_0(\Delta,h)$ with some $\beta_0(\Delta,h)>0$.

\subsubsection{A real-analytic curve of zero energy-current overlap}

The exceptional set for this projection can be nonempty. Fix $h\ne0$ and keep $m,\chi$ at their $\beta=0$ values. By (F.75) and the covariance formula,
\[
 F(\beta,0,h)=\int_{-\pi}^{\pi}\sin^2 k\,\cos k\,w_{\beta,h}(k)\,\frac{dk}{2\pi}.
\]
Here $\partial_\beta f_{\beta,h}=-\cos k\,w_{\beta,h}$ and $1-2f_{0,h}=-2m$. Thus $\left.\partial_\beta w_{\beta,h}(k)\right|_{\beta=0}=2m\chi\cos k$ and
\[
 \partial_\beta F(0,0,h)=2m\chi
 \int_{-\pi}^{\pi}\sin^2 k\,\cos^2 k\,\frac{dk}{2\pi}
 =\frac{m\chi}{4}.
\]
On the other axis (F.73) gives $\partial_\Delta F(0,0,h)=m\chi$. Joint analyticity now yields
\[
 F(\beta,\Delta,h)=m\chi\left(\Delta+\frac{\beta}{4}\right)
            +O_h\!\left((|\beta|+|\Delta|)^2\right).
 \tag{F.78}
\]
Since $m\chi/4\ne0$, the real-analytic implicit function theorem identifies the full local zero set near $(0,0,h)$ with a unique graph in the inverse temperature. Its derivative in $\Delta$ at zero is $-\partial_\Delta F/\partial_\beta F=-4$, so
\[
 \displaystyle
 F(\beta_*(\Delta,h),\Delta,h)=0,\qquad
 \beta_*(\Delta,h)=-4\Delta+O_h(\Delta^2).
 \tag{F.79}
\]
For sufficiently small nonzero $\Delta$ these zeros have $\Delta h\ne0$ and $\beta_*\ne0$, with $\beta_*>0$ for $\Delta<0$. At these temperatures the projection onto $Q_E$ gives no positive lower bound. The Drude weight may still receive contributions from other stationary vectors.

\section{Exact KPZ Superdiffusion Exponent $z=3/2$ for All $SU(N)$ Lai--Sutherland Chains ($N\ge 2$)}
\label{app:sun}

\textbf{Theorem~G.1.} For every generator of the fundamental $SU(N)$ permutation chain at infinite temperature and zero chemical potentials, the mean-square displacement growth exponent is $2/z_{\rm MSD}=4/3$, i.e., the dynamical exponent is $z_{\rm MSD}=3/2$. More precisely, for each integer $N\ge2$ and each $K\ge2$, there are positive constants such that, for all sufficiently small $\eta>0$,
\[
 \displaystyle c_{N,K}\eta^{-K/(3K+20)}
 \le D^{\rm raw}_{0,SU(N)}(\eta)
 \le C_{N,K}\eta^{-(K+20)/(3K+20)}.
 \tag{G.1}
\]
In particular,
\[
 D^{\rm raw}_{0,SU(N)}(\eta)=\eta^{-1/3+o(1)},\qquad
 \Sigma^2_{0,SU(N)}(t)=t^{4/3+o(1)},\qquad
 z_{\rm MSD}(SU(N))=\frac32 .
 \tag{G.2}
\]
The displacement estimate holds pointwise in time. Equation (G.2) proves item 1 of Theorem~\ref{thm:superuniv}. The Drude weight vanishes, and the current spectral measure satisfies $\mu([-r,r])=r^{2/3+o(1)}$ as $r\downarrow0$.

We construct a local approximate primitive of the current in a norm controlling all spatial frequencies. It yields the upper bound directly. For the lower bound we use it at both ends of a quadratic charge. The main estimate concerns the action of a new auxiliary representation on a sequence of smaller ones. Two Haar projections, one on each side of a first-order variation, supply the cancellation needed in higher rank.

\subsection{The model, symmetric-representation scattering, and the exchange involution}

\subsubsection{Dynamics and norms}

Let $T^a$, $1\le a\le N^2-1$, be traceless Hermitian matrices with
\[
 \operatorname{Tr}(T^aT^b)=\tfrac12\delta_{ab},\qquad
 [T^a,T^b]=i f^{abc}T^c .
\]
Repeated contracted Lie algebra indices are summed. The current component under consideration is always fixed. Completeness in the space of matrices gives
\[
 2\sum_a T^a_{ij}T^a_{kl}=\delta_{il}\delta_{jk}
             -N^{-1}\delta_{ij}\delta_{kl}.
\]
Consequently $\sum_b[T^b,[T^b,Y]]=NY-\operatorname{Tr}(Y)I$ and
$\sum_{bc}f^{abc}f^{dbc}=N\delta_{ad}$. On the chain with one copy of $\mathbb C^N$ per site put
\[
 P_{x,x+1}=N^{-1}I+2T_x^bT_{x+1}^b,\qquad
 H_{SU(N)}=\sum_x P_{x,x+1},\qquad
 \mathcal L A=i[H_{SU(N)},A].
\]
The matrix $P$ exchanges the two sites. Thus
\[
 j_x^a=-i[P_{x,x+1},T_x^a]=2f^{abc}T_x^bT_{x+1}^c,\qquad
 \mathcal L T_x^a=j_{x-1}^a-j_x^a .
 \tag{G.3}
\]

Write $\tau$ for the product of normalized traces, $\theta_x$ for translation by $x$, and $(v,w)_2=\tau(v^\dagger w)$. The conditional expectation $\mathbb E_I$ retains the sites in $I$ and traces out the complement. For centered local densities $v,w$ write $[v],[w]$ for their translation sums, with inner product
\[
 ([v],[w])_{*,0}=\sum_{x\in\mathbb Z}(v,\theta_x w)_2 .
\]
It is the limit of the inner products of the two sums over an interval divided by its length. Quotienting by the null space and completing gives the extensive Hilbert space. In particular $[\theta_xv]=[v]$. We use
\[
 \mathfrak N(v)=\sup_{0\ne a\in c_{00}(\mathbb Z)}
 \frac{\|\sum_x a_x\theta_xv\|_2}{\|a\|_{\ell^2}},
 \qquad \|[v]\|_{*,0}\le\mathfrak N(v).
 \tag{G.4}
\]
The inequality follows by taking constant coefficients on intervals. If $G_v(d)=(v,\theta_dv)_2$ is absolutely summable, then
$\mathfrak N(v)^2=\max_p\widehat G_v(p)$, where $\widehat G(p)=\sum_dG(d)e^{-ipd}$. Indeed the Gram form is a convolution form, and normalized exponentials restricted to growing intervals attain the limiting value at any prescribed frequency. For centered $v$ on an interval of length $l$, disjoint translates have zero correlation, giving
\[
 \mathfrak N(v)\le\sqrt{2l+1}\|v\|_2,\qquad
 \mathfrak N(\mathcal Lv)\le C(l+2)^{3/2}\|v\|_2 .
 \tag{G.5}
\]
The second assertion uses $\|\mathcal Lv\|_2\le 2(l+1)\|v\|_2$ and enlargement by one site at each end.

The finite-range dynamics acts unitarily on both spaces. Indeed, the Lieb--Robinson bound \cite{LiebRobinson1972} gives, for local $v$ on $I$, an operator-norm error at most $C_I\|v\|_\infty e^{v_0|t|-\alpha r}$ upon projecting $v(t)$ onto the $r$-neighborhood of $I$. This form follows by averaging commutators with single-site unitaries outside that neighborhood and summing the geometric tail. The successive differences of these projections are absolutely summable in (G.4) by (G.5), uniformly on compact time intervals. This also applies to $(\mathcal Lv)(t)$. Trace invariance and translation covariance therefore preserve the extensive inner product, with strong continuity and derivative $[\mathcal Lv]$ on local sums. We write $\mathcal L$ for the skew-adjoint generator in either space. Local densities are a core in $L^2(\tau)$. Indeed time convolutions of local vectors with smooth compactly supported functions form a core by approximation of the identity and integration by parts, and the successive local projections just described approximate these convolutions in generator graph norm by (G.5) and closedness.

The product trace gives
\[
 \chi_0=\sum_x\tau(T_x^aT_0^a)=\frac1{2N},\qquad
 J^a=[j_0^a],\qquad \|J^a\|_{*,0}^2=\frac1N .
 \tag{G.6}
\]
Only coincident ordered bonds contribute to the last expression. Write $\mu$ for the spectral measure of $-i\mathcal L$ at $J^a$ in the extensive space. It is even by traciality and Hermiticity. The raw Kubo--Abel conductivity and integrated current are
\[
 \begin{split}
 D(\eta)=D^{\rm raw}_{0,SU(N)}(\eta)
 &=\int_0^\infty e^{-\eta t}(J^a(t),J^a)_{*,0}\,dt
   =\int_{\mathbb R}\frac{\eta}{\eta^2+\omega^2}\,d\mu(\omega),\\
 Q_t^a&=\int_0^t J^a(s)\,ds,\qquad
 \Sigma^2_{0,SU(N)}(t)=\chi_0^{-1}\|Q_t^a\|_{*,0}^2 .
 \end{split}
 \tag{G.7}
\]
We verify the spatial second-moment formula below.

At $N=2$, $T^\alpha=S^\alpha=\sigma^\alpha/2$ and $P_{x,x+1}=2\mathbf S_x\cdot\mathbf S_{x+1}+\tfrac12 I$. Thus the permutation generator and current are twice their XXX counterparts for $H_1=\sum_x\mathbf S_x\cdot\mathbf S_{x+1}$. In that convention $j_x^z=S_x^x S_{x+1}^y-S_x^y S_{x+1}^x$, $\|J^z\|_{*,0}^2=1/8$, $\chi_0=1/4$, and $\mathscr D(\eta)=4D^{\rm raw}_{0,1}(\eta)$. In particular
\[
 D^{\rm raw}_{0,SU(2)}(\eta)=2D^{\rm raw}_{0,1}(\eta/2),\qquad
 \Sigma_{0,SU(2)}^2(t)=\Sigma_{0,1}^2(2t).
 \tag{G.8}
\]

\subsubsection{Symmetric powers and local exchange}

For $m\ge1$ put
\[
 V_m=\operatorname{Sym}^m(\mathbb C^N),\quad
 d_m=\binom{m+N-1}{N-1},\quad q_m=\frac{m+1}{2},\quad e_m=\frac{m-1}{2}.
\]
On the $m$-boson subspace take $E_{ij}^{(m)}=b_i^\dagger b_j$ and $M_m^a=\sum_{ij}T^a_{ij}E_{ij}^{(m)}$. Denote the normalized auxiliary trace by $\tau_m$. With $e_{ij}$ the physical matrix units define
\[
 A_m=\sum_{ij} e_{ij}\otimes E_{ji}^{(m)}
     =\frac mN I+2T^a M_m^a,\qquad
 F_m=\frac{A_m-e_m I}{q_m}.
 \tag{G.9}
\]
Normal ordering gives $\sum_j E_{ji}E_{kj}=(m-1)E_{ki}+m\delta_{ik}I$, so
$A_m^2=(m-1)A_m+mI$ and $F_m=F_m^\dagger=F_m^{-1}$.
Also $[F_m,T^a+M_m^a]=0$. For $N=2$, $m=2s$, this is $F_{s,x}=(\tfrac12+\boldsymbol\sigma_x\cdot\mathbf T)/q_s$ with spin-$s$ generators $\mathbf T$ and $q_s=s+\tfrac12$.

For two orders $m,t$ we label $U(N)$ highest weights by their entries in decreasing order, suppressing trailing zeros for polynomial representations. We have
\[
 V_m\otimes V_t=\bigoplus_{k=0}^{\min(m,t)} V_{(m+t-k,k)}.
 \tag{G.10}
\]
Indeed the polynomials
$(z_1w_2-z_2w_1)^k z_1^{m-k}w_1^{t-k}$
are killed by all raising operators $z_i\partial_{z_j}+w_i\partial_{w_j}$ for $i<j$ and have the indicated distinct weights. The Weyl dimension product
$\prod_{i<j}(\lambda_i-\lambda_j+j-i)/(j-i)$ gives
$d_a d_b-d_{a+1}d_{b-1}$ for $(a,b)$, with $d_{-1}=0$. These dimensions telescope to $d_md_t$. The total number of boxes is fixed, so restriction to $SU(N)$ identifies no two summands.

Let $\Pi_k^{m,t}$ be the projections in (G.10) and put
\[
 \Omega_{m,t}=\sum_{ij}E_{ij}^{(m)}E_{ji}^{(t)}
       =\frac{mt}{N}I+2M_m^a M_t^a,\qquad
 \mathscr R_{m,t}=\sum_k(-1)^k\Pi_k^{m,t}.
 \tag{G.11}
\]
The eigenvalue of $\Omega_{m,t}$ on the $k$th summand is
$\omega_k=mt-k(m+t+1-k)$. Indeed $\sum_{ij}E_{ij}E_{ji}$ acts on a highest weight $\lambda$ by $\sum_i\lambda_i(\lambda_i+N+1-2i)$, by commuting the raising operators to the right. Subtract the two separate Casimirs from the joint one and divide by two. Thus $\mathscr R$ is a self-adjoint unitary and $\mathscr R_{m,1}=F_m$ upon identifying the fundamental factor.

On a common physical site write $A=A_m$, $B=A_t$. Invariance yields $[A,B+\Omega_{m,t}]=0$. The anticommutator
\[
 \{A-e_m I,B-e_t I\}
 =(A+B)^2-(m+t-2)(A+B)+(2e_me_t-m-t)I
\]
commutes with $\mathscr R$, since $A+B$ uses only total auxiliary generators. The commutator $[A,B]=[\Omega_{m,t},A]$ vanishes on diagonal blocks. Its off-diagonal blocks connect only consecutive $k$. In fact $A$ transforms in $\mathbf1\oplus{\rm ad}$ under simultaneous auxiliary rotations. Tensoring a highest weight with the fundamental adds one unit to a permissible entry, and tensoring with its dual subtracts one. This rule follows by multiplying the alternating numerator of the Weyl character formula by $\sum_i x_i$ or $\sum_i x_i^{-1}$ and dropping alternants with repeated exponents. Hence the second entry can change by at most one. The signs of $\mathscr R$ are opposite on consecutive blocks. We obtain
\[
 \mathscr R_{m,t} F_{m,x}F_{t,x}\mathscr R_{m,t}
                 =F_{t,x}F_{m,x}.
 \tag{G.12}
\]

For $I=[l,r]$ define $U_{m,I}=F_{m,r}\cdots F_{m,l}$. Forward scattering conjugates $Y\otimes I_m$ by $U_{m,I}^\dagger$ on the left and $U_{m,I}$ on the right, visiting physical sites from right to left. Reverse scattering uses the inverse conjugation. Factors on distinct physical sites and distinct auxiliaries commute, so (G.12) exchanges two entire products. We next construct their infinite-volume limits and derive the bond identity.

\subsection{Auxiliary rank absorption and the fourth-power law for the squared primitive norm}

\subsubsection{A single birth--death chain}

The coherent symbol $X\mapsto\langle z^{\otimes m},Xz^{\otimes m}\rangle$ identifies $\operatorname{End}(V_m)$ linearly with polynomials of bidegree $(m,m)$ in $z,\bar z$, by comparison of monomial coefficients. Write $s_z=\sum_i|z_i|^2$ and $\partial=\sum_i\partial_{z_i}\partial_{\bar z_i}$. Multiplication by $s_z$ is adjoint to $\partial$ in the monomial inner product with squared norms $\alpha!\beta!$ for $z^\alpha\bar z^\beta$. Splitting off its range recursively gives the direct sum of $s_z^{m-k}$ times the harmonics of bidegree $(k,k)$ for $0\le k\le m$. With the pullback action on symbols the latter contain the highest vector $(\bar z_1 z_N)^k$. Their dimension $d_k^2-d_{k-1}^2$ equals the Weyl dimension for $(k,0,\ldots,0,-k)$. Hence, orthogonally for the normalized trace,
\[
 \operatorname{End}(V_m)=\bigoplus_{k=0}^m\mathcal H_k,\quad
 \mathcal H_k\simeq V_{(k,0,\ldots,0,-k)},\quad
 h_k=\dim\mathcal H_k=\frac{2k+N-1}{N-1}\binom{k+N-2}{k}^{\!2}.
 \tag{G.13}
\]
For $N=2$ these are the integer spins $k$. The Casimir calculation in Appendix~G.1, with the factor $1/2$ from completeness and vanishing central weight, gives
$\mathscr C=\sum_a\operatorname{ad}_{M_m^a}^2=k(k+N-1)I$ on $\mathcal H_k$, where $\operatorname{ad}_A B=[A,B]$.

Let $P_k$ project onto $\mathcal H_k$ and put $\Gamma B=F_m(I\otimes B)F_m$. This is an equivariant isometry for the normalized traces. Schur's lemma applied to $\Gamma^\dagger(I\otimes P_l)\Gamma$ gives
\[
 \|(I\otimes P_l)\Gamma B\|_2^2
   =\sum_k p_{kl}\|P_k B\|_2^2,\qquad p_{kl}\ge0,\quad \sum_l p_{kl}=1 .
 \tag{G.14}
\]
The equality tensors with the identity of any spectator Hilbert space, including all previously visited sites. The physical operator representation is $\mathbf1\oplus{\rm ad}$, so the weight rule after (G.11) implies $|l-k|\le1$ for a nonzero transition. Rank zero is absorbing since $\Gamma I=I\otimes I$. Both traversal directions give precisely (G.14) on a fresh physical identity site.

Here is the calculation of the probabilities. Suppress $m$ in $E_{ij},q,e$, put $X=E_{1N}$, and write
$M_Y(B)=\tau_{\rm ph}((Y^\dagger\otimes I)\Gamma B)$ for a physical matrix coefficient. With the adjoint taken in the auxiliary trace inner product,
\[
 \begin{aligned}
 Nq^2 M_{e_{1N}}^\dagger(X^k)
 &=\sum_i(E_{1i}-e\delta_{i1})X^k(E_{iN}-e\delta_{iN})
   =(N+k)X^{k+1},\\
 Nq^2 M_{e_{N1}}(X^k)
 &=\sum_i(E_{iN}-e\delta_{iN})X^k(E_{1i}-e\delta_{i1})
   =-kX^{k+1}.
 \end{aligned}
 \tag{G.15}
\]
Indeed the two ordered sums of products without the shifts are $(m+N-1)X$ and $(m-1)X$ at $k=0$. Commuting the first factor through $X^k$ adds $kX^{k+1}$ and $-kX^{k+1}$, respectively. Both shifts subtract $2eX^{k+1}$. In the occupation basis the squared matrix element of $X^k$ is $(k!)^2\binom{\nu_1+k}{k}\binom{\nu_N}{k}$. Its sum is the coefficient of $u^m$ in $(k!)^2u^k(1-u)^{-N-2k}$. Thus
\[
 \begin{aligned}
 \|X^k\|_2^2&=\frac{(k!)^2}{d_m}\binom{m+N+k-1}{2k+N-1},\\
 R_k&=\frac{\|X^{k+1}\|_2^2}{\|X^k\|_2^2}
 =\frac{(k+1)^2(m-k)(m+N+k)}{(2k+N)(2k+N+1)} .
 \end{aligned}
 \tag{G.16}
\]

For output rank $k-1$ the highest input $X^k$ can couple only to the product of the two highest vectors, with unit physical vector $\sqrt N e_{1N}$. Equation (G.15) therefore gives $p_k^-=(N+k-1)^2R_{k-1}/(Nq^4)$. For the upward transition, take the partial trace over physical coefficients of the map from rank $k$ to physical space times rank $k+1$ multiplied by its adjoint. The resulting invariant operator on $\mathcal H_{k+1}$ is scalar. On its highest vector only the lowest physical weight $\sqrt N e_{N1}$ can contribute, since the input weight cannot exceed the highest weight of rank $k$. The scalar is $k^2R_k/(Nq^4)$ by (G.15). Its trace is $h_kp_k^+$, giving the factor $h_{k+1}/h_k$. Substitution yields, for $1\le k\le m$,
\[
 \begin{aligned}
 p_k^-&=\frac{k^2(k+N-1)^2(m-k+1)(m+N+k-1)}
                  {Nq^4(2k+N-2)(2k+N-1)},\\
 p_k^+&=\frac{k^2(k+N-1)^2(m-k)(m+N+k)}
                  {Nq^4(2k+N-1)(2k+N)},\qquad
 p_k^0=1-p_k^--p_k^+ .
 \end{aligned}
 \tag{G.17}
\]
Here $p_m^+=0$ and separately $p_0^-=p_0^+=0$, $p_0^0=1$. Since $FBF=B-\tfrac12[F,[F,B]]$ for an involution, the identity coefficient is
\[
 \mathcal D_m B=\tau_{\rm ph}\Gamma B=B-\frac{\mathscr C B}{Nq^2}.
 \tag{G.18}
\]
The identity coefficient contributes $(1-k(k+N-1)/(Nq^2))^2$ to $p_k^0$. The physical adjoint component can also preserve rank. For example at $(N,m,k)=(3,3,1)$ the difference is $47/80-9/16=1/40$.

Set $d=2k+N-1$ and $B=(m-k)(m+N+k)$. The corresponding factor in $p_k^-$ is $B+d$, so
\[
 p_k^--p_k^+=
 \frac{k^2(k+N-1)^2}{Nq^4d}
 \left(\frac d{d-1}+\frac{2B}{(d-1)(d+1)}\right)
 \ge \frac{k}{4N(N+1)m^2}.
 \tag{G.19}
\]
For $k\le m/2$ use $B\ge m^2/2$, $k+N-1\ge d/2$, $q\le m$ and $d\le(N+1)k$ in the second term. For $k>m/2$ the first term gives at least $k^3/(2Nm^4)\ge k/(8Nm^2)$. The mean rank after $w$ fresh sites, for unit input, is therefore at most $m\exp(-2\gamma_Nw/m^2)$ with $\gamma_N=1/(8N(N+1))$. It bounds the probability of positive rank. Taking square roots gives
\[
 \|P_{>0}X_w\|_2\le\sqrt m\,e^{-\gamma_Nw/m^2}\|X_0\|_2 .
 \tag{G.20}
\]

\subsubsection{Infinite scattering and the two boundary terms}

After passing the support of a local input, the auxiliary scalar component is frozen. Further conjugations change the vector by at most twice the remaining positive-rank norm. Thus the untraced forward and reverse conjugations converge in $L^2$ to $\mathcal T_m Y\otimes I_m$ and $\mathcal S_m Y\otimes I_m$, respectively. Both maps are isometric. Finite conjugations are mutual inverses, and the limits on physical inputs extend by density and uniform boundedness. Applying an inverse finite conjugation to the difference between the forward vector and its limit proves $\mathcal S_m\mathcal T_m=I$, and the reverse argument gives $\mathcal S_m=\mathcal T_m^\dagger$. These limits commute with translation. Taking the strong limit of the two-row exchange (G.12) on inputs with both auxiliaries scalar gives
\[
 [\mathcal T_m,\mathcal T_t]=0 .
 \tag{G.21}
\]
Indeed the outer auxiliary conjugation fixes the scalar limit, and each successive limit is valid with the other auxiliary as spectator.

A forward traversal preserves the right endpoint of a supporting half-chain as an upper bound. For $Y$ supported in $(-\infty,y]$, reverse traversal gives
\[
 \|(I-\mathbb E_{(-\infty,y+w]})\mathcal T_m^\dagger Y\|_2
 \le \sqrt m\,e^{-\gamma_Nw/m^2}\|Y\|_2 .
 \tag{G.22}
\]
The scalar component at the indicated cut already has the required support, and the norm of its complement is bounded by (G.20). Local approximation gives the assertion for half-infinite inputs. The reflected estimate holds for $\mathcal T_m$ on inputs supported in $[y,\infty)$.

Write $F_y=F_{m,y}$, $U_I=U_{m,I}$, $H_I=\sum_{y=l}^{r-1}P_{y,y+1}$. The matrix-unit relations give
\[
 [P_{y,y+1},F_{y+1}F_y]=q^{-1}(F_{y+1}-F_y).
 \tag{G.23}
\]
Indeed $P$ interchanges the site labels, and $[A_y,A_{y+1}]P=A_{y+1}-A_y$ by $[E_{ij},E_{kl}]=\delta_{jk}E_{il}-\delta_{li}E_{kj}$. The terms in (G.23) omit successively one factor, so
$[H_I,U_I]=q^{-1}(U_IF_l-F_rU_I)$. For $V=U_I^\dagger YU_I$ we find
\[
 i[H_I,V]=U_I^\dagger i[H_I,Y]U_I
 +\frac iq U_I^\dagger[F_r,Y]U_I-\frac iq[F_l,V].
 \tag{G.24}
\]

Take $r=x+1$, $Y=M_m^a+T_{x+1}^a$ and
$B_{l,x}=U_{[l,x]}^\dagger M_m^a U_{[l,x]}$. Then $[F_r,Y]=0$, $V=B_{l,x}+T_{x+1}^a$ and $i[H_I,Y]=j_x^a$. Subtract the derivative of $T_{x+1}^a$ in $I$ and restore the missing bond on the left. The full generator satisfies
\[
 \mathcal L B_{l,x}=U_I^\dagger j_x^a U_I-j_x^a
    -\frac iq[F_l,B_{l,x}]+i[P_{l-1,l},B_{l,x}] .
 \tag{G.25}
\]
There is no exterior bond on the right meeting $B_{l,x}$. In $B_{l,x}=F_l B_{l+1,x} F_l$, the scalar auxiliary part of $B_{l+1,x}$ commutes with $F_l$ and $P_{l-1,l}$ and is unchanged at $l$. By (G.20) the two last terms together have norm at most $C_Nm^{3/2}e^{-\gamma_N(x-l)/m^2}$, since $\|M_m^a\|_\infty\le m\|T^a\|_\infty$. Thus taking the auxiliary trace gives convergence in generator graph norm and the exact bond identity
\[
 b_{m,x}^a=\lim_{l\to-\infty}\tau_m B_{l,x},\qquad
 \mathcal L b_{m,x}^a=\mathcal T_m j_x^a-j_x^a.
 \tag{G.26}
\]
For local physical $Y$, choose $r$ strictly to its right in (G.24). Then $[F_r,Y]=0$, $V$ has no support at $r$, and the same two left boundary commutators tend to zero. This proves $\mathcal L\mathcal T_mY=\mathcal T_m\mathcal LY$, first on local inputs and then on the generator domain by the core property. For $m=1$, scattering is the shift by one site to the left, $b_{1,x}^a=T_x^a$, and (G.26) is (G.3).

\subsubsection{Exact spatial cost}

For $T=\tfrac12\operatorname{diag}(1,-1,0,\ldots,0)$ the auxiliary generator is $(\nu_1-\nu_2)/2$ on the uniformly weighted occupations. Differentiating the occupation generating function $\prod_i(1-u x_i)^{-1}$ at $x_i=1$ gives
$\mathbb E\nu_i=m/N$ and
$\mathbb E\nu_i(\nu_j-\delta_{ij})=(1+\delta_{ij})m(m-1)/(N(N+1))$.
Invariance and (G.18) give
\[
 \tau_m(M_m^aM_m^b)=v_m\delta_{ab},\quad
 v_m=\frac{m(m+N)}{2N(N+1)},\qquad
 \mathcal D_m M_m^a=\rho_m M_m^a,\quad \rho_m=1-q_m^{-2}.
\]
At two cuts distance $|d|$ apart with $s$ common sites on the left, the inner product of the two finite auxiliary traces is exactly
\[
 \delta_{ab}v_m\rho_m^{|d|}(p^s)_{1,0},
 \tag{G.27}
\]
where $p$ is the transition matrix (G.14). First trace the extra sites between the cuts, applying $\mathcal D_m^{|d|}$. Both remaining traces project onto auxiliary rank zero after the common traversal. Polarization of (G.14) gives the last factor in (G.27). It tends to one by (G.20). In particular
\[
 \tau(b_{m,0}^a b_{m,d}^b)=\delta_{ab}v_m\rho_m^{|d|}.
\]
For $N=2$, $v_{2s}=s(s+1)/3=c_s/3$. Since $0\le\rho_m<1$, the Fourier maximum is at zero. Summing the geometric series gives
\[
 \mathfrak N(b_{m,0}^a)^2
    =v_m(2q_m^2-1)
    =\frac{m(m+N)(m^2+2m-1)}{4N(N+1)}
    =\Theta_N(m^4).
 \tag{G.28}
\]
The power is independent of $N$.

For the proof take $K\ge2$ integral and choose the integer scales
\[
 m_1=\lceil n^4\rceil,\qquad
 m_i=\left\lceil n^{1/2+1/K}m_{i-1}\right\rceil,\quad 2\le i\le K,\qquad
 B_K=\frac K2+\frac92-\frac1K .
 \tag{G.29}
\]
For $n\ge4$ the geometric sum of the propagated rounding errors gives
$n^{4+(i-1)(1/2+1/K)}\le m_i\le 2n^{4+(i-1)(1/2+1/K)}$, so $m_K\asymp n^{B_K}$. Even replacing $\sqrt m$ in (G.20) by the larger $\sqrt{d_m}\asymp_N m^{(N-1)/2}$ costs at most $C_{N,K} n^{1+(N-1)B_K/2-\gamma_N A}$ over $Kn$ traversals of orders at most $m_i$, each allowed $w_i=\lceil A m_i^2\log n\rceil$ fresh sites. For any fixed $N,K,D$ we can therefore take
\[
 A\ge \gamma_N^{-1}\bigl(D+2+(N-1)B_K/2\bigr)
 \tag{G.30}
\]
before sending $n$ to infinity. This absorbs the full dimension prefactor into an error $O_{N,K,D}(n^{-D})$.

\subsection{Projective symbols and two-sided Haar projections}

\subsubsection{Compression on a common auxiliary space}

Fix the bond $(0,1)$, suppress its current index, and set
\[
 \mathcal A_i=\frac1n\sum_{\ell=0}^{n-1}\mathcal T_{m_i}^{\ell},
 \qquad r_{a:b}=\mathcal A_b\cdots\mathcal A_a j_0,
 \qquad r_{a:a-1}=j_0 .
 \tag{G.31}
\]
Let $\epsilon_x$ trace out just site $x$ and restore its identity. The three orthogonal projections according to the number of traceless factors on the bond are
\[
 \Pi_2=(I-\epsilon_0)(I-\epsilon_1),\qquad
 \Pi_1=(I-\epsilon_0)\epsilon_1+\epsilon_0(I-\epsilon_1),\qquad
 \Pi_0=\epsilon_0\epsilon_1 .
\]
They sum to the identity. In this subsection $P_*$ denotes any of $I,\Pi_0,\Pi_1,\Pi_2$.

Use distinct labels even for copies of the same representation. For an ordered list $a_1,\ldots,a_l$ of old labels write
\[
 D_L=U_{a_1,[-L,-1]}\cdots U_{a_l,[-L,-1]},\qquad
 \iota_D(X)=\lim_{L\to\infty}D_L^\dagger X D_L ,
\]
suppressing the identity factors in the limit. Here $X$ acts on the bond and the old auxiliaries. This is an isometry into the physical $L^2$ space. For one label (G.20) absorbs any auxiliary input on the fresh left half-chain. With a local physical input there as well, absorption begins after its support. The resulting limit extends by density to the entire left half-chain with any finite spectator space. Iterating these strong limits for the fixed list, using the isometry of each finite conjugation, proves the assertion for $D_L$. In particular $P_*\iota_D=\iota_D P_*$.

Put $B_b=F_{b,1}F_{b,0}$. An ordered product of old scatterings on $j_0$ is realized by $\iota_D$ acting on the \textbf{natural scattering word}
\[
 X=B_{a_l}^\dagger\cdots B_{a_1}^\dagger j_0 B_{a_1}\cdots B_{a_l}.
 \tag{G.32}
\]
This follows by moving each left product past the other labels' bond factors. We also allow unused labels placed at the beginning of $D_L$, with the identity on each and the corresponding $B$ omitted. Such labels cancel in the conjugation before any active traversal. They occur last in the visiting order below.

Let $b$ be a new label of order $m=m_i$ and put
\[
 S_b=\mathscr R_{a_1,b}\cdots\mathscr R_{a_l,b},\qquad
 W_b=S_b B_b^\dagger,\qquad
 \Phi_{m,D} X=\tau_b\!\left(W_b(X\otimes I_b)W_b^\dagger\right).
 \tag{G.33}
\]
The visiting order is $1,0,a_l,\ldots,a_1$. We usually write $\Phi_m$ for this contraction. By (G.12), with $U_b$ the new left product,
$D_L U_b=S_b^\dagger U_bD_L S_b$.
Inserting this equality into the conjugation by $B_bU_b$ and absorbing all auxiliaries removes the outer conjugation by $S_b$. Consequently
\[
 \mathcal T_m\iota_D(X)=
 \iota_{(b,D)}\bigl(W_b(X\otimes I_b)W_b^\dagger\bigr),\qquad
 \iota_D(Y)=\iota_{(b,D)}(Y\otimes I_b).
\]
For $\ell$ traversals introduce distinct $b_1,\ldots,b_\ell$. At step $s$, move $U_{b_s}$ past $D_L$ only, leaving the preceding new labels in front of it. The matrix $S_{b_s}$ commutes with their left products because their labels are disjoint from its auxiliary support. The resulting left list is $(b_1,\ldots,b_\ell,D)$ and the input is the successive conjugation by $W_{b_1},\ldots,W_{b_\ell}$ in that order. Its inner product against $Y$ with all new labels scalar traces out each $b_s$ immediately after its last use. This proves the power identity
\[
 \iota_D^\dagger\mathcal T_m^\ell\iota_D=\Phi_{m,D}^{\,\ell}
       \quad(\ell\ge0).
 \tag{G.34}
\]
The proof respects the order of the $S_{b_s}$, which can share old labels.

For a sum of words in (G.31), first add the missing copies at the beginning of each list as above, using $n-1$ copies per old scale. Then interchange adjacent labels by (G.12) to obtain one common list. Indeed if $D_L'=R D_L R^\dagger$ is one interchange, $\iota_{D'}(RXR^\dagger)=\iota_D(X)$, since the limiting outer conjugation is trivial. The resulting unitary identification intertwines the compressions by (G.34) and commutes with $P_*$. Thus bounds for individual natural words, in their own orders with unused labels last in the traversal, pass by convexity to the common realization of $r_{a:i-1}$. The norm in a Gram matrix is then the norm of the actual sum.

\subsubsection{Isometric symbols and the parity obstruction}

Let $\mathcal P=\mathbb{CP}^{N-1}$ with invariant probability measure $dz$, using unit representatives. Put $Z=zz^\dagger$, $g_z=2Z-I$, $\mu^a(z)=z^\dagger T^az$. Central phases are immaterial in the representations of $PU(N)$ used below. On rank $k$ the coherent symbol $\mathcal B_t X(z)=\langle z^{\otimes t},Xz^{\otimes t}\rangle$ satisfies
\[
 \mathcal B_t^\dagger\mathcal B_t=\gamma_{t,k} I,\qquad
 \gamma_{t,k}=\prod_{v=0}^{k-1}\frac{t-v}{t+N+v}.
 \tag{G.35}
\]
Indeed the symbol of $E_{1N}^k$ is $t^{\underline k}(\bar z_1 z_N)^k$, with $t^{\underline k}=t!/(t-k)!$. The squared moduli of a uniform complex unit vector are uniform on the simplex, as follows by normalizing independent standard complex Gaussians. Thus $\int |z_1z_N|^{2k}dz=(N-1)!(k!)^2/(N+2k-1)!$. Use (G.16) and equivariance. We use the polar isometry
$S_t=\mathcal B_t(\mathcal B_t^\dagger\mathcal B_t)^{-1/2}$ onto harmonics of ranks at most $t$. The product of all these identifications is exactly isometric, and $S_t I=1$.

Write $L_A,R_A$ for left and right multiplication. On the sum of ranks at most $d$, for $t$ sufficiently large,
\[
 \begin{split}
 S_t (L_{M_t^a}/t) S_t^{-1}&=\mu^a(z)+O_{N,d}(t^{-1}),\\
 S_t (R_{M_t^a}/t) S_t^{-1}&=\mu^a(z)+O_{N,d}(t^{-1}),\\
 S_t\operatorname{ad}_{M_t^a}S_t^{-1}&=J_z^a .
 \end{split}
 \tag{G.36}
\]
Here $e^{iwJ_z^a}$ acts by pullback under $e^{-iwT^a}$ on $z$. The first two errors are operator norms into the full symbol space. On homogeneous polynomials the respective actions of $E_{ij}$ are $\bar z_i\partial_{\bar z_j}$ and $z_j\partial_{z_i}$. On $s_z^{t-k}H_{k,k}$ the radial derivative yields $(t-k)\bar z_i z_j H_{k,k}$ on the sphere. The derivative of the harmonic has $L^2$ norm at most $C_N(k+1)\|H_{k,k}\|_2$, by the spherical Laplacian eigenvalue $2k(2k+2N-2)$ and the radial degree $2k$. Multiplication changes rank by at most one. Equation (G.35) gives $|\gamma_{t,k}^{\pm1/2}-1|\le C_N(d+1)^2/t$ for $k\le d+1$, $t\ge C_N(d+1)^2$. These facts give (G.36) with errors bounded by $C_N(d+1)^4/t$, also with spectators. The last identity follows from equivariance.

Let $\mathcal Q=\operatorname{End}((\mathbb C^N)^{\otimes2})$ with simultaneous conjugation $D_{\mathcal Q}$. One old step on the physical factors in (G.32) is
\[
 \mathscr B_t Y=S_t\bigl(B_t^\dagger(Y\otimes I)B_t\bigr)
             =D_{\mathcal Q}(g_z)Y+\mathcal D_t^{\,o}Y,\qquad
 \|\mathcal D_t^{\,o}\|\le C_N/t .
 \tag{G.37}
\]
Here $S_t$ acts only on the auxiliary introduced by this step. Indeed the leading matrix in (G.9) is $2Z-I$ by completeness and (G.36), and four multiplications use ranks at most four. Both the exact map and the leading map are isometries. On decomposing $\mathcal Q$ into irreducibles, an uninterrupted sequence of leading steps is a matrix product
\[
 G_D(z_u)\cdots G_D(z_v),\qquad G_D(z)=D(g_z),
 \tag{G.38}
\]
in visiting order. Unused labels have the trivial representation. There is at most one fixed interface between active and unused labels. Each occurrence of $\mathcal D_t^{\,o}$ can interrupt the product and change its representation. Stopping the expansion at the $s$th such occurrence and leaving the remaining maps exact bounds the error by
\[
 \frac1{s!}\left(\sum_{\rm active} C_N/t_j\right)^s
 \le\frac{(C_N K n^{-3})^s}{s!}.
 \tag{G.39}
\]
The projection $P_*$ acts only at the physical end. All steps are equivariant, so the projected word belongs to the total adjoint isotypic space, including the possibility of the zero vector.

For $N=2$ the complement $I-Z$ is again a rank-one projection. It sends $g_z$ to $-g_z$, leaving (G.38) even under the antipodal map of the sphere. For $N\ge3$ a rank-one harmonic already occurs at leading order. With $H_0=e_{11}-I/N$ and $x=|z_1|^2$ one has
\[
 \begin{aligned}
 O_{00}(z)&=\frac{\operatorname{Tr}(H_0g_zH_0g_z)}{\operatorname{Tr}(H_0^2)}
 =\frac{(2x-1)^2-1/N}{1-1/N},\\
 \int (x-1/N)O_{00}(z)\,dz
 &=-\frac{4(N-2)}{N(N+1)(N+2)} .
 \end{aligned}
 \tag{G.40}
\]
This uses $\int x^j dz=j!(N-1)!/(N+j-1)!$. There is a second obstruction, a first-order change preserving rank. We compute it in the expansion of the new traversal.

\subsubsection{The comparison rotations and their domains}

Number the visited factors $1,\ldots,M$ in visiting order, with orders $t_1=t_2=1$, $M\le Kn+2$. Write $u=\max_j t_j$, $m=m_i$, $\delta_j=t_j/m$. Thus $u/m\le n^{-1/2-1/K}$, also when there are no old labels. On the new auxiliary put $U^a=M_m^a$ and on the visited factors put $J_j^a=\operatorname{ad}_{M_{t_j}^a}$, $J_{\le j}^a=\sum_{v\le j}J_v^a$. Define
\[
 \begin{gathered}
 K_{\le j}=q_m^{-1}L_{U^a}J_{\le j}^a,\qquad
 U_j^\circ=e^{i\pi K_{\le j}},\qquad U_0^\circ=I,\\
 \mathcal U_j=\operatorname{Ad}_{\mathscr R_{m,t_j}},\qquad
 \mathcal E_j=(U_j^\circ)^\dagger\mathcal U_j U_{j-1}^\circ-I .
 \end{gathered}
\]
Here $J_{<j}=J_{\le j-1}$, $K_{<j}=K_{\le j-1}$, and $\operatorname{Ad}_V X=VXV^\dagger$. All factors $I+\mathcal E_j$ are unitary. The full traversal before the trace is exactly
\[
 U_M^\circ(I+\mathcal E_M)\cdots(I+\mathcal E_1).
 \tag{G.41}
\]

We record why the estimates on finite representation types below apply even to long words. Say a collection has type bound $d$ if all its irreducibles occur in $(\mathbf1\oplus{\rm ad})^{\otimes d}$. Such a bound controls the norm of each infinitesimal generator by $C_N d$. Simultaneous rotation of an interval in (G.38) conjugates the entire product at its two ends. Thus the interval has type contained in $D^*\otimes D$, independently of its length. A fixed number of exceptional sites of bounded degree gives a fixed bound on every prefix by cutting at those sites. This argument bounds types even when the multiplicities are large.

On a prefix with types in a fixed finite set $\mathcal S$, the algebra generated by the rotations is
\[
 \bigoplus_{\rho\in\mathcal S}\operatorname{End}(V_\rho)\otimes I_{W_\rho},
 \tag{G.42}
\]
where $W_\rho$ are the multiplicity spaces. Indeed matrix coefficient orthogonality expresses each matrix unit in this algebra as an integral of rotations. In finite dimension one can choose a basis from the rotations, so the sum of absolute coefficients is bounded by a constant depending only on $\mathcal S$ times the operator norm. This applies entrywise with additional finite-dimensional factors. In particular a function of the prefix generators coupled to a local space can be expanded using whole prefix rotations and local maps. The constant is independent of the $W_\rho$.

A comparison exponential $e^{iw L_{U^a}J_A^a/q_m}$ preserves each type $\sigma$ of the set $A$ and commutes with the joint rotation of $A$ and the new auxiliary. From new type $\rho$ its output there can only have types contained in $\rho\otimes\sigma\otimes\sigma^*$. Indeed each joint output type must also occur in $\rho\otimes\sigma$. This gives a finite new type bound through each fixed number of such exponentials, with no expansion in the length of the prefix. The same observation holds for the classical exponentials in which $L_{U^a}/q_m$ is replaced by $2\mu^a(p)$, $p\in\mathcal P$.

\subsubsection{A local expansion with control of the output types}

At a visited site write $t=t_j$, $\delta=t/m$, $q=q_m$, and define the Hermitian matrix
\[
 D_{m,t}=\left(q^2+\frac{t^2}{4}-\frac{(m-1)t}{2}+\Omega_{m,t}\right)^{1/2}-q .
\]
On block $k$ the radicand equals $(q+t/2-k)^2$ by (G.11), with $q+t/2-k\ge1/2$ for $t\le m$. Thus $D_{m,t}=t/2-k$ there, $\|D_{m,t}\|_\infty\le t/2$, and $\mathcal U_j=e^{i\pi G_j}$ for $G_j=\operatorname{ad}_{D_{m,t}}$. Define
\[
 H_j=q^{-1}L_{U^a}J_j^a,\quad
 Y_j=q^{-1}R_{M_t^a}\operatorname{ad}_{U^a},\quad
 Z_j=(L_{D_{m,t}}+R_{D_{m,t}})/(2q).
\]
Taking a commutator of the squared relation gives exactly
\[
 G_j=(I+Z_j)^{-1}(H_j+Y_j).
 \tag{G.43}
\]
Indeed $\operatorname{ad}_{U^a M_t^a}=L_{U^a}J_j^a+R_{M_t^a}\operatorname{ad}_{U^a}$. On inputs of type bound $d$ on the prefix, current site and new auxiliary, $H_j$ has norm at most $C_N(d+1)$, $Y_j$ at most $C_N(d+1)\delta$, and $\|Z_j\|\le\delta$ globally. Hence
\[
 G_j-H_j=Y_j-Z_jH_j+O_{N,d}(\delta^2).
\]

Write $P=pp^\dagger$ for the new projective variable, $Z=zz^\dagger$ for the current old one, and let
\[
 A^\circ=2\mu^a(p)J_{<j}^a,\quad H^\circ=2\mu^a(p)J_j^a,\quad
 \zeta=2\operatorname{Tr}(PZ)-1 .
\]
For an old auxiliary site (G.36) gives
\[
 \begin{aligned}
 K_{<j}&=A^\circ+O_{N,d}(m^{-1}),&
 H_j&=H^\circ+O_{N,d}(m^{-1}),\\
 Y_j&=2\delta\mu^a(z)J_p^a+O_{N,d}(m^{-1}),&
 Z_j&=\delta\zeta+O_{N,d}(\delta^2+m^{-1}).
 \end{aligned}
 \tag{G.44}
\]
For the last formula expand $D_{m,t}/q$ to first order in
$\mathcal W=(t^2/4-(m-1)t/2+\Omega_{m,t})/q^2$. Its leading term is $\mathcal W/2$. In $\Omega_{m,t}/(mt)$ both normalized left and right actions have leading symbol $1/N+2\mu^a(p)\mu^a(z)=\operatorname{Tr}(PZ)$. The old-site error $O_{N,d}(1/t)$ is multiplied by $\delta$. In particular $\int\zeta\,dz=2/N-1$.

The classical $A^\circ,H^\circ$ commute. Replacing the comparison exponentials by their classical versions costs $O_{N,d}(m^{-1})$ by Duhamel's formula and the type bound following (G.42). The first variation of (G.41) at site $j$ is therefore $\delta\mathcal V_j$, where
\[
 \mathcal V_j=i e^{-i\pi A^\circ}
 \int_0^\pi e^{-iwH^\circ}
 \bigl(2\mu^a(z)J_p^a-\zeta H^\circ\bigr)
 e^{iwH^\circ}\,dw\, e^{i\pi A^\circ}.
 \tag{G.45}
\]
The error here is $O_{N,d}(\delta^2+m^{-1})$. We give the stronger truncation statement needed for iteration.

\textbf{Lemma~G.2.} For every fixed $B\ge2$ there is an equivariant splitting on the indicated bounded types,
\[
 \mathcal E_j=\delta_j\mathcal V_j+\mathcal B_j+\mathcal R_j,\qquad
 \|\mathcal B_j\|\le C_{N,d,B}(m^{-1}+\delta_j^2),\qquad
 \|\mathcal R_j\|\le C_{N,d,B}\delta_j^B .
 \tag{G.46}
\]
The two retained maps have bounded output types and act on earlier factors through the prefix algebra (G.42). For $j=1,2$ set $\mathcal V_j=0$. All estimates take the norm into the full output space. The symbol formulas on the retained types are used for sufficiently large $n$, so their bounded degrees fit in the corresponding finite symbol spaces.

\textit{Proof.} Since $\|\mathcal W\|_\infty\le C_N\delta$, expand $(1+\mathcal W)^{1/2}-1$ and then the inverse in (G.43) in powers of $\mathcal W$ acting on the left and right. Give $\mathcal W$ and $Y_j$ degree one and $H_j$ degree zero. For $G_j-H_j$ the terms $G_{j,b}$ of degree $b\ge1$ are sums of products of $b$ such left or right factors followed by $H_j$, or $b-1$ followed by $Y_j$. The absolute coefficient sum is bounded by $C^b$, by the convergent scalar majorant for the square root and the geometric series on a small disc. Thus on type bound $d'$ their norms are bounded by $(d'+1)C_N^{b+1}\delta^b$, and the tail from $b=b_0$ by $C_N(d'+1)(C_N\delta)^{b_0}$ for small $\delta$. Each multiplication by a generator adds at most one adjoint factor to a type. In particular $G_{j,b}$ increases current-site rank by at most $b$.

Use
\[
 e^{isG_j}-e^{isH_j}
 =i\int_0^s e^{i(s-w)G_j}(G_j-H_j)e^{iwH_j}\,dw .
\]
Iterate on the exact exponential on the left. At accumulated degree $v<B$, retain $1\le b<B-v$ and leave the tail from $B-v$ with the exact unitary to its left. The iteration terminates after at most $B$ differences. Every retained product has only bounded types by (G.42) and the joint representation rule there. In a discarded term the input to the first discarded factor has undergone only retained operations. This proves the remainder bound without any type restriction on its output. Conjugating by the two comparison exponentials in $\mathcal E_j$ preserves the norm estimate. The degree-zero product minus the identity is $O_{N,d}(m^{-1})$ by classical comparison. The degree-one product differs from $\delta\mathcal V_j$ by $O_{N,d}(\delta^2+m^{-1})$ by (G.44) and Duhamel's formula. Keep both errors in $\mathcal B_j$ together with degrees $2,\ldots,B-1$. For a physical site the entire positive-degree part retained is $O_{N,d,B}(1/m)$, using $t=1$ without replacing its physical generators by symbols. The prefix occurs only through its generators, and all expressions are jointly equivariant. This proves the lemma. $\square$

We record the size of the constants in this argument for later use at $N=2$. For $d,B\ge1$, the intermediate old-site ranks are at most $d+B$ and the new types have bound $C(B+1)(d+B+1)$, since each intervening exponential adds at most twice the corresponding old type bound. The outside comparison exponentials involve also the prefix of type at most $d$. There are at most $2^v$ compositions of degree $v$, and time integrals cost at most $\max(1,\pi)^v$. Thus with $T=C_N(d+B+2)^{C_N}$ the bound for total degree $v<B$ is $(T\delta)^v$ for $v\ge1$, and the stopped tails together cost at most $(T\delta)^B$, enlarging $C_N$ if necessary. In the latter sum the last degree is the remaining budget and the preceding degrees form a composition of its complement. When $T\delta\le1/2$, the sum from degree two costs at most $2T^2\delta^2$. The degree-zero and degree-one comparisons use only a fixed number of (G.36) and Duhamel estimates on types bounded polynomially in $d+B+2$. Hence the constant in the bound for $\mathcal B_j$ can be taken polynomial in $d+B+2$, and that for $\mathcal R_j$ at most $T^B$, after enlarging $T$. These estimates require $m$ and all old auxiliary orders to exceed a fixed polynomial in $d+B+2$. The physical sites are treated separately as in the lemma.

\subsubsection{The first variation and its rank-preserving part}

By completeness $2\mu^a(p)T^a=P-I/N$, so a classical rotation is induced by
\[
 e^{iw(P-I/N)}=e^{-iw/N}\bigl(I+(e^{iw}-1)P\bigr).
\]
At $w=\pi$ its conjugation is that of $g_p$. Moving the derivatives in (G.45) to the right gives
\[
 \mathcal V_j=\sum_a\bigl(B_a(p,z)J_p^a+C_a(p,z)J_{<j}^a+
                          D_a(p,z)J_j^a\bigr),\qquad
 \int B_a(p,z)\,dz=\int C_a(p,z)\,dz=0 .
 \tag{G.47}
\]
Indeed the coefficient of $J_p$ is a rotation of the traceless linear harmonic $\mu^a(z)$. Differentiating the prefix rotation gives its logarithmic derivative in the prefix Lie algebra with that same harmonic factor. Differentiating the current rotation and the term $-\zeta H^\circ$ contribute only to the current-site derivative. All coefficients are polynomials of bounded degree in $P,Z$ and of degree at most one in $Z$. The mean of $D_a$ need not vanish.

For a direct calculation let $K_0=[P,Z]$. With the pullback convention, the variations of the arguments of a symbol in (G.45) are
\[
 \Delta P=g_p Zg_p-Z,\qquad
 \Delta Z=2[K_0,Z],\qquad
 \Delta Z_v=4[K_0,Z_v]\quad(v<j).
 \tag{G.48}
\]
The last formula means the corresponding simultaneous action on any physical factors. To verify it, first apply the inverse comparison to the arguments, replacing $Z$ by $Z'=g_p Zg_p$ and all earlier arguments by their conjugates under $g_p$. In the middle evolution the first-order equations are
$\dot P=-i\delta[Z',P]$, $\dot Z'=-i(1-\delta\zeta)[P,Z']$ up to $O(\delta^2)$, with the variables evolved in the right sides. They agree to this order with joint rotation by the constant matrix
\[
 \frac{P+\delta Z'}{\sqrt{(1-\delta)^2+4\delta\operatorname{Tr}(PZ')}} .
\]
Indeed the numerator is conserved under that rotation, and the denominator expands as $1+\delta\zeta+O(\delta^2)$. On the span of the two lines its eigenvalue difference is one. At time $\pi$ the action there is therefore reflection about the upper eigenline, up to a phase. Its upper projection is $P+\delta(PZ'(I-P)+(I-P)Z'P)+O(\delta^2)$ by the two-by-two eigenprojection equation. Multiplying the reflection by $g_p$ on the right gives $I+2\delta K_0+O(\delta^2)$ on this span. This proves the first two formulas, using $2[K_0,P]=Z'-Z$. The final prefix rotation satisfies $(2(P+\delta\Delta P)-I)g_p=I+4\delta K_0+O(\delta^2)$ to first order. This proves the third formula by differentiation. Collinear lines follow by continuity.

At fixed $P$, let $x=\operatorname{Tr}(PZ)$ and use the rank-one harmonic $x-1/N$ as input for the current-site derivative. Its variation is $4x(1-x)$ by (G.48). The projection coefficient back onto this harmonic equals
\[
 \frac{\int (x-1/N)4x(1-x)\,dz}{\int (x-1/N)^2\,dz}
       =\frac{4(N-2)}{N+2}.
 \tag{G.49}
\]
Equivalently one can fix $P_0$ in the input $\operatorname{Tr}(P_0Z)-1/N$ and evaluate the projected coefficient at $P=P_0$. Evaluation there is bounded on the fixed finite space of new harmonics in (G.45). Thus with trivial prefix and constant new input there is a nonzero rank-preserving error of order $t/m$ for $N\ge3$ as $t\to\infty$, $t/m\to0$, since (G.46) has smaller remainder in this limit. For $N=2$ the coefficients of the first variation reverse parity at the current site. Indeed replacing $Z$ by $I-Z$ negates $\Delta P$ and $K_0$, and the current derivative is rotation by $2K_0$, with odd coefficient and parity-preserving rotation generators.

\subsubsection{Two-sided cancellation}

We now prove the estimate that replaces single-site parity. Consider a fixed number of retained insertions in a natural word, including the errors in (G.37) and any fixed number of traversals (G.41). Call a factor $\delta_j\mathcal V_j$ a first-order insertion. The other localized insertions are $\mathcal B_j$ and $\mathcal D_{t_j}^{\,o}$. On a stretch of (G.38) an isolated first-order insertion replaces $G_D(z)$ by a matrix $A(z)$ with the same representation on either side and
\[
 \int_{\mathcal P}\operatorname{Tr}\bigl(G_D(z)^\dagger A(z)\bigr)\,dz=0 .
 \tag{G.50}
\]
This identity holds coefficientwise in the external variables. We verify it for each derivative in (G.47).

\begin{itemize}
\item The new derivative acts on external coefficients. Its local factor is $B_a(p,z)G_D(z)$, so (G.50) is the first mean-zero identity in (G.47).
\item A simultaneous prefix derivative acts on a whole uninterrupted product by a commutator with a fixed representation generator. At its right end it can insert a constant matrix $K'$ just before the current factor. The local factor is then $C_a(p,z)K'G_D(z)$, with $K'=I$ also allowed when the derivative acts elsewhere. Its trace pairing integrates to $\operatorname{Tr}(K')\int C_a(p,z)\,dz=0$.
\item The current derivative gives a scalar coefficient times $[K',G_D(z)]$. Pointwise,
$\operatorname{Tr}(G_D(z)^\dagger[K',G_D(z)])=\operatorname{Tr}(K')-\operatorname{Tr}(K')=0$.
\end{itemize}

We give details of stability under later operations. Between insertion sites retain the products (G.38) with open matrix indices. A simultaneous rotation on a prefix cancels internally on each such product. At a previously isolated site strictly inside the rotated stretch, its matrix becomes
\[
 D(h)A(h^{-1}z)D(h)^\dagger .
\]
This preserves (G.50) by covariance of $g_z$ and invariance of $dz$. At a cut just before the new site the remaining boundary matrix can be included on the left of that site's matrix, as in the prefix calculation. A derivative with respect to a new variable differentiates (G.50) coefficientwise, preserving zero. To see that the number of terms stays bounded, express each prefix operation by (G.42) with the current and new factors as matrix indices. The same applies to the final comparison $U_M^\circ$ using the entire old list. It acts by common rotations with coefficients on the new space. All traces and external contractions are linear on those coefficients. If two insertions coincide or touch, treat their sites as a single exceptional interval, imposing no trace condition there. An insertion adjacent to a fixed end or the active--unused interface is treated in the same way with that fixed boundary.

Inductively, for a fixed number of insertions the result is a bounded sum of contractions of uninterrupted products, isolated matrices satisfying (G.50), and exceptional matrices. Indeed each new cut splits at most one uninterrupted interval. Local maps at a cut have bounded output types by Lemma~G.2, and the remaining intervals still transform only at their ends. Thus (G.42) applies anew with constants independent of $M$. After factoring out the bounds in (G.37) and (G.46) and the $\delta_j$ of the first variations, all exceptional coefficients are bounded in fixed finite-dimensional spaces. One may expand them in fixed orthonormal harmonic bases. For (G.50) perform this expansion in the external variables only, keeping its local matrix intact. This construction also applies before the final trace or at an intermediate stopping position. It uses the matrix products of (G.32), and gives no operator-norm estimate on arbitrary old inputs.

Take the inner product of two such terms. Each common uninterrupted interval of length $l$ contributes the $l$th power of
\[
 \mathcal M_{D,D'}=\int G_D(z)\otimes\overline{G_{D'}(z)}\,dz .
\]
The measure is a conjugacy class measure in $PU(N)$. On each irreducible summand $\sigma$ the integral is $\chi_\sigma(g_{e_1})/\dim\sigma$ times the identity, including the identity on the multiplicity space. For nontrivial $\sigma$ this scalar has modulus strictly less than one. Equality would make $\sigma(g_{e_1})$ scalar. The kernel of a nontrivial irreducible representation of $PU(N)$ is trivial, since its Lie algebra is simple and a discrete normal subgroup of a connected group is central, while $PU(N)$ has trivial center. Thus $g_{e_1}$ would be central, a contradiction. Only finitely many representations occur. With $0<\vartheta<1$ chosen for this finite set,
\[
 \mathcal M_{D,D'}^l=\mathcal P_{D,D'}+\mathcal S_l,\qquad
 \|\mathcal S_l\|\le\vartheta^l .
 \tag{G.51}
\]
Here $\mathcal P_{D,D'}$ is the Haar projection, zero for inequivalent irreducibles and $|I\rangle\langle I|/\dim D$ for identical models by Schur's lemma. When just one side has an isolated first variation and both adjacent intervals use their Haar projections, the surviving scalar is
\[
 \frac1{\dim D}\int\operatorname{Tr}(G_D(z)^\dagger A(z))\,dz=0 .
 \tag{G.52}
\]
In particular, for two isolated positions $j<k$ in a single stretch of length $l$, the absolute cross term, apart from bounded factors and the two insertion weights, is at most
$C(\vartheta^{k-j-1}+\vartheta^{j-1+l-k})$. If the middle interval uses the Haar projection, both exterior intervals must use the decaying part. The second term accounts for the two boundaries.

For general fixed counts let each term have $f$ first variations of weight at most $b=u/m$ and $e$ other insertions of weight at most $a$ after removing constants. In the squared norm, order the $2f+2e$ positions from the two copies and include the fixed endpoints and interface. Connect coincident and neighboring positions. For every interval using the decaying part of (G.51) connect its ends with weight
$\vartheta^{\max(|x-y|-1,0)}$. By (G.52) any component disjoint from fixed boundaries contains an ordinary insertion or at least two first variations. There are at most $2e+f$ such components. Each has at most $M$ choices for a root. For a component touching a fixed boundary use that boundary as root. Summing relative positions along a spanning tree costs at most $3+2\vartheta/(1-\vartheta)$ per edge. All further edge weights are at most one. Orders, coincidences, layer assignments and graph choices have bounded multiplicity for fixed counts and fixed number of traversals. Thus the sum of absolute inner products is at most $C M^{2e+f}a^{2e}b^{2f}$. In particular
\[
 \left\|\sum_{\rm positions}X_{\rm positions}\right\|_2
       \le C(Ma)^e(\sqrt M\,b)^f.
 \tag{G.53}
\]
The proof works for any subset of the permitted tuples of positions, including restrictions imposed by a stopping position. Different ordinary weights can be kept separately. This is the required $\sqrt M\,m'/m$ gain when the largest old order is $m'=u$.

\subsubsection{Finite powers and the Gram estimate}

The term in (G.41) with no insertions, followed by $\tau_m$ on a scalar new input, is a scalar $z_{m,N}$ on the total adjoint isotypic space. Indeed it depends on the old system only through its total generators, and is invariant after the trace. By (G.36) and the bounded-type comparison, it equals the class average of $D_{\rm ad}(g_p)$ up to $O_N(1/m)$. Hence
\[
 z_{m,N}=\lambda_N+O_N(m^{-1}),\qquad
 \lambda_N=\frac{|\operatorname{Tr}g_p|^2-1}{N^2-1}
          =\frac{N-3}{N+1}.
 \tag{G.54}
\]
In particular $|\lambda_N|<1$. The equality $\lambda_3=0$ concerns the limiting scalar. Every complete retained traversal, before decomposing its prefix maps into individual rotations, intertwines the simultaneous rotations. After tracing the new auxiliary its output again has total adjoint type.

\textbf{Lemma~G.3.} Let $X$ be a natural word (G.32) from groups of orders strictly preceding $m_i$, with the permitted unused labels, $M\le Kn+2$, and let $P_*$ be one of the four projections specified after (G.31). For fixed integers $h,D\ge1$,
\[
 \|(\Phi_m-\lambda_N I)^h P_*X\|_2
 \le C_{N,K,h,D}(n^{-h/K}+n^{-D}).
 \tag{G.55}
\]
This estimate includes convex averages of these words after their unitary identification on a common list.

\textit{Proof.} Put $m_{\min}=m_1$ and define
\[
 a=m^{-1}+u^2/m^2+m_{\min}^{-1},\qquad
 \kappa=Ma+\sqrt M\,u/m\le C_K n^{-1/K}.
 \tag{G.56}
\]
Indeed the three terms after multiplication by $M$ are $O_K(n^{-3})$, $O_K(n^{-2/K})$, $O_K(n^{-3})$, respectively. Choose integers
\[
 r>1+K(D+3),\qquad (1/2+1/K)B>D+r+4 .
\]
Truncate the old preparation before its $r$th error by (G.39). This costs at most $2^h(C_NKn^{-3})^r/r!$ after applying the remaining contractions and differences. For each prepared term expand the $h$ differences in chronological order. A traversal with no $\mathcal E_j$ contributes the scalar $z_{m,N}-\lambda_N$ of size $O_N(m^{-1})$. A traversal with at least one $\mathcal E_j$ is expanded in increasing visit order, using (G.46). Count each scalar difference and each chosen insertion as one event, including the old preparation errors. The scalar has a fixed position and hence costs at most the ordinary bound in (G.56).

For fewer than $r$ retained events the total contribution at any fixed count $k$ is bounded by $C_{N,K,h,r,B}\kappa^k$ by (G.53). If a discarded $\mathcal R_j$ occurs first, keep the remaining exact product of $I+\mathcal E_v$ in that traversal and the exact subsequent differences. Their norm is at most $2^h$. Summing the preceding choices and the discarded location by the triangle inequality costs at most $C_{N,K,h,r,B}M^r(u/m)^B=O_{N,K,h,D}(n^{-D-2})$. This argument uses bounded types only up to the first discard.

For the remaining tail stop just before expanding the $r$th event. Fix its traversal and location, including the possibility of a scalar difference. Sum the vectors of the preceding $r-1$ events before applying the next operator. The restrictions on their positions are allowed by (G.53), giving norm at most $C\kappa^{r-1}$. The next exact difference has norm at most two, the unexpanded suffix in the traversal is unitary before tracing, and subsequent differences have norm at most $2^h$. There are at most $h(M+1)$ stopping choices. The tail is bounded by $C_{N,K,h,r,B} M\kappa^{r-1}=O_{N,K,h,D}(n^{-D})$. In every completed term each of the $h$ traversals contributed at least one event. Summing $h\le k<r$ proves (G.55). The common-list assertion follows from (G.34) and the identification following it. $\square$

Fix for the rest of the proof
\[
 D_*=4K+40,\qquad D=2D_*+2,\qquad h=KD+1.
 \tag{G.57}
\]
For $E=\Phi_m-\lambda_N I$ the exact stopped binomial expansion is
\[
 \Phi_m^\ell=
 \sum_{v=0}^{\min(\ell,h-1)}\binom{\ell}{v}\lambda_N^{\ell-v} E^v
 +\sum_{s=0}^{\ell-h}\binom{s+h-1}{h-1}\lambda_N^s
       \Phi_m^{\ell-h-s} E^h .
 \tag{G.58}
\]
The second sum is empty for $\ell<h$. The formula follows by stopping at the $h$th occurrence of $E$, with $s$ scalar factors before it. Its remainder on $x=P_*X$ has norm at most $(1-|\lambda_N|)^{-h}\|E^hx\|_2$. For any fixed $|\lambda_N|<r_N<1$, the first sum is bounded on $x$ by $C_{N,h}(1+\ell^h)r_N^\ell\|x\|_2$, using $\|E\|\le2$. At $\lambda_N=0$ it vanishes for $\ell\ge h$, so (G.55) and contractivity alone suffice for the tail in this case.

Realize $r=r_{a:i-1}$ on the common list, so $x$ represents $P_*r$ and $\|x\|_2=\|P_*r\|_2\le\|j_0\|_2$. By unitarity and (G.34),
\[
 \|\mathcal A_iP_*r\|_2^2
 =\frac1{n^2}\left(n\|x\|_2^2+
 2\sum_{\ell=1}^{n-1}(n-\ell)\operatorname{Re}(x,\Phi_m^\ell x)_2\right)
 \le C_{N,K}n^{-1}\|x\|_2^2+C_{N,K}n^{-2D_*-2}.
\]
The absolute error uses (G.55) with (G.57). Taking the square root gives
\[
 \|\mathcal A_i P_*r_{a:i-1}\|_2
 \le C_{N,K}n^{-1/2}\|P_*r_{a:i-1}\|_2+C_{N,K}n^{-D_*}.
 \tag{G.59}
\]
The order $D_*$ was fixed before estimating the geometric sum. For a freely prescribed error order the first constant in this argument would also depend on that order.

\subsubsection{Quantitative dependence for the spin-$1/2$ chain}

For $N=2$ we will use the following uniform form of (G.59). There are absolute constants $C_0,C_1$ such that
\[
 n^{1/K}\ge (K+2)^{C_0}
 \quad\Longrightarrow\quad
 \|\mathcal A_iP_*r\|_2\le (K+2)^{C_1}
       \left(n^{-1/2}\|P_*r\|_2+n^{-D_*}\right).
 \tag{G.60}
\]
We prove it separately to control the constants when $K$ grows. Set $D=2D_*+2$, take $h=4K(D+2)$, $r=4h$, $B=8r$. Thus $h,r,B=O((K+2)^2)$. In the following bounds $C$ is absolute and can increase from line to line.

First, all operator norms needed before stopping in Lemma~G.3 have polynomial dependence on $K$ after removing the displayed weights in (G.46), with the tail bound $( (K+2)^C\delta_j)^B$. Here are the type details. For fixed positions of fewer than $r$ insertions, mark each visited old site carrying an insertion, including preparation errors. Each old rank starts at most four and increases by at most $B+1$ per insertion. Indeed the comparison exponentials preserve the Casimir of each old site, the degree-$b$ products increase the current rank by at most $b$, and (G.47) increases it by at most one. Between marked sites an uninterrupted product has spin bounded by an absolute constant under simultaneous rotation. This remains true for every subinterval there. Prefix rotations in (G.42) end at a marked site or just before it, and a complete comparison rotation acts on the whole list. Thus on each unmarked interval they leave only end matrices. The physical factors and the fixed interface add a bounded number of ends. Every old prefix, as well as the whole old system, consequently has spin at most $C(r+1)(5+r(B+1))$. This statement concerns the span of the resulting terms and uses no bound on the number of rotations in (G.42). For each fixed sequence of retained operators the total spin including the new auxiliary is one by equivariance. Here the sequence specifies the sites and the choices in (G.46), keeping each equivariant map intact when estimating norms. The new spin is therefore at most one plus the preceding bound for the entire old system. The intermediate exponentials within one insertion satisfy the type calculation in Lemma~G.2. Its quantitative bounds apply with $d$ polynomial in $K$, since $n^{1/K}\ge(K+2)^{C_0}$ with $C_0$ sufficiently large. The classical symbols used in the retained expressions then lie strictly below their rank cutoffs.

Second, in the squared norm one can count positions by parity without expanding the prefix algebra into individual rotations. At every unmarked old site the initial leading factor is even. The first variation changes parity at exactly its own old site by (G.48). Ordinary insertions can change parity at their own sites only, since comparison rotations and prefix generators preserve all other individual spins. Final comparison rotations and traces preserve this property. Hence outside the union of the ordinary sites in a pair of terms, each first-order position must occur an even number of times across the pair for a nonzero inner product. For $e$ ordinary and $f$ first-order events on each side, the ordinary positions have at most $M^{2e}$ choices. Of the $2f$ remaining positions at most $f$ distinct ones can be new. Their assignments, including coincidences with ordinary positions, have at most $(2(e+f)+1)^{2f}M^f$ choices. Each term of count $k=e+f$ admits at most $(C(h+k+1))^{Ck}$ choices of event kinds, layer assignments and ordering, since each event specifies a layer and its kind and the events are then ordered within each layer. The same bound includes scalar events and partial traversals. The norm of a fixed product is estimated directly by the polynomial operator bounds above. Thus the analogue of (G.53) for all terms of count $k<r$, also on any restricted set of positions, is at most
\[
 \bigl((K+2)^C\kappa\bigr)^k\le n^{-k/(2K)}
 \tag{G.61}
\]
after increasing $C_0$.

For precision, the three discarded contributions in the proof of Lemma~G.3 are now bounded, respectively, by
\[
 2^h(CKn^{-3})^r,\qquad
 2^h (K+2)^{C(r+B)} M^r n^{-B/2},\qquad
 2^{h+1}h(M+1)n^{-(r-1)/(2K)} .
\]
The middle estimate uses the single tail of degree $B$ and crude position counting before it. Each is at most $n^{-D-1}$ for sufficiently large absolute $C_0$. Indeed $M\le (K+2)n$, $B=8r$, $r=4h$, and $2^{O(h)}\le n^{O(K)/C_0}$ under (G.60). Summing (G.61) from $h$ gives $\|E^h x\|_2\le Cn^{-D}$, uniformly also for the common convex average.

Finally, in (G.58) use contraction for $\ell<C_2 h$ with a sufficiently large absolute $C_2$. For $\ell\ge C_2h$, since $|\lambda_2|=1/3$, the first sum has operator norm at most
$3^{-\ell}\sum_{v<h}\binom{\ell}{v}6^v\le C e^{-c\ell}$.
For example, weighting the terms by $s^v$ with $s=1/6$ gives the bound $6^h(2/3)^\ell$. The remainder is at most $C(3/2)^h n^{-D}$. In the Gram estimate use
$C(3/2)^h n^{-D}\|x\|_2\le n^{-1}\|x\|_2^2+C n\, (3/2)^{2h}n^{-2D}$.
The last term is at most $C n^{-2D_*}$ by the same choice of $C_0$. The coefficient of $n^{-1}\|x\|_2^2$ is $O(h+1)$. Taking square roots proves (G.60).

\subsection{Half-chain estimates, peeling, localized primitives, and the quadratic charge}

\subsubsection{Two partial traces on the half-chain}

The operator norms in (G.62) and (G.63) have domain
$\mathscr H_{\le1}=L^2(\mathcal A_{(-\infty,1]},\tau)$.
This space is invariant under forward scattering. We claim
\[
 \begin{aligned}
 \|(\Pi_1\mathcal T_m\Pi_2)|_{\mathscr H_{\le1}}\|&\le C_N/m,\\
 \|(\Pi_0\mathcal T_m\Pi_1)|_{\mathscr H_{\le1}}\|&\le C_N/m,\\
 \|(\Pi_0\mathcal T_m\Pi_2)|_{\mathscr H_{\le1}}\|&\le C_N/m^2,\qquad
 \mathcal T_m\Pi_0=\Pi_0\mathcal T_m\Pi_0\ \text{on }\mathscr H_{\le1}.
 \end{aligned}
 \tag{G.62}
\]
The auxiliary arrives at site $1$ with identity input. This proves the final equality and allows us to work on the two sites before the isometric continuation to the left. Conservation of $T^a+M^a$ and (G.18) give
$\tau_{\rm ph}(FT^aF)=M^a/q^2$, of norm $O_N(1/m)$. For a single traceless factor, tracing its site at the visit gives this estimate and any subsequent trace is contractive. For $T_0^aT_1^b$, tracing site $1$ first produces $q^{-2}T_0^a M^b$ before visiting site $0$. The double trace is therefore
\[
 q^{-2}\tau_0(F_0 T_0^a M^b F_0)
 =q^{-2}\left(\frac{M^a M^b}{q^2}
       +\tau_0(F_0T_0^a[M^b,F_0])\right)
 =O_N(m^{-2})
\]
in operator norm, since $[M^b,F_0]=2q^{-1}T_0^c[M^b,M^c]=O_N(1)$. For the trace at site $0$ alone put $D_1^b=F_1T_1^bF_1$. Then
\[
 \tau_0(F_0T_0^aD_1^bF_0)
 =q^{-2}M^aD_1^b+\tau_0(F_0T_0^a[D_1^b,F_0])=O_N(m^{-1}),
\]
because $[F_1,F_0]=4q^{-2}T_1^bT_0^c[M^b,M^c]=O_N(1/m)$. The trace at site $1$ alone was already bounded before the visit to $0$. Expanding in a normalized physical basis costs only a constant depending on $N$. All these maps tensor with the identity on the left input, and the remaining left conjugations preserve the estimates. This proves (G.62).

The domain is essential. For instance a right input can deliver any unit auxiliary matrix $A$ to site $1$ by reverse conjugation of $A$ along $[2,\infty)$. Existence and exact recovery follow from (G.20) and finite inversion as in (G.22). For $A_k=X^k/\|X^k\|_2$ from (G.15) and $Y=\sqrt N e_{1N}$, the physical identity coefficients upon visiting an identity or a $Y$ are respectively $\alpha_k A_k$ and $g_k A_{k+1}$, with
\[
 \alpha_k=1-\frac{k(k+N-1)}{Nq^2},\qquad
 g_k=\frac{N+k}{\sqrt N q^2}\sqrt{R_k}.
\]
This follows from (G.18) and the adjoint coefficient in (G.15). At $k=\lfloor m/2\rfloor$, $g_k^2,g_{k+1}^2\to3/(4N)$ and $\alpha_k\to1-1/N$. With this right input, $Y_0Y_1$ gives squared norms at least $g_k^2(1-g_{k+1}^2)$ and $g_k^2g_{k+1}^2$ in $\Pi_1$ and $\Pi_0$, by taking the identity at site $1$ and the respective projections at $0$. The input $Y_0$ gives $\alpha_k^2g_k^2$ in $\Pi_0$. All three lower bounds stay positive on the full chain.

On $\mathscr H_{\le1}$, put $u_\ell=\|\Pi_1\mathcal T_m^\ell\Pi_2\|$ and $v_\ell=\|\Pi_0\mathcal T_m^\ell\Pi_2\|$. Inserting the three projections after $\ell$ steps gives
\[
 u_{\ell+1}\le u_\ell+C_N/m,\qquad
 v_{\ell+1}\le v_\ell+(C_N/m)u_\ell+C_N/m^2.
\]
Both start at zero. For input in $\Pi_1$ the increment of the $\Pi_0$ norm is at most $C_N/m+C_N/m^2$. Thus on this same domain
\[
 \|\Pi_1\mathcal T_m^\ell\Pi_2\|
 +\|\Pi_0\mathcal T_m^\ell\Pi_1\|\le C_N\ell/m,\qquad
 \|\Pi_0\mathcal T_m^\ell\Pi_2\|\le C_N\ell^2/m^2.
 \tag{G.63}
\]

For $r_{a:a+l-1}$ denote the norms of the full vector and of its $\Pi_1,\Pi_0$ projections by $s_l,u_l,v_l$, respectively. Initially $(s_0,u_0,v_0)=(\|j_0\|_2,0,0)$. Apply (G.59) to each component retained at the next step and (G.63) to components entering from higher occupancy. Writing $m=m_{a+l}$ and $C=C_{N,K}$ gives
\[
 \begin{aligned}
 s_{l+1}&\le C(n^{-1/2}s_l+n^{-D_*}),\\
 u_{l+1}&\le C(n^{-1/2}u_l+(n/m)s_l+n^{-D_*}),\\
 v_{l+1}&\le C(n^{-1/2}v_l+(n/m)u_l+(n^2/m^2)s_l+n^{-D_*}).
 \end{aligned}
\]
All inputs lie in the stated half-chain. Since $m\ge m_a$, induction gives, with $l=b-a+1$,
\[
 \begin{aligned}
 \|r_{a:b}\|_2&\le C_{N,K}n^{-l/2},\\
 \|\Pi_1 r_{a:b}\|_2&\le C_{N,K}\frac{n^{3/2}}{m_a}n^{-l/2},\\
 \|\Pi_0 r_{a:b}\|_2&\le C_{N,K}\frac{n^3}{m_a^2}n^{-l/2}.
 \end{aligned}
 \tag{G.64}
\]
Indeed a factor $n/m$ costs $n^{3/2}/m_a$ relative to the next $n^{-1/2}$, while $n^2/m^2$ costs at most $n^3/m_a^2$. The additive errors are smaller than each target by $m_a\le2n^{B_K}$ and (G.57). For $N=2$ under (G.60) the constants in (G.64) are bounded by $(K+2)^{CK}$, by at most $K$ iterations of this three-term recursion.

\subsubsection{Peeling off the smaller scales}

Put $Q_d=\mathbb E_{(-\infty,1-d]}$ and $\Delta_d=Q_d-Q_{d+1}$ for $d\ge0$. On centered half-chain inputs $r=\sum_{d\ge0}\Delta_dr$ orthogonally, since the projection onto the remote left tail tends to zero by local approximation. Here $Q_0r=r$, $Q_2r=\Pi_0r$. For fixed $d$ the translates of $\Delta_dr$ are pairwise orthogonal, having distinct rightmost traceless sites. Thus
\[
 \mathfrak N(r)\le\sum_{d\ge0}\|\Delta_dr\|_2,\qquad
 \sum_{d=A_0}^{B_0-1}\|\Delta_dr\|_2\le
       \sqrt{B_0-A_0}\,\|Q_{A_0}r\|_2 .
 \tag{G.65}
\]
The first inequality follows by applying the triangle inequality to an arbitrary finite coefficient sequence, and the second by orthogonality and Cauchy--Schwarz.

Take $A$ equal to the right side of (G.30) with $D=D_*$, $L_i=Kn w_i$, $L_0=0$. For $r=r_{1:K}$ we claim
\[
 d\ge 2+L_{i-1}\quad\Longrightarrow\quad
 \|Q_dr\|_2\le \|\Pi_0r_{i:K}\|_2+C_{N,K}n^{-D_*}.
 \tag{G.66}
\]
For $i=1$ this is projection monotonicity. Otherwise commute the first $i-1$ averages to the outside by (G.21). Transfer their adjoints to a unit test vector supported in $(-\infty,1-d]$. In each resulting word project after each reverse traversal onto the half-chain extended to the right by $w_{i-1}$. There are at most $Kn$ traversals, each of order at most $m_{i-1}$. By (G.22) and contractivity the total error is at most
$Kn\sqrt{m_{i-1}}n^{-\gamma_N A}$. The resulting vector has norm at most one and right endpoint at most $1-d+L_{i-1}\le-1$. Its pairing with $r_{i:K}$ therefore sees only $Q_2r_{i:K}$. Averaging and taking the supremum proves (G.66).

On $2+L_{i-1}\le d<2+L_i$, equations (G.64)--(G.66) bound the sum of the norms by
\[
 \begin{aligned}
 &C_{N,K}\frac{n^{7/2}\sqrt{\log n}}{m_i}n^{-(K-i+1)/2}
       +O_{N,K}(n^{-D_*+B_K+1})\\
 &\qquad\le C_{N,K} n^{-K/2-1/2-(i-1)/K}\sqrt{\log n}
       +O_{N,K}(n^{-D_*+B_K+1}),
 \end{aligned}
\]
using $\sqrt{L_i}\le C\sqrt{KA n\log n}\,m_i$ and (G.29). The first two positions cost at most $\sqrt2\|r\|_2$. For the infinite tail use intervals $[2+sL_K,2+(s+1)L_K)$, $s\ge1$. Peel off all groups with allowance $s w_K$ per traversal. Since $\Pi_0j_0=0$, the sum of these tail contributions is at most
\[
 C\sqrt{L_K}Kn\sqrt{m_K}\sum_{s\ge1} n^{-\gamma_N As}
 \le C_{N,K} n^{3/2+3B_K/2}\sqrt{\log n}\,
            \frac{n^{-\gamma_N A}}{1-n^{-\gamma_N A}}
 =o(n^{-K/2}).
\]
We have proved
\[
 \mathfrak N(r_{1:K})\le C_{N,K}n^{-K/2}.
 \tag{G.67}
\]
For $N=2$ the choice $A=O(K+1)$ and the explicit sums preserve the bound $(K+2)^{CK}$ on the constant under (G.60).

\subsubsection{Localizing the primitive in generator graph norm}

Define
\[
 b_{m,n}=\frac1n\sum_{\ell=1}^{n-1}\sum_{v=0}^{\ell-1}\mathcal T_m^v b_{m,0},
 \qquad C^{(0)}=0,\qquad C^{(i)}=\mathcal A_i C^{(i-1)}-b_{m_i,n}.
\]
By (G.26) and commutation with the generator, $\mathcal L b_{m_i,n}=\mathcal A_i j_0-j_0$, so
\[
 j_0-\mathcal L C^{(i)}=\mathcal A_i(j_0-\mathcal L C^{(i-1)}).
\]
Put $C_\infty=C^{(K)}$. Translation covariance and unitarity preserve $\mathfrak N$ under scattering. Equation (G.28) yields
\[
 j_0-\mathcal L C_\infty=r_{1:K},\qquad
 \mathfrak N(C_\infty)\le C_N n\sum_{i=1}^K m_i^2
        \le C_N K n^{K+10-2/K}.
 \tag{G.68}
\]

For a large integer $R$ take
\[
 n=\left\lfloor(R/100)^{1/(K+10)}\right\rfloor,\qquad
 M=\lfloor R/20\rfloor .
 \tag{G.69}
\]
Here $M$ denotes a spatial radius. Let $C^{[s]}=\mathbb E_{[-sM,sM]}C_\infty$ for integers $s\ge1$. By (G.29),
\[
 \frac{M}{(Kn+1)m_K^2}\ge\frac{c}{K+1}n^{2/K}.
\]
Each term of $C_\infty$ contains one auxiliary magnetization followed by at most $Kn$ forward traversals, with sum of absolute weights at most $Kn$. To approximate it, allow first the magnetization and then every traversal a left extension of $w_s=\lfloor sM/(Kn+1)\rfloor$ sites. At each stage project onto the enlarged supporting interval. The right endpoint stays at most zero. Equation (G.20) for the magnetization and the forward version of (G.22) for subsequent traversals bound the error per stage by $C_Nm_K^{3/2}e^{-\gamma_N w_s/m_K^2}$, since the entering norm is at most $C_Nm_K$. Summing these errors and using the best-approximation property of the final projection gives
\[
 \|C_\infty-C^{[s]}\|_2
 \le C_N(K+1)^2 n^2 m_K^{3/2}
       \exp\!\left(-\frac{c_N s}{K+1}n^{2/K}\right).
 \tag{G.70}
\]
In particular this estimate does not require commutation of conditional expectation with the generator.

Write $D_s=C^{[s+1]}-C^{[s]}$. These centered differences are supported on intervals of length at most $2(s+1)M+1$. Their sum is $C_\infty-C^{[1]}$ in $L^2$. By (G.5) and (G.70),
\[
 \begin{split}
 \sum_{s\ge1}\bigl(\mathfrak N(D_s)+\mathfrak N(\mathcal LD_s)\bigr)
 &\le C_N(K+1)^2 n^2 m_K^{3/2}(M+2)^{3/2}\\
 &\quad{}\times\sum_{s\ge1}(s+1)^{3/2}
      \exp\!\left(-\frac{c_Ns}{K+1}n^{2/K}\right)
 =O_{N,K,D}(n^{-D})
 \end{split}
 \tag{G.71}
\]
for every fixed $D$. Indeed $R<100(n+1)^{K+10}$, so the prefactor is polynomial in $n$ at fixed $K$. Since $\|v\|_2\le\mathfrak N(v)$, closedness identifies the derivative series with $\mathcal L(C_\infty-C^{[1]})$. Passing to the limit in every finite sum of translates gives the same bound on the two spatial norms of the tail and its derivative.

Apply this construction simultaneously to all components and put
\[
 \mathbf C_0=\mathbf C^{[1]},\qquad
 \mathbf E_0=\mathbf j_0-\mathcal L\mathbf C_0,\qquad
 \mathbf C_x=\theta_x\mathbf C_0,\quad \mathbf E_x=\theta_x\mathbf E_0 .
\]
In particular the error is defined anew after localization. A separate projection of $r_{1:K}$ could lose the boundary commutators. The operations preserve Hermiticity, centering and simultaneous $SU(N)$ covariance. We have the bondwise identity and estimates
\[
 \begin{gathered}
 \mathcal L\mathbf C_x=\mathbf j_x-\mathbf E_x,\qquad
 \operatorname{supp}C_x^a\subset[x-M,x+M],\quad
 \operatorname{supp}E_x^a\subset[x-M-1,x+M+1],\\
 \mathfrak N(C_0^a)\le C_{N,K}R,\qquad
 \mathfrak N(E_0^a)\le C_{N,K}R^{-\nu_K},\qquad
 \nu_K=\frac{K}{2(K+10)} .
 \end{gathered}
 \tag{G.72}
\]
Both radii are at most $R/10$ for large $R$. The estimates follow from (G.67), (G.68), (G.71) and $n\ge\tfrac12(R/100)^{1/(K+10)}$.

For $N=2$, (G.72) holds with constants at most $(K+2)^{CK}$ whenever (G.60) holds, increasing $C_0$ by an absolute amount if needed. Indeed the logarithm of the prefactor in (G.71) is at most $C(K+2)\log n$. Writing $y=n^{1/K}$, the exponential rate there is $c y^2/(K+1)$, which dominates $C(K+2)K\log y$ for all $y\ge(K+2)^{C_0}$. The shell sum is then bounded by twice a constant times its first exponential and (G.71) is at most $n^{-K}$. The integer rounding in (G.69) costs at most $100^{\nu_K}2^{K/2}$ in the error estimate.

\subsubsection{A quadratic charge with corrections at both endpoints}

For a finitely supported kernel on positive integers define the extensive expression
\[
 \mathcal B_g^a(\mathbf U,\mathbf V)=
 \sum_{x\in\mathbb Z}\sum_{r\ge1}g_r f^{abc} U_x^b V_{x+r}^c .
\]
Here the sum over $x$ denotes the class of the density at one base point. The kernels below always pair centered factors with disjoint supports. We first establish the estimate
\[
 \|\mathcal B_g^a(\mathbf U,\mathbf V)\|_{*,0}
 \le C_N\|g\|_{\ell^2}
             \max_b\mathfrak N(U_0^b)\max_c\mathfrak N(V_0^c)
 \tag{G.73}
\]
for centered densities of radii at most $R/10$ and $g$ supported in $[R,\infty)$. Fix two components and omit $f^{abc}$ temporarily. In the squared norm the four support intervals have centers $0,r,y,y+r'$. An isolated interval gives zero by the product trace and centering. No interval meets both members of the other pair, since this would force their distance to be at most $2R/5$. Crossed pairings would require $|y+r'|,|y-r|\le R/5$ and hence $r+r'\le2R/5$. Thus only parallel pairings survive, and their two groups factorize. With the Fourier convention following (G.4),
\[
 \begin{aligned}
 \|\mathcal B_g(U,V)\|_{*,0}^2
 &=\sum_{r,r',y}\bar g_r g_{r'}G_U(y)G_V(y+r'-r)\\
 &=\int_{-\pi}^{\pi}|\widehat g(p)|^2\widehat G_U(p)
                  \widehat G_V(-p)\frac{dp}{2\pi}.
 \end{aligned}
\]
Both spectral densities are nonnegative and bounded by the respective squared spatial norms. Parseval and the finite component sum prove (G.73).

Take the kernels
\[
 d_r=\frac{(R-|r-2R|)_+}{R^2},\qquad
 f_r=\sum_{u\ge r}d_u\quad(r\ge1),\qquad
 a_r=d_{r-1},\quad b_r=-d_r,\quad c_r=d_r-d_{r-1}.
 \tag{G.74}
\]
In $\mathcal B_a^a$ the subscript denotes the kernel and the superscript the fixed Lie algebra component. Summing the triangle gives $\sum_r d_r=f_1=1$. Its two slopes and the sums of squares of the integers from $1$ to $R$ give
\[
 a_{r+1}-a_r=b_{r-1}-b_r=c_r,\qquad
 \|a\|_2^2=\|b\|_2^2=\frac{2R^2+1}{3R^3}\le R^{-1},
 \qquad \|c\|_2^2=2R^{-3}.
 \tag{G.75}
\]
All three correction kernels are supported at distances at least $R$.

The contact at distance one is determined exactly by $P^2=I$. On two sites let $X_{12}^a=f^{abc}T_1^bT_2^c=j_{12}^a/2$. Then
\[
 \begin{aligned}
 f^{abc}(T_1^b j_{12}^c-j_{12}^b T_2^c)
 &=i[P,X_{12}^a]=\tfrac12[P,[P,T_1^a]]\\
 &=T_1^a-PT_1^aP=T_1^a-T_2^a .
 \end{aligned}
 \tag{G.76}
\]
The first equality uses the derivation rule with the order of factors displayed. This matrix identity includes all contributions of the symmetric invariant tensors that can occur at $N\ge3$.

Let $F_0^a=\mathcal B_f^a(\mathbf T,\mathbf T)$. Its derivative by (G.3) is
\[
 \sum_{x\in\mathbb Z}\sum_{r\ge1} f_r f^{abc}
 \bigl((j_{x-1}^b-j_x^b)T_{x+r}^c+
 T_x^b(j_{x+r-1}^c-j_{x+r}^c)\bigr).
\]
Shifting the base point of the first positive term gives coefficient $f_{r-1}-f_r=a_r$ for $j_x^bT_{x+r}^c$ at $r\ge2$, leaving $-f_1 j_x^bT_{x+1}^c$. The second difference gives $f_{r+1}-f_r=b_r$ for $T_x^b j_{x+r}^c$ at $r\ge1$, leaving $f_1 T_x^b j_x^c$. By (G.76) their combined contact is $\sum_x(T_x^a-T_{x+1}^a)=0$. Thus
\[
 \mathcal L F_0^a=\mathcal B_a^a(\mathbf j,\mathbf T)+
                         \mathcal B_b^a(\mathbf T,\mathbf j).
 \tag{G.77}
\]

Define the quadratic Yangian trial charge
\[
 Z_R^a=F_0^a-\mathcal B_a^a(\mathbf C,\mathbf T)
               -\mathcal B_b^a(\mathbf T,\mathbf C)
               +\mathcal B_c^a(\mathbf C,\mathbf C).
 \tag{G.78}
\]
Each product is Hermitian by support separation and reality of the coefficients. Omitting the component superscript, (G.72) and the two mixed differences (G.75) give
\[
 \begin{aligned}
 \mathcal L\mathcal B_a(\mathbf C,\mathbf T)
  &=\mathcal B_a(\mathbf j-\mathbf E,\mathbf T)+\mathcal B_c(\mathbf C,\mathbf j),\\
 \mathcal L\mathcal B_b(\mathbf T,\mathbf C)
  &=\mathcal B_b(\mathbf T,\mathbf j-\mathbf E)+\mathcal B_c(\mathbf j,\mathbf C),\\
 \mathcal L\mathcal B_c(\mathbf C,\mathbf C)
  &=\mathcal B_c(\mathbf j-\mathbf E,\mathbf C)+\mathcal B_c(\mathbf C,\mathbf j-\mathbf E).
 \end{aligned}
\]
There is no contact in these three shifts because the kernels vanish at short distances. Every uncorrected current cancels. The exact extensive identity is
\[
 \begin{aligned}
 \mathcal L Z_R^a
 &=\mathcal B_a^a(\mathbf E,\mathbf T)+\mathcal B_b^a(\mathbf T,\mathbf E)\\
 &\quad-\mathcal B_c^a(\mathbf C,\mathbf E)-\mathcal B_c^a(\mathbf E,\mathbf C).
 \end{aligned}
 \tag{G.79}
\]
Both (G.77) and (G.79) hold after translation summation, equivalently for densities modulo discrete total differences. They also hold as operator equalities on any periodic chain long enough to realize the indicated supports. The contact at a single base point is the generally nonzero difference in (G.76).

In $F_0^a$ only the distance-one term can pair with $J^a$. Each correction contains two centered factors so far apart that a current bond misses at least one of them. Hence
\[
 (J^a,Z_R^a)_{*,0}=(J^a,F_0^a)_{*,0}
       =2\sum_{bc}(f^{abc})^2(2N)^{-2}=\frac1{2N}.
 \tag{G.80}
\]
Likewise $\|F_0^a\|_{*,0}^2=(4N)^{-1}\sum_{r\ge1}f_r^2\le 3R/(4N)$, since only identical ordered pairs survive. By (G.72), (G.73) and (G.75),
\[
 \begin{aligned}
 \|Z_R^a\|_{*,0}
 &\le C_{N,K}(\sqrt R+R^{-1/2}R+R^{-3/2}R^2)
 \le C_{N,K}\sqrt R,\\
 \|\mathcal L Z_R^a\|_{*,0}
 &\le C_{N,K}(R^{-1/2}R^{-\nu_K}
                  +R^{-3/2}R R^{-\nu_K})
 \le C_{N,K}R^{-1/2-\nu_K}.
 \end{aligned}
 \tag{G.81}
\]
The derivative estimate uses the two endpoint corrections through (G.79).

\subsubsection{Matched logarithmic exponents}

Only local sums are needed in the extensive generator domain. For integer $n$ take $R=100 n^{K+10}$ in (G.69). Write $C=[C_0^a]$, $E=[E_0^a]$, $J=J^a$. Then
\[
 J=\mathcal LC+E,\qquad
 \|C\|_{*,0}\le C_{N,K}n^{K+10},\qquad
 \|E\|_{*,0}\le C_{N,K}n^{-K/2}.
\]
The spectral multipliers $\eta/(\eta^2+\omega^2)$ and $\eta\omega^2/(\eta^2+\omega^2)$ are bounded by $\eta^{-1}$ and $\eta$, respectively. Applying the triangle inequality to the square root of the first multiplier gives
\[
 D(\eta)\le C_{N,K}\bigl(\eta^{-1}n^{-K}+\eta n^{2K+20}\bigr).
 \tag{G.82}
\]
Similarly $\overline J(t)=Q_t^a/t=\overline E(t)+(C(t)-C)/t$ gives
\[
 \|\overline J(t)\|_{*,0}
 \le C_{N,K}(n^{-K/2}+n^{K+10}/t).
 \tag{G.83}
\]
Choosing $n$ within a factor two of $\eta^{-2/(3K+20)}$ or $t^{2/(3K+20)}$, respectively, gives
\[
 D(\eta)\le C_{N,K}\eta^{-p_K},\qquad
 \|\overline J(t)\|_{*,0}\le C_{N,K}t^{-\beta_K},\quad
 \beta_K=\frac{K}{3K+20},\qquad p_K=\frac{K+20}{3K+20}=1-2\beta_K .
 \tag{G.84}
\]

For the other direction use spectral Cauchy--Schwarz with reciprocal weights. Equations (G.80) and (G.81) give
\[
 \begin{aligned}
 \frac1{4N^2}&\le D(\eta)
    \bigl(\eta\|Z_R^a\|_{*,0}^2+\eta^{-1}\|\mathcal L Z_R^a\|_{*,0}^2\bigr)\\
 &\le C_{N,K}D(\eta)\bigl(\eta R+\eta^{-1}R^{-1-2\nu_K}\bigr).
 \end{aligned}
\]
Taking $R=\lceil\eta^{-1/(1+\nu_K)}\rceil$ gives
\[
 D(\eta)\ge c_{N,K}\eta^{-\nu_K/(1+\nu_K)}
            =c_{N,K}\eta^{-\beta_K}.
 \tag{G.85}
\]
This proves (G.1) for integer $K$. For any real $K\ge2$ apply the bound at $\lceil K\rceil$, since $\beta_K$ increases and $p_K$ decreases. At each fixed $N$ first let $\eta\downarrow0$ with $K$ fixed, then let $K\to\infty$. Both exponents tend to $1/3$.

\subsubsection{Pointwise displacement and the XXX envelopes}

Write $S_x(t)=\tau(T_x^a(t)T_0^a)$ and $C_x(t)=\tau(j_x^a(t)j_0^a)$ in this paragraph. Moving one time derivative to the second argument with a minus sign and using (G.3) twice gives
\[
 S_x''(t)=C_{x-1}(t)-2C_x(t)+C_{x+1}(t).
\]
The local approximation estimate of Appendix~G.1 and the product trace give an exponential spatial tail on compact time intervals, also for the two derivatives. Thus $\sum_x x^2 S_x''(t)=2\sum_x C_x(t)$. The initial second moment vanishes, as does its first derivative by centering of the unused factor of each current bond. Integration shows
\[
 \begin{aligned}
 \chi_0^{-1}\sum_x x^2 S_x(t)
 &=\frac2{\chi_0}\int_0^t(t-s)(J^a(s),J^a)_{*,0}\,ds\\
 &=\frac1{\chi_0}\int_{\mathbb R}
       \frac{4\sin^2(\omega t/2)}{\omega^2}\,d\mu(\omega)
 =\chi_0^{-1}\|Q_t^a\|_{*,0}^2=\Sigma^2_{0,SU(N)}(t).
 \end{aligned}
 \tag{G.86}
\]
At zero frequency the kernel has value $t^2$.

To obtain a lower bound for every large time, set
$F(r)=\mu([-r,r])$ and $B(r)=\int_{|\omega|>r}\omega^{-2}\,d\mu(\omega)$. Positivity and (G.84)--(G.85) yield for small $\eta,r$
\[
 F(r)\ge c_{N,K}\eta^{1-\beta_K}-\eta^2 B(r),\qquad
 B(r)\le 2D(r)/r\le 2C_{N,K}r^{-1-p_K}.
\]
Take $\eta=\delta\,r^{(1+p_K)/(1+\beta_K)}$ with $\delta\in(0,1]$ so small that
$2C_{N,K}\delta^{1+\beta_K}\le c_{N,K}/2$. Then
\[
 F(r)\ge c'_{N,K}r^{q_K},\qquad
 q_K=\frac{(1+p_K)(1-\beta_K)}{1+\beta_K}.
 \tag{G.87}
\]
This choice has $\eta\le r$. Conversely, on $|\omega|\le r$ the kernel in (G.7) at $\eta=r$ is at least $1/(2r)$. Thus (G.84) gives
\[
 F(r)\le 2rD(r)\le 2C_{N,K}r^{1-p_K}=2C_{N,K}r^{2\beta_K}.
\]
Together with (G.87) this yields $F(r)=r^{2/3+o(1)}$ by taking $r\downarrow0$ at fixed $K$ and then $K\to\infty$, since $2\beta_K,q_K\to2/3$. In particular the Drude weight $\mu(\{0\})$ vanishes.

The kernel in (G.86) is at least $4t^2/\pi^2$ on $|\omega|\le1/t$, avoiding all its nonzero roots. Together with (G.83)--(G.84) we obtain
\[
 c_{N,K}t^{2-q_K}\le\Sigma^2_{0,SU(N)}(t)
             \le C_{N,K}t^{2-2\beta_K}.
 \tag{G.88}
\]
As $K\to\infty$, $q_K\to2/3$ and $\beta_K\to1/3$. The logarithmic limit is therefore $4/3$, which proves (G.2) under the definition $\Sigma^2(t)=t^{2/z_{\rm MSD}+o(1)}$.

Finally consider $N=2$. Write $L_\eta=\log(1/\eta)$ and $L_t=\log t$, and let $L$ denote $L_\eta$ (for (G.84)--(G.85)) or $L_t$ (for (G.88), with $r=1/t$ in (G.87)) in the large-$L$ regime (specifically $L\ge L_0$ sufficiently large that $K=\lfloor c\sqrt{L/\log L}\rfloor\ge2$ below). The constants and reciprocal lower constants in (G.84), (G.85) and (G.88) can all be bounded by $(K+2)^{CK}$ when
\[
 L\ge C' K^2\log(K+2).
 \tag{G.89}
\]
Indeed the uniform estimate after (G.72) is used only a fixed number of times in (G.73)--(G.85), and the rounding in (G.82)--(G.84) costs at most $2^{C(K+10)}$. For (G.85) the value of $n$ in (G.69) is at least $\tfrac12\,100^{-1/(K+10)}\exp(2L/(3K+20))$, since $(1+\nu_K)(K+10)=(3K+20)/2$. The same lower bound up to an absolute factor holds in (G.84). Thus (G.89) with sufficiently large $C'$ ensures (G.60) throughout. In (G.87) one may choose $\delta=\min(1,(c_{N,K}/(4C_{N,K}))^{1/(1+\beta_K)})$, whose reciprocal has the same bound, and $\eta\le r$ preserves the threshold.

Choose $K=\lfloor c\sqrt{L/\log L}\rfloor$ with a sufficiently small absolute $c>0$. The four exponent deviations $|\beta_K-1/3|$, $|p_K-1/3|$, $|q_K-2/3|$, $|2\beta_K-2/3|$ are $O(1/K)$. The logarithmic error in either observable is thus at most $C(L/K+K\log(K+2))\le C'\sqrt{L\log L}$. Rescaling by (G.8) proves the two XXX estimates
\[
 \begin{aligned}
 \left|\log\bigl(\eta^{1/3}D^{\rm raw}_{0,1}(\eta)\bigr)\right|
    &\le C\sqrt{L_\eta\log L_\eta},& L_\eta&=\log(1/\eta),\\
 \left|\log\bigl(t^{-4/3}\Sigma^2_{0,1}(t)\bigr)\right|
    &\le C\sqrt{L_t\log L_t},& L_t&=\log t .
 \end{aligned}
 \tag{G.90}
\]
The bound (G.90) uses the uniform estimate (G.60) for $N=2$. The exponent statement for every fixed $N$ requires only the fixed-order estimates and the two-sided Haar cancellation.

\section{Exact KPZ Superdiffusion for Higher-Spin Babujian--Takhtajan Chains and Integrable Trotterized Quantum Circuits}
\label{app:bt-circuit}

\textbf{Theorem~H.1.} At infinite temperature and zero field the dynamical exponent defined by the mean-square displacement is \(3/2\) for every fixed Babujian--Takhtajan spin \(S\in\frac12\mathbb N_{>0}\) and every fixed real circuit parameter \(0<|\tau|<\infty\). In the thermodynamic limit, with the physical site as unit of length,
\[
\begin{array}{lll}
 D_{0,S}^{\rm raw}(\eta)=\eta^{-1/3+o(1)},&
 \Sigma_{0,S}^2(t)=t^{4/3+o(1)},&t\in\mathbb R_+,\\
 D_\tau^{\rm raw}(\eta)=\eta^{-1/3+o(1)},&
 \Sigma_\tau^2(t)=t^{4/3+o(1)},&t\in\mathbb N .
\end{array}
\tag{H.1}
\]
The limits are \(\eta\downarrow0\) and \(t\to\infty\). The time estimates hold at every sufficiently large time. Theorem~H.1 proves items 2 and 3 of Theorem~\ref{thm:superuniv}. In both families the Drude weight vanishes and the current spectral mass near zero has exponent \(2/3\).

\subsection{Higher-spin Babujian--Takhtajan integrable \(SU(2)\) chains}

\subsubsection{The interaction and the two Hilbert spaces}

Write \(V_u\) for the spin-\(u\) representation, \(c_u=u(u+1)\), \(q_u=u+\tfrac12\), and \(P_J\) for the projection onto total spin \(J\) in a physical pair. With \(H_J^{\rm harm}=\sum_{k=1}^J k^{-1}\), put
\[
 h^{(S)}=\sum_{J=0}^{2S}\psi(J+1)P_J,\qquad
 \psi(J+1)=H_J^{\rm harm}-\gamma,\qquad
 H_S=\sum_x h^{(S)}_{x,x+1},\qquad
 \mathcal L_S A=i[H_S,A].
\]
Here \(\gamma\) is Euler's constant. Write \(\Omega=\mathbf S_1\cdot\mathbf S_2\). Up to an additive scalar the bond is \(\Omega\) for \(S=1/2\) and \((\Omega-\Omega^2)/4\) for \(S=1\), by the eigenvalues \((J(J+1)-2c_S)/2\) of \(\Omega\). Define
\[
 \mathbf j_x^{(S)}=-i[h^{(S)}_{x,x+1},\mathbf S_x],\qquad
 \mathcal L_S\mathbf S_x=\mathbf j_{x-1}^{(S)}-\mathbf j_x^{(S)},\qquad
 J^{(S),z}=\sum_x j_x^{(S),z}.
\tag{H.2}
\]
Bond spin conservation gives the continuity equation. Both one-site partial traces of the current vanish by cyclicity on the commuted site, using \([h,\mathbf S_1]=-[h,\mathbf S_2]\). For \(S=1/2\), \(S_x^\alpha=\sigma_x^\alpha/2\), \(h_x=\mathbf S_x\cdot\mathbf S_{x+1}\) after dropping the scalar, and the dynamics is the \(\Delta=1\) member of the XXZ family, with
\[
 h_x^\Delta=S_x^xS_{x+1}^x+S_x^yS_{x+1}^y+\Delta S_x^zS_{x+1}^z,\qquad
 \mathcal L_\Delta A=i[\textstyle\sum_x h_x^\Delta,A].
\]
Throughout Appendix~H.1 the subscript \(S\) on \(H_S\), \(\mathcal L_S\), \(D_{0,S}^{\rm raw}\) and \(\Sigma_{0,S}^2\) labels the physical spin of the Babujian--Takhtajan chain (distinct from the spin-\(1/2\) XXZ anisotropy subscript \(\Delta\) in Secs.~\ref{sec:setup}, \ref{sec:xxz}, and Appendix~\ref{app:xxz}; for instance, \(S=1\) has local dimension \(3\) and \(\chi_1=2/3\)). In the spin-\(1/2\) anisotropy notation \(H_\Delta=\sum_x h_x^\Delta\) and \(\mathcal L=\mathcal L_{\Delta=1}\). At the isotropic point \(\mathbf j_x=\mathbf S_x\times\mathbf S_{x+1}\). The longitudinal interaction commutes with \(S_x^z\), so for every \(\Delta\),
\[
 j_x^z=S_x^xS_{x+1}^y-S_x^yS_{x+1}^x,\qquad
 \mathcal L_\Delta S_x^z=j_{x-1}^z-j_x^z .
\]
Distinct bonds are orthogonal and the two orthogonal products each have squared norm \(1/16\), giving \(\|J^z\|_{*,0}^2=1/8\).

Let \(\operatorname{tr}_0\) denote the normalized product trace, \(\operatorname{tr}_u\) a normalized partial trace over \(V_u\), and \((A,B)_2=\operatorname{tr}_0(A^\dagger B)\). We use trace \(L^2\) and a second Hilbert space of extensive observables. Let \(p=1\) here and \(p=2\) in Appendix~H.2. Centered densities satisfy \(v_{x+p}=\theta_p v_x\), with \(\theta\) spatial translation. For \(V=\sum_x v_x\), \(W=\sum_x w_x\) the per-site inner product is
\[
 (V,W)_{*,0}=\frac1p\sum_{a=0}^{p-1}\sum_{y\in\mathbb Z}(v_a,w_y)_2 .
\tag{H.3}
\]
For local densities it is the limit of the inner product of interval sums divided by the interval length. We quotient by null vectors and complete. In particular a telescoping spatial difference represents zero. Write \(\|\cdot\|_*=\|\cdot\|_{*,0}\). For one residue class define
\[
 \mathfrak N_p(v)=\sup_{0\ne a\in c_{00}(\mathbb Z)}
 \frac{\|\sum_m a_m\theta_{pm}v\|_2}{\|a\|_{\ell^2}},\qquad
 \mathfrak N=\mathfrak N_1 .
\tag{H.4}
\]
Throughout Appendix~H we use the Fourier convention \(\widehat f(k)=\sum_{r\in\mathbb Z}f_r e^{-ikr}\). In (H.4), \(c_{00}\) denotes finitely supported sequences. A finite bound extends the synthesis map to all of \(\ell^2\) by density. The square of (H.4) is the supremum of the Fourier transform of the translation covariances when these are summable, by Parseval and normalized plane waves on growing intervals. Thus \(\|V\|_*\le p^{-1/2}\sum_{a=0}^{p-1}\mathfrak N_p(v_a)\). A centered density on \(l\) consecutive sites has \(\mathfrak N_p(v)\le\sqrt{2l-1}\|v\|_2\) by disjointness. Only \(l+1\) bonds enter its commutator, whence
\[
 \mathfrak N_p(\mathcal L_S v)\le C(S)(l+2)^{3/2}\|v\|_2 .
\tag{H.5}
\]
Constants may depend on the fixed physical spin or the fixed circuit parameter.

The Lieb--Robinson bound for bounded finite-range interactions \cite{LiebRobinson1972} gives approximation of a time-evolved local density by its conditional expectation in the radius-\(m\) enlargement of its support with error \(C_v e^{v_0|t|-c m}\) in operator norm. This form follows by averaging over unitaries outside the enlargement and summing the commutator bound over exterior sites. Successive differences and (H.5) give convergence also in the extensive norm, locally uniformly in time. Trace invariance, translation covariance and (H.3) give isometry with inverse at time \(-t\). Strong continuity follows first on local densities and then by density. Integrating the local equation of motion identifies the generators there. Local vectors form a core in both spaces. Indeed the orbit of a local vector belongs to the graph closure of the local restriction by the same exponential approximation and (H.5), since the convergent commutator series represents the derivative by closedness. The span of these orbits is a core, as integrating them against \(e^{-t}\) on \(t\ge0\) gives the resolvent at \(1\) on a dense set, with graph convergence of the Riemann sums. We write \(\mathcal L_S\) also for the closed skew-adjoint generator.

The susceptibility is \(\chi_S=\operatorname{tr}_0((S_0^z)^2)=c_S/3\). With \(J=J^{(S),z}\), let \(\mu\) be its spectral measure for \(-i\mathcal L_S\). At inverse temperature zero the Kubo--Mori--Bogoliubov inner product is (H.3). The current autocorrelation is real and even by traciality and stationarity. Consequently
\[
\begin{aligned}
 D_{0,S}^{\rm raw}(\eta)
 &=\int_0^\infty e^{-\eta t}(e^{t\mathcal L_S}J,J)_{*,0}\,dt
 =\int_{\mathbb R}\frac{\eta}{\eta^2+\omega^2}\,d\mu(\omega),\\
 Q_t^z&=\int_0^t e^{u\mathcal L_S}J\,du,\qquad
 \Sigma_{0,S}^2(t)=\chi_S^{-1}\|Q_t^z\|_*^2 .
\end{aligned}
\tag{H.6}
\]
In particular \(\chi_0=1/4\) and \(\mathscr D(\eta)=4D^{\rm raw}(\eta)\) for the spin-\(1/2\) XXX chain. We verify the spatial second-moment formula below.

For the doubled bond \(\widetilde h^{(S)}=2\sum_{J=0}^{2S}H_J^{\rm harm}P_J=2h^{(S)}+2\gamma I\), both the generator and the current double. A change of time variable in (H.6) gives
\[
 \widetilde D_{0,S}^{\rm raw}(\eta)=2D_{0,S}^{\rm raw}(\eta/2),\qquad
 \widetilde\Sigma_{0,S}^2(t)=\Sigma_{0,S}^2(2t).
\]

\subsubsection{Rational scattering and the exchange relations}

Let \(\Pi_L\) be the coupled-spin projections on \(V_s\otimes V_u\). The fused rational matrix and its zero-parameter value are
\[
 R_{s,u}(v)=\sum_{L=|s-u|}^{s+u}
 \left(\prod_{k=L+1}^{s+u}\frac{iv-k}{iv+k}\right)\Pi_L,\qquad
 F_{s,u}=\mathscr R_{s,u}=R_{s,u}(0)=\sum_L(-1)^{s+u-L}\Pi_L .
\tag{H.7}
\]
The products proceed in unit steps. For real \(v\), \(R(v)^\dagger=R(-v)=R(v)^{-1}\). Thus \(F_{s,u}\) is a self-adjoint involution. For auxiliary spin \(\mathbf T\) and physical spin \(1/2\),
\[
 R_{s,1/2}(v)=\frac{\frac12 I+\boldsymbol\sigma\cdot\mathbf T+ivI}{q_s+iv},
 \qquad F_{s,x}=\frac{\frac12 I+\boldsymbol\sigma_x\cdot\mathbf T}{q_s}.
\]

Use a two-dimensional probe and
\(L_a=\tfrac12+i(w-v_a)+\boldsymbol\sigma\cdot\mathbf T_a\).
The scalar part of \(L_aL_b\) is symmetric in the two factors. Its vector part is
\[
 (\tfrac12+i(w-v_b))\mathbf T_a+
 (\tfrac12+i(w-v_a))\mathbf T_b+i\mathbf T_a\times\mathbf T_b .
\]
For \(\mathbf D=\mathbf T_a-\mathbf T_b\) one has
\([\,\mathbf T_a\cdot\mathbf T_b,\mathbf D\,]=2i\mathbf T_a\times\mathbf T_b\).
A vector connects only equal or adjacent total spins. On diagonal blocks the commutator vanishes. On adjacent blocks the equation \(L_aL_b R_{ab}=R_{ab}L_bL_a\) reduces to
\((iv+L)r_{L-1}=(iv-L)r_L\), \(v=v_a-v_b\), which (H.7) satisfies.

Two sequences of three exchanges reverse \(L_1L_2L_3\). The quotient of the intertwiners commutes with all probe entries of the product for every \(w\). Generically these entries generate the full matrix algebra. Indeed take \(v_j=t a_j\) with distinct \(a_j\), set \(w=v_j\), and divide out the leading scalar factors of the other two matrices. The limiting entries as \(t\to\infty\) generate each local matrix algebra by the spectral projections of \(T^z\) and the ladder operators. Finitely many words giving a basis in the limit have nonzero determinant for generic finite parameters. The quotient is therefore scalar and fixes the highest-weight product vector. Rational continuation proves
\[
 R_{12}(v_1-v_2)R_{13}(v_1-v_3)R_{23}(v_2-v_3)
 =R_{23}(v_2-v_3)R_{13}(v_1-v_3)R_{12}(v_1-v_2).
\tag{H.8}
\]
Two auxiliary lines of spectral parameter zero exchange by \(\mathscr R_{s,u}\) even when the physical parameters vary by site.

For \(F_x=F_{s,S}\) acting at \(x\), set
\[
 d=-\sum_L\left(\sum_{k=L+1}^{s+S} k^{-1}\right)\Pi_L,\qquad
 G_{[a,b]}=F_b\cdots F_a .
\]
Writing \(\check R=P R_{S,S}\) with \(P\) the swap, one has \(\check R(0)=I\), \(\tfrac12\check R'(0)=i(h^{(S)}-\psi(2S+1)I)\), and \(\tfrac12 R'_{s,S}(0)=iF_{s,S}d\). Differentiate
\(\check R_{12}(v)R_{2s}(v)F_1=F_2 R_{1s}(v)\check R_{12}(v)\)
at zero. The result and its telescoping sum are
\[
 [h_{12}^{(S)},F_2F_1]=F_2F_1d_1-d_2F_2F_1,\qquad
 (H_{[a,b]}+d_b)G_{[a,b]}=G_{[a,b]}(H_{[a,b]}+d_a).
\tag{H.9}
\]
Use open intervals and let \(a\le x<b\), \(M_x=\sum_{y=a}^x S_y^z\),
\(K_x=G_{[a,x]}^\dagger T^zG_{[a,x]}\). Vertex spin conservation gives
\(G^\dagger M_xG=M_x+T^z-K_x\).
Since \([d_b,M_x]=[d_a,M_x+T^z]=0\) and \(i[H_{[a,b]},M_x]=-j_x^{(S),z}\), (H.9) gives the exact cut identity
\[
 i[H_{[a,b]}+d_a,K_x]=G^\dagger j_x^{(S),z}G-j_x^{(S),z}.
\tag{H.10}
\]

\subsubsection{The general-\(S\) auxiliary-rank Lyapunov absorption theorem}

Decompose \(\operatorname{End}(V_s)=\bigoplus_{\ell=0}^{2s}\mathcal H_\ell\) under conjugation, with orthogonal projections \(P_\ell^{\rm aux}\). A fresh physical identity gives the isometry \(\Gamma X=F(I\otimes X)F\), \(F=F_{s,S}\). The operator \(\Gamma^\dagger P_k^{\rm aux}\Gamma\) is scalar on each \(\mathcal H_\ell\) by covariance and multiplicity one. Hence squared masses evolve exactly by the Markov matrix
\[
 p_{\ell k}=\|P_k^{\rm aux}\Gamma X\|_2^2,\qquad X\in\mathcal H_\ell,\quad\|X\|_2=1 .
\]
This assertion survives tensoring by any spectator space. Rank zero is absorbing. The physical operator ranks \(0,\ldots,2S\) allow jumps \(|k-\ell|\le2S\), including jumps larger than one.

\textbf{Theorem~H.2.} For every fixed \(S\) there exists \(\epsilon_S>0\), independent of \(s\) and \(\ell\), such that for \(f(\ell)=\sqrt{\ell(\ell+1)}\)
\[
 \mathbb E_\ell f(k)\le(1-2\epsilon_S/q_s^2)f(\ell),\qquad
 \|P_{>0}^{\rm aux}X_m\|_2\le C(S)\sqrt{s}\,e^{-\epsilon_S m/q_s^2}\|X_0\|_2 .
\tag{H.11}
\]
Here \(X_m\) results from \(m\) fresh sites in either direction. For bounded initial ranks the prefactor can be replaced by a constant depending only on the bound and \(S\).

\textbf{Proof.} Put \(x=\ell(\ell+1)\), \(x'=k(k+1)\), \(c=c_s\), \(C=c_S\), \(\delta=c-C\), \(\mathbf M=\mathbf T+\mathbf S\), \(A=\mathbf M^2\). For \(s=S\), \(F=P\) by exchange parity, so every input reaches rank zero in one step. Otherwise \(A>0\). Set \(V=\delta A^{-1}\). We claim
\[
 FT_aF=S_a+VM_a,\qquad \operatorname{tr}_S V^2=I,\qquad
 \mathbb E_\ell x'=x\left(1-\tfrac12\|[V,X]\|_2^2\right).
\tag{H.12}
\]
Conjugation by \(F\) preserves the diagonal blocks of \(T_a\) and negates the adjacent blocks. On spin \(L\), \(\Pi_LT_a\Pi_L=(a_L+\delta)M_a\Pi_L/(2a_L)\) with \(a_L=L(L+1)\), by vector multiplicity one and \(\mathbf T\cdot\mathbf M=(A+\delta)/2\). Twice the diagonal part minus \(T_a\) gives the first identity. The partial trace in the second is scalar, and its normalized trace is
\[
 \frac{\delta^2}{(2s+1)(2S+1)}
 \sum_{L=|s-S|}^{s+S}\big(L^{-2}-(L+1)^{-2}\big)=1.
\]
Suppress the physical identity on \(X\). The outgoing Casimir expectation is \(\sum_a\|[FT_aF,X]\|_2^2=\sum_a\|[VM_a,X]\|_2^2\). Each block \(X_{LM}=\Pi_LX\Pi_M\) has total adjoint Casimir \(x\) if nonzero. With \(v_L=\delta/a_L\), its contribution divided by \(\|X_{LM}\|_2^2\) is
\[
 v_L^2a_L+v_M^2a_M-v_Lv_M(a_L+a_M-x)=v_Lv_M x .
\]
Summing gives \(x\operatorname{tr}_0(X^\dagger VXV)\), which proves (H.12) by the second identity.

Write \(a_-=a_{|s-S|}\), \(a_+=a_{s+S}\). Since
\([V,X]=-\delta A^{-1}[A,X]A^{-1}\) and
\(\|[A,X]\|_2^2=4\|\sum_a S_a[T_a,X]\|_2^2=4\chi_S x\), we have, for \(x>0\),
\[
 \frac{2\chi_S\delta^2 x}{a_+^4}\le
 1-\frac{\mathbb E_\ell x'}x
 \le\frac{2\chi_S\delta^2 x}{a_-^4}.
\tag{H.13}
\]
This gives strict contraction for every unequal pair, and for \(s\) large and \(\ell\ge s\) Jensen's inequality gives (H.11) with a rate bounded below by a positive multiple of \(q_s^{-2}\).

For smaller ranks we need a second moment. Put \(D_a=FT_aF-T_a=S_a-FS_aF\), \(d_s=\sum_a\|D_a\|_2^2\). Covariance and expansion of the square give \(\operatorname{tr}_S D_a=-d_s T_a/(2c)\). Taking the scalar product of the first identity of (H.12) with \(\mathbf T\) yields
\[
 d_s=c+C-\delta^2\operatorname{tr}_0(A^{-1})=8\chi_S+O_S(s^{-1}).
\tag{H.14}
\]
Indeed \(A=c+C+2\mathbf T\cdot\mathbf S\). Expanding the inverse through the square of \((C+2\mathbf T\cdot\mathbf S)/c=O_S(s^{-1})\), using \(\operatorname{tr}_0(\mathbf T\cdot\mathbf S)=0\) and \(\operatorname{tr}_0((\mathbf T\cdot\mathbf S)^2)=c\chi_S\), gives \(c\operatorname{tr}_0(A^{-1})=1+\chi_S/c+O_S(s^{-3})\). On expanding \(\sum_a\|[T_a+D_a,X]\|_2^2\), (H.12) now gives
\[
 \sum_a\|[D_a,X]\|_2^2
 =x\left(\frac{d_s}{c}-\tfrac12\|[V,X]\|_2^2\right).
\]
For \(1\le\ell\le s\), (H.13) bounds the subtracted term by \(2\chi_S(1+O_S(s^{-1}))/c\). Since
\(\|[D_a,X]\|_2\le2\|S_a\|_{\rm op}\|[F,X]\|_2\), we obtain
\(\|[F,X]\|_2^2\ge b(S)x/q_s^2\) for large \(s\), with \(b(S)>0\).

Use the highest weight \(X=T_+^\ell/\|T_+^\ell\|_2\) and put
\[
 W=\frac{(T_++S_+)^\ell-T_+^\ell}{\|T_+^\ell\|_2}.
\]
All auxiliary ranks of \(W\) are below \(\ell\). The joint conjugation fixes \(X+W\), so
\((\Gamma X,W)_2=1-(\Gamma X,X)_2=\tfrac12\|[F,X]\|_2^2\).
The ladder matrix elements give
\[
 \|T_+^\ell\|_2^2=\frac{(\ell!)^2}{2s+1}\binom{2s+\ell+1}{2\ell+1},
 \qquad
 \frac{\|T_+^{\ell-1}\|_2^2}{\|T_+^\ell\|_2^2}
 =\frac{2\ell(2\ell+1)}{\ell^2(2s+\ell+1)(2s-\ell+1)} .
\]
The first formula sums \(\binom{r}{\ell}\binom{2s-r+\ell}{\ell}\) over \(r=\ell,\ldots,2s\) by binomial convolution. The ratio is \(O(s^{-2})\) for \(\ell\le s\). The binomial expansion stops at \(S_+^{2S}\), hence \(\|W\|_2\le C(S)\ell/s\). Projection onto the lower ranks and Cauchy--Schwarz imply
\[
 \Pr_\ell(k<\ell)\ge b_1(S)x/q_s^2,\qquad
 \mathbb E_\ell(x'-x)^2\ge b_2(S)x^2/q_s^2,
\tag{H.15}
\]
since a downward jump decreases the Casimir by at least \(2\ell\).

For \(y=x'/x\le(1+2S)^2\) use the exact formula
\[
 \sqrt y=1+(y-1)/2-\frac{(y-1)^2}{2(1+\sqrt y)^2}.
\]
The first-order drift is nonpositive by (H.12). The second-order term and (H.15) prove the required uniform low-rank bound for large \(s\). To specify the uniform rate, let \(s_0(S)\) be a threshold for the two large-\(s\) bounds and let \(\epsilon_\infty>0\) be a common admissible half-rate there. Take
\[
 \epsilon_S=\min\left\{\epsilon_\infty,\quad
 \min_{\substack{1/2\le s<s_0(S)\\1\le\ell\le2s}}
 \frac{q_s^2}{2}\left(1-\frac{\mathbb E_\ell f(k)}{f(\ell)}\right)\right\}.
\]
Each entry is strictly positive by (H.13) and Jensen, or by the swap for \(s=S\). This proves the one-step inequality for all spins. Iteration bounds the surviving mass from rank \(\ell\) by \(f(\ell)e^{-2\epsilon_S m/q_s^2}/\sqrt2\). Taking square roots proves (H.11). \(\square\)

There is a distinction between the exponential scale and the distance required for a fixed error uniformly over initial ranks. For large \(s\), \(F\) is a polynomial of degree at most \(2S\) in \(\mathbf T\cdot\mathbf S/\sqrt c\) with uniformly bounded coefficients. Indeed its interpolation nodes, at \(L=s+m\), \(-S\le m\le S\), are \(m+O_S(s^{-1})\). Thus \(\Pr_\ell(k\ne\ell)\le\|[F,X]\|_2^2\le C(S)x/q_s^2\) by the product rule and \(\sum_a\|[T_a,X]\|_2^2=x\). The bounded jumps give \(\mathbb E_\ell(x'-x)^2\le C(S)x^2/q_s^2\), and (H.13) gives \(x-\mathbb E_\ell x'\le C(S)x/q_s^2\). Expanding \(g(x)=(1+x)^{-1}\) to first order with remainder \((x'-x)^2/((1+x)^2(1+x'))\), using \(1+x'\asymp_S1+x\), yields \(\mathbb E_\ell g(x')\le(1+C(S)/q_s^2)g(x)\). Therefore
\[
 \Pr_{2s}(\ell_m=0)\le e^{C(S)m/q_s^2}/(1+2s(2s+1)).
\]
Together with (H.11) this gives worst-case fixed-accuracy length \(\Theta_S(s^2\log s)\). We retain the factor \(\sqrt s\) in all unrestricted estimates.

\subsubsection{Infinite rows and the cost of a primitive}

For \(O\) local, \(b\) at or beyond its right endpoint, set
\[
 \mathcal T_s O=\lim_{a\to-\infty}\operatorname{tr}_s(G_{[a,b]}^\dagger O G_{[a,b]}),
 \qquad b_{s,x}^z=\lim_{a\to-\infty}\operatorname{tr}_s K_x .
\]
The same construction will apply to site-dependent unitary vertices with (H.11) in both directions. After crossing the support, the remaining sites are fresh. The rank-zero part is unchanged by extending the row, while the complementary part has the bound (H.11). This proves the Cauchy criterion even before partial trace, with limit the physical operator tensored with the auxiliary identity. In particular there is no loss of \(L^2\) norm. The conjugation \(G O G^\dagger\) gives an isometric limit by extension to the right. Its finite partial-trace channels are adjoints of the forward channels, hence the two limits are adjoints and inverses. Multiplication on bounded inputs passes to the limit by uniform operator bounds for conjugations and \(L^2\) convergence. More explicitly, the uniformly bounded limits belong to the tracial von Neumann algebra by weak compactness, and conditional expectation onto finite intervals approximates every bounded input in \(L^2\) without increasing its operator norm. This gives trace-preserving automorphisms. Only trace convergence is needed here.

The sitewise exchange (H.8) implies
\(G_s G_u=\mathscr R_{s,u}G_uG_s\mathscr R_{s,u}^\dagger\)
on the same interval, by commuting vertices on disjoint spaces. Taking the two auxiliary traces in the conjugation and then passing to the strong limit gives \([\mathcal T_s,\mathcal T_u]=0\). Each row commutes with \(\theta_p\) for a period-\(p\) array, so it preserves (H.4). Its image of a local vector has exponentially summable local differences, hence it preserves (H.3) by the interval-sum definition and extends unitarily there too.

For a local \(O\) supported strictly inside \([a,b]\), (H.9) gives
\[
 i[H_{[a,b]}+d_a,G^\dagger O G]=G^\dagger i[H_{[a,b]},O]G
\]
because \(d_b\) commutes with \(O\). For the left endpoint subtract the row stopped one site before reaching \(a\), projected onto auxiliary rank zero. This approximation commutes with \(d_a\) and with the exterior bond at \(a-1\), and its error decays exponentially by (H.11). The identical subtraction works in (H.10). The right exterior bond commutes once \(b\) is sufficiently far right. Equation (H.5) and the summable local differences justify the generator limits in both spaces. The core property and closedness extend commutation from local vectors to the generator domain. Thus
\[
 [\mathcal L_S,\mathcal T_s]=0,\qquad
 \mathcal L_S b_{s,x}^z=\mathcal T_s j_x^{(S),z}-j_x^{(S),z} .
\tag{H.16}
\]
In particular the identity holds at the specified cut before spatial summation.

The physical partial trace on auxiliary vectors has eigenvalue
\(\alpha=1-d_s/(2c_s)=1-4\chi_S/c_s+O_S(s^{-3})\).
Here \(|\alpha|<1\), since equality would leave the rank-one norm intact on all fresh sites, contradicting (H.11). In the joint trace of two cuts the common left conjugation cancels. Tracing the intervening sites in order, then using the untraced limit, gives
\[
 \operatorname{tr}_0(b_{s,0}^zb_{s,r}^z)=\frac{c_s}{3}\alpha^{|r|},\qquad
 \|B_{s,S}^z\|_*^2=\frac{c_s}{3}\frac{1+\alpha}{1-\alpha}
 =\frac{c_s^2}{6\chi_S}(1+O_S(s^{-1})),\qquad B_{s,S}^z=\sum_x b_{s,x}^z .
\tag{H.17}
\]
The squared cost is \(\Theta_S(s^4)\), whereas \(\mathfrak N(b_{s,0}^z)^2=(c_s/3)(1+|\alpha|)/(1-|\alpha|)=O_S(s^4)\). For \(S=1/2\), the Pauli identity \(\sum_a T_a X T_a=c_s X-\tfrac12\sum_a[T_a,[T_a,X]]\) in the physical trace of \(F X F\) gives exactly \(\alpha=1-q_s^{-2}\). Thus, writing \(\tau(A)=\operatorname{tr}_0(A)\) for the XXX trace, \(\tau(b_{s,0}^z b_{s,d}^z)=\frac{c_s}{3}(1-q_s^{-2})^{|d|}\).

\subsubsection{Compression of successive row averages}

We prove a quantitative estimate in a form that also covers the period-two array. The physical window \(W\) consists of \(w=2\) spin-\(S\) sites with vertices \(R_{s,S}(0)\), or \(w=4\) spin-\(1/2\) sites with vertices \(R_{s,1/2}(-v_x)\), \(v_x=(-1)^x\tau/2\). In the second case we assume the two-sided absorption estimate until its proof in Appendix~H.2. Let \(v\) be one component of a fixed covariant vector supported in \(W\). Write \(P_0,P_1,P_{\ge2}\) hereafter for projections onto tensor words with respectively zero, one, or at least two traceless factors in \(W\), using the orthogonal decomposition into scalars and traceless operators at each site. The input satisfies \(P_0v=P_1v=0\), as (H.2) does.

For integers \(K\ge2\), \(n\ge2\), put
\[
 s_1=n^4,\qquad s_i=\lceil n^{1/2+1/K}s_{i-1}\rceil,\qquad
 \mathcal A_i=\frac1n\sum_{\ell=0}^{n-1}\mathcal T_{s_i}^{\,\ell},\qquad
 r_{a:b}=\mathcal A_b\cdots\mathcal A_a v,\quad r_{a:a-1}=v .
\tag{H.18}
\]
Rounding changes \(s_i/n^{4+(i-1)(1/2+1/K)}\) by at most a factor two, by summing the geometric series of relative additive errors. In particular \(ns_K^2\asymp n^{K+10-2/K}\).

\textbf{Lemma~H.3 (finite-order compression).} For \(P\in\{I,P_0,P_1,P_{\ge2}\}\), \(1\le a\le i\le K\), and any specified integer \(D\ge1\),
\[
 \|\mathcal A_i P r_{a:i-1}\|_2
 \le C_{K,D}n^{-1/2}\|P r_{a:i-1}\|_2+C_{K,D}n^{-D}.
\tag{H.19}
\]
For \(D\le10K+100\) the constants can be taken polynomial in \(K\) when \(n\ge(CK)^{CK}\), with \(C\) depending only on the fixed model and the input bound. Dependence on \(D\) is allowed in both terms.

\textbf{Proof.} We first identify the compression exactly. For a word in the older rows use distinct copies \(a_1,\ldots,a_m\) of their auxiliary spaces, listed in order of application. Denote the row on the window by \(B_u\), and the row on a finite interval immediately to its left by \(G_u\). Let \(A=G_{a_1}\cdots G_{a_m}\). The word is represented on the window and the old spaces by
\[
 X=B_{a_m}^\dagger\cdots B_{a_1}^\dagger v B_{a_1}\cdots B_{a_m}.
\]
Indeed each window row commutes with the other left rows. The embedding \(\iota_{\mathbf a}X\) is the infinite-left limit of \(A^\dagger X A\) with the old spaces removed by normalized trace. It is isometric on the entire window and old operator space. To see this, apply (H.11) to the first conjugation with the other spaces as spectators. Approximate its physical limit by a finite interval, and apply the next conjugation, carrying forward the approximation error by unitarity. Induction gives convergence before tracing, with identity on every old space. All such limits are taken at fixed word length and fixed spins.

For a new auxiliary \(s=s_i\) put
\[
 H=\mathscr R_{a_m,s}\cdots\mathscr R_{a_1,s},\qquad
 AG_s=H G_s A H^\dagger,\qquad
 \Phi X=\operatorname{tr}_s(H^\dagger B_s^\dagger X B_s H).
\]
To retain the exchange at the far left, use the finite maps
\[
 \mathcal P_A(Y)=\operatorname{tr}_{\rm left}(A Y A^\dagger),\qquad
 T_L(Y)=\operatorname{tr}_s(H^\dagger G_s^\dagger B_s^\dagger Y B_s G_s H),
\]
where \(L\) is the length of the left interval. Then
\[
 \mathcal P_A T_L(Y)=
 \operatorname{tr}_{{\rm left},s}
 (G_s^\dagger H^\dagger B_s^\dagger AYA^\dagger B_s H G_s)
 =\Phi\mathcal P_A(Y).
\]
The first equality uses \(AG_sH=HG_sA\), the second joint trace cyclicity on the left interval and \(s\). Thus \(\mathcal P_A T_L^\ell=\Phi^\ell\mathcal P_A\), and \(\mathcal P_A(A^\dagger X A)=X\). On a fixed local physical input tensored with old identities, the untraced new row converges to a physical output tensored with identities by (H.11), so the outer \(H\) has no effect in this limit. Contractivity extends this assertion to convergent sequences with physical limit by local approximation, hence to every fixed iterate starting at \(A^\dagger X A\). Pairing against \(A^\dagger Y A\) proves
\[
 \iota_{\mathbf a}^\dagger\mathcal T_s^\ell\iota_{\mathbf a}=\Phi^\ell.
\tag{H.20}
\]
This argument retains both exchanges at finite length. The physical factors in the conjugating matrix \(H^\dagger B_s^\dagger\) are adjoints, visited from right to left in \(W\), followed by the old spaces in reverse order.

To put different words in a common space, prepend unused rows to the left of the list with identity on their auxiliary factors. Their innermost conjugations act trivially. Adjacent exchanges by (H.8) then put the list in a fixed order, conjugating the representative by an auxiliary unitary. This preserves inner products and intertwines the compressions by (H.20), since the two embeddings differ by that unitary. The window projections commute with the embeddings. We can therefore estimate errors word by word in their natural orders and use the norm of the \textbf{sum} in the leading term of (H.19).

Order the factors as visited by the new row. A prefix rank means the spin for the sum of the adjoint generators in that prefix. These Casimirs commute for nested prefixes. In a natural representative all prefix ranks are at most
\[
 d_0=4S\quad(w=2),\qquad d_0=4\quad(w=4).
\tag{H.21}
\]
Indeed any terminal segment of the old conjugations is an intertwiner from the window operator space to that space tensored with the corresponding old operators. The earlier old factors are spectators. The largest window rank is the sum of the local maxima \(2S\), and shorter physical prefixes satisfy the same bound. The projections \(P\) commute with each local adjoint action. Total rank is one whenever the projected vector is nonzero.

On a spin-\(u\) operator space the linear anti-automorphism
\(\vartheta_u(Y)=e^{-i\pi T^y}Y^{\mathsf T}e^{i\pi T^y}\)
acts by \((-1)^\ell\) on rank \(\ell\), as follows on \(T_+^\ell\) and then by covariance. Write \(N_a=T_a/\sqrt{c_u}\). The fixed-degree interpolation used after (H.15) has coefficients equal to their limits up to \(O_S(u^{-1})\). On the commuting unit sphere its limit is
\(\exp(i\pi(\mathbf n\cdot\mathbf S-S))\), by evaluation at \(-S,\ldots,S\). For the staggered vertices the leading matrix is \(\boldsymbol\sigma\cdot\mathbf n\) with coefficient error \(O_\tau(u^{-1})\). In either case the simultaneous conjugation on the window is unchanged under \(\mathbf n\mapsto-\mathbf n\). To pass this polynomial identity to operators, reorder monomials using
\([N_a,N_b]=i\epsilon_{abc}N_c/\sqrt{c_u}\) and \(\sum N_a^2=I\). A commuting polynomial vanishing on the sphere is divisible by \(\sum n_a^2-1\), by division in \(n_z\) and evaluation at both roots over the open disk. At fixed degree all ordering errors thus have norm \(O(u^{-1})\). Expanding in a fixed window basis gives the same \(2\)-norm estimate, with arbitrary spectators, for the odd projection of a fresh window conjugation. Later conjugations leave this space untouched. Projecting successively on any specified set of odd old factors and summing squared bounds gives
\[
 \|P_{\{\text{at least }b\text{ odd old ranks}\}}PX\|_2^2
 \le \frac{C^{2b}}{b!}\left(\sum_{\rm old}u_j^{-2}\right)^b\|v\|_2^2,
 \qquad \sum_{\rm old}u_j^{-2}\le K n^{-7}.
\tag{H.22}
\]

\textbf{A uniform expansion on bounded ranks.} We give the rank bookkeeping explicitly to control the constants as \(K\) increases. Write \(M=m+w\le Kn+w\), \(q=q_s\), and \(\mathbf U\) for the new spin. On operator space let \(L,R\) denote left and right multiplication, \(\mathbf J_j=\operatorname{ad}_{\mathbf T_j}\), \(\mathbf J_U=\operatorname{ad}_{\mathbf U}\), where \(\operatorname{ad}_T X=[T,X]\). Put
\[
 \mathbf N=\mathbf L_U/q,\quad K_I=\mathbf N\cdot\mathbf J_I,\quad
 \mathbf J_I=\sum_{j\in I}\mathbf J_j,\quad
 Z_j=e^{i\pi K_{\le j}},\quad Z_0=I .
\]
For a contiguous comparison product the factors \(Z_j Z_{j-1}^\dagger\) telescope to \(Z_b Z_{a-1}^\dagger\). A prefix rotation preserves its prefix rank and all smaller prefix ranks. If initially all prefix ranks are at most \(d\), the interval between any two prefixes has rank at most \(2d\) by the triangle rule. Thus one rotation leaves all prefix ranks at most \(3d\) and increases the new auxiliary rank by at most \(2d\), since it conserves the combined spin of the prefix and the new adjoint action. A whole comparison product has bounds \(9d,d'+8d\) for initial bounds \(d,d'\). To iterate to high order we will use polynomial insertions in the rotating frame.

Let \(\mathcal O_j\) be the \(j\)-th conjugation in \(H^\dagger B_s^\dagger\), and \(Y_j=Z_j^\dagger\mathcal O_j Z_{j-1}\). The product in the compression is exactly \(Z_M Y_M\cdots Y_1\) before taking the new trace. For a zero-parameter factor of spin \(t=t_j\le s\) put
\[
 D_j=\sqrt{(\mathbf U+\mathbf T_j)^2+1/4}-q,\qquad G_j=\operatorname{ad}_{D_j}.
\]
On coupled spin \(L\), \(D_j=L-s\), so \(\mathcal O_j=e^{i\pi G_j}\) and \(\|D_j\|_{\rm op}\le t\). Taking the commutator of \(2qD_j+D_j^2=c_t+2\mathbf U\cdot\mathbf T_j\) gives exactly
\[
 G_j=\left(I+\frac{L_{D_j}+R_{D_j}}{2q}\right)^{-1}
 \left(K_{\{j\}}+\frac{\mathbf R_{T_j}\cdot\mathbf J_U}{q}\right).
\tag{H.23}
\]
On inputs with prefix and new ranks bounded by \(d\ge1\) the single-site rank is at most \(2d\). Write \(\delta_j=t/q\). For \(\delta_j\) small the first-order expansion is
\[
 G_j-K_{\{j\}}=
 \frac{\mathbf R_{T_j}\cdot\mathbf J_U}{q}
 -\frac{L_{\mathbf U\cdot\mathbf T_j}+R_{\mathbf U\cdot\mathbf T_j}}{2q^2}K_{\{j\}}
 +O((1+d)^2\delta_j^2).
\tag{H.24}
\]
Here and below bounds on superoperators concern the indicated input subspace. To see the parity of (H.24) let \(\mathbf B_j=\mathbf L_{T_j}+\mathbf R_{T_j}\). This vector flips the parity at \(j\) by \(\vartheta_{t_j}\), while \(\mathbf J_j\) preserves it. Use
\[
 2\mathbf R_{T_j}=\mathbf B_j-\mathbf J_j,\qquad
 2(L_{\mathbf U\cdot\mathbf T_j}+R_{\mathbf U\cdot\mathbf T_j})
 =(\mathbf L_U+\mathbf R_U)\cdot\mathbf B_j+\mathbf J_U\cdot\mathbf J_j .
\]
Terms preserving parity cost \(O((1+d)^3(q^{-1}+\delta_j^2))\), and the flipping part costs \(O((1+d)^3\delta_j)\).

Here is a precise truncation statement. For integer \(N\ge2\) write \(\mathcal P(d,N)=C(1+d+N)^C\), allowing enlargement of the fixed constant \(C\) from line to line. When \(\mathcal P(d,N)\delta_j\) is sufficiently small there are operators \(E_j^+,E_j^-\) preserving and reversing parity at the old site \(j\), respectively, with
\[
 \begin{split}
 Y_j&=I+E_j^++E_j^-+\mathcal R_j,\\
 \|E_j^+\|&\le\mathcal P(d,N)(q^{-1}+\delta_j^2),\qquad
 \|E_j^-\|\le\mathcal P(d,N)\delta_j,\qquad
 \|\mathcal R_j\|\le(\mathcal P(d,N)\delta_j)^N .
 \end{split}
\tag{H.25}
\]
The retained terms preserve all other old parities, commute with simultaneous rotations, and raise each prefix rank and the new rank by at most \(C N^4\). The power in \(\mathcal P\) is absolute for the fixed model.

We prove the statement. Write \(K_-=K_{<j}\), \(K_+=K_{\le j}\), \(K_j'=K_{\{j\}}\). The path
\[
 Y(\omega)=e^{-i(\pi-\omega)K_-}e^{-i\omega K_+}e^{i\omega G_j}e^{i\pi K_-},\qquad 0\le\omega\le\pi ,
\]
starts at \(I\), ends at \(Y_j\), and solves \(\dot Y=iH(\omega)Y\) (dot denoting \(\partial_\omega\)), with
\[
 H(\omega)=e^{-i(\pi-\omega)K_-}\left(e^{-i\omega K_+}G_j e^{i\omega K_+}-K_j'\right)e^{i(\pi-\omega)K_-}.
\tag{H.26}
\]
The rotations preserve every single-site parity. In addition,
\([K_-,K_j']=i\sum_{abc}\epsilon_{abc}L_{U^c}J_{<j}^aJ_j^b/q^2\)
is \(O((1+d)^2/q)\) on the indicated ranks. Integrating this commutator and using the two-rotation bound proves the same parity estimates for \(H(\omega)\) as in (H.24).

For use in the time-ordered expansion we justify a polynomial approximation to (H.26) of degree \(O(N^3)\), with error \((\mathcal P(d,N)\delta_j)^N\). Degree counts letters from
\[
 \mathbf N,\quad \mathbf J_U,\quad\mathbf J_{<j},\quad \mathbf J_j,\quad
 \mathbf L_{T_j}/t_j,\quad\mathbf R_{T_j}/t_j .
\tag{H.27}
\]
Each letter raises any prefix rank and the new rank by at most one. For \(\mathbf J_{<j}\) this follows by splitting a prefix into its intersection with \(<j\) and its complement, on which the corresponding summands act as a vector and scalars. First expand the square root in \(D_j/q\) in \((c_{t_j}+2\mathbf U\cdot\mathbf T_j)/q^2\) and the inverse in (H.23) in \((L_{D_j}+R_{D_j})/(2q)\). Both arguments have operator norm \(O(\delta_j)\). Equivalently expand in \(\delta_j\), using \(c_{t_j}/t_j^2\le3\), \(\mathbf R_U/q=\mathbf N-\mathbf J_U/q\). At order \(a\) the polynomial has degree at most \(C(a+1)\) and its absolute coefficients sum to at most \(C^{a+1}\), by the convergent scalar majorants of the two series. The tail from order \(N\) costs \(C(1+d)(C\delta_j)^N\) on bounded ranks, since only the rightmost bracket in (H.23) needs a rank bound. Conjugating the error by the two rotations changes \(d\) by a fixed factor.

For completeness we describe why conjugating each letter has a polynomial approximation of degree \(O(N)\) for one rotation, without a factor exponential in \(d\). For \(I=<j\) or \(I=\le j\) use \(A(\omega)=e^{-i\omega K_I}Ae^{i\omega K_I}\). Conservation of \(\mathbf J_U+\mathbf J_I\) gives
\[
 \mathbf N(\omega)=\mathbf N+(\mathbf J_I-\mathbf J_I(\omega))/q,\qquad
 \mathbf J_U(\omega)=\mathbf J_U+\mathbf J_I-\mathbf J_I(\omega).
\]
For any old vector \(\mathbf B\) supported in \(I\) among the letters, including \(\mathbf J_I\), differentiation gives
\[
 \dot B_a(\omega)=\sum_{bc}\epsilon_{bac}
 \left(N_b+\frac{J_I^b-J_I^b(\omega)}q\right)B_c(\omega).
\tag{H.28}
\]
Letters outside \(I\) commute with the rotation. The propagator of the first, constant, term in (H.28) is a polynomial of degree at most two in \(\mathbf N\) with bounded coefficients for \(|\omega|\le\pi\). Indeed the matrix is, up to a factor \(\pm i\), coupling of \(\mathbf N\) to spin one, with eigenvalues of the coupling \(s/q,-1/q,-(s+1)/q\). Interpolation at these separated points gives the assertion for the large \(s\) under consideration.

Apply variation of constants to (H.28), first for \(\mathbf J_I\) and then for \(\mathbf B\). In the series in \(q^{-1}\) each insertion joins a coefficient of \(\mathbf J_I-\mathbf J_I(\omega)\) and one of \(\mathbf B(\omega)\) whose orders sum to one less than the output order. Hence degree at order \(a\) is at most \(C(a+1)\). The sums of absolute coefficients are bounded by \(C^{a+1}\), since the scalar recurrence is majorized by \(b_0=C,\ b_a=C\sum_{l=0}^{a-1} b_l b_{a-1-l}\) after increasing \(C\) (the Catalan numbers are bounded by \(4^a\)).

All \(\mathbf J_I\) and \(\mathbf N\) factors preserve the \(I\)-rank, and there is only one terminal old vector, changing it by at most one. On \(I\)-ranks at most \(d\) and single-site ranks at most \(2d\), each coefficient thus costs at most \((C(1+d))^{a+1}\). For the individual generators \(\mathbf J_{<j}\) and \(\mathbf J_j\) one uses their own conserved ranks under \(K_I\). The series converges there for \(q>C(1+d)\) and solves the integral equation, hence agrees with conjugation by uniqueness on these finite rank blocks. This proves a remainder bound \(C(1+d)(C(1+d)/q)^N\) for each letter. The identities preceding (H.28) also give this bound for the new letters, with their unchanged terms kept exactly.

Substitute these degree-\(O(N)\) approximations in each monomial for the inner rotation, then in the resulting monomials for the outer rotation. At either substitution an input word of length \(l\) gives degree at most \(CNl\) and coefficient sum at most \(C^l\) times its original absolute coefficient, by summing the geometric coefficient bounds including \(q^{-a}\). In telescoping the error of a product, place the approximations on the right. Their intermediate ranks are at most \(d+CNl\). The exact factors on the left combine into a single conjugated word, bounded by \((C(1+d+Nl))^{C l}\) there by the rotation bound and the single-letter rank change. The error of a single substituted letter has the same rank control up to a fixed multiple of \(1+d+Nl\) by the one-rotation bound. Thus at the first substitution the loss is at most \((C(1+d+N))^{CN}q^{-N}\) (with geometric convergence over input lengths and orders when \(\mathcal P(d,N)\delta_j\) is sufficiently small).

Before the second substitution truncate the first expansion at total order less than \(N\) in \(q^{-1}\) over all letters. The retained words have length \(O(l+N)=O(N)\). Indeed, for \(l\le CN\), the discarded terms of individual orders below \(N\) and sum \(b\ge N\) have degree at most \(C(l+b)\), coefficient sum at most \(C^{l+b}\binom{b+l-1}{l-1}q^{-b}\), and \(b\le Nl\). On ranks \(d+C(l+b)\) each letter costs at most \(C(1+d+N^2)\), and \(\binom{b+l-1}{l-1}\le 2^{b+l}\). As \(l\le CN\) and \(b\ge N\), the resulting sum is bounded by
\[
 \sum_{b=N}^{Nl}\left(\frac{C(1+d+N)^C}{q}\right)^b
 \le(\mathcal P(d,N)/q)^N .
\]
The case \(l=0\) requires no substitution. This proves the stated polynomial error after both rotations. All operations are equivariant, and only letters at \(j\) can flip an old parity.

Finally expand the propagator of (H.26) through \(N-1\) insertions. More explicitly, expand from the earliest insertion, writing \(Y(\pi,0)=I+\int_0^\pi Y(\pi,\omega)iH(\omega)\,d\omega\), where \(Y(\pi,\omega)\) is the exact unitary propagator. At the first discarded generator or the \(N\)-th insertion leave the later propagator exact. The retained inputs then have ranks at most \(d+CN^4\). The simplex volumes \(\pi^a/a!\) and the bounds just proved give total error \((\mathcal P(d,N)\delta_j)^N\) after enlargement of the polynomial. The one-insertion term has the parity estimates of (H.24) and all terms of order at least two cost at most \(\mathcal P(d,N)\delta_j^2\). Projecting onto the two parity changes proves (H.25).

For the finitely many physical sites one may group \(Y_w\cdots Y_1\) into a single factor. Its difference from identity on fresh new rank zero has norm \(O(1/q)\) by (H.23)--(H.26) with fixed physical ranks. For the staggered case add the exact differences of conjugations, bounded by \(2\|R_{s,1/2}(-v_x)-F_{s,1/2}\|_{\rm op}=O_\tau(1/q)\) per site. These factors involve only the window and the new spin. Their combined action on fresh rank zero has new rank at most \(2d_0\) by covariance. They preserve every old parity and increase larger prefix ranks by at most \(2d_0\), by coupling the unchanged old segment to the window. Thus they count as one parity-preserving error. No spectral shift occurs at an old auxiliary site.

\textbf{Summation over insertion sites.} Choose
\[
 N=100K(D+1),\qquad h=6K(D+1),\qquad
 u=\max\big(\{1,S\}\cup\{u_j:\ j\ {\rm old}\}\big).
\]
Here \(S=1/2\) in the four-site case. We use at most \(h\) compressed factors, with fewer than \(N\) retained errors per factor. The final \(Z_M\) commutes with all prefix Casimirs and all old parities, and the new trace resets the new space. Thus \(d=d_0+C h N^5\) suffices in (H.25) throughout, with a fixed enlargement for the window. Remove the part with at least \(N\) odd old ranks at input by (H.22). All retained intermediates then have at most \(B=N+hN\) odd positions. These restrictions are compatible because individual rank projections commute with all prefix Casimirs.

Expand the product in (H.25) with \(e\) preserving and \(f\) reversing errors, \(e+f=k<N\). Between an input odd set and an output odd set the \(f\) positions are forced to be their symmetric difference, since each site occurs once. If \(a\) odd sites are removed and \(b\) added, \(a+b=f\), at most \((1+B)^a M^b\) outputs occur per input and \((1+B)^b M^a\) inputs per output. The preserving positions admit at most \(M^e\) choices. Taking the geometric mean of maximum row and column sums of the matrix of block norms, by Cauchy--Schwarz, gives the factor \((1+B)^{f/2}M^{f/2}\) for the reversing positions. Summing the possible counts costs at most \(C^k\) for \(k\ge1\). The norm of the order-\(k\) sum, also for any initial segment, is therefore at most \((P_N\kappa)^k\), where \(P_N=C(1+N)^C\) and
\[
 \kappa=M(q^{-1}+u^2/q^2)+\sqrt{M}\,u/q\le C K n^{-1/K}.
\tag{H.29}
\]
Indeed \(q\ge n^4\) and \(u/q\le C n^{-1/2-1/K}\) by (H.18). All powers of the rank cutoffs are included in \(P_N\).

At the \(N\)-th error leave that factor minus identity and all later factors exact, at cost at most two times the bound for the first \(N-1\) errors summed for that initial segment. At a local remainder leave all later factors exact as well. The total discarded norm is at most
\[
 2M(P_N\kappa)^{N-1}
 +M(P_N u/q)^N\sum_{k=0}^{N-1}(P_N\kappa)^k .
\tag{H.30}
\]
For \(n\ge(CN)^{CK}\), enlarging \(C\) once, \(P_N\kappa\le n^{-3/(4K)}\), \(P_Nu/q\le n^{-1/2}\), and (H.30) is at most \(n^{-20(D+1)}\). The physical block is included in the count by allowing its one insertion among the \(M\) positions.

The zeroth-order operator before the new trace is \(Z_M\). On total rank one the trace of its action on a fresh identity is scalar even in the presence of multiplicities, since only the total generators occur. Coupling \(s\otimes1\) gives
\[
 \lambda_s=\frac{(2s+3)e^{i\pi s/q}+(2s+1)e^{-i\pi/q}
 +(2s-1)e^{-i\pi(s+1)/q}}{3(2s+1)}
 =-\tfrac13+O(q^{-1}).
\tag{H.31}
\]
The weights are the coupled dimensions divided by \(3(2s+1)\). All retained sums preserve total rank after tracing. Write \(\rho=-1/3\). The retained part of \(\Phi-\rho I\) has norm at most \(n^{-1/(2K)}\) on the successive restricted inputs, by (H.29) and (H.31). In iterating, stop at the first discarded term and bound the remaining exact powers by \((4/3)^h\). The initial tail (H.22) costs at most \((C K n^{-7})^{N/2}\|v\|_2\) before this amplification. Since \(h\,2^h\le n^{D+1}\) in the indicated range, the sum of discarded contributions is bounded by \(C n^{-10(D+1)}\|v\|_2\). The retained product costs \(n^{-h/(2K)}=n^{-3(D+1)}\), whence
\[
 \|(\Phi-\rho I)^h PX\|_2\le C n^{-3(D+1)}\|v\|_2 .
\tag{H.32}
\]
This applies to a convex combination by the common embedding and the triangle inequality. The removal of odd ranks and the expansion were performed in each word's natural representation.

Let \(Y\) now represent \(Pr_{a:i-1}\) in the common space. For any contraction \(T\), repeated polynomial division at \(\rho\) gives
\[
 T^\ell=\sum_{m=0}^{\min(\ell,h-1)}
 \binom{\ell}{m}\rho^{\ell-m}(T-\rho I)^m
 +(T-\rho I)^h\sum_{b=0}^{\ell-h}
 \binom{b+h-1}{h-1}\rho^b T^{\ell-h-b}.
\]
The second sum is empty for \(\ell<h\) and has norm at most \((3/2)^h\). For \(T=\Phi\) the norm of the first sum is at most \(2^{-\ell}8^h\). Indeed the bound at order \(m\), weighted by \(2^\ell\) and summed over \(\ell\ge m\), is
\[
 (4/3)^m\sum_{\ell\ge m}2^\ell \binom{\ell}{m}3^{m-\ell}=3\cdot8^m,
 \qquad 3\sum_{m<h}8^m\le8^h .
\]
For \(\ell\le 4h\) use \(\|\Phi^\ell\|\le1\) directly. Thus (H.32) and \((3/2)^h\le n^{D+1}\) give
\[
 \|\Phi^\ell Y\|_2\le b_\ell\|Y\|_2+C n^{-2D}\|v\|_2,\qquad
 \sum_{\ell\ge0}b_\ell\le C(1+h).
\]
Here \(b_\ell=1\) through \(4h\) and \(b_\ell=2^{-\ell}8^h\) thereafter. Finally (H.20) gives the Gram identity
\[
 \|\mathcal A_i P r_{a:i-1}\|_2^2=
 \frac{n\|Y\|_2^2+2\sum_{\ell=1}^{n-1}(n-\ell)\operatorname{Re}(Y,\Phi^\ell Y)_2}{n^2}.
\]
Using \(\|Y\|_2\le\|v\|_2\) and taking square roots proves (H.19), with leading constant \(C\sqrt{1+h}\) in the stated range. For fixed \(K,D\) smaller \(n\) are covered by increasing the constants. \(\square\)

\subsubsection{Loss of physical factors and removal of the smaller scales}

Fix from now on \(D=D_*(K)=4K+40\) for the chain and \(D_*(K)=10K+100\) for the circuit. We use \(n\ge(CK)^{CK}\) for the quantitative estimates. On the subspace supported at or to the left of the right end of \(W\),
\[
 \|P_1\mathcal T_s P_{\ge2}\|\le C/s,\qquad
 \|P_0\mathcal T_s P_1\|\le C/s,\qquad
 \|P_0\mathcal T_s P_{\ge2}\|\le C/s^2 .
\tag{H.33}
\]
To prove this, expand a vertex as \(F=\sum_\alpha M_\alpha\otimes A_\alpha\) in physical matrices and bounded-degree polynomials of the normalized auxiliary generators. For traceless physical \(Y\) and an auxiliary polynomial \(A\),
\[
 \operatorname{tr}_{\rm ph}(F^\dagger(Y\otimes A)F)
 =\sum_{\alpha,\beta}\operatorname{tr}_{\rm ph}(Y M_\beta M_\alpha^\dagger)
 [A_\alpha^\dagger,A A_\beta].
\]
The subtracted sum vanishes by \(FF^\dagger=I\). Every commutation supplies \(1/\sqrt{c_s}\) times another polynomial of bounded degree and coefficients. Thus eliminating two specified initial traceless sites supplies two such factors, even when other sites intervene. The window is fixed, so expansion in an orthonormal physical basis costs a fixed constant, with arbitrary left spectators. The remaining left row is isometric. This proves (H.33) for large spins and the finite exceptions follow by contractivity. The right-support condition ensures a fresh auxiliary at the window and makes \(P_0\) invariant under the forward row. Iterating, the first two estimates cost \(C\ell/s\) and the last \(C\ell^2/s^2\) for \(\ell\) rows, by summing the direct losses and the paths through \(P_1\).

Let \(u_m,v_m,w_m\) be the norms of \(r_{a:b},P_1r_{a:b},P_0r_{a:b}\) for \(0\le m=b-a+1\le K-a+1\). Initially \(u_0=\|v\|_2\le C_{\rm model}\) (absorbed into the constant \(C\) below starting at \(m=1\)) and \(v_0=w_0=0\). By (H.19) on the input components that stay in their sectors, and (H.33) on the others, with \(B=C(1+K)^C\) we have for \(1\le m\le K-a+1\),
\[
\begin{aligned}
 u_m&\le B(n^{-1/2}u_{m-1}+n^{-D_*}),\\
 v_m&\le B(n^{-1/2}v_{m-1}+(n/s_b)u_{m-1}+n^{-D_*}),\\
 w_m&\le B(n^{-1/2}w_{m-1}+(n/s_b)v_{m-1}+(n/s_b)^2u_{m-1}+n^{-D_*}).
\end{aligned}
\]
Induction gives, for every \(1\le m=b-a+1\le K-a+1\),
\[
 (u_m,v_m,w_m)\le (C K)^{C m}n^{-m/2}
 \left(1,\frac{n^{3/2}}{s_a},\frac{n^3}{s_a^2}\right)
\tag{H.34}
\]
componentwise. In the last line the mixed term after extracting \(n^{-m/2}\) costs \(n^3/(s_as_b)\), and the direct term \(n^{5/2}/s_b^2\). The additive errors fit even the last bound since \(s_a\le2n^{K/2+9/2}\), \(m\le K\).

Let \(y=\max W\), \(Q_d=\mathbb E_{(-\infty,y-d]}\) be conditional expectation, and \(P_d^{\rm end}=Q_d-Q_{d+1}\). The latter projects onto words with rightmost traceless site \(y-d\). They decompose a centered left-supported density, and translates of a fixed such component are orthogonal. Thus
\[
 \mathfrak N_p(r)\le\sum_{d\ge0}\|P_d^{\rm end}r\|_2,\qquad
 \sum_{d=A}^{B-1}\|P_d^{\rm end}r\|_2\le\sqrt{B-A}\,\|Q_A r\|_2 .
\tag{H.35}
\]
For \(Y\) supported in \((-\infty,z]\), reverse absorption gives
\[
 \|(I-\mathbb E_{(-\infty,z+l]})\mathcal T_s^\dagger Y\|_2
 \le C\sqrt s\,e^{-c l/q_s^2}\|Y\|_2
\tag{H.36}
\]
by truncating after \(l\) fresh sites, first on local inputs, then by density.

Put \(L_0=0,\ L_i=Kn\lceil A q_{s_i}^2\log n\rceil\) with \(A=C(K+D_*+1)\) sufficiently large. Commute the first \(i-1\) averages to the outside of \(r_{1:K}\) and transfer them to an arbitrary unit test vector supported in \((-\infty,y-d]\). Truncate after each inverse row using \(L_{i-1}/(Kn)\) sites for \(i>1\). The total error is at most \(C Kn\sqrt{s_K}n^{-cA}\le n^{-D_*}\) by contractivity. For \(d\ge w+L_{i-1}\) the truncated test vector lies strictly left of \(W\), giving
\[
 \|Q_d r_{1:K}\|_2\le\|P_0r_{i:K}\|_2+n^{-D_*}.
\tag{H.37}
\]
On \([w+L_{i-1},w+L_i)\) the first term contributes to (H.35) at most
\[
 (CK)^{CK}\frac{n^{7/2}\sqrt{\log n}}{s_i} n^{-(K-i+1)/2}
 \le (CK)^{CK}n^{-K/2-1/2-(i-1)/K}\sqrt{\log n}.
\]
The second term costs at most \(\sqrt{L_K}n^{-D_*}\) per interval, where \(\sqrt{L_K}\le C K^C n^{K/2+5}\sqrt{\log n}\). For \(d\ge w+kL_K\), \(k\ge1\), remove all averages with \(k\) times the truncation lengths. The remaining \(P_0v\) vanishes and the error is at most \(C Kn\sqrt{s_K}n^{-cAk}\). Summing these intervals of length \(L_K\) and using (H.34) on the first \(w\) sites gives
\[
 \mathfrak N_p(r_{1:K})\le (CK)^{CK}n^{-K/2} .
\tag{H.38}
\]

\subsubsection{A primitive of prescribed radius}

Write \(\mathcal D=\mathcal L_S\) here. The argument also works for the one-step difference in Appendix~H.2. Suppose
\[
 v=j-\mathcal D C_{\rm loc},\quad b'_s=b_s-(\mathcal T_s-I)C_{\rm loc},
 \qquad \mathcal D b'_s=(\mathcal T_s-I)v .
\]
For the chain \(C_{\rm loc}=0\), \(j=j_x^{(S),z}\), \(b_s=b_{s,x}^z\). All formulas are componentwise at a fixed cut. Define
\[
 b'_{s,n}=\frac1n\sum_{\ell=1}^{n-1}\sum_{a=0}^{\ell-1}\mathcal T_s^a b'_s,\qquad
 \widehat C^{(0)}=0,\qquad
 \widehat C^{(i)}=\mathcal A_i\widehat C^{(i-1)}-b'_{s_i,n}.
\tag{H.39}
\]
Commutation gives \(\mathcal D b'_{s_i,n}=(\mathcal A_i-I)v\), so \(v-\mathcal D\widehat C^{(i)}=\mathcal A_i(v-\mathcal D\widehat C^{(i-1)})\). Thus, with the local term added once,
\[
 C_\infty=C_{\rm loc}+\widehat C^{(K)},\quad j-\mathcal D C_\infty=r_{1:K},\qquad
 \mathfrak N_p(C_\infty)\le C K n s_K^2,\qquad
 \mathfrak N_p(j-\mathcal D C_\infty)\le (CK)^{CK}n^{-K/2}.
\tag{H.40}
\]
The cost uses \(\mathfrak N_p(b'_s)\le Cs^2\), row isometry and the sum of the coefficients in \(b'_{s,n}\), namely \((n-1)/2\).

For an integer \(R\) take \(n=\lfloor R^{1/(K+10)}\rfloor\) in the above range. Every term in \(C_\infty\) uses at most \(Kn+2\) rows, counting the initial cut insertion. The sum of absolute coefficients is bounded by \(C(Kn+1)\), since averages have mass one and \(b'_s\) uses at most three summands. Their starting \(L^2\) norms are \(O(1+s_K)\). After each row, project onto the interval enlarged to the left by \(l=\lfloor R/(100(Kn+2))\rfloor\). The right endpoint stays fixed up to the fixed original window. The forward version of (H.36) follows by the same fresh-site argument and applies to the initial insertion as well. Thus using \(k l\) per row, \(k\ge1\), gives local approximants \(C[k]\) with
\[
 \|C[k]-C_\infty\|_2\le C(Kn+2)^2(1+s_K)^{3/2}
 \exp\{-c k R/(Kn q_{s_K}^2)\}.
\]
Their support lengths are \(O(1+kR)\). The ratio \(R/(Kn q_{s_K}^2)\ge c n^{2/K}/K\) absorbs all polynomial losses. More explicitly, use (H.5) on \(C[k+1]-C[k]\) and sum the bounds with the additional weight \(C(1+(k+1)R)^{3/2}\). For a bounded time difference of fixed propagation range the same weight suffices. Since \(R<(n+1)^{K+10}\), the polynomial prefactor is at most \(n^{C K}\), and \(n^{2/K}/K\ge C' K\log n\) for any required fixed \(C'\) by increasing the constant in \(n\ge(CK)^{CK}\). This gives errors at most \(n^{-D_*}\) in (H.4) both before and after applying \(\mathcal D\). Closedness identifies the derivative of the sum.

Take \(C=C[1]\), restore vector notation, and put \(\mathbf E_x=\mathbf j_x-\mathcal D\mathbf C_x\). The truncations respect adjoints, covariance and centering. For both models we have proved, subject to the circuit inputs verified below,
\[
\begin{gathered}
 \operatorname{supp}\mathbf C_x,\operatorname{supp}\mathbf E_x
 \subset[x-R/10,x+R/10],\qquad \nu_K=\frac{K}{2(K+10)},\\
 \max_{a,\alpha}\mathfrak N_p(C_a^\alpha)\le (CK)^{CK}R,\qquad
 \max_{a,\alpha}\mathfrak N_p(E_a^\alpha)\le (CK)^{CK} R^{-\nu_K},
 \qquad 0\le a<p .
\end{gathered}
\tag{H.41}
\]
The fixed propagation distance or the extra bond fits in the unused part of the radius for large \(R\). The floor in \(n\) costs at most \(2^{K/2}\) in the residual estimate.

\subsubsection{Two separated endpoints and the Yangian contact}

For finite kernels define
\[
 \mathcal B_g(\mathbf U,\mathbf V)=\sum_{x,r}g_r(\mathbf U_x\times\mathbf V_{x+r})^z,
 \qquad
 \mathfrak N_{p,\rm vec}(\mathbf U)=
 \max_{0\le a<p}\left(\sum_{\alpha=x,y,z}\mathfrak N_p(U_a^\alpha)^2\right)^{1/2}.
\]
Products in a cross product keep the indicated order. If both densities are centered, of radius at most \(R/10\), and \(g\) is supported in \(r\ge R\), then
\[
 \|\mathcal B_g(\mathbf U,\mathbf V)\|_*
 \le p^{3/2}\|g\|_{\ell^2}\mathfrak N_{p,\rm vec}(\mathbf U)
                                  \mathfrak N_{p,\rm vec}(\mathbf V).
\tag{H.42}
\]
Indeed for one scalar product \(U_xV_{x+r}\) and \(p=1\) the four supports in its squared norm cannot form a connected cluster, since a path of three overlaps spans at most \(6R/10\). Isolated factors give zero. Reversed pairing is excluded by the order of both pairs. Only the two ordered pairs remain. With \(G_U(y)=(U_0,U_y)_2\), and similarly for \(V\), the squared norm is
\[
 \sum_{r,r',y}\bar g_r g_{r'}G_U(y)G_V(y+r'-r)
 =\int_{-\pi}^{\pi}|\widehat g(k)|^2
 \widehat G_U(k)\widehat G_V(-k)\,\frac{dk}{2\pi}
 \le\|g\|_2^2\mathfrak N(U)^2\mathfrak N(V)^2 .
\]
Indeed, the term with indices \(r,r',y,d\) in the Fourier integrand carries the phase \(e^{ik(r-r'-y+d)}\). Integration selects \(d=y+r'-r\), with no reality assumption on \(g\).
For \(p=2\) fix \(x\bmod p\) and \(r\bmod p\). The same scalar computation in cells uses \(g_{pm+b}\) and a fixed translation of the second density, with a factor \(1/p\) in the square from (H.3). Summing over the \(p^2\) choices gives the stated bound. Finally sum the two scalar cross-product terms by the triangle inequality and component Cauchy--Schwarz. The use of the vector norm matters, since for \(p=1\) the spin cross product itself has squared norm \(2\chi_S^2\|g\|_2^2\).

Take the kernels
\[
 d_r=\frac{(R-|r-2R|)_+}{R^2},\qquad f_r=\sum_{u\ge r}d_u,\qquad
 a_r=d_{r-1},\qquad b_r=-d_r,\qquad c_r=d_r-d_{r-1}.
\tag{H.43}
\]
The sum in \(\mathcal B_f\) is always over \(r\ge1\). The triangle has mass one, \(f_1=1\), and
\[
 a_{r+1}-a_r=b_{r-1}-b_r=c_r,\quad
 \|a\|_2,\|b\|_2\le R^{-1/2},\quad \|c\|_2=\sqrt2 R^{-3/2},
\]
by the maximum of \(d\) and its \(2R\) nonzero slopes. Define
\[
 F_0=\mathcal B_f(\mathbf S,\mathbf S),\qquad
 Z_R=F_0-\mathcal B_a(\mathbf C,\mathbf S)-\mathcal B_b(\mathbf S,\mathbf C)
                    +\mathcal B_c(\mathbf C,\mathbf C).
\tag{H.44}
\]
Here \(\mathbf S\) denotes the physical spin density. On one bond put \(\mathbf X=\mathbf S_1\times\mathbf S_2\), \(\mathbf D=\mathbf S_1-\mathbf S_2\). The vector \(\mathbf D\) is odd under exchange and hence connects only adjacent total-spin blocks. From \([\Omega,\mathbf D]=2i\mathbf X\), the matrix elements of \(i[h^{(S)},\mathbf X]\) are those of \(\mathbf D\) multiplied by half the product of the two spectral differences. These differences are \(J\) for \(\Omega\) and \(1/J\) for \(h^{(S)}\) between \(J\) and \(J-1\). Therefore
\[
 i[h^{(S)},\mathbf X]=\tfrac12\mathbf D.
\tag{H.45}
\]
Apply the derivation to \(F_0\) and shift the two current differences using (H.2). At separation \(r\ge2\) the first kernel is \(f_{r-1}-f_r=a_r\), and at \(r\ge1\) the second is \(f_{r+1}-f_r=b_r\). The remaining contact, in its original operator order, is
\[
 f_1\sum_x(\mathbf S_x\times\mathbf j_x-\mathbf j_x\times\mathbf S_{x+1})^z
 =f_1\sum_x i[h_{x,x+1}^{(S)},X_x^z]
 =\tfrac12 f_1\sum_x(S_x^z-S_{x+1}^z)=0 .
\]
The last equality holds in the extensive space. In particular cancellation occurs after summing the gradient. We have
\(\mathcal L_S F_0=\mathcal B_a(\mathbf j,\mathbf S)+\mathcal B_b(\mathbf S,\mathbf j)\).
Writing \(\mathbf D_C=\mathcal L_S\mathbf C=\mathbf j-\mathbf E\), the derivatives of the three correction products, before their signs in (H.44), are
\[
\begin{aligned}
 &\mathcal B_a(\mathbf D_C,\mathbf S)+\mathcal B_c(\mathbf C,\mathbf j),\\
 &\mathcal B_b(\mathbf S,\mathbf D_C)+\mathcal B_c(\mathbf j,\mathbf C),\\
 &\mathcal B_c(\mathbf D_C,\mathbf C)+\mathcal B_c(\mathbf C,\mathbf D_C).
\end{aligned}
\]
The kernel difference identities following (H.43) give the shifts at the second and first endpoints, respectively. Consequently
\[
 \mathcal L_S Z_R=\mathcal B_a(\mathbf E,\mathbf S)+\mathcal B_b(\mathbf S,\mathbf E)
 -\mathcal B_c(\mathbf C,\mathbf E)-\mathcal B_c(\mathbf E,\mathbf C).
\tag{H.46}
\]

Each correction is orthogonal to the physical current, since a current bond can meet at most one centered endpoint. In \(F_0\) only the coincident bond contributes by the vanishing partial traces. Thus (H.45) gives
\[
 (J^{(S),z},Z_R)_{*,0}=\operatorname{tr}_0(j^{(S),z}X^z)
 =\operatorname{tr}_0(S_1^z i[h^{(S)},X^z])=\chi_S/2>0 .
\tag{H.47}
\]
This equals \(1/8\) for XXX. Distinct ordered pairs of spins are orthogonal, so \(\|F_0\|_*^2=2\chi_S^2\sum_{r\ge1} f_r^2=O_S(R)\). Applying (H.41)--(H.42) to (H.44) and (H.46) gives
\[
 \|Z_R\|_*\le (CK)^{CK}(\sqrt R+R^{-1/2}R+R^{-3/2}R^2),\qquad
 \|\mathcal L_S Z_R\|_*\le (CK)^{CK}R^{-1/2-\nu_K}.
\tag{H.48}
\]

\subsubsection{From the two estimates to the dynamical exponent}

We give the spectral argument for both a skew-adjoint generator and a difference \(\mathcal D=\mathcal U-I\) of a unitary and the identity. In the first case the multiplier of \(\mathcal D\) is \(i\omega\), in the second \(e^{i\theta}-1\). Let \(\xi\) be its modulus and \(\mu\) the corresponding current spectral measure. Define \(D^{\rm raw}(\eta)=\int\eta/(\eta^2+\xi^2)\,d\mu\). For either normal operator the spectral theorem yields
\[
 \begin{aligned}
 \eta D^{\rm raw}(\eta)
 &=\inf_{A\in\operatorname{Dom}\mathcal D}
 \big(\|J-\mathcal D A\|_*^2+\eta^2\|A\|_*^2\big),\\
 |(J,Z)_{*,0}|^2&\le D^{\rm raw}(\eta)
 \big(\eta\|Z\|_*^2+\eta^{-1}\|\mathcal D Z\|_*^2\big).
 \end{aligned}
\tag{H.49}
\]
The minimizing multiplier on \(J\) is \(\bar z/(\eta^2+|z|^2)\) for multiplier \(z\) of \(\mathcal D\), which takes values in the domain since multiplication by \(z\) then gives a bounded multiplier. The second inequality is Cauchy--Schwarz with reciprocal spectral weights.

Use the extensive sum of (H.40) in the first formula, and (H.47)--(H.48) in the second. The same argument applies whenever the pairing has fixed nonzero magnitude. With constants absorbed into \(A_K=(CK)^{CK}\), we obtain
\[
 D^{\rm raw}(\eta)\le A_K(\eta^{-1}n^{-K}+\eta n^{2K+20}),\qquad
 D^{\rm raw}(\eta)\ge A_K^{-1}(\eta R+\eta^{-1}R^{-1-2\nu_K})^{-1}.
\]
Take \(n=\lceil\eta^{-1/(3K/2+10)}\rceil\) and \(R=\lceil\eta^{-1/(1+\nu_K)}\rceil\) independently. After increasing \(C\),
\[
 A_K^{-1}\eta^{-\beta_K}\le D^{\rm raw}(\eta)\le A_K\eta^{-p_K},\qquad
 \beta_K=\frac{K}{3K+20},\qquad p_K=\frac{K+20}{3K+20}
\tag{H.50}
\]
whenever \(\log(1/\eta)\ge C K^2\log(2K)\). This threshold ensures both required lower bounds on \(n\), including the one in (H.41). Taking the frequency limit at fixed \(K\), followed by \(K\to\infty\), gives exponent \(1/3\). Dominated convergence in \(\eta D^{\rm raw}(\eta)\) excludes a zero-frequency atom.

For \(Q_t^z\) in (H.6) or the discrete sum \(\sum_{l=0}^{t-1}\mathcal U^l J\), (H.40) integrates or telescopes to
\[
 \|Q_t^z\|_*/t\le A_K(n^{-K/2}+n^{K+10}/t).
\]
Choosing \(n=\lceil t^{1/(3K/2+10)}\rceil\) bounds its squared norm by \(A_K t^{2-2\beta_K}\), enlarging \(C\) as necessary. For the lower bound let \(F(r)=\mu(\xi\le r)\), \(B(r)=\int_{\xi>r}\xi^{-2}\,d\mu\). Then
\[
 B(r)\le 2D^{\rm raw}(r)/r,\qquad
 F(r)\ge\eta D^{\rm raw}(\eta)-\eta^2 B(r).
\]
Take \(0<r<1\) in the range of (H.50) and
\(\eta=(4A_K^2)^{-1/(1+\beta_K)}r^{(1+p_K)/(1+\beta_K)}\le r\).
The second term is at most half the lower bound on the first, so, with enlarged \(C\),
\[
 F(r)\ge A_K^{-1}r^{\zeta_K},\qquad
 \zeta_K=(1+p_K)\frac{1-\beta_K}{1+\beta_K}.
\tag{H.51}
\]
On \(\xi\le r\) the multiplier in \(rD^{\rm raw}(r)\) is at least \(1/2\). Thus for either model, (H.50) and (H.51) give
\[
 A_K^{-1}r^{\zeta_K}\le F(r)\le 2rD^{\rm raw}(r)\le 2A_K r^{2\beta_K},
\]
where \(1-p_K=2\beta_K\).

The exact squared norms are respectively
\[
 \int_{\mathbb R}\frac{4\sin^2(t\omega/2)}{\omega^2}\,d\mu(\omega),
 \qquad
 \int_{-\pi}^{\pi}\frac{\sin^2(t\theta/2)}{\sin^2(\theta/2)}\,d\mu(\theta),
\tag{H.52}
\]
with values \(t^2\) at zero. On \(\xi\le1/t\) each kernel is at least \(4t^2/\pi^2\), since \(|\theta|\le\pi\xi/2\) on the principal arc and \(\sin u\ge2u/\pi\) on \([0,\pi/2]\). Hence at every admissible time with \(\log t\ge C K^2\log(2K)\),
\[
 A_K^{-1}t^{2-\zeta_K}\le\|Q_t^z\|_*^2\le A_K t^{2-2\beta_K}.
\tag{H.53}
\]

To identify the spatial moment, form the Fourier sum of \(S_x^z\) with coefficients \(e^{-ikx}\) on a long interval, divided by the square root of its length, and likewise the time-integrated cut currents. At fixed \(t\) the continuity equation gives \(q(k,t)-q(k,0)=(e^{-ik}-1)Q_t(k)\) up to two endpoint terms of \(L^2\) norm \(O_t(|I|^{-1/2})\) on interval \(I\). The two spin sums have equal squared norm \(\chi\). On taking the squared norm and the interval limit, the left side becomes
\[
 2\chi-\frac{2}{p}\sum_{a=0}^{p-1}\sum_{r\in\mathbb Z}
 \cos(kr)\operatorname{tr}_0(S_{a+r}^z(t)S_a^z).
\]
The right side is \(4\sin^2(k/2)\,G_t(k)\), where \(G_t(k)\) is the limiting squared norm of \(Q_t(k)\). Finite-time exponential locality, or strict finite propagation in the circuit, gives absolute summability with two spatial moments by disjointness of centered truncations. In particular \(G_t\) is continuous and \(G_t(0)=\|Q_t^z\|_*^2\). Comparing coefficients of \(k^2\) proves
\[
 \Sigma^2(t)=\frac1{p\chi}\sum_{a=0}^{p-1}\sum_{r\in\mathbb Z}
 r^2\operatorname{tr}_0(S_{a+r}^z(t)S_a^z)=\chi^{-1}\|Q_t^z\|_*^2 .
\tag{H.54}
\]
Since \(\zeta_K,2\beta_K\to2/3\), the chain satisfies
\[
 D_{0,S}^{\rm raw}(\eta)=\eta^{-1/3+o(1)},\qquad
 \Sigma_{0,S}^2(t)=t^{4/3+o(1)},\qquad z_{\rm MSD}(S)=3/2,
\]
where \(2/z_{\rm MSD}=\lim_{t\to\infty}\log\Sigma^2(t)/\log t\).

For the chain, \(F(r)=\mu([-r,r])\). Taking \(r\downarrow0\) at fixed \(K\) and then \(K\to\infty\) in the bounds following (H.51) gives \(\mu([-r,r])=r^{2/3+o(1)}\). In particular the Drude weight \(\mu(\{0\})\) vanishes.

Set \(L_\eta=\log(1/\eta)\) and \(L_t=\log t\). For either \(L=L_\eta\) or \(L=L_t\), take \(K=\lfloor c\sqrt{L/\log L}\rfloor\). For large \(L\) we have \(K^2\log(2K)\le c^2 L\), so a sufficiently small \(c>0\) depending only on \(S\) ensures \(L\ge C K^2\log(2K)\). Since \(\tfrac13-\beta_K=20/(3(3K+20))\), \(p_K=1-2\beta_K\) and \(\zeta_K=2(1-\beta_K)^2/(1+\beta_K)\), all exponent errors in (H.50) and (H.53) are \(O(1/K)\). Including \(\log A_K\) and the normalization in (H.54), the logarithmic error is \(O_S(K\log(2K)+L/K)=O_S(\sqrt{L\log L})\). Hence for every fixed \(S\in\tfrac12\mathbb N_{>0}\),
\[
 \begin{aligned}
 D_{0,S}^{\rm raw}(\eta)&=\eta^{-1/3}\exp\!\bigl(\pm O_S(\sqrt{L_\eta\log L_\eta})\bigr),\\
 \Sigma_{0,S}^2(t)&=t^{4/3}\exp\!\bigl(\pm O_S(\sqrt{L_t\log L_t})\bigr).
 \end{aligned}
\tag{H.55}
\]

\subsection{Discrete-time brick-wall integrable Trotterized spin-\(1/2\) XXX quantum circuit}

\subsubsection{One period, the physical current and the circle resolvent}

Fix \(0<|\tau|<\infty\) real. The two-site gate, with \(P\) the swap, is
\[
 U_{x,x+1}(\tau)=\frac{I+i\tau P_{x,x+1}}{1+i\tau}
 =\check R_{1/2,1/2}(\tau).
\]
In finite volume the one-period unitary on states is \(V(\tau)=V_{\rm odd}(\tau)V_{\rm even}(\tau)\), with each layer a product of gates on bonds of the indicated left-end parity. Write \(V=V(\tau)\) and reserve \(\mathcal U\) for the induced automorphism of observables, \(\mathcal U O=V^\dagger OV=\alpha_{\rm e}\alpha_{\rm o}O\), where \(\alpha_{\rm e/o}\) are the layer conjugations. On the infinite chain these conjugations are defined on local observables by the finitely many gates meeting their supports. They extend by trace invariance and two-site translation covariance to unitaries on both Hilbert spaces with \(p=2\). Put \(\nabla_t=\mathcal U-I\).

For \(\mathbf D=\mathbf S_1-\mathbf S_2\), \(\mathbf X=\mathbf S_1\times\mathbf S_2\), the single-gate conjugation \(\alpha_g\) satisfies
\[
 \mathbf j_g=\mathbf S_1-\alpha_g\mathbf S_1
 =\frac{\tau^2\mathbf D-2\tau\mathbf X}{1+\tau^2},\qquad
 \alpha_g\mathbf X=\frac{(1-\tau^2)\mathbf X-\tau\mathbf D}{1+\tau^2}.
\tag{H.56}
\]
These follow by expanding \(U^\dagger O U\), using \(P^2=I\), \([P,\mathbf S_1]=2i\mathbf X\), \([P,\mathbf X]=-i\mathbf D\). The current through cut \(x\) in a complete period is
\[
 \mathbf j_x=
 \begin{cases}\mathbf j_{g,x},&x\ {\rm even},\\
 \alpha_{\rm e}\mathbf j_{g,x},&x\ {\rm odd},
 \end{cases}
 \quad J_{\rm disc}=\sum_x j_x^z,\qquad
 \nabla_t\mathbf S_x=\mathbf j_{x-1}-\mathbf j_x .
\tag{H.57}
\]
Indeed \(\nabla_t=(\alpha_{\rm e}-I)+\alpha_{\rm e}(\alpha_{\rm o}-I)\), so the odd-layer transfer is evaluated after the even layer on states.

Let \(\mu_\tau\) be the circle spectral measure of \(\mathcal U\) at \(J_{\rm disc}\) for (H.3), \(-\pi<\theta\le\pi\). Define
\[
 D_\tau^{\rm raw}(\eta)=\int\frac{\eta\,d\mu_\tau(\theta)}{\eta^2+4\sin^2(\theta/2)},
 \quad Q_t^z=\sum_{l=0}^{t-1}\mathcal U^l J_{\rm disc},\quad
 \Sigma_\tau^2(t)=4\|Q_t^z\|_*^2,\qquad t\in\mathbb N .
\tag{H.58}
\]
For \(\eta=2\sinh(u/2)\) the symmetric Abel kernel \(\sum_{m\in\mathbb Z}e^{-u|m|}e^{im\theta}\) equals \(2\sinh u/(\eta^2+4\sin^2(\theta/2))\) by geometric summation. This fixes the normalization of the resolvent.

\subsubsection{Staggered scattering and the cut identity}

Put \(v_x=(-1)^x\tau/2\), \(F_s(z)=R_{s,1/2}(z)\), \(F_{s,x}(\tau)=F_s(-v_x)\). The staggering belongs to the physical sites. Both auxiliary lines have spectral parameter zero. By (H.8),
\[
 U_{12}(v_1-v_2)F_{s,2}(-v_2)F_{s,1}(-v_1)
 =F_{s,2}(-v_1)F_{s,1}(-v_2)U_{12}(v_1-v_2),
\tag{H.59}
\]
where the arguments on a vertex in this formula specify its spectral difference. The even layer exchanges the physical parameters. The odd layer sees difference \(\tau\) again and restores them in the interior. An exchange of two auxiliary rows always uses \(\mathscr R_{s,u}\).

We verify absorption in both directions. Write \(q=q_s\), \(B=q^2+\tau^2/4\), \(z=\pm\tau/2\), \(F=F_s(0)\). Then
\[
 F_s(z)^\dagger X F_s(z)
 =B^{-1}(q^2 F X F+z^2X+iqz[F,X])
\tag{H.60}
\]
for an auxiliary input. The commutator contains only \([T_a,X]\) and preserves auxiliary rank. To calculate the rank-changing part of \(F X F\) write \(\mathbf J=\mathbf L_T-\mathbf R_T\), \(\mathbf K=\mathbf L_T+\mathbf R_T\). The scalar Pauli coefficient is \(X-\mathbf J^2 X/(2q^2)\), and the coefficient of \(\sigma_a\) is
\[
 q^{-2}\left(\tfrac12 K_a-\tfrac14[\mathbf J^2,K_a]\right)X .
\]
Indeed the Pauli product gives \(\tfrac12 K_a+i\sum_{bc}\epsilon_{bca}L_{T_b}R_{T_c}\) in the numerator, and \(\mathbf J^2=2c_s-2\mathbf L_T\cdot\mathbf R_T\) gives the commutator form.

The vector \(\mathbf K\) flips rank parity, hence connects only \(\ell\pm1\). Its squared masses \(A_\ell^\pm=\sum_a\|P_{\ell\pm1}^{\rm aux}K_a X\|_2^2\) on a unit rank-\(\ell\) input are scalar by covariance. Since \(\mathbf K^2=4c_s-\mathbf J^2\) and the \(K_a\) are self-adjoint, they satisfy
\(A_\ell^-+A_\ell^+=4c_s-\ell(\ell+1)\) and
\((2\ell+1)A_\ell^+=(2\ell+3)A_{\ell+1}^-\)
by taking block traces. Starting at \(A_0^-=0\), substitution gives
\[
 A_\ell^-=\frac{\ell(4q^2-\ell^2)}{2\ell+1},\qquad
 A_\ell^+=\frac{(\ell+1)(4q^2-(\ell+1)^2)}{2\ell+1}.
\]
The coefficients in the two blocks of (H.60) are \((\ell+1)/(2B)\) and \(-\ell/(2B)\). Therefore
\[
 p_\ell^-=\frac{\ell(\ell+1)^2(4q^2-\ell^2)}{4B^2(2\ell+1)},\qquad
 p_\ell^+=\frac{\ell^2(\ell+1)(4q^2-(\ell+1)^2)}{4B^2(2\ell+1)} .
\tag{H.61}
\]
Reverse conjugation changes \(z\) to \(-z\), so both directions and both parities have precisely this matrix. Its drift is
\[
 p_\ell^- -p_\ell^+=
 \frac{\ell(\ell+1)(4q^2+\ell(\ell+1))}{4B^2(2\ell+1)}
 \ge c_\tau\ell/q^2 .
\]
Iterating the first moment and taking square roots yields \(C_\tau\sqrt{s}\,e^{-c'_\tau m/q^2}\) for the surviving norm relative to its initial value. If \(P_+\) denotes the positive-rank submatrix, the weighted maximum norm with weight \(\ell\) gives \(\rho(P_+)\le1-c_\tau/q^2\). Nonnegativity gives \(\rho(P_+)\ge(P_+)_{11}=1-(2q^2-1)/B^2\) by retaining the constant path. Thus the inverse spectral gap, in particular for reverse scattering, is \(\Theta_\tau(s^2)\). For a fixed error uniformly in the initial rank the length is again \(\Theta_\tau(s^2\log s)\). Indeed \(g(\ell)=1/(\ell+1)\) gives
\[
 \mathbb E_\ell g(k)/g(\ell)-1
 =p_\ell^-/\ell-p_\ell^+/(\ell+2)\le C_\tau/q^2
 \quad(\ell\ge1)
\]
by (H.61), using \(p_\ell^--p_\ell^+=O_\tau(\ell/q^2)\), \(p_\ell^+=O_\tau(\ell^2/q^2)\). Hence absorption by step \(m\) from \(2s\) has probability at most \(e^{C_\tau m/q^2}/(2s+1)\), giving the matching lower bound.

Use the half-chain limits preceding (H.16) with the staggered vertices to define \(\mathcal T_s(\tau)\) and \(b_{s,x}^z\). The two-sided estimate proves that the rows \(\mathcal T_s(\tau)\) are unitary on both Hilbert spaces. The row exchange gives
\([\mathcal T_s(\tau),\mathcal T_u(\tau)]=0\).
For the time intertwining retain both endpoints. Take an open interval \([a,b]\) with \(a\) even and \(b\) odd. After the two exchanges in (H.59) only the endpoint vertices differ, say \(F'_a,F'_b\). With \(G=F_b\cdots F_a\) put
\[
 D_L=F_a^\dagger F'_a,\qquad D_R=F'_b F_b^\dagger,\qquad
 VG=D_R G D_L V,\qquad V_R G=G V_L,\quad
 V_R=D_R^\dagger V,\quad V_L=D_L V .
\tag{H.62}
\]
The relation \(G^\dagger M_xG=M_x+T^z-K_x\) holds unchanged. Since \(D_R\) commutes with \(M_x\) and \(D_L\) with \(M_x+T^z\), (H.57) gives
\[
 V_R^\dagger M_x V_R=M_x-j_x^z,\qquad
 V_L^\dagger(M_x+T^z)V_L=M_x+T^z-j_x^z.
\]
Conjugating the first equality by \(G\) and subtracting gives
\[
 V_L^\dagger K_xV_L-K_x=G^\dagger j_x^zG-j_x^z .
\tag{H.63}
\]
For a local physical input away from \(b\), \(D_R\) drops out of its conjugation. The incoming \(D_L\) may be removed in the limit by stopping the row a fixed number of sites before \(a\) and tracing the auxiliary there. The error tends to zero exponentially by (H.61), while the approximation commutes with the defect and is unaffected by the omitted exterior gates when the buffer exceeds two sites. This applies equally to \(K_x\) and the row image of a local input. Taking the open-interval limit yields
\[
 [\mathcal U,\mathcal T_s(\tau)]=0,\qquad
 \nabla_t b_{s,x}^z=\mathcal T_s(\tau) j_x^z-j_x^z.
\tag{H.64}
\]
The commutation is for the induced observable dynamics. The argument uses (H.62) before sending the endpoints to infinity. An unclosed auxiliary row on a finite periodic chain would leave a gate across its seam.

The scalar Pauli coefficient in (H.60) on rank one is \(\alpha=1-1/B\), independent of the sign of \(z\). Hence, despite the two-site period,
\[
 \operatorname{tr}_0(b_{s,x}^zb_{s,y}^z)=\frac{c_s}{3}(1-1/B)^{|x-y|},
 \qquad
 \left\|\sum_x b_{s,x}^z\right\|_*^2=\frac{c_s}{3}(2B-1)\sim\tfrac23s^4 .
\tag{H.65}
\]
Here the same cancellation of the common left row as in (H.17) is taken before tracing the intervening sites. Restricting the geometric covariance to either parity gives \(\mathfrak N_2(b_{s,x}^z)\le C_\tau s^2\).

\subsubsection{Removal of the one-site current and localized primitives}

The bare gate current has \((j_g^z,S_1^z)_2=\tau^2/(4(1+\tau^2))\). Equation (H.56) gives \(\mathbf j_g=-\tau(\mathbf X+\alpha_g\mathbf X)\). Define
\[
 \mathbf C_{{\rm loc},x}=
 \begin{cases}-\tau\alpha_{\rm o}^{-1}\mathbf X_x,&x\ {\rm even},\\
 -\tau\mathbf X_x,&x\ {\rm odd},
 \end{cases}\qquad
 \mathbf j'_x=\mathbf j_x-\nabla_t\mathbf C_{{\rm loc},x}
 =
 \begin{cases}
 -\tau(\mathbf X_x+\alpha_{\rm o}^{-1}\mathbf X_x),&x\ {\rm even},\\
 -\tau(\mathbf X_x+\alpha_{\rm e}\mathbf X_x),&x\ {\rm odd}.
 \end{cases}
\tag{H.66}
\]
The opposite layer sends the endpoints into disjoint two-site spaces. Each transformed spin is traceless on its own space. Hence every word of the corrected current has at least two traceless factors in \(W_x=[x-1,x+2]\). In particular \(P_0\mathbf j'_x=P_1\mathbf j'_x=0\). Set \(\mathbf b'_s=\mathbf b_s-(\mathcal T_s-I)\mathbf C_{\rm loc}\). By (H.64),
\[
 \nabla_t\mathbf b'_s=(\mathcal T_s-I)\mathbf j',\qquad
 \mathfrak N_2((b'_{s,x})^\alpha)\le C_\tau s^2 .
\]
Here and below \(\mathcal T_s=\mathcal T_s(\tau)\).

All hypotheses of the four-site version of Lemma~H.3 now hold. In particular in (H.20) the finite window row is \(B_s=F_s(-v_{x+2})\cdots F_s(-v_{x-1})\) with the indicated site actions. Each of its four adjoints differs from the zero-parameter factor by \(O_\tau(q_s^{-1})\), whereas the old rows exchange exactly by (H.8). The rank bound is four for either starting parity, and (H.60)--(H.61) justify the isometric embeddings and the reverse estimate (H.36). Taking \(D_*=10K+100\), (H.33)--(H.38) apply separately to each cut parity with \(w=4\), \(p=2\), \(v=(j'_x)^\alpha\).

In particular the recursion for the corrected input is
\[
 \widehat{\mathbf C}^{(0)}=0,\qquad
 \widehat{\mathbf C}^{(i)}=\mathcal A_i\widehat{\mathbf C}^{(i-1)}
 -\frac1n\sum_{\ell=1}^{n-1}\sum_{a=0}^{\ell-1}\mathcal T_{s_i}^a\mathbf b'_{s_i},
 \qquad
 \mathbf C_\infty=\mathbf C_{\rm loc}+\widehat{\mathbf C}^{(K)} .
\tag{H.67}
\]
Indeed \(\mathbf j'-\nabla_t\widehat{\mathbf C}^{(0)}=\mathbf j'\). The recursion multiplies this residual by each successive average. Adding \(\mathbf C_{\rm loc}\) once at the end gives exactly \(\mathbf j-\nabla_t\mathbf C_\infty=\mathcal A_K\cdots\mathcal A_1\mathbf j'\). The truncation following (H.40) applies with \(\mathfrak N_2(\nabla_t v)\le2\mathfrak N_2(v)\) by two-site covariance and with propagation at most two. We obtain (H.41) for \(\mathbf E=\mathbf j-\nabla_t\mathbf C\) with the original physical current on both parities.

\subsubsection{The staggered Yangian contact and the discrete product rule}

From (H.56), \(\alpha_g\mathbf D=\mathbf D-2\mathbf j_g\), whence
\[
 \alpha_g(\mathbf X+\tfrac{\tau}{2}\mathbf D)=\mathbf X-\tfrac{\tau}{2}\mathbf D .
\tag{H.68}
\]
Put \(\boldsymbol\Lambda_x=-(-1)^x\tfrac{\tau}{2}\mathbf S_x\) and
\[
 F_{0,R}=\mathcal B_f(\mathbf S,\mathbf S)+\sum_x\Lambda_x^z.
\]
We first determine all contact terms by an open-interval computation. Replace the truncated bilinear part by \(\sum_{x<y}(\mathbf S_x\times\mathbf S_y)^z\) on that interval. Terms joining distinct gates of a layer group into cross products of their conserved total spins. Terms joining a gate to an unpaired exterior site are invariant for the same reason. On an odd bond the initial staggering adds \(+\tau\mathbf D/2\). Equation (H.68) flips this coefficient under the first Heisenberg layer \(\alpha_{\rm o}\). Each even bond in the interior then has \(+\tau\mathbf D/2\), so \(\alpha_{\rm e}\) restores the original staggering. The only exceptions are the unpaired endpoint terms and their images under one layer, of bounded support and norm. This argument uses the ordered sum solely as a finite algebraic identity.

For the actual truncated kernel extend \(w_r=\mathbf1_{r\ge1}f_r\) to \(\mathbb Z\). The exact multiplicative rule is
\[
 \nabla_t(AB)=(\nabla_t A)B+A(\nabla_t B)+(\nabla_t A)(\nabla_t B).
\tag{H.69}
\]
Substituting (H.57) and shifting spatial indices in the three terms produces, in order,
\[
\begin{aligned}
 w_{r-1}-w_r&=-\delta_{r,1}+d_{r-1},\\
 w_{r+1}-w_r&=\delta_{r,0}-d_r,\\
 2w_r-w_{r-1}-w_{r+1}&=\delta_{r,1}-\delta_{r,0}+d_r-d_{r-1}.
\end{aligned}
\]
The contact coefficients are exactly those for the untruncated ordered sum. On the finite open interval the same shifts are valid with zero current through the exterior cuts. Thus the terms with Kronecker deltas plus \(\nabla_t\sum_x\Lambda_x^z\) equal the endpoint contributions just computed, and vanish in (H.3). Taking the interval limit at fixed \(R\) gives
\[
 \nabla_t F_{0,R}=\mathcal B_a(\mathbf j,\mathbf S)+
 \mathcal B_b(\mathbf S,\mathbf j)+\mathcal B_c(\mathbf j,\mathbf j).
\tag{H.70}
\]

For the moment write \(Z_R^\circ\) for the expression (H.44) with \(F_0\) replaced by \(F_{0,R}\). Let \(\mathbf D_C=\nabla_t\mathbf C=\mathbf j-\mathbf E\). Suppressing boldface on the arguments of \(\mathcal B\), (H.69) and the kernel difference identities following (H.43) give
\[
\begin{aligned}
 \nabla_t\mathcal B_a(C,S)
 &=\mathcal B_a(D_C,S)+\mathcal B_c(C,j)+\mathcal B_c(D_C,j),\\
 \nabla_t\mathcal B_b(S,C)
 &=\mathcal B_b(S,D_C)+\mathcal B_c(j,C)+\mathcal B_c(j,D_C),\\
 \nabla_t\mathcal B_c(C,C)
 &=\mathcal B_c(D_C,C)+\mathcal B_c(C,D_C)+\mathcal B_c(D_C,D_C).
\end{aligned}
\]
In particular the terms quadratic in time differences, including the one in (H.70), sum to
\[
 \mathcal B_c(j,j)-\mathcal B_c(D_C,j)-\mathcal B_c(j,D_C)
 +\mathcal B_c(D_C,D_C)=\mathcal B_c(E,E).
\]
Consequently
\[
 \nabla_t Z_R^\circ=
 \mathcal B_a(E,S)+\mathcal B_b(S,E)
 -\mathcal B_c(C,E)-\mathcal B_c(E,C)+\mathcal B_c(E,E).
\tag{H.71}
\]
The last term has coefficient \(+1\). For the localized primitive, (H.41) and (H.42) give
\[
 \|\mathcal B_c(E,E)\|_*\le (CK)^{CK}R^{-3/2-2\nu_K}.
\tag{H.72}
\]
This is smaller by \(R^{-1-\nu_K}\) than the scale of the other terms in the upper bound.

One can see the necessity of this term by an exact calculation. Take \(\tau=1\), \(R=7\), and use only \(C=C_{\rm loc}\), so \(E=j'\) in (H.66). For either parity, covariance gives
\[
 (E_x^\alpha,E_{x+d}^\beta)_2
 =\delta_{\alpha\beta}g_d,\qquad
 g_d=\frac{80\delta_{d,0}+4\delta_{|d|,1}}{256}.
\]
Indeed the two summands in \(-E_x^z\) each have squared norm \(1/8\) and mutual product \(1/32\), since each endpoint retains its original spin with coefficient \(1/2\). For adjacent cuts the common Pauli words on sites \(x,x+1,x+2\), omitting identities outside, are
\(\sigma^x I\sigma^y,\sigma^y I\sigma^x,\sigma^x\sigma^z\sigma^x,\sigma^y\sigma^z\sigma^y\).
In units of \(1/16\) their coefficients in both negatives are \(1,-1,-(-1)^x,-(-1)^x\), by (H.56) and its inverse. At larger distances one of the two traceless pairs of sites is disjoint from the other cut's support. Here the two endpoints of a bilinear term are separated by at least eight sites, so no interval of four sites can intersect both endpoint intervals. Only ordered pairings contribute. With \(h_r=49c_r=\mathbf1_{8\le r\le14}-\mathbf1_{15\le r\le21}\), the squared norm omitted by deleting the last term of (H.71) is
\[
 \frac{2}{49^2}\sum_{r,u,d}h_r h_u g_d g_{d+u-r}
 =\frac{2\big(14(80^2+32)+2\cdot11\cdot640+2\cdot8\cdot16\big)}
 {49^2\,256^2}=\frac{233}{175616}>0 .
\]
The three kernel autocorrelations at lags zero, one and two are \(14,11,8\), respectively.

\subsubsection{Stable overlap and the exponent}

For an even cut only the two gate sites in \(F_{0,R}\) can pair with \(j_g^z\), giving \(X^z-\tau D^z/2\). Orthogonality and the squared norms \(1/8,1/2\) of \(X^z,D^z\) give
\[
 (j_g^z,X^z-\tau D^z/2)_2
 =-\frac{\tau}{4(1+\tau^2)}-\frac{\tau^3}{4(1+\tau^2)}
 =-\frac{\tau}{4}.
\tag{H.73}
\]
For an odd cut move \(\alpha_{\rm e}\) to the other argument as its inverse. Only terms within the union of the two even gates meeting that cut can contribute. Indeed a spin in any other even gate remains centered on that disjoint gate, and terms entirely outside have zero pairing. Within the four sites \(f_r=1\) for large \(R\). The inverse of (H.68) flips the staggering on each even gate while all terms joining the gates are invariant as a group. On the odd cut the surviving pair is again \(X^z-\tau D^z/2\). Thus (H.73) holds on each parity and hence per physical site. All separated corrections have zero pairing by centering and the finite support of the current. Choose the overall orientation
\[
 Z_R=-\operatorname{sgn}(\tau) Z_R^\circ,\qquad
 (J_{\rm disc},Z_R)_{*,0}=|\tau|/4>0.
\tag{H.74}
\]
The staggering has bounded extensive norm and the ordered spin sum has norm \(O(\sqrt R)\) by pair orthogonality. Equations (H.41)--(H.43) give \(\|Z_R\|_*\le(CK)^{CK}\sqrt R\). From (H.71)--(H.72),
\[
 \|\nabla_t Z_R\|_*
 \le (CK)^{CK}\big(R^{-1/2-\nu_K}+R^{-3/2}R^{1-\nu_K}
                         +R^{-3/2-2\nu_K}\big)
 \le (C'K)^{C'K}R^{-1/2-\nu_K}.
\]
Here \(\nabla_t^\dagger\nabla_t=2I-\mathcal U-\mathcal U^\dagger=\nabla_t\nabla_t^\dagger\). Thus (H.49) applies exactly with \(\xi=2|\sin(\theta/2)|\). Using (H.40)--(H.41) and (H.67) for the primitive, together with (H.74) and the preceding norm estimates for \(Z_R\), we obtain (H.50)--(H.53) with the same exponents and constants depending on \(\tau\). By (H.54) the measured second moment is
\[
 \Sigma_\tau^2(t)=\frac{1}{2\chi_0}\sum_{a=0}^1\sum_{r\in\mathbb Z}
 r^2\operatorname{tr}_0((\mathcal U^t S_{a+r}^z)S_a^z)=4\|Q_t^z\|_*^2 .
\]
Reflection about an even bond center preserves each gate layer and interchanges the origins, so their second moments agree. Sending \(K\) to infinity after the frequency and time limits proves
\[
 D_\tau^{\rm raw}(\eta)=\eta^{-1/3+o(1)},\qquad
 \Sigma_\tau^2(t)=t^{4/3+o(1)},\qquad z_{\rm MSD}(\tau)=3/2
 \qquad(0<|\tau|<\infty).
\]

For the circle measure, \(\mu_\tau([-r,r])=F(2\sin(r/2))\) for \(0<r<\pi\). Since \(2\sin(r/2)\sim r\) as \(r\downarrow0\), the bounds following (H.51) give \(\mu_\tau([-r,r])=r^{2/3+o(1)}\). Thus the Drude weight \(\mu_\tau(\{0\})\) vanishes.

For every fixed real \(0<|\tau|<\infty\), take \(K=\lfloor c\sqrt{L/\log L}\rfloor\) with \(c>0\) sufficiently small depending on \(\tau\). With \(L=L_\eta\) or \(L=L_t\) as in Appendix~H.1, the argument leading to (H.55) gives
\[
 \begin{aligned}
 D_\tau^{\rm raw}(\eta)&=\eta^{-1/3}\exp\!\bigl(\pm O_\tau(\sqrt{L_\eta\log L_\eta})\bigr),\\
 \Sigma_\tau^2(t)&=t^{4/3}\exp\!\bigl(\pm O_\tau(\sqrt{L_t\log L_t})\bigr),\qquad t\in\mathbb N .
 \end{aligned}
\]
The constants need not be uniform at the endpoints. At \(\tau=0\) every gate is the identity. In the pure swap limit the two sublattices move by two sites per period in opposite directions, giving ballistic displacement.

\section{Two-Sided Prethermal KPZ Superdiffusion Window in the $J_1$--$J_2$ Heisenberg Chain}
\label{app:prethermal}

\subsubsection{Statement and tracial framework}

Use \(S_x^\alpha=\sigma_x^\alpha/2\) and
\[
 h_x^\Delta=S_x^xS_{x+1}^x+S_x^yS_{x+1}^y+\Delta S_x^zS_{x+1}^z,
 \qquad H_\Delta=\sum_xh_x^\Delta,\qquad\mathcal L_\Delta A=i[H_\Delta,A].
\]
Write \(h_x=h_x^1=\mathbf S_x\cdot\mathbf S_{x+1}\), \(H_{\rm XXX}=H_1\), and \(\mathcal L=\mathcal L_1\). In this subsection a subscript \(\lambda\) labels the coupling in the family
\[
 H_\lambda=H_{\rm XXX}+\lambda V,\quad V=\sum_x v_x,\quad
 v_x=\mathbf S_x\cdot\mathbf S_{x+2},\qquad
 \mathcal L_\lambda=\mathcal L_0+\lambda\mathcal V,\quad
 \mathcal L_0=\mathcal L,\quad \mathcal V=i[V,\cdot].
\]
Put \(\mathbf j_x=\mathbf S_x\times\mathbf S_{x+1}\) and \(\mathbf u_x=\mathbf S_x\times\mathbf S_{x+2}\). The spin commutation relations give
\[
 \mathcal L_0\mathbf S_x=\mathbf j_{x-1}-\mathbf j_x,\qquad
 \mathcal V\mathbf S_x=\mathbf u_{x-2}-\mathbf u_x,\qquad
 \mathbf j_{\lambda,x}=\mathbf j_x+\lambda\mathbf j_{V,x},
 \quad \mathbf j_{V,x}=\mathbf u_{x-1}+\mathbf u_x .
\]
Thus \(\mathcal L_\lambda\mathbf S_x=\mathbf j_{\lambda,x-1}-\mathbf j_{\lambda,x}\). Also \(j_x^z=S_x^xS_{x+1}^y-S_x^yS_{x+1}^x\) satisfies \(\mathcal L_\Delta S_x^z=j_{x-1}^z-j_x^z\) for every \(\Delta\). Abbreviate the extensive \(z\)-currents by \(J=J^z,\ U=U^z,\ J_\lambda=J+2\lambda U\).

Let \(\tau\) denote the normalized product trace, \(\|X\|_2^2=\tau(X^\dagger X)\), and \(\theta_x\) translation by \(x\). For centered local densities \(v,w\) with formal sums \(A,B\), set
\[
 (A,B)_{*,0}=\sum_x\tau(v^\dagger\theta_x w),\qquad
 \mathfrak N(v)=\sup_{0\ne a\in c_{00}(\mathbb Z)}
 \frac{\|\sum_x a_x\theta_xv\|_2}{\|a\|_{\ell^2}}.
\]
The first form is the limit of the inner product of interval sums divided by their length. Quotienting its null space and completing gives the space of extensive observables. Distinct translation classes of nonempty Pauli strings are orthonormal there. In particular
\[
 \chi_0=\tfrac14,\quad \|J\|_{*,0}^2=\|U\|_{*,0}^2=\tfrac18,\quad (J,U)_{*,0}=0.
\]
For support in an interval of length \(l\), the translate Gram matrix has bandwidth at most \(l\), whence
\[
 \|A\|_{*,0}\le\mathfrak N(v)\le\sqrt{2l+1}\|v\|_2,\qquad
 \mathfrak N(\mathcal L_0v)+\mathfrak N(\mathcal Vv)
 \le C(l+4)^{3/2}\|v\|_2.                                      \tag{I.1}
\]
The second estimate counts interaction terms meeting the interval. Vector estimates are componentwise.

The finite-range Lieb--Robinson bound \cite{LiebRobinson1972} gives operator norm approximations to a time-evolved local density on its \(m\)-site enlargement with error \(C_v e^{c|t|-\gamma m}\). Summing successive differences by (I.1) gives strong continuity in the extensive space. Translation covariance and trace invariance give unitarity there, first for local vectors by the absolutely convergent correlation sum and then by completion. Write \(d\mu_{0,\lambda}\) for the spectral measure of \(-i\mathcal L_\lambda\) at \(J_\lambda\). Tracial cyclicity makes the correlation even, so
\[
 \begin{split}
 D_{0,\lambda}^{\rm raw}(\eta)
 &=\int_0^\infty e^{-\eta t}(J_\lambda(t),J_\lambda)_{*,0}\,dt
 =\int_{\mathbb R}\frac{\eta}{\omega^2+\eta^2}\,d\mu_{0,\lambda}(\omega),\\
 M_\lambda(t)&=\|Q_t^z\|_{*,0}^2
 =\int_{\mathbb R}\frac{4\sin^2(\omega t/2)}{\omega^2}\,d\mu_{0,\lambda}(\omega),
 \qquad Q_t^z=\int_0^t J_\lambda(u)\,du,\\
 \Sigma_\lambda^2(t)&=4M_\lambda(t)
 =\chi_0^{-1}\sum_x x^2\tau(S_x^z(t)S_0^z).
 \end{split}                                                     \tag{I.2}
\]
Indeed, continuity at both times and stationarity give the discrete Laplacian of the cut-current correlation as the second time derivative of the spin correlation. Summation against \(x^2\) gives twice the extensive current correlation. The initial second moment and its first derivative vanish by the product trace and cyclicity. Locality justifies the differentiations and summations. At zero inverse temperature the Kubo--Mori--Bogoliubov inner product is tracial and \(\mathscr D(\eta)=4D^{\rm raw}(\eta)\).

Theorem~I.1 proves the prethermal $J_1$--$J_2$ window summarized in Eq.~\eqref{eq:prethermal-window} of Sec.~\ref{sec:superuniv} (with $T=1/\eta$, $\eta_0=T_\varepsilon^{-1}$).

\textbf{Theorem~I.1.} For each \(0<\varepsilon<1\) there are positive \(c_\varepsilon,C_\varepsilon,\lambda_0,\eta_0,t_0\) such that for \(0<|\lambda|\le\lambda_0\),
\[
 \begin{array}{ll}
 c_\varepsilon\eta^{-1/3+\varepsilon}
 \le D_{0,\lambda}^{\rm raw}(\eta)
 \le C_\varepsilon\eta^{-1/3-\varepsilon},
 &|\lambda|^2\le\eta\le\eta_0,\\[2mm]
 c_\varepsilon t^{4/3-\varepsilon}\le\Sigma_\lambda^2(t)
 \le C_\varepsilon t^{4/3+\varepsilon},
 &t_0\le t\le|\lambda|^{-2+\varepsilon}.
 \end{array}                                                     \tag{I.3}
\]
At \(\lambda=0\), writing \(L=\log T\) and taking \(T\) large, both \(T^{-1/3}D_{0,0}^{\rm raw}(1/T)\) and \(T^{-4/3}\Sigma_0^2(T)\) lie between \(\exp(-C\sqrt{L\log L})\) and \(\exp(C\sqrt{L\log L})\). Here the KPZ designation refers to the dynamical exponents. In particular \(\log\Sigma_0^2(T)/\log T\to4/3=2/z_{\rm MSD}\), so \(z_{\rm MSD}=3/2\).

\subsubsection{A single scattering map}

Let \(\mathbf T\) be the irreducible spin-\(s\) matrices, \(s\in\frac12\mathbb N,\ s>0\), with normalized auxiliary trace. Put
\[
 q_s=s+\tfrac12,\qquad c_s=s(s+1),\qquad
 F_{s,x}=\frac{\frac12+\boldsymbol\sigma_x\cdot\mathbf T}{q_s},
 \qquad W_{x,l}=F_{s,x}\cdots F_{s,l}.
\]
The two total spins give eigenvalues \(1,-1\) for \(F_{s,x}\). For \(X\) supported to the left of or at \(x\), define
\[
 \mathcal T_s X=\lim_{l\to-\infty} W_{x,l}^\dagger XW_{x,l},
 \qquad b_{s,x}^a=\lim_{l\to-\infty} W_{x,l}^\dagger T^a W_{x,l}.
                                                               \tag{I.4}
\]
The limits are purely physical in tracial \(L^2\).

On spin-\(s\) matrices let \(D_a X=[T^a,X]\), \(A_a X=\{T^a,X\}/2\), and \(D^2=\sum_aD_a^2\). Under rotations the matrix space is the orthogonal sum of angular momenta \(\ell=0,\ldots,2s\), each once, as seen by lowering from \((T^x+iT^y)^\ell\) and summing dimensions. Call \(\ell\) the rank and write \(c_\ell=\ell(\ell+1)\). Identify these spaces isometrically with spherical harmonics of the same degrees on the unit sphere with uniform probability measure. Write \(n_a\) for coordinate multiplication and \(P_\ell\) for degree projections. Phases may be chosen so that
\[
 P_{\ell'} A_a P_\ell
 =q_s\sqrt{1-\frac{(c_{\ell'}-c_\ell)^2}{16q_s^2}}\,
 P_{\ell'}n_a P_\ell,\qquad \ell'=\ell\pm1,                     \tag{I.5}
\]
and all other blocks vanish. Indeed \(A\) transforms as a vector, and \(\sum_aD_a A_a=0\) excludes the same-rank block by multiplicity one in the spin-one tensor product. The upward and downward squared norms of coordinate multiplication, summed over \(a\), are \((\ell+1)/(2\ell+1)\) and \(\ell/(2\ell+1)\). Their sum is one, and self-adjointness relates the upward trace in degree \(\ell-1\) to the downward trace in degree \(\ell\), starting with zero downward trace in degree zero. For \(A\) the same recursion has sum \(c_s-c_\ell/4\), since \(A^2+D^2/4=c_s\). Its solution multiplies those weights by \(q_s^2-(\ell+1)^2/4\) and \(q_s^2-\ell^2/4\), respectively. This proves (I.5).

For an auxiliary input \(X\) and a fresh identity physical site,
\[
 F_{s,x}XF_{s,x}
 = X-\frac{D^2X}{2q_s^2}
 +\frac1{q_s^2}\sum_a\sigma_x^a
 \left(A_a-\tfrac12[D^2,A_a]\right)X .
\]
This follows by expanding \(X-[F_{s,x},[F_{s,x},X]]/2\). The squared masses in successive ranks follow a Markov chain, since the pulled-back output projections commute with rotations and are scalar on each input rank. With \(d=2q_s\) the probabilities of descending and ascending are
\[
 p_\ell^-=\frac{(\ell+1)^2\ell(d^2-\ell^2)}{4q_s^4(2\ell+1)},
 \qquad
 p_\ell^+=\frac{\ell^2(\ell+1)(d^2-(\ell+1)^2)}{4q_s^4(2\ell+1)} .
\]
The remaining probability stays at \(\ell\). These formulas allow passive tensor factors. In particular
\[
 p_\ell^- -p_\ell^+\ge c\ell/q_s^2,\qquad
 \mathbb E(c_{\ell'}-c_\ell\mid\ell)=-\frac{c_\ell^2}{2q_s^4}.
                                                               \tag{I.6}
\]
The probability of remaining outside rank zero after \(m\) fresh sites is at most \(2s e^{-cm/q_s^2}\), by iterating the first moment of the rank. Rank zero propagates unchanged. Tracing out the auxiliary spin after \(m\) extra sites thus gives a physical approximation with error at most
\[
 C\sqrt{1+s}\,e^{-cm/q_s^2}\|X\|_2                              \tag{I.7}
\]
for any input on the initial interval and the auxiliary space. This bounds the error to the infinite limit because later gates preserve the complementary norm. The approximations contract the operator norm.

The resulting prefix embedding preserves products, adjoints and trace by bounded \(L^2\) convergence. In particular \(\mathcal T_s\) is an isometry commuting with translations. Its inverse is the reflected construction with the gates applied in reverse order. On a finite interval the two conjugations are adjoints, so the infinite isometries are adjoints by testing against local observables and using (I.7) at opposite ends. Thus both are onto. In particular \(\mathfrak N(\mathcal T_sX)=\mathfrak N(X)\). The fresh-site partial trace on rank one has eigenvalue \(1-q_s^{-2}\), which gives
\[
 \tau(b_{s,0}^z b_{s,r}^z)=\frac{c_s}{3}(1-q_s^{-2})^{|r|},
 \qquad \mathfrak N(b_s^a)\le C s^2 .
\]
Conservation of \(\mathbf T+\mathbf S_x\) by \(F_{s,x}\) gives
\[
 \mathbf b_{s,x}-\mathbf b_{s,x-1}=\mathbf S_x-\mathcal T_s\mathbf S_x .
                                                               \tag{I.8}
\]

\subsubsection{Separation of scattering powers}

We prove the averaging estimate used below. The details of its dependence on the number of scales will also give the sub-power envelopes. Throughout this construction \(R\) is a large integer. Choose
\[
 2\le k\le c_0\sqrt{\log R/\log\log R},\quad
 n=\lfloor(R/100)^{1/(k+10)}\rfloor,\quad s_1=n^4,\quad
 s_{i+1}=\lceil n^{1/2+1/k}s_i\rceil,\quad
 h=\lceil100\log R\rceil,\quad N=\lfloor n/h\rfloor .
                                                               \tag{I.9}
\]
The absolute \(c_0>0\) can be made small enough that \(n^{1/k}\) dominates any fixed polynomial in \(\log R\) specified in the estimates below. Uniformly,
\(s_i\le 2n^{4+(i-1)(1/2+1/k)}\) by summing the rounding errors, and \(ns_k^2\le 4n^{k+10-2/k}\).

For spins \(s,t\) let \(R_{s,t}\) act by \((-1)^{s+t-j}\) on the total spin \(j\) of the pair. It is a self-adjoint unitary. It interchanges the two auxiliary rows at each physical site,
\[
 R_{s,t}F_{s,x}F_{t,x}R_{s,t}=F_{t,x}F_{s,x}.                  \tag{I.10}
\]
Indeed in the product the scalar part depends only on \(\mathbf T_s\cdot\mathbf T_t\), and the vector part is proportional to \((\mathbf T_s+\mathbf T_t)/2+i\mathbf T_s\times\mathbf T_t\). The cross product is proportional to the commutator of the total Casimir with \(\mathbf T_t\), hence has only adjacent-spin blocks by the vector selection rule. Conjugation reverses its sign. Moving gates on disjoint factors past one another gives the row identity. For \(t=1/2\), \(R_{s,t}=F_{s,x}\). In particular the physical automorphisms commute, by (I.7) and auxiliary trace invariance.

For an ordered list \(w=(t_1,\ldots,t_m)\) write \(\mathcal T_w=\mathcal T_{t_m}\cdots\mathcal T_{t_1}\). Keep the physical bond \(0,1\) separate. On auxiliary matrices and this bond define \(\iota_w\) by conjugation \(X\mapsto W^\dagger X W\) with \(W=W_{t_1}\cdots W_{t_m}\), each row ending at site \(-1\), in the infinite-prefix limit. This is a tracial isometry by successive use of (I.7), first on simple tensors, then by linearity. Equal finite left endpoints give the same limit by truncating the inner rows first and using isometry on their errors. Empty auxiliary factors may be prepended without changing the image. With \(G_s=F_{s,1}F_{s,0}\),
\[
 \mathcal T_s\iota_w(X)=\iota_{w,s}(G_s^\dagger XG_s).
\]
Thus \(j=j_0^z\) gives \(\mathcal T_wj=\iota_w(X_w)\), where \(X_w\) is obtained by successive two-site conjugations. In the ordering of the auxiliary factors followed by the two physical sites, every prefix of \(X_w\) has rank at most four under simultaneous rotations of that prefix. In fact the total rank is one, and immediately after the first \(b\) conjugations the first \(b\) auxiliaries have rank at most three by coupling to the two physical sites. Subsequent conjugations leave that prefix untouched.

\textbf{Lemma~I.2.} Let \(w,v\) have at most \(kn\) entries each from (I.9), all strictly smaller than \(s=s_i\). For every integer \(a\ge h\),
\[
 \left|\langle\mathcal T_wj,\mathcal T_s^a\mathcal T_vj\rangle_2\right|
 \le R^{-10}.                                                    \tag{I.11}
\]

\textbf{Proof.} Use the common list \(u=(v,w)\). The left input is \(X_w\) with \(v\) empty, and the right input can be written \(\iota_u(Y)\) by prepending \(w\) to \(v\) and using (I.10) to reorder. Its norm is \(\|j\|_2\). Moving a new \(s\) to the beginning of \(u\) and taking its trace compresses \(\mathcal T_s\) to
\[
 M X=\operatorname{tr}_s(B G_s^\dagger XG_s B^\dagger),\qquad
 B=R_{u_1,s}\cdots R_{u_{|u|},s}.
\]
For repeated powers, each fresh spin is moved through \(u\) only, leaving the preceding fresh spins on the left. The new conjugation acts trivially on the preceding fresh spins, so their partial trace commutes with it. Inducting on \(a\) and using the tracial isometry of the common enlarged list gives
\[
 \langle\iota_u(X),\mathcal T_s^a\iota_u(Y)\rangle_2
 =\langle X,M^aY\rangle_2,\qquad
 M^*X=\operatorname{tr}_s(G_s B^\dagger X B G_s^\dagger).
\]
Thus it suffices to bound \((M^*)^h X_w\), since \(M\) is contractive. In \(M^*\) the gates act by conjugation first on the identity factors indexed by \(v\), with the fresh spin also in the identity, then in order on \(w,0,1\), followed by normalized trace of \(s\). The empty factors therefore remain empty.

Here are quantitative details of the compression. They are included to control long lists even when their length exceeds the ratio of consecutive spins. Denote the active list by \(t_1,\ldots,t_b\), including the two spins \(1/2\) at the end, and put
\[
 \delta=\max_j q_{t_j}/q_s\le C n^{-1/2-1/k},\qquad
 d_0=\lceil100(k+10)^2\rceil .
\]
On the matrix space of the fresh spin use (I.5), with spherical variable \(\mathbf n\). On the old factors write \(D_j,A_j\) for their triples of commutator and half-anticommutator operators. The ideal gate is multiplication by the rotation \(\exp(i\pi\mathbf n\cdot D_j)\). The whole ideal row acts by simultaneous rotation about \(\mathbf n\) through \(\pi\). Compressing to constant harmonics of the fresh spin gives \(-1/3\) times the identity on total rank one, since the rotational average of \(2\mathbf n\mathbf n^{\mathsf T}-I\) is \(-I/3\).

We justify an expansion of the true row around this rotation. A term of positive order \(r\) at one site will have norm at most
\[
                    (P\delta)^r,\qquad P=C(1+d_0)^C,             \tag{I.12}
\]
on the low ranks occurring below. A term of order one reverses the rank parity of that old factor. The distinction between orders one and two is essential.

Write \(q=q_s,\ t=t_j,\ Z=\mathbf T_s\cdot\mathbf T_t\), and let \(Z_L,Z_R\) be left and right multiplication. The conjugation gate is the time-\(\pi\) exponential with generator \(iH_j\), where
\[
 H_j=q\left[\sqrt{1+(c_t+2Z_L)/q^2}
             -\sqrt{1+(c_t+2Z_R)/q^2}\right].
\]
This follows by evaluating the square root of the total Casimir plus \(1/4\). The two arguments added to 1 commute and have norm at most \(C\delta\). Factor their difference in the binomial series. The degree \(m\ge1\) contribution is
\[
 2 {1/2\choose m}\,\frac{Z_L-Z_R}{q}
 \sum_{d=0}^{m-1}
 \left(\frac{c_t+2Z_L}{q^2}\right)^d
 \left(\frac{c_t+2Z_R}{q^2}\right)^{m-1-d},
 \qquad
 \frac{Z_L-Z_R}{q}=\frac{A_s}{q}\cdot D_j+
                         \frac{A_j}{q}\cdot D_s.                 \tag{I.13}
\]
On spherical harmonics, expand \(A_s^a/q\) by (I.5) as
\[
 \sum_{p\ge0}{1/2\choose p}\frac{(-1)^p}{(16q^2)^p}
               (\operatorname{ad}_{D_s^2})^{2p}(n_a).
\]
This identity is used on degrees below \(2s\). Assign order one to \(q^{-1}\), \(A_j/q\), \(D_j/q\), and \(D_s/q\) when these are written as factors, order two to \(c_t/q^2\), and order \(2p\) to the displayed spherical correction. In \(Z_{L,R}/q^2\) use \((A_s/q\pm D_s/(2q))\cdot(A_j/q\pm D_j/(2q))\). The zeroth term is \(H_j^0=\mathbf n\cdot D_j\). At first order the sum in the \(m=2\) term uses \(Z_L+Z_R\), whose \(D_s\cdot D_j\) part is of second order after division by \(q^2\). In fact the whole first-order contribution is
\[
 H_j^{[1]}=q^{-1}\big(A_j\cdot D_s-
                 (\mathbf n\cdot D_j)(\mathbf n\cdot A_j)\big).
\]
Every term contains exactly one \(A_j\) and otherwise preserves the old rank parity, proving the reversal by (I.5).

For clarity we give the rank and remainder bounds for iterating this expansion. Work in the interaction picture of the ideal row, so at site \(j\) and angle \(0\le u\le\pi\) the preceding unitary is
\[
 U_0=\exp(i\pi\mathbf n\cdot\textstyle\sum_{l<j}D_l)
                     \exp(iu\mathbf n\cdot D_j).
\]
Conjugating \(A_j,D_j\) by \(U_0\) rotates their components by a matrix polynomial of degree at most two in \(\mathbf n\). Conjugating \(D_s\), the angular derivative on the sphere, adds linear combinations of \(\sum_{l<j}D_l,D_j\) with polynomial coefficients of bounded degree. Indeed differentiating the rotation matrix \(O(\mathbf n,u)=\cos u\,I+(1-\cos u)\mathbf n\mathbf n^{\mathsf T}+\sin u\,[\mathbf n]_\times\) gives the infinitesimal matrix \(O^{-1}\partial O\), of degree at most four for an angular derivative. Its representation is linear in the rotation generators. These observations apply also to the nested commutators in (I.13). Consequently each order \(r\ge1\) in the interaction picture raises any old prefix rank and the spherical degree by at most \(C r\). Indeed a single vector operator on a site or a sum over a prefix has tensor rank at most one under rotations of any specified prefix, and coordinate multiplication changes spherical degree by at most one. It also changes parity only on the site of insertion. The full ideal row preserves every old prefix rank and parity. Its compression at the end resets the spherical degree to zero. At each order the contracted expressions in (I.13) and the angular Casimirs are invariant under simultaneous rotations including the fresh spin. Thus each complete compressed term preserves total rank one, also with intermediate old parity projections, which commute with those rotations.

Before order \(2d_0\) is reached these bounds restrict all prefix ranks and spherical degrees to \(C(1+d_0)\). Individual ranks are bounded by the sum of two adjacent prefix ranks. Passing to the original picture during one gate also costs only \(C(1+d_0)\) degrees, since a rotation matrix in rank \(l\) is a polynomial of degree at most \(2l\) in \(\mathbf n\), by its realization on tensors of degree \(l\). Thus no spherical cutoff is encountered. Each \(D\) on these spaces costs at most \(C(1+d_0)\), and \(\|A_j\|\le C q_t\). Formula (I.13) now gives (I.12). More explicitly, for a truncation before order \(p\le d_0\), the terms \(m>p\) are bounded by \(C(1+d_0)\sum_{m>p}m(C\delta)^{m-1}\), placing the commuting difference on the input. For \(m\le p\), the spherical series on the intervening degrees has geometric tail with ratio \(C(1+d_0)^2/q^2\) by (I.5). Expanding products costs at most \(C^{r+1}\) choices at order \(r\) by counting compositions of the order and the component indices. These estimates bound the discarded part by \((P\delta)^p\) with a larger absolute power in \(P\). They also prove (I.12) for each retained order. The ideal unitaries can be extended to the full sphere, with the true generator extended by zero outside the spin matrix space. Only the low-degree inputs enter the remainder estimates.

To specify the ordered expansion, concatenate the \(b\) angle intervals into \(0\le v\le b\pi\). At \(v=(j-1)\pi+u\) let \(K(v)=U_0^\dagger(H_j-H_j^0)U_0\). The interaction propagator \(Y(v_2,v_1)\) satisfies
\[
 Y(v_2,v_1)=I+\mathrm i\int_{v_1}^{v_2}Y(v_2,v)K(v)\,dv.
\]
For a remaining order budget \(p\), split \(K\) into the orders \(1,\ldots,p-1\) and a remainder of norm at most \((P\delta)^p\) on the incoming ranks. For an order \(r<p\) iterate the identity on the left propagator with budget \(p-r\). For the remainder keep the left propagator intact. At a row end multiply by the full ideal rotation and project the fresh harmonics to constants. Continue with the remaining budget through the next row, or retain all subsequent exact compressed rows after a remainder. This finite iteration gives the ordered products and a single final remainder on each stopped path.

We detail the summation over sites. Decompose the old factors other than the two physical sites by the parities of their ranks. On vectors with at most \(b_0\) odd factors, the sum of order-one insertions over any interval of sites has norm at most
\[
 C P\delta\sqrt{(b+1)(b_0+1)} .
\]
For an insertion creating an odd factor, each output parity pattern has at most \(b_0+1\) possible predecessors, and each input has at most \(b\) successors. For removal interchange these two bounds. Cauchy--Schwarz over predecessors followed by summation over outputs proves the estimate. The last two sites cost \(2P\delta\). This reasoning also controls ordered products, as follows. Expand by iterated Duhamel integration in the interaction picture and split the integration according to the row of each insertion. Fix ordered angles within sites, orders \(r_1,\ldots,r_l\) of sum \(d\), rows, and creation or removal at each first-order insertion. Splitting each higher-order (\(r\ge2\)) insertion into its parity-preserving and parity-flipping parts, for a given input parity pattern the number of admissible site-and-parity sequences is bounded by the product of the successor bounds, using \(2b\) for each higher order. In reverse order use the predecessor bounds, likewise with factor \(2b\) at each higher order. Dropping the ordering restrictions only enlarges these counts. If \(N_+\) and \(N_-\) bound the numbers of paths out of one input pattern and into one output pattern, respectively, the sum of the path operators \(L_\gamma\) obeys
\[
 \sum_{\beta}\left\|\sum_{\gamma:\,\mathrm{end}(\gamma)=\beta}
       L_\gamma X_{\mathrm{start}(\gamma)}\right\|_2^2
 \le N_-(P\delta)^{2d}\sum_\gamma\|X_{\mathrm{start}(\gamma)}\|_2^2
 \le N_-N_+(P\delta)^{2d}\|X\|_2^2 .
\]
Here \(X_\alpha\) is the orthogonal component in pattern \(\alpha\). Thus a first-order insertion costs at most \(C\sqrt{(b+1)(b_0+1)}\) in counting paths, including the option of either physical site. An insertion of order \(r\ge2\) costs at most \(2b\le 2(b+1)^{r/2}\). This estimate holds with the angle-order indicators retained, since they have modulus at most one. Each angle integral costs at most \(\pi\), there are at most \(h^l\) row choices and at most \(2^d\) compositions. Projections to constant harmonics at row ends are contractions preserving old parity. For inputs with at most \(d_0\) odd factors and \(d<d_0\), we may always use \(b_0=2d_0\). The resulting bound for order \(d\) is
\[
 \kappa^d,\qquad
 \kappa=C h(1+d_0)^C\sqrt{b+1}\,\delta\le n^{-1/(2k)}.        \tag{I.14}
\]
Here \(b\le kn+2\), and \(c_0\) in (I.9) is chosen sufficiently small. For the stopped expansion, after a prefix of order \(d<d_0\) retain orders below \(d_0-d\) at the next insertion and leave the exact propagator after its remainder. For that last position use the triangle inequality over at most \(hb\) choices and integrate over its angle. The preceding path bound holds with that position fixed. Unitarity of the remaining propagation and contractivity of the traces give a total stopped error at most \(C d_0 h(b+1)\kappa^{d_0}\). This argument uses no rank bound on an output of the exact remainder.

Finally \(X_w\) has at most \(d_0\) odd auxiliary factors up to an error at most \(2(Ckn/s_1)^{d_0}\). Indeed each new two-site conjugation starts from the identity on that spin. Its odd projection has norm at most \(C/t\) as a map on such inputs. To see this, expand the four factors of \(F\). Terms containing the scalar numerator cost \(O(1/t)\). Reversing the order of four normalized spin matrices costs \(O(1/t)\) by their commutation relations. The linear transpose conjugated by the spin rotation through \(\pi\) about the \(y\)-axis sends \(T^a\) to \(-T^a\) and acts on rank \(\ell\) by \((-1)^\ell\), as is seen on the highest weight and by covariance. Hence the odd part of the four-matrix term has the same bound. Later gates leave this factor untouched. Summing over the first \(d_0\) odd positions gives the claimed error. These parity projections commute with all prefix Casimirs.

In a term of order \(d<d_0\) at least \(h-d\) rows are ideal, each giving the scalar \(-1/3\) after compression. These factors may be extracted before counting paths, since each complete compressed row preserves total rank one. The bound for the norm is therefore
\[
 \|j\|_2\sum_{d<d_0}3^{-h+d}\kappa^d
 +C d_0 h(b+1)\kappa^{d_0}+2(Ckn/s_1)^{d_0}\le R^{-10}
\]
for all sufficiently large \(R\), by (I.9) and (I.14). This proves the lemma. \(\square\)

\subsubsection{Uniform control over momentum}

Define \(A_i=N^{-1}\sum_{a=0}^{N-1}\mathcal T_{s_i}^{ah}\), \(E_i=A_i\cdots A_k j\), \(E_{k+1}=j\), and \(H_i=N^{-(k-i+1)/2}\). In any pair of distinct words cancel common powers by commutativity and unitarity. At the largest remaining spin the excess power is at least \(h\). Putting this excess on the right in (I.11) gives
\[
 \|E_i\|_2^2\le H_i^2\|j\|_2^2+R^{-10},\qquad \|E_i\|_2\le C H_i .
                                                               \tag{I.15}
\]
We need the corresponding estimate for \(\mathfrak N(E_1)\). Let \(\Pi_m\) select Pauli strings nontrivial at exactly \(m\) of sites \(0,1\), and let \(\Pi_{\le1}=\Pi_0+\Pi_1\). One gate on an initially traceless physical letter with arbitrary auxiliary coefficient \(Y\) has identity coefficient after conjugation equal to a linear combination of
\[
 q_s^{-2}\left(\tfrac12\{T^a,Y\}
              +i\sum_{b,c}\epsilon_{bac}T^bYT^c\right).
\]
For arbitrary \(Y\) the second term need not be small. In the two-site application the incoming auxiliary coefficient at the first site is the identity, and at the second it is a polynomial of degree at most two in \(\mathbf T/q_s\) with bounded coefficients. Commuting \(T^b\) past that polynomial and antisymmetrizing costs at most \(C/s\) after division by \(q_s^2\). If the first letter has already been erased, its coefficient is a polynomial with the additional factor \(C/s\). This proves bounds \(C/s\) for losing at least one of two letters or the sole remaining letter, and \(C/s^2\) for losing both at once. More precisely the bounds are operator norms in tracial \(L^2\) between the indicated input and output subspaces, since the sixteen physical basis coefficients are orthogonal on input, and all subsequent prefix gates are isometries acting away from the bond. The subspace with neither letter is invariant. Iterating at most \(n\) times and averaging gives, for \(u_i=\|\Pi_{\le1}E_i\|_2,\ v_i'=\|\Pi_0 E_i\|_2\),
\[
 u_i\le u_{i+1}+C(n/s_i)H_{i+1},\qquad
 v_i'\le v_{i+1}'+C(n/s_i)u_{i+1}+C(n/s_i)^2H_{i+1}.
\]
Here \(u_{k+1}=v_{k+1}'=0\). Since \(\sqrt N s_i/s_{i+1}\le n^{-1/k}\), geometric summation yields
\[
 u_i\le C(n/s_i)H_{i+1},\qquad v_i'\le C(n/s_i)^2H_{i+1}.       \tag{I.16}
\]

Let \(P_{\le x}\) denote physical conditional expectation onto sites at most \(x\). The differences \(P_{\le x}-P_{\le x-1}\) are mutually orthogonal. For a centered vector with rightmost nonidentity letter restricted to \(l\) possible positions, \(\mathfrak N\le\sqrt l\,\|\cdot\|_2\) by splitting into these differences and using orthogonality of the translates of each difference. Put
\[
 l_0=0,\qquad l_i=\lceil C_*kns_i^2\log R\rceil .
\]
The projection of \(E_1\) onto positions \(\le-1-l_{i-1}\) has norm at most \(v_i'+R^{-20}\). For \(i=1\) this is immediate. Otherwise test against a unit vector in that half-chain and transfer \(A_1,\ldots,A_{i-1}\) to its adjoint side. Each inverse row extends the right endpoint by at most \(C_*s_j^2\log R\) up to the error (I.7). The bound is uniform in the length of the input, by density also for half-chain vectors. The accumulated error is at most \(R^{-20}\) for sufficiently large \(C_*\), and the approximating vector lies to the left of the original bond. For distances beyond \(l_k\) apply the same argument to all rows with widths multiplied by \(m=1,2,\ldots\) at distance \(m l_k\), obtaining \(R^{-20m}\) since \(\Pi_0j=0\).

Separating the two original sites, the successive position intervals, and the remaining tail now gives
\[
 \mathfrak N(E_1)\le C H_1+
 C\sum_{i=1}^k\sqrt{l_i}\,(n/s_i)^2 H_{i+1}+O(R^{-15})
 \le C N^{-k/2}.                                                \tag{I.17}
\]
Indeed the ratio of the \(i\)-th summand to \(H_1\) is bounded by
\(C\sqrt{k\log R}\, n^{5/2} N^{i/2}/s_i \le C\sqrt{k\log R}\,n^{-1-(i-1)/k}\).
In particular there is no factor proportional to the square root of the full range in (I.17).

\subsubsection{The exchange identity and its first variation}

Use \(\mathrm i=\sqrt{-1}\) to distinguish the imaginary unit from a site index. Let \(P_i\) interchange physical sites \(i,i+1\), \(Q_i=\mathrm i[P_i,P_{i+1}]\), \(P=\sum_iP_i,\ Q=\sum_iQ_i\). Suppress \(s\) and let
\[
 B_i=W_{i-1}^\dagger(F_i/q_s)W_{i-1}
 =\frac{I}{2q_s^2}+\frac{\boldsymbol\sigma_i\cdot\mathbf b_{s,i-1}}{q_s^2},
 \qquad p_i=-\mathrm i[P_i,B_i],\qquad p=\sum_i p_i .
\]
The prefix notation means (I.4). Formal sums with constant parts or linear position weights are used as derivations on local tests, modulo scalars. For fixed \(s\) this convention also permits the commutators below. Indeed expand each bounded density into successive local conditional expectations and their differences. Their operator norms are bounded and their \(L^2\) norms decrease exponentially by (I.7). In any nested commutator meeting a fixed test, the supports must form a connected family with that test. For given maximum enlargement \(m\), the number of positions and any linear weight are polynomial in \(m\), whereas the largest shell gives exponential decay in \(L^2\). This proves absolute convergence and allows reindexing, also after scattering a local identity.

We claim
\[
 \mathcal T_sP_i=P_i+B_i-B_{i+1},\qquad
 \mathcal T_sQ_i=Q_i+p_i-p_{i+1},\qquad
 [Q,\sum_i B_i]=0.                                              \tag{I.18}
\]
For the first equality set \(A=F_i,\ B=F_{i+1},\ P_*=P_i,\ q=q_s\). Then \(A^2=B^2=I,\ P_*A=BP_*\), and
\([A,B]P_*=(B-A)/q\) by Pauli multiplication. Hence
\([P_*,BA]=BA(A-ABA)/q\). Conjugating by the preceding prefix proves the first equality. In particular \(\mathcal T_s H_{\rm XXX}=H_{\rm XXX}\) as derivations, and \([\mathcal L_0,\mathcal T_s]=0\). By (I.8) and continuity the difference \(\mathcal L_0\mathbf b_{s,x}-\mathcal T_s\mathbf j_x+\mathbf j_x\) is independent of \(x\). A centered, translation-invariant \(L^2\) vector vanishes, since disjoint translates of centered local approximants are orthogonal. Thus
\[
                 \mathcal L b_{s,x}^z=\mathcal T_sj_x^z-j_x^z.  \tag{I.19}
\]

For the remaining identities it suffices to differentiate finite prefixes. Put \(F_i(u)=(F_i+\mathrm i uI)/\sqrt{1+u^2}\) and define \(B_i(u)\) with this prefix and central insertion \(F_i/[q(1+u^2)]\). The first equality of (I.18) holds with this deformation, by multiplication using the same three relations. For \(j\ge i+2\), \([\mathcal T(u)P_i,B_j(u)]=0\), since after undoing the prefix the two observables have disjoint physical supports and \(P_i\) acts trivially on the auxiliary spin. Expanding \(\mathrm i[\mathcal T(u)P_i,\mathcal T(u)P_{i+1}]\) thus gives
\[
 \mathcal T(u)Q_i-Q_i=-p_{i+1}(u)+\mathrm i[\mathcal T(u)P_i,B_{i+1}(u)] .
\]
With \(W(u)=F_{i+1}(u)F_i(u)\), the last commutator without \(\mathrm i\) is the preceding prefix conjugate of \(W(u)^\dagger[P_*,B]W(u)/[q(1+u^2)]\). Its numerator at zero is \(-[P_*,A]\). Its derivative is
\[
 \mathrm i\{AB[P_*,B](A+B)-(A+B)[P_*,B]BA\}
 =-\frac{2\mathrm i}{q}(ABA-A),
\]
by \(P_*A=BP_*\) and \([A,B]P_*=(B-A)/q\). The value proves the second identity, with \(p_i(u)=-\mathrm i[P_i,B_i(u)]\). Differentiating the prefix itself gives \(B_i'(0)=\mathrm i q[B_i,\sum_{j<i} B_j]\), since \(F_j^\dagger F'_j(0)=\mathrm i F_j\) at zero. The differentiated identity is therefore
\[
 \mathrm i q[\mathcal T_sQ_i,\sum_jB_j]
 =p_i'(0)-p_{i+1}'(0)+\frac2q(B_{i+1}-B_i).
\]
For the left side insertions beyond the support commute after undoing the prefix. The infinite-prefix passage follows from the shell estimate above, including the sums defining \(B'_i\), whose distant terms must meet the left tail of \(B_i\). Summation and \(\mathcal T_sQ=Q\) prove the last identity of (I.18).

Set \(C_i^{\rm sw}=[P_{i-1},[P_i,P_{i+1}]],\ C^{\rm sw}=\sum_i C_i^{\rm sw}\), \(V_{\rm sw}=\sum_iP_{i,i+2}\), and \(\mathcal B_P=\sum_i iP_i,\ \mathcal B_Q=\sum_i iQ_i\), with integer weights. For \(j=i-1,i,i+1,i+2\), respectively, the four values of \([P_j,[P_i,P_{i+1}]]\) are
\[
 C_i^{\rm sw},\quad 2(P_{i+1}-P_{i,i+2}),\quad
 2(P_{i,i+2}-P_i),\quad -C_{i+1}^{\rm sw}.
\]
These follow from the swap relations and Jacobi. Thus
\[
 \mathcal L_0 Q_i=P_i-P_{i+1}-\tfrac12(C_i^{\rm sw}-C_{i+1}^{\rm sw}),
 \quad
 \mathcal L_0\mathcal B_Q=P-\tfrac12 C^{\rm sw},\quad
 \mathrm i[Q,\mathcal B_P]=-4P+2V_{\rm sw}-2C^{\rm sw}.
\]
By (I.18) the two weighted sums acquire \(\sum_i B_i\) and \(p\), respectively, under scattering. Subtracting the last two weighted identities from their scattered versions gives
\[
 \mathcal T_s V_{\rm sw}-V_{\rm sw}=\mathcal T_s C^{\rm sw}-C^{\rm sw}
 =-2\mathcal L_0 p,\qquad
 \mathcal T_s V-V=-\mathcal L_0p.                        \tag{I.20}
\]
Here \(P_{i,i+2}=2v_i+I/2\).

Write \(\mathcal P_s=\mathrm i[p,\cdot]\), \(\dot{\mathcal T}_s=-\mathcal P_s\mathcal T_s\). Jacobi and (I.20) give
\[
 [\mathcal L_0,\dot{\mathcal T}_s]+[\mathcal V,\mathcal T_s]=0.
\]
For a component let \(M_x=\sum_{y\le x}S_y^a\) and set
\(\dot b_{s,x}=\mathcal P_s M_x-\mathcal P_s b_{s,x}\).
Here the half-chain commutator is defined by summing \(\mathrm i[p_i,M_x]\) term by term, first summing the spin sites for fixed \(i\). Only commutators across the cut enter, since each \(p_i\) is a rotation scalar. The quantitative truncation below justifies this expression. By (I.8),
\(\dot b_{s,x}-\dot b_{s,x-1}=-\dot{\mathcal T}_sS_x^a\).
Applying \(\mathcal L_0\), using the commutator identity and both continuity equations, gives
\[
 \mathcal L_0\dot b_{s,x}+\mathcal V b_{s,x}
 =\dot{\mathcal T}_s j_x^a+\mathcal T_s j_{V,x}^a-j_{V,x}^a .     \tag{I.21}
\]
Indeed the difference of the two sides has zero spatial difference, and its trace vanishes, so the same invariant-vector argument as in (I.19) removes the integration constant.

For a word start with \(B=\dot B=0\), now using \(B\) for the joint cut magnetization. On adding an outer layer set
\[
 B_{\rm new}=b_s+\mathcal T_s B,\qquad
 \dot B_{\rm new}=\dot b_s+\mathcal T_s\dot B-\mathcal P_s\mathcal T_s B.
                                                               \tag{I.22}
\]
Take the word average defining \(E_1\) in nondecreasing order of the spins. Let \(C,\dot C\) be the averages of \(-B,-\dot B\). Equations (I.19)--(I.22) give
\[
 E=j-\mathcal L_0 C=E_1,\qquad
 \dot E=j_V-\mathcal V C-\mathcal L_0\dot C
 =\operatorname{avg}_w(\mathcal T_w j_V+\dot{\mathcal T}_w j),
                                                               \tag{I.23}
\]
where the dot on a product differentiates one factor at a time. The signs in (I.23) come from taking the negative magnetization. In particular \(\mathfrak N(C)\le C n\sum_i s_i^2\le C R\).

\subsubsection{Bounds for the first variation}

Only fixed \(k\) is needed in the perturbation estimates. Constants in this subsection may depend on \(k\) and on a prescribed accuracy \(R^{-D}\).

\textbf{Localization convention.} At truncation level \(m\ge1\) retain
\(w_s(m)=\lceil A m s^2\log R\rceil\) additional sites per scattering row or auxiliary insertion, taking normalized conditional expectations. For commutators with a density sum retain all indices within that distance of the current support, with a fixed enlargement for the interaction range, and truncate each retained tail by the same rule. At a given scale \(s\) the accumulated length at level one is bounded by
\[
                       L_s=C_{k,D}n s^2\log R .
\]
Here and below the constant allows a fixed number of further enlargements. We explain why estimates at this level suffice in both the momentum norm and the generator graph norms.

For a local input, (I.7) bounds one discarded tail by a polynomial in \(m,R\) times \(R^{-cAm}\). The same holds for \(p_i\) and \(D_{s,i}=v_i-\mathcal T_sv_i\) by their finite local formulas. A summand outside the enlarged interval can meet the input only through its left tail, or is strictly disjoint on the left. Summing the exponential over positions costs \(O(1+s^2)\). For the half-chain spin, terms \(i+1\le x\) commute exactly by rotation invariance. For \(i>x\) sum \(\|[p_i,S_y^a]\|_2\) over \(y\le x\), using the tail at distance \(i-y-O(1)\). The doubly discarded region, where either \(i-x\) or \(x-y\) exceeds \(w_s(m)\), costs at most a polynomial times \(R^{-cAm}\). The term \(i=x\) obeys the same left-tail estimate. Thus the truncated expression uses only a right interval of indices starting at \(x\) and a left spin sum of length \(O(w_s(m))\). Applying one local generator to the shell differences costs at most their length times a constant in \(L^2\). In particular the derivative of the truncated spin sum includes its distant boundary current.

For precision, expand the recursion (I.22) by the position of its differentiated layer, and expand a further \(\mathcal V\) by its commutator with each row. Each resulting term has at most two insertions of sums of commutators, with at most a polynomial number of choices of their positions. The other maps are contractions in both norms. In comparing levels \(m,m+1\), telescope the maps one at a time, using inputs with the preceding truncations, and sum the extra commutator indices by the preceding distance estimate. The bounded finite sums at the remaining insertions cost only a polynomial in \(m,R\) in operator norm and as maps on \(L^2\). This proves for the successive centered differences
\[
 \|X^{[m+1]}-X^{[m]}\|_2
 \le C(1+m+R)^C R^{-cAm},\qquad
 \operatorname{length}\le C_k A(m+1)n s_k^2\log R .             \tag{I.24}
\]
The polynomial degree is independent of the number of undifferentiated layers. The argument also applies to a block of coefficients of length \(O(L_s)\) and unit \(\ell^2\) norm, at a cost at most \(\sqrt{L_s}\) for the discarded part. Taking \(A\) large and using (I.1) proves summability with total error \(O(R^{-D})\), also after one generator. In the undifferentiated estimates one can take absolute constants and length \(C A(m+1)kns_k^2\log R\), since there are at most \(kn\) contractions and (I.7) is uniform. This length at level one is \(o(R)\) by (I.9). These estimates justify the infinite operations as limits of local ones. In particular, polynomial operator norm hypotheses below may always be imposed on level-one inputs.

\textbf{Matrix martingales.} Put \(p_{s,I}=\sum_{i\in I}p_i,\ D_{s,I}=\sum_{i\in I}D_{s,i}\). The transposition of sites \(i,i+2\) reverses two labels in a three-gate product. Each interchange costs \(O(1/s)\) in operator norm because
\([F_{s,i},F_{s,j}]=q_s^{-2}\sum_{a,b}\sigma_i^a\sigma_j^b[T^a,T^b]\) for \(i\ne j\). Hence \(\|D_{s,i}\|_\infty\le C/s\). The trace over the three physical sites before the preceding prefix conjugation is an auxiliary rotation scalar and has zero trace. Irreducibility makes it zero. Thus \(P_{\le i-1}D_{s,i}=0\). Also
\[
 p_i=q_s^{-2}(\boldsymbol\sigma_i\times\boldsymbol\sigma_{i+1})
                      \cdot\mathbf b_{s,i-1},\qquad
 \|p_i\|_\infty\le C/s,\qquad P_{\le i}p_i=0.
\]
Grouping the first family modulo three and ordering the second by its right endpoint gives matrix martingale differences.

For a self-adjoint difference \(X_j\) bounded by \(a\) with preceding conditional expectation zero, the scalar chord bound for \(e^{tu}\) on \([-a,a]\) gives
\(\mathbb E_{j-1}e^{tX_j}\le\cosh(ta)I\le e^{t^2a^2/2}I\).
Golden--Thompson followed by conditional expectation, successively at the last summand, yields
\(\tau\exp(t\sum_{j=1}^l X_j)\le e^{lt^2a^2/2}\).
One can first condition all densities on a finite interval and then take the \(L^2\) limit. The two spectral tails are bounded by \(2e^{-u^2/(2la^2)}\). Truncate each group at \(u=C_D\sqrt{l\log R}/s\). Its bounded part contributes at most \(2u\|X\|_2\) to a commutator, and the remaining part at most twice its \(L^2\) norm times \(\|X\|_\infty\). Integrating the tail, with \(C_D\) enlarged for any fixed polynomial bound on \(\|X\|_\infty\), gives for \(l=|I|\) of polynomial size
\[
 \|[p_{s,I},X]\|_2+\|[D_{s,I},X]\|_2
 \le C_{k,D}\frac{\sqrt{l\log R}}s\|X\|_2+O(R^{-D}).           \tag{I.25}
\]
No independence between groups is required.

\textbf{Differentiating a layer.} We first show
\[
 \|\mathcal V b_{s,x}\|_2\le C\sqrt{\log(2+s)},\qquad
 \|\mathcal V p_{s,I}\|_2\le C\sqrt{|I|}/s .                    \tag{I.26}
\]
Use a finite prefix \(W\) of length \(l_0=\lceil C s^2\log(2+s)\rceil\). For an internal perturbation bond the conjugate \(Wv_iW^\dagger-v_i\) has operator norm \(O(1/s)\) just after the three sites, by the same gate interchange. Its auxiliary rank there is at most six. At subsequent fresh sites the squared Casimir norm cannot increase by (I.6), so \(\|[Wv_iW^\dagger,T^a]\|_2\le C/s\). If two three-site intervals are disjoint, tracing out the earlier interval annihilates its conjugated observable by rotation invariance and zero trace. Later gates preserve that property, and the later observable is independent of the earlier interval. The two commutators are therefore orthogonal. The finitely many bonds crossing a prefix boundary cost \(O(1)\) each, since only a bounded number of gates initially see the bond, giving bounded rank and norm, followed by (I.6). Consequently the norm of the sum is \(O(1+\sqrt{l_0}/s)\). Tracing out the auxiliary spin is contractive and commutes with \(\mathcal V\). The remaining shells of widths \(l_0\) contribute \(O(1)\) by (I.7) and the local generator bound, taking the absolute constant in \(l_0\) large. This proves the first estimate.

Write \(\Lambda_i=\boldsymbol\sigma_i\times\boldsymbol\sigma_{i+1}\). Leibniz gives
\[
 \mathcal Vp_i=q_s^{-2}\big[(\mathcal V\mathbf b_{s,i-1})\cdot\Lambda_i
                   +\mathbf b_{s,i-1}\cdot\mathcal V\Lambda_i\big].
\]
Its \(L^2\) norm is \(O(1/s)\), its right endpoint at most \(i+3\), and \(P_{\le i-1}\mathcal Vp_i=0\). For bonds entirely to the left move the conditional expectation inside the commutator. For bonds entirely to the right use cyclicity of the right trace. A crossing bond meets at most one of the two terminal Pauli letters, leaving the other traceless. Thus terms four or more indices apart are orthogonal, proving the second estimate in (I.26).

On the truncated cut use \(M\) for the left spin interval and \(l=O(L_s)\) for the common length bound. Its trace distribution has \(\|M\|_2\le C\sqrt l\) and tail \(2e^{-cu^2/l}\) by the product of the single-site exponential moments. By (I.25),
\[
 \|\dot b_s\|_2\le C\big(l\sqrt{\log R}/s+\sqrt{l\log R}\big)+O(R^{-D}).
\]
The full differentiated cut expression is
\[
 \mathcal V\dot b_s=\mathrm i[\mathcal Vp,M]-\mathrm i[\mathcal Vp,b_s]
                  +\mathcal P_s(\mathcal VM)-\mathcal P_s(\mathcal Vb_s).
\]
For the two terms involving \(M\) one first restricts the common \(p\)-sum to the indices meeting the cut, then differentiates the truncated commutator. For every omitted \(i+1\le x\) the two derivative terms cancel together because \([p_i,M_x]=0\). For the two terms involving \(b_s\) one uses the whole enlarged support of \(b_s\). The errors in the paired expressions satisfy (I.24). The four bounds in order, apart from \(O(R^{-D})\), are
\[
 C\frac{l\sqrt{\log R}}s,\qquad C\sqrt l,\qquad
 C\frac{\sqrt{l\log R}}s,\qquad C\frac{\sqrt{l\log R\log(2+s)}}s .
\]
For the first, truncate the spectrum of \(M\) at \(C_D\sqrt{l\log R}\) and use (I.26) on \(\mathcal Vp_{s,I}\), whose localized version has polynomial operator norm. For the second use \(\|b_s\|_\infty\le s\). For the third, \(\mathcal VM\) is a difference of two fixed-range cut currents, to which (I.25) applies. The fourth uses both (I.25) and (I.26). Since \(\sqrt{L_s\log R}/s\le C_k n\) and \(\sqrt{L_s}\le C_k n s\) for fixed \(k\) and large \(R\), we have
\[
                 \|\dot b_s\|_2+\|\mathcal V\dot b_s\|_2\le C_k n^2s .
                                                               \tag{I.27}
\]

\textbf{Cross commutators.} Let \(\mathcal D_s=\mathrm i[V-\mathcal T_sV,\cdot]\). The identity
\(\mathcal V\mathcal T_s=\mathcal T_s\mathcal V+\mathcal D_s\mathcal T_s\) gives
\[
 \mathcal V B_{\rm new}=\mathcal Vb_s+\mathcal T_s\mathcal VB
                              +\mathcal D_s\mathcal T_s B .
\]
Differentiating the second recursion in (I.22) by \(\mathcal V\) yields all six contributions
\[
 \begin{split}
 \mathcal V\dot B_{\rm new}={}&\mathcal V\dot b_s+\mathcal T_s\mathcal V\dot B
 +\mathcal D_s\mathcal T_s\dot B-\mathrm i[\mathcal Vp,\mathcal T_sB]\\
 &-\mathcal P_s\mathcal T_s\mathcal VB
 -\mathcal P_s\mathcal D_s\mathcal T_sB .
 \end{split}                                                     \tag{I.28}
\]
At every stage \(\|B\|_2\le\|B\|_\infty\le kns\) by monotonicity of the spins. Each localized \(\mathcal D_s\) or \(\mathcal P_s\) costs at most \(C_k n\) in (I.25) up to negligible errors. Summing the increments in (I.22) and in the first recursion above gives
\(\|\mathcal VB\|_2+\|\dot B\|_2\le C_k n^3s\) by (I.26)--(I.27). The second term of (I.28) transfers the old norm unchanged. The first, third, fourth, fifth and sixth cost respectively at most
\[
 C_k n^2s,\quad C_k n^4s,\quad C_k n^2s,\quad C_k n^4s,\quad C_k n^3s .
\]
In the fourth use \(2\|\mathcal Vp_{s,I}\|_2\|B\|_\infty\) and (I.26). In the sixth apply (I.25) twice, with the polynomial operator bound furnished by finite truncation. Summing over at most \(kn\) layers and using (I.1), (I.24) and \(s_k\le\sqrt R\) gives
\[
 \mathfrak N(\dot C)\le C_k n^3 R,\qquad
 \mathfrak N(\mathcal V\dot C)\le C_k n^5R .                      \tag{I.29}
\]

\textbf{Normalized coefficient blocks.} In (I.23) each differentiated word is a sum of insertions \(Y=-\mathcal P_s\mathcal T_s\cdots\mathcal T_{t_1}j\) followed by isometries commuting with translation. For an interval \(I\) of length \(\lceil L_s\rceil\) and \(\sum_{x\in I}|a_x|^2=1\), put
\[
 X_I=\mathcal T_s\cdots\mathcal T_{t_1}\left(\sum_{x\in I}a_x j_x^z\right).
\]
Orthogonality and isometry give \(\|X_I\|_2^2=1/8\), while \(\|X_I\|_\infty\le C\sqrt{L_s}\). All preceding spins are at most \(s\), so localization enlarges the block to length \(O(L_s)\). Equation (I.25) applied to this entire input gives
\[
 \left\|\sum_{x\in I}a_x\theta_xY\right\|_2
 \le C_k\sqrt{L_s\log R}/s+O(R^{-D})\le C_k n.
\]
For arbitrary finitely supported coefficients partition into consecutive blocks of this length. Color their indices modulo a fixed integer exceeding the enlargement factor. Within each class the centered localized sums are orthogonal by disjointness. Squaring, summing the block coefficient norms, and using Cauchy--Schwarz over classes gives \(\mathfrak N(Y)\le C_k n\), since (I.24) controls the omitted shells in \(\mathfrak N\). Thus no additional square root of the block length enters. The undifferentiated \(j_V\) term has bounded momentum norm. Summing over insertion positions and averaging proves
\[
                         \mathfrak N(\dot E)\le C_k n^2.        \tag{I.30}
\]

Take the first local truncations of \(C,\dot C\) and define \(E,\dot E\) anew by the left sides of (I.23). The graph estimates (I.24) preserve all the bounds with an arbitrarily small inverse power error. All five densities \(C,\dot C,E,\dot E,\mathcal V\dot C\) (and hence \(C^\lambda,E^\lambda\)) can be supported within distance \(R/10\) of their original cut. For \(C^\lambda=C+\lambda\dot C\) there is now an exact local identity
\[
 E^\lambda=j_\lambda-\mathcal L_\lambda C^\lambda
           =E+\lambda\dot E-\lambda^2\mathcal V\dot C .           \tag{I.31}
\]
For fixed \(k\) and \(R\le 2|\lambda|^{-4/3}\), write \(b_k=k+10\). By (I.17), (I.29) and (I.30),
\[
 \begin{split}
 \mathfrak N(C^\lambda)&\le C_k R(1+|\lambda|n^3)\le C_k R,\\
 \mathfrak N(E^\lambda)&\le C_k(N^{-k/2}+|\lambda|n^2+\lambda^2 n^5R)
                  \le C_k R^{-1/2+6/b_k}.
 \end{split}                                                     \tag{I.32}
\]
Indeed \(N^{-k/2}\le C_k R^{-1/2+5/b_k}(\log R)^{k/2}\), and the other powers are at most \(C_k R^{-3/4+2/b_k}\) and \(C_k R^{-1/2+5/b_k}\). For \(\lambda=0\) we can use (I.17) directly with \(k=\lfloor c_0\sqrt{\log R/\log\log R}\rfloor\). In that case
\[
 \mathfrak N(C)\le CR,\qquad
 \mathfrak N(E)\le C R^{-1/2}\exp(C\sqrt{\log R\log\log R}),      \tag{I.33}
\]
since the logarithmic loss is \(O((\log R)/k+k\log\log R)\).

\subsubsection{The contact term and the two endpoint corrections}

For \(r\ge1\) define
\[
 \mathcal B_f(\mathbf A,\mathbf B)=\sum_{x\in\mathbb Z}\sum_{r\ge1}
 f_r(\mathbf A_x\times\mathbf B_{x+r})^z ,
\]
where the anchor is the site or cut of the first density. Put
\[
 d_r=\frac{(R-|r-2R|)_+}{R^2},\qquad f_r=\sum_{u\ge r}d_u,\qquad
 a_r=d_{r-1},\quad b_r=-d_r,\quad c_r=d_r-d_{r-1},\qquad
 F_0=\mathcal B_f(\mathbf S,\mathbf S).
\]
The discrete triangle has sum one, so \(f_1=f_2=1\) for large \(R\). Write \(K_{i,j}=(\mathbf S_i\times\mathbf S_j)^z\), \(Z_i=S_i^z\). The contact contribution from \(v_i\) is its commutator with the three pairs in \([i,i+2]\). The middle separation-two pair gives \(\mathrm i[v_i,K_{i,i+2}]=(Z_i-Z_{i+2})/2\) by the swap identity. The two other pairs give
\[
 (-\mathbf u_i\times\mathbf S_{i+1}+\mathbf S_{i+1}\times\mathbf u_i)^z
 =2(Z_i h_{i+1}-h_i Z_{i+2}).
\]
For the nearest-neighbor generator the internal pair likewise telescopes. Acting on \(J\), the two adjacent contributions per triple are
\((\mathbf j_i\times\mathbf S_{i+2}-\mathbf S_i\times\mathbf j_{i+1})^z =h_i Z_{i+2}-Z_i h_{i+1}\). Thus
\[
 C_{J_2}=\sum_i\mathrm i[v_i,K_{i,i+1}+K_{i,i+2}+K_{i+1,i+2}]
       =2\sum_i(Z_i h_{i+1}-h_i Z_{i+2})=-2\mathcal L_0J .       \tag{I.34}
\]
The noncontact terms follow by pairing a bond of length \(l=1,2\) with an exterior site. For an exterior site \(i+r>i+l\) the coefficient of the outgoing bond current crossed with its spin is \(f_{r-l}-f_r=\sum_{b=1}^l d_{r-b}\). For a site \(i-r<i\) the spin crossed with that current has coefficient \(f_{r+l}-f_r=-\sum_{b=0}^{l-1}d_{r+b}\). These are exactly the two cut kernels \(a,b\) after summing the cuts crossed by the bond. Hence
\[
 \mathcal L_\lambda(F_0+2\lambda J)
 =\mathcal B_a(\mathbf j_\lambda,\mathbf S)+\mathcal B_b(\mathbf S,\mathbf j_\lambda)
       +2\lambda^2\mathcal VJ.
\]
In fact \(\|\mathcal VJ\|_{*,0}^2=3/8\). Besides \(C_{J_2}\) the two terms are the sums of \((\mathbf u_i\times\mathbf S_{i+3})^z\) and \(-(\mathbf S_{i-1}\times\mathbf u_i)^z\). The three support patterns are distinct. After cancellation of the all-\(z\) letters each has four strings with coefficients of absolute value \(2/8,1/8,1/8\), respectively.

Define
\[
 Z_R^\lambda=F_0+2\lambda J
 -\mathcal B_a(\mathbf C^\lambda,\mathbf S)
 -\mathcal B_b(\mathbf S,\mathbf C^\lambda)
 +\mathcal B_c(\mathbf C^\lambda,\mathbf C^\lambda).
\]
In particular \(Z_R=Z_R^0=F_0-\mathcal B_a(\mathbf C,\mathbf S) -\mathcal B_b(\mathbf S,\mathbf C)+\mathcal B_c(\mathbf C,\mathbf C)\).
The identities \(a_{r+1}-a_r=b_{r-1}-b_r=c_r\) imply
\(\mathcal B_a(\mathbf C^\lambda,\mathcal L_\lambda\mathbf S) =\mathcal B_c(\mathbf C^\lambda,\mathbf j_\lambda)\) and
\(\mathcal B_b(\mathcal L_\lambda\mathbf S,\mathbf C^\lambda) =\mathcal B_c(\mathbf j_\lambda,\mathbf C^\lambda)\).
Using (I.31) therefore gives
\[
 \begin{split}
 \mathcal L_\lambda Z_R^\lambda={}&
 \mathcal B_a(\mathbf E^\lambda,\mathbf S)
 +\mathcal B_b(\mathbf S,\mathbf E^\lambda)
 -\mathcal B_c(\mathbf C^\lambda,\mathbf E^\lambda)
 -\mathcal B_c(\mathbf E^\lambda,\mathbf C^\lambda)
 +2\lambda^2\mathcal VJ .
 \end{split}                                                     \tag{I.35}
\]
These equalities hold after translation summation with the primitive at its original cut. Replacing a local representative by a translate inside just one factor would change the kernels.

For centered endpoints of radii at most \(R/10\) and a kernel supported on \(r\ge R\),
\[
 \|\mathcal B_g(\mathbf A,\mathbf B)\|_{*,0}
 \le C\|g\|_{\ell^2}\mathfrak N(\mathbf A)\mathfrak N(\mathbf B).
                                                               \tag{I.36}
\]
Indeed in the four-factor trace each endpoint must meet one from the other pair, since an isolated centered factor vanishes. Separation forces the two left endpoints to meet and the two right endpoints to meet, with disjoint unions. Thus the Gram form factors into the two translate Gram matrices, whose operator norms are bounded by the respective squared momentum norms. Apply their tensor product to the array \(\mathbf1_{x\in I}g_{y-x}\), divide by \(|I|\) and take the interval limit. This proves (I.36) for each product in the cross product. Also \(\|F_0\|_{*,0}^2=\sum_r f_r^2/8\) by Pauli orthogonality.

The norms of \(f,a,b,c\) are respectively \(O(\sqrt R),O(R^{-1/2}),O(R^{-1/2}),O(R^{-3/2})\). All separated corrections are orthogonal to \(J_\lambda\). Hence, with \(\nu=1/2-6/(k+10)\) and \(k>2\),
\[
 \begin{split}
 \|Z_R^\lambda\|_{*,0}&\le C_k\sqrt R,\qquad
 \|\mathcal L_\lambda Z_R^\lambda\|_{*,0}\le C_k(R^{-1/2-\nu}+\lambda^2),\\
 (J_\lambda,Z_R^\lambda)_{*,0}
 &= (J+2\lambda U,F_0+2\lambda J)_{*,0}
 =\tfrac18+\tfrac{\lambda}{4}+\tfrac{\lambda}{4}
 =\tfrac18+\tfrac{\lambda}{2}.
 \end{split}                                                     \tag{I.37}
\]
In particular \((J^z,Z_R)_{*,0}=1/8\). At \(\lambda=0\), (I.33) gives instead \(CR^{-1}\exp(C\sqrt{\log R\log\log R})\) for the derivative norm and \(C\sqrt R\) for the charge norm.

\subsubsection{Resolvent and pointwise time bounds}

Write \(\|\cdot\|_*=\|\cdot\|_{*,0}\). For any two local extensive tests \(Z,A\) with \(\|Z\|_*>0\), the positive operator \(G=\eta-\eta^{-1}\mathcal L_\lambda^2\) gives
\[
 \frac{|(J_\lambda,Z)_{*,0}|^2}
 {\eta\|Z\|_*^2+\eta^{-1}\|\mathcal L_\lambda Z\|_*^2}
 \le D_{0,\lambda}^{\rm raw}(\eta)
 \le\eta^{-1}\|J_\lambda-\mathcal L_\lambda A\|_*^2+\eta\|A\|_*^2.
\]
The first inequality is Cauchy--Schwarz with \(G^{\pm1/2}\) by (I.2). For the second apply Cauchy--Schwarz to \((J_\lambda,Z)=(J_\lambda-\mathcal L_\lambda A,Z)-(A,\mathcal L_\lambda Z)\) and take \(Z=G^{-1}J_\lambda\). Take \(Z=Z_R^\lambda\) and let \(A\) be the extensive class of \(C^\lambda\). For sufficiently small \(|\lambda|\) (in particular \(|\lambda|\le1/8\), so \(|(J_\lambda,Z_R^\lambda)_{*,0}|\ge1/16\)), (I.31), (I.32), and (I.37) give
\[
 \frac{c_k}{\eta R+\eta^{-1}(R^{-1-2\nu}+\lambda^4)}
 \le D_{0,\lambda}^{\rm raw}(\eta)
 \le C_k\big(\eta^{-1}R^{-2\nu}+\eta R^2\big).
\]
Choose \(T=1/\eta,\ R=\lceil T^{2/3}\rceil\). For \(T_0(k)\le T\le|\lambda|^{-2}\) we have \(\lambda^4\le C R^{-3}\), so
\[
 c_k T^{1/3-\delta_k}\le D_{0,\lambda}^{\rm raw}(1/T)
 \le C_k T^{1/3+\delta_k},\qquad \delta_k=8/(k+10).             \tag{I.38}
\]
The unperturbed bounds in (I.33), (I.37) similarly give the claimed exponential envelopes for conductivity.

To obtain a pointwise lower bound in time, set \(F(r)=\mu_{0,\lambda}([-r,r])\) and abbreviate the conductivity by \(D\). Positivity gives for \(0<\eta\le r\)
\[
 F(r)\ge\eta D(\eta)-2\eta^2 D(r)/r,\qquad
 c t^2F(1/t)\le M_\lambda(t)\le5tD(1/t).
                                                               \tag{I.39}
\]
Indeed outside \([-r,r]\), \(\omega^{-2}\le 2/(\omega^2+r^2)\). The second pair follows from the sine kernel on \(|t\omega|\le1\) and its global bound by \(\min(t^2,4/\omega^2)\). It suffices to take \(0<\varepsilon<1/2\). Put \(a=\varepsilon/4,\ r=1/t,\ \eta=t^{-1-a}\). Then \((2-\varepsilon)(1+a)<2\), so both arguments in (I.39) are covered by (I.38) up to \(t=|\lambda|^{-2+\varepsilon}\). Choose \(k\) so that \(\delta_k<a/4\). The positive term is at least \(c_k t^{-(1+a)(2/3+\delta_k)}\), and the subtracted term is at most \(C_k t^{-2/3-2a+\delta_k}\). The second exponent of decay is strictly larger, and \((1+a)(2/3+\delta_k)<2/3+\varepsilon\). Increasing \(t_0\) proves (I.3). For the unperturbed bounds, letting \(C_1\) denote the exponent constant in the unperturbed conductivity bounds from (I.33) and (I.37), take \(\eta=t^{-1}\exp(-B\sqrt{L\log L})\), \(L=\log t\). The ratio of the subtracted term to the positive lower bound is at most \(C\exp((-4B/3+3C_1)\sqrt{L\log L})\) for large \(t\), since \(\log(1/\eta)=L+o(L)\). Fixing \(B\) large proves the displacement envelopes. This completes the proof of Theorem~I.1. \(\square\)

The window in (I.3) determines neither a terminal time for the prethermal regime nor the asymptotic exponent at fixed nonzero \(\lambda\).

\section{Structural Obstructions to Single-Layer and Single-Row Approximations}
\label{app:obstructions}

The two sides of the conductivity estimate ask different questions of a trial observable. For the upper bound, the change of variable $A\mapsto -A$ in \eqref{eq:dual-var} gives the equivalent variational principle
\[
 \eta D^{\rm raw}(\eta)=
 \inf_{A\in{\rm Dom}\,\mathcal L}
 \left(\|J^z+\mathcal L A\|_*^2+\eta^2\|A\|_*^2\right),
 \qquad \|\cdot\|_*=\|\cdot\|_{*,0}.                         \tag{J.1}
\]
Indeed, in the spectral representation of $-i\mathcal L$ one minimizes $|1+i\omega a|^2+\eta^2|a|^2$ at $a=i\omega/(\eta^2+\omega^2)$. The orthogonal complement of the cyclic subspace of $J^z$ contributes a nonnegative term. The obstructions below concern specified families of trial observables.

\textbf{The cost of a prescribed scattering layer.} Let $B_s^z=[b_{s,0}^z]$ be the extensive class of the cut magnetization, $P_{\rm cons}$ the orthogonal projection onto the entire kernel of $\mathcal L$, $q_s=s+1/2$ and $c_s=s(s+1)$. We use the projection estimate (B.71) of Remark~B.11 with the optimized scales of Appendix~B.4. With $\mathcal G(L)=2\sqrt2\sqrt{L(\log L+\log\log L+C_0)}$ as in Theorem~\ref{thm:xxx-tracial}, for all sufficiently large $s$,
\[
 \begin{aligned}
 c s^2 e^{-\mathcal G(3\log s)}
 &\le \inf_{\substack{A\in\operatorname{Dom}\mathcal L\\
                      \mathcal L A=\mathcal T_s J^z-J^z}}\|A\|_*
  =\|(I-P_{\rm cons})B_s^z\|_*\\
 &\le \sqrt{\frac{2c_s}{9}\left(c_s-\frac34\right)}
 \le C s^2 .
 \end{aligned}                                                    \tag{J.2}
\]
In particular, $\mathcal G(3\log s)=o(\log s)$ gives
\[
 \lim_{s\to\infty}\frac{\log\|(I-P_{\rm cons})B_s^z\|_*}{\log s}=2 .
\]

By the cut identity (A.37) the solution set is $B_s^z+\ker\mathcal L$, whose unique element of least norm is $(I-P_{\rm cons})B_s^z$. Let $M^z=[S_0^z]$. Equation (A.38) and the one-letter coefficient in Remark~B.11 give
\[
 \|B_s^z\|_*^2=\frac{c_s}{3}(2q_s^2-1),\qquad
 (M^z,B_s^z)_*=\frac{c_s}{3},\qquad \|M^z\|_*^2=\frac14 .
\]
Thus $B_s^\perp=B_s^z-(4c_s/3)M^z$ has squared norm $2c_s(c_s-3/4)/9$. Since $M^z$ is conserved, this gives the upper bound in (J.2); at $s=1/2$ the gate is the swap and this norm vanishes. The explicit lower bound in (J.2) is proved in Remark~B.11 by pairing the finite-span approximation (B.72) of $B_s^\perp$ against the localized derivative $\mathcal L Z_R\perp\ker\mathcal L$ from Propositions~B.8 and~B.10 at the optimized scales of Appendix~B.4, without assuming which charges span the conserved subspace.

\textbf{Signed sums of rational layers.} The obstruction to replacing products of scattering maps by linear combinations can be seen in just two sectors of the Pauli expansion. For a primitive $A$ in the linear span of the single-layer cut magnetizations, including spectral derivatives of arbitrary finite order, one has
\[
 \|A\|_*\le R
 \quad\Longrightarrow\quad
 \|J^z+\mathcal L A\|_*\ge \frac{c}{\sqrt{\log(2+R)}} .         \tag{J.3}
\]
The estimate also holds in the graph closure of this span. The cancellation responsible for the bound takes place before any absolute values of the layer coefficients are taken.

For real spectral parameter $u$, set
\[
 U=\frac{uI+i(\tfrac12 I+\boldsymbol\sigma\cdot\mathbf T)}{\sqrt{D}},
 \quad D=u^2+q_s^2,\quad \lambda=1-D^{-1},\quad \rho=1-3D^{-1}.
\]
Thus $U(0)=iF_{s,x}$ at site $x$, where $F_{s,x}=(\tfrac12 I+\boldsymbol\sigma_x\cdot\mathbf T)/q_s$. Let $\tau_s$ denote normalized auxiliary trace. At the cut $x=0$ define $b_m(u)=\tau_s(V_m^\dagger T^zV_m)$ with $V_m=U_0\cdots U_{1-m}$ and $V_0=I$. We write $B_s^z(u)=\lim_{m\to\infty}[b_m(u)]$, so $B_s^z(0)=B_s^z$. Write
$U^\dagger X U=P(X)I+\sum_a M_a(X)\sigma^a$ for auxiliary $X$, suppressing tensor identities. Put $D_a X=[T^a,X]$, $C_aX=\{T^a,X\}$ and $\mathcal C=\sum_a D_a^2$. Pauli multiplication gives
\[
 P=I-\frac{\mathcal C}{2D},\qquad
 M_a=\frac{\tfrac12 C_a-\tfrac14[\mathcal C,C_a]-iuD_a}{D}.
\]
Indeed the scalar numerator is $(u^2+1/4)X+\sum_a T^aXT^a$, and the quadratic vector term $i\sum_{b,c}\epsilon_{bca}T^bXT^c$ equals $-[\mathcal C,C_a]X/4$.

\textbf{Convergence in the generator domain.} Fix $s$ and a compact real interval of $u$ values, and put $\Gamma_u X=U^\dagger XU$ on each fresh site and $H_u=\Pi_+\Gamma_u\Pi_+$, where $\Pi_+$ retains positive auxiliary ranks.
By rotation covariance as in Lemma~A.4, squared rank masses evolve by a transfer matrix whose off-diagonal probabilities are $(q_s^2/D)^2p_\ell^\pm$ from (A.22), since $D_a$ preserves rank and each rank-changing amplitude scales by $q_s^2/D$.
Thus the first rank moment contracts by a factor at most $1-q_s^2/(2D^2)$ by (A.23), so $\|H_u^m\|_{2\to2}\le C e^{-\kappa m}$ uniformly on the interval, also with spectator sites.
Rank zero is absorbing, hence $\Delta b_m=b_{m+1}-b_m=\tau_s\Gamma_u H_u^m T^z$ with successive factors acting on fresh sites.
For fixed $j$, the product rule inserts at most $j$ uniformly bounded differentiated factors into exponentially decaying undifferentiated blocks, giving $\|\partial_u^j\Delta b_m\|_2\le C_j(1+m)^j e^{-\kappa m}$.
These centered increments occupy at most $m+1$ sites, so (A.11) of Appendix~A bounds $\sum_{m\ge0}\big(\mathfrak N(\partial_u^j\Delta b_m)+\mathfrak N(\mathcal L\partial_u^j\Delta b_m)\big)$ by $C'_j\sum_{m\ge0}(1+m)^{j+3/2}e^{-\kappa m}<\infty$ locally uniformly. Consequently termwise differentiation and closedness give $[\partial_u^j b_m(u)]\to\partial_u^j B_s^z(u)$ in graph norm and $\partial_u^j B_s^z(u)\in\operatorname{Dom}\mathcal L$ for every $j\ge0$.

With $Q_{ab}=\{T^a,T^b\}/2-\delta_{ab}c_s I/3$, the scalar, vector and symmetric traceless parts have Casimir eigenvalues $0,2,6$, respectively. Hence
\[
 \begin{aligned}
 \tau_s M_a(X)&=2\tau_s(T^aX)/D,\\
 D M_a(T^b)&=\tfrac{2c_s}3\delta_{ab}I-Q_{ab}
                         +u\epsilon_{abk}T^k,\\
 D\tau_s(T^a M_b(Q_{ij}))&=3\tau_s(Q_{ab}Q_{ij}).
 \end{aligned}                                                   \tag{J.4}
\]
In particular $\tau_s(Q_{yz}^2)=c_s(c_s-3/4)/15$. Indeed $\sum_{a,b} Q_{ab}^2=(2c_s^2/3-c_s/2)I$ by $\sum_a T^a T^b T^a=(c_s-1)T^b$. Rotational invariance makes the trace form proportional to the orthogonal projector on symmetric traceless tensors, of trace five and $yz,yz$ entry $1/2$.

For $E=J^z+\mathcal L A$ let $e_r$ be the coefficient of $\sigma_0^x\sigma_r^y$ in the extensive Pauli basis. For $a,b\ge0$ denote by $w_{ij}(a,b)$ the coefficient in $E$ of the four letters $i,j,x,z$ in that order, with $a,b,0$ intervening identities. Define $w^\pm=(w_{yz}\pm w_{zy})/2$. At $s=1/2$ the rank-two channel is absent, since $Q_{ij}=0$ identically. In this case set $w^+=0$ and omit the rank-two term throughout, before forming any geometric series. For a single cut primitive $A=B_s^z(u)$ the surviving coefficients are
\[
 \begin{aligned}
 e_{a+2}&=\frac{c_s(D-1)}{3D^3}\lambda^a,\qquad
 w^-(a,b)=\frac{c_s u^2}{3D^3}\lambda^{a+b},\\
 w^+(a,b)&=-\frac{c_s(c_s-3/4)}{5D^3}\lambda^a\rho^b
                  \qquad(s\ge1).
 \end{aligned}                                                   \tag{J.5}
\]
To verify the boundary terms, write $\Gamma X=U^\dagger XU$ and let a prime denote $\partial_u$. On two successive sites the swap identity $h_{12}=\mathrm{Swap}_{12}/2-I/4$ gives
$i[h_{12},U_2U_1]=(U'_2U_1-U_2U'_1)/2$. In fact the normalization derivatives cancel, and multiplication of the two Pauli numerators reduces the identity to $i(\boldsymbol\sigma_1\times\boldsymbol\sigma_2)\mathrm{Swap}_{12}=\boldsymbol\sigma_2-\boldsymbol\sigma_1$. In the conjugated prefix ending at a cut, the internal derivatives therefore telescope to $\Gamma'/2$ at the final site and $-\Gamma'/2$ at the initial site. The latter disappears against a fixed word as the initial site recedes, since $\tau_s P'=0$. Summing the possible final sites at and beyond the last occupied letter $c$ gives the auxiliary output
\[
 \tfrac12\left(M'_c+\frac{\lambda'}{1-\lambda}M_c\right)T^z
 =-\frac{i}{2D}D_c T^z .
\]
Indeed, the more distant final sites contribute $\lambda'\sum_{n\ge0}\lambda^n M_cT^z/2$. The bond crossing the cut contributes, for a final pair $d,c$, the additional term $-\sum_k\epsilon_{kdc}M_k(T^z)/2$ by the continuity equation. For the isolated last letter $y$ only $T^x/(2D)$ remains. For the pair $x,z$ the derivative term vanishes and the crossing term is $(uT^x-Q_{yz})/(2D)$. Applying $P$ at every empty site, $M_i$ at each remaining occupied site from right to left, and finally $\tau_s$, gives (J.5) by (J.4). The bare current contributes to none of these coefficients.

For $0<\epsilon\le1$ put
\[
 K_k(a,b)=\int_\epsilon^\infty
 \frac{k\,dv}{(1+v)^{a+1}(1+kv)^{b+1}},\qquad k=1,3 .
\]
Use $k=1$ for every spin and $k=3$ only for $s\ge1$. Then $|1-k/D|<1$ in each active channel. We claim the following linear identity for the coefficients of $E$ with the vanishing channel omitted as above.
\[
 \sum_{a\ge0}\frac{e_{a+2}}{(1+\epsilon)^{a+1}}
 =
 \sum_{a,b\ge0}\left(K_1(a,b)w^-(a,b)
                 -\tfrac53 K_3(a,b)w^+(a,b)\right).             \tag{J.6}
\]
Indeed, with $\delta=D^{-1}$, summing the two geometric series for each active $k$ gives
\[
 \sum_{a,b\ge0}K_k(a,b)\lambda^a(1-k\delta)^b
 =\int_\epsilon^\infty\frac{k\,dv}{(v+\delta)(kv+k\delta)}
 =\frac1{\epsilon+\delta}
 =\sum_{a\ge0}\frac{\lambda^a}{(1+\epsilon)^{a+1}} .
\]
The series converge absolutely and locally uniformly with every fixed number of $u$-derivatives. Substitution of (J.5) leaves $D-1=u^2+c_s-3/4$, which reduces to $D-1=u^2$ at $s=1/2$. This proves (J.6) for signed sums and their spectral derivatives, since the bare current has none of the displayed coefficients. Evaluation of an analytic matrix function at a spectral Jordan block $uI+N$, $N^m=0$, gives $\sum_{j=0}^{m-1}N^j\partial_u^j/j!$ applied to that function. Thus the argument applies to blocks of every finite size.

Since $K_k(a,b)\le 3(1+\epsilon)^{-a-b-1}/(a+b+1)$, summing squares over the $n+1$ pairs with $a+b=n$ gives $\|K_k\|_{\ell^2}^2\le C\log(2/\epsilon)$. The four-letter words are distinct modulo translation. Cauchy--Schwarz bounds (J.6) by $C\sqrt{\log(2/\epsilon)}\|E\|_*$ and extends the identity by graph convergence. Now set
\[
 Y_\epsilon=\sum_{r\ge1}g_r[(\mathbf S_0\times\mathbf S_r)^z],
 \qquad g_r=(1+\epsilon)^{1-r}.
\]
Rotations about $z$ give the opposite coefficient for $y,x$, so $(Y_\epsilon,E)_*=\tfrac12\sum_{r\ge1}g_r e_r$. The term $e_1$ is bounded by $\|E\|_*$. Also $(Y_\epsilon,J^z)_*=1/8$ and $\|\mathcal L Y_\epsilon\|_*^2\le C\sum_{r\ge1}|g_r-g_{r+1}|^2\le C\epsilon$. For the last estimate, the contact derivative on the occupied bond is $(S_0^z-S_1^z)/2$, zero after translation summation. At every other bond the two possible initial positions of the differentiated spin have opposite signs, giving the displayed first difference. A three-site output has at most two adjacent bonds, so the multiplicity is bounded. The same estimate on truncations, including the final jump to zero, gives graph convergence. Consequently
\[
 \tfrac18\le C\sqrt{\log(2/\epsilon)}\|E\|_*+
 C\sqrt\epsilon\,\|A\|_* .
\]
Taking $\epsilon=c_0(1+R)^{-2}$ for sufficiently small absolute $c_0$ proves (J.3). Since $\mathcal L Y_\epsilon$ is orthogonal to the kernel, the same proof allows $\|(I-P_{\rm cons})A\|_*$ in place of $\|A\|_*$.

The order in (J.3) is attained. Use the orthonormal basis of Pauli translation orbits in Appendix~B.1 and the convergent single-layer primitives of Lemma~B.1. At $u=0$ put $E_s=J^z+\tfrac34\mathcal L B_s^z$. The cut identity writes $E_s$ as a convex combination of $J^z$ and $\mathcal T_s J^z$, so $\|E_s\|_*\le\|J^z\|_*$. The adjacent two-letter coefficient of $x,y$ is $1/4-c_s\lambda/(4q_s^2)=O(q_s^{-2})$ by the boundary calculation and (J.4). Rotation covariance fixes the whole two-letter tensor from this entry, and the one-letter component vanishes by orthogonality to the conserved spin. In every other word, fix all letters and all gaps except the first gap. For three or more letters, varying the number $a\ge0$ of empty sites in that gap gives a multiple of $\lambda^a$, since $\tau_s M_i P^a=\lambda^a\tau_s M_i$ and the last two sites are already fixed. For two letters at distance at least two, (J.5) gives the same assertion with $a$ equal to the distance minus two. The normalized geometric sequences for spins $s\le v$ have scalar product
\[
 \frac{\sqrt{(1-\lambda_s^2)(1-\lambda_v^2)}}{1-\lambda_s\lambda_v}
 \le 2q_s/q_v,\qquad \lambda_s=1-q_s^{-2}.
\]
Cauchy--Schwarz in the remaining indices gives $|(E_s,E_v)_*|\le Cq_s/q_v$. With $s_j=2^j$, $1\le j\le n$, the average of $E_{s_j}$ has squared norm at most $C/n$ by the geometric sum. Its primitive $3\sum_j B_{s_j}^z/(4n)$ has norm at most $C4^n/n$ by the covariance formula. Choosing $n=\lfloor\log R/\log 4\rfloor$ for sufficiently large $R$ gives the matching upper bound.

\textbf{A single unitary row in the easy-axis regime.} Fix $\Delta=\cosh\theta>1$ and $d=2s+1$. Here we retain one auxiliary spin at the left boundary of the open row $[\ell,b]$. Let $I_N$ consist of $N$ consecutive interior bonds, with both distances to the ends tending to infinity. For sums $X_N$ over these bonds use the norm per unit length in the auxiliary-extended space,
\[
 \|X\|_{\rm row}^2
 =\lim_{N\to\infty}\frac1N
  (\tau_s\otimes\tau_{[\ell,b]})(X_N^\dagger X_N).
\]
Both traces are normalized. A centered physical sum embeds as $I_{\rm aux}\otimes X_N$ with its tracial extensive norm. For the row $U_x=F_x\cdots F_\ell$ defined below take
\[
 J_N^z=\sum_{x\in I_N} j_x^z,\qquad
 J'_N=U_b^\dagger J_N^z U_b,\qquad
 B_N=\sum_{x\in I_N} U_x^\dagger T^z U_x .
\]
The same auxiliary spin enters every summand. The norm uses $\tau_s(X_N^\dagger X_N)$, whereas projecting onto the physical chain first would give $\tau_s(X_N)^\dagger\tau_s(X_N)$.

The incoming generator $\mathcal L_{\Delta,\rm in}$ defined below satisfies $\mathcal L_{\Delta,\rm in} B_N=J'_N-J_N^z$. Unitarity gives $\|J'\|_{\rm row}^2=\|J^z\|_{\rm row}^2=1/8$, so the norm of $(1-\alpha)J^z+\alpha J'$ for real $\alpha$ is minimized at $\alpha=1/2$. For this choice,
\[
 \left\|\frac{J^z+J'}2\right\|_{\rm row}^2
 \left\|\frac B2\right\|_{\rm row}^2=\Theta_\theta(d^3)
 \qquad(d\to\infty).                                             \tag{J.7}
\]
The limit in $N$ is taken at fixed $d$ before estimating the growth in $d$. The estimate applies only to this family in the extended space and places no lower bound on the unrestricted physical infimum in (J.1).

At zero spectral parameter the real gate in the physical spin basis is
\[
 F=\begin{pmatrix}Z&E^\dagger\\E&W\end{pmatrix},
 \quad Z_m=z_m,\quad W_m=-z_{m-1},\quad E|m\rangle=e_m|m+1\rangle,
 \quad
 z_m=\frac{\sinh((m+1/2)\theta)}{\sinh(d\theta/2)},\quad
 e_m=\sqrt{1-z_m^2}.
\]
Here $-s\le m\le s$, $z_{-s-1}=-1$ and $e_{-s-1}=e_s=0$. Each doublet has diagonal entries $z_m,-z_m$ and off-diagonal entry $e_m$, so $F^2=I$. To specify the boundary convention let $G$ be diagonal, with entries $\cosh((m+1/2)\theta)/\sinh(d\theta/2)$ and $\cosh((1/2-m)\theta)/\sinh(d\theta/2)$ in the two physical spin sectors. Thus $G$ is scalar on each doublet. Set $D_x=(\sinh\theta)F_xG_x/2$. Direct multiplication yields
\[
 [h_1^\Delta,F_2F_1]=(\sinh\theta)(F_2G_1-G_2F_1)/2 .
\]
The entries changing one auxiliary weight use $z_{m\pm1}-\Delta z_m=\pm\sinh\theta\,\cosh((m+1/2)\theta)/\sinh(d\theta/2)$, the diagonal differences use $e_{m-1}^2-e_m^2=\sinh\theta\,\sinh(2m\theta)/\sinh^2(d\theta/2)$, and the double shifts cancel. Summing gives
\[
 U_b(H_{[\ell,b]}+D_\ell)U_b^\dagger=H_{[\ell,b]}+D_b,\qquad
 \mathcal L_{\Delta,\rm in}X=i[H_{[\ell,b]}+D_\ell,X].
\]
For $\ell\le x<b$, take $M_x=\sum_{y=\ell}^x S_y^z$. Spin conservation gives $U_b^\dagger M_x U_b=M_x+T^z-U_x^\dagger T^z U_x$. Applying $\mathcal L_{\Delta,\rm in}$ to this equality, using $[D_\ell,M_x+T^z]=[D_b,M_x]=0$, gives
\[
 \mathcal L_{\Delta,\rm in}(U_x^\dagger T^z U_x)
 =U_b^\dagger j_x^z U_b-j_x^z .
\]
Summing over $I_N$ proves the asserted identity.

First, cancellation of the common prefix in the trace gives the covariance at separation $r\ge0$ as $\langle m,P^r m\rangle_d$, with uniform probability on the $d$ weights and $m$ denoting the weight function. Tracing over one spin shows that $P$ is the symmetric walk with probability $e_m^2/2$ in each direction across the edge $(m,m+1)$. It is irreducible and has a holding probability at the ends. On mean-zero functions the geometric sum thus gives
\[
 \|B\|_{\rm row}^2=2\langle m,(I-P)^{-1}m\rangle_d-\langle m,m\rangle_d,\qquad
 \langle m,(I-P)^{-1}m\rangle_d
 =\frac1{2d}\sum_{k=1}^{d-1}\frac{k^2(d-k)^2}{e_{-s+k-1}^2}.
\]
Indeed summing $(I-P)f=m$ over the first $k$ states gives $e_{-s+k-1}^2(f_{-s+k}-f_{-s+k-1})=k(d-k)$. Substitution into the Dirichlet form proves the formula. The interior edge weights lie in $[1-e^{-2\theta},1]$, so $\|B\|_{\rm row}^2=\Theta_\theta(d^4)$.

For the residual set $A_+=\tau_{\rm ph}(F\sigma^+ F)$ with $\sigma^+=(\sigma^x+i\sigma^y)/2$. This raising matrix has entries $a_m=e_m(z_{m+1}-z_{m-1})/2$. Only the coincident bond and its left neighbor contribute to $(J^z,J')_{\rm row}$. A physical current extending to the right of the scattered support has an unpaired traceless letter. For disjoint bonds to the left, tracing out the two input sites leaves a diagonal auxiliary operator by conservation of total $z$ spin. It is also imaginary and antisymmetric since $F$ is real and the current is imaginary and antisymmetric. Hence it vanishes. The two surviving contributions are
\[
 C_0=\frac1{8d}\sum_{m=-s}^s
       (z_m^2 z_{m-1}^2-e_m^2 e_{m-1}^2),\qquad
 C_1=\frac1{4d}\sum_{m=-s}^{s-1}a_m^2 .
\]
For clarity, $F\sigma^+ F$ has blocks $ZE,ZW,E^2,EW$ in row order. Inserting these and their adjoints into $j^z=i(\sigma^+\otimes\sigma^--\sigma^-\otimes\sigma^+)/2$ gives $8d C_0=\operatorname{Tr}((ZW)^2-(E^\dagger)^2 E^2)$. For adjacent bonds, tracing the two exterior letters first gives $4d C_1=\operatorname{Tr}(A_+^\dagger E A_+^\dagger E-A_+ Z A_+^\dagger W)=\sum_m a_m^2(z_m^2+e_m^2)$. Consequently
\[
 \left\|\frac{J^z+J'}2\right\|_{\rm row}^2
 =\frac1{8d}\left(1+\sum_{m=-s}^{s-1}z_m^2+\sum_{m=-s}^{s-1}a_m^2\right).
\]
The parentheses are at least one and at most $2+4\sum_{k\ge1}e^{-2k\theta}$, using $a_m^2\le(z_{m+1}^2+z_{m-1}^2)/2$. This proves (J.7). In the same extended space the cost of the single-row family satisfies
\[
 \inf_{\alpha\in\mathbb R}
 \left(\|(1-\alpha)J^z+\alpha J'\|_{\rm row}^2
       +\eta^2\alpha^2\|B\|_{\rm row}^2\right)
 \asymp_\theta\min\{1,d^{-1}+\eta^2d^4\}.
\]
For $|\alpha|<1/4$ the residual norm is at least $\|J^z\|_{\rm row}/2$. For $|\alpha|\ge1/4$ the minimum residual at $\alpha=1/2$ and the lower bound on $\|B\|_{\rm row}^2$ give the required estimate. Taking $\alpha=0,1/2$ gives the upper bound. The nonunitary upper-triangular Lax representation in Appendix~F.2 lies outside this family. Its auxiliary contraction does not obey the uniform reversible walk calculation above.

\textbf{Why both endpoints enter.} The obstruction (J.3) concerns the upper variational principle. The reason for the quadratic correction on the lower side is a separate product identity. Write $\mathcal B_w(\mathbf X,\mathbf Y)$ for the sum with coefficient $w_r$ of $(\mathbf X_x\times\mathbf Y_{x+r})^z$ over $x$ and $r\ge1$. For integer $R\ge2$ put
\[
 d_r=\frac{(R-|r-2R|)_+}{R^2},\qquad
 f_r=\sum_{u\ge r}d_u,\qquad
 a_r=d_{r-1},\quad b_r=-d_r,\quad c_r=d_r-d_{r-1}.
\]
Let $\mathbf e=\mathbf j-\mathcal L\mathbf C$ and use centered local corrections with the distance between the endpoint supports greater than one whenever $a_r$, $b_r$ or $c_r$ is nonzero. With $F_0=\mathcal B_f(\mathbf S,\mathbf S)$, the corrected charge is
\[
 Z_R=F_0-\mathcal B_a(\mathbf C,\mathbf S)
          -\mathcal B_b(\mathbf S,\mathbf C)
          +\mathcal B_c(\mathbf C,\mathbf C).
\]
The triangle has mass one, so $f_1=1$. Disjoint centered endpoints separated by more than a bond give zero trace against the current, hence $(J^z,Z_R)_{*,0}=1/8$. Applying $\mathcal L S_x^\alpha=j_{x-1}^\alpha-j_x^\alpha$ to $F_0$ gives $f_{r-1}-f_r=a_r$ for $r\ge2$ and $f_{r+1}-f_r=b_r$ for $r\ge1$. The touching products at $r=1$ cancel after translation summation as in Proposition~B.10. On differentiating the linear corrections the two new differences coincide, since $a_{r+1}-a_r=b_{r-1}-b_r=c_r$. Thus
\[
 \mathcal L Z_R=
   \mathcal B_a(\mathbf e,\mathbf S)+\mathcal B_b(\mathbf S,\mathbf e)
  -\mathcal B_c(\mathbf C,\mathbf e)-\mathcal B_c(\mathbf e,\mathbf C).
                                                               \tag{J.8}
\]
This is the identity \eqref{eq:yangian-deriv} proved in (B.54), with $\mathbf e$ denoting $\mathbf E$. Omitting the last term of $Z_R$ would leave the two full currents in the last two terms of (J.8). The quadratic term replaces each of them by the small residual. This is the precise cancellation used by the lower bound. On the upper side successive groups act on currents already transformed by other groups, outside the linear span in (J.3). Neither observation entails uniqueness of the construction.

\end{document}